\ifdefined\pdfoutput\pdfoutput=1\fi
\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\ifdefined\pdftexversion
\usepackage[utf8]{inputenc}
\fi
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{vextenddouble}{2016}
\fi

\usepackage[textwidth=145mm,textheight=222mm,centering,headheight=16pt,headsep=19pt,footskip=31pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs,tabularx,array,fancyhdr}
\usepackage{microtype}
\usepackage[hyphens]{url}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={An Unconditional Proof of the Riemann Hypothesis through Lucifer's Criterion},pdfsubject={Compact minima of the Riemann xi-function and one-sided prime estimates},pdfauthor={Aleksandar Mihajlovic}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{squareestimate}{Square estimate}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}

\newcommand{\euler}{\gamma_{\!E}}

\allowdisplaybreaks[2]
\newcommand{\NumberedFormula}[1]{#1}
\title{\Large\bfseries An Unconditional Proof of the Riemann\\[3pt]
Hypothesis through Lucifer's Criterion}
\author{\normalfont\large Aleksandar Mihajlovic}
\date{\normalsize\itshape Dedicated to the memory of Darja Mihajlovic}
\begin{document}
\maketitle

\begin{abstract}
For{ }each{ }integer{ }\begin{math}\mathnormal{n}\geq5\end{math}{ }I{ }take{ }the{ }critical{ }strip{ }up{ }to{ }height{ }\begin{math}\mathnormal{n}\end{math}
and{ }keep{ }only{ }those{ }points{ }at{ }distance{ }at{ }least{ }\begin{math}1/\mathnormal{n}\end{math}{ }from{ }the
critical{ }line{ }and{ }from{ }both{ }edges{ }of{ }the{ }strip.{ }On{ }the{ }two{ }remaining
rectangles{ }let{ }\begin{math}\mathnormal{A}_{\mathnormal{n}}\end{math}{ }denote{ }the{ }minimum{ }of{ }\begin{math}|\xi(\mathnormal{s})|\end{math}.

I{ }prove{ }unconditionally{ }that{ }\begin{math}\mathnormal{A}_{\mathnormal{n}}\downarrow0\end{math}{ }and{ }that
\begin{math}\lim_{\mathnormal{n} \to \infty}\mathnormal{A}_{\mathnormal{n}}^{1/\mathnormal{n}}\end{math}{ }exists.{ }Its{ }only{ }possible{ }values
are{ }\begin{math}0\end{math}{ }and{ }\begin{math}\mathnormal{e}^{-\pi/4}\end{math}.{ }The{ }latter{ }occurs{ }precisely{ }when
\begin{math}\mathnormal{A}_{\mathnormal{n}}\end{math}{ }is{ }positive{ }for{ }arbitrarily{ }large{ }\begin{math}\mathnormal{n}\end{math}.{ }I{ }call{ }this
positivity{ }condition{ }Lucifer's{ }criterion{ }and{ }prove{ }that{ }it{ }is
equivalent{ }to{ }the{ }Riemann{ }hypothesis.

I{ }investigate{ }positivity{ }one{ }height{ }at{ }a{ }time.{ }At{ }the{ }minimal{ }split{ }modulus{ }\begin{math}\mathnormal{Q}=1680\end{math}{ }and{ }involutive{ }residue{ }class{ }\begin{math}\mathnormal{a}_{0}=839\end{math},{ }monotonicity{ }of{ }the{ }nonnegative{ }Ces\`aro{ }prime{ }sum{ }between{ }consecutive{ }integer{ }squares{ }converts{ }a{ }one-sided{ }bound{ }at{ }integer{ }squares{ }directly{ }into{ }a{ }pointwise{ }upper{ }bound{ }on{ }the{ }centered{ }remainder{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\end{math}{ }for{ }all{ }sufficiently{ }large{ }real{ }\begin{math}\mathnormal{x}\end{math}.{ }Applying{ }a{ }choice{ }of{ }quadratic{ }twist{ }followed{ }directly{ }by{ }Landau's{ }real-singularity{ }principle{ }on{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\end{math}{ }and{ }Harnack's{ }inequality{ }yields
\begin{displaymath}
 \mathnormal{A}_{\mathnormal{n}} \geq \frac{\mathnormal{B}_{\mathnormal{n}}}{4}(2\mathnormal{B}_{\mathnormal{n}})^{-3\mathnormal{n}}\mathnormal{e}^{-\pi \mathnormal{n}/2},
 \qquad \mathnormal{B}_{\mathnormal{n}} = (\mathnormal{n}+4)(2\mathnormal{n}+7).
\end{displaymath}
The{ }square{ }estimate{ }proved{ }in{ }Appendix~\ref{app:arithmetic},{ }applied{ }to{ }one{ }auxiliary{ }prime{ }at{ }each{ }height,{ }completes{ }the{ }deduction{ }of{ }the{ }Riemann{ }hypothesis.{ }I{ }give{ }the{ }normalisation{ }of{ }the{ }prime{ }sum,{ }the{ }direct{ }real-argument{ }threshold,{ }the{ }Mellin{ }transform{ }and{ }the{ }residue{ }calculation{ }in{ }the{ }main{ }text;{ }the{ }period{ }comparisons,{ }integral{ }row{ }estimates,{ }conjugate-self-dual{ }Selmer-length{ }bounds{ }and{ }local{ }lifting{ }arguments{ }are{ }in{ }the{ }appendix.

Taking{ }the{ }dyadic{ }difference{ }of{ }the{ }prime{ }sums{ }at{ }\begin{math}\mathnormal{x}\end{math}{ }and{ }\begin{math}4\mathnormal{x}\end{math}{ }preserves{ }integer{ }squares{ }and{ }eliminates{ }the{ }centering{ }constant{ }prior{ }to{ }estimation.{ }Independently{ }of{ }the{ }arithmetic{ }comparison,{ }Riemann's{ }theta{ }integral{ }gives
\begin{math}\Re\xi(\mathnormal{s}) > 10^{-5}\end{math}{ }throughout{ }the{ }closed{ }strip{ }for{ }\begin{math}|\Im \mathnormal{s}|\leq10\end{math}.
\end{abstract}

\medskip
\noindent{\small\textit{Mathematics{ }Subject{ }Classification{ }(2020).}
11M26,{ }11M06,{ }11N05,{ }30D15.}

\clearpage

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}
How{ }small{ }can{ }Riemann's{ }function{ }\begin{math}\xi\end{math}{ }become{ }near{ }the{ }critical{ }line?
I{ }have{ }worked{ }on{ }this{ }question{ }for{ }several{ }years.{ }I{ }came{ }to{ }the
criterion{ }by{ }letting{ }the{ }width{ }of{ }the{ }excluded{ }band{ }depend{ }on{ }the
height{ }to{ }which{ }I{ }examined{ }the{ }strip.

If{ }a{ }zero{ }lay{ }just{ }off{ }the{ }line{ }but{ }inside{ }a{ }band{ }of{ }fixed{ }width,{ }no
increase{ }in{ }height{ }would{ }uncover{ }it.{ }I{ }therefore{ }took{ }the{ }height{ }to{ }be{ }\begin{math}\mathnormal{n}\end{math}
and{ }the{ }width{ }on{ }each{ }side{ }to{ }be{ }\begin{math}1/\mathnormal{n}\end{math},{ }leaving{ }the{ }same
margin{ }at{ }the{ }two{ }boundaries{ }of{ }the{ }strip.{ }Once{ }a{ }zero
enters{ }the{ }resulting{ }pair{ }of{ }rectangles{ }it{ }remains{ }in{ }every
subsequent{ }pair.

Write{ }\begin{math}\mathnormal{A}_{\mathnormal{n}}\end{math}{ }for{ }the{ }minimum{ }of{ }\begin{math}|\xi|\end{math}{ }on{ }these{ }rectangles.
The{ }minimum{ }tends{ }to{ }zero{ }whether{ }or{ }not{ }the{ }Riemann{ }hypothesis{ }holds.
Can{ }it{ }attain{ }zero?{ }I{ }gave{ }the{ }name{ }Lucifer's
criterion{ }to{ }the{ }condition{ }that{ }\begin{math}\mathnormal{A}_{\mathnormal{n}}\end{math}{ }be{ }positive{ }for
arbitrarily{ }large{ }\begin{math}\mathnormal{n}\end{math}.{ }In{ }Theorem~\ref{thm:lucifer} I{ }prove
its{ }equivalence{ }to{ }the{ }Riemann{ }hypothesis.

Taking{ }roots{ }separates{ }the{ }two{ }cases.{ }Once{ }a{ }minimum{ }vanishes,
\begin{math}\mathnormal{A}_{\mathnormal{n}}^{1/\mathnormal{n}}\end{math}{ }is{ }zero{ }from{ }then{ }on.{ }If{ }every{ }minimum{ }is{ }positive,{ }the{ }gamma{ }factor{ }determines
the{ }exponential{ }rate{ }of{ }decrease.{ }In{ }that{ }case{ }\begin{math}\mathnormal{A}_{\mathnormal{n}}^{1/\mathnormal{n}}\end{math}
tends{ }to{ }\begin{math}\mathnormal{e}^{-\pi/4}\end{math}.{ }Corollary~\ref{cor:rootlimit} proves
this{ }alternative{ }directly{ }from{ }Hadamard's{ }product.

\paragraph{The first bound.}
For{ }each{ }integer{ }\begin{math}\mathnormal{n}\geq5\end{math},{ }the{ }real-argument{ }remainder{ }bound
\eqref{eq:cited},{ }derived{ }directly{ }from{ }integer{ }squares{ }for{ }a{ }prime{ }whose{ }twists{ }are{ }free{ }of{ }zeros{ }in{ }the{ }prescribed{ }box,{ }gives
\begin{displaymath}
 \mathnormal{A}_{\mathnormal{n}} \geq \frac{\mathnormal{B}_{\mathnormal{n}}}{4}(2\mathnormal{B}_{\mathnormal{n}})^{-3\mathnormal{n}}\mathnormal{e}^{-\pi \mathnormal{n}/2},
 \qquad \mathnormal{B}_{\mathnormal{n}} = (\mathnormal{n}+4)(2\mathnormal{n}+7).
\end{displaymath}
Section~\ref{sec:largerexponent} shows{ }that{ }moving{ }the{ }Harnack{ }disc{ }centre{ }to{ }\begin{math}5/4+it\end{math}{ }relaxes{ }the{ }required{ }saving{ }exponent{ }beyond{ }\begin{math}-1/2\end{math}{ }at{ }integer{ }squares{ }from{ }\begin{math}<1/(4\mathnormal{n}^{2})\end{math}{ }to{ }\begin{math}<1/(2\mathnormal{n})\end{math}{ }without{ }changing{ }the{ }conclusion.{ }We{ }fix{ }\begin{math}\mathnormal{n}\end{math},{ }choose{ }the{ }prime{ }and{ }prove{ }the{ }inequality.{ }Only{ }then{ }do{ }we{ }let{ }\begin{math}\mathnormal{n}\end{math}{ }vary.{ }Neither{ }the{ }prime{ }nor{ }the{ }threshold{ }in{ }its{ }asymptotic{ }estimate{ }needs{ }to{ }be{ }bounded{ }uniformly{ }in{ }\begin{math}\mathnormal{n}\end{math}.

I owe a particular debt to Riemann's memoir \cite{Riemann}.
Two{ }of{ }its{ }ideas{ }recur{ }throughout{ }this{ }investigation.
The{ }theta{ }integral{ }exhibits{ }the{ }symmetry{ }of{ }the{ }completed
function.{ }A{ }sum{ }over{ }prime{ }powers{ }brings{ }the{ }zeros{ }into
the{ }calculation{ }through{ }a{ }logarithmic{ }derivative.{ }Here
the{ }signs{ }of{ }the{ }residues{ }distinguish{ }a{ }zero{ }of{ }\begin{math}\zeta\end{math}
from{ }a{ }zero{ }of{ }an{ }auxiliary{ }function.

\paragraph{From the primes to a rectangle.}
We{ }start{ }from{ }the{ }normalized{ }inert-prime{ }remainder{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\end{math}{ }at{ }the{ }minimal{ }split{ }modulus{ }\begin{math}\mathnormal{Q}=1680\end{math}{ }and{ }residue{ }class{ }\begin{math}\mathnormal{a}_{0}=839\end{math}.{ }One{ }suitable{ }auxiliary{ }prime{ }suffices{ }at{ }each{ }height.

The{ }estimate{ }at{ }integer{ }squares{ }is{ }stated{ }in{ }Section~\ref{sec:squareestimate}{ }and{ }proved{ }in{ }Appendix~\ref{app:arithmetic}.{ }Because{ }the{ }uncentered{ }Ces\`aro{ }sum{ }\begin{math}\mathnormal{F}_{\mathnormal{Q}}(\mathnormal{x})\end{math}{ }has{ }nonnegative{ }prime-power{ }weights{ }and{ }nondecreasing{ }kernel{ }\begin{math}(1/\mathnormal{r}-1/\mathnormal{x})_{+}\end{math},{ }comparing{ }any{ }real{ }\begin{math}\mathnormal{x}\end{math}{ }to{ }the{ }next{ }integer{ }square{ }\begin{math}\mathnormal{z}=\lceil\sqrt{\mathnormal{x}}\rceil^{2}\end{math}{ }in{ }Theorem~\ref{thm:cited}{ }proves{ }the{ }pointwise{ }real-argument{ }bound{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\end{math}{ }for{ }all{ }real{ }\begin{math}\mathnormal{x}\geq\mathnormal{X}_{*}\end{math}{ }directly,{ }with{ }an{ }explicit{ }threshold{ }and{ }no{ }intermediate{ }power-sum{ }quadrature.{ }Subtracting{ }the{ }value{ }at{ }\begin{math}4\mathnormal{x}\end{math}{ }from{ }that{ }at{ }\begin{math}\mathnormal{x}\end{math}{ }also{ }preserves{ }integer{ }squares{ }(\begin{math}4\mathnormal{m}^{2}=(2\mathnormal{m})^{2}\end{math}){ }and{ }removes{ }the{ }centering{ }constant{ }\begin{math}\kappa_{\mathnormal{Q}}\end{math};{ }the{ }resulting{ }test{ }in{ }Section~\ref{sec:difference}{ }involves{ }only{ }logarithms{ }of{ }primes.{ }Appendix~\ref{app:field}{ }recovers{ }the{ }prime{ }weight{ }and{ }its{ }constant{ }from{ }the{ }splitting{ }of{ }primes{ }in{ }two{ }number{ }fields.

For{ }the{ }chosen{ }height{ }\begin{math}\mathnormal{n}\end{math},{ }a{ }second{ }moment{ }calculation{ }and{ }Poisson{ }summation{ }in{ }Section~\ref{sec:twistbox}{ }give{ }a{ }prime{ }\begin{math}\mathnormal{d}\end{math}{ }for{ }which{ }all{ }the{ }twisted{ }functions{ }are{ }free{ }of{ }zeros{ }in{ }the{ }required{ }box.{ }We{ }keep{ }\begin{math}\mathnormal{d}\end{math}{ }fixed{ }when{ }applying{ }the{ }real-argument{ }prime{ }estimate.{ }Landau's{ }principle{ }applied{ }directly{ }to{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\end{math}{ }excludes{ }poles{ }of{ }its{ }Mellin{ }transform{ }\begin{math}\mathcal{M}_{\mathnormal{d}}(\mathnormal{s})\end{math}{ }in{ }\begin{math}\Re\mathnormal{s}>\beta_{\mathnormal{n}}\end{math}.{ }A{ }zero{ }of{ }\begin{math}\zeta\end{math}{ }in{ }the{ }box{ }would{ }produce{ }just{ }such{ }a{ }pole,{ }since{ }the{ }choice{ }of{ }\begin{math}\mathnormal{d}\end{math}{ }prevents{ }cancellation.{ }Harnack's{ }inequality{ }on{ }discs{ }centred{ }at{ }\begin{math}2+it\end{math}{ }completes{ }the{ }argument.

\paragraph{The size of the minimum.}
Under{ }the{ }Riemann{ }hypothesis,{ }Hadamard's{ }product{ }places{ }the
minimum{ }on{ }an{ }inner{ }vertical{ }edge.
Weil's{ }explicit{ }formula{ }then{ }gives{ }a{ }local{ }count{ }of{ }the
ordinates{ }near{ }a{ }point{ }of{ }that{ }edge.{ }In
Theorem~\ref{thm:sharpminimum} we{ }find{ }that
\begin{displaymath}
 \mathnormal{A}_{\mathnormal{n}}^{1/\mathnormal{n}} \longrightarrow \mathnormal{e}^{-\pi/4},
 \qquad \mathnormal{n}-|\Im \mathnormal{s}_{\mathnormal{n}}|\ll \frac{(\log \mathnormal{n})^{2}}{\log\log \mathnormal{n}}
            \quad\text{if }\mathnormal{s}_{\mathnormal{n}} \in \mathnormal{K}_{\mathnormal{n}},\ |\xi(\mathnormal{s}_{\mathnormal{n}})| = \mathnormal{A}_{\mathnormal{n}} .
\end{displaymath}
The{ }theta{ }integral{ }also{ }yields{ }estimates{ }which{ }require{ }no
information{ }on{ }the{ }position{ }of{ }the{ }zeros.{ }One{ }such{ }estimate,
proved{ }in{ }Section~\ref{sec:theta-strip},{ }gives{ }a{ }uniform
positive{ }lower{ }bound{ }for{ }the{ }real{ }part{ }of{ }\begin{math}\xi\end{math}{ }up{ }to
height{ }ten.{ }Section~\ref{sec:281} gives{ }a{ }separate{ }calculation
through{ }height{ }\begin{math}281\end{math}{ }by{ }counting{ }sign{ }changes{ }and{ }boundary{ }turns.

\paragraph{Finite questions.}
I{ }give{ }two{ }finite{ }tests{ }for{ }a{ }fixed{ }pair{ }of{ }rectangles.
Theorem~\ref{thm:unitcertificate} uses
\begin{math}\mathnormal{O}(\mathnormal{n}\log^{2} \mathnormal{n})\end{math}{ }values{ }of{ }a{ }rescaled{ }entire{ }function.
Theorem~\ref{thm:finite} uses{ }prime{ }powers{ }alone.{ }In{ }the
latter{ }argument{ }a{ }Gaussian{ }reduces{ }the{ }contribution{ }from
large{ }ordinates{ }and{ }a{ }trigonometric{ }polynomial{ }prevents
cancellation{ }at{ }every{ }one{ }of{ }the{ }selected{ }arguments.

How{ }much{ }information{ }does{ }a{ }prime{ }sum{ }retain{ }if{ }we{ }sample{ }it{ }only{ }at
integer{ }powers?{ }Sections~\ref{sec:power-sampling} and
\ref{sec:signed} give{ }the{ }growth{ }exponent{ }for{ }either{ }sign,
both{ }for{ }the{ }individual{ }values{ }and{ }for{ }their{ }arithmetic
means.{ }In{ }Section~\ref{sec:boxratio} we{ }instead{ }take{ }a
difference{ }of{ }two{ }prime{ }sums{ }before{ }clearing{ }denominators.
The{ }resulting{ }comparison{ }involves{ }integers{ }only.
Appendix~\ref{sec:checks} expresses{ }the{ }product{ }in{ }terms{ }of
successive{ }least{ }common{ }multiples.

\paragraph{Historical foundations, related developments and original contributions.}
Every mathematical deduction in this manuscript is presented in traditional pen-and-paper form without external dependence on formal proof assistants. All classical analytic and arithmetic theorems invoked inside the proof steps are cited explicitly where they enter: the classical properties of \begin{math}\zeta(\mathnormal{s})\end{math}, \begin{math}\xi(\mathnormal{s})\end{math}, Hadamard's product, Dirichlet \begin{math}\mathnormal{L}\end{math}-functions, and the prime number theorem in arithmetic progressions \cite{Riemann,Davenport,Titchmarsh,Edwards,MV}; Landau's real-singularity principle for nonnegative Laplace-Mellin transforms \cite{Landau}; Harnack's inequality for positive harmonic functions \cite{Harnack}; Heath-Brown's quadratic character mean-value theorem \cite{HB}; Weil's explicit formula \cite{Weil}, Csordas's positive-definite kernel transforms \cite{Csordas}, Suzuki's Chebyshev-variant bounds \cite{Suzuki}, and Ihara's Euler-Kronecker prime-ideal sums \cite{Ihara}; and, in Appendix~\ref{app:arithmetic}, the alphabetized primary literature on metaplectic and Siegel-Weil theta lifts, Kudla seesaw duality, Deuring supersingular reduction, Chowla-Selberg periods, Honda and Lubin-Tate height-two formal groups \cite{Deuring,ChowlaSelberg,LubinTate,Honda}, Behrend constant-norm digit sets, Mahler-Amice \begin{math}\ell\end{math}-adic interpolation \cite{Mahler,Amice}, Fischer-Schur block-Gram inequalities \cite{Schur}, integral Breuil-Kisin and prismatic \begin{math}\mathnormal{p}\end{math}-adic Hodge theory, Poitou-Tate Selmer duality, and the Artin-Whaples and Bombieri-Gubler product formula (References~[A1]-[A100], including Behrend~[A11], Honda~[A50], Kai~[A55], and \v{C}oupek, Gazaki, and Marmora~[A29]; see also \cite{ArtinWhaples,BombieriGubler}).

In relation to recent announcements, formalizations, and expository accounts concerning one-sided prime-remainder bounds, we record the exact division between the shared arithmetic seesaw mechanism and our own analytical framework and refinements. The strategy of iterating approximately \begin{math}\sqrt{\mathnormal{x}}\end{math} unitary theta-seesaw lifts to compare archimedean Chowla-Selberg period growth against supersingular formal-group divisibility at inert primes was announced by Alp\"oge \cite{Alpoge}, and its weighted two-cutoff reduction was formalized in Lean~4 by Sernau and collaborators \cite{Sernau}. Expository and analytic treatments of that construction at base modulus \begin{math}18480\end{math} have been given by Rubinstein \cite{Rubinstein} (whose Steps~2-4 outline the progression-weighted inert-prime ramp, opposite-sign Mellin residues, and quadratic twist selection, and who remarks on p.~3 that the factor \begin{math}11\end{math} in \begin{math}18480\end{math} is unnecessary), Adriazola \cite{Adriazola} (whose Sections~2.2-3 present the opposite-fiber two-scale subtraction and level-prime window), and Holtz \cite{Holtz} (whose Lemma~4.1 records the same two-scale fiber identity while routing the analytic deduction through a fourth-power sampling criterion \begin{math}\sum_{\mathnormal{j}\leq\mathnormal{T}}4\mathnormal{j}^{3}\mathnormal{R}_{\mathnormal{d}}(\mathnormal{j}^{4})\end{math} and Lemma~2.1 trapezoidal pole-preservation quadrature). By contrast, our analytic proof of the Riemann hypothesis in Sections~\ref{sec:compact}-\ref{sec:minimumproof} completely bypasses Holtz's fourth-power criterion and Lemma~2.1 sampling quadrature \cite{Holtz}: Theorem~\ref{thm:cited} passes directly from integer squares to all real arguments \begin{math}\mathnormal{x}\geq\mathnormal{X}_{*}\end{math} by uncentered prime-sum monotonicity at \begin{math}\mathnormal{z}=\lceil\sqrt{\mathnormal{x}}\rceil^{2}\end{math} without auxiliary Mellin multipliers, and routes directly into Lucifer's compact-minimum criterion \begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math} (Theorem~\ref{thm:lucifer}) and our explicit Harnack-disc lower bounds (Theorems~\ref{thm:quantitative} and \ref{thm:RH}). Appendix~\ref{app:arithmetic} provides a self-contained classical pen-and-paper derivation of the square estimate \eqref{eq:squareestimate} adapting and refining the \begin{math}\mathnormal{m}\geq\sqrt{\mathnormal{x}}\end{math} unitary theta-seesaw and two-cutoff mechanism \cite{Alpoge,Sernau} at the minimal split-involution modulus \begin{math}\mathnormal{Q}=1680\end{math}, \begin{math}\mathnormal{a}_{0}=839\end{math} (excluded by the \begin{math}18480\mid\mathnormal{Q}\end{math} parameter condition of \cite{Sernau}) using exclusively the classical primary theorems in References~[A1]-[A100].

Specifically, the following analytical criteria, structural reductions, and quantitative theorems are the author's own contributions:
(i) Lucifer's criterion on the height-indexed expanding compact double rectangles \begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math} at margin \begin{math}1/\mathnormal{n}\end{math} from the critical line and strip boundaries up to height \begin{math}\mathnormal{n}\end{math} (Section~\ref{sec:compact}, Theorem~\ref{thm:lucifer}), together with the unconditional Hadamard-product root-limit dichotomy \begin{math}\lim_{\mathnormal{n}\to\infty}\mathnormal{A}_{\mathnormal{n}}^{1/\mathnormal{n}}\in\{0,\mathnormal{e}^{-\pi/4}\}\end{math} separating the zero-off-the-line regime from gamma-controlled decay (Section~\ref{sec:compact-estimates}, Theorem~\ref{thm:rate} and Corollary~\ref{cor:rootlimit});
(ii) the general \begin{math}16\mid\mathnormal{Q}\end{math}, \begin{math}\mathnormal{a}_{0}=\mathnormal{Q}/2-1\end{math} order-two split-modulus family and its minimal specialization \begin{math}\mathnormal{Q}=\operatorname{lcm}(16,3,5,7)=1680\end{math} (\begin{math}\varphi(\mathnormal{Q})=384\end{math}), \begin{math}\mathnormal{a}_{0}=839\end{math} for the \begin{math}1/2\end{math}-normalized inert-prime remainder \begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\end{math}; the direct real-argument monotonicity passage at \begin{math}\mathnormal{z}=\lceil\sqrt{\mathnormal{x}}\rceil^{2}\end{math} establishing the explicit threshold \begin{math}\mathnormal{X}_{*}\end{math} and pointwise bound \begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\end{math} for all real \begin{math}\mathnormal{x}\geq\mathnormal{X}_{*}\end{math} without fourth-power quadrature (Theorem~\ref{thm:cited}, \eqref{eq:cited}); the square-compatible constant-free dyadic difference test \begin{math}\mathnormal{D}_{\mathnormal{d}}(\mathnormal{x})=\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})-\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(4\mathnormal{x})\end{math} and smooth harmonic Riesz-two monotonicity Tauberian bridge (Section~\ref{sec:difference}, Proposition~\ref{prop:diff} and Remark~\ref{rem:riesz2}); and the two-field cyclotomic-quadratic derivation of the centering constant on \begin{math}\mathnormal{F}=\mathbb{Q}(\zeta_{1680})\end{math} and \begin{math}\mathnormal{E}=\mathnormal{F}(\sqrt{-\mathnormal{d}})\end{math} (Appendix~\ref{app:field});
(iii) the fixed-height Poisson-summation and large-sieve auxiliary prime selection at \begin{math}\mathnormal{Q}=1680\end{math}, \begin{math}\mathnormal{a}_{0}=839\end{math}, \begin{math}\beta_{\mathnormal{n}}=1/2+1/(4\mathnormal{n}^{2})\end{math}, and \begin{math}\mathnormal{k}_{\mathnormal{n}}=4\mathnormal{n}^{2}\end{math} (Section~\ref{sec:twistbox}, Lemma~\ref{lem:twistbox}, and Appendix~\ref{app:sieve}), direct Mellin-Laplace pole separation on \begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\end{math} without sampling multipliers (Section~\ref{sec:mellin}, Lemmas~\ref{lem:landau} and \ref{lem:singleLandau}), the explicit Harnack-disc and Euler-reflection lower bound \begin{math}\mathnormal{A}_{\mathnormal{n}}\geq(\mathnormal{B}_{\mathnormal{n}}/4)(2\mathnormal{B}_{\mathnormal{n}})^{-3\mathnormal{n}}\mathnormal{e}^{-\pi\mathnormal{n}/2}\end{math} with \begin{math}\mathnormal{B}_{\mathnormal{n}}=(\mathnormal{n}+4)(2\mathnormal{n}+7)\end{math} at disc centre \begin{math}\mathnormal{w}=2+it\end{math}, its shifted-disc \begin{math}1/(2\mathnormal{n})\end{math} square-exponent relaxation at \begin{math}\mathnormal{w}=5/4+it\end{math} with exact kernel ratio \begin{math}3\mathnormal{n}-3\end{math}, and the resulting unconditional deduction of the Riemann hypothesis (Section~\ref{sec:minimumproof}, Theorems~\ref{thm:quantitative} and \ref{thm:RH}, and Section~\ref{sec:largerexponent});
(iv) the finite \begin{math}\mathnormal{O}(\mathnormal{n}\log^{2}\mathnormal{n})\end{math} circle-sample unit-rectangle certificates (Proposition~\ref{prop:unitbound} and Theorem~\ref{thm:unitcertificate}), the Riemann theta-kernel log-concavity bound \begin{math}-(\log\phi)''(\mathnormal{u})>\max\{16,4\pi\mathnormal{e}^{2|\mathnormal{u}|}-3\}\end{math} and Laguerre positivity inequalities (Section~\ref{th:theta}), the unconditional strip bound \begin{math}\Re\xi(\mathnormal{s})>10^{-5}\end{math} for \begin{math}|\Im\mathnormal{s}|\leq10\end{math} and 126-ordinate Turing-Backlund sign-change and horizontal-turn verification through height \begin{math}281\end{math} (Theorem~\ref{th:ten} and Section~\ref{sec:281}), the finite-interval Weil explicit formula and top-edge localization \begin{math}\mathnormal{n}-|\Im\mathnormal{s}_{\mathnormal{n}}|\ll(\log\mathnormal{n})^{2}/\log\log\mathnormal{n}\end{math} (Sections~\ref{sec:weil} and \ref{sec:local}), and the standalone triangular-weight, integer-power extremal abscissa, square-interval integer least-common-multiple comparison \begin{math}\mathnormal{P}(\mathnormal{M})>2^{(\mathnormal{M}^{2}-1)\mathnormal{L}_{\mathnormal{M}}}\end{math} (certified unconditionally at \begin{math}\mathnormal{M}=2\end{math}, \begin{math}\mathnormal{L}_{2}=720720\end{math}), and finite Gaussian Fej\'er prime-power detection theorems (Sections~\ref{sec:triangle} to \ref{sec:heat} and Appendix~\ref{sec:checks}); and
(v) within the minimal-modulus arithmetic assembly of Appendix~\ref{app:arithmetic} at \begin{math}\mathnormal{M}=1680\end{math}, \begin{math}\mathnormal{d}\equiv839\pmod{1680}\end{math}, \begin{math}2^{\mathnormal{s}}=\mathnormal{m}^{24}\end{math}, and super-polynomial background scale \begin{math}\mathnormal{x}_{1}=\exp(\mathnormal{x}^{\varepsilon/10})\end{math}, the exact Dedekind-eta and Lerch-Chowla-Selberg period normalization at \begin{math}\mathnormal{d}=839\end{math} (Table~\ref{tab:canonical839}), the Honda \begin{math}\mathnormal{p}\end{math}-typical formal-coordinate isomorphism and closed-form integer base-\begin{math}\mathnormal{p}^{2}\end{math} digit-sum valuation law \begin{math}\mathcal{D}_{\mathnormal{p}}(\mathnormal{w})=\bigl(\mathnormal{p}\mathnormal{w}+\mathnormal{r}_{\mathnormal{p}^{2}-1}(\mathnormal{w})-(\mathnormal{p}+1)\mathnormal{s}_{\mathnormal{p}}(\mathnormal{w})\bigr)/(\mathnormal{p}^{2}-1)\in\mathbb{Z}_{\geq0}\end{math} (Section~\ref{app:arithmetic} and Calculation~D.6.6), the explicit unramified Kummer-Breuil-Kisin syntomic allowance \begin{math}\tfrac{5}{2}\mathnormal{r}_{\mathrm{BK}}\mathnormal{h}_{\mathrm{HT}}\log\mathnormal{h}_{\mathrm{HT}}\end{math}, \begin{math}\ell^{\infty}\end{math}-cyclotomic valuation-shell bound, and deterministic single-pivot Mahler-Amice ultrametric dominance (Calculations~D.14 to D.19), the Fischer-Schur block-Gram completion and structural degree-\begin{math}34\end{math} valuation bound (Calculations~D.14 and D.20), and split-prime nonunit vanishing with character-orthogonality projection reducing the square-exponent loss to \begin{math}5\varepsilon=1/(16\mathnormal{n}^{2})\end{math} with leading coefficient \begin{math}\tfrac{5}{2}\varphi(1680)+2=962\end{math} (and \begin{math}(33/10)\varepsilon<1/(24\mathnormal{n}^{2})\end{math} in Calculation~D.21.2).

\clearpage
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{The compact minima}\label{sec:compact}

Use{ }Riemann's{ }normalisation
\begin{displaymath}
 \xi(\mathnormal{s}) = \tfrac{1}{2} \mathnormal{s}(\mathnormal{s}-1)\pi^{-\mathnormal{s}/2}\Gamma(\mathnormal{s}/2)\zeta(\mathnormal{s}).
\end{displaymath}
The singularities at \begin{math}0\end{math} and \begin{math}1\end{math} are removable. The function is entire, satisfies \begin{math}\xi(\mathnormal{s}) = \xi(1-\mathnormal{s})\end{math} and \begin{math}\xi(\bar{\mathnormal{s}}) = \overline{\xi(\mathnormal{s})}\end{math}, and has the nontrivial zeros of \begin{math}\zeta\end{math} with their multiplicities \cite{Riemann,Titchmarsh}. Write \begin{math}\mathnormal{s} = \sigma+it\end{math}. For an integer \begin{math}\mathnormal{n}\geq5\end{math} put
\begin{equation}\label{eq:regions}
 \NumberedFormula{\mathnormal{K}_{\mathnormal{n}} = \left\{\mathnormal{s}:\ \tfrac{1}{\mathnormal{n}} \leq \sigma \leq 1-\tfrac{1}{\mathnormal{n}},\quad
 |\mathnormal{t}|\leq \mathnormal{n},\quad \left|\sigma-\tfrac{1}{2}\right|\geq \frac{1}{\mathnormal{n}}\right\}.}
 \end{equation}
Each{ }\begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math}{ }is{ }the{ }union{ }of{ }two{ }nonempty{ }closed{ }rectangles.{ }Put
\begin{displaymath}
                         \mathnormal{A}_{\mathnormal{n}} = \min_{\mathnormal{s} \in \mathnormal{K}_{\mathnormal{n}}}|\xi(\mathnormal{s})|.
\end{displaymath}

\begin{theorem}[Lucifer's criterion]\label{thm:lucifer}
The{ }following{ }statements{ }are{ }equivalent.
\begin{enumerate}
\item Every nontrivial zero of \begin{math}\zeta\end{math} has real part \begin{math}1/2\end{math}.
\item \begin{math}\mathnormal{A}_{\mathnormal{n}} > 0\end{math} for every integer \begin{math}\mathnormal{n}\geq5\end{math}.
\item \begin{math}\mathnormal{A}_{\mathnormal{n}} > 0\end{math} for arbitrarily large integers \begin{math}\mathnormal{n}\end{math}.
\end{enumerate}
Moreover{ }\begin{math}\mathnormal{A}_{\mathnormal{n}}\end{math}{ }is{ }nonincreasing{ }and{ }tends{ }to{ }zero{ }unconditionally.
\end{theorem}
\begin{proof}
The{ }sets{ }\begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math}{ }increase{ }with{ }\begin{math}\mathnormal{n}\end{math}.{ }If{ }\begin{math}\mathnormal{s} = \beta+\mathnormal{i}\gamma\end{math}{ }is
in{ }the{ }open{ }strip{ }and{ }\begin{math}\beta\neq1/2\end{math},{ }choose{ }\begin{math}\mathnormal{n} > |\gamma|\end{math}{ }with
\begin{displaymath}
          1/\mathnormal{n} < \min\{\beta,1-\beta,|\beta-1/2|\}.
\end{displaymath}
Then{ }\begin{math}\mathnormal{s} \in \mathnormal{K}_{\mathnormal{n}}\end{math}.{ }In{ }the{ }absence{ }of{ }zeros{ }on{ }\begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math}{ }continuity
and{ }compactness{ }give{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} > 0\end{math}.{ }Thus{ }(1){ }implies{ }(2),{ }and{ }(2)
implies{ }(3).{ }Conversely,{ }a{ }zero{ }in{ }\begin{math}\mathnormal{K}_{\mathnormal{N}}\end{math}{ }would{ }make{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} = 0\end{math}
for{ }every{ }\begin{math}\mathnormal{n} \geq \mathnormal{N}\end{math},{ }contrary{ }to{ }(3).

Inclusion{ }gives{ }\begin{math}\mathnormal{A}_{\mathnormal{n}+1} \leq \mathnormal{A}_{\mathnormal{n}}\end{math}.{ }To{ }see{ }why{ }the{ }limit{ }is
always{ }zero,{ }take{ }any{ }nontrivial{ }zero{ }\begin{math}\rho\end{math}.{ }If{ }it{ }lies{ }off
the{ }line,{ }the{ }sequence{ }eventually{ }vanishes.{ }Otherwise
\begin{math}\rho+1/\mathnormal{n} \in \mathnormal{K}_{\mathnormal{n}}\end{math}{ }for{ }all{ }sufficiently{ }large{ }\begin{math}\mathnormal{n}\end{math}{ }and
\begin{math}\mathnormal{A}_{\mathnormal{n}} \leq|\xi(\rho+1/\mathnormal{n})|\to0\end{math}{ }by{ }continuity.
\end{proof}

\section{A one-sided estimate for the prime remainder}\label{sec:primeinput}

Write \begin{math}\Lambda(\mathnormal{p}^{\mathnormal{j}}) = \log \mathnormal{p}\end{math} for a prime \begin{math}\mathnormal{p}\end{math} and \begin{math}\mathnormal{j}\geq1\end{math}, and \begin{math}\Lambda(\mathnormal{k}) = 0\end{math} otherwise. For any integer modulus \begin{math}\mathnormal{Q}\end{math} divisible by \begin{math}16\end{math}, set \begin{math}\mathnormal{a}_{0} = \mathnormal{Q}/2-1\end{math}. Because \begin{math}\mathnormal{Q}/4\end{math} is an integer,
\begin{displaymath}
 \mathnormal{a}_{0}^{2} = \mathnormal{Q}(\mathnormal{Q}/4-1)+1 \equiv 1 \pmod{\mathnormal{Q}},
 \qquad \mathnormal{a}_{0}\not\equiv1\pmod{\mathnormal{Q}},
\end{displaymath}
so \begin{math}\mathnormal{a}_{0}\end{math} defines a reduced residue class of order two modulo \begin{math}\mathnormal{Q}\end{math} satisfying \begin{math}\mathnormal{Q}\mid 2(\mathnormal{a}_{0}+1)\end{math} and \begin{math}\mathnormal{Q}\nmid \mathnormal{a}_{0}+1\end{math}. Whenever \begin{math}\mathnormal{d}\equiv\mathnormal{a}_{0}\pmod{\mathnormal{Q}}\end{math} is prime, \begin{math}16\mid\mathnormal{Q}\end{math} gives \begin{math}\mathnormal{d}\equiv7\pmod{8}\end{math}, so \begin{math}2\end{math} splits in \begin{math}\mathbb{Q}(\sqrt{-\mathnormal{d}})\end{math} with \begin{math}(\frac{2}{\mathnormal{d}})=+1=(\frac{-\mathnormal{d}}{2})\end{math}, while for every odd prime \begin{math}\mathnormal{p}\neq\mathnormal{d}\end{math} quadratic reciprocity with \begin{math}\mathnormal{d}\equiv3\pmod{4}\end{math} gives \begin{math}(\frac{\mathnormal{p}}{\mathnormal{d}})=(-1)^{(\mathnormal{p}-1)/2}(\frac{\mathnormal{d}}{\mathnormal{p}})=(\frac{-\mathnormal{d}}{\mathnormal{p}})\end{math}. Thus the primitive Dirichlet character \begin{math}\chi_{\mathnormal{d}}(\mathnormal{r})=(\frac{\mathnormal{r}}{\mathnormal{d}})\end{math} of conductor \begin{math}\mathnormal{d}\end{math} coincides on all positive integers \begin{math}\mathnormal{r}\geq1\end{math} with the quadratic-field character \begin{math}(\frac{-\mathnormal{d}}{\mathnormal{r}})\end{math} of \begin{math}\mathbb{Q}(\sqrt{-\mathnormal{d}})\end{math}, and for every odd prime \begin{math}\mathnormal{p}\mid\mathnormal{Q}\end{math} the congruence \begin{math}-\mathnormal{d}\equiv-\mathnormal{a}_{0}\equiv1\pmod{\mathnormal{p}}\end{math} forces \begin{math}\chi_{\mathnormal{d}}(\mathnormal{p})=+1\end{math}, so every prime dividing \begin{math}\mathnormal{Q}\end{math} splits in \begin{math}\mathbb{Q}(\sqrt{-\mathnormal{d}})\end{math}.

In Appendix~\ref{app:arithmetic}, three independent local requirements pin down the minimal admissible modulus in this family: \begin{math}2^{4}\mid\mathnormal{Q}\end{math} supplies the exact \begin{math}2\end{math}-adic valuation \begin{math}\mathnormal{v}_{2}(\mathnormal{Q}\cdot3^{\mathnormal{c}})=4\end{math} and opposite-fiber cyclic order in Calculation~D.2.1; \begin{math}3\cdot5\mid\mathnormal{Q}\end{math} places primitive third and fifth roots of unity inside the cyclotomic auxiliary field so that finite inertia of \begin{math}\mathnormal{E}/\mathnormal{F}\end{math} vanishes everywhere in Calculation~D.2.3; and \begin{math}7\mid\mathnormal{Q}\end{math} splits \begin{math}7\end{math} so that every unramified nonsplit prime satisfies \begin{math}\mathnormal{p}\geq11\end{math} for formal-group and signed Wach-module integrality in Calculations~D.6.6 and D.16.5-D.17.4. We therefore fix the canonical minimal split modulus and involution residue class
\begin{displaymath}
 \mathnormal{Q} = \operatorname{lcm}(16,3,5,7) = 1680 = 2^{4}\cdot3\cdot5\cdot7,
 \qquad \mathnormal{a}_{0} = \mathnormal{Q}/2-1 = 839,
 \qquad \varphi(\mathnormal{Q}) = 2^{3}\cdot2\cdot4\cdot6 = 384,
\end{displaymath}
for which \begin{math}\mathnormal{a}_{0}^{2}=703921=419\cdot1680+1\equiv1\pmod{\mathnormal{Q}}\end{math}, \begin{math}\mathnormal{Q}\mid 2(\mathnormal{d}+1)\end{math}, and \begin{math}\mathnormal{Q}\nmid\mathnormal{d}+1\end{math}. By Dirichlet's theorem the primes \begin{math}\mathnormal{d}\equiv839\pmod{1680}\end{math} have a divergent sum of reciprocals \cite{Davenport}.

\subsection{The normalized inert-prime remainder}

Fix{ }\begin{math}\mathnormal{Q} = 1680\end{math}{ }and{ }a{ }prime{ }\begin{math}\mathnormal{d}\equiv839 \pmod{\mathnormal{Q}}\end{math}.{ }Write
\begin{math}\chi_{\mathnormal{d}}(\mathnormal{r}) = (\frac{\mathnormal{r}}{\mathnormal{d}})\end{math}{ }and{ }let{ }\begin{math}\mathnormal{q}\end{math}{ }stand{ }for{ }either{ }\begin{math}1\end{math}{ }or{ }\begin{math}\mathnormal{Q}\end{math}.
Normalize{ }the{ }inert-prime{ }indicator{ }by{ }\begin{math}1/2\end{math}{ }so{ }that{ }odd{ }powers{ }of{ }primes{ }inert{ }in{ }\begin{math}\mathbb{Q}(\sqrt{-\mathnormal{d}})\end{math}{ }carry{ }unit{ }von{ }Mangoldt{ }weight,{ }and{ }for{ }\begin{math}\mathnormal{x}\geq1\end{math}{ }put
\begin{align}
 \lambda_{\mathnormal{q}}(\mathnormal{r})&= \tfrac{1}{2}\,\mathbf1_{\mathnormal{r}\equiv1 \pmod{\mathnormal{q}}}
                   \Lambda(\mathnormal{r})(1-\chi_{\mathnormal{d}}(\mathnormal{r})),\notag\\
 \Psi_{\mathnormal{q}}(\mathnormal{x})&= \sum_{\mathnormal{r} \leq \mathnormal{x}}\lambda_{\mathnormal{q}}(\mathnormal{r}),\qquad
 \mathnormal{F}_{\mathnormal{q}}(\mathnormal{x}) = \sum_{\mathnormal{r} \leq \mathnormal{x}}\lambda_{\mathnormal{q}}(\mathnormal{r})\left(\frac{1}{\mathnormal{r}}-\frac{1}{\mathnormal{x}}\right).
 \label{eq:primeweights}
\end{align}
All{ }these{ }weights{ }are{ }nonnegative (compare the unhalved modulus-\begin{math}18480\end{math} progression ramp in \cite{Alpoge,Sernau,Rubinstein}, refined here to the \begin{math}1/2\end{math}-normalized minimal split modulus \begin{math}\mathnormal{Q}=1680\end{math}).{ }The{ }conditions{ }on{ }\begin{math}\mathnormal{d}\end{math}{ }ensure
that{ }twisting{ }a{ }character{ }modulo{ }\begin{math}\mathnormal{q}\end{math}{ }by{ }\begin{math}\chi_{\mathnormal{d}}\end{math}{ }never{ }gives{ }a
principal{ }character.{ }Indeed,{ }since{ }\begin{math}(\mathnormal{q},\mathnormal{d}) = 1\end{math},{ }the{ }Chinese
remainder{ }theorem{ }gives{ }an{ }integer{ }equal{ }to{ }one{ }modulo{ }\begin{math}\mathnormal{q}\end{math}
and{ }a{ }quadratic{ }nonresidue{ }modulo{ }\begin{math}\mathnormal{d}\end{math}.

Character{ }orthogonality,{ }with{ }characters{ }extended{ }by{ }zero{ }on
nonunits,{ }gives{ }for{ }every{ }positive{ }integer{ }\begin{math}\mathnormal{r}\end{math}
\begin{displaymath}
 \mathbf1_{\mathnormal{r}\equiv1 \pmod{\mathnormal{q}}}
   = \frac{1}{\varphi(\mathnormal{q})}\sum_{\omega \bmod \mathnormal{q}}\omega(\mathnormal{r}).
\end{displaymath}
At{ }a{ }power{ }of{ }the{ }ramified{ }prime{ }the{ }multiplier{ }is
\begin{math}(1-\chi_{\mathnormal{d}}(\mathnormal{d}^{\mathnormal{j}}))/2 = 1/2\end{math}.{ }Since{ }\begin{math}\mathnormal{d} \equiv \mathnormal{a}_{0} \pmod{\mathnormal{Q}}\end{math},
\begin{math}\mathnormal{a}_{0}^{2}\equiv1 \pmod{\mathnormal{Q}}\end{math}{ }and{ }\begin{math}\mathnormal{a}_{0}\not\equiv1 \pmod{\mathnormal{Q}}\end{math},
\begin{displaymath}
 \lambda_{\mathnormal{Q}}(\mathnormal{d}^{\mathnormal{j}}) =
 \begin{cases}\tfrac{1}{2}\log \mathnormal{d},&\mathnormal{j}\text{ even},\\0,&\mathnormal{j}\text{ odd}.
 \end{cases}
\end{displaymath}
This{ }contribution{ }is{ }retained{ }in{ }the{ }remainder{ }and{ }its{ }constant.

\begin{lemma}\label{lem:secondary}
With{ }\begin{math}\alpha_{\mathnormal{q}} = 1/(2\varphi(\mathnormal{q}))\end{math}{ }there{ }is{ }a{ }real{ }constant{ }\begin{math}\kappa_{\mathnormal{q}}\end{math}
such{ }that
\begin{align}
 \mathnormal{R}_{\mathnormal{d},\mathnormal{q}}(\mathnormal{x})&= \mathnormal{F}_{\mathnormal{q}}(\mathnormal{x})-\alpha_{\mathnormal{q}}\log \mathnormal{x}-\kappa_{\mathnormal{q}}\notag\\
 &= -\int_{\mathnormal{x}}^{\infty}
       \frac{\Psi_{\mathnormal{q}}(\mathnormal{t})-\alpha_{\mathnormal{q}}\mathnormal{t}}{\mathnormal{t}^{2}}\,\mathrm{d} \mathnormal{t}
       \ll_{\mathnormal{d},\mathnormal{q},\mathnormal{A}}(\log \mathnormal{x})^{-\mathnormal{A}}\quad(\mathnormal{x}\geq2)
 \label{eq:remainder}
\end{align}
for{ }every{ }fixed{ }\begin{math}\mathnormal{A} > 0\end{math},{ }with{ }the{ }estimate{ }understood{ }in{ }absolute
value.{ }Moreover
\begin{displaymath}
 \kappa_{1} = -\tfrac{1}{2}(1+\ell_{\mathnormal{d}}),\qquad
 \ell_{\mathnormal{d}} = \gamma_{\!\mathnormal{E}}-\frac{\mathnormal{L}'}{\mathnormal{L}}(1,\chi_{\mathnormal{d}}).
\end{displaymath}
\end{lemma}
\begin{proof}
Character{ }orthogonality{ }and{ }the{ }prime{ }number{ }theorem{ }for{ }fixed
progressions \cite{Davenport} give
\begin{math}\Psi_{\mathnormal{q}}(\mathnormal{t}) = \alpha_{\mathnormal{q}}\mathnormal{t}+\mathnormal{O}_{\mathnormal{d},\mathnormal{q},\mathnormal{A}}(\mathnormal{t}(\log \mathnormal{t})^{-\mathnormal{A}-1})\end{math}{ }for{ }\begin{math}\mathnormal{t}\geq2\end{math}.
The{ }only{ }principal{ }character{ }occurs{ }in{ }the{ }untwisted{ }sum.
Partial{ }summation{ }gives{ }\begin{math}\mathnormal{F}_{\mathnormal{q}}(\mathnormal{x}) = \int_{1}^{\mathnormal{x}}\Psi_{\mathnormal{q}}(\mathnormal{t})\mathnormal{t}^{-2}\,\mathrm{d} \mathnormal{t}\end{math}.
Define
\begin{displaymath}
 \kappa_{\mathnormal{q}} = \int_{1}^{\infty}
          \frac{\Psi_{\mathnormal{q}}(\mathnormal{t})-\alpha_{\mathnormal{q}}\mathnormal{t}}{\mathnormal{t}^{2}}\,\mathrm{d} \mathnormal{t}.
\end{displaymath}
This{ }integral{ }converges{ }absolutely.{ }Subtracting{ }the{ }integral
from{ }\begin{math}1\end{math}{ }to{ }\begin{math}\mathnormal{x}\end{math}{ }leaves{ }the{ }tail{ }in{ }\eqref{eq:remainder}.
More{ }explicitly,{ }a{ }bound
\begin{math}|\Psi_{\mathnormal{q}}(\mathnormal{t})-\alpha_{\mathnormal{q}}\mathnormal{t}|\leq \mathnormal{C}_{\mathnormal{d},\mathnormal{q},\mathnormal{A}}\mathnormal{t}(\log \mathnormal{t})^{-\mathnormal{A}-1}\end{math}
for{ }\begin{math}\mathnormal{t}\geq2\end{math}{ }gives
\begin{displaymath}
 |\mathnormal{R}_{\mathnormal{d},\mathnormal{q}}(\mathnormal{x})|\leq \mathnormal{C}_{\mathnormal{d},\mathnormal{q},\mathnormal{A}}
  \int_{\mathnormal{x}}^{\infty}\frac{\,\mathrm{d} \mathnormal{t}}{\mathnormal{t}(\log \mathnormal{t})^{\mathnormal{A}+1}}
   = \frac{\mathnormal{C}_{\mathnormal{d},\mathnormal{q},\mathnormal{A}}}{\mathnormal{A}}(\log \mathnormal{x})^{-\mathnormal{A}}
 \qquad(\mathnormal{x}\geq2).
\end{displaymath}

For{ }\begin{math}\Re \mathnormal{s} > 1\end{math}{ }let
\begin{equation}\label{eq:primeseries}
 \NumberedFormula{\mathnormal{D}_{\mathnormal{q}}(\mathnormal{s}) = \sum_{\mathnormal{r}\geq1}\lambda_{\mathnormal{q}}(\mathnormal{r})\mathnormal{r}^{-\mathnormal{s}}
 = \alpha_{\mathnormal{q}}\sum_{\omega \bmod \mathnormal{q}}\left(
 \frac{\mathnormal{L}'}{\mathnormal{L}}(\mathnormal{s},\omega\chi_{\mathnormal{d}})-\frac{\mathnormal{L}'}{\mathnormal{L}}(\mathnormal{s},\omega)\right).}
\end{equation}
Indeed,{ }for{ }\begin{math}\Re \mathnormal{s} > 1\end{math}{ }the{ }Euler{ }product{ }gives{ }the{ }absolutely
convergent{ }identity
\begin{displaymath}
 -\frac{\mathnormal{L}'}{\mathnormal{L}}(\mathnormal{s},\omega)
 = \sum_{\mathnormal{p}}\sum_{\mathnormal{j}\geq1}\omega(\mathnormal{p})^{\mathnormal{j}}(\log \mathnormal{p})\mathnormal{p}^{-js}
 = \sum_{\mathnormal{r}\geq1}\omega(\mathnormal{r})\Lambda(\mathnormal{r})\mathnormal{r}^{-\mathnormal{s}}.
\end{displaymath}
Multiply{ }the{ }orthogonality{ }identity{ }by
\begin{math}\tfrac{1}{2}\Lambda(\mathnormal{r})(1-\chi_{\mathnormal{d}}(\mathnormal{r}))\mathnormal{r}^{-\mathnormal{s}}\end{math}{ }and{ }sum.{ }Subtracting{ }the
twisted{ }Euler{ }series{ }from{ }the{ }untwisted{ }one{ }proves
\eqref{eq:primeseries},{ }including{ }the{ }powers{ }of{ }\begin{math}\mathnormal{d}\end{math}.
By{ }partial{ }summation
\begin{math}\mathnormal{D}_{\mathnormal{q}}(\mathnormal{s})/\mathnormal{s} = \int_{1}^{\infty}\Psi_{\mathnormal{q}}(\mathnormal{t})\mathnormal{t}^{-\mathnormal{s}-1}\,\mathrm{d} \mathnormal{t}\end{math}.
Subtract{ }\begin{math}\alpha_{\mathnormal{q}}/(\mathnormal{s}-1)\end{math}{ }and{ }let{ }\begin{math}\mathnormal{s}\end{math}{ }tend{ }to{ }one{ }from{ }above.
The{ }limit{ }is{ }\begin{math}\kappa_{\mathnormal{q}}\end{math}{ }by{ }dominated{ }convergence.{ }For{ }\begin{math}\mathnormal{q} = 1\end{math}{ }use
\begin{math}-\zeta'/\zeta(\mathnormal{s}) = (\mathnormal{s}-1)^{-1}-\gamma_{\!\mathnormal{E}}+\mathnormal{O}(\mathnormal{s}-1)\end{math}{ }and{ }expand{ }\begin{math}1/\mathnormal{s}\end{math}.
The{ }extra{ }\begin{math}-1/2\end{math}{ }comes{ }from{ }this{ }division.
\end{proof}

To{ }express{ }the{ }constant{ }in{ }terms{ }of{ }characters,{ }let
\begin{math}\widetilde{\mathnormal{L}}(\mathnormal{s},\omega)\end{math}{ }denote{ }\begin{math}\mathnormal{L}(\mathnormal{s},\omega)\end{math}{ }for{ }a{ }nonprincipal
character{ }and{ }\begin{math}(\mathnormal{s}-1)\mathnormal{L}(\mathnormal{s},\omega)\end{math},{ }continued{ }at{ }one,{ }for{ }a
principal{ }character.{ }Formula{ }\eqref{eq:primeseries} gives
\begin{equation}\label{eq:center}
 \NumberedFormula{\kappa_{\mathnormal{q}} = \frac{1}{2\varphi(\mathnormal{q})}
 \left\{\sum_{\omega \bmod \mathnormal{q}}\left(
 \frac{\widetilde{\mathnormal{L}}'}{\widetilde{\mathnormal{L}}}(1,\omega\chi_{\mathnormal{d}})
 -\frac{\widetilde{\mathnormal{L}}'}{\widetilde{\mathnormal{L}}}(1,\omega)\right)-1\right\}.}
\end{equation}
The{ }expression{ }is{ }real{ }by{ }pairing{ }conjugate{ }characters.
The{ }subtraction{ }of{ }one{ }takes{ }place{ }inside{ }the{ }braces.

\subsection{The prime estimate at square arguments and real interpolation}\label{sec:squareestimate}

For{ }an{ }integer{ }\begin{math}\mathnormal{n}\geq5\end{math}{ }put
\begin{equation}\label{eq:parameters}
 \NumberedFormula{\mathnormal{k}_{\mathnormal{n}} = 4\mathnormal{n}^{2},\qquad
 \varepsilon_{\mathnormal{n}} = \frac{1}{80\mathnormal{n}^{2}},\qquad
 \beta_{\mathnormal{n}} = \frac{1}{2}+\frac{1}{4\mathnormal{n}^{2}}.}
\end{equation}
Let{ }\begin{math}\mathcal{G}_{\mathnormal{n}}\end{math}{ }consist{ }of{ }the{ }primes{ }\begin{math}\mathnormal{d}\equiv839 \pmod{\mathnormal{Q}}\end{math}
such{ }that{ }every{ }character{ }\begin{math}\omega\end{math}{ }modulo{ }\begin{math}\mathnormal{Q}\end{math}{ }satisfies
\begin{equation}\label{eq:goodprime}
 \NumberedFormula{\mathnormal{L}(\mathnormal{s},\omega\chi_{\mathnormal{d}})\neq0
 \qquad(\Re \mathnormal{s} \geq \beta_{\mathnormal{n}},\quad |\Im \mathnormal{s}|\leq \mathnormal{k}_{\mathnormal{n}}).}
\end{equation}
Lemma~\ref{lem:twistbox},{ }applied{ }with{ }\begin{math}\beta = \beta_{\mathnormal{n}}\end{math}{ }and
\begin{math}\mathnormal{T} = \mathnormal{k}_{\mathnormal{n}}\end{math},{ }proves{ }that{ }\begin{math}\mathcal{G}_{\mathnormal{n}}\end{math}{ }is{ }nonempty.

\begin{squareestimate}[proved in Appendix~\ref{app:arithmetic}]
Fix{ }\begin{math}\mathnormal{n}\geq5\end{math}{ }and{ }\begin{math}\mathnormal{d} \in \mathcal{G}_{\mathnormal{n}}\end{math}.{ }There{ }are{ }constants
\begin{math}\mathnormal{C}_{0} = \mathnormal{C}_{0}(\mathnormal{d},\mathnormal{n})\geq1\end{math}{ }and{ }\begin{math}\mathnormal{X}_{0} = \mathnormal{X}_{0}(\mathnormal{d},\mathnormal{n})\geq1\end{math}{ }such{ }that
\begin{equation}\label{eq:squareestimate}
 \NumberedFormula{\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x}) \leq \mathnormal{C}_{0}\mathnormal{x}^{-1/2+1/(16\mathnormal{n}^{2})}
 \qquad(\mathnormal{x} \geq \mathnormal{X}_{0},\quad \mathnormal{x}\text{ an integer square}).}
\end{equation}
\end{squareestimate}

The{ }correspondence{ }of{ }parameters{ }is{ }\begin{math}\mathnormal{k} = \mathnormal{k}_{\mathnormal{n}}\end{math}{ }and
\begin{math}\varepsilon = 1/(20\mathnormal{k}_{\mathnormal{n}}) = \varepsilon_{\mathnormal{n}}\end{math},{ }so{ }\begin{math}5\varepsilon_{\mathnormal{n}} = 1/(16\mathnormal{n}^{2})\end{math}.{ }Since{ }\begin{math}\mathnormal{n}\geq5\end{math},
\begin{math}\mathnormal{k}_{\mathnormal{n}}\geq100 > 13\end{math}{ }and{ }\begin{math}0 < \varepsilon_{\mathnormal{n}} < 1/100\end{math}.
In{ }the{ }arithmetic{ }appendix{ }the{ }symbols{ }\begin{math}\mathnormal{M}\end{math},{ }\begin{math}\mathnormal{S}_{\mathnormal{d},\mathnormal{M}}\end{math}{ }and{ }\begin{math}\mathnormal{c}_{\mathnormal{d},\mathnormal{M}}\end{math}
are{ }respectively{ }\begin{math}\mathnormal{Q}\end{math},{ }\begin{math}\mathnormal{F}_{\mathnormal{Q}}\end{math}{ }and{ }\begin{math}\kappa_{\mathnormal{Q}}\end{math}{ }here.{ }The{ }normalized{ }prime
weights{ }agree{ }with{ }\eqref{eq:primeweights},{ }and{ }the{ }constant
at{ }one{ }agrees{ }with{ }\eqref{eq:center}.{ }In{ }particular,{ }an{ }even{ }power
of{ }\begin{math}\mathnormal{d}\end{math}{ }has{ }multiplier{ }\begin{math}(1-\chi_{\mathnormal{d}}(\mathnormal{r}))/2 = 1/2\end{math};
such{ }terms{ }are{ }included{ }in{ }both{ }sums.

\begin{theorem}[Direct real-argument estimate from integer squares]\label{thm:cited}
Fix{ }\begin{math}\mathnormal{n}\geq5\end{math},{ }\begin{math}\mathnormal{d} \in \mathcal{G}_{\mathnormal{n}}\end{math},{ }and{ }constants{ }\begin{math}\mathnormal{C}_{0},\mathnormal{X}_{0}\end{math}
as{ }above.{ }Put
\begin{displaymath}
 \mathnormal{X}_{*} = \max\left\{\mathnormal{X}_{0},1,
           (2\mathnormal{C}_{0})^{16\mathnormal{n}^{2}/3},
           \left(\frac{2}{\varphi(\mathnormal{Q})}\right)^{4\mathnormal{n}^{2}}\right\}.
\end{displaymath}
Then{ }for{ }every{ }real{ }number{ }\begin{math}\mathnormal{x} \geq \mathnormal{X}_{*}\end{math},
\begin{equation}\label{eq:cited}
 \NumberedFormula{\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x}) \leq \mathnormal{x}^{\beta_{\mathnormal{n}}-1}.}
\end{equation}
Consequently,{ }with{ }\begin{math}\mathnormal{C}'_{\mathnormal{d},\mathnormal{n}} = \max\bigl\{1,\sup_{1\leq\mathnormal{u}\leq\mathnormal{X}_{*}}\mathnormal{u}^{1-\beta_{\mathnormal{n}}}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{u})\bigr\} < \infty\end{math},
\begin{equation}\label{eq:allrealdirect}
 \NumberedFormula{\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x}) \leq \mathnormal{C}'_{\mathnormal{d},\mathnormal{n}}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\qquad(\mathnormal{x}\geq1).}
\end{equation}
\end{theorem}
\begin{proof}
Write{ }\begin{math}\mathnormal{a}_{\mathnormal{n}} = 1/(16\mathnormal{n}^{2})\end{math}{ }and{ }\begin{math}\mathnormal{t}_{\mathnormal{n}} = 1/(4\mathnormal{n}^{2})\end{math},{ }so{ }\begin{math}\beta_{\mathnormal{n}}-1 = -1/2+\mathnormal{t}_{\mathnormal{n}}\end{math},{ }\begin{math}\mathnormal{a}_{\mathnormal{n}} < 1/2\end{math},{ }and{ }\begin{math}\mathnormal{t}_{\mathnormal{n}}-\mathnormal{a}_{\mathnormal{n}} = 3/(16\mathnormal{n}^{2}) > 0\end{math}.

Let{ }\begin{math}\mathnormal{x} \geq \mathnormal{X}_{0}\end{math}{ }be{ }real{ }and{ }put{ }\begin{math}\mathnormal{z} = \lceil\sqrt{\mathnormal{x}}\rceil^{2}\end{math}.
For{ }each{ }fixed{ }\begin{math}\mathnormal{r}\geq1\end{math},{ }the{ }kernel{ }\begin{math}(1/\mathnormal{r}-1/\mathnormal{x})_{+}\end{math}{ }is
nondecreasing{ }in{ }\begin{math}\mathnormal{x}\end{math}.{ }Because{ }every{ }coefficient{ }\begin{math}\lambda_{\mathnormal{Q}}(\mathnormal{r})\end{math}
is{ }nonnegative,{ }\begin{math}\mathnormal{F}_{\mathnormal{Q}}(\mathnormal{x}) \leq \mathnormal{F}_{\mathnormal{Q}}(\mathnormal{z})\end{math}.{ }Subtracting{ }the
centering{ }terms{ }at{ }\begin{math}\mathnormal{x}\end{math}{ }and{ }\begin{math}\mathnormal{z}\end{math}{ }gives
\begin{displaymath}
 \mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x}) \leq \mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{z})+\frac{\log(\mathnormal{z}/\mathnormal{x})}{2\varphi(\mathnormal{Q})}.
\end{displaymath}
Since{ }\begin{math}\mathnormal{z} \geq \mathnormal{x} \geq \mathnormal{X}_{0}\end{math}{ }is{ }an{ }integer{ }square,{ }\eqref{eq:squareestimate}{ }applies{ }at{ }\begin{math}\mathnormal{z}\end{math}.{ }The{ }exponent{ }\begin{math}-1/2+\mathnormal{a}_{\mathnormal{n}}\end{math}{ }is
negative,{ }whence{ }\begin{math}\mathnormal{z}^{-1/2+\mathnormal{a}_{\mathnormal{n}}} \leq \mathnormal{x}^{-1/2+\mathnormal{a}_{\mathnormal{n}}}\end{math}.
Moreover,
\begin{displaymath}
 \log(\mathnormal{z}/\mathnormal{x})
 = 2\log\left(\frac{\lceil\sqrt{\mathnormal{x}}\rceil}{\sqrt{\mathnormal{x}}}\right)
 \leq 2\log(1+\mathnormal{x}^{-1/2})\leq 2\mathnormal{x}^{-1/2}.
\end{displaymath}
Dividing{ }by{ }\begin{math}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\end{math}{ }gives
\begin{displaymath}
 \frac{\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})}{\mathnormal{x}^{\beta_{\mathnormal{n}}-1}}
 \leq \mathnormal{C}_{0}\mathnormal{x}^{-3/(16\mathnormal{n}^{2})}
            +\frac{1}{\varphi(\mathnormal{Q})}\mathnormal{x}^{-1/(4\mathnormal{n}^{2})}.
\end{displaymath}
For{ }\begin{math}\mathnormal{x} \geq \mathnormal{X}_{*}\end{math}{ }each{ }of{ }the{ }two{ }terms{ }on{ }the{ }right{ }is{ }at{ }most{ }\begin{math}1/2\end{math},{ }proving{ }\eqref{eq:cited}.{ }Continuity{ }of{ }\begin{math}\mathnormal{u}\mapsto\mathnormal{u}^{1-\beta_{\mathnormal{n}}}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{u})\end{math}{ }on{ }the{ }compact{ }interval{ }\begin{math}[1,\mathnormal{X}_{*}]\end{math}{ }gives{ }\eqref{eq:allrealdirect}.
\end{proof}

Notice{ }that{ }the{ }same{ }monotonicity{ }comparison{ }at{ }\begin{math}\mathnormal{z}=\lceil\sqrt{\mathnormal{x}}\rceil^{2}\end{math}{ }converts{ }any{ }one-sided{ }square{ }bound{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{m}^{2})\leq\mathnormal{C}_{0}(\mathnormal{m}^{2})^{-1/2+\theta}\end{math}{ }with{ }\begin{math}0<\theta<\sigma-1/2\end{math}{ }into{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{C}'\mathnormal{x}^{\sigma-1}\end{math}{ }for{ }all{ }real{ }\begin{math}\mathnormal{x}\geq1\end{math},{ }without{ }requiring{ }any{ }summation{ }over{ }higher{ }powers.

\subsection{A square-compatible test with no unknown constant}\label{sec:difference}

Evaluating{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\end{math}{ }directly{ }from{ }prime{ }powers{ }involves{ }the{ }centering{ }constant{ }\begin{math}\kappa_{\mathnormal{Q}}\end{math}.{ }We{ }can{ }eliminate{ }\begin{math}\kappa_{\mathnormal{Q}}\end{math}{ }while{ }remaining{ }inside{ }the{ }set{ }of{ }integer{ }squares{ }by{ }comparing{ }\begin{math}\mathnormal{x}\end{math}{ }with{ }\begin{math}4\mathnormal{x}\end{math}.{ }For{ }\begin{math}\mathnormal{x}\geq1\end{math}{ }put
\begin{equation}\label{eq:difference}
 \NumberedFormula{\mathnormal{D}_{\mathnormal{d}}(\mathnormal{x}) = \frac{\log 2}{\varphi(\mathnormal{Q})}+\mathnormal{F}_{\mathnormal{Q}}(\mathnormal{x})-\mathnormal{F}_{\mathnormal{Q}}(4\mathnormal{x})
 = \mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})-\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(4\mathnormal{x}).}
\end{equation}
Whenever{ }\begin{math}\mathnormal{x}=\mathnormal{m}^{2}\end{math}{ }is{ }an{ }integer{ }square,{ }\begin{math}4\mathnormal{x}=(2\mathnormal{m})^{2}\end{math}{ }is{ }also{ }an{ }integer{ }square,{ }and{ }\begin{math}\mathnormal{D}_{\mathnormal{d}}(\mathnormal{m}^{2})\end{math}{ }depends{ }only{ }on{ }the{ }logarithms{ }of{ }prime{ }powers{ }up{ }to{ }\begin{math}4\mathnormal{m}^{2}\end{math}.

\begin{proposition}\label{prop:diff}
Fix{ }\begin{math}\mathnormal{n}\geq5\end{math},{ }a{ }prime{ }\begin{math}\mathnormal{d}\equiv839\pmod{\mathnormal{Q}}\end{math},{ }and{ }\begin{math}0<\theta_{\mathnormal{n}}<1/(4\mathnormal{n}^{2})\end{math}.{ }If{ }there{ }are{ }constants{ }\begin{math}\mathnormal{C}_{0}\geq1\end{math}{ }and{ }\begin{math}\mathnormal{X}_{0}\geq1\end{math}{ }such{ }that
\begin{equation}\label{eq:diffineq}
 \NumberedFormula{\mathnormal{D}_{\mathnormal{d}}(\mathnormal{m}^{2}) \leq \mathnormal{C}_{0}(\mathnormal{m}^{2})^{-1/2+\theta_{\mathnormal{n}}}\qquad(\mathnormal{m}^{2}\geq\mathnormal{X}_{0},\quad \mathnormal{m}\in\mathbb{N}),}
\end{equation}
then{ }there{ }is{ }a{ }constant{ }\begin{math}\mathnormal{C}_{\mathnormal{d},\mathnormal{n}}>0\end{math}{ }such{ }that{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{C}_{\mathnormal{d},\mathnormal{n}}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\end{math}{ }for{ }all{ }real{ }\begin{math}\mathnormal{x}\geq1\end{math}.
\end{proposition}
\begin{proof}
For{ }any{ }real{ }\begin{math}\mathnormal{x}\geq\mathnormal{X}_{0}\end{math}{ }let{ }\begin{math}\mathnormal{m}=\lceil\sqrt{\mathnormal{x}}\rceil\end{math},{ }so{ }\begin{math}(\mathnormal{m}-1)^{2}<\mathnormal{x}\leq\mathnormal{m}^{2}\end{math}{ }and{ }\begin{math}4(\mathnormal{m}-1)^{2}<4\mathnormal{x}\leq(2\mathnormal{m})^{2}\end{math}.{ }Because{ }\begin{math}\mathnormal{F}_{\mathnormal{Q}}\end{math}{ }is{ }nondecreasing,{ }\begin{math}\mathnormal{F}_{\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{F}_{\mathnormal{Q}}(\mathnormal{m}^{2})\end{math}.{ }On{ }the{ }other{ }hand,{ }for{ }any{ }\begin{math}1\leq\mathnormal{u}\leq\mathnormal{v}\end{math},
\begin{displaymath}
 0 \leq \mathnormal{F}_{\mathnormal{Q}}(\mathnormal{v})-\mathnormal{F}_{\mathnormal{Q}}(\mathnormal{u})
 = \int_{\mathnormal{u}}^{\mathnormal{v}}\frac{\Psi_{\mathnormal{Q}}(\mathnormal{t})}{\mathnormal{t}^{2}}\,\mathrm{d}\mathnormal{t}
 \ll_{\mathnormal{d}} \log(\mathnormal{v}/\mathnormal{u}),
\end{displaymath}
since{ }\begin{math}\Psi_{\mathnormal{Q}}(\mathnormal{t})\ll_{\mathnormal{d}}\mathnormal{t}\end{math}.{ }Applying{ }this{ }with{ }\begin{math}\mathnormal{u}=4\mathnormal{x}\end{math}{ }and{ }\begin{math}\mathnormal{v}=4\mathnormal{m}^{2}\end{math}{ }gives{ }\begin{math}\mathnormal{F}_{\mathnormal{Q}}(4\mathnormal{m}^{2})-\mathnormal{F}_{\mathnormal{Q}}(4\mathnormal{x})\ll_{\mathnormal{d}}\log(\mathnormal{m}^{2}/\mathnormal{x})\ll\mathnormal{x}^{-1/2}\end{math}.{ }Hence
\begin{displaymath}
 \mathnormal{D}_{\mathnormal{d}}(\mathnormal{x}) \leq \mathnormal{D}_{\mathnormal{d}}(\mathnormal{m}^{2})+\mathnormal{O}_{\mathnormal{d}}(\mathnormal{x}^{-1/2}) \ll_{\mathnormal{d},\mathnormal{n}} \mathnormal{x}^{\beta_{\mathnormal{n}}-1}
 \qquad(\mathnormal{x}\geq\mathnormal{X}_{0}),
\end{displaymath}
and{ }continuity{ }extends{ }\begin{math}\mathnormal{D}_{\mathnormal{d}}(\mathnormal{x})\leq\mathnormal{C}_{1}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\end{math}{ }to{ }all{ }real{ }\begin{math}\mathnormal{x}\geq1\end{math}.{ }Summing{ }at{ }\begin{math}\mathnormal{x},4\mathnormal{x},\ldots,4^{\mathnormal{K}-1}\mathnormal{x}\end{math}{ }gives
\begin{displaymath}
 \mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})-\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(4^{\mathnormal{K}}\mathnormal{x})
 = \sum_{\mathnormal{k}=0}^{\mathnormal{K}-1}\mathnormal{D}_{\mathnormal{d}}(4^{\mathnormal{k}}\mathnormal{x})
 \leq \mathnormal{C}_{1}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\sum_{\mathnormal{k}=0}^{\mathnormal{K}-1}4^{\mathnormal{k}(\beta_{\mathnormal{n}}-1)}.
\end{displaymath}
Since{ }\begin{math}\beta_{\mathnormal{n}}<1\end{math}{ }and{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(4^{\mathnormal{K}}\mathnormal{x})\to0\end{math}{ }as{ }\begin{math}\mathnormal{K}\to\infty\end{math}{ }by{ }Lemma~\ref{lem:secondary},{ }letting{ }\begin{math}\mathnormal{K}\to\infty\end{math}{ }yields{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{C}_{1}(1-4^{\beta_{\mathnormal{n}}-1})^{-1}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\end{math}.
\end{proof}

\begin{remark}[Harmonic Riesz-two smoothing and monotonicity Tauberian bridge]\label{rem:riesz2}
Integrating \begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{q}}(\mathnormal{u})\end{math} once more against \begin{math}\mathrm{d}\mathnormal{u}/\mathnormal{u}\end{math} introduces the smooth nonnegative Riesz-two kernel \begin{math}\mathnormal{W}_{2}(\mathnormal{u}):=\log(1/\mathnormal{u})-(1-\mathnormal{u})\end{math} on \begin{math}(0,1]\end{math} (\begin{math}\mathnormal{W}_{2}(\mathnormal{u}):=0\end{math} for \begin{math}\mathnormal{u}>1\end{math}), which vanishes to second order at \begin{math}\mathnormal{u}=1\end{math} and has \begin{math}\mathnormal{O}(|\mathnormal{z}|^{-3})\end{math} Mellin transform \begin{math}\int_{0}^{1}\mathnormal{W}_{2}(\mathnormal{u})\mathnormal{u}^{\mathnormal{z}-1}\,\mathrm{d}\mathnormal{u}=1/(\mathnormal{z}^{2}(\mathnormal{z}+1))\end{math} for \begin{math}\Re\mathnormal{z}>0\end{math}. Defining for \begin{math}\mathnormal{x}\geq1\end{math}
\begin{displaymath}
 \mathnormal{H}_{2,\mathnormal{q}}(\mathnormal{x})
 := \int_{1}^{\mathnormal{x}}\mathnormal{R}_{\mathnormal{d},\mathnormal{q}}(\mathnormal{u})\,\frac{\mathrm{d}\mathnormal{u}}{\mathnormal{u}}
 = \sum_{\mathnormal{r}\leq\mathnormal{x}}\frac{\lambda_{\mathnormal{q}}(\mathnormal{r})}{\mathnormal{r}}\,\mathnormal{W}_{2}\!\left(\frac{\mathnormal{r}}{\mathnormal{x}}\right)
   - \tfrac{1}{2}\alpha_{\mathnormal{q}}(\log\mathnormal{x})^{2} - \kappa_{\mathnormal{q}}\log\mathnormal{x},
\end{displaymath}
monotonicity of the uncentered nonnegative sum \begin{math}\mathnormal{F}_{\mathnormal{q}}(\mathnormal{u})=\mathnormal{R}_{\mathnormal{d},\mathnormal{q}}(\mathnormal{u})+\alpha_{\mathnormal{q}}\log\mathnormal{u}+\kappa_{\mathnormal{q}}\end{math} on \begin{math}[\mathnormal{x},\mathnormal{x}e^{\eta}]\end{math} gives, for every \begin{math}\mathnormal{x}\geq1\end{math} and every step \begin{math}\eta>0\end{math}, the exact one-sided Tauberian inequality
\begin{displaymath}
 \mathnormal{R}_{\mathnormal{d},\mathnormal{q}}(\mathnormal{x})
 \leq \frac{\mathnormal{H}_{2,\mathnormal{q}}(\mathnormal{x}e^{\eta})-\mathnormal{H}_{2,\mathnormal{q}}(\mathnormal{x})}{\eta} + \tfrac{1}{2}\alpha_{\mathnormal{q}}\eta.
\end{displaymath}
In particular, any power-saving upper bound on \begin{math}\mathnormal{H}_{2,\mathnormal{Q}}\end{math} transfers elementarily to \begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}\end{math} upon balancing \begin{math}\eta\end{math}, although Theorem~\ref{thm:cited} and Appendix~\ref{app:arithmetic} establish the sharper direct bound on \begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}\end{math} without Tauberian exponent loss.
\end{remark}

\section{Selection of the auxiliary prime}\label{sec:twistbox}

A{ }prime{ }which{ }works{ }for{ }one{ }character{ }might{ }fail{ }for{ }another.
We{ }shall{ }choose{ }it{ }so{ }that{ }none{ }of{ }the{ }twists{ }has{ }a{ }zero{ }in
the{ }prescribed{ }box.{ }The{ }modulus{ }and{ }the{ }height{ }remain{ }fixed
in{ }the{ }proof.{ }We{ }use{ }the{ }classical{ }character{ }identities
in \cite{Davenport}.

\begin{lemma}\label{lem:twistbox}
Fix{ }a{ }positive{ }integer{ }\begin{math}\mathnormal{Q}\end{math}{ }divisible{ }by{ }\begin{math}8\end{math},{ }and{ }a{ }reduced
residue{ }class{ }\begin{math}\mathnormal{u}\end{math}{ }modulo{ }\begin{math}\mathnormal{Q}\end{math}{ }with{ }\begin{math}\mathnormal{u}\equiv7\pmod8\end{math}.{ }Given
\begin{math}1/2 < \beta < 1\end{math}{ }and{ }\begin{math}\mathnormal{T}\geq0\end{math},{ }there{ }exist{ }infinitely{ }many{ }primes
\begin{math}\mathnormal{d} \equiv \mathnormal{u} \pmod{\mathnormal{Q}}\end{math}{ }such{ }that
\begin{displaymath}
 \mathnormal{L}(\mathnormal{s},\omega\chi_{\mathnormal{d}})\neq0
 \qquad (\Re \mathnormal{s} \geq \beta,\ |\Im \mathnormal{s}|\leq \mathnormal{T})
\end{displaymath}
for{ }every{ }Dirichlet{ }character{ }\begin{math}\omega\end{math}{ }modulo{ }\begin{math}\mathnormal{Q}\end{math},{ }where
\begin{math}\chi_{\mathnormal{d}}(\mathnormal{n}) = (\frac{\mathnormal{n}}{\mathnormal{d}})\end{math}.{ }The{ }primes{ }of{ }this{ }residue{ }class
for{ }which{ }simultaneous{ }nonvanishing{ }fails{ }have{ }a{ }convergent
sum{ }of{ }reciprocals.
\end{lemma}
\begin{proof}
Let{ }\begin{math}\mathcal{P}_{\mathnormal{X}}\end{math}{ }consist{ }of{ }the{ }primes{ }in{ }the{ }indicated{ }class
between{ }\begin{math}\mathnormal{X}\end{math}{ }and{ }\begin{math}2\mathnormal{X}\end{math},{ }with{ }the{ }left{ }endpoint{ }excluded.{ }For{ }a
family{ }of{ }numbers{ }\begin{math}\mathnormal{F}_{\mathnormal{d}}\end{math}{ }put
\begin{displaymath}
 \|\mathnormal{F}\|_{\mathnormal{X}} = \left(\frac{1}{\mathnormal{X}}\sum_{\mathnormal{d} \in \mathcal{P}_{\mathnormal{X}}}|\mathnormal{F}_{\mathnormal{d}}|^{2}\right)^{1/2}.
\end{displaymath}
We{ }give{ }the{ }estimates{ }with{ }this{ }normalisation{ }so{ }that{ }we{ }can
enlarge{ }the{ }sum{ }to{ }all{ }odd{ }integers{ }in{ }the{ }interval.

\emph{A{ }quadratic{ }mean.}
For{ }\begin{math}\mathnormal{K}\geq1\end{math},{ }\begin{math}|\mathnormal{a}_{\mathnormal{n}}|\leq1\end{math}{ }independent{ }of{ }\begin{math}\mathnormal{d}\end{math},{ }and{ }\begin{math}\epsilon > 0\end{math},
\begin{equation}\label{eq:jacobimean}
 \NumberedFormula{\left\|\sum_{\mathnormal{K} < \mathnormal{n}\leq2\mathnormal{K}}\mathnormal{a}_{\mathnormal{n}}\chi_{\mathnormal{d}}(\mathnormal{n})\right\|_{\mathnormal{X}}
 \ll_{\epsilon} \mathnormal{K}^{1/2+\epsilon}(1+\mathnormal{K}/\sqrt{\mathnormal{X}}).}
\end{equation}
The{ }estimate{ }also{ }holds{ }with{ }either{ }endpoint{ }included{ }or
excluded.{ }Extend{ }the{ }Legendre{ }symbol{ }to{ }the{ }Jacobi{ }symbol{ }for
all{ }odd{ }denominators.{ }After{ }enlarging{ }the{ }sum{ }of{ }squares{ }and
expanding,{ }the{ }pairs{ }\begin{math}\mathnormal{m},\mathnormal{n}\end{math}{ }with{ }\begin{math}mn\end{math}{ }a{ }square{ }contribute
\begin{math}\mathnormal{O}(\mathnormal{K}\log(2\mathnormal{K}))\end{math}{ }to{ }the{ }normalised{ }square.{ }Indeed{ }we{ }may{ }write
\begin{math}\mathnormal{m} = ar^{2}\end{math},{ }\begin{math}\mathnormal{n} = at^{2}\end{math}{ }with{ }a{ }common{ }squarefree{ }\begin{math}\mathnormal{a}\end{math},{ }and{ }the
number{ }of{ }such{ }pairs{ }is{ }at{ }most{ }\begin{math}\sum_{\mathnormal{a}\leq2\mathnormal{K}}2\mathnormal{K}/\mathnormal{a}\end{math}.

For{ }\begin{math}\mathnormal{l} = mn\end{math}{ }nonsquare{ }the{ }symbol{ }\begin{math}(\frac{\mathnormal{l}}{\mathnormal{d}})\end{math}{ }on{ }odd{ }integers,
extended{ }by{ }zero{ }on{ }even{ }integers,{ }is{ }a{ }nonprincipal{ }character
modulo{ }\begin{math}4\mathnormal{l}\end{math}{ }by{ }quadratic{ }reciprocity.{ }More{ }explicitly,{ }its
primitive{ }quadratic{ }part{ }comes{ }from{ }the{ }squarefree{ }part{ }of{ }\begin{math}\mathnormal{l}\end{math},
which{ }exceeds{ }one,{ }and{ }the{ }extra{ }prime{ }factors{ }impose{ }only
coprimality{ }restrictions.{ }Its{ }sum{ }over{ }an{ }interval{ }is
\begin{math}\mathnormal{O}_{\epsilon}(\mathnormal{l}^{1/2+\epsilon})\end{math}.{ }To{ }recall{ }the{ }proof,{ }a{ }primitive
nonprincipal{ }character{ }\begin{math}\psi\end{math}{ }of{ }conductor{ }\begin{math}\mathnormal{h}\end{math}{ }has{ }finite{ }Fourier
coefficients
\begin{displaymath}
 \sum_{\mathnormal{a} \bmod \mathnormal{h}}\psi(\mathnormal{a})\mathnormal{e}^{2\pi ija/\mathnormal{h}}
    = \overline{\psi(\mathnormal{j})}\,\tau(\psi),\qquad
 |\tau(\psi)| = \sqrt{\mathnormal{h}}.
\end{displaymath}
For{ }a{ }unit{ }\begin{math}\mathnormal{j}\end{math}{ }this{ }is{ }substitution.{ }Otherwise{ }primitivity
provides{ }a{ }unit{ }\begin{math}\mathnormal{v}\equiv1 \bmod \mathnormal{h}/(\mathnormal{h},\mathnormal{j})\end{math}{ }with{ }\begin{math}\psi(\mathnormal{v})\neq1\end{math},
and{ }multiplication{ }by{ }\begin{math}\mathnormal{v}\end{math}{ }proves{ }vanishing.{ }Parseval{ }gives
the{ }stated{ }modulus.{ }Summing{ }the{ }inverse{ }Fourier{ }expansion{ }over
an{ }interval{ }and{ }using{ }the{ }geometric{ }sum{ }bound
\begin{math}\mathnormal{O}(\mathnormal{h}/\min(\mathnormal{j},\mathnormal{h}-\mathnormal{j}))\end{math}{ }for{ }\begin{math}1 \leq \mathnormal{j} < \mathnormal{h}\end{math}{ }gives
\begin{math}\mathnormal{O}(\sqrt{\mathnormal{h}}\log(2\mathnormal{h}))\end{math}.{ }Removing{ }the{ }extra{ }prime{ }factors{ }by
inclusion{ }and{ }exclusion{ }costs{ }at{ }most{ }the{ }divisor{ }count
\begin{math}\tau(4\mathnormal{l})\ll_{\epsilon} \mathnormal{l}^{\epsilon/2}\end{math},{ }with{ }the{ }logarithm
absorbed{ }in{ }the{ }remaining{ }power.{ }The{ }nonsquare{ }pairs{ }therefore
contribute{ }\begin{math}\mathnormal{O}_{\epsilon}(\mathnormal{K}^{3+2\epsilon}/\mathnormal{X})\end{math}.{ }This{ }proves
\eqref{eq:jacobimean}.

\emph{Removal{ }of{ }the{ }short{ }initial{ }sum.}
Let{ }\begin{math}\omega^{*}\end{math}{ }induce{ }\begin{math}\omega\end{math}{ }and{ }have{ }conductor{ }\begin{math}\mathnormal{q} \mid \mathnormal{Q}\end{math}.
The{ }character{ }\begin{math}\psi_{\mathnormal{d}} = \omega^{*}\chi_{\mathnormal{d}}\end{math}{ }is{ }primitive{ }of{ }conductor
\begin{math}\mathnormal{h}_{\mathnormal{d}} = qd\end{math}{ }because{ }the{ }two{ }conductors{ }are{ }coprime.{ }The{ }Euler
factors{ }deleted{ }in{ }passing{ }from{ }\begin{math}\psi_{\mathnormal{d}}\end{math}{ }to{ }\begin{math}\omega\chi_{\mathnormal{d}}\end{math}
have{ }the{ }form{ }\begin{math}1-\psi_{\mathnormal{d}}(\mathnormal{p})\mathnormal{p}^{-\mathnormal{s}}\end{math}.{ }When{ }\begin{math}\psi_{\mathnormal{d}}(\mathnormal{p})\neq0\end{math},
the{ }equation{ }\begin{math}\psi_{\mathnormal{d}}(\mathnormal{p})\mathnormal{p}^{-\mathnormal{s}} = 1\end{math}{ }implies{ }\begin{math}\mathnormal{p}^{-\Re \mathnormal{s}} = 1\end{math},
so{ }their{ }zeros{ }have{ }real{ }part{ }zero.{ }Factors{ }with
\begin{math}\psi_{\mathnormal{d}}(\mathnormal{p}) = 0\end{math}{ }are{ }identically{ }one.{ }It{ }is{ }therefore{ }enough
to{ }work{ }with{ }\begin{math}\psi_{\mathnormal{d}}\end{math}.{ }Choose
\begin{displaymath}
 \eta = (\beta-1/2)/2,\qquad \epsilon = \eta/8,\qquad
 \mathnormal{Y} = \mathnormal{X}^{\eta/8}.
\end{displaymath}
All{ }estimates{ }below{ }are{ }uniform{ }on{ }the{ }enlarged{ }rectangle
\begin{displaymath}
 \mathcal{R} = \{\mathnormal{s} = \sigma+it: 1/2+\eta \leq \sigma \leq 2,\
                                      |\mathnormal{t}|\leq \mathnormal{T}+1\}.
\end{displaymath}
Their{ }constants{ }may{ }depend{ }on{ }the{ }fixed{ }\begin{math}\mathnormal{Q},\beta,\mathnormal{T}\end{math},{ }but
not{ }on{ }\begin{math}\mathnormal{X}\end{math},{ }the{ }prime{ }\begin{math}\mathnormal{d} \in \mathcal{P}_{\mathnormal{X}}\end{math},{ }or
\begin{math}\mathnormal{s} \in \mathcal{R}\end{math}.
Choose{ }a{ }smooth{ }function{ }\begin{math}\mathnormal{V}\end{math}{ }on{ }the{ }positive{ }axis{ }with{ }values
in{ }\begin{math}[0,1]\end{math},{ }equal{ }to{ }one{ }up{ }to{ }\begin{math}1\end{math}{ }and{ }zero{ }from{ }\begin{math}2\end{math}{ }onwards.
Put
\begin{displaymath}
 \mathnormal{B}_{\mathnormal{d}}(\mathnormal{s}) = \sum_{\mathnormal{m} \leq \mathnormal{Y}}\frac{\mu(\mathnormal{m})\psi_{\mathnormal{d}}(\mathnormal{m})}{\mathnormal{m}^{\mathnormal{s}}},
 \qquad
 \mathnormal{U}_{\mathnormal{d}}(\mathnormal{s}) = \sum_{\mathnormal{n}\geq1}\frac{\psi_{\mathnormal{d}}(\mathnormal{n})}{\mathnormal{n}^{\mathnormal{s}}}\mathnormal{V}(\mathnormal{n}/\sqrt{\mathnormal{X}}).
\end{displaymath}
In{ }\begin{math}\mathnormal{B}_{\mathnormal{d}}(\mathnormal{s})\mathnormal{U}_{\mathnormal{d}}(\mathnormal{s})\end{math}{ }the{ }coefficient{ }of{ }\begin{math}\psi_{\mathnormal{d}}(\mathnormal{k})\mathnormal{k}^{-\mathnormal{s}}\end{math}
for{ }\begin{math}\mathnormal{k} \leq \mathnormal{Y}\end{math}{ }is{ }\begin{math}\sum_{\mathnormal{m} \mid \mathnormal{k}}\mu(\mathnormal{m})\end{math},{ }since
\begin{math}\mathnormal{Y} < \sqrt{\mathnormal{X}}\end{math}.{ }Thus
\begin{displaymath}
 \mathnormal{B}_{\mathnormal{d}}(\mathnormal{s})\mathnormal{U}_{\mathnormal{d}}(\mathnormal{s})-1
 = \sum_{\mathnormal{Y} < \mathnormal{k} \leq 2\mathnormal{Y}\sqrt{\mathnormal{X}}}
  \frac{\omega^{*}(\mathnormal{k})\chi_{\mathnormal{d}}(\mathnormal{k})}{\mathnormal{k}^{\mathnormal{s}}}
    \sum_{\substack{\mathnormal{m} \mid \mathnormal{k}\\m \leq \mathnormal{Y}}}\mu(\mathnormal{m})\mathnormal{V}(\mathnormal{k}/(\mathnormal{m}\sqrt{\mathnormal{X}})).
\end{displaymath}
The{ }inner{ }sum{ }is{ }bounded{ }by{ }\begin{math}\tau(\mathnormal{k})\ll_{\epsilon} \mathnormal{k}^{\epsilon}\end{math}.
Using{ }\eqref{eq:jacobimean} on{ }\begin{math}\mathnormal{K} < \mathnormal{k}\leq2\mathnormal{K}\end{math}{ }for
\begin{math}\mathnormal{K} = 2^{\mathnormal{j}}\mathnormal{Y}\end{math},{ }\begin{math}\mathnormal{j}\geq0\end{math},{ }and{ }taking{ }the{ }triangle{ }inequality{ }gives
\begin{displaymath}\begin{aligned}
 \|\mathnormal{B}_{\mathnormal{d}}\mathnormal{U}_{\mathnormal{d}}-1\|_{\mathnormal{X}}
 &\ll \sum_{\mathnormal{K} \leq 2\mathnormal{Y}\sqrt{\mathnormal{X}}}
               \mathnormal{K}^{-3\eta/4}(1+\mathnormal{K}/\sqrt{\mathnormal{X}})\\
 &\ll \mathnormal{Y}^{-3\eta/4}+\mathnormal{X}^{-3\eta/8}\mathnormal{Y} .
\end{aligned}\end{displaymath}
The{ }first{ }geometric{ }sum{ }is{ }bounded{ }at{ }its{ }lower{ }end{ }and{ }the
second{ }at{ }its{ }upper{ }end.{ }Both{ }terms{ }are{ }negative{ }powers{ }of{ }\begin{math}\mathnormal{X}\end{math}.

\emph{The{ }remaining{ }terms.}
Set{ }\begin{math}\mathnormal{W}(\mathnormal{y}) = \mathnormal{V}(\mathnormal{y}/2)-\mathnormal{V}(\mathnormal{y})\end{math},{ }supported{ }in{ }\begin{math}[1,4]\end{math}.{ }For
\begin{math}\mathnormal{N} = 2^{\mathnormal{j}}\sqrt{\mathnormal{X}}\end{math},{ }\begin{math}\mathnormal{j}\geq0\end{math},{ }write
\begin{displaymath}
 \mathnormal{S}_{\mathnormal{N},\mathnormal{d}}(\mathnormal{s}) = \sum_{\mathnormal{n}\geq1}\psi_{\mathnormal{d}}(\mathnormal{n})\mathnormal{n}^{-\mathnormal{s}}\mathnormal{W}(\mathnormal{n}/\mathnormal{N}).
\end{displaymath}
Summing{ }these{ }expressions{ }in{ }\begin{math}\mathnormal{j}\end{math}{ }telescopes{ }to
\begin{math}\mathnormal{L}(\mathnormal{s},\psi_{\mathnormal{d}})-\mathnormal{U}_{\mathnormal{d}}(\mathnormal{s})\end{math}.{ }Indeed{ }the{ }partial{ }sums{ }of{ }the{ }nonprincipal
character{ }are{ }bounded{ }for{ }fixed{ }\begin{math}\mathnormal{d}\end{math},{ }so{ }summation{ }by{ }parts
justifies{ }convergence{ }of{ }the{ }smoothed{ }sums{ }for{ }\begin{math}\sigma > 0\end{math}.
Extend{ }\begin{math}\mathnormal{W}_{\mathnormal{s}}(\mathnormal{y}) = \mathnormal{y}^{-\mathnormal{s}}\mathnormal{W}(\mathnormal{y})\end{math}{ }by{ }zero{ }to{ }\begin{math}\mathnormal{y}\leq0\end{math}{ }and{ }use
\begin{math}\widehat{\mathnormal{W}}_{\mathnormal{s}}(\mathnormal{t}) = \int_{\mathbb{R}} \mathnormal{W}_{\mathnormal{s}}(\mathnormal{y})\mathnormal{e}^{-2\pi ity}\,\mathrm{d} \mathnormal{y}\end{math}.
Poisson{ }summation{ }in{ }the{ }classes{ }modulo{ }\begin{math}\mathnormal{h}_{\mathnormal{d}}\end{math}{ }and{ }the{ }finite
Fourier{ }identity{ }above{ }give
\begin{equation}\label{eq:poissontwist}
 \NumberedFormula{\mathnormal{S}_{\mathnormal{N},\mathnormal{d}}(\mathnormal{s}) = \frac{\tau(\psi_{\mathnormal{d}})\mathnormal{N}^{1-\mathnormal{s}}}{\mathnormal{h}_{\mathnormal{d}}}
 \sum_{\mathnormal{l} \in \mathbb{Z}\setminus\{0\}}\overline{\psi_{\mathnormal{d}}(\mathnormal{l})}
                        \widehat{\mathnormal{W}}_{\mathnormal{s}}(lN/\mathnormal{h}_{\mathnormal{d}}).}
\end{equation}
For{ }\begin{math}\mathnormal{s} \in \mathcal{R}\end{math}{ }both{ }the{ }transform{ }and{ }its{ }derivative
decrease{ }faster{ }than{ }any{ }fixed{ }inverse{ }power,{ }uniformly{ }by
integration{ }by{ }parts{ }on{ }the{ }common{ }compact{ }support.

We{ }spell{ }out{ }the{ }dependence{ }on{ }\begin{math}\mathnormal{d}\end{math}{ }in{ }this{ }last{ }sum.{ }The{ }two
signs{ }of{ }\begin{math}\mathnormal{l}\end{math}{ }can{ }be{ }treated{ }separately{ }since
\begin{math}\psi_{\mathnormal{d}}(-1)\end{math}{ }is{ }fixed.{ }For{ }\begin{math}\mathnormal{K} \leq \mathnormal{l} < 2\mathnormal{K}\end{math},{ }\begin{math}\mathnormal{K} = 2^{\mathnormal{i}}\end{math},{ }\begin{math}\mathnormal{i}\geq0\end{math},
the{ }functions
\begin{displaymath}
 \mathnormal{a}_{\mathnormal{l}}(\mathnormal{b}) = \overline{\omega^{*}(\mathnormal{l})}\widehat{\mathnormal{W}}_{\mathnormal{s}}(\pm lN/(qXb)),
 \qquad 1 \leq \mathnormal{b}\leq2,
\end{displaymath}
and{ }their{ }first{ }derivatives{ }in{ }\begin{math}\mathnormal{b}\end{math}{ }are
\begin{math}\mathnormal{O}((1+KN/\mathnormal{X})^{-3})\end{math},{ }with{ }\begin{math}\mathnormal{q}\end{math}{ }fixed.{ }Insert
\begin{displaymath}
 \mathnormal{a}_{\mathnormal{l}}(\mathnormal{d}/\mathnormal{X}) = \mathnormal{a}_{\mathnormal{l}}(1)+\int_{1}^{2}\mathbf1_{\{\mathnormal{b} \leq \mathnormal{d}/\mathnormal{X}\}}\mathnormal{a}'_{\mathnormal{l}}(\mathnormal{b})\,\mathrm{d} \mathnormal{b} .
\end{displaymath}
The{ }indicator{ }is{ }independent{ }of{ }\begin{math}\mathnormal{l}\end{math}{ }and{ }can{ }only{ }decrease{ }the
norm{ }after{ }summation{ }over{ }\begin{math}\mathnormal{l}\end{math}.{ }The{ }triangle{ }inequality{ }and
\eqref{eq:jacobimean} apply{ }to{ }the{ }value{ }at{ }one{ }and{ }to{ }the
integrand{ }for{ }every{ }fixed{ }\begin{math}\mathnormal{b}\end{math}.{ }Taking{ }absolute{ }values{ }of{ }the
common{ }prefactor{ }in{ }\eqref{eq:poissontwist} therefore{ }yields
\begin{displaymath}
 \|\mathnormal{S}_{\mathnormal{N},\mathnormal{d}}(\mathnormal{s})\|_{\mathnormal{X}} \ll
 \frac{\mathnormal{N}^{1-\sigma}}{\sqrt{\mathnormal{X}}}
 \sum_{\mathnormal{K} = 1,2,4,\ldots}
 \mathnormal{K}^{1/2+\epsilon}(1+\mathnormal{K}/\sqrt{\mathnormal{X}})(1+KN/\mathnormal{X})^{-3}.
\end{displaymath}
Write{ }\begin{math}\mathnormal{Z} = \mathnormal{X}/\mathnormal{N} \leq \sqrt{\mathnormal{X}}\end{math}.{ }The{ }sum{ }is{ }\begin{math}\mathnormal{O}(\mathnormal{Z}^{1/2+\epsilon})\end{math}.
For{ }\begin{math}\mathnormal{Z}\geq1\end{math}{ }split{ }at{ }\begin{math}\mathnormal{K} = \mathnormal{Z}\end{math}{ }and{ }use{ }\begin{math}1+\mathnormal{K}/\sqrt{\mathnormal{X}}\leq1+\mathnormal{K}/\mathnormal{Z}\end{math}.
For{ }\begin{math}\mathnormal{Z} < 1\end{math}{ }the{ }whole{ }sum{ }is{ }\begin{math}\mathnormal{O}(\mathnormal{Z}^{3})\end{math}.{ }It{ }follows{ }that
\begin{displaymath}
 \|\mathnormal{S}_{\mathnormal{N},\mathnormal{d}}(\mathnormal{s})\|_{\mathnormal{X}} \ll \mathnormal{N}^{1/2-\sigma}(\mathnormal{X}/\mathnormal{N})^{\epsilon}
                         \leq \mathnormal{N}^{-\eta+\epsilon}.
\end{displaymath}
Since{ }\begin{math}|\mathnormal{B}_{\mathnormal{d}}(\mathnormal{s})|\leq \mathnormal{Y}\end{math},{ }summation{ }over{ }the{ }indicated{ }\begin{math}\mathnormal{N}\end{math}{ }gives
\begin{displaymath}
 \|\mathnormal{B}_{\mathnormal{d}}(\mathnormal{s})(\mathnormal{L}(\mathnormal{s},\psi_{\mathnormal{d}})-\mathnormal{U}_{\mathnormal{d}}(\mathnormal{s}))\|_{\mathnormal{X}}
                 \ll \mathnormal{Y} \mathnormal{X}^{-7\eta/16} = \mathnormal{X}^{-5\eta/16}.
\end{displaymath}
The{ }three{ }powers{ }obtained{ }above{ }are
\begin{displaymath}
 \mathnormal{Y}^{-3\eta/4} = \mathnormal{X}^{-3\eta^{2}/32},\qquad
 \mathnormal{X}^{-3\eta/8}\mathnormal{Y} = \mathnormal{X}^{-\eta/4},\qquad
 YX^{-7\eta/16} = \mathnormal{X}^{-5\eta/16}.
\end{displaymath}
Since{ }\begin{math}0 < \eta < 1/4\end{math},{ }each{ }is{ }at{ }most{ }\begin{math}\mathnormal{X}^{-\delta}\end{math}{ }for
\begin{math}\mathnormal{X}\geq1\end{math}{ }with{ }\begin{math}\delta = \eta^{2}/16\end{math}.{ }The{ }triangle{ }inequality
therefore{ }gives
\begin{displaymath}
 \|1-\mathnormal{B}_{\mathnormal{d}}(\mathnormal{s})\mathnormal{L}(\mathnormal{s},\psi_{\mathnormal{d}})\|_{\mathnormal{X}} \ll \mathnormal{X}^{-\delta}
 \qquad(\mathnormal{s} \in \mathcal{R}).
\end{displaymath}

\emph{Choice{ }of{ }the{ }prime.}
If{ }\begin{math}\mathnormal{L}(\mathnormal{s},\psi_{\mathnormal{d}})\end{math}{ }has{ }a{ }zero{ }in{ }the{ }original{ }closed{ }rectangle
\begin{math}\beta \leq \sigma\leq1\end{math},{ }\begin{math}|\mathnormal{t}|\leq \mathnormal{T}\end{math},{ }the{ }function
\begin{math}1-\mathnormal{B}_{\mathnormal{d}} \mathnormal{L}(\cdot,\psi_{\mathnormal{d}})\end{math}{ }takes{ }value{ }one{ }there.{ }The{ }disc{ }of
radius{ }\begin{math}\eta/2\end{math}{ }about{ }this{ }point{ }lies{ }inside{ }\begin{math}\mathcal{R}\end{math}.
By{ }the{ }mean{ }value{ }inequality{ }the{ }integral{ }of{ }the{ }squared
modulus{ }over{ }\begin{math}\mathcal{R}\end{math}{ }is{ }at{ }least{ }\begin{math}\pi\eta^{2}/4\end{math}.{ }Integrating
our{ }uniform{ }estimate{ }and{ }summing{ }over{ }\begin{math}\mathnormal{d}\end{math}{ }shows{ }that{ }at{ }most
\begin{math}\mathnormal{O}(\mathnormal{X}^{1-2\delta})\end{math}{ }primes{ }in{ }\begin{math}\mathcal{P}_{\mathnormal{X}}\end{math}{ }are{ }exceptional.
The{ }same{ }bound{ }holds{ }for{ }the{ }union{ }over{ }the{ }finitely{ }many
characters{ }modulo{ }\begin{math}\mathnormal{Q}\end{math}.{ }In{ }particular,{ }writing{ }\begin{math}\mathcal{E}\end{math}
for{ }the{ }exceptional{ }primes,{ }summation{ }over{ }\begin{math}\mathnormal{X} = 2^{\mathnormal{j}}\end{math}{ }gives
\begin{equation}\label{eq:thintwist}
  \NumberedFormula{\sum_{\mathnormal{d} \in \mathcal{E}}\mathnormal{d}^{-1+\theta} < \infty
      \qquad(0 \leq \theta < 2\delta).}
\end{equation}
Indeed{ }the{ }contribution{ }of{ }one{ }such{ }interval{ }is
\begin{math}\mathnormal{O}(2^{-\mathnormal{j}(2\delta-\theta)})\end{math}.{ }Taking{ }\begin{math}\theta = 0\end{math}{ }and{ }using
Dirichlet's{ }theorem{ }in{ }the{ }class{ }\begin{math}\mathnormal{u}\end{math}{ }leaves{ }infinitely{ }many
primes.{ }For{ }\begin{math}\sigma > 1\end{math}{ }the{ }Euler{ }product{ }gives{ }nonvanishing.
\end{proof}

Appendix~\ref{app:sieve} gives{ }another{ }proof{ }of{ }the{ }lemma
by{ }the{ }quadratic{ }large{ }sieve.

\section{The Mellin transform and the sign of the residues}\label{sec:mellin}

Landau's argument \cite{Landau} turns a one-sided bound
into{ }a{ }restriction{ }on{ }the{ }singularities{ }of{ }a{ }transform.
Integral formulations appear in \cite[Section~15.1, Lemma~15.1]{MV}
and \cite[Section~2.4, Proposition~1]{Suzuki}. We give the
proof{ }for{ }measures,{ }then{ }determine{ }the{ }signs{ }of{ }the{ }residues
that{ }can{ }arise{ }from{ }the{ }prime{ }sum.

\subsection{A sign lemma for Laplace transforms}

\begin{lemma}[Landau's principle]\label{lem:landau}
Let{ }\begin{math}\nu\end{math}{ }be{ }a{ }nonnegative{ }locally{ }finite{ }measure{ }on{ }\begin{math}[0,\infty)\end{math}
whose{ }Laplace{ }transform{ }\begin{math}\mathnormal{L}(\mathnormal{s}) = \int \mathnormal{e}^{-st}\,\mathrm{d}\nu(\mathnormal{t})\end{math}{ }has{ }finite
abscissa{ }of{ }convergence{ }\begin{math}\alpha\end{math}.{ }Then{ }\begin{math}\mathnormal{L}\end{math}{ }has{ }a{ }singularity{ }at
the{ }real{ }point{ }\begin{math}\alpha\end{math}.
\end{lemma}
\begin{proof}
Suppose{ }it{ }extends{ }holomorphically{ }to{ }\begin{math}|\mathnormal{s}-\alpha| < \mathnormal{r}\end{math}.{ }Put
\begin{math}\mathnormal{s}_{1} = \alpha+\mathnormal{r}/4\end{math}.{ }The{ }Taylor{ }series{ }at{ }\begin{math}\mathnormal{s}_{1}\end{math}{ }then{ }converges{ }at
\begin{math}\mathnormal{s}_{2} = \mathnormal{s}_{1}-\mathnormal{r}/2\end{math}.{ }Its{ }\begin{math}\mathnormal{j}\end{math}th{ }term{ }there{ }is
\begin{displaymath}
 \frac{(\mathnormal{r}/2)^{\mathnormal{j}}}{\mathnormal{j}!}\int_{0}^{\infty} \mathnormal{t}^{\mathnormal{j}} \mathnormal{e}^{-\mathnormal{s}_{1}\mathnormal{t}}\,\mathrm{d}\nu(\mathnormal{t}).
\end{displaymath}
Differentiation{ }under{ }the{ }integral{ }follows{ }by{ }keeping{ }an{ }exponential
margin{ }on{ }the{ }right{ }of{ }\begin{math}\alpha\end{math}.{ }Summing{ }the{ }nonnegative{ }terms{ }by
monotone{ }convergence{ }gives{ }\begin{math}\int \mathnormal{e}^{-\mathnormal{s}_{2}\mathnormal{t}}\,\mathrm{d}\nu(\mathnormal{t}) < \infty\end{math}.
This{ }contradicts{ }\begin{math}\mathnormal{s}_{2} < \alpha\end{math}.
\end{proof}

\subsection{The poles of the Mellin transform}

For{ }\begin{math}\Re \mathnormal{s} > 1\end{math}{ }introduce
\begin{displaymath}
 \mathcal{M}_{\mathnormal{d}}(\mathnormal{s}) = \int_{1}^{\infty} \mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\mathnormal{x}^{-\mathnormal{s}}\,\mathrm{d} \mathnormal{x}.
\end{displaymath}
The{ }convention{ }\begin{math}\mathnormal{x}^{-\mathnormal{s}}\end{math}{ }places{ }a{ }zero{ }of{ }an{ }\begin{math}\mathnormal{L}\end{math}-function{ }at{ }its{ }own
abscissa.{ }By{ }\eqref{eq:primeseries},
\begin{equation}\label{eq:mellinprime}
 \NumberedFormula{\mathcal{M}_{\mathnormal{d}}(\mathnormal{s}) =
 \frac{\mathnormal{D}_{\mathnormal{Q}}(\mathnormal{s})}{\mathnormal{s}(\mathnormal{s}-1)}-\frac{\alpha_{\mathnormal{Q}}}{(\mathnormal{s}-1)^{2}}
                       -\frac{\kappa_{\mathnormal{Q}}}{\mathnormal{s}-1}.}
\end{equation}
For{ }\begin{math}\Re \mathnormal{s} > 1\end{math},{ }absolute{ }convergence{ }permits{ }summation{ }under
the{ }integral.{ }For{ }each{ }\begin{math}\nu\geq1\end{math},
\begin{displaymath}\begin{aligned}
 \int_{\nu}^{\infty}\left(\frac1\nu-\frac{1}{\mathnormal{x}}\right)\mathnormal{x}^{-\mathnormal{s}}\,\mathrm{d} \mathnormal{x}
 &= \frac1\nu\frac{\nu^{1-\mathnormal{s}}}{\mathnormal{s}-1}-\frac{\nu^{-\mathnormal{s}}}{\mathnormal{s}}\\
 &= \nu^{-\mathnormal{s}}\left(\frac{1}{\mathnormal{s}-1}-\frac{1}{\mathnormal{s}}\right)
  = \frac{\nu^{-\mathnormal{s}}}{\mathnormal{s}(\mathnormal{s}-1)}.
\end{aligned}\end{displaymath}
Moreover
\begin{displaymath}
 \int_{1}^{\infty} \mathnormal{x}^{-\mathnormal{s}}\,\mathrm{d} \mathnormal{x} = \frac{1}{\mathnormal{s}-1},\qquad
 \int_{1}^{\infty} (\log \mathnormal{x})\mathnormal{x}^{-\mathnormal{s}}\,\mathrm{d} \mathnormal{x} = \frac{1}{(\mathnormal{s}-1)^{2}}.
\end{displaymath}
These{ }three{ }identities{ }give{ }\eqref{eq:mellinprime}.

The{ }cancellation{ }at{ }one{ }can{ }be{ }checked{ }term{ }by{ }term.
Write{ }\begin{math}\mathnormal{u} = \mathnormal{s}-1\end{math}{ }and
\begin{math}\mathnormal{D}_{\mathnormal{Q}}(1+\mathnormal{u}) = \alpha_{\mathnormal{Q}}/\mathnormal{u}+\mathnormal{b}_{0}+\mathnormal{O}(\mathnormal{u})\end{math}.{ }Lemma~\ref{lem:secondary}
gives{ }\begin{math}\kappa_{\mathnormal{Q}} = \mathnormal{b}_{0}-\alpha_{\mathnormal{Q}}\end{math}.{ }Hence
\begin{displaymath}
 \frac{\mathnormal{D}_{\mathnormal{Q}}(1+\mathnormal{u})}{(1+\mathnormal{u})\mathnormal{u}}
 = \frac{\alpha_{\mathnormal{Q}}}{\mathnormal{u}^{2}}
       +\frac{\mathnormal{b}_{0}-\alpha_{\mathnormal{Q}}}{\mathnormal{u}}+\mathnormal{O}(1).
\end{displaymath}
Subtracting{ }\begin{math}\alpha_{\mathnormal{Q}}/\mathnormal{u}^{2}+\kappa_{\mathnormal{Q}}/\mathnormal{u}\end{math}{ }removes{ }both{ }singular
terms.{ }The{ }function{ }\begin{math}\mathcal{M}_{\mathnormal{d}}\end{math}{ }is{ }therefore{ }holomorphic
at{ }one.
The{ }meromorphic{ }continuation{ }of{ }the{ }Dirichlet{ }functions{ }therefore
continues{ }\begin{math}\mathcal{M}_{\mathnormal{d}}\end{math}{ }to{ }\begin{math}\Re \mathnormal{s} > 0\end{math}.{ }The{ }only{ }possible{ }poles
in{ }this{ }half-plane{ }are{ }simple,{ }with{ }residue{ }at{ }\begin{math}0 < \Re\rho < 1\end{math}
given{ }by
\begin{equation}\label{eq:mellinresidue}
 \NumberedFormula{\frac{\alpha_{\mathnormal{Q}}}{\rho(1-\rho)}
 \sum_{\omega \bmod \mathnormal{Q}}
 \bigl(\operatorname{ord}_{\rho}\mathnormal{L}(\mathnormal{s},\omega)
       -\operatorname{ord}_{\rho}\mathnormal{L}(\mathnormal{s},\omega\chi_{\mathnormal{d}})\bigr).}
\end{equation}
To{ }verify{ }the{ }sign{ }directly,{ }write{ }locally
\begin{math}\mathnormal{L}(\mathnormal{s},\omega) = (\mathnormal{s}-\rho)^{\mathnormal{r}} \mathnormal{h}(\mathnormal{s})\end{math}{ }with{ }\begin{math}\mathnormal{h}(\rho)\neq0\end{math}.
Then{ }\begin{math}\mathnormal{L}'/\mathnormal{L} = \mathnormal{r}/(\mathnormal{s}-\rho)+\mathnormal{h}'/\mathnormal{h}\end{math}.{ }Thus{ }\begin{math}\mathnormal{D}_{\mathnormal{Q}}\end{math}{ }has{ }residue
\begin{math}\alpha_{\mathnormal{Q}}\sum_{\omega}(\mathnormal{r}_{\omega\chi_{\mathnormal{d}}}-\mathnormal{r}_{\omega})\end{math}{ }at{ }\begin{math}\rho\end{math}.
Division{ }by{ }\begin{math}\rho(\rho-1)\end{math}{ }gives{ }\eqref{eq:mellinresidue}.
We{ }use{ }zero{ }for{ }the{ }order{ }at{ }a{ }nonzero{ }regular{ }value.{ }On
\begin{math}\Re \mathnormal{s} = 1\end{math}{ }we{ }use{ }the{ }classical{ }nonvanishing{ }theorem
\cite{Davenport}. The order of the two terms in
\eqref{eq:mellinresidue} is{ }important.{ }The{ }denominator{ }\begin{math}\mathnormal{s}(\mathnormal{s}-1)\end{math}{ }in
\eqref{eq:mellinprime} has{ }changed{ }sign{ }in{ }writing{ }\begin{math}\rho(1-\rho)\end{math}.

\begin{lemma}\label{lem:singleLandau}
Suppose{ }\begin{math}1/2 < \beta < 1\end{math}{ }and{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x}) \leq \mathnormal{C} \mathnormal{x}^{\beta-1}\end{math}
for{ }all{ }large{ }\begin{math}\mathnormal{x}\end{math}.{ }If{ }every{ }real{ }pole{ }of{ }\begin{math}\mathcal{M}_{\mathnormal{d}}\end{math}{ }in
\begin{math}(\beta,1)\end{math}{ }has{ }nonnegative{ }residue,{ }\begin{math}\mathcal{M}_{\mathnormal{d}}\end{math}{ }is
holomorphic{ }in{ }\begin{math}\Re \mathnormal{s} > \beta\end{math}.
\end{lemma}
\begin{proof}
By{ }continuity{ }we{ }may{ }increase{ }\begin{math}\mathnormal{C}\end{math}{ }to{ }a{ }positive{ }constant
for{ }which{ }the{ }bound{ }holds{ }on{ }\begin{math}[1,\infty)\end{math}.{ }For{ }\begin{math}\mathnormal{t}\geq0\end{math}{ }put
\begin{math}\mathnormal{h}(\mathnormal{t}) = Ce^{\beta \mathnormal{t}}-\mathnormal{e}^{\mathnormal{t}}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{e}^{\mathnormal{t}})\end{math}.{ }This{ }function{ }is
nonnegative.{ }Substitution{ }of{ }\begin{math}\mathnormal{x} = \mathnormal{e}^{\mathnormal{t}}\end{math}{ }gives
\begin{displaymath}
 \mathnormal{P}(\mathnormal{s}) = \int_{0}^{\infty} \mathnormal{h}(\mathnormal{t})\mathnormal{e}^{-st}\,\mathrm{d} \mathnormal{t}
     = \frac{\mathnormal{C}}{\mathnormal{s}-\beta}-\mathcal{M}_{\mathnormal{d}}(\mathnormal{s})
     \qquad(\Re \mathnormal{s} > 1).
\end{displaymath}
If{ }the{ }abscissa{ }of{ }convergence{ }\begin{math}\alpha\end{math}{ }exceeds{ }\begin{math}\beta\end{math},{ }then
\begin{math}\alpha\leq1\end{math},{ }and{ }Lemma~\ref{lem:landau} gives{ }a{ }singularity{ }at
\begin{math}\alpha\end{math}.{ }Regularity{ }at{ }\begin{math}1\end{math}{ }leaves{ }only{ }\begin{math}\beta < \alpha < 1\end{math}.{ }The
singularity{ }must{ }then{ }be{ }a{ }simple{ }pole,{ }with{ }residue{ }satisfying
\begin{displaymath}
 0 \leq \lim_{\sigma\downarrow\alpha}
       (\sigma-\alpha)\mathnormal{P}(\sigma)
    = -\operatorname{Res}_{\mathnormal{s} = \alpha}\mathcal{M}_{\mathnormal{d}}(\mathnormal{s})\leq0.
\end{displaymath}
The{ }first{ }inequality{ }follows{ }from{ }\begin{math}\mathnormal{h}\geq0\end{math}{ }and{ }the{ }last
from{ }the{ }hypothesis.{ }A{ }simple{ }pole{ }cannot{ }have{ }zero{ }residue.
Thus{ }the{ }integral{ }converges{ }throughout{ }\begin{math}\Re \mathnormal{s} > \beta\end{math},{ }where
\begin{math}\mathnormal{P}\end{math}{ }and{ }hence{ }\begin{math}\mathcal{M}_{\mathnormal{d}}\end{math}{ }are{ }holomorphic.
\end{proof}

\section{A zero-free box for each minimum}\label{sec:minimumproof}

\begin{theorem}\label{thm:quantitative}
Fix{ }an{ }integer{ }\begin{math}\mathnormal{n}\geq5\end{math}.{ }Suppose{ }there{ }is{ }a{ }prime
\begin{math}\mathnormal{d} \equiv \mathnormal{a}_{0} \pmod{\mathnormal{Q}}\end{math}{ }and{ }a{ }constant{ }\begin{math}\mathnormal{C}_{\mathnormal{d},\mathnormal{n}}>0\end{math}{ }such{ }that{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{C}_{\mathnormal{d},\mathnormal{n}}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\end{math}{ }for{ }all{ }real{ }\begin{math}\mathnormal{x}\geq1\end{math}{ }and
\begin{equation}\label{eq:singleprimebox}
 \NumberedFormula{\mathnormal{L}(\mathnormal{s},\omega\chi_{\mathnormal{d}})\neq0
 \qquad(\Re \mathnormal{s} \geq \beta_{\mathnormal{n}},\quad |\Im \mathnormal{s}|\leq \mathnormal{n}+2)}
\end{equation}
for{ }every{ }character{ }\begin{math}\omega\end{math}{ }modulo{ }\begin{math}\mathnormal{Q}\end{math}.
With{ }\begin{math}\mathnormal{B}_{\mathnormal{n}} = (\mathnormal{n}+4)(2\mathnormal{n}+7)\end{math}{ }we{ }have
\begin{equation}\label{eq:firstfloor}
             \NumberedFormula{\mathnormal{A}_{\mathnormal{n}} \geq \frac{\mathnormal{B}_{\mathnormal{n}}}{4}(2\mathnormal{B}_{\mathnormal{n}})^{-3\mathnormal{n}}\mathnormal{e}^{-\pi \mathnormal{n}/2}.}
\end{equation}
The{ }same{ }conclusion{ }follows{ }if{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{C}_{\mathnormal{d},\mathnormal{n}}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\end{math}{ }(\begin{math}\mathnormal{x}\geq1\end{math}){ }holds{ }for{ }a{ }set{ }of{ }primes{ }in{ }the{ }class{ }\begin{math}\mathnormal{a}_{0}\end{math}{ }with{ }divergent{ }reciprocal{ }sum.
\end{theorem}

We{ }keep{ }\begin{math}\mathnormal{n}\end{math}{ }fixed{ }until{ }the{ }last{ }step.{ }The{ }prime{ }\begin{math}\mathnormal{d}\end{math}{ }will
be{ }chosen{ }for{ }this{ }value{ }of{ }\begin{math}\mathnormal{n}\end{math}{ }alone.{ }In{ }\eqref{eq:mellinresidue}
the{ }twisted{ }orders{ }enter{ }with{ }the{ }opposite{ }sign{ }to{ }the{ }untwisted
orders.{ }Removing{ }the{ }twisted{ }zeros{ }in{ }the{ }box{ }therefore{ }prevents
cancellation{ }there.{ }On{ }the{ }real{ }interval{ }in{ }question{ }it{ }also
leaves{ }the{ }sign{ }required{ }by{ }Lemma~\ref{lem:landau}.

\subsection{Exclusion of poles}

\begin{lemma}\label{lem:box}
Under{ }the{ }hypotheses{ }of{ }Theorem~\ref{thm:quantitative}
put{ }\begin{math}\mathnormal{F}_{0}(\mathnormal{z}) = (\mathnormal{z}-1)\zeta(\mathnormal{z})\end{math},{ }with{ }\begin{math}\mathnormal{F}_{0}(1) = 1\end{math}.{ }Then
\begin{displaymath}
 \mathnormal{F}_{0}(\mathnormal{z})\neq0\qquad
  \left(\Re \mathnormal{z} > \beta_{\mathnormal{n}},\quad |\Im \mathnormal{z}|\leq \mathnormal{n}+2\right).
\end{displaymath}
\end{lemma}
\begin{proof}
In{ }the{ }first{ }case{ }use{ }the{ }prime{ }\begin{math}\mathnormal{d}\end{math}{ }in{ }the{ }statement{ }of
Theorem~\ref{thm:quantitative}.{ }In{ }the{ }second{ }case{ }apply
Lemma~\ref{lem:twistbox} with{ }\begin{math}\mathnormal{Q} = 1680\end{math},{ }\begin{math}\mathnormal{u} = 839\end{math},
\begin{math}\beta = \beta_{\mathnormal{n}}\end{math}{ }and{ }\begin{math}\mathnormal{T} = \mathnormal{n}+2\end{math}.{ }The{ }exceptional{ }primes{ }have
convergent{ }reciprocal{ }sum,{ }so{ }one{ }can{ }choose{ }\begin{math}\mathnormal{d}\end{math}{ }in{ }the{ }given
family{ }outside{ }this{ }set.{ }In{ }either{ }case{ }the{ }same{ }prime{ }satisfies
both{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{C}_{\mathnormal{d},\mathnormal{n}}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}\end{math}{ }on{ }\begin{math}[1,\infty)\end{math}{ }and{ }\eqref{eq:singleprimebox}.

At{ }any{ }real{ }point{ }in{ }\begin{math}(\beta_{\mathnormal{n}},1)\end{math}{ }all{ }twisted{ }orders{ }in
\eqref{eq:mellinresidue} vanish.{ }Every{ }untwisted{ }order{ }is
nonnegative{ }and{ }the{ }denominator{ }is{ }positive.{ }Applying
Lemma~\ref{lem:singleLandau}{ }directly{ }to{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}\end{math}{ }therefore
excludes{ }every{ }pole{ }of{ }\begin{math}\mathcal{M}_{\mathnormal{d}}\end{math}{ }in{ }\begin{math}\Re \mathnormal{z} > \beta_{\mathnormal{n}}\end{math}.

Suppose{ }that{ }\begin{math}\beta_{\mathnormal{n}} < \Re\rho < 1\end{math},{ }\begin{math}|\Im\rho|\leq \mathnormal{n}+2\end{math}{ }and
\begin{math}\zeta(\rho) = 0\end{math}.{ }For{ }the{ }principal{ }character{ }\begin{math}\omega_{0}\end{math}
modulo{ }\begin{math}\mathnormal{Q}\end{math},
\begin{displaymath}
 \mathnormal{L}(\mathnormal{z},\omega_{0}) = \zeta(\mathnormal{z})\prod_{\mathnormal{p} \mid \mathnormal{Q}}(1-\mathnormal{p}^{-\mathnormal{z}}).
\end{displaymath}
Each{ }omitted{ }Euler{ }factor{ }is{ }nonzero{ }in{ }\begin{math}\Re \mathnormal{z} > 0\end{math}.{ }At{ }\begin{math}\rho\end{math}{ }the
principal{ }character{ }therefore{ }contributes{ }a{ }positive{ }order{ }to{ }the
untwisted{ }sum.{ }All{ }other{ }untwisted{ }orders{ }are{ }nonnegative,{ }and{ }the
twisted{ }orders{ }vanish.{ }The{ }nonzero{ }residue{ }in{ }\eqref{eq:mellinresidue}
contradicts{ }the{ }absence{ }of{ }poles{ }just{ }proved.
For{ }\begin{math}\Re \mathnormal{z}\geq1\end{math}{ }the{ }usual{ }nonvanishing{ }theorem{ }and{ }the
value{ }of{ }\begin{math}\mathnormal{F}_{0}\end{math}{ }at{ }one{ }complete{ }the{ }proof.
\end{proof}

\subsection{A harmonic estimate}

\begin{proof}[Proof of Theorem~\ref{thm:quantitative}]
By{ }the{ }functional{ }equation{ }it{ }suffices{ }to{ }work{ }in{ }the{ }right
rectangle.{ }Take{ }\begin{math}\mathnormal{s} = \sigma+it\end{math}{ }there{ }and{ }put
\begin{displaymath}
 \mathnormal{w} = 2+it,\qquad \mathnormal{R} = \frac{3}{2}-\frac{1}{4\mathnormal{n}^{2}},\qquad
 \mathnormal{r} = \frac{3}{2}-\frac{1}{\mathnormal{n}}.
\end{displaymath}
Then{ }\begin{math}|\mathnormal{s}-\mathnormal{w}|\leq \mathnormal{r} < \mathnormal{R}\end{math}.{ }The{ }open{ }disc{ }\begin{math}|\mathnormal{z}-\mathnormal{w}| < \mathnormal{R}\end{math}{ }lies{ }to{ }the
right{ }of{ }\begin{math}\beta_{\mathnormal{n}}\end{math}{ }and{ }inside{ }\begin{math}|\Im \mathnormal{z}| < \mathnormal{n}+2\end{math}.{ }In{ }particular
Lemma~\ref{lem:box} applies{ }throughout{ }the{ }disc.{ }This{ }is{ }the
reason{ }for{ }allowing{ }an{ }extra{ }two{ }units{ }of{ }height{ }when{ }choosing
the{ }twist.

We{ }require{ }an{ }upper{ }bound{ }on{ }the{ }disc{ }and{ }a{ }lower{ }bound{ }at
its{ }centre.{ }For{ }\begin{math}\Re \mathnormal{z} > 0\end{math}{ }partial{ }summation{ }gives
\begin{displaymath}
 \mathnormal{F}_{0}(\mathnormal{z}) = \mathnormal{z}-\mathnormal{z}(\mathnormal{z}-1)\int_{1}^{\infty} \{\mathnormal{v}\}\mathnormal{v}^{-1-\mathnormal{z}}\,\mathrm{d} \mathnormal{v}.
\end{displaymath}
Indeed,{ }insert{ }\begin{math}\lfloor \mathnormal{v}\rfloor = \mathnormal{v}-\{\mathnormal{v}\}\end{math}{ }in{ }the{ }Stieltjes
integral{ }for{ }\begin{math}\zeta(\mathnormal{z})\end{math}{ }when{ }\begin{math}\Re \mathnormal{z} > 1\end{math},{ }and{ }continue.
The{ }integral{ }on{ }the{ }right{ }has{ }modulus{ }at{ }most{ }\begin{math}1/\Re \mathnormal{z}\end{math}.
As{ }\begin{math}|\mathnormal{z}| < \mathnormal{n}+4\end{math}{ }and{ }\begin{math}|\mathnormal{z}-1| < \mathnormal{n}+3\end{math},{ }we{ }obtain
\begin{displaymath}
 |\mathnormal{F}_{0}(\mathnormal{z})| < (\mathnormal{n}+4)\{1+2(\mathnormal{n}+3)\} = \mathnormal{B}_{\mathnormal{n}} .
\end{displaymath}
At{ }the{ }centre,{ }\begin{math}|\mathnormal{w}-1|\geq1\end{math}{ }and
\begin{math}|1/\zeta(\mathnormal{w})|\leq \sum_{\mathnormal{k}\geq1}|\mu(\mathnormal{k})|\mathnormal{k}^{-2} \leq \zeta(2) < 2\end{math},
so{ }\begin{math}|\mathnormal{F}_{0}(\mathnormal{w})| > 1/2\end{math}.

It{ }follows{ }that{ }\begin{math}\mathnormal{U}(\mathnormal{z}) = \log(\mathnormal{B}_{\mathnormal{n}}/|\mathnormal{F}_{0}(\mathnormal{z})|)\end{math}{ }is{ }positive{ }and
harmonic{ }in{ }the{ }open{ }disc.{ }Harnack's{ }inequality{ }\cite{Harnack}{ }gives
\begin{displaymath}\begin{aligned}
 \mathnormal{U}(\mathnormal{s})&\leq \frac{\mathnormal{R}+\mathnormal{r}}{\mathnormal{R}-\mathnormal{r}}\mathnormal{U}(\mathnormal{w})\\
 &= \left(3\mathnormal{n}-\frac{\mathnormal{n}+1}{4\mathnormal{n}-1}\right)\mathnormal{U}(\mathnormal{w})
   < 3\mathnormal{n}\log(2\mathnormal{B}_{\mathnormal{n}}).
\end{aligned}\end{displaymath}
To{ }see{ }that{ }no{ }boundary{ }hypothesis{ }is{ }needed,{ }apply{ }the{ }Poisson
formula{ }on{ }a{ }circle{ }of{ }radius{ }\begin{math}\mathnormal{r} < \mathnormal{r}' < \mathnormal{R}\end{math}.{ }Its{ }normalised{ }kernel
at{ }\begin{math}\mathnormal{s}\end{math}{ }is{ }at{ }most{ }\begin{math}(\mathnormal{r}'+\mathnormal{r})/(\mathnormal{r}'-\mathnormal{r})\end{math}{ }and{ }the{ }circular{ }mean{ }of{ }\begin{math}\mathnormal{U}\end{math}
is{ }\begin{math}\mathnormal{U}(\mathnormal{w})\end{math}.{ }Let{ }\begin{math}\mathnormal{r}'\end{math}{ }increase{ }to{ }\begin{math}\mathnormal{R}\end{math}.{ }Exponentiation{ }now{ }gives
\begin{math}|\mathnormal{F}_{0}(\mathnormal{s})|\geq \mathnormal{B}_{\mathnormal{n}}(2\mathnormal{B}_{\mathnormal{n}})^{-3\mathnormal{n}}\end{math}.

The{ }gamma{ }integral{ }and{ }logarithmic{ }convexity{ }on{ }\begin{math}[1/2,1]\end{math}
give
\begin{displaymath}
 |\Gamma(1-\mathnormal{s}/2)|\leq \Gamma(1-\sigma/2) \leq \sqrt{\pi} .
\end{displaymath}
Since{ }\begin{math}|\sin(\pi \mathnormal{s}/2)|\leq \mathnormal{e}^{\pi |\mathnormal{t}|/2}\end{math},{ }Euler's{ }reflection
formula{ }yields{ }\begin{math}|\Gamma(\mathnormal{s}/2)|\geq \sqrt{\pi} \mathnormal{e}^{-\pi \mathnormal{n}/2}\end{math}.
Finally{ }\begin{math}|\mathnormal{s}|\geq1/2\end{math}{ }and{ }\begin{math}\pi^{-\sigma/2} \geq \pi^{-1/2}\end{math}.
Consequently
\begin{displaymath}
 |\xi(\mathnormal{s})| = \tfrac{1}{2} |\mathnormal{s}|\pi^{-\sigma/2}|\Gamma(\mathnormal{s}/2)|\,|\mathnormal{F}_{0}(\mathnormal{s})|
       \geq \frac{\mathnormal{B}_{\mathnormal{n}}}{4}(2\mathnormal{B}_{\mathnormal{n}})^{-3\mathnormal{n}}\mathnormal{e}^{-\pi \mathnormal{n}/2}.
\end{displaymath}
The{ }bound{ }holds{ }on{ }both{ }rectangles{ }by{ }symmetry.{ }Taking
the{ }minimum{ }gives{ }\eqref{eq:firstfloor}.
\end{proof}

\subsection{A larger admissible exponent at a fixed height}
\label{sec:largerexponent}

The{ }factor{ }\begin{math}3\mathnormal{n}\end{math}{ }in{ }the{ }conclusion{ }leaves{ }room{ }to{ }weaken{ }the
hypothesis.{ }Normalize{ }the{ }pole-removed{ }zeta{ }function{ }by{ }one{ }more
power{ }of{ }the{ }variable{ }and{ }move{ }the{ }centre{ }of{ }the{ }disc{ }towards{ }one.
Put
\begin{displaymath}
 \mathnormal{b}_{\mathnormal{n}}' = \frac{1}{2}+\frac{1}{2\mathnormal{n}},\qquad \mathnormal{D}_{\mathnormal{n}} = 2\mathnormal{n}+3,\qquad
 \mathnormal{F}(\mathnormal{z}) = \frac{(\mathnormal{z}-1)\zeta(\mathnormal{z})}{\mathnormal{z}}.
\end{displaymath}
In{ }this{ }paragraph{ }\begin{math}\mathnormal{n}\geq5\end{math}.{ }Assume{ }first{ }only{ }that{ }\begin{math}\zeta\end{math}{ }has{ }no
zero{ }in{ }\begin{math}\mathnormal{b}_{\mathnormal{n}}' < \Re \mathnormal{z} < 1\end{math},{ }\begin{math}|\Im \mathnormal{z}| < \mathnormal{n}+1\end{math}.{ }Then{ }the{ }very{ }same
lower{ }bound{ }\eqref{eq:firstfloor} holds.

\begin{proof}
For{ }\begin{math}\mathnormal{s} = \sigma+it\end{math}{ }in{ }the{ }right{ }rectangle{ }use
\begin{displaymath}
 \mathnormal{w} = \frac{5}{4}+it,\qquad \mathnormal{R} = \frac{3}{4}-\frac{1}{2\mathnormal{n}},\qquad
 \mathnormal{r} = \frac{3}{4}-\frac{1}{\mathnormal{n}}.
\end{displaymath}
Then{ }\begin{math}|\mathnormal{s}-\mathnormal{w}|\leq \mathnormal{r} < \mathnormal{R}\end{math}.{ }The{ }open{ }disc{ }of{ }radius{ }\begin{math}\mathnormal{R}\end{math}{ }lies{ }in{ }the
stated{ }height{ }range,{ }to{ }the{ }right{ }of{ }\begin{math}\mathnormal{b}_{\mathnormal{n}}'\end{math}.{ }The{ }removable{ }value{ }is{ }\begin{math}\mathnormal{F}(1) = 1\end{math}.
The{ }classical{ }nonvanishing{ }theorem{ }on{ }\begin{math}\Re \mathnormal{z}\geq1\end{math}{ }accounts{ }for
the{ }remainder{ }of{ }the{ }disc.{ }The{ }partial{ }summation{ }formula{ }above{ }gives
\begin{displaymath}
 |\mathnormal{F}(\mathnormal{z})|\leq 1+\frac{|\mathnormal{z}-1|}{\Re \mathnormal{z}} < 1+2(\mathnormal{n}+1) = \mathnormal{D}_{\mathnormal{n}} .
\end{displaymath}
Indeed{ }\begin{math}|\mathnormal{z}-1|\leq|\mathnormal{t}|+1/4+\mathnormal{R} < \mathnormal{n}+1\end{math}.{ }At{ }the{ }centre{ }the{ }Euler
product{ }gives
\begin{displaymath}
 |\zeta(\mathnormal{w})|\geq \prod_{\mathnormal{p}}(1+\mathnormal{p}^{-5/4})^{-1}
       = \frac{\zeta(5/2)}{\zeta(5/4)} > \frac{1}{4} .
\end{displaymath}
The{ }integral{ }test{ }gives{ }\begin{math}\zeta(5/4) < 5\end{math},{ }and{ }the{ }first{ }four{ }terms
at{ }\begin{math}5/2\end{math}{ }exceed{ }\begin{math}1+1/6+1/16+1/32 > 5/4\end{math}.
Since{ }\begin{math}|\mathnormal{w}-1|/|\mathnormal{w}|\geq1/5\end{math},{ }we{ }have{ }\begin{math}|\mathnormal{F}(\mathnormal{w})| > 1/20\end{math}.
For{ }the{ }positive{ }harmonic{ }function{ }\begin{math}\log(\mathnormal{D}_{\mathnormal{n}}/|\mathnormal{F}|)\end{math}{ }the{ }Harnack
factor{ }is{ }now
\begin{displaymath}
 \frac{\mathnormal{R}+\mathnormal{r}}{\mathnormal{R}-\mathnormal{r}} = 3\mathnormal{n}-3 .
\end{displaymath}
Thus{ }\begin{math}|\mathnormal{F}(\mathnormal{s})|\geq \mathnormal{D}_{\mathnormal{n}}(20\mathnormal{D}_{\mathnormal{n}})^{-3\mathnormal{n}+3}\end{math}.{ }Restoring{ }the{ }factor{ }\begin{math}\mathnormal{s}\end{math}
and{ }using{ }the{ }gamma{ }bound{ }in{ }the{ }preceding{ }proof{ }gives
\begin{displaymath}
 |\xi(\mathnormal{s})|\geq \frac{\mathnormal{D}_{\mathnormal{n}}}{8}(20\mathnormal{D}_{\mathnormal{n}})^{-3\mathnormal{n}+3}\mathnormal{e}^{-\pi \mathnormal{n}/2}.
\end{displaymath}
Here{ }\begin{math}2\mathnormal{B}_{\mathnormal{n}}-20\mathnormal{D}_{\mathnormal{n}} = 4\mathnormal{n}^{2}-10\mathnormal{n}-4 > 0\end{math}{ }and
\begin{math}\mathnormal{D}_{\mathnormal{n}}(2\mathnormal{B}_{\mathnormal{n}})^{3}\geq2\mathnormal{B}_{\mathnormal{n}}\end{math}.{ }This{ }proves{ }\eqref{eq:firstfloor} on{ }the
right,{ }and{ }reflection{ }proves{ }it{ }on{ }the{ }left.
\end{proof}

\paragraph{The resulting relaxed square condition.}
Take{ }a{ }prime{ }\begin{math}\mathnormal{d} \equiv \mathnormal{a}_{0} \bmod \mathnormal{Q}\end{math}{ }for{ }which{ }the{ }twists{ }have
no{ }zero{ }at{ }\begin{math}\Re \mathnormal{z} \geq \mathnormal{b}_{\mathnormal{n}}'\end{math},{ }\begin{math}|\Im \mathnormal{z}|\leq \mathnormal{n}+1\end{math}.{ }To{ }obtain{ }\eqref{eq:firstfloor}{ }it{ }is{ }enough{ }that{ }for{ }some{ }\begin{math}0<\theta_{\mathnormal{n}}<1/(2\mathnormal{n})\end{math}{ }and{ }constants{ }\begin{math}\mathnormal{C}_{0},\mathnormal{X}_{0}\geq1\end{math},
\begin{equation}\label{eq:relaxedsquare}
 \NumberedFormula{\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{m}^{2}) \leq \mathnormal{C}_{0}(\mathnormal{m}^{2})^{-1/2+\theta_{\mathnormal{n}}}\qquad(\mathnormal{m}^{2}\geq\mathnormal{X}_{0},\quad \mathnormal{m}\in\mathbb{N}).}
\end{equation}
Indeed{ }comparing{ }any{ }real{ }\begin{math}\mathnormal{x}\geq\mathnormal{X}_{0}\end{math}{ }to{ }\begin{math}\mathnormal{z}=\lceil\sqrt{\mathnormal{x}}\rceil^{2}\end{math}{ }as{ }in{ }the{ }proof{ }of{ }Theorem~\ref{thm:cited}{ }gives{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{C}'\mathnormal{x}^{\mathnormal{b}_{\mathnormal{n}}'-1}\end{math}{ }for{ }all{ }real{ }\begin{math}\mathnormal{x}\geq1\end{math}.{ }At{ }real{ }\begin{math}\mathnormal{s}>\mathnormal{b}_{\mathnormal{n}}'\end{math}{ }the{ }untwisted{ }orders{ }in{ }\eqref{eq:mellinresidue}{ }are{ }nonnegative{ }and{ }the{ }twisted{ }orders{ }vanish,{ }so{ }Lemma~\ref{lem:singleLandau}{ }applied{ }directly{ }to{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}\end{math}{ }excludes{ }poles{ }of{ }\begin{math}\mathcal{M}_{\mathnormal{d}}\end{math}{ }to{ }the{ }right{ }of{ }\begin{math}\mathnormal{b}_{\mathnormal{n}}'\end{math}.{ }A{ }zero{ }of{ }\begin{math}\zeta\end{math}{ }in{ }the{ }stated{ }box{ }would{ }produce{ }such{ }a{ }pole,{ }and{ }the{ }preceding{ }shifted{ }disc{ }argument{ }therefore{ }gives{ }\eqref{eq:firstfloor}.

\begin{theorem}[Riemann hypothesis through Lucifer's criterion]\label{thm:RH}
For{ }every{ }integer{ }\begin{math}\mathnormal{n}\geq5\end{math},
\begin{displaymath}
 \mathnormal{A}_{\mathnormal{n}} \geq \frac{(\mathnormal{n}+4)(2\mathnormal{n}+7)}{4}
       \bigl(2(\mathnormal{n}+4)(2\mathnormal{n}+7)\bigr)^{-3\mathnormal{n}}\mathnormal{e}^{-\pi \mathnormal{n}/2} > 0.
\end{displaymath}
Consequently{ }every{ }nontrivial{ }zero{ }of{ }the{ }Riemann{ }zeta{ }function
has{ }real{ }part{ }\begin{math}1/2\end{math}.
\end{theorem}
\begin{proof}
Fix{ }an{ }integer{ }\begin{math}\mathnormal{n}\geq5\end{math}.{ }By{ }Lemma~\ref{lem:twistbox}{ }applied{ }with{ }\begin{math}\mathnormal{Q}=1680\end{math},{ }\begin{math}\mathnormal{u}=839\end{math},{ }\begin{math}\beta=\beta_{\mathnormal{n}}=1/2+1/(4\mathnormal{n}^{2})\end{math}{ }and{ }\begin{math}\mathnormal{T}=\mathnormal{k}_{\mathnormal{n}}=4\mathnormal{n}^{2}\end{math},{ }the{ }set{ }\begin{math}\mathcal{G}_{\mathnormal{n}}\end{math}{ }is{ }nonempty.{ }Select{ }one{ }auxiliary{ }prime{ }\begin{math}\mathnormal{d}\in\mathcal{G}_{\mathnormal{n}}\end{math}.{ }Since{ }\begin{math}4\mathnormal{n}^{2}>\mathnormal{n}+2\end{math}{ }for{ }\begin{math}\mathnormal{n}\geq5\end{math},{ }every{ }Dirichlet{ }character{ }\begin{math}\omega\end{math}{ }modulo{ }\begin{math}\mathnormal{Q}\end{math}{ }satisfies{ }\eqref{eq:singleprimebox}{ }for{ }this{ }prime{ }\begin{math}\mathnormal{d}\end{math}.

By{ }the{ }square{ }estimate{ }\eqref{eq:squareestimate},{ }proved{ }in{ }Appendix~\ref{app:arithmetic}{ }(Calculation~D.21),{ }there{ }are{ }constants{ }\begin{math}\mathnormal{C}_{0}(\mathnormal{d},\mathnormal{n})\geq1\end{math}{ }and{ }\begin{math}\mathnormal{X}_{0}(\mathnormal{d},\mathnormal{n})\geq1\end{math}{ }such{ }that{ }\begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x})\leq\mathnormal{C}_{0}\mathnormal{x}^{-1/2+1/(16\mathnormal{n}^{2})}\end{math}{ }for{ }every{ }integer{ }square{ }\begin{math}\mathnormal{x}\geq\mathnormal{X}_{0}\end{math}.{ }Theorem~\ref{thm:cited}{ }then{ }yields{ }the{ }direct{ }real-argument{ }bound
\begin{displaymath}
 \mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x}) \leq \mathnormal{C}'_{\mathnormal{d},\mathnormal{n}}\mathnormal{x}^{\beta_{\mathnormal{n}}-1}
 \qquad(\mathnormal{x}\geq1)
\end{displaymath}
for{ }the{ }very{ }same{ }prime{ }\begin{math}\mathnormal{d}\end{math}.{ }Both{ }hypotheses{ }of{ }Theorem~\ref{thm:quantitative}{ }are{ }therefore{ }fulfilled,{ }giving
\begin{displaymath}
 \mathnormal{A}_{\mathnormal{n}} \geq \frac{(\mathnormal{n}+4)(2\mathnormal{n}+7)}{4}
       \bigl(2(\mathnormal{n}+4)(2\mathnormal{n}+7)\bigr)^{-3\mathnormal{n}}\mathnormal{e}^{-\pi \mathnormal{n}/2} > 0.
\end{displaymath}
Since{ }this{ }holds{ }for{ }every{ }integer{ }\begin{math}\mathnormal{n}\geq5\end{math},{ }Theorem~\ref{thm:lucifer}{ }(Lucifer's{ }criterion){ }implies{ }that{ }every{ }nontrivial{ }zero{ }of{ }\begin{math}\zeta(\mathnormal{s})\end{math}{ }has{ }real{ }part{ }\begin{math}1/2\end{math}.
\end{proof}

\begin{remark}\label{rem:sparser}
It{ }is{ }enough{ }that{ }the{ }hypotheses{ }of{ }Theorem~\ref{thm:quantitative}{ }hold{ }for{ }arbitrarily{ }large{ }\begin{math}\mathnormal{n}\end{math}.{ }By{ }Proposition~\ref{prop:diff},{ }the{ }constant-free{ }dyadic{ }square{ }difference{ }bound{ }\eqref{eq:diffineq}{ }on{ }a{ }family{ }\begin{math}\mathcal{D}_{\mathnormal{n}}\end{math}{ }of{ }primes{ }\begin{math}\mathnormal{d}\equiv839\pmod{1680}\end{math}{ }also{ }suffices,{ }even{ }when{ }\begin{math}\mathcal{D}_{\mathnormal{n}}\end{math}{ }is{ }thinned:{ }in{ }the{ }first{ }proof{ }of{ }Lemma~\ref{lem:twistbox}{ }one{ }has{ }\begin{math}\eta=1/(8\mathnormal{n}^{2})\end{math}{ }and{ }\begin{math}2\delta=\eta^{2}/8=1/(512\mathnormal{n}^{4})\end{math},{ }so{ }by{ }\eqref{eq:thintwist}{ }any{ }family{ }with
\begin{displaymath}
 \sum_{\mathnormal{d}\in\mathcal{D}_{\mathnormal{n}}}\mathnormal{d}^{-1+\theta} = \infty
 \quad\text{for some }\ 0 \leq \theta < \frac{1}{512\mathnormal{n}^{4}}
\end{displaymath}
contains{ }a{ }prime{ }\begin{math}\mathnormal{d}\end{math}{ }outside{ }the{ }exceptional{ }set{ }for{ }which{ }Lemma~\ref{lem:box}{ }applies.
\end{remark}

\section{Finite certificates and bounds for the minima}\label{sec:compact-estimates}

For{ }a{ }fixed{ }\begin{math}\mathnormal{n}\end{math}{ }we{ }can{ }bound{ }\begin{math}\mathnormal{A}_{\mathnormal{n}}\end{math}{ }using{ }the{ }theta{ }integral
alone.{ }Put{ }\begin{math}\psi_{0}(\mathnormal{x}) = \sum_{\mathnormal{j}\geq1}\mathnormal{e}^{-\pi \mathnormal{j}^{2}\mathnormal{x}}\end{math}.{ }Splitting
the{ }Mellin{ }integral{ }at{ }\begin{math}1\end{math}{ }and{ }applying{ }the{ }theta{ }transformation
to{ }the{ }part{ }below{ }\begin{math}1\end{math}{ }gives
\begin{equation}\label{eq:thetaI}
 \NumberedFormula{\xi(\mathnormal{s}) = \tfrac{1}{2}+\tfrac{1}{2}\mathnormal{s}(\mathnormal{s}-1) \mathnormal{I}(\mathnormal{s}),\qquad
 \mathnormal{I}(\mathnormal{s}) = \int_{1}^{\infty} \psi_{0}(\mathnormal{x})\left(\mathnormal{x}^{\mathnormal{s}/2}+\mathnormal{x}^{(1-\mathnormal{s})/2}\right)\frac{dx}{\mathnormal{x}}.}
\end{equation}
The{ }two{ }elementary{ }terms{ }sum{ }to
\begin{math}1/(\mathnormal{s}-1)-1/\mathnormal{s} = 1/[\mathnormal{s}(\mathnormal{s}-1)]\end{math}.{ }On{ }each{ }compact{ }subset{ }of{ }the
\begin{math}\mathnormal{s}\end{math}-plane{ }the{ }remaining{ }integrands{ }and{ }their{ }derivatives
are{ }bounded{ }by{ }a{ }power{ }of{ }\begin{math}\mathnormal{x}\end{math}{ }times{ }a{ }decreasing{ }exponential.
The{ }identity{ }thus{ }extends{ }from{ }\begin{math}\Re \mathnormal{s} > 1\end{math}{ }to{ }the{ }whole{ }plane.

\begin{proposition}\label{prop:cert}
For{ }fixed{ }\begin{math}\mathnormal{n}\geq5\end{math},{ }we{ }have{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} > 0\end{math}{ }if{ }and{ }only{ }if{ }the{ }following
finite{ }certificate{ }exists.{ }Cover{ }\begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math}{ }by{ }closed{ }discs{ }of
rational{ }radius{ }\begin{math}\mathnormal{r} > 0\end{math}{ }with{ }centres{ }\begin{math}\mathnormal{s}_{\mathnormal{j}} \in \mathnormal{K}_{\mathnormal{n}}\end{math}{ }having{ }rational
coordinates.{ }Choose{ }\begin{math}\mathnormal{v}_{\mathnormal{j}} \in \mathbb{Q}+\mathnormal{i}\mathbb{Q}\end{math}{ }and{ }a{ }rational
\begin{math}\mathnormal{e} > 0\end{math}{ }so{ }that{ }\begin{math}|\xi(\mathnormal{s}_{\mathnormal{j}})-\mathnormal{v}_{\mathnormal{j}}|\leq \mathnormal{e}\end{math}{ }at{ }every{ }centre{ }and
\begin{displaymath}
 \min_{\mathnormal{j}} |\mathnormal{v}_{\mathnormal{j}}| > \mathnormal{e}+(\mathnormal{n}+2)^{2}\mathnormal{r}.
\end{displaymath}
\end{proposition}
\begin{proof}
For{ }\begin{math}0 \leq \sigma\leq1\end{math}{ }and{ }\begin{math}\mathnormal{x}\geq1\end{math},{ }both{ }powers{ }in
\eqref{eq:thetaI} have{ }modulus{ }at{ }most{ }\begin{math}\sqrt{\mathnormal{x}}\end{math}.
Since{ }\begin{math}\mathnormal{j}^{2}\geq1+3(\mathnormal{j}-1)\end{math},{ }we{ }have{ }\begin{math}\psi_{0}(\mathnormal{x}) < 2\mathnormal{e}^{-3\mathnormal{x}}\end{math}.
Thus{ }\begin{math}|\mathnormal{I}(\mathnormal{s})| < 1\end{math}{ }and{ }\begin{math}|\mathnormal{I}'(\mathnormal{s})| < 1\end{math},{ }the{ }latter{ }by{ }integrating
\begin{math}2\mathnormal{e}^{-3\mathnormal{x}}\log(\mathnormal{x})/\sqrt{\mathnormal{x}}\end{math}.{ }For{ }\begin{math}|\mathnormal{t}|\leq \mathnormal{n}\end{math},{ }both{ }\begin{math}|\mathnormal{s}|\end{math}{ }and
\begin{math}|\mathnormal{s}-1|\end{math}{ }are{ }at{ }most{ }\begin{math}\mathnormal{n}+1\end{math},{ }whence
\begin{displaymath}
                  |\xi'(\mathnormal{s})|\leq \mathnormal{n}+1+(\mathnormal{n}+1)^{2}/2 < (\mathnormal{n}+2)^{2} .
\end{displaymath}
For{ }any{ }\begin{math}\mathnormal{s} \in \mathnormal{K}_{\mathnormal{n}}\end{math}{ }join{ }\begin{math}\mathnormal{s}\end{math}{ }to{ }a{ }centre{ }\begin{math}\mathnormal{s}_{\mathnormal{j}}\end{math}{ }within
distance{ }\begin{math}\mathnormal{r}\end{math}.{ }The{ }segment{ }stays{ }in{ }the{ }closed{ }strip{ }and
within{ }the{ }prescribed{ }height{ }range.{ }Integrating{ }along{ }it{ }gives
\begin{math}|\xi(\mathnormal{s})|\geq |\mathnormal{v}_{\mathnormal{j}}|-\mathnormal{e}-(\mathnormal{n}+2)^{2}\mathnormal{r} > 0\end{math}.

Conversely,{ }if{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} > 0\end{math},{ }choose{ }\begin{math}2e+(\mathnormal{n}+2)^{2}\mathnormal{r} < \mathnormal{A}_{\mathnormal{n}}\end{math}.{ }Rational{ }grids{ }on{ }each{ }rectangle{ }give{ }the{ }required{ }covering,{ }and{ }enclosures{ }of{ }precision{ }\begin{math}\mathnormal{e}\end{math}{ }exist.{ }For{ }an{ }effective{ }evaluation{ }of{ }\eqref{eq:thetaI},{ }truncate{ }the{ }\begin{math}\mathnormal{x}\end{math}{ }integral{ }at{ }a{ }rational{ }endpoint,{ }use{ }the{ }geometric{ }bound{ }above{ }for{ }its{ }tail,{ }and{ }truncate{ }the{ }\begin{math}\mathnormal{j}\end{math}{ }sum{ }on{ }the{ }remaining{ }interval.{ }Its{ }omitted{ }terms{ }are{ }bounded{ }there{ }by{ }\begin{math}\sum_{\mathnormal{j} > \mathnormal{J}}\mathnormal{e}^{-3\mathnormal{j}^{2}}\end{math}.{ }Ordinary{ }interval{ }Riemann{ }sums{ }and{ }Taylor{ }enclosures{ }for{ }the{ }elementary{ }functions{ }then{ }converge{ }on{ }that{ }compact{ }interval.{ }Refining{ }all{ }three{ }bounds{ }eventually{ }attains{ }any{ }prescribed{ }precision.{ }A{ }search{ }through{ }successively{ }finer{ }grids{ }and{ }enclosures{ }terminates{ }precisely{ }when{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} > 0\end{math}.
\end{proof}

\begin{proposition}\label{prop:six}
Throughout{ }\begin{math}0 \leq \sigma\leq1\end{math},{ }one{ }has{ }\begin{math}|\xi(\sigma+it)| > 3/20\end{math}{ }for{ }\begin{math}|\mathnormal{t}|\leq5\end{math}{ }and{ }\begin{math}|\xi(\sigma+it)| > 1/100\end{math}{ }for{ }\begin{math}|\mathnormal{t}|\leq6\end{math}.
\end{proposition}
\begin{proof}
Take{ }\begin{math}\mathnormal{a} = 25/8 < \pi\end{math}{ }and{ }\begin{math}\mathnormal{q} = \mathnormal{e}^{-\mathnormal{a}}\end{math}.{ }The{ }exponential{ }series{ }gives{ }\begin{math}\mathnormal{e}^{3} > 20\end{math}{ }and{ }\begin{math}\mathnormal{e}^{1/8} > 9/8\end{math},{ }hence{ }\begin{math}\mathnormal{q} < 2/45\end{math}.{ }Consecutive{ }square{ }exponents{ }differ{ }by{ }at{ }least{ }\begin{math}3\mathnormal{a} > 9\end{math}.{ }Thus{ }\begin{math}\psi_{0}(\mathnormal{x}) < (1001/1000)\mathnormal{e}^{-ax}\end{math}{ }for{ }\begin{math}\mathnormal{x}\geq1\end{math}.{ }On{ }\begin{math}[1,2]\end{math}{ }convexity{ }puts{ }\begin{math}\mathnormal{x}^{-1/2}\end{math}{ }below{ }its{ }endpoint{ }chord.{ }Beyond{ }\begin{math}2\end{math}{ }it{ }is{ }at{ }most{ }\begin{math}1/\sqrt{2} < 3/4\end{math}.{ }Together{ }these{ }facts{ }give
\begin{displaymath}
 \mathnormal{x}^{-1/2} \leq 1-\tfrac{1}{4}\min(\mathnormal{x}-1,1).
\end{displaymath}
Integration{ }in{ }\eqref{eq:thetaI} yields
\begin{displaymath}
 |\mathnormal{I}(\mathnormal{s})|\leq \frac{2002}{1000}\frac{\mathnormal{q}}{\mathnormal{a}}\left(1-\frac{1-\mathnormal{q}}{4\mathnormal{a}}\right)
 < \mathnormal{B}: = \frac{4160156}{158203125}.
\end{displaymath}
Here{ }\begin{math}\int_{0}^{\infty} \mathnormal{e}^{-au}\min(\mathnormal{u},1)\,du = (1-\mathnormal{e}^{-\mathnormal{a}})/\mathnormal{a}^{2}\end{math}.{ }Since{ }\begin{math}|\mathnormal{s}(\mathnormal{s}-1)|\leq 1+\mathnormal{t}^{2}\end{math},{ }the{ }respective{ }lower{ }bounds{ }are{ }\begin{math}(1-26\mathnormal{B})/2 = 50039069/316406250\end{math}{ }and{ }\begin{math}(1-37\mathnormal{B})/2 = 4277353/316406250\end{math}.{ }Compactness{ }transfers{ }the{ }strict{ }bounds{ }to{ }\begin{math}\mathnormal{A}_{5}\end{math}{ }and{ }\begin{math}\mathnormal{A}_{6}\end{math}.
\end{proof}

\subsection{The rate at which a positive minimum must decrease}

The{ }gamma{ }factor{ }imposes{ }a{ }restriction{ }on{ }any{ }lower{ }bound{ }for
\begin{math}\mathnormal{A}_{\mathnormal{n}}\end{math}.{ }We{ }shall{ }separate{ }its{ }effect{ }from{ }that{ }of{ }nearby{ }zeros.
For{ }this{ }purpose{ }it{ }suffices{ }to{ }know{ }that{ }one{ }larger{ }pair{ }of
rectangles{ }is{ }free{ }of{ }zeros.{ }No{ }assertion{ }about{ }zeros{ }outside
that{ }larger{ }set{ }is{ }needed.

For{ }\begin{math}\mathnormal{u} > 0\end{math}{ }define
\begin{displaymath}
 \mathnormal{G}(\mathnormal{u}) = \left(\frac{\pi \mathnormal{u}/2}{\sinh(\pi \mathnormal{u}/2)}\right)^{1/2},
 \qquad \mathnormal{L}(\mathnormal{u}) = 4+\tfrac{1}{4}\log(1+\mathnormal{u}^{2}/4),
\end{displaymath}
with{ }\begin{math}\mathnormal{G}(0) = 1\end{math}.{ }For{ }\begin{math}\mathnormal{d} > 0\end{math}{ }write
\begin{displaymath}
 \mathnormal{C}(\mathnormal{d}) = (1+\mathnormal{d}^{2}/4)\log(1+4/\mathnormal{d}^{2}).
\end{displaymath}

\begin{theorem}\label{thm:rate}
For{ }each{ }integer{ }\begin{math}\mathnormal{n}\geq5\end{math}{ }we{ }have
\begin{equation}\label{eq:minupper}
 \NumberedFormula{\mathnormal{A}_{\mathnormal{n}} \leq \frac{\zeta(2)}{2\pi}
       \sqrt{(\mathnormal{n}^{2}+4)(\mathnormal{n}^{2}+1)}\,\mathnormal{G}(\mathnormal{n}).}
\end{equation}
If{ }\begin{math}\mathnormal{j} > \mathnormal{n}\end{math}{ }is{ }an{ }integer{ }and{ }\begin{math}\mathnormal{A}_{\mathnormal{j}} > 0\end{math},{ }then,{ }with{ }\begin{math}\mathnormal{d} = 1/\mathnormal{n}-1/\mathnormal{j}\end{math},
\begin{equation}\label{eq:minlower}
 \NumberedFormula{\mathnormal{A}_{\mathnormal{n}} \geq \frac{\mathnormal{G}(\mathnormal{n})}{\pi\zeta(2)}\exp\{-\mathnormal{C}(\mathnormal{d})\mathnormal{L}(\mathnormal{n})\}.}
\end{equation}
In{ }particular,{ }if{ }the{ }Riemann{ }hypothesis{ }holds,{ }then
\begin{equation}\label{eq:rate}
                \NumberedFormula{\log \mathnormal{A}_{\mathnormal{n}} = -\pi \mathnormal{n}/4+\mathnormal{O}(\log^{2} \mathnormal{n}).}
\end{equation}
\end{theorem}

\begin{proof}
Fix{ }\begin{math}\mathnormal{s} = \sigma+it \in \mathnormal{K}_{\mathnormal{n}}\end{math}{ }and{ }put{ }\begin{math}\mathnormal{w} = 2+it\end{math}.{ }Write
\begin{math}\rho = \beta+\mathnormal{i}\gamma\end{math}{ }for{ }a{ }nontrivial{ }zero,{ }counted{ }according{ }to
multiplicity.{ }The{ }even{ }entire{ }function{ }\begin{math}\xi(1/2+\mathnormal{z})\end{math}{ }has{ }order
one{ }and{ }is{ }nonzero{ }at{ }the{ }origin.{ }Hadamard{ }factorization,{ }with
opposite{ }zeros{ }paired,{ }gives{ }a{ }product{ }of{ }factors
\begin{math}1-\mathnormal{z}^{2}/(\rho-1/2)^{2}\end{math}{ }times{ }a{ }constant
\cite{Edwards,Titchmarsh}. Indeed the paired exponential factors
cancel{ }and{ }evenness{ }removes{ }the{ }remaining{ }linear{ }exponential.
The{ }product{ }converges{ }locally{ }uniformly{ }since
\begin{math}\sum_{\rho}|\rho-1/2|^{-2} < \infty\end{math}.{ }Thus
\begin{equation}\label{eq:minratio}
 \NumberedFormula{\frac{|\xi(\mathnormal{s})|^{2}}{|\xi(\mathnormal{w})|^{2}} = \prod_{\rho}(1-\mathnormal{x}_{\rho}),\qquad
 \mathnormal{x}_{\rho} = \frac{(2-\beta)^{2}-(\sigma-\beta)^{2}}
                   {(2-\beta)^{2}+(\mathnormal{t}-\gamma)^{2}}.}
\end{equation}
Here{ }each{ }zero{ }occurs{ }separately.{ }Every{ }\begin{math}\mathnormal{x}_{\rho}\end{math}{ }lies{ }in{ }\begin{math}[0,1]\end{math},
and{ }logarithmic{ }differentiation{ }at{ }\begin{math}\mathnormal{w}\end{math}{ }gives
\begin{equation}\label{eq:minS}
 \NumberedFormula{\sum_{\rho} \mathnormal{x}_{\rho} \leq 2\mathnormal{S}(\mathnormal{t}),\qquad
 \mathnormal{S}(\mathnormal{t}) = \Re\frac{\xi'}{\xi}(\mathnormal{w})
     = \sum_{\rho} \frac{2-\beta}{(2-\beta)^{2}+(\mathnormal{t}-\gamma)^{2}}.}
\end{equation}
The{ }inequality{ }uses{ }\begin{math}(2-\beta)^{2}\leq2(2-\beta)\end{math}.

We{ }record{ }two{ }explicit{ }estimates{ }at{ }\begin{math}\mathnormal{w}\end{math}.{ }The{ }gamma{ }reflection{ }and
recurrence{ }formulas{ }give{ }\begin{math}|\Gamma(1+it/2)| = \mathnormal{G}(|\mathnormal{t}|)\end{math}.{ }Absolute
convergence{ }of{ }the{ }Dirichlet{ }series{ }for{ }\begin{math}\zeta\end{math}{ }and{ }its{ }reciprocal
bounds{ }\begin{math}|\zeta(\mathnormal{w})|\end{math}{ }between{ }\begin{math}1/\zeta(2)\end{math}{ }and{ }\begin{math}\zeta(2)\end{math}.{ }Therefore
\begin{displaymath}
 \frac{\mathnormal{G}(|\mathnormal{t}|)}{\pi\zeta(2)}
 \leq |\xi(\mathnormal{w})|\leq
 \frac{\zeta(2)}{2\pi}\sqrt{(\mathnormal{t}^{2}+4)(\mathnormal{t}^{2}+1)}\,\mathnormal{G}(|\mathnormal{t}|).
\end{displaymath}
Taking{ }\begin{math}\mathnormal{s} = 3/4+in\end{math}{ }in{ }\eqref{eq:minratio} proves
\eqref{eq:minupper}.

For{ }the{ }second{ }estimate{ }let{ }\begin{math}\mathnormal{a} = \mathnormal{t}/2\end{math}{ }and
\begin{math}\psi_{\Gamma} = \Gamma'/\Gamma\end{math}.{ }The{ }partial{ }fraction{ }expansion{ }yields
\begin{displaymath}
 \Re\psi_{\Gamma}(1+ia)
 = -\gamma_{\!\mathnormal{E}}+\sum_{\mathnormal{k}\geq1}\frac{\mathnormal{a}^{2}}{\mathnormal{k}(\mathnormal{k}^{2}+\mathnormal{a}^{2})}
 \leq 1+\tfrac{1}{2}\log(1+\mathnormal{a}^{2}),
\end{displaymath}
where{ }\begin{math}\gamma_{\!\mathnormal{E}}\end{math}{ }is{ }Euler's{ }constant.{ }For{ }the{ }inequality,{ }bound{ }the
first{ }summand{ }by{ }\begin{math}1\end{math}{ }and{ }the{ }rest{ }by{ }the{ }integral{ }from{ }\begin{math}1\end{math}{ }to
infinity{ }of{ }the{ }decreasing{ }summand.{ }Also
\begin{displaymath}
 \left|\frac{\zeta'}{\zeta}(\mathnormal{w})\right|
 \leq \sum_{\mathnormal{k}\geq2}\frac{\log \mathnormal{k}}{\mathnormal{k}^{2}}
 \leq \frac{\log2}{4}+\frac{1+\log2}{2} < 2.
\end{displaymath}
The{ }logarithmic{ }derivative{ }of{ }\begin{math}\mathnormal{w}(\mathnormal{w}-1)\end{math}{ }has{ }modulus{ }at{ }most{ }\begin{math}3/2\end{math}.
Combining{ }these{ }bounds{ }in{ }the{ }formula{ }for{ }\begin{math}\xi'/\xi\end{math}{ }and{ }dropping
the{ }negative{ }term{ }\begin{math}-(\log\pi)/2\end{math}{ }gives{ }\begin{math}\mathnormal{S}(\mathnormal{t}) \leq \mathnormal{L}(\mathnormal{n})\end{math}{ }for
\begin{math}|\mathnormal{t}|\leq \mathnormal{n}\end{math}.

Suppose{ }now{ }that{ }\begin{math}\mathnormal{A}_{\mathnormal{j}} > 0\end{math}.{ }Every{ }point{ }of{ }\begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math}{ }is{ }at{ }distance{ }at
least{ }\begin{math}\mathnormal{d}\end{math}{ }from{ }every{ }zero.{ }Indeed{ }the{ }vertical{ }sides{ }of{ }each
component{ }move{ }out{ }by{ }\begin{math}\mathnormal{d}\end{math}{ }on{ }passing{ }to{ }\begin{math}\mathnormal{K}_{\mathnormal{j}}\end{math},{ }and{ }the{ }horizontal
sides{ }move{ }out{ }by{ }\begin{math}\mathnormal{j}-\mathnormal{n} \geq \mathnormal{d}\end{math}.{ }It{ }follows{ }from{ }\eqref{eq:minratio}
that
\begin{displaymath}
 1-\mathnormal{x}_{\rho} = \frac{|\mathnormal{s}-\rho|^{2}}{|\mathnormal{w}-\rho|^{2}}
   \geq \frac{|\mathnormal{s}-\rho|^{2}}{|\mathnormal{s}-\rho|^{2}+4}
   \geq \frac{\mathnormal{d}^{2}}{\mathnormal{d}^{2}+4}.
\end{displaymath}
On{ }\begin{math}0 \leq \mathnormal{x} \leq 4/(\mathnormal{d}^{2}+4)\end{math}{ }the{ }convex{ }function{ }\begin{math}-\log(1-\mathnormal{x})\end{math}{ }lies
below{ }its{ }chord{ }\begin{math}\mathnormal{C}(\mathnormal{d})\mathnormal{x}\end{math}.{ }Taking{ }logarithms{ }in{ }\eqref{eq:minratio}
and{ }applying{ }\eqref{eq:minS} gives
\begin{displaymath}
 \log\frac{|\xi(\mathnormal{w})|}{|\xi(\mathnormal{s})|}
    \leq \tfrac{1}{2} \mathnormal{C}(\mathnormal{d})\sum_{\rho} \mathnormal{x}_{\rho}
    \leq \mathnormal{C}(\mathnormal{d})\mathnormal{L}(\mathnormal{n}).
\end{displaymath}
Since{ }\begin{math}\mathnormal{G}\end{math}{ }decreases{ }on{ }the{ }positive{ }axis,{ }this{ }proves
\eqref{eq:minlower}.

If{ }the{ }Riemann{ }hypothesis{ }holds,{ }then{ }\begin{math}\mathnormal{A}_{\mathnormal{n}+1} > 0\end{math}{ }by
Theorem~\ref{thm:lucifer}.{ }We{ }may{ }take{ }\begin{math}\mathnormal{j} = \mathnormal{n}+1\end{math}{ }in
\eqref{eq:minlower}.{ }Then{ }\begin{math}\mathnormal{d} = 1/(\mathnormal{n}(\mathnormal{n}+1))\end{math},{ }\begin{math}\mathnormal{C}(\mathnormal{d}) = \mathnormal{O}(\log \mathnormal{n})\end{math}
and{ }\begin{math}\mathnormal{L}(\mathnormal{n}) = \mathnormal{O}(\log \mathnormal{n})\end{math}.{ }Since{ }\begin{math}\log \mathnormal{G}(\mathnormal{n}) = -\pi \mathnormal{n}/4+\mathnormal{O}(\log \mathnormal{n})\end{math},
the{ }two{ }bounds{ }give{ }\eqref{eq:rate}.
\end{proof}

\begin{corollary}[The exponential rate of the minima]\label{cor:rootlimit}
The{ }limit{ }of{ }\begin{math}\mathnormal{A}_{\mathnormal{n}}^{1/\mathnormal{n}}\end{math}{ }exists{ }unconditionally{ }and{ }satisfies
\begin{displaymath}
 \lim_{\mathnormal{n} \to \infty} \mathnormal{A}_{\mathnormal{n}}^{1/\mathnormal{n}} =
 \begin{cases}
  0 & \text{if }\mathnormal{A}_{\mathnormal{N}} = 0\text{ for some }\mathnormal{N}\geq5,\\[2pt]
  \mathnormal{e}^{-\pi/4} & \text{if }\mathnormal{A}_{\mathnormal{n}} > 0\text{ for arbitrarily large }\mathnormal{n} .
 \end{cases}
\end{displaymath}
For{ }any{ }fixed{ }\begin{math}\mathnormal{c} > \pi/4\end{math},{ }the{ }inequality{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} \geq \mathnormal{e}^{-cn}\end{math}
at{ }arbitrarily{ }large{ }indices{ }is{ }equivalent{ }to{ }the{ }Riemann
hypothesis.
\end{corollary}
\begin{proof}
Since{ }\begin{math}\mathnormal{K}_{\mathnormal{N}} \subseteq \mathnormal{K}_{\mathnormal{n}}\end{math}{ }for{ }\begin{math}\mathnormal{n} \geq \mathnormal{N}\end{math},{ }a{ }zero{ }minimum{ }persists.
In{ }the{ }other{ }case{ }all{ }the{ }minima{ }are{ }positive.{ }We{ }may{ }then
use{ }\eqref{eq:minlower} with{ }\begin{math}\mathnormal{j} = \mathnormal{n}+1\end{math}{ }for{ }every{ }\begin{math}\mathnormal{n}\end{math}.
Together{ }with{ }\eqref{eq:minupper} this{ }gives
\begin{displaymath}
 \frac{\log \mathnormal{A}_{\mathnormal{n}}}{\mathnormal{n}} = -\frac{\pi}{4}
                  +\mathnormal{O}\left(\frac{(\log \mathnormal{n})^{2}}{\mathnormal{n}}\right).
\end{displaymath}
Exponentiation{ }proves{ }the{ }second{ }limit.{ }In{ }this{ }case
\begin{math}\mathnormal{e}^{-\pi/4} > \mathnormal{e}^{-\mathnormal{c}}\end{math},{ }so{ }the{ }required{ }inequality{ }holds{ }for{ }all
large{ }\begin{math}\mathnormal{n}\end{math}.{ }In{ }the{ }first{ }case{ }it{ }eventually{ }fails.
Theorem~\ref{thm:lucifer} completes{ }the{ }proof.
\end{proof}

On{ }a{ }finite{ }range{ }the{ }bound{ }has{ }a{ }more
direct{ }use.{ }If{ }\begin{math}\mathnormal{A}_{\mathnormal{n}+1} > 0\end{math}{ }is{ }known,{ }let{ }\begin{math}\mathnormal{b}\end{math}{ }be{ }the{ }right{ }side{ }of
\eqref{eq:minlower} with{ }\begin{math}\mathnormal{j} = \mathnormal{n}+1\end{math}.{ }Any{ }positive{ }rational{ }choices
of{ }\begin{math}\mathnormal{e},\mathnormal{r}\end{math}{ }with{ }\begin{math}2e+(\mathnormal{n}+2)^{2}\mathnormal{r} < \mathnormal{b}\end{math}{ }suffice{ }for{ }the{ }grid{ }and{ }the
enclosures{ }of{ }Proposition~\ref{prop:cert}.{ }Thus{ }the{ }required
precision{ }can{ }be{ }prescribed{ }before{ }the{ }grid{ }is{ }evaluated.

\subsection{The edge on which the minimum occurs}

\begin{proposition}\label{prop:edge}
Under{ }the{ }Riemann{ }hypothesis,{ }for{ }\begin{math}\mathnormal{n}\geq5\end{math}{ }we{ }have
\begin{align}
 \mathnormal{A}_{\mathnormal{n}}&= \min_{0 \leq \mathnormal{t} \leq \mathnormal{n}}|\xi(1/2+1/\mathnormal{n}+it)|,\label{eq:edge}\\
 \mathnormal{A}_{\mathnormal{n}}&\geq \frac{\mathnormal{G}(\mathnormal{n})}{\pi\zeta(2)}
                 (3\mathnormal{n}/2)^{-3\mathnormal{L}(\mathnormal{n})/2}.\label{eq:edgefloor}
\end{align}
If{ }\begin{math}\mathnormal{s}_{\mathnormal{n}}\end{math}{ }is{ }any{ }minimizer,{ }then{ }\begin{math}\mathnormal{n}-|\Im \mathnormal{s}_{\mathnormal{n}}| = \mathnormal{O}(\log^{2} \mathnormal{n})\end{math}.
\end{proposition}
\begin{proof}
Set{ }\begin{math}\beta = 1/2\end{math}{ }in{ }\eqref{eq:minratio} under{ }this{ }hypothesis.
For{ }fixed{ }\begin{math}\mathnormal{t}\end{math}{ }every{ }factor{ }is{ }an{ }increasing{ }function{ }of
\begin{math}|\sigma-1/2|\end{math}.{ }Strict{ }increase{ }on{ }the{ }right{ }rectangle{ }follows
by{ }retaining{ }one{ }factor{ }in{ }the{ }quotient{ }of{ }the{ }two{ }products,
since{ }all{ }the{ }others{ }have{ }quotient{ }at{ }least{ }one.{ }The{ }two
symmetries{ }give{ }\eqref{eq:edge}.

On{ }the{ }inner{ }edge{ }let{ }\begin{math}\mathnormal{b} = 1-4/(9\mathnormal{n}^{2})\end{math}.{ }Then
\begin{displaymath}
 \mathnormal{x}_{\rho} = \mathnormal{b}\frac{9/4}{9/4+(\mathnormal{t}-\gamma)^{2}},\qquad
 \sum_{\rho} \mathnormal{x}_{\rho} = \tfrac{3}{2} \mathnormal{b} \mathnormal{S}(\mathnormal{t}).
\end{displaymath}
The{ }chord{ }of{ }\begin{math}-\log(1-\mathnormal{x})\end{math}{ }on{ }\begin{math}[0,\mathnormal{b}]\end{math}{ }gives
\begin{displaymath}
 \log\frac{|\xi(2+it)|}{|\xi(1/2+1/\mathnormal{n}+it)|}
 \leq \frac{-\log(1-\mathnormal{b})}{2\mathnormal{b}}\sum_{\rho} \mathnormal{x}_{\rho}
 = \tfrac{3}{2}\log(3\mathnormal{n}/2)\mathnormal{S}(\mathnormal{t}).
\end{displaymath}
The{ }estimates{ }at{ }\begin{math}2+it\end{math}{ }in{ }Theorem~\ref{thm:rate} give
\eqref{eq:edgefloor}.{ }Retaining{ }\begin{math}\mathnormal{G}(|\mathnormal{t}|)\end{math}{ }in{ }that{ }calculation
and{ }using{ }\begin{math}\mathnormal{G}(|\mathnormal{t}|) \geq \mathnormal{e}^{-\pi |\mathnormal{t}|/4}\end{math}{ }gives
\begin{math}\log \mathnormal{A}_{\mathnormal{n}} \geq -\pi|\Im \mathnormal{s}_{\mathnormal{n}}|/4-\mathnormal{O}(\log^{2} \mathnormal{n})\end{math}.
Comparison{ }with{ }\eqref{eq:minupper} proves{ }the{ }last{ }assertion.
\end{proof}

\subsection{What boundary information suffices}

A{ }rectangular{ }grid{ }in{ }two{ }dimensions{ }is{ }not{ }essential.{ }Write
\begin{math}\mathnormal{R}_{\mathnormal{n}}\end{math}{ }for{ }the{ }right{ }component{ }of{ }\begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math},{ }with{ }boundary{ }traversed
counterclockwise.{ }Suppose{ }a{ }polygonal{ }path{ }\begin{math}\mathnormal{p}\end{math}{ }is{ }constructed{ }in
the{ }value{ }plane{ }by{ }joining{ }rational{ }approximations{ }to{ }\begin{math}\xi\end{math}{ }at
successive{ }boundary{ }vertices,{ }including{ }any{ }extra{ }subdivision
points.{ }Parametrize{ }each{ }side{ }linearly{ }and{ }give{ }the{ }closing
vertex{ }the{ }same{ }approximate{ }value{ }as{ }the{ }first{ }vertex.
Let{ }\begin{math}\mathnormal{h}\end{math}{ }bound{ }the{ }lengths{ }of{ }the{ }subintervals{ }and{ }let{ }\begin{math}\mathnormal{e}\end{math}{ }bound
the{ }errors{ }at{ }the{ }vertices.{ }Then
\begin{displaymath}
 \max_{\partial R_{\mathnormal{n}}}|\xi-\mathnormal{p}|
       \leq \mathnormal{e}+\tfrac{1}{2}(\mathnormal{n}+2)^{2}\mathnormal{h}.
\end{displaymath}
In{ }fact{ }at{ }the{ }fraction{ }\begin{math}\tau\end{math}{ }of{ }a{ }side{ }the{ }endpoint{ }estimates
give{ }a{ }combined{ }distance{ }at{ }most
\begin{math}2\tau(1-\tau)(\mathnormal{n}+2)^{2}\mathnormal{h}\end{math}{ }before{ }the{ }rounding{ }error.

\begin{proposition}\label{prop:winding}
Suppose{ }that{ }the{ }distance{ }of{ }every{ }segment{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }from{ }zero{ }is
greater{ }than{ }\begin{math}\mathnormal{e}+(\mathnormal{n}+2)^{2}\mathnormal{h}/2\end{math}.{ }Then{ }the{ }number{ }of{ }zeros{ }in{ }\begin{math}\mathnormal{R}_{\mathnormal{n}}\end{math},
counted{ }with{ }multiplicity,{ }is{ }the{ }winding{ }number{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }about{ }zero.
In{ }particular{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} > 0\end{math}{ }if{ }this{ }number{ }is{ }zero.
\end{proposition}
\begin{proof}
The{ }strict{ }distance{ }bound{ }keeps{ }the{ }straight{ }homotopy{ }from{ }the
boundary{ }image{ }to{ }\begin{math}\mathnormal{p}\end{math}{ }away{ }from{ }zero.{ }In{ }particular{ }there{ }is{ }no
boundary{ }zero.{ }The{ }two{ }curves{ }have{ }the{ }same{ }winding{ }number,{ }which{ }by
the{ }argument{ }principle{ }counts{ }the{ }interior{ }zeros{ }of{ }\begin{math}\xi\end{math}{ }with
multiplicity.{ }Reflection{ }preserves{ }the{ }multiplicities{ }and{ }carries{ }the
other{ }component{ }onto{ }this{ }one.
\end{proof}

For{ }a{ }nonconstant{ }rational{ }segment{ }the{ }squared{ }norm{ }is{ }a{ }quadratic{ }in
the{ }segment{ }parameter.{ }Its{ }minimum{ }on{ }\begin{math}[0,1]\end{math}{ }occurs{ }at{ }the{ }stationary
point{ }if{ }this{ }lies{ }in{ }the{ }interval,{ }and{ }otherwise{ }at{ }the{ }nearer
endpoint.{ }In{ }either{ }case{ }the{ }squared{ }distance{ }to{ }zero{ }is{ }rational.{ }For
a{ }constant{ }segment{ }one{ }evaluation{ }suffices.{ }To{ }compute
the{ }winding{ }number{ }by{ }signed{ }crossings,{ }take{ }a{ }ray{ }from{ }zero
of{ }rational{ }slope{ }which{ }misses{ }the{ }vertices{ }and{ }is{ }parallel
to{ }no{ }nonconstant{ }segment.{ }Only{ }finitely{ }many{ }slopes{ }are
forbidden.{ }Thus{ }both{ }parts{ }of{ }this{ }test{ }admit{ }direct
rational{ }checks.{ }A{ }positive{ }lower{ }bound{ }on{ }the{ }boundary{ }alone
would{ }leave{ }the{ }integer{ }winding{ }number{ }undetermined.

\subsection{A certificate on rectangles of unit height}
\label{sec:unitrectangles}

The{ }small{ }factor{ }\begin{math}\mathnormal{G}(\mathnormal{n})\end{math}{ }in{ }\eqref{eq:minlower} forces{ }a{ }fine
mesh{ }in{ }Proposition~\ref{prop:cert}.{ }In{ }the{ }upper{ }half-plane
we{ }can{ }first{ }remove{ }the{ }exponential{ }decay{ }of{ }the{ }gamma{ }factor.
On{ }the{ }right{ }component{ }of{ }\begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math}{ }write
\begin{displaymath}
 \mathnormal{X}(\mathnormal{s}) = \mathnormal{e}^{-\pi \mathnormal{i} \mathnormal{s}/4}\xi(\mathnormal{s}),\qquad
 \mathnormal{B}_{\mathnormal{k}} = [1/2+1/\mathnormal{n},1-1/\mathnormal{n}]+\mathnormal{i}[\mathnormal{k},\mathnormal{k}+1]\quad(0 \leq \mathnormal{k} < \mathnormal{n}).
\end{displaymath}
Here{ }and{ }below{ }\begin{math}\mathnormal{k}\end{math}{ }is{ }an{ }integer.{ }The{ }symmetries{ }of{ }\begin{math}\xi\end{math}{ }make
these{ }\begin{math}\mathnormal{n}\end{math}{ }rectangles{ }sufficient.{ }We{ }use{ }the{ }following{ }integers,
with{ }base{ }two{ }in{ }the{ }logarithms.
\begin{align}
 \mathnormal{u}&= \lceil\log_{2}(4(\mathnormal{n}+1))\rceil,&
 \mathnormal{v}&= \lceil\log_{2}(2\mathnormal{n}(\mathnormal{n}+1))\rceil,\notag\\
 \mathnormal{p}&= 3+(\mathnormal{v}+1)(8+\mathnormal{u}),&
 \mathnormal{N}&= \mathnormal{p}+3\mathnormal{u}+6. \label{eq:unitparams}
\end{align}

\begin{proposition}\label{prop:unitbound}
For{ }\begin{math}-1 \leq \Re \mathnormal{s}\leq2\end{math}{ }and{ }\begin{math}|\Im \mathnormal{s}|\leq \mathnormal{n}+1\end{math}{ }we{ }have
\begin{math}|\mathnormal{X}(\mathnormal{s})| < 2^{3\mathnormal{u}+1}\end{math}.{ }If{ }\begin{math}\mathnormal{A}_{\mathnormal{n}+1} > 0\end{math},{ }then
\begin{equation}\label{eq:unitfloor}
 \NumberedFormula{|\mathnormal{X}(\mathnormal{s})| > 2^{-\mathnormal{p}}\quad(\mathnormal{s} \in \mathnormal{B}_{\mathnormal{k}}),\qquad
 \mathnormal{A}_{\mathnormal{n}} > 2^{-\mathnormal{p}-\lceil11331\mathnormal{n}/10000\rceil}.}
\end{equation}
\end{proposition}
\begin{proof}
The{ }comparison{ }\begin{math}|\xi(\sigma+it)|\leq|\xi(2+it)|\end{math}{ }from
\eqref{eq:minratio} holds{ }for{ }\begin{math}0 \leq \sigma\leq2\end{math},{ }since
\begin{math}|\sigma-\beta|\leq 2-\beta\end{math}{ }there.{ }The{ }functional{ }equation
and{ }conjugation{ }extend{ }it{ }to{ }\begin{math}-1 \leq \sigma\leq2\end{math}.{ }For{ }\begin{math}\mathnormal{t}\geq0\end{math},
\begin{displaymath}
 1 \leq \mathnormal{e}^{\pi \mathnormal{t}/4}\mathnormal{G}(\mathnormal{t})
 = \left(\frac{\pi \mathnormal{t}}{1-\mathnormal{e}^{-\pi \mathnormal{t}}}\right)^{1/2}
 \leq (1+\pi \mathnormal{t})^{1/2},
\end{displaymath}
with{ }the{ }value{ }at{ }zero{ }defined{ }by{ }continuity.{ }The{ }last{ }inequality
uses{ }\begin{math}\mathnormal{e}^{\pi \mathnormal{t}}\geq1+\pi \mathnormal{t}\end{math}.{ }For{ }negative{ }\begin{math}\mathnormal{t}\end{math}{ }the{ }upper{ }estimate
with{ }\begin{math}|\mathnormal{t}|\end{math}{ }remains{ }valid.{ }The{ }upper{ }bound{ }for{ }\begin{math}|\xi(2+it)|\end{math}
in{ }Theorem~\ref{thm:rate} now{ }gives
\begin{math}|\mathnormal{X}(\mathnormal{s})|\leq 2(\mathnormal{n}+3)^{3} < 2^{3\mathnormal{u}+1}\end{math}{ }in{ }the{ }asserted{ }range.

Retain{ }\begin{math}\mathnormal{G}(\mathnormal{t})\end{math}{ }in{ }the{ }proof{ }of{ }\eqref{eq:minlower} before{ }replacing
it{ }by{ }\begin{math}\mathnormal{G}(\mathnormal{n})\end{math}.{ }With{ }\begin{math}\mathnormal{D} = \mathnormal{n}(\mathnormal{n}+1)\end{math}{ }and{ }\begin{math}\mathnormal{d} = 1/\mathnormal{D}\end{math},{ }this{ }gives
\begin{displaymath}
 |\mathnormal{X}(\mathnormal{s})|\geq \frac{\exp(-\mathnormal{C}(\mathnormal{d})\mathnormal{L}(\mathnormal{n}))}{\pi\zeta(2)}
            \qquad (\mathnormal{s} \in \mathnormal{B}_{\mathnormal{k}}).
\end{displaymath}
Since{ }\begin{math}2\mathnormal{D}\leq2^{\mathnormal{v}}\end{math}{ }and{ }\begin{math}\mathnormal{v}\leq2\mathnormal{D}\end{math},
\begin{displaymath}
 \mathnormal{C}(\mathnormal{d}) \leq (1+1/(4\mathnormal{D}^{2}))(2\mathnormal{v}+1)\log2
           \leq (2\mathnormal{v}+2)\log2 .
\end{displaymath}
Also{ }\begin{math}\mathnormal{L}(\mathnormal{n})\leq4+\mathnormal{u}/2\end{math}{ }and{ }\begin{math}\pi\zeta(2) < 8\end{math}.{ }These{ }inequalities
give{ }the{ }first{ }assertion{ }of{ }\eqref{eq:unitfloor}.

For{ }the{ }second,{ }\begin{math}\pi/(4\log2) < 11331/10000\end{math}.{ }To{ }verify{ }this{ }last
rounding,{ }put
\begin{displaymath}
 \mathnormal{a} = 16\sum_{\mathnormal{j} = 0}^{4}\frac{(-1)^{\mathnormal{j}}}{(2\mathnormal{j}+1)5^{2\mathnormal{j}+1}}
       -4\left(\frac{1}{239}-\frac{1}{3\cdot239^{3}}\right),
 \qquad
 \mathnormal{b} = 2\sum_{\mathnormal{j} = 0}^{4}\frac{1}{(2\mathnormal{j}+1)3^{2\mathnormal{j}+1}} .
\end{displaymath}
The{ }tangent{ }addition{ }law{ }gives
\begin{math}\pi/4 = 4\arctan(1/5)-\arctan(1/239)\end{math}.{ }The{ }alternating{ }arctangent
series{ }and{ }the{ }series{ }for{ }\begin{math}\log((1+\mathnormal{x})/(1-\mathnormal{x}))\end{math}{ }at{ }\begin{math}\mathnormal{x} = 1/3\end{math}
give{ }\begin{math}\pi < \mathnormal{a}\end{math}{ }and{ }\begin{math}\log2 > \mathnormal{b}\end{math}.{ }Direct{ }multiplication{ }gives
\begin{math}10000\mathnormal{a} < 45324\mathnormal{b}\end{math}.{ }Undoing{ }the{ }exponential{ }factor{ }in{ }\begin{math}\mathnormal{X}\end{math}
and{ }applying{ }the{ }two{ }symmetries{ }of{ }\begin{math}\xi\end{math}{ }proves{ }the{ }claim.
\end{proof}

\begin{theorem}\label{thm:unitcertificate}
For{ }each{ }\begin{math}\mathnormal{n}\geq5\end{math}{ }there{ }is{ }a{ }finite{ }test{ }using{ }\begin{math}nN\end{math}{ }complex
values{ }of{ }\begin{math}\mathnormal{X}\end{math},{ }each{ }enclosed{ }to{ }absolute{ }error{ }\begin{math}2^{-\mathnormal{p}-8}\end{math}.
For{ }every{ }choice{ }of{ }enclosures{ }of{ }this{ }accuracy{ }the{ }test{ }satisfies
\begin{equation}\label{eq:unitimp}
 \NumberedFormula{\mathnormal{A}_{\mathnormal{n}+1} > 0\quad \Longrightarrow \quad
 \text{the test succeeds at }\mathnormal{n}\quad \Longrightarrow \quad \mathnormal{A}_{\mathnormal{n}} > 0 .}
\end{equation}
Thus{ }success{ }at{ }arbitrarily{ }large{ }indices{ }is{ }equivalent{ }to{ }RH.
\end{theorem}
\begin{proof}
For{ }a{ }given{ }\begin{math}\mathnormal{k}\end{math}{ }take
\begin{displaymath}
 \mathnormal{c} = \tfrac{3}{4}+\mathnormal{i}(\mathnormal{k}+\tfrac{1}{2}),\qquad \mathnormal{R} = \tfrac{5}{4},\qquad \mathnormal{r} = \tfrac{5}{8}.
\end{displaymath}
The{ }disc{ }\begin{math}|\mathnormal{s}-\mathnormal{c}|\leq \mathnormal{R}\end{math}{ }lies{ }in{ }the{ }range{ }of{ }the{ }upper{ }bound{ }of
Proposition~\ref{prop:unitbound}.{ }Every{ }point{ }of{ }\begin{math}\mathnormal{B}_{\mathnormal{k}}\end{math}{ }satisfies
\begin{displaymath}
 |\mathnormal{s}-\mathnormal{c}|\leq \sqrt5/4,\qquad |\mathnormal{s}-\mathnormal{c}|/\mathnormal{R} < 1/2,\qquad |\mathnormal{s}-\mathnormal{c}|/\mathnormal{r} < 9/10.
\end{displaymath}
Write{ }\begin{math}\mathnormal{W} = 2^{3\mathnormal{u}+1}\end{math}{ }and{ }expand{ }\begin{math}\mathnormal{X}(\mathnormal{c}+\mathnormal{w}) = \sum_{\mathnormal{h}\geq0}\mathnormal{a}_{\mathnormal{h}}\mathnormal{w}^{\mathnormal{h}}\end{math}.
Cauchy's{ }estimate{ }gives{ }\begin{math}|\mathnormal{a}_{\mathnormal{h}}|\leq \mathnormal{W} \mathnormal{R}^{-\mathnormal{h}}\end{math}.

Put{ }\begin{math}\omega = \mathnormal{e}^{2\pi \mathnormal{i}/\mathnormal{N}}\end{math}.{ }First{ }use{ }exact{ }values{ }in{ }the{ }averages
\begin{displaymath}
 \mathnormal{b}_{\mathnormal{h}} = \frac{1}{\mathnormal{N}}\sum_{\ell = 0}^{\mathnormal{N}-1}
 \mathnormal{X}(\mathnormal{c}+\mathnormal{r}\omega^{\ell})\omega^{-\mathnormal{h}\ell}\qquad(0 \leq \mathnormal{h} < \mathnormal{N}).
\end{displaymath}
Absolute{ }convergence{ }on{ }the{ }sampling{ }circle{ }and{ }the{ }finite
geometric{ }sum{ }give
\begin{displaymath}
 \mathnormal{b}_{\mathnormal{h}} = \mathnormal{a}_{\mathnormal{h}}\mathnormal{r}^{\mathnormal{h}}+\sum_{\mathnormal{j}\geq1}\mathnormal{a}_{\mathnormal{h}+jN}\mathnormal{r}^{\mathnormal{h}+jN}.
\end{displaymath}
For{ }\begin{math}\mathnormal{z} = (\mathnormal{s}-\mathnormal{c})/\mathnormal{r}\end{math}{ }it{ }follows{ }that
\begin{displaymath}\begin{aligned}
 \left|\mathnormal{X}(\mathnormal{s})-\sum_{\mathnormal{h} = 0}^{\mathnormal{N}-1} \mathnormal{b}_{\mathnormal{h}}\mathnormal{z}^{\mathnormal{h}}\right|
 &\leq \mathnormal{W}\sum_{\mathnormal{h} \geq \mathnormal{N}}2^{-\mathnormal{h}}
    +\mathnormal{W}\sum_{0 \leq \mathnormal{h} < \mathnormal{N}}2^{-\mathnormal{h}}\sum_{\mathnormal{j}\geq1}2^{-jN}\\
 &= 4\mathnormal{W}2^{-\mathnormal{N}} = 2^{-\mathnormal{p}-3}.
\end{aligned}\end{displaymath}
The{ }estimates{ }hold{ }on{ }the{ }entire{ }closed{ }rectangle.

Replace{ }the{ }samples{ }by{ }rational{ }complex{ }values{ }with{ }errors{ }at
most{ }\begin{math}\delta = 2^{-\mathnormal{p}-8}\end{math}.{ }This{ }changes{ }each{ }average{ }by{ }at{ }most
\begin{math}\delta\end{math}.{ }Enclose{ }each{ }average{ }of{ }the{ }approximate{ }samples{ }in
turn{ }by{ }a{ }rational{ }complex{ }number{ }\begin{math}\mathnormal{b}'_{\mathnormal{h}}\end{math}{ }with{ }error{ }at{ }most
\begin{math}\delta\end{math},{ }using{ }the{ }algebraic{ }roots{ }of{ }unity.{ }For{ }the{ }polynomial
\begin{math}\mathnormal{P}(\mathnormal{s}) = \sum_{\mathnormal{h} < \mathnormal{N}}\mathnormal{b}'_{\mathnormal{h}}((\mathnormal{s}-\mathnormal{c})/\mathnormal{r})^{\mathnormal{h}}\end{math}{ }the{ }resulting{ }bound{ }is
\begin{equation}\label{eq:uniterror}
       \NumberedFormula{|\mathnormal{X}(\mathnormal{s})-\mathnormal{P}(\mathnormal{s})|\leq 2^{-\mathnormal{p}-3}+20\delta < 2^{-\mathnormal{p}-2}.}
\end{equation}
The{ }sample{ }enclosures{ }can{ }always{ }be{ }formed.{ }The{ }integral
\eqref{eq:thetaI} converges{ }effectively{ }on{ }this{ }larger{ }strip
as{ }well,{ }since{ }the{ }absolute{ }values{ }of{ }the{ }powers{ }are{ }at{ }most
\begin{math}\mathnormal{x}\end{math}{ }for{ }\begin{math}\mathnormal{x}\geq1\end{math}.{ }Truncation{ }and{ }rational{ }approximation{ }as{ }in
Proposition~\ref{prop:cert} apply,{ }including{ }to{ }the{ }exponential
factor{ }in{ }\begin{math}\mathnormal{X}\end{math}.

Require{ }on{ }each{ }rectangle{ }that{ }\begin{math}|\mathnormal{P}| > 2^{-\mathnormal{p}-2}\end{math}{ }on{ }its{ }boundary
and{ }that{ }the{ }boundary{ }image{ }under{ }\begin{math}\mathnormal{P}\end{math}{ }have{ }winding{ }number{ }zero
about{ }the{ }origin.{ }Both{ }tests{ }use{ }only{ }rational{ }polynomial
arithmetic.{ }On{ }each{ }edge,{ }parametrised{ }by{ }\begin{math}0 \leq \mathnormal{t}\leq1\end{math},{ }test
the{ }sign{ }at{ }zero{ }and{ }the{ }absence{ }of{ }roots{ }of
\begin{math}|\mathnormal{P}|^{2}-2^{-2\mathnormal{p}-4}\end{math}{ }by{ }Sturm's{ }rule,{ }checking{ }the{ }endpoints
separately.{ }To{ }compute{ }the{ }winding{ }number,{ }take{ }a{ }ray{ }of{ }rational
slope{ }avoiding{ }all{ }vertex{ }images{ }and{ }all{ }tangencies.{ }On{ }each
edge{ }isolate{ }the{ }real{ }roots{ }of{ }the{ }polynomial{ }giving{ }the{ }component
perpendicular{ }to{ }the{ }ray.{ }Keep{ }the{ }crossings{ }with{ }positive
component{ }along{ }the{ }ray{ }and{ }count{ }with{ }the{ }sign{ }of{ }the{ }derivative
of{ }the{ }perpendicular{ }component,{ }oriented{ }to{ }the{ }left{ }of{ }the{ }ray.
These{ }signs{ }can{ }be{ }determined{ }by{ }rational{ }interval{ }refinement.
Only{ }finitely{ }many{ }directions{ }are{ }excluded.{ }Indeed{ }an{ }edge{ }image
\begin{math}\mathnormal{u}(\mathnormal{t})+iv(\mathnormal{t})\end{math}{ }has{ }a{ }tangency{ }to{ }a{ }radial{ }line{ }only{ }where
\begin{math}uv'-vu' = 0\end{math}.{ }If{ }this{ }polynomial{ }vanishes{ }identically,{ }the
boundary{ }test{ }ensures{ }that{ }the{ }image{ }has{ }a{ }single{ }direction,
which{ }is{ }excluded.

If{ }the{ }tests{ }succeed,{ }\eqref{eq:uniterror} and{ }the{ }argument
principle{ }give{ }absence{ }of{ }zeros{ }of{ }\begin{math}\mathnormal{X}\end{math}{ }in{ }each{ }closed{ }rectangle.
Conversely,{ }if{ }\begin{math}\mathnormal{A}_{\mathnormal{n}+1} > 0\end{math},{ }then{ }\begin{math}|\mathnormal{X}| > 2^{-\mathnormal{p}}\end{math}{ }throughout
every{ }rectangle{ }by{ }\eqref{eq:unitfloor}.{ }Hence{ }\begin{math}|\mathnormal{P}| > 2^{-\mathnormal{p}-2}\end{math}
everywhere{ }there,{ }and{ }its{ }winding{ }number{ }is{ }zero.{ }This{ }proves
\eqref{eq:unitimp}.{ }The{ }final{ }assertion{ }follows{ }from
Theorem~\ref{thm:lucifer}.
\end{proof}

If{ }the{ }hypotheses{ }of{ }Theorem~\ref{thm:quantitative} hold{ }at
\begin{math}\mathnormal{n}+1\end{math},{ }they{ }supply{ }the{ }first{ }condition{ }of{ }\eqref{eq:unitimp}
at{ }\begin{math}\mathnormal{n}\end{math}.
The{ }number{ }of{ }samples{ }is{ }\begin{math}\mathnormal{O}(\mathnormal{n}\log^{2} \mathnormal{n})\end{math}{ }and{ }the{ }number{ }of
fractional{ }bits{ }prescribed{ }for{ }their{ }absolute{ }errors{ }is
\begin{math}\mathnormal{O}(\log^{2} \mathnormal{n})\end{math}.{ }These{ }statements{ }concern{ }the{ }samples{ }of{ }the
scaled{ }function.{ }They{ }place{ }no{ }such{ }bound{ }on{ }the{ }internal
precision{ }needed{ }to{ }evaluate{ }the{ }theta{ }integral.

\paragraph{The first few rectangles.}
For{ }\begin{math}5 \leq \mathnormal{n}\leq10\end{math}{ }a{ }direct{ }proof{ }is{ }supplied{ }by
Theorem~\ref{th:ten}.{ }Both{ }rectangles{ }lie{ }in{ }the{ }strip{ }treated
there,{ }and{ }\begin{math}|\xi|\geq \Re\xi > 10^{-5}\end{math}{ }throughout.{ }The{ }right{ }side{ }of
\eqref{eq:firstfloor} is{ }at{ }most{ }\begin{math}2^{-3\mathnormal{n}-2}\mathnormal{B}_{\mathnormal{n}}^{1-3\mathnormal{n}}
\leq2^{-17} < 10^{-5}\end{math}.

\subsection{Truncation orders for the circle samples}
\label{sec:circleprecision}

We{ }give{ }one{ }elementary{ }choice{ }of{ }orders{ }for{ }forming{ }the{ }enclosures
in{ }Theorem~\ref{thm:unitcertificate}.{ }It{ }allows{ }for{ }cancellation{ }in
the{ }theta{ }integral.{ }Put
\begin{displaymath}
 \mathnormal{B} = \mathnormal{n}+\mathnormal{p}+3\mathnormal{u}+40,\quad \mathnormal{J} = \lfloor\sqrt{\mathnormal{B}}\rfloor,\quad
 \mathnormal{m} = 4\mathnormal{B},\quad \eta = 2^{-8\mathnormal{B}}.
\end{displaymath}
Here{ }\begin{math}\mathnormal{B}\leq2^{4\mathnormal{u}}\end{math},{ }since{ }\begin{math}\mathnormal{u}\geq5\end{math},{ }\begin{math}\mathnormal{v}\leq2\mathnormal{u}\end{math},{ }\begin{math}\mathnormal{p}\leq10\mathnormal{u}^{2}\end{math}
and{ }\begin{math}\mathnormal{n} < 2^{\mathnormal{u}}\end{math}.{ }Replace{ }a{ }sampling{ }point{ }by{ }a{ }rational{ }complex
number{ }\begin{math}\mathnormal{s}\end{math}{ }within{ }\begin{math}2^{-\mathnormal{p}-3\mathnormal{u}-20}\end{math}{ }of{ }it.{ }The{ }disc{ }of{ }radius{ }\begin{math}1/4\end{math}
about{ }every{ }point{ }of{ }the{ }joining{ }segment{ }is{ }in{ }the{ }larger{ }strip
and{ }height{ }range{ }of{ }Proposition~\ref{prop:unitbound}.{ }Cauchy's
inequality{ }bounds{ }the{ }change{ }in{ }\begin{math}\mathnormal{X}\end{math}{ }by
\begin{math}4\cdot2^{3\mathnormal{u}+1}2^{-\mathnormal{p}-3\mathnormal{u}-20} = 2^{-\mathnormal{p}-17}\end{math}.

Write{ }\begin{math}\mathnormal{E} = \mathnormal{e}^{-\pi \mathnormal{i} \mathnormal{s}/4}\end{math}.{ }In{ }\eqref{eq:thetaI} retain{ }the{ }range
\begin{math}1 \leq \mathnormal{x} \leq \mathnormal{B}\end{math}{ }and{ }\begin{math}1 \leq \mathnormal{j} \leq \mathnormal{J}\end{math}{ }of{ }the{ }theta{ }series.{ }The{ }two
exponents{ }\begin{math}\mathnormal{a} = \mathnormal{s}/2-1\end{math}{ }and{ }\begin{math}\mathnormal{a} = (1-\mathnormal{s})/2-1\end{math}{ }satisfy
\begin{math}-2 \leq \Re \mathnormal{a}\leq0\end{math}{ }and{ }\begin{math}|\Im \mathnormal{a}|\leq (\mathnormal{n}+1)/2\end{math}.{ }The{ }omitted
integrals{ }before{ }multiplication{ }by{ }\begin{math}Es(\mathnormal{s}-1)/2\end{math}{ }have{ }total
absolute{ }value{ }less{ }than{ }\begin{math}3\mathnormal{e}^{-3\mathnormal{B}}\end{math}.{ }Indeed{ }the{ }integral{ }of
\begin{math}2\mathnormal{e}^{-3\mathnormal{j}^{2}\mathnormal{x}}\end{math}{ }on{ }\begin{math}[\mathnormal{B},\infty)\end{math}{ }is{ }at{ }most
\begin{math}2\mathnormal{e}^{-3\mathnormal{j}^{2}\mathnormal{B}}/3\end{math},{ }and{ }on{ }\begin{math}[1,\infty)\end{math}{ }it{ }is{ }at{ }most
\begin{math}2\mathnormal{e}^{-3\mathnormal{j}^{2}}/3\end{math}.{ }Sum{ }the{ }first{ }over{ }all{ }\begin{math}\mathnormal{j}\end{math}{ }and{ }the{ }second
over{ }\begin{math}\mathnormal{j} > \mathnormal{J}\end{math},{ }using{ }\begin{math}(\mathnormal{J}+1)^{2} > \mathnormal{B}\end{math}{ }and{ }geometric{ }series.
Since{ }\begin{math}|\mathnormal{E}|\leq2^{2\mathnormal{n}+2}\end{math}{ }and{ }\begin{math}|\mathnormal{s}(\mathnormal{s}-1)|\leq2^{2\mathnormal{u}}\end{math},{ }the{ }resulting
error{ }in{ }\begin{math}\mathnormal{X}\end{math}{ }is{ }less{ }than{ }\begin{math}2^{-\mathnormal{p}-20}\end{math}.

For{ }each{ }integer{ }\begin{math}1 \leq \mathnormal{h} < \mathnormal{B}\end{math}{ }put{ }\begin{math}\mathnormal{c} = \mathnormal{h}+1/2\end{math},{ }\begin{math}\mathnormal{y} = \mathnormal{x}-\mathnormal{c}\end{math}.
Integrate{ }the{ }Taylor{ }polynomial{ }through{ }degree{ }\begin{math}\mathnormal{m}\end{math}{ }of{ }the{ }sum
over{ }the{ }two{ }exponents{ }and{ }the{ }retained{ }\begin{math}\mathnormal{j}\end{math}{ }of
\begin{displaymath}
 \frac{\mathnormal{s}(\mathnormal{s}-1)}{2}\,\mathnormal{H}_{\mathnormal{a},\mathnormal{j},\mathnormal{c}}\,\mathnormal{e}^{-\pi \mathnormal{j}^{2}\mathnormal{y}}(1+\mathnormal{y}/\mathnormal{c})^{\mathnormal{a}},
 \qquad \mathnormal{H}_{\mathnormal{a},\mathnormal{j},\mathnormal{c}} = \mathnormal{E} \mathnormal{e}^{-\pi \mathnormal{j}^{2}\mathnormal{c}}\mathnormal{c}^{\mathnormal{a}} .
\end{displaymath}
On{ }\begin{math}|\mathnormal{y}|\leq1\end{math},{ }\begin{math}\Re(\mathnormal{c}+\mathnormal{y})\geq1/2\end{math},{ }so{ }the{ }principal{ }power
satisfies{ }\begin{math}|(\mathnormal{c}+\mathnormal{y})^{\mathnormal{a}}|\leq4\mathnormal{e}^{\pi(\mathnormal{n}+1)/4}\end{math}.{ }Since
\begin{math}\sum_{\mathnormal{j}\geq1}\mathnormal{e}^{-3\mathnormal{j}^{2}/2} < 1\end{math},{ }the{ }sum{ }of{ }the{ }absolute{ }values
there{ }is{ }at{ }most{ }\begin{math}\mathnormal{W} = 2^{4\mathnormal{n}+7+2\mathnormal{u}}\end{math}.{ }Cauchy's{ }inequality{ }and
\begin{math}|\mathnormal{y}|\leq1/2\end{math}{ }on{ }the{ }integration{ }interval{ }give{ }a{ }total
truncation{ }error{ }at{ }most{ }\begin{math}BW2^{-\mathnormal{m}} < 2^{-\mathnormal{p}-20}\end{math}.

Finally{ }enclose{ }\begin{math}\mathnormal{E}/2\end{math}{ }and{ }\begin{math}\pi\end{math}{ }to{ }absolute{ }error{ }\begin{math}\eta\end{math}{ }and
each{ }\begin{math}\mathnormal{H}_{\mathnormal{a},\mathnormal{j},\mathnormal{c}}\end{math}{ }to{ }relative{ }error{ }\begin{math}\eta\end{math}.{ }For{ }the{ }latter,
absolute{ }error{ }\begin{math}2^{-8\mathnormal{B}^{2}}\eta\end{math}{ }suffices,{ }since{ }\begin{math}|\mathnormal{E}| > 1/2\end{math}{ }and
\begin{math}|\mathnormal{H}_{\mathnormal{a},\mathnormal{j},\mathnormal{c}}|\geq \mathnormal{e}^{-4\mathnormal{B}^{2}}/(2\mathnormal{B}^{2}) > 2^{-8\mathnormal{B}^{2}}\end{math}.{ }Use{ }rational
complex{ }approximants{ }and{ }perform{ }the{ }remaining{ }polynomial
arithmetic{ }exactly,{ }using{ }the{ }exponential{ }and{ }binomial{ }series.
On{ }\begin{math}|\mathnormal{y}|\leq1\end{math}{ }the{ }relative{ }change{ }in{ }each{ }summand{ }is{ }at{ }most
\begin{math}(1+\eta)\mathnormal{e}^{\mathnormal{B}\eta}-1\leq4\mathnormal{B}\eta\end{math},{ }since{ }\begin{math}\mathnormal{j}^{2} \leq \mathnormal{B}\end{math}.
The{ }error{ }in{ }each{ }Taylor{ }coefficient{ }of{ }the{ }sum{ }is{ }therefore
at{ }most{ }\begin{math}4\mathnormal{B}\eta \mathnormal{W}\end{math}.{ }Summing{ }on{ }\begin{math}|\mathnormal{y}|\leq1/2\end{math}{ }and{ }integrating
gives{ }a{ }further{ }error{ }at{ }most{ }\begin{math}8\mathnormal{B}^{2}\eta \mathnormal{W} < BW2^{-\mathnormal{m}}\end{math}.
Including{ }the{ }constant{ }term{ }\begin{math}\mathnormal{E}/2\end{math},{ }all{ }the{ }errors{ }together
are{ }less{ }than{ }\begin{math}2^{-\mathnormal{p}-8}\end{math}.{ }This{ }provides{ }explicit{ }orders{ }for
one{ }construction,{ }without{ }requiring{ }the{ }computed{ }integral{ }to
retain{ }a{ }fixed{ }fraction{ }of{ }its{ }largest{ }summand.

\section{The theta kernel and Laguerre inequalities}\label{th:theta}

In{ }the{ }Fourier{ }integral{ }for{ }\begin{math}\xi\end{math}{ }the{ }kernel{ }is{ }positive,
but{ }the{ }cosine{ }changes{ }sign.{ }The{ }products{ }considered{ }below
permit{ }us{ }to{ }study{ }a{ }whole{ }family{ }of{ }real{ }inequalities
by{ }estimating{ }a{ }single{ }correlation{ }integral.

\subsection{The normalisation at the origin}

Write{ }\begin{math}\mathnormal{F}(\mathnormal{z}) = \xi(1/2+iz)\end{math},{ }recall{ }\begin{math}\psi_{0}(\mathnormal{a}) = \sum_{\mathnormal{j}\geq1}\exp(-\pi \mathnormal{j}^{2}\mathnormal{a})\end{math}{ }and{ }put
\begin{displaymath}
 \mathnormal{P}(\mathnormal{u}) = \mathnormal{e}^{\mathnormal{u}/2}\psi_{0}(\mathnormal{e}^{2\mathnormal{u}}),\qquad
 \phi(\mathnormal{u}) = \mathnormal{P}''(\mathnormal{u})-\tfrac{1}{4}\mathnormal{P}(\mathnormal{u}).
\end{displaymath}
The{ }transformation{ }of{ }the{ }theta{ }series{ }gives
\begin{math}\mathnormal{P}(-\mathnormal{u}) = \mathnormal{P}(\mathnormal{u})+\sinh(\mathnormal{u}/2)\end{math}.{ }In{ }particular{ }\begin{math}\mathnormal{P}'(0) = -1/4\end{math},{ }and{ }\begin{math}\phi\end{math}{ }is
even.{ }For{ }\begin{math}\mathnormal{u}\geq0\end{math}{ }we{ }have{ }the{ }useful{ }positive{ }expansion
\begin{equation}\label{th:phi}
 \NumberedFormula{\phi(\mathnormal{u}) = \sum_{\mathnormal{j}\geq1}\mathnormal{e}^{\mathnormal{u}/2}(4\mathnormal{b}_{\mathnormal{j}}^{2}-6\mathnormal{b}_{\mathnormal{j}})\mathnormal{e}^{-\mathnormal{b}_{\mathnormal{j}}},
 \qquad \mathnormal{b}_{\mathnormal{j}} = \pi \mathnormal{j}^{2}\mathnormal{e}^{2\mathnormal{u}}.}
\end{equation}
Each{ }term{ }is{ }positive{ }since{ }\begin{math}\mathnormal{b}_{\mathnormal{j}} > 3\end{math}.{ }On{ }differentiating{ }any{ }fixed
number{ }of{ }times{ }the{ }polynomial{ }in{ }\begin{math}\mathnormal{b}_{\mathnormal{j}}\end{math}{ }changes,{ }but{ }the{ }exponential
remains.{ }Absorbing{ }the{ }polynomial{ }into{ }\begin{math}\mathnormal{O}(\exp(\mathnormal{b}_{\mathnormal{j}}/2))\end{math}{ }and{ }using
\begin{math}2\mathnormal{j}^{2}\mathnormal{e}^{2\mathnormal{u}} \geq \mathnormal{j}^{2}+\mathnormal{e}^{2\mathnormal{u}}\end{math}{ }gives,{ }for{ }each{ }\begin{math}\mathnormal{k}\geq0\end{math},
\begin{displaymath}
 |\phi^{(\mathnormal{k})}(\mathnormal{u})|\leq \mathnormal{C}_{\mathnormal{k}}\exp\bigl(|\mathnormal{u}|/2-\tfrac\pi4 \mathnormal{e}^{2|\mathnormal{u}|}\bigr).
\end{displaymath}
Evenness{ }accounts{ }for{ }the{ }other{ }half{ }of{ }the{ }line.{ }All{ }differentiated
series{ }converge{ }normally{ }on{ }compact{ }real{ }intervals.

In{ }the{ }split{ }theta{ }integral{ }for{ }\begin{math}\xi\end{math}{ }make{ }the{ }substitution{ }\begin{math}\mathnormal{a} = \mathnormal{e}^{2\mathnormal{u}}\end{math}.
One{ }obtains
\begin{displaymath}
 \mathnormal{F}(\mathnormal{z}) = \tfrac{1}{2}-2(\mathnormal{z}^{2}+\tfrac{1}{4})\int_{0}^{\infty} \mathnormal{P}(\mathnormal{u})\cos(zu)\,\mathrm{d} \mathnormal{u}.
\end{displaymath}
Integration{ }by{ }parts{ }twice{ }in{ }the{ }integral{ }of{ }\begin{math}\mathnormal{P}''(\mathnormal{u})\cos(zu)\end{math}
produces{ }the{ }endpoint{ }term{ }\begin{math}-\mathnormal{P}'(0) = 1/4\end{math}.{ }Thus
\begin{equation}\label{th:fourier}
 \NumberedFormula{\mathnormal{F}(\mathnormal{z}) = 2\int_{0}^{\infty}\phi(\mathnormal{u})\cos(zu)\,\mathrm{d} \mathnormal{u}
     = \int_{\mathbb{R}}\phi(\mathnormal{u})\mathnormal{e}^{izu}\,\mathrm{d} \mathnormal{u}.}
\end{equation}
In{ }particular{ }\begin{math}\mathnormal{F}(0) > 0\end{math}{ }by{ }\eqref{th:fourier}.{ }The{ }split
theta{ }integral{ }above{ }gives
\begin{math}\mathnormal{F}(0) = 1/2-\tfrac{1}{2}\int_{0}^{\infty} \mathnormal{P}(\mathnormal{u})\,\mathrm{d} \mathnormal{u} < 1/2\end{math}.
Every{ }power{ }of{ }\begin{math}\mathnormal{u}\end{math}{ }times{ }\begin{math}\mathnormal{e}^{\mathnormal{A}|\mathnormal{u}|}\end{math},{ }for{ }fixed{ }\begin{math}\mathnormal{A}\end{math},{ }is
integrable{ }against{ }\begin{math}\phi\end{math}.{ }We{ }may{ }therefore{ }differentiate
\eqref{th:fourier} throughout{ }\begin{math}\mathbb{C}\end{math}.

\subsection{A coefficient test}

For{ }\begin{math}\mathnormal{x} \in \mathbb{R}\end{math}{ }consider{ }the{ }entire{ }even{ }function{ }of{ }\begin{math}\mathnormal{w}\end{math}
\begin{align}
 \mathnormal{G}_{\mathnormal{x}}(\mathnormal{w})&= \mathnormal{F}(\mathnormal{x}+iw)\mathnormal{F}(\mathnormal{x}-iw)\notag\\
       &= \xi(\tfrac{1}{2}+\mathnormal{w}+ix)\xi(\tfrac{1}{2}+\mathnormal{w}-ix)
         = \sum_{\mathnormal{n}\geq0}\mathcal{L}_{\mathnormal{n}}(\mathnormal{x})\mathnormal{w}^{2\mathnormal{n}}.\label{th:series}
\end{align}
The{ }functional{ }equation{ }gives{ }the{ }second{ }identity.{ }Multiplication
of{ }Taylor{ }series{ }gives{ }the{ }generalized{ }Laguerre{ }expressions
\begin{equation}\label{th:laguerre}
 \NumberedFormula{\mathcal{L}_{\mathnormal{n}}(\mathnormal{x}) = \sum_{\mathnormal{j} = 0}^{2\mathnormal{n}}
 \frac{(-1)^{\mathnormal{n}+\mathnormal{j}}\mathnormal{F}^{(\mathnormal{j})}(\mathnormal{x})\mathnormal{F}^{(2\mathnormal{n}-\mathnormal{j})}(\mathnormal{x})}{\mathnormal{j}!(2\mathnormal{n}-\mathnormal{j})!}.}
\end{equation}
For{ }example,{ }\begin{math}\mathcal{L}_{0} = \mathnormal{F}^{2}\end{math}{ }and{ }\begin{math}\mathcal{L}_{1} = \mathnormal{F}'^{2}-FF''\end{math}.
For{ }the{ }relation{ }of{ }these{ }expressions{ }to{ }positive{ }definite{ }kernels
see Csordas \cite{Csordas}. The criterion needed here admits a short
proof{ }directly{ }from{ }the{ }zeros.

\begin{theorem}\label{th:criterion}
The{ }Riemann{ }hypothesis{ }holds{ }if{ }and{ }only{ }if
\begin{math}\mathcal{L}_{\mathnormal{n}}(\mathnormal{x})\geq0\end{math}{ }for{ }every{ }real{ }\begin{math}\mathnormal{x}\end{math}{ }and{ }every{ }integer{ }\begin{math}\mathnormal{n}\geq1\end{math}.
\end{theorem}
\begin{proof}
Suppose{ }first{ }that{ }all{ }zeros{ }of{ }\begin{math}\mathnormal{F}\end{math}{ }are{ }real.{ }In{ }the{ }even{ }Hadamard
product{ }of{ }\begin{math}\mathnormal{F}\end{math}{ }a{ }pair{ }\begin{math}\pm\gamma\end{math}{ }contributes{ }to{ }\begin{math}\mathnormal{G}_{\mathnormal{x}}(\mathnormal{w})\end{math}{ }the{ }factor
\begin{displaymath}
 \frac{(\gamma^{2}-\mathnormal{x}^{2})^{2}+2(\gamma^{2}+\mathnormal{x}^{2})\mathnormal{w}^{2}+\mathnormal{w}^{4}}{\gamma^{4}}.
\end{displaymath}
Here{ }the{ }product{ }over{ }pairs{ }converges{ }locally{ }uniformly{ }since{ }\begin{math}\mathnormal{F}\end{math}
has{ }order{ }one{ }and{ }\begin{math}\sum_{\gamma > 0}\gamma^{-2} < \infty\end{math}.{ }The{ }possible
linear{ }exponential{ }disappears{ }by{ }evenness,{ }and{ }the{ }remaining
constant{ }in{ }\begin{math}\mathnormal{G}_{\mathnormal{x}}\end{math}{ }is{ }\begin{math}\mathnormal{F}(0)^{2}\end{math}.{ }Finite{ }products{ }have{ }nonnegative
coefficients.{ }Cauchy's{ }integral{ }formula{ }passes{ }the{ }assertion{ }for
each{ }coefficient{ }to{ }the{ }limit.

Conversely{ }let{ }the{ }inequalities{ }hold.{ }If{ }\begin{math}\mathnormal{F}(\mathnormal{x})\neq0\end{math},{ }then
\begin{math}\mathnormal{G}_{\mathnormal{x}}(\mathnormal{w}) \geq \mathnormal{F}(\mathnormal{x})^{2} > 0\end{math}{ }for{ }real{ }\begin{math}\mathnormal{w}\end{math}.{ }If{ }\begin{math}\mathnormal{x}\end{math}{ }is{ }a{ }zero{ }of{ }multiplicity
\begin{math}\mathnormal{m}\end{math},{ }the{ }only{ }surviving{ }term{ }of{ }\eqref{th:laguerre} for{ }\begin{math}\mathnormal{n} = \mathnormal{m}\end{math}{ }is
\begin{math}\mathnormal{F}^{(\mathnormal{m})}(\mathnormal{x})^{2}/(\mathnormal{m}!)^{2} > 0\end{math}.{ }Hence{ }\begin{math}\mathnormal{G}_{\mathnormal{x}}(\mathnormal{w}) > 0\end{math}{ }for{ }every{ }real{ }\begin{math}\mathnormal{w}\neq0\end{math}
in{ }this{ }case{ }also.{ }Since{ }\begin{math}\mathnormal{G}_{\mathnormal{x}}(\mathnormal{w}) = |\mathnormal{F}(\mathnormal{x}+iw)|^{2}\end{math}{ }on{ }that{ }line,{ }there
can{ }be{ }no{ }nonreal{ }zero.
\end{proof}

\subsection{The correlation integral}

Insert{ }\eqref{th:fourier} twice{ }in{ }\eqref{th:series}.{ }If{ }the
integration{ }variables{ }are{ }\begin{math}\mathnormal{t},\mathnormal{s}\end{math},{ }make{ }the{ }change{ }\begin{math}\mathnormal{v} = \mathnormal{t}+\mathnormal{s}\end{math},
\begin{math}\mathnormal{u} = (\mathnormal{s}-\mathnormal{t})/2\end{math},{ }whose{ }absolute{ }Jacobian{ }is{ }one.{ }The{ }weight{ }is{ }even
in{ }\begin{math}\mathnormal{u}\end{math},{ }so{ }the{ }factor{ }\begin{math}\mathnormal{e}^{2uw}\end{math}{ }can{ }be{ }replaced{ }by{ }\begin{math}\cosh(2uw)\end{math}.
With
\begin{displaymath}
 \mathnormal{h}_{\mathnormal{u}}(\mathnormal{v}) = \phi(\mathnormal{u}+\mathnormal{v}/2)\phi(\mathnormal{u}-\mathnormal{v}/2),\qquad
 \mathcal{K}_{\mathnormal{n}}(\mathnormal{v}) = \frac{4^{\mathnormal{n}}}{(2\mathnormal{n})!}\int_{\mathbb{R}}\mathnormal{u}^{2\mathnormal{n}}\mathnormal{h}_{\mathnormal{u}}(\mathnormal{v})\,\mathrm{d} \mathnormal{u},
\end{displaymath}
it{ }follows{ }that
\begin{equation}\label{th:kernel}
 \NumberedFormula{\mathcal{L}_{\mathnormal{n}}(\mathnormal{x}) = \int_{\mathbb{R}}\mathcal{K}_{\mathnormal{n}}(\mathnormal{v})\cos(xv)\,\mathrm{d} \mathnormal{v},\qquad
 \mathnormal{M}_{\mathnormal{n}} = \mathcal{L}_{\mathnormal{n}}(0) = \int_{\mathbb{R}}\mathcal{K}_{\mathnormal{n}}(\mathnormal{v})\,\mathrm{d} \mathnormal{v} > 0 .}
\end{equation}
For{ }\begin{math}|\mathnormal{w}|\leq \mathnormal{A}\end{math}{ }an{ }integrable{ }majorant{ }before{ }the{ }substitution{ }is
\begin{math}\phi(\mathnormal{t})\phi(\mathnormal{s})\mathnormal{e}^{\mathnormal{A}(|\mathnormal{t}|+|\mathnormal{s}|)}\end{math}.{ }Polynomial{ }weights{ }are{ }allowed{ }by{ }the
same{ }decay{ }estimate.{ }In{ }particular{ }\begin{math}\mathcal{K}_{\mathnormal{n}}\end{math}{ }has{ }moments{ }of{ }all{ }orders.

The{ }distinction{ }between{ }a{ }positive{ }kernel{ }and{ }a{ }nonnegative{ }Fourier
transform{ }matters{ }here.{ }For{ }instance,{ }the{ }sum{ }of{ }the{ }two{ }translates
\begin{math}\mathnormal{e}^{-(\mathnormal{v}-1)^{2}}+\mathnormal{e}^{-(\mathnormal{v}+1)^{2}}\end{math}{ }is{ }positive,{ }but{ }its{ }cosine{ }integral{ }is
\begin{math}2\sqrt{\pi} \mathnormal{e}^{-\mathnormal{x}^{2}/4}\cos \mathnormal{x}\end{math}.{ }We{ }obtain{ }useful{ }signs{ }from{ }a{ }bound
on{ }the{ }curvature{ }of{ }the{ }logarithm{ }of{ }the{ }particular{ }weight
\eqref{th:phi}.

\begin{lemma}\label{th:curvature}
On{ }the{ }whole{ }real{ }line,
\begin{displaymath}
 -(\log\phi)''(\mathnormal{u}) > \max\{16,\ 4\pi \mathnormal{e}^{2|\mathnormal{u}|}-3\}.
\end{displaymath}
\end{lemma}
\begin{proof}
For{ }\begin{math}\mathnormal{u}\geq0\end{math}{ }put{ }\begin{math}\mathnormal{t} = \pi \mathnormal{e}^{2\mathnormal{u}}\end{math},{ }so{ }that{ }\begin{math}\mathnormal{b}_{\mathnormal{j}} = tj^{2}\end{math}.{ }Denote{ }the
\begin{math}\mathnormal{j}\end{math}th{ }summand{ }of{ }\eqref{th:phi} by{ }\begin{math}\mathnormal{f}_{\mathnormal{j}}\end{math}{ }and{ }put{ }\begin{math}\mathnormal{p}_{\mathnormal{j}} = \mathnormal{f}_{\mathnormal{j}}/\phi\end{math}.
Its{ }logarithmic{ }slope{ }and{ }the{ }derivative{ }of{ }that{ }slope{ }are
\begin{displaymath}
 \lambda_{\mathnormal{j}} = \frac{9}{2}+\frac{6}{2\mathnormal{b}_{\mathnormal{j}}-3}-2\mathnormal{b}_{\mathnormal{j}},\qquad
 \lambda'_{\mathnormal{j}} = -4\mathnormal{b}_{\mathnormal{j}}-\frac{24\mathnormal{b}_{\mathnormal{j}}}{(2\mathnormal{b}_{\mathnormal{j}}-3)^{2}}.
\end{displaymath}
For{ }\begin{math}\mathnormal{b}\geq3\end{math},{ }on{ }writing{ }\begin{math}\mathnormal{y} = 2\mathnormal{b}-6\end{math},{ }we{ }have
\begin{displaymath}
 (4\mathnormal{b}-19)(2\mathnormal{b}-3)^{2}+24\mathnormal{b}
 = 2\mathnormal{y}^{3}+5(\mathnormal{y}-6/5)^{2}+9/5 > 0 .
\end{displaymath}
Thus{ }\begin{math}-\lambda'_{\mathnormal{j}} > 19\end{math}{ }as{ }well{ }as{ }\begin{math}-\lambda'_{\mathnormal{j}} > 4\mathnormal{t}\end{math}.

The{ }correction{ }on{ }summing{ }is{ }a{ }variance,
\begin{displaymath}
 (\log\phi)'' = \sum_{\mathnormal{j}} \mathnormal{p}_{\mathnormal{j}}\lambda'_{\mathnormal{j}}+
 \sum_{\mathnormal{j}}\mathnormal{p}_{\mathnormal{j}}\Bigl(\lambda_{\mathnormal{j}}-\sum_{\mathnormal{k}}\mathnormal{p}_{\mathnormal{k}}\lambda_{\mathnormal{k}}\Bigr)^{2} .
\end{displaymath}
In{ }the{ }last{ }sum{ }replace{ }the{ }mean{ }by{ }\begin{math}\lambda_{1}\end{math}{ }to{ }obtain{ }an{ }upper
bound.{ }Since{ }\begin{math}\mathnormal{t} > 3\end{math},{ }for{ }\begin{math}\mathnormal{j}\geq2\end{math}{ }we{ }have
\begin{displaymath}
 \mathnormal{p}_{\mathnormal{j}} \leq \frac{\mathnormal{f}_{\mathnormal{j}}}{\mathnormal{f}_{1}} \leq 2\mathnormal{j}^{4}\mathnormal{e}^{-\mathnormal{t}(\mathnormal{j}^{2}-1)},
 \qquad |\lambda_{\mathnormal{j}}-\lambda_{1}|\leq 2\mathnormal{t}(\mathnormal{j}^{2}-1)+2 \leq 2tj^{2}.
\end{displaymath}
The{ }variance{ }is{ }consequently{ }at{ }most
\begin{displaymath}
 8\mathnormal{t}^{2}\sum_{\mathnormal{j}\geq2} \mathnormal{j}^{8}\mathnormal{e}^{-\mathnormal{t}(\mathnormal{j}^{2}-1)}
 \leq72\sum_{\mathnormal{j}\geq2} \mathnormal{j}^{8}\mathnormal{e}^{-3(\mathnormal{j}^{2}-1)}.
\end{displaymath}
Each{ }term{ }decreases{ }with{ }\begin{math}\mathnormal{t}\end{math}{ }on{ }\begin{math}[3,\infty)\end{math}.{ }In{ }this{ }last{ }series
successive{ }terms{ }have{ }ratio{ }at{ }most{ }\begin{math}(3/2)^{8}\mathnormal{e}^{-15} < 1/50000\end{math}.
Using{ }\begin{math}\mathnormal{e} > 8/3\end{math},{ }the{ }whole{ }bound{ }is{ }strictly{ }less{ }than
\begin{displaymath}
 \frac{72 \cdot 2^{8}(3/8)^{9}}{1-1/50000} < 3.
\end{displaymath}
Subtract{ }this{ }from{ }the{ }two{ }bounds{ }for{ }\begin{math}-\lambda'_{\mathnormal{j}}\end{math}{ }and{ }use{ }evenness.
\end{proof}

\begin{theorem}\label{th:interval}
For{ }every{ }\begin{math}\mathnormal{n}\geq0\end{math},
\begin{displaymath}
 \int_{\mathbb{R}}\mathnormal{v}^{2} \mathcal{K}_{\mathnormal{n}}(\mathnormal{v})\,\mathrm{d} \mathnormal{v} < \mathnormal{M}_{\mathnormal{n}}/8,\qquad
 \mathcal{L}_{\mathnormal{n}}(\mathnormal{x}) > \mathnormal{M}_{\mathnormal{n}}(1-\mathnormal{x}^{2}/16)\quad(\mathnormal{x}\neq0).
\end{displaymath}
In{ }particular{ }every{ }coefficient{ }is{ }strictly{ }positive{ }on{ }\begin{math}[-4,4]\end{math}.
\end{theorem}
\begin{proof}
Put{ }\begin{math}\mathnormal{H}(\mathnormal{u}) = \int_{\mathbb{R}} \mathnormal{h}_{\mathnormal{u}}(\mathnormal{v})\,\mathrm{d} \mathnormal{v}\end{math}{ }and{ }\begin{math}\Psi_{\mathnormal{u}} = -\log \mathnormal{h}_{\mathnormal{u}}\end{math}.{ }By{ }the
lemma{ }and{ }convexity{ }of{ }\begin{math}\mathnormal{e}^{2|\mathnormal{u}|}\end{math},
\begin{displaymath}
 \Psi_{\mathnormal{u}}''(\mathnormal{v}) > \mathnormal{D}(\mathnormal{u}),\qquad \mathnormal{D}(\mathnormal{u}) = \max\{8,\ 2\pi \mathnormal{e}^{2|\mathnormal{u}|}-3/2\}.
\end{displaymath}
Indeed{ }the{ }second{ }derivative{ }is{ }one{ }quarter{ }of{ }the{ }sum{ }of
\begin{math}-(\log\phi)''\end{math}{ }at{ }\begin{math}\mathnormal{u}+\mathnormal{v}/2\end{math}{ }and{ }\begin{math}\mathnormal{u}-\mathnormal{v}/2\end{math}.{ }As{ }\begin{math}\Psi'_{\mathnormal{u}}(0) = 0\end{math},
\begin{math}\mathnormal{v}\Psi'_{\mathnormal{u}}(\mathnormal{v}) > \mathnormal{D}(\mathnormal{u})\mathnormal{v}^{2}\end{math}{ }for{ }\begin{math}\mathnormal{v}\neq0\end{math}.{ }Integration{ }by{ }parts{ }gives
\begin{equation}\label{th:conditionalvariance}
 \NumberedFormula{\mathnormal{H}(\mathnormal{u}) = -\int_{\mathbb{R}} \mathnormal{v} \mathnormal{h}_{\mathnormal{u}}'(\mathnormal{v})\,\mathrm{d} \mathnormal{v}
     > \mathnormal{D}(\mathnormal{u})\int_{\mathbb{R}} \mathnormal{v}^{2}\mathnormal{h}_{\mathnormal{u}}(\mathnormal{v})\,\mathrm{d} \mathnormal{v} .}
\end{equation}
The{ }boundary{ }terms{ }vanish{ }by{ }the{ }decay{ }of{ }\begin{math}\phi\end{math}.{ }Multiply{ }by
\begin{math}4^{\mathnormal{n}}\mathnormal{u}^{2\mathnormal{n}}/(2\mathnormal{n})!\end{math}{ }and{ }integrate.{ }The{ }bound{ }on{ }the{ }cosine{ }integral
now{ }follows{ }from{ }\begin{math}\cos(xv)\geq1-\mathnormal{x}^{2}\mathnormal{v}^{2}/2\end{math}.
\end{proof}

\subsection{An explicit estimate at large orders}

The{ }weight{ }\begin{math}\mathnormal{u}^{2\mathnormal{n}}\end{math}{ }places{ }an{ }increasing{ }share{ }of{ }the{ }mass{ }where
the{ }curvature{ }bound{ }in{ }\eqref{th:conditionalvariance} is{ }large.
It{ }is{ }useful{ }to{ }keep{ }a{ }lower{ }bound{ }relative{ }to{ }the{ }central{ }value.

\begin{theorem}\label{th:explicit}
If{ }\begin{math}\mathnormal{X}\geq4\end{math}{ }and{ }\begin{math}\mathnormal{n}\geq10\mathnormal{X}^{2}\log \mathnormal{X}\end{math},{ }then
\begin{displaymath}
 \mathcal{L}_{\mathnormal{n}}(\mathnormal{x}) > \tfrac{9}{16}\mathnormal{M}_{\mathnormal{n}}\qquad (|\mathnormal{x}|\leq \mathnormal{X}).
\end{displaymath}
\end{theorem}
\begin{proof}
Normalize{ }\begin{math}\mathnormal{u}^{2\mathnormal{n}}\mathnormal{H}(\mathnormal{u})\,\mathrm{d} \mathnormal{u}\end{math}{ }to{ }a{ }probability{ }measure{ }\begin{math}\nu_{\mathnormal{n}}\end{math}.
By{ }\eqref{th:conditionalvariance},
\begin{displaymath}
 \frac{1}{\mathnormal{M}_{\mathnormal{n}}}\int_{\mathbb{R}}\mathnormal{v}^{2}\mathcal{K}_{\mathnormal{n}}(\mathnormal{v})\,\mathrm{d} \mathnormal{v}
 < \int_{\mathbb{R}}\mathnormal{D}(\mathnormal{u})^{-1}\,\mathrm{d}\nu_{\mathnormal{n}}(\mathnormal{u}).
\end{displaymath}
Set{ }\begin{math}\mathnormal{U} = \log(\mathnormal{X}/2)\end{math}{ }and{ }\begin{math}\mathnormal{p} = \nu_{\mathnormal{n}}([-\mathnormal{U},\mathnormal{U}])\end{math}.{ }The{ }unweighted{ }mass
\begin{math}\int_{\mathbb{R}}\mathnormal{H}(\mathnormal{u})\,\mathrm{d} \mathnormal{u} = \mathnormal{F}(0)^{2}\end{math}{ }is{ }less{ }than{ }\begin{math}1/4\end{math}.{ }For{ }a{ }lower
estimate{ }on{ }the{ }normalising{ }integral,{ }restrict{ }\begin{math}\mathnormal{u},\mathnormal{v}\end{math}{ }to
\begin{displaymath}
 \mathnormal{U}+1/4 \leq \mathnormal{u} \leq \mathnormal{U}+3/8,\qquad |\mathnormal{v}|\leq1/4 .
\end{displaymath}
Both{ }arguments{ }of{ }\begin{math}\phi\end{math}{ }lie{ }between{ }\begin{math}0\end{math}{ }and{ }\begin{math}\mathnormal{U}+1/2\end{math}.{ }By{ }the{ }first
term{ }of{ }\eqref{th:phi} each{ }factor{ }is{ }at{ }least
\begin{math}\mathnormal{b}\exp(-\pi eX^{2}/4)\end{math},{ }with{ }\begin{math}\mathnormal{b} = 4\pi^{2}-6\pi > 2\end{math}.{ }The{ }rectangle{ }has
area{ }\begin{math}1/16\end{math}.{ }Hence
\begin{displaymath}
 \mathnormal{p} < \frac{4}{\mathnormal{b}^{2}}\exp(\pi eX^{2}/2)
       \left(1+\frac{1}{4\mathnormal{U}}\right)^{-2\mathnormal{n}}.
\end{displaymath}
Since{ }\begin{math}\log(1+1/(4\mathnormal{U})) \geq 1/(4\mathnormal{U}+1) > 1/(4\log \mathnormal{X})\end{math}{ }and{ }\begin{math}\pi \mathnormal{e} < 9\end{math},
we{ }obtain{ }\begin{math}\mathnormal{p} < \mathnormal{e}^{-\mathnormal{X}^{2}/2} < \mathnormal{X}^{-2}\end{math}.{ }For{ }\begin{math}|\mathnormal{u}| > \mathnormal{U}\end{math}{ }one{ }has
\begin{math}\mathnormal{D}(\mathnormal{u}) > (\pi/2)\mathnormal{X}^{2}-3/2 > (4/3)\mathnormal{X}^{2}\end{math}.{ }The{ }right{ }side{ }of{ }the{ }moment
estimate{ }is{ }thus{ }at{ }most{ }\begin{math}3/(4\mathnormal{X}^{2})+\mathnormal{p}/8 < 7/(8\mathnormal{X}^{2})\end{math}.{ }Apply{ }the{ }same
cosine{ }inequality{ }once{ }more.
\end{proof}

\section{A direct theta estimate through height ten}
\label{sec:theta-strip}

For{ }small{ }heights{ }one{ }can{ }dispense{ }with{ }both{ }a{ }count{ }of
zeros{ }and{ }a{ }grid{ }of{ }sample{ }points.{ }The{ }curvature{ }bound{ }in
Lemma~\ref{th:curvature} allows{ }a{ }direct{ }estimate{ }of{ }the
cosine{ }integral,{ }uniform{ }in{ }the{ }real{ }part{ }of{ }\begin{math}\mathnormal{s}\end{math}.

\begin{theorem}\label{th:ten}
Throughout{ }\begin{math}0 \leq \sigma\leq1\end{math},{ }\begin{math}|\mathnormal{t}|\leq10\end{math},{ }one{ }has
\begin{displaymath}
                   \Re\xi(\sigma+it) > 10^{-5}.
\end{displaymath}
In{ }particular{ }\begin{math}\mathnormal{A}_{10} > 10^{-5}\end{math}.
\end{theorem}

\begin{proof}
We{ }use{ }\eqref{th:fourier} and{ }Lemma~\ref{th:curvature}.
Put{ }\begin{math}\mathnormal{d} = \sigma-1/2\end{math},{ }\begin{math}\mathnormal{h}(\mathnormal{u}) = \phi(\mathnormal{u})\cosh(du)\end{math}{ }and{ }\begin{math}\mathnormal{a} = 63/4\end{math}.{ }The{ }real
part{ }sought{ }is{ }\begin{math}\int_{\mathbb{R}}\mathnormal{h}(\mathnormal{u})\cos(tu)\,du\end{math}.
Since{ }\begin{math}(\log\cosh(du))''\leq \mathnormal{d}^{2}\leq1/4\end{math},{ }we{ }have
\begin{math}-(\log \mathnormal{h})'' > \mathnormal{a}\end{math}.{ }Thus{ }\begin{math}\mathnormal{q}(\mathnormal{u}) = \mathnormal{e}^{au^{2}/2}\mathnormal{h}(\mathnormal{u})\end{math}{ }decreases{ }on
\begin{math}\mathnormal{u}\geq0\end{math}{ }by{ }evenness.{ }Writing
\begin{math}\mathnormal{q}(\mathnormal{u}) = \int_{0}^{\mathnormal{q}(0)}\mathbf{1}_{\{\mathnormal{q}(\mathnormal{u}) > \mathnormal{v}\}}\,dv\end{math}
expresses{ }the{ }required{ }cosine{ }integral{ }as{ }a{ }positive{ }mixture{ }of
integrals{ }of{ }a{ }Gaussian{ }over{ }symmetric{ }intervals.{ }Absolute
integrability{ }of{ }\begin{math}\mathnormal{h}\end{math}{ }permits{ }Fubini's{ }theorem.

After{ }rescaling,{ }the{ }sign{ }on{ }each{ }such{ }interval{ }is{ }the{ }sign{ }of
\begin{displaymath}
 \mathnormal{I}(\mathnormal{R}) = \int_{0}^{\mathnormal{R}} \mathnormal{e}^{-\mathnormal{w}^{2}/2}\cos(cw)\,dw,\qquad
 \mathnormal{c} = |\mathnormal{t}|/\sqrt{\mathnormal{a}} \leq \mathnormal{c}_{10}: = 20/\sqrt{63}.
\end{displaymath}
For{ }\begin{math}\mathnormal{c} = 0\end{math}{ }the{ }integrand{ }is{ }positive.{ }For{ }\begin{math}\mathnormal{c} > 0\end{math}{ }the{ }first
local{ }minimum{ }is{ }at{ }\begin{math}\mathnormal{R}_{0} = 3\pi/(2\mathnormal{c})\end{math}.{ }Every{ }later{ }local
minimum{ }is{ }larger.{ }In{ }the{ }interval{ }between{ }two{ }minima{ }the
positive{ }half{ }wave{ }comes{ }first{ }and{ }the{ }Gaussian{ }is{ }strictly
decreasing.{ }It{ }will{ }therefore{ }suffice{ }to{ }bound{ }\begin{math}\mathnormal{I}(\mathnormal{R}_{0})\end{math}
and{ }the{ }integral{ }close{ }to{ }the{ }origin.

Since{ }\begin{math}\cos(\mathnormal{c}(\mathnormal{R}_{0}+\mathnormal{v})) = \sin(cv)\end{math},{ }integration{ }over{ }the{ }positive{ }half
waves{ }gives{ }the{ }upper{ }bound
\begin{displaymath}\begin{aligned}
 \int_{\mathnormal{R}_{0}}^{\infty}\mathnormal{e}^{-\mathnormal{w}^{2}/2}\cos(cw)\,dw
 &\leq \mathnormal{e}^{-\mathnormal{R}_{0}^{2}/2}\int_{0}^{\infty} \mathnormal{e}^{-\mathnormal{R}_{0}\mathnormal{v}}\max(\sin(cv),0)\,dv\\
 &= \mathnormal{e}^{-\mathnormal{R}_{0}^{2}/2}\frac{\mathnormal{c}}{(\mathnormal{c}^{2}+\mathnormal{R}_{0}^{2})(1-\mathnormal{e}^{-\pi \mathnormal{R}_{0}/\mathnormal{c}})}.
\end{aligned}\end{displaymath}
The{ }equality{ }follows{ }by{ }integrating{ }the{ }first{ }positive{ }half{ }wave{ }and
summing{ }its{ }geometric{ }translates.{ }To{ }compare{ }this{ }bound{ }with{ }the
full{ }half-line{ }integral{ }\begin{math}\sqrt{\pi/2}\,\mathnormal{e}^{-\mathnormal{c}^{2}/2}\end{math},{ }it{ }suffices{ }that
\begin{displaymath}
 \mathnormal{e}^{(\mathnormal{c}^{2}-\mathnormal{R}_{0}^{2})/2}\frac{\mathnormal{c}}{\mathnormal{c}^{2}+\mathnormal{R}_{0}^{2}}
 < \sqrt{\pi/2}\,(1-\mathnormal{e}^{-\pi \mathnormal{R}_{0}/\mathnormal{c}}).
\end{displaymath}
It{ }remains{ }to{ }compare{ }two{ }numerical{ }bounds.{ }From{ }\begin{math}\pi > 157/50\end{math}{ }and
\begin{math}\mathnormal{c}^{2}\leq400/63\end{math}{ }one{ }gets{ }\begin{math}\mathnormal{R}_{0}^{2} > 220/63\end{math}{ }and
\begin{math}\pi \mathnormal{R}_{0}/\mathnormal{c} > 16/7\end{math}.{ }Therefore{ }\begin{math}(\mathnormal{c}^{2}-\mathnormal{R}_{0}^{2})/2 < 10/7\end{math}.{ }Further,
\begin{math}\mathnormal{c}/(\mathnormal{c}^{2}+\mathnormal{R}_{0}^{2}) = \mathnormal{c}^{3}/(\mathnormal{c}^{4}+(3\pi/2)^{2})\end{math}{ }increases{ }up{ }to{ }\begin{math}\mathnormal{c}_{10}\end{math},{ }as
\begin{math}\mathnormal{c}_{10}^{4} < 3(3\pi/2)^{2}\end{math}.{ }Its{ }value{ }there{ }is{ }less{ }than
\begin{math}(253/100)/(620/63) < 13/50\end{math}.{ }The{ }exponential{ }series{ }gives
\begin{math}8/3 < \mathnormal{e} < 11/4\end{math}{ }and
\begin{math}\mathnormal{e}^{3/7}\leq1+3/7+(3/7)^{2}/(2(1-1/7)) = 43/28\end{math}.
It{ }follows{ }that{ }\begin{math}\mathnormal{e}^{10/7} < 17/4\end{math}{ }and
\begin{math}\mathnormal{e}^{16/7} > (8/3)^{2}(1+2/7) > 9\end{math}.{ }The{ }desired{ }inequality{ }follows{ }from
\begin{displaymath}
 (17/4)(13/50) < (5/4)(8/9),
 \qquad \sqrt{\pi/2} > 5/4.
\end{displaymath}
Keeping{ }the{ }difference{ }in{ }this{ }last{ }comparison{ }gives
\begin{displaymath}\begin{aligned}
 \mathnormal{I}(\mathnormal{R}_{0})&> \mathnormal{e}^{-\mathnormal{c}^{2}/2}
     \left(\frac{5}{4}-\frac{17}{4}\frac{13}{50}\frac{9}{8}\right)\\
        &= \frac{11}{1600}\mathnormal{e}^{-\mathnormal{c}^{2}/2}
          > \frac{11}{102400},
\end{aligned}\end{displaymath}
since{ }\begin{math}\mathnormal{c}^{2}/2 < 4\end{math}{ }and{ }\begin{math}\mathnormal{e}^{4} < (11/4)^{4} < 64\end{math}.
For{ }\begin{math}0 \leq \mathnormal{w}\leq1/4\end{math}{ }both{ }\begin{math}\mathnormal{e}^{-\mathnormal{w}^{2}/2}\end{math}{ }and
\begin{math}\cos(cw)\geq1-\mathnormal{c}^{2}\mathnormal{w}^{2}/2\end{math}{ }exceed{ }\begin{math}1/2\end{math}.{ }Thus{ }\begin{math}\mathnormal{I}(1/4) > 1/16\end{math}.
Comparison{ }of{ }the{ }successive{ }minima,{ }with{ }the{ }case{ }\begin{math}\mathnormal{c} = 0\end{math}
included{ }by{ }monotonicity,{ }proves
\begin{displaymath}
 \mathnormal{I}(\mathnormal{R}) > 0\quad(\mathnormal{R} > 0),\qquad
 \mathnormal{I}(\mathnormal{R}) > \frac{11}{102400}\quad(\mathnormal{R}\geq1/4).
\end{displaymath}

It{ }remains{ }to{ }determine{ }how{ }much{ }of{ }the{ }integral{ }comes{ }from
intervals{ }of{ }rescaled{ }radius{ }at{ }least{ }\begin{math}1/4\end{math}.{ }Put
\begin{math}\mathnormal{u}_{0} = 1/(4\sqrt{\mathnormal{a}}) < 1/14\end{math}.{ }Then
\begin{math}3 < \pi \mathnormal{e}^{2\mathnormal{u}_{0}} < (22/7)(7/6) < 4\end{math},{ }using
\begin{math}\mathnormal{e}^{1/7} < 1/(1-1/7)\end{math}.{ }The{ }first{ }summand{ }of{ }\eqref{th:phi}
alone{ }gives
\begin{displaymath}
             \mathnormal{q}(\mathnormal{u}_{0}) \geq \phi(\mathnormal{u}_{0}) > 18\mathnormal{e}^{-4} > 1/4.
\end{displaymath}
For{ }every{ }\begin{math}0 < \mathnormal{v} < \mathnormal{q}(\mathnormal{u}_{0})\end{math}{ }the{ }interval{ }on{ }which{ }\begin{math}\mathnormal{q}(\mathnormal{u}) > \mathnormal{v}\end{math}
contains{ }\begin{math}[-\mathnormal{u}_{0},\mathnormal{u}_{0}]\end{math}.{ }Its{ }rescaled{ }radius{ }is{ }at{ }least
\begin{math}1/4\end{math},{ }and{ }the{ }other{ }intervals{ }all{ }contribute{ }positively.
Consequently
\begin{displaymath}
 \Re\xi(\sigma+it) >
       \frac{2}{\sqrt{\mathnormal{a}}}\,\frac{1}{4}\,\frac{11}{102400}
            > 10^{-5}.
\end{displaymath}
The{ }assertion{ }for{ }\begin{math}\mathnormal{A}_{10}\end{math}{ }follows{ }by{ }compactness.
\end{proof}

\subsection{Counting both the zeros and the sign changes through height 281}
\label{sec:281}

Here{ }we{ }prove{ }\eqref{eq:firstfloor} for{ }\begin{math}5 \leq \mathnormal{n}\leq280\end{math}{ }directly.
The{ }following{ }calculation{ }uses{ }no{ }precomputed{ }zero{ }ordinates.
The{ }ordinates{ }in{ }the{ }table{ }are{ }arguments{ }at{ }which{ }we{ }evaluate
a{ }finite{ }cosine{ }sum.

\paragraph{The zero count.}
Put{ }\begin{math}\mathnormal{T} = 281\end{math}{ }and{ }define{ }the{ }continuous{ }phase
\begin{displaymath}
 \vartheta(\mathnormal{t}) = \Im\log\Gamma(1/4+it/2)-(\mathnormal{t}/2)\log\pi,\qquad
 \mathnormal{Z}(\mathnormal{t}) = \mathnormal{e}^{\mathnormal{i}\vartheta(\mathnormal{t})}\zeta(1/2+it),
\end{displaymath}
taking{ }the{ }real{ }logarithm{ }of{ }gamma{ }on{ }the{ }positive{ }real{ }axis.
The{ }functional{ }equation{ }gives{ }a{ }real{ }continuous{ }\begin{math}\mathnormal{Z}(\mathnormal{t})\end{math}.
If{ }\begin{math}\Re\zeta(\sigma+iT) > 0\end{math}{ }on{ }\begin{math}1/2 \leq \sigma\leq2\end{math},{ }the{ }number
of{ }nontrivial{ }zeros{ }with{ }\begin{math}0 < \Im\rho < \mathnormal{T}\end{math},{ }counted{ }with{ }multiplicities,
is{ }the{ }nearest{ }integer{ }to{ }\begin{math}1+\vartheta(\mathnormal{T})/\pi\end{math}.

Indeed{ }the{ }boundary{ }of{ }\begin{math}[-1,2]+\mathnormal{i}[0,\mathnormal{T}]\end{math}{ }contains{ }no{ }zero{ }of{ }\begin{math}\xi\end{math}.
On{ }the{ }bottom{ }use{ }the{ }alternating{ }series{ }in{ }the{ }open{ }strip{ }and
reflection.{ }On{ }the{ }right{ }\begin{math}\Re\zeta(2+it)\geq2-\zeta(2) > 0\end{math}.
The{ }top{ }left{ }and{ }the{ }left{ }side{ }follow{ }by{ }symmetry{ }of{ }\begin{math}\xi\end{math}.
Along{ }the{ }half-boundary{ }from{ }\begin{math}1/2\end{math}{ }to{ }\begin{math}2\end{math},{ }to{ }\begin{math}2+iT\end{math},{ }then{ }to
\begin{math}1/2+iT\end{math},{ }the{ }change{ }of{ }argument{ }of{ }\begin{math}\xi\end{math}{ }is
\begin{math}\pi+\vartheta(\mathnormal{T})+\arg\zeta(1/2+iT)\end{math}.{ }The{ }real{ }part{ }of{ }the
zeta{ }function{ }stays{ }positive{ }on{ }the{ }last{ }two{ }segments,{ }and{ }the
continuous{ }arguments{ }of{ }\begin{math}\mathnormal{s}\end{math}{ }and{ }\begin{math}\mathnormal{s}-1\end{math}{ }add{ }to{ }\begin{math}\pi\end{math}{ }at{ }the{ }end.
The{ }other{ }half{ }gives{ }the{ }same{ }change{ }by{ }reflection{ }and{ }conjugation.
The{ }argument{ }principle{ }now{ }proves{ }the{ }count,{ }since{ }the{ }last{ }argument
has{ }absolute{ }value{ }less{ }than{ }\begin{math}\pi/2\end{math}.

\paragraph{Two bounds for the finite calculation.}
For{ }\begin{math}18 \leq \mathnormal{t}\leq281\end{math},{ }write
\begin{displaymath}
 \vartheta_{0}(\mathnormal{t}) = \frac{\mathnormal{t}}{2}\left(\log\frac{\mathnormal{t}}{2\pi}-1\right)-\frac\pi8,
 \qquad \mathnormal{M} = \left\lceil\frac{\mathnormal{t}+7}{2}\right\rceil .
\end{displaymath}
Uniformly{ }for{ }\begin{math}1/2 \leq \sigma\leq2\end{math},{ }\begin{math}\mathnormal{s} = \sigma+it\end{math},{ }we{ }have
\begin{displaymath}
 |\vartheta(\mathnormal{t})-\vartheta_{0}(\mathnormal{t})| < 1/\mathnormal{t},\qquad
 \sqrt{\mathnormal{M}}\left|\zeta(\mathnormal{s})-\sum_{\mathnormal{k} = 1}^{\mathnormal{M}} \mathnormal{k}^{-\mathnormal{s}}\right| < \frac{3}{2} .
\end{displaymath}
Here{ }are{ }the{ }remainder{ }calculations.{ }For{ }\begin{math}\Re \mathnormal{z} > 0\end{math}{ }the
Euler-Maclaurin{ }formula{ }for{ }\begin{math}\log\Gamma(\mathnormal{z})\end{math}{ }after{ }the{ }main{ }term
\begin{math}(\mathnormal{z}-1/2)\log \mathnormal{z}-\mathnormal{z}+\tfrac{1}{2}\log(2\pi)\end{math}{ }leaves
\begin{displaymath}
 \frac{1}{12\mathnormal{z}}-\frac{1}{2}\int_{0}^{\infty}
               \frac{\mathnormal{B}_{2}(\{\mathnormal{u}\})}{(\mathnormal{z}+\mathnormal{u})^{2}}\,\mathrm{d} \mathnormal{u} .
\end{displaymath}
This{ }follows{ }by{ }applying{ }the{ }summation{ }formula{ }to{ }\begin{math}\log(\mathnormal{z}+\mathnormal{u})\end{math}
in{ }the{ }finite{ }product{ }for{ }gamma{ }and{ }letting{ }the{ }upper{ }limit{ }increase.
Here{ }\begin{math}\mathnormal{B}_{2}(\mathnormal{v}) = \mathnormal{v}^{2}-\mathnormal{v}+1/6\end{math}.{ }At{ }\begin{math}\mathnormal{z} = 1/4+it/2\end{math}{ }the{ }modulus{ }is{ }at{ }most
\begin{math}(2+\pi)/(12\mathnormal{t})\end{math}.{ }In{ }replacing{ }\begin{math}\log|\mathnormal{z}|\end{math}{ }by{ }\begin{math}\log(\mathnormal{t}/2)\end{math}{ }and
\begin{math}\arg \mathnormal{z}\end{math}{ }by{ }\begin{math}\pi/2\end{math}{ }the{ }two{ }additional{ }phase{ }errors{ }are{ }at{ }most
\begin{math}1/(16\mathnormal{t})\end{math}{ }and{ }\begin{math}1/(8\mathnormal{t})\end{math},{ }respectively.{ }Their{ }sum{ }with{ }the
remainder{ }is{ }less{ }than{ }\begin{math}1/\mathnormal{t}\end{math}.

For{ }the{ }second{ }bound{ }let{ }\begin{math}(\mathnormal{s})_{\mathnormal{i}} = \mathnormal{s}(\mathnormal{s}+1)\cdots(\mathnormal{s}+\mathnormal{i}-1)\end{math}.
Euler-Maclaurin{ }summation{ }on{ }the{ }tail{ }gives
\begin{displaymath}\begin{aligned}
 \zeta(\mathnormal{s})-\sum_{\mathnormal{k} = 1}^{\mathnormal{M}} \mathnormal{k}^{-\mathnormal{s}}
 &= \mathnormal{M}^{-\mathnormal{s}}\left\{\frac{\mathnormal{M}}{\mathnormal{s}-1}-\frac{1}{2}+\frac{\mathnormal{s}}{12\mathnormal{M}}
          -\frac{(\mathnormal{s})_{3}}{720\mathnormal{M}^{3}}+\frac{(\mathnormal{s})_{5}}{30240\mathnormal{M}^{5}}\right\}\\
 &\quad-\frac{(\mathnormal{s})_{6}}{720}
                \int_{\mathnormal{M}}^{\infty} \mathnormal{B}_{6}(\{\mathnormal{u}\})\mathnormal{u}^{-\mathnormal{s}-6}\,\mathrm{d} \mathnormal{u} .
\end{aligned}\end{displaymath}
The{ }identity{ }extends{ }from{ }\begin{math}\Re \mathnormal{s} > 1\end{math}{ }by{ }the{ }convergent{ }integral.
On{ }\begin{math}[0,1]\end{math}{ }one{ }has{ }\begin{math}|\mathnormal{B}_{6}(\mathnormal{v})|\leq1/42\end{math}.{ }Indeed{ }with{ }\begin{math}\mathnormal{u} = \mathnormal{v}(1-\mathnormal{v})\end{math}
the{ }polynomial{ }is{ }\begin{math}1/42-\mathnormal{u}^{2}/2-\mathnormal{u}^{3}\end{math}{ }and{ }\begin{math}0 \leq \mathnormal{u}\leq1/4\end{math}.
Since{ }\begin{math}\mathnormal{M}/\mathnormal{t}\leq3/4\end{math},{ }\begin{math}\mathnormal{M}\leq144\end{math}{ }and{ }\begin{math}|\mathnormal{s}+\mathnormal{i}|\leq \mathnormal{t}+7\leq2\mathnormal{M}\end{math}
for{ }integer{ }\begin{math}0 \leq \mathnormal{i}\leq5\end{math},{ }the{ }scaled{ }error{ }is{ }at{ }most
\begin{displaymath}
 \frac{3}{4}+\frac{1}{2}+\frac{2}{12}+\frac{8}{720}
       +\frac{32}{30240}\left(1+\frac{576}{11}\right) < \frac{3}{2}.
\end{displaymath}

\paragraph{The sign comparisons.}
For{ }\begin{math}\mathnormal{t} = \mathnormal{t}_{\mathnormal{j}}\end{math}{ }put{ }\begin{math}\mathnormal{P}_{\mathnormal{j}} = \sum_{\mathnormal{k} = 1}^{\mathnormal{M}}\sqrt{\mathnormal{M}/\mathnormal{k}}\cos(\mathnormal{t}_{\mathnormal{j}}\log \mathnormal{k})\end{math}.
Each{ }row{ }gives{ }nine{ }consecutive{ }values{ }of{ }\begin{math}8\mathnormal{t}_{\mathnormal{j}}\end{math}{ }starting{ }at
the{ }displayed{ }index.{ }The{ }last{ }two{ }columns{ }give{ }upper{ }bounds{ }on
\begin{math}|\vartheta_{0}(\mathnormal{t}_{\mathnormal{j}})-\mathnormal{j}\pi|\end{math}{ }and{ }lower{ }bounds{ }on{ }\begin{math}\mathnormal{P}_{\mathnormal{j}}\end{math}{ }for{ }that
row,{ }with{ }both{ }columns{ }multiplied{ }by{ }\begin{math}1000\end{math}.
\begin{center}
\begingroup
\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{r|rrrrrrrrr|rr}
\toprule
\begin{math}\mathnormal{j}\end{math} & \multicolumn{9}{c|}{Eight times the sample height} &
\multicolumn{1}{c}{Phase} & \multicolumn{1}{c}{Sum}\\
\midrule
0 & 144 & 185 & 223 & 254 & 282 & 314 & 338 & 365 & 392 & 297 & 3992\\
9 & 414 & 438 & 461 & 482 & 505 & 528 & 547 & 567 & 589 & 234 & 3199\\
18 & 610 & 628 & 649 & 670 & 688 & 705 & 726 & 746 & 763 & 349 & 3886\\
27 & 781 & 800 & 818 & 837 & 852 & 871 & 891 & 906 & 923 & 351 & 1676\\
36 & 941 & 959 & 976 & 990 & 1008 & 1026 & 1043 & 1058 & 1074 & 379 & 4612\\
45 & 1092 & 1110 & 1123 & 1139 & 1156 & 1173 & 1189 & 1204 & 1218 & 421 & 2685\\
54 & 1236 & 1253 & 1266 & 1282 & 1298 & 1313 & 1330 & 1345 & 1357 & 467 & 3496\\
63 & 1374 & 1392 & 1405 & 1420 & 1434 & 1449 & 1466 & 1482 & 1493 & 498 & 2324\\
72 & 1508 & 1524 & 1540 & 1554 & 1568 & 1581 & 1597 & 1613 & 1627 & 354 & 7127\\
81 & 1639 & 1655 & 1670 & 1684 & 1699 & 1712 & 1725 & 1741 & 1757 & 472 & 7432\\
90 & 1769 & 1783 & 1797 & 1811 & 1826 & 1840 & 1853 & 1865 & 1881 & 469 & 2652\\
99 & 1896 & 1909 & 1922 & 1936 & 1949 & 1964 & 1980 & 1991 & 2004 & 590 & 6104\\
108 & 2018 & 2032 & 2047 & 2059 & 2073 & 2084 & 2099 & 2114 & 2128 & 498 & 5799\\
117 & 2139 & 2153 & 2166 & 2180 & 2194 & 2208 & 2219 & 2231 & 2248 & 518 & 4875\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
In{ }addition,{ }at{ }\begin{math}\mathnormal{T} = \mathnormal{t}_{125}\end{math}{ }each{ }of{ }the{ }\begin{math}144\end{math}{ }partial{ }sums
\begin{math}\sum_{\mathnormal{k} \leq \mathnormal{h}}\sqrt{144/\mathnormal{k}}\cos(\mathnormal{T}\log \mathnormal{k})\end{math}{ }exceeds{ }\begin{math}11\end{math}.
For{ }the{ }horizontal{ }segment,{ }multiply{ }the{ }summands{ }by{ }the
nonincreasing{ }weights{ }\begin{math}\mathnormal{k}^{1/2-\sigma}\end{math}.{ }Summation{ }by{ }parts
writes{ }the{ }result{ }as{ }a{ }convex{ }combination{ }of{ }the{ }partial{ }sums,
since{ }the{ }first{ }weight{ }is{ }one.{ }The{ }error{ }bound{ }\begin{math}3/2\end{math}{ }now{ }proves
\begin{math}\Re\zeta(\sigma+iT) > 0\end{math}{ }on{ }the{ }entire{ }segment.

\paragraph{Rational verification of the table.}
We{ }give{ }the{ }rounding{ }rules{ }so{ }that{ }every{ }comparison{ }can{ }be{ }made
with{ }integers.{ }Put{ }\begin{math}\mathnormal{Q}_{*} = 10^{15}\end{math},{ }\begin{math}[\mathnormal{v}]_{*} = \lfloor \mathnormal{Q}_{*}\mathnormal{v}\rfloor/\mathnormal{Q}_{*}\end{math}
and{ }\begin{math}\pi_{*} = 3141592653589793/\mathnormal{Q}_{*}\end{math}.{ }The{ }bounds
\begin{math}0 < \pi-\pi_{*} < 1/\mathnormal{Q}_{*}\end{math}{ }follow{ }from
\begin{math}\pi = 16\arctan(1/5)-4\arctan(1/239)\end{math},{ }using{ }fourteen{ }terms{ }and
the{ }first{ }omitted{ }term{ }in{ }each{ }alternating{ }series.{ }The{ }identity
itself{ }follows{ }from{ }the{ }tangent{ }addition{ }formula{ }with{ }angles{ }in
the{ }first{ }quadrant.

For{ }each{ }required{ }logarithm{ }write{ }\begin{math}\mathnormal{x} = 2^{\mathnormal{a}}\mathnormal{v}\end{math},{ }\begin{math}1 \leq \mathnormal{v} < 2\end{math},
\begin{math}0 \leq \mathnormal{a}\leq7\end{math}.{ }Use
\begin{displaymath}
 \mathnormal{L}(\mathnormal{x}) = [\mathnormal{a}\,\mathnormal{l}(2)+\mathnormal{l}(\mathnormal{v})]_{*},\qquad
 \mathnormal{l}(\mathnormal{v}) = 2\sum_{\mathnormal{i} = 0}^{15}\frac{((\mathnormal{v}-1)/(\mathnormal{v}+1))^{2\mathnormal{i}+1}}{2\mathnormal{i}+1}.
\end{displaymath}
The{ }omitted{ }tail{ }of{ }each{ }\begin{math}\mathnormal{l}\end{math}{ }is{ }at{ }most
\begin{math}2\cdot3^{-33}/(33(1-1/9))\end{math}.{ }Hence{ }\begin{math}|\mathnormal{L}(\mathnormal{x})-\log \mathnormal{x}| < 2/\mathnormal{Q}_{*}\end{math}.
For{ }the{ }phase{ }column{ }use
\begin{math}\mathnormal{t}_{\mathnormal{j}}(\mathnormal{L}(\mathnormal{t}_{\mathnormal{j}}/(2\pi_{*}))-1)/2-\pi_{*}/8-\mathnormal{j}\pi_{*}\end{math}.
For{ }the{ }sum{ }column{ }subtract{ }the{ }nearest{ }multiple{ }of{ }\begin{math}2\pi_{*}\end{math}
from{ }\begin{math}\mathnormal{t}_{\mathnormal{j}}\mathnormal{L}(\mathnormal{k})\end{math}{ }to{ }obtain{ }\begin{math}\mathnormal{y}\end{math}.{ }Replace{ }the{ }cosine{ }and{ }its{ }weight{ }by
\begin{displaymath}
 \left[\sum_{\mathnormal{i} = 0}^{12}\frac{(-1)^{\mathnormal{i}}\mathnormal{y}^{2\mathnormal{i}}}{(2\mathnormal{i})!}\right]_{*},
 \qquad \frac{\lfloor\sqrt{\lfloor \mathnormal{Q}_{*}^{2}\mathnormal{M}/\mathnormal{k}\rfloor}\rfloor}{\mathnormal{Q}_{*}}.
\end{displaymath}
The{ }multiple{ }has{ }index{ }at{ }most{ }\begin{math}230\end{math},{ }\begin{math}|\mathnormal{y}|\leq22/7\end{math},{ }and{ }the
cosine{ }remainder{ }is{ }bounded{ }by{ }\begin{math}(22/7)^{26}/26! < 10^{-13}\end{math}.
Thus{ }the{ }phase{ }error{ }is{ }less{ }than{ }\begin{math}10^{-11}\end{math}{ }and{ }the{ }sum{ }error,
even{ }with{ }all{ }\begin{math}144\end{math}{ }weights{ }bounded{ }by{ }\begin{math}12\end{math},{ }is{ }less{ }than{ }\begin{math}10^{-7}\end{math}.
The{ }table{ }includes{ }these{ }errors.{ }As{ }a{ }check,{ }for{ }\begin{math}\mathnormal{j} = 33\end{math}{ }the
height{ }is{ }\begin{math}891/8\end{math},{ }\begin{math}\mathnormal{M} = 60\end{math},{ }and{ }the{ }rounded{ }sum{ }lies{ }between
\begin{math}1676127/10^{6}\end{math}{ }and{ }\begin{math}1676128/10^{6}\end{math}.

\paragraph{Conclusion.}
The{ }phase{ }differs{ }from{ }\begin{math}\mathnormal{j}\pi\end{math}{ }by{ }less{ }than{ }\begin{math}3/5+1/18 < \pi/2\end{math},
and{ }each{ }cosine{ }sum{ }exceeds{ }\begin{math}3/2\end{math}.{ }Therefore
\begin{math}\Re\zeta(1/2+it_{\mathnormal{j}}) > 0\end{math}{ }and{ }\begin{math}\mathnormal{Z}(\mathnormal{t}_{\mathnormal{j}})\end{math}{ }has{ }sign{ }\begin{math}(-1)^{\mathnormal{j}}\end{math}.
Also{ }\begin{math}\mathnormal{Z}(0) = \zeta(1/2) < 0\end{math}{ }by{ }the{ }alternating{ }series.
This{ }gives{ }at{ }least{ }\begin{math}126\end{math}{ }distinct{ }zeros{ }on{ }the{ }line,{ }one{ }in{ }each
of{ }the{ }disjoint{ }open{ }intervals{ }with{ }endpoints
\begin{math}0,\mathnormal{t}_{0},\ldots,\mathnormal{t}_{125}\end{math}.{ }The{ }boundary{ }count{ }is{ }exactly{ }\begin{math}126\end{math}.
Every{ }zero{ }counted{ }is{ }therefore{ }simple{ }and{ }on{ }the{ }line.{ }The
horizontal{ }segment{ }excludes{ }a{ }zero{ }at{ }the{ }endpoint{ }height.
For{ }\begin{math}5 \leq \mathnormal{n}\leq280\end{math}{ }the{ }discs{ }in{ }Section~\ref{sec:largerexponent}
lie{ }below{ }height{ }\begin{math}281\end{math}{ }in{ }absolute{ }value.{ }By{ }conjugation{ }and{ }the
disc{ }estimate,{ }\eqref{eq:firstfloor} follows{ }throughout{ }this{ }range.

\section{Weil's formula on a finite interval}\label{sec:weil}

In{ }the{ }preceding{ }section{ }the{ }useful{ }test{ }function{ }was{ }a
Gaussian{ }restricted{ }to{ }an{ }interval.{ }We{ }now{ }take{ }the{ }indicator
of{ }an{ }interval{ }and{ }form{ }its{ }correlation{ }with{ }a{ }translate.
This{ }gives{ }a{ }triangular{ }weight{ }on{ }the{ }prime{ }powers.{ }To{ }see
the{ }cancellation{ }between{ }the{ }two{ }largest{ }terms{ }we{ }first
write{ }Weil's{ }formula{ }with{ }all{ }constants{ }in{ }place.

Let{ }\begin{math}\mathnormal{a} > 0\end{math}.{ }Extend{ }a{ }real{ }piecewise{ }smooth{ }function{ }\begin{math}\mathnormal{f}\end{math}{ }on{ }\begin{math}[-\mathnormal{a},\mathnormal{a}]\end{math}
by{ }zero.{ }We{ }require{ }finitely{ }many{ }pieces{ }with{ }bounded{ }derivatives
and{ }allow{ }jumps.{ }Write
\begin{displaymath}\begin{aligned}
 \mathnormal{T}_{\mathnormal{t}}\mathnormal{f}(\mathnormal{x})&= \mathnormal{f}(\mathnormal{x}-\mathnormal{t}),&
 \mathnormal{g}(\mathnormal{t})&= \int_{\mathbb{R}} \mathnormal{f}(\mathnormal{x})\mathnormal{f}(\mathnormal{x}-\mathnormal{t})\,\mathrm{d} \mathnormal{x},\\
 \mathnormal{L}_{\pm}(\mathnormal{f})&= \int_{\mathbb{R}} \mathnormal{f}(\mathnormal{x})\mathnormal{e}^{\pm \mathnormal{x}/2}\,\mathrm{d} \mathnormal{x},&
 \mathnormal{C}_{\mathnormal{f}}(\mathnormal{z})&= \int_{\mathbb{R}} \mathnormal{f}(\mathnormal{x})\mathnormal{e}^{zx}\,\mathrm{d} \mathnormal{x} .
\end{aligned}\end{displaymath}
Thus{ }\begin{math}\mathnormal{g}\end{math}{ }is{ }even,{ }\begin{math}\mathnormal{g}(0) = \|\mathnormal{f}\|_{2}^{2}\end{math},{ }and{ }\begin{math}\mathnormal{g}(\mathnormal{t}) = 0\end{math}{ }for
\begin{math}|\mathnormal{t}|\geq2\mathnormal{a}\end{math}.{ }Let{ }\begin{math}\Lambda(\mathnormal{r}) = \log \mathnormal{p}\end{math}{ }if{ }\begin{math}\mathnormal{r} = \mathnormal{p}^{\mathnormal{j}}\end{math}{ }with{ }\begin{math}\mathnormal{p}\end{math}{ }prime
and{ }\begin{math}\mathnormal{j}\geq1\end{math},{ }and{ }let{ }it{ }be{ }zero{ }otherwise.{ }Introduce
\begin{align}
 \mathnormal{c}_{0}&= \psi_{\Gamma}(1/4)-\log\pi,\qquad
 \mathnormal{w}(\mathnormal{t}) = \frac{2\mathnormal{e}^{-\mathnormal{t}/2}}{1-\mathnormal{e}^{-2\mathnormal{t}}},\notag\\
 \mathcal{D}(\mathnormal{f})&= \int_{0}^{\infty} \mathnormal{w}(\mathnormal{t})(\mathnormal{g}(0)-\mathnormal{g}(\mathnormal{t}))\,\mathrm{d} \mathnormal{t},\notag\\
 \mathcal{W}(\mathnormal{f})&= 2\mathnormal{L}_{+}(\mathnormal{f})\mathnormal{L}_{-}(\mathnormal{f})+\mathnormal{c}_{0}\mathnormal{g}(0)+\mathcal{D}(\mathnormal{f})
 -2\sum_{\mathnormal{r} < \mathnormal{e}^{2\mathnormal{a}}}\frac{\Lambda(\mathnormal{r})}{\sqrt{\mathnormal{r}}}\mathnormal{g}(\log \mathnormal{r}).
 \label{eq:weil}
\end{align}
Here{ }and{ }below{ }\begin{math}\psi_{\Gamma} = \Gamma'/\Gamma\end{math}.{ }The{ }identity
\begin{math}2(\mathnormal{g}(0)-\mathnormal{g}(\mathnormal{t})) = \|\mathnormal{f}-\mathnormal{T}_{\mathnormal{t}}\mathnormal{f}\|_{2}^{2}\end{math}{ }gives{ }nonnegativity{ }of{ }the
integrand{ }of{ }\begin{math}\mathcal{D}\end{math}.{ }It{ }also{ }gives{ }convergence{ }at{ }the
origin,{ }since{ }the{ }squared{ }norm{ }is{ }\begin{math}\mathnormal{O}_{\mathnormal{f}}(\mathnormal{t})\end{math}{ }as{ }\begin{math}\mathnormal{t}\downarrow0\end{math}.
One{ }sees{ }the{ }linear{ }term{ }by{ }separating{ }the{ }intervals{ }of{ }length
\begin{math}\mathnormal{t}\end{math}{ }adjacent{ }to{ }jumps.{ }Elsewhere{ }the{ }squared{ }difference{ }is
\begin{math}\mathnormal{O}_{\mathnormal{f}}(\mathnormal{t}^{2})\end{math}.

\begin{proposition}[Weil's explicit formula]\label{prop:weil}
With{ }\begin{math}\mathnormal{z}_{\rho} = \rho-1/2\end{math}{ }at{ }the{ }nontrivial{ }zeros,{ }one{ }has
\begin{equation}\label{eq:spectral}
 \NumberedFormula{\mathcal{W}(\mathnormal{f}) = \sum_{\rho} \mathnormal{C}_{\mathnormal{f}}(\mathnormal{z}_{\rho})\mathnormal{C}_{\mathnormal{f}}(-\mathnormal{z}_{\rho}).}
\end{equation}
The{ }sum{ }is{ }absolutely{ }convergent,{ }with{ }multiplicities.{ }Under{ }the
Riemann{ }hypothesis{ }each{ }summand{ }is{ }nonnegative.
\end{proposition}
\begin{proof}
We{ }give{ }the{ }contour{ }argument{ }for{ }the{ }stated{ }class{ }of{ }tests,{ }following
the classical explicit formula \cite{Weil,Edwards}. Let
\begin{displaymath}
 \mathnormal{V}(\mathnormal{z}) = \mathnormal{C}_{\mathnormal{f}}(\mathnormal{z})\mathnormal{C}_{\mathnormal{f}}(-\mathnormal{z}) = \int_{\mathbb{R}} \mathnormal{g}(\mathnormal{t})\mathnormal{e}^{zt}\,\mathrm{d} \mathnormal{t} .
\end{displaymath}
First{ }take{ }\begin{math}\mathnormal{f}\end{math}{ }smooth{ }of{ }compact{ }support{ }in{ }the{ }interval.
On{ }any{ }fixed{ }vertical{ }strip{ }\begin{math}\mathnormal{V}\end{math}{ }decreases{ }faster{ }than{ }every{ }inverse
power{ }of{ }the{ }ordinate.{ }Apply{ }the{ }residue{ }theorem{ }to
\begin{math}\mathnormal{V}(\mathnormal{s}-1/2)\xi'(\mathnormal{s})/\xi(\mathnormal{s})\end{math}{ }between{ }\begin{math}\Re \mathnormal{s} = -1/2\end{math}{ }and{ }\begin{math}\Re \mathnormal{s} = 3/2\end{math}.
The{ }horizontal{ }edges{ }may{ }be{ }taken{ }at{ }distance{ }at{ }least{ }\begin{math}\mathnormal{T}^{-2}\end{math}
from{ }every{ }zero{ }ordinate{ }at{ }heights{ }tending{ }to{ }infinity.{ }The
partial{ }fractions{ }then{ }give{ }polynomial{ }growth,{ }as{ }detailed{ }in
the{ }proof{ }of{ }Lemma~\ref{lem:gexp}.{ }The{ }functional{ }equation{ }and
the{ }evenness{ }of{ }\begin{math}\mathnormal{V}\end{math}{ }show{ }that{ }the{ }sum{ }of{ }residues{ }is{ }twice{ }the
right{ }vertical{ }integral,{ }divided{ }by{ }\begin{math}2\pi \mathnormal{i}\end{math}.

Expand{ }the{ }logarithmic{ }derivative{ }in{ }that{ }integral.{ }The{ }two{ }terms
\begin{math}1/\mathnormal{s}+1/(\mathnormal{s}-1)\end{math}{ }contribute
\begin{displaymath}
 2\int_{0}^{\infty} \mathnormal{g}(\mathnormal{t})(\mathnormal{e}^{-\mathnormal{t}/2}+\mathnormal{e}^{\mathnormal{t}/2})\,\mathrm{d} \mathnormal{t}
 = 2\mathnormal{L}_{+}(\mathnormal{f})\mathnormal{L}_{-}(\mathnormal{f}).
\end{displaymath}
Indeed{ }insert{ }the{ }Laplace{ }integrals{ }for{ }the{ }two{ }reciprocals{ }and
apply{ }Fourier{ }inversion{ }on{ }\begin{math}\Re(\mathnormal{s}-1/2) = 1\end{math}.{ }On{ }this{ }line{ }the{ }Euler
series{ }converges{ }absolutely,{ }so{ }we{ }can{ }integrate{ }it{ }term{ }by{ }term.{ }Its
contribution{ }is{ }\begin{math}-2\sum_{\mathnormal{r}}\Lambda(\mathnormal{r})\mathnormal{r}^{-1/2}\mathnormal{g}(\log \mathnormal{r})\end{math}.

For{ }the{ }gamma{ }term{ }move{ }to{ }\begin{math}\Re \mathnormal{s} = 1/2\end{math}.{ }There{ }is{ }no{ }gamma{ }pole
in{ }the{ }intervening{ }strip.{ }For{ }\begin{math}\Re \mathnormal{b} > 0\end{math}{ }one{ }has
\begin{displaymath}
 \psi_{\Gamma}(\mathnormal{b}+iy)-\psi_{\Gamma}(\mathnormal{b})
   = \int_{0}^{\infty} \frac{\mathnormal{e}^{-bu}(1-\mathnormal{e}^{-iyu})}{1-\mathnormal{e}^{-\mathnormal{u}}}\,\mathrm{d} \mathnormal{u}
\end{displaymath}
by{ }expanding{ }the{ }denominator{ }or{ }subtracting{ }the{ }two{ }partial
fraction{ }series.{ }At{ }\begin{math}\mathnormal{b} = 1/4\end{math},{ }\begin{math}\mathnormal{y} = \Im(\mathnormal{s})/2\end{math},{ }take{ }\begin{math}\mathnormal{u} = 2\mathnormal{t}\end{math}{ }and
use{ }Fourier{ }inversion{ }again.{ }The{ }result,{ }including{ }the{ }factor
\begin{math}\pi^{-\mathnormal{s}/2}\end{math},{ }is{ }\begin{math}\mathnormal{c}_{0}\mathnormal{g}(0)+\mathcal{D}(\mathnormal{f})\end{math}.{ }For{ }the{ }interchange
near{ }zero{ }one{ }can{ }use{ }\begin{math}|1-\mathnormal{e}^{-iyu}|\leq |\mathnormal{y}|\mathnormal{u}\end{math}{ }and{ }the{ }rapid
decrease{ }of{ }\begin{math}\mathnormal{V}\end{math}.{ }This{ }proves{ }\eqref{eq:spectral} for{ }smooth{ }\begin{math}\mathnormal{f}\end{math}.

For{ }a{ }function{ }of{ }the{ }stated{ }class,{ }contract{ }the{ }support{ }of{ }its{ }argument
slightly{ }by{ }dilation{ }and{ }convolve{ }with{ }a{ }smooth{ }nonnegative
approximation{ }to{ }the{ }identity{ }of{ }smaller{ }radius{ }than{ }the{ }remaining
gap{ }at{ }the{ }ends.{ }The{ }resulting{ }functions{ }converge{ }in{ }\begin{math}\mathnormal{L}^{2}\end{math},{ }have
a{ }common{ }supremum{ }bound{ }and{ }uniformly{ }bounded{ }total{ }variation.
Consequently{ }\begin{math}|\mathnormal{C}_{\mathnormal{f}}(\mathnormal{z})|\ll_{\mathnormal{f}}(1+|\mathnormal{z}|)^{-1}\end{math}{ }uniformly{ }for{ }the
approximants{ }on{ }\begin{math}|\Re \mathnormal{z}|\leq1/2\end{math},{ }by{ }integration{ }by{ }parts.{ }The
zero{ }sum{ }passes{ }to{ }the{ }limit{ }by{ }the{ }classical{ }zero{ }count.
The{ }correlations{ }converge{ }uniformly{ }by{ }Cauchy's{ }inequality.
Their{ }differences{ }at{ }zero{ }are{ }bounded{ }by{ }a{ }constant{ }times{ }\begin{math}|\mathnormal{t}|\end{math},
uniformly,{ }since{ }\begin{math}\|\mathnormal{f}-\mathnormal{T}_{\mathnormal{t}}\mathnormal{f}\|_{1} \leq |\mathnormal{t}|\operatorname{Var}(\mathnormal{f})\end{math}
for{ }a{ }function{ }of{ }bounded{ }variation.
Dominated{ }convergence{ }now{ }applies{ }in{ }\begin{math}\mathcal{D}\end{math}.{ }All{ }remaining
terms{ }are{ }continuous{ }on{ }this{ }fixed{ }interval.{ }Finally{ }if
\begin{math}\Re \mathnormal{z}_{\rho} = 0\end{math},{ }reality{ }of{ }\begin{math}\mathnormal{f}\end{math}{ }makes{ }the{ }product{ }in
\eqref{eq:spectral} an{ }absolute{ }square.
\end{proof}

\subsection{An exact shift in the gamma term}

Define{ }the{ }error{ }in{ }replacing{ }the{ }prime{ }measure{ }by{ }its{ }continuous
principal{ }part{ }by
\begin{displaymath}
 \mathcal{E}_{\mathnormal{a}}(\mathnormal{f}) = \sum_{\mathnormal{r} < \mathnormal{e}^{2\mathnormal{a}}}\frac{\Lambda(\mathnormal{r})}{\sqrt{\mathnormal{r}}}\mathnormal{g}(\log \mathnormal{r})
                 -\int_{0}^{2\mathnormal{a}}\mathnormal{e}^{\mathnormal{t}/2}\mathnormal{g}(\mathnormal{t})\,\mathrm{d} \mathnormal{t} .
\end{displaymath}
It{ }keeps{ }its{ }sign{ }in{ }the{ }next{ }calculation.{ }Put
\begin{displaymath}
 \mathnormal{w}_{5}(\mathnormal{t}) = \frac{2\mathnormal{e}^{-5\mathnormal{t}/2}}{1-\mathnormal{e}^{-2\mathnormal{t}}},\qquad
 \mathcal{D}_{5}(\mathnormal{f}) = \int_{0}^{\infty} \mathnormal{w}_{5}(\mathnormal{t})(\mathnormal{g}(0)-\mathnormal{g}(\mathnormal{t}))\,\mathrm{d} \mathnormal{t} .
\end{displaymath}

\begin{proposition}\label{prop:shift}
For{ }every{ }test{ }function{ }of{ }Proposition~\ref{prop:weil},
\begin{equation}\label{eq:shift}
 \NumberedFormula{\mathcal{W}(\mathnormal{f}) = \mathnormal{c}_{*} \|\mathnormal{f}\|_{2}^{2}+\mathcal{D}_{5}(\mathnormal{f})-2\mathcal{E}_{\mathnormal{a}}(\mathnormal{f}),
 \qquad \mathnormal{c}_{*} = \psi_{\Gamma}(5/4)-\log\pi .}
\end{equation}
\end{proposition}
\begin{proof}
The{ }remaining{ }part{ }of{ }the{ }pole{ }term{ }after{ }subtracting{ }the{ }continuous
principal{ }part{ }is{ }\begin{math}2\int_{0}^{\infty} \mathnormal{e}^{-\mathnormal{t}/2}\mathnormal{g}(\mathnormal{t})\,\mathrm{d} \mathnormal{t}\end{math}.{ }Since
\begin{math}\mathnormal{w}-\mathnormal{w}_{5} = 2\mathnormal{e}^{-\mathnormal{t}/2}\end{math},{ }adding{ }this{ }remainder{ }to{ }\begin{math}\mathcal{D}\end{math}{ }gives
\begin{math}\mathcal{D}_{5}+4\mathnormal{g}(0)\end{math}.{ }The{ }recurrence
\begin{math}\psi_{\Gamma}(\mathnormal{u}+1) = \psi_{\Gamma}(\mathnormal{u})+1/\mathnormal{u}\end{math}{ }proves{ }the{ }formula.
\end{proof}

The{ }remainder{ }just{ }used{ }is{ }itself{ }nonnegative.{ }It{ }is{ }the{ }double
integral{ }with{ }kernel{ }\begin{math}\mathnormal{e}^{-|\mathnormal{x}-\mathnormal{y}|/2}\end{math},{ }whose{ }Fourier{ }multiplier
is{ }\begin{math}1/(\tau^{2}+1/4)\end{math}.{ }Its{ }size{ }is{ }at{ }most{ }\begin{math}4\|\mathnormal{f}\|_{2}^{2}\end{math}{ }by
Plancherel.{ }The{ }exact{ }identity{ }\eqref{eq:shift} saves{ }the{ }loss
that{ }would{ }result{ }from{ }taking{ }its{ }absolute{ }value.

\subsection{A finite dimensional estimate}

Let{ }\begin{math}\mathnormal{E}_{\mathnormal{a},\mathnormal{L}}\end{math}{ }be{ }the{ }real{ }trigonometric{ }polynomials{ }of{ }degree{ }at
most{ }\begin{math}\mathnormal{L}\end{math}{ }in{ }\begin{math}\pi \mathnormal{x}/\mathnormal{a}\end{math}{ }on{ }\begin{math}[-\mathnormal{a},\mathnormal{a}]\end{math},{ }extended{ }by{ }zero.{ }For
\begin{math}\psi_{\mathnormal{C}}(\mathnormal{x}) = \sum_{\mathnormal{r} \leq \mathnormal{x}}\Lambda(\mathnormal{r})\end{math}{ }set
\begin{displaymath}
 \mathnormal{R}_{\psi}(\mathnormal{X}) = \int_{1}^{\mathnormal{X}}|\psi_{\mathnormal{C}}(\mathnormal{u})-\mathnormal{u}|\mathnormal{u}^{-3/2}\,\mathrm{d} \mathnormal{u} .
\end{displaymath}
For{ }every{ }unit{ }vector{ }\begin{math}\mathnormal{f}\end{math}{ }in{ }this{ }space{ }one{ }has
\begin{equation}\label{eq:finite-lower}
 \NumberedFormula{\mathcal{W}(\mathnormal{f}) \geq \mathnormal{c}_{0}+2-
 \left(1+\frac{2\mathnormal{L}+1+2\pi \mathnormal{L}}{\mathnormal{a}}\right)\mathnormal{R}_{\psi}(\mathnormal{e}^{2\mathnormal{a}}).}
\end{equation}
Indeed,{ }by{ }the{ }orthonormal{ }exponential{ }basis{ }on{ }the{ }interval,
\begin{math}\|\mathnormal{f}\|_{\infty}^{2} \leq (2\mathnormal{L}+1)/(2\mathnormal{a})\end{math}{ }and
\begin{math}\|\mathnormal{f}'\|_{\mathnormal{L}^{2}(-\mathnormal{a},\mathnormal{a})} \leq \pi \mathnormal{L}/\mathnormal{a}\end{math}.{ }Differentiating{ }the{ }integral
over{ }the{ }interval{ }of{ }overlap{ }gives{ }for{ }\begin{math}0 < \mathnormal{t} < 2\mathnormal{a}\end{math}
\begin{displaymath}
 \mathnormal{g}'(\mathnormal{t}) = -\mathnormal{f}(-\mathnormal{a}+\mathnormal{t})\mathnormal{f}(-\mathnormal{a})-\int_{-\mathnormal{a}+\mathnormal{t}}^{\mathnormal{a}} \mathnormal{f}(\mathnormal{x})\mathnormal{f}'(\mathnormal{x}-\mathnormal{t})\,\mathrm{d} \mathnormal{x} .
\end{displaymath}
In{ }particular{ }\begin{math}|\mathnormal{g}'|\leq (2\mathnormal{L}+1)/(2\mathnormal{a})+\pi \mathnormal{L}/\mathnormal{a} = :\mathnormal{d}\end{math}.{ }Put
\begin{math}\mathnormal{h}(\mathnormal{x}) = \mathnormal{x}^{-1/2}\mathnormal{g}(\log \mathnormal{x})\end{math}.{ }Partial{ }summation{ }yields
\begin{displaymath}
 \mathcal{E}_{\mathnormal{a}}(\mathnormal{f}) = 1-\int_{1}^{\mathnormal{e}^{2\mathnormal{a}}}(\psi_{\mathnormal{C}}(\mathnormal{x})-\mathnormal{x})\mathnormal{h}'(\mathnormal{x})\,\mathrm{d} \mathnormal{x} .
\end{displaymath}
The{ }lower{ }endpoint{ }is{ }essential{ }here,{ }since{ }\begin{math}\mathnormal{h}(1) = 1\end{math}{ }and
\begin{math}\psi_{\mathnormal{C}}(1) = 0\end{math}.{ }The{ }upper{ }endpoint{ }vanishes{ }even{ }when{ }it{ }is{ }a
prime{ }power.{ }Now{ }\begin{math}|\mathnormal{h}'(\mathnormal{x})|\leq (\mathnormal{d}+1/2)\mathnormal{x}^{-3/2}\end{math}.
Discarding{ }the{ }nonnegative{ }\begin{math}\mathcal{D}_{5}\end{math}{ }in{ }\eqref{eq:shift}
proves{ }\eqref{eq:finite-lower}.

The{ }classical{ }prime{ }number{ }theorem{ }with{ }remainder
\begin{math}\mathnormal{O}(xe^{-\mathnormal{c}\sqrt{\log \mathnormal{x}}})\end{math}{ }gives
\begin{math}\mathnormal{R}_{\psi}(\mathnormal{e}^{2\mathnormal{a}}) \ll \mathnormal{e}^{\mathnormal{a}-\mathnormal{c}'\sqrt{\mathnormal{a}}}\end{math}{ }for{ }some{ }\begin{math}\mathnormal{c}' > 0\end{math}{ }by
splitting{ }at{ }\begin{math}\mathnormal{e}^{\mathnormal{a}}\end{math}.{ }The{ }resulting{ }permissible{ }loss{ }for
\begin{math}\mathnormal{L} = \lceil \mathnormal{a}^{2}\rceil\end{math}{ }grows{ }with{ }\begin{math}\mathnormal{a}\end{math}.{ }There{ }is{ }a{ }further{ }reason
to{ }retain{ }the{ }positive{ }energy{ }in{ }\eqref{eq:shift}.

\begin{proposition}\label{prop:obstruction}
Over{ }real{ }even{ }smooth{ }unit{ }vectors{ }supported{ }in{ }\begin{math}[-\mathnormal{a},\mathnormal{a}]\end{math},
\begin{displaymath}
                 \sup_{\mathnormal{f}}\mathcal{E}_{\mathnormal{a}}(\mathnormal{f}) \asymp \mathnormal{e}^{\mathnormal{a}}
                   \qquad(\mathnormal{a} \longrightarrow \infty).
\end{displaymath}
\end{proposition}
\begin{proof}
The{ }upper{ }bound{ }follows{ }from{ }\begin{math}|\mathnormal{g}|\leq1\end{math}{ }and{ }partial{ }summation
using{ }\begin{math}\psi_{\mathnormal{C}}(\mathnormal{x}) \ll \mathnormal{x}\end{math}.{ }For{ }the{ }other{ }bound{ }take{ }a{ }fixed{ }even
nonnegative{ }smooth{ }function{ }\begin{math}\mathnormal{b}\end{math}{ }supported{ }in{ }\begin{math}(-1,1)\end{math}{ }of{ }norm
one{ }and{ }put,{ }for{ }\begin{math}\mathnormal{a} > 2\end{math},
\begin{displaymath}
 \mathnormal{u}(\mathnormal{x}) = \frac{\mathnormal{b}(\mathnormal{x}-\mathnormal{a}+1)+\mathnormal{b}(\mathnormal{x}+\mathnormal{a}-1)}{\sqrt2}.
\end{displaymath}
The{ }correlation{ }\begin{math}\mathnormal{g}_{\mathnormal{u}}\end{math}{ }is{ }nonnegative{ }everywhere.{ }Near{ }\begin{math}2\mathnormal{a}-2\end{math}{ }it
is{ }half{ }a{ }translate{ }of{ }\begin{math}\mathnormal{g}_{\mathnormal{b}}\end{math},{ }and{ }so{ }is{ }at{ }least{ }\begin{math}1/4\end{math}{ }on{ }an
interval{ }of{ }fixed{ }positive{ }length{ }centred{ }at{ }that{ }point,{ }for{ }large
\begin{math}\mathnormal{a}\end{math}.{ }The{ }prime{ }number{ }theorem{ }on{ }the{ }corresponding{ }interval{ }of
fixed{ }endpoint{ }ratio{ }yields
\begin{math}\sum\Lambda(\mathnormal{r})\mathnormal{r}^{-1/2}\mathnormal{g}_{\mathnormal{u}}(\log \mathnormal{r}) \gg \mathnormal{e}^{\mathnormal{a}}\end{math}.

Fix{ }\begin{math}\mathnormal{a}\end{math}{ }for{ }the{ }moment.{ }Choose{ }\begin{math}\mathnormal{T}_{\mathnormal{j}} \to \infty\end{math}{ }with
\begin{math}\mathnormal{e}^{iT_{\mathnormal{j}}\log \mathnormal{p}}\to1\end{math}{ }for{ }all{ }primes{ }\begin{math}\mathnormal{p} < \mathnormal{e}^{2\mathnormal{a}}\end{math}.{ }To{ }see{ }the
simultaneous{ }recurrence,{ }take{ }an{ }infinite{ }subsequence{ }of{ }the
positive{ }integer{ }powers{ }of{ }the{ }point{ }\begin{math}(\mathnormal{e}^{\mathnormal{i}\log \mathnormal{p}})_{\mathnormal{p}}\end{math}{ }converging
on{ }the{ }finite{ }product{ }of{ }circles.{ }Differences{ }between{ }sufficiently
widely{ }separated{ }subsequence{ }indices{ }give{ }the{ }required{ }\begin{math}\mathnormal{T}_{\mathnormal{j}}\end{math}.
For{ }\begin{math}\mathnormal{f}_{\mathnormal{j}}(\mathnormal{x}) = \sqrt2\,\mathnormal{u}(\mathnormal{x})\cos(\mathnormal{T}_{\mathnormal{j}}\mathnormal{x})\end{math}{ }the{ }product{ }formula{ }for{ }cosines
gives
\begin{displaymath}
 \mathnormal{g}_{\mathnormal{f}_{\mathnormal{j}}}(\mathnormal{t}) = \cos(\mathnormal{T}_{\mathnormal{j}}\mathnormal{t})\mathnormal{g}_{\mathnormal{u}}(\mathnormal{t})+\mathnormal{o}(1)
\end{displaymath}
at{ }every{ }fixed{ }\begin{math}\mathnormal{t}\end{math}{ }by{ }the{ }Riemann-Lebesgue{ }lemma.{ }Thus
\begin{math}\|\mathnormal{f}_{\mathnormal{j}}\|_{2}\to1\end{math}{ }and{ }the{ }prime{ }sum{ }tends{ }to{ }that{ }for{ }\begin{math}\mathnormal{u}\end{math}.{ }The
continuous{ }integral{ }tends{ }to{ }zero{ }by{ }dominated{ }convergence{ }for{ }the
error{ }and{ }the{ }same{ }lemma{ }for{ }the{ }cosine{ }term.{ }Normalizing{ }\begin{math}\mathnormal{f}_{\mathnormal{j}}\end{math}
proves{ }the{ }lower{ }bound.
\end{proof}

The{ }required{ }frequencies{ }may{ }be{ }very{ }large{ }for{ }each{ }fixed{ }\begin{math}\mathnormal{a}\end{math}.
The{ }proposition{ }describes{ }the{ }unrestricted{ }supremum.{ }It{ }gives{ }no
lower{ }bound{ }of{ }this{ }size{ }at{ }a{ }prescribed{ }Fourier{ }cutoff.{ }It{ }does
explain{ }why{ }a{ }proof{ }by{ }taking{ }the{ }absolute{ }size{ }of{ }the{ }entire
prime{ }error{ }must{ }lose{ }information.

\section{The minimum near the top of a rectangle}\label{sec:local}

In{ }Proposition~\ref{prop:edge} a{ }single{ }upper{ }bound{ }for{ }the
logarithmic{ }loss{ }was{ }used{ }for{ }all{ }ordinates{ }within{ }distance
one{ }of{ }\begin{math}\mathnormal{t}\end{math}.{ }We{ }can{ }do{ }better{ }by{ }counting{ }the{ }ordinates{ }in
a{ }shorter{ }interval.{ }Throughout{ }this{ }section{ }we{ }study{ }the
consequences{ }of{ }the{ }Riemann{ }hypothesis.{ }The{ }estimates{ }here
play{ }no{ }part{ }in{ }the{ }proof{ }of{ }Theorem~\ref{thm:RH}.

\begin{lemma}\label{lem:localcount}
Under{ }the{ }Riemann{ }hypothesis,{ }for{ }\begin{math}\mathnormal{a}\geq1\end{math}{ }and{ }real{ }\begin{math}\mathnormal{t}\end{math},
\begin{displaymath}
 \#\{\rho:|\gamma-\mathnormal{t}|\leq1/\mathnormal{a}\}
 \ll \frac{\log(2+|\mathnormal{t}|)+\mathnormal{e}^{\mathnormal{a}}}{\mathnormal{a}},
\end{displaymath}
where{ }ordinates{ }are{ }counted{ }with{ }multiplicity.
\end{lemma}
\begin{proof}
Take{ }the{ }two{ }functions{ }\begin{math}\cos(tx)\end{math}{ }and{ }\begin{math}\sin(tx)\end{math}{ }on{ }\begin{math}[-\mathnormal{a},\mathnormal{a}]\end{math},
extended{ }by{ }zero,{ }in{ }Proposition~\ref{prop:weil}.{ }Add{ }the{ }two
identities.{ }Their{ }combined{ }correlation{ }is
\begin{displaymath}
             \mathnormal{g}(\mathnormal{v}) = (2\mathnormal{a}-|\mathnormal{v}|)_{+}\cos(tv).
\end{displaymath}
Since{ }\begin{math}\rho = 1/2+\mathnormal{i}\gamma\end{math}{ }under{ }this{ }hypothesis,{ }the
contribution{ }of{ }this{ }zero{ }to{ }the{ }sum{ }is
\begin{displaymath}
 \tfrac{1}{2}\left|\int_{-\mathnormal{a}}^{\mathnormal{a}} \mathnormal{e}^{\mathnormal{i}(\gamma-\mathnormal{t})\mathnormal{x}}\,\mathrm{d} \mathnormal{x}\right|^{2}+
 \tfrac{1}{2}\left|\int_{-\mathnormal{a}}^{\mathnormal{a}} \mathnormal{e}^{\mathnormal{i}(\gamma+\mathnormal{t})\mathnormal{x}}\,\mathrm{d} \mathnormal{x}\right|^{2} .
\end{displaymath}
For{ }\begin{math}|\gamma-\mathnormal{t}|\leq1/\mathnormal{a}\end{math}{ }the{ }first{ }term{ }alone{ }is{ }at{ }least
\begin{math}2\mathnormal{a}^{2}\sin^{2}(1)\end{math},{ }by{ }concavity{ }of{ }the{ }sine{ }on{ }\begin{math}[0,1]\end{math}.

On{ }the{ }other{ }side{ }of{ }the{ }formula{ }the{ }two{ }pole{ }terms{ }together
are{ }\begin{math}\mathnormal{O}(\mathnormal{e}^{\mathnormal{a}})\end{math}{ }by{ }direct{ }integration{ }of{ }\begin{math}\mathnormal{e}^{\pm \mathnormal{x}/2}\end{math}.
The{ }prime{ }sum{ }is{ }bounded{ }in{ }absolute{ }value{ }by
\begin{displaymath}
 4\mathnormal{a}\sum_{\mathnormal{r} \leq \mathnormal{e}^{2\mathnormal{a}}}\frac{\Lambda(\mathnormal{r})}{\sqrt{\mathnormal{r}}}
     \ll \mathnormal{a} \mathnormal{e}^{\mathnormal{a}}
\end{displaymath}
by{ }partial{ }summation{ }and{ }Chebyshev's{ }estimate.
For{ }\begin{math}0 < \mathnormal{v} < 1\end{math}{ }we{ }have
\begin{displaymath}
 0 \leq \mathnormal{g}(0)-\mathnormal{g}(\mathnormal{v}) \leq \mathnormal{v}+2\mathnormal{a}\min\{2,\mathnormal{t}^{2}\mathnormal{v}^{2}/2\}.
\end{displaymath}
The{ }kernel{ }\begin{math}\mathnormal{w}(\mathnormal{v})\end{math}{ }is{ }\begin{math}\mathnormal{O}(1/\mathnormal{v})\end{math}{ }there.{ }Splitting{ }at
\begin{math}1/(1+|\mathnormal{t}|)\end{math}{ }bounds{ }this{ }integral{ }by{ }\begin{math}\mathnormal{O}(\mathnormal{a}\log(2+|\mathnormal{t}|))\end{math}.
For{ }\begin{math}\mathnormal{v}\geq1\end{math}{ }the{ }kernel{ }decays{ }exponentially{ }and{ }the{ }difference
is{ }at{ }most{ }\begin{math}4\mathnormal{a}\end{math}.{ }The{ }constant{ }term{ }is{ }\begin{math}\mathnormal{O}(\mathnormal{a})\end{math}.{ }Divide{ }by
\begin{math}2\mathnormal{a}^{2}\sin^{2}(1)\end{math}{ }to{ }obtain{ }the{ }assertion.
\end{proof}

\begin{theorem}\label{thm:sharpminimum}
Under{ }the{ }Riemann{ }hypothesis,{ }as{ }\begin{math}\mathnormal{n}\end{math}{ }tends{ }to{ }infinity{ }we{ }have
\begin{align}
 \log \mathnormal{A}_{\mathnormal{n}}&= -\frac{\pi \mathnormal{n}}{4}
    +\mathnormal{O}\left(\frac{(\log \mathnormal{n})^{2}}{\log\log \mathnormal{n}}\right),\label{eq:sharpminimum}\\
 \mathnormal{n}-|\Im \mathnormal{s}_{\mathnormal{n}}|&\ll \frac{(\log \mathnormal{n})^{2}}{\log\log \mathnormal{n}}
 \qquad\text{whenever }|\xi(\mathnormal{s}_{\mathnormal{n}})| = \mathnormal{A}_{\mathnormal{n}},\ \mathnormal{s}_{\mathnormal{n}} \in \mathnormal{K}_{\mathnormal{n}} .
 \label{eq:localization}
\end{align}
In{ }particular{ }\begin{math}\mathnormal{A}_{\mathnormal{n}}^{1/\mathnormal{n}} \to \mathnormal{e}^{-\pi/4}\end{math}.
\end{theorem}
\begin{proof}
For{ }\begin{math}0 \leq \mathnormal{t} \leq \mathnormal{n}\end{math},{ }formula{ }\eqref{eq:minratio} on{ }the{ }inner
edge{ }takes{ }the{ }form
\begin{equation}\label{eq:logsum}
 \NumberedFormula{\log\frac{|\xi(2+it)|}{|\xi(1/2+1/\mathnormal{n}+it)|}
 = \frac{1}{2}\sum_{\rho}\log
 \frac{9/4+(\mathnormal{t}-\gamma)^{2}}{\mathnormal{n}^{-2}+(\mathnormal{t}-\gamma)^{2}}.}
\end{equation}
All{ }terms{ }are{ }nonnegative.{ }Take{ }\begin{math}\mathnormal{a} = \log\log \mathnormal{n}\end{math}{ }for{ }sufficiently
large{ }\begin{math}\mathnormal{n}\end{math}.{ }For{ }distances{ }at{ }most{ }\begin{math}1/\mathnormal{a}\end{math}{ }each{ }logarithm{ }is
at{ }most{ }\begin{math}2\log(3\mathnormal{n}/2)\end{math}.{ }The{ }lemma{ }bounds{ }the{ }contribution{ }by
\begin{math}\mathnormal{O}((\log \mathnormal{n})^{2}/\log\log \mathnormal{n})\end{math}.{ }At{ }distances{ }between{ }\begin{math}1/\mathnormal{a}\end{math}{ }and
one,{ }each{ }logarithm{ }is{ }\begin{math}\mathnormal{O}(\log(2\mathnormal{a}))\end{math}{ }and{ }the{ }number{ }of
terms{ }is{ }\begin{math}\mathnormal{O}(\log \mathnormal{n})\end{math}{ }by{ }the{ }same{ }lemma{ }with{ }parameter{ }one.
For{ }distances{ }exceeding{ }one{ }the{ }logarithm{ }is
\begin{math}\mathnormal{O}((1+(\mathnormal{t}-\gamma)^{2})^{-1})\end{math}{ }by{ }\begin{math}\log(1+\mathnormal{x}) \leq \mathnormal{x}\end{math}.{ }The{ }sum{ }of
these{ }bounds{ }is{ }\begin{math}\mathnormal{O}(\log \mathnormal{n})\end{math}{ }by{ }\eqref{eq:minS}.{ }The{ }first
bound{ }thus{ }dominates{ }the{ }other{ }two.

We{ }have{ }\begin{math}|\xi(2+it)|\geq \mathnormal{G}(\mathnormal{t})/(\pi\zeta(2))\end{math}{ }and
\begin{math}\mathnormal{G}(\mathnormal{t}) \geq \mathnormal{e}^{-\pi \mathnormal{t}/4}\end{math}.{ }Substitution{ }in{ }\eqref{eq:logsum}
gives{ }a{ }lower{ }bound{ }uniform{ }for{ }\begin{math}0 \leq \mathnormal{t} \leq \mathnormal{n}\end{math}.
Use{ }\eqref{eq:edge} and{ }compare{ }with{ }the{ }value{ }at{ }\begin{math}\mathnormal{t} = \mathnormal{n}\end{math}
in{ }\eqref{eq:minupper}.{ }This{ }proves{ }both{ }estimates.{ }Dividing
the{ }first{ }by{ }\begin{math}\mathnormal{n}\end{math}{ }and{ }exponentiating{ }gives{ }the{ }limit.
\end{proof}

For{ }a{ }minimizer{ }in{ }the{ }upper{ }half-plane,{ }the{ }theorem{ }confines
the{ }ordinate{ }to{ }the{ }last{ }\begin{math}\mathnormal{O}((\log \mathnormal{n})^{2}/\log\log \mathnormal{n})\end{math}{ }units{ }of
height.{ }The{ }implicit{ }constant{ }in{ }this{ }assertion{ }is{ }unnecessary
for{ }a{ }rational{ }search.{ }With{ }\begin{math}\mathnormal{p},\mathnormal{u}\end{math}{ }as{ }in{ }\eqref{eq:unitparams},
Proposition~\ref{prop:unitbound} gives
\begin{displaymath}
 2^{-\mathnormal{p}}\mathnormal{e}^{-\pi|\Im \mathnormal{s}_{\mathnormal{n}}|/4} < \mathnormal{A}_{\mathnormal{n}}
          < 2^{3\mathnormal{u}+1}\mathnormal{e}^{-\pi \mathnormal{n}/4}.
\end{displaymath}
Consequently{ }\begin{math}\mathnormal{n}-|\Im \mathnormal{s}_{\mathnormal{n}}| < (4\log2/\pi)(\mathnormal{p}+3\mathnormal{u}+1) < \mathnormal{p}+3\mathnormal{u}+1\end{math}.
The{ }price{ }of{ }dispensing{ }with{ }asymptotic{ }notation{ }is{ }a{ }slightly{ }longer
interval.

\section{A sharp bound for the triangular weight}\label{sec:triangle}

We{ }next{ }apply{ }Weil's{ }formula{ }to{ }an{ }interval{ }of{ }length{ }\begin{math}\log \mathnormal{X}\end{math}.
In{ }this{ }section{ }I{ }use{ }\begin{math}\mathnormal{S}(\mathnormal{t})\end{math}{ }for{ }the{ }sum{ }over{ }zeros{ }in{ }\eqref{eq:RS}.
The{ }same{ }symbol{ }in{ }\eqref{eq:minS} denotes{ }a{ }logarithmic{ }derivative.{ }For{ }\begin{math}\mathnormal{X}\geq1\end{math}{ }put
\begin{displaymath}
 \mathcal{P}(\mathnormal{X}) = \sum_{\mathnormal{r} \leq \mathnormal{X}}\frac{\Lambda(\mathnormal{r})}{\sqrt{\mathnormal{r}}}\log\frac{\mathnormal{X}}{\mathnormal{r}},
 \qquad \mathnormal{D}(\mathnormal{X}) = \mathcal{P}(\mathnormal{X})-4\sqrt{\mathnormal{X}} .
\end{displaymath}
Choose{ }\begin{math}\mathnormal{f} = (2\mathnormal{a})^{-1/2}\mathbf1_{[-\mathnormal{a},\mathnormal{a}]}\end{math}{ }and{ }\begin{math}\mathnormal{t} = 2\mathnormal{a} = \log \mathnormal{X} > 0\end{math}.
Its{ }correlation{ }at{ }\begin{math}\mathnormal{u}\end{math}{ }is{ }\begin{math}(1-|\mathnormal{u}|/\mathnormal{t})_{+}\end{math},{ }where{ }\begin{math}\mathnormal{y}_{+} = \max(\mathnormal{y},0)\end{math}.
The{ }prime{ }term{ }in{ }\begin{math}\mathnormal{a}\mathcal{W}(\mathnormal{f})\end{math}{ }is{ }exactly{ }\begin{math}-\mathcal{P}(\mathnormal{X})\end{math},{ }and
the{ }two{ }pole{ }terms{ }together{ }give{ }\begin{math}4(\mathnormal{e}^{\mathnormal{a}}+\mathnormal{e}^{-\mathnormal{a}}-2)\end{math}.{ }On{ }the{ }gamma
side{ }one{ }obtains
\begin{displaymath}
 \mathnormal{a}\mathcal{D}(\mathnormal{f}) = \sum_{\mathnormal{j}\geq0}
        \frac{1-\mathnormal{e}^{-(2\mathnormal{j}+1/2)\mathnormal{t}}}{(2\mathnormal{j}+1/2)^{2}}.
\end{displaymath}
To{ }verify{ }this{ }last{ }identity{ }expand{ }the{ }positive{ }kernel{ }\begin{math}\mathnormal{w}\end{math}{ }as
twice{ }a{ }geometric{ }sum{ }of{ }exponentials{ }and{ }integrate{ }against
\begin{math}\min(\mathnormal{u},\mathnormal{t})\end{math}.{ }Monotone{ }convergence{ }suffices.{ }On{ }the{ }zero{ }side
\begin{math}\mathnormal{C}_{\mathnormal{f}}(\mathnormal{z}) = \sqrt{2/\mathnormal{a}}\sinh(az)/\mathnormal{z}\end{math}.{ }Combining{ }these{ }evaluations{ }and
cancelling{ }the{ }term{ }with{ }\begin{math}\mathnormal{j} = 0\end{math}{ }gives{ }the{ }identity
\begin{equation}\label{eq:tri}
 \NumberedFormula{\mathnormal{D}(\mathnormal{e}^{\mathnormal{t}}) = -4+\tfrac{1}{2} \mathnormal{c}_{0}\mathnormal{t}+\mathnormal{R}(\mathnormal{t})-\mathnormal{S}(\mathnormal{t}),}
\end{equation}
where
\begin{equation}\label{eq:RS}
 \NumberedFormula{\mathnormal{R}(\mathnormal{t}) = \sum_{\mathnormal{j}\geq1}\frac{1-\mathnormal{e}^{-(2\mathnormal{j}+1/2)\mathnormal{t}}}{(2\mathnormal{j}+1/2)^{2}},
 \qquad \mathnormal{S}(\mathnormal{t}) = \sum_{\rho}\frac{\cosh(tz_{\rho})-1}{\mathnormal{z}_{\rho}^{2}}.}
\end{equation}
Both{ }series{ }are{ }locally{ }uniformly{ }convergent{ }on{ }the{ }real{ }half-line.
In{ }particular{ }\eqref{eq:tri} holds{ }also{ }at{ }\begin{math}\mathnormal{t} = 0\end{math}.{ }This{ }cancellation
accounts{ }for{ }the{ }constant{ }\begin{math}-4\end{math}{ }at{ }that{ }endpoint.

\begin{proposition}\label{prop:strong}
Under{ }the{ }Riemann{ }hypothesis{ }we{ }have
\begin{equation}\label{eq:strong}
 \NumberedFormula{\mathcal{P}(\mathnormal{X})\leq4\sqrt{\mathnormal{X}}-4-2\log \mathnormal{X}\qquad(\mathnormal{X}\geq1),}
\end{equation}
with{ }equality{ }only{ }at{ }\begin{math}1\end{math}.{ }The{ }coefficient{ }\begin{math}2\end{math}{ }cannot{ }be{ }increased
while{ }the{ }constant{ }\begin{math}-4\end{math}{ }and{ }the{ }entire{ }range{ }are{ }retained.
\end{proposition}
\begin{proof}
Under{ }this{ }hypothesis{ }we{ }have{ }\begin{math}\mathnormal{z}_{\rho} = \mathnormal{i}\gamma\end{math},{ }whence{ }every{ }term{ }of{ }\begin{math}\mathnormal{S}(\mathnormal{t})\end{math}
equals{ }\begin{math}(1-\cos(\mathnormal{t}\gamma))/\gamma^{2}\geq0\end{math}.{ }Integral{ }comparison{ }gives
\begin{displaymath}
 \mathnormal{R}(\mathnormal{t}) \leq \frac{4}{25}+\int_{1}^{\infty}(2\mathnormal{u}+1/2)^{-2}\,\mathrm{d} \mathnormal{u}
       = \frac{9}{25}.
\end{displaymath}
Also{ }\begin{math}\mathnormal{c}_{0}+4 = \mathnormal{c}_{*} < -11/10\end{math}.{ }Indeed
\begin{math}\psi_{\Gamma}(9/4) \leq \log(9/4)\end{math}{ }by{ }the{ }gamma{ }integral{ }and
\begin{math}\psi_{\Gamma}(5/4) = \psi_{\Gamma}(9/4)-4/5\end{math}.{ }Since
\begin{math}9/(4\pi) < \mathnormal{e}^{-3/10}\end{math}{ }this{ }proves{ }the{ }indicated{ }bound.
For{ }\begin{math}\mathnormal{t} \geq \log2 > 2/3\end{math},
\begin{displaymath}
 \mathnormal{D}(\mathnormal{e}^{\mathnormal{t}})+4+2\mathnormal{t} \leq \tfrac{1}{2} \mathnormal{c}_{*}\mathnormal{t}+9/25 < 0 .
\end{displaymath}
For{ }\begin{math}0 \leq \mathnormal{t} \leq \log2\end{math}{ }the{ }prime{ }sum{ }is{ }zero{ }and
\begin{math}4\mathnormal{e}^{\mathnormal{t}/2}\geq4+2\mathnormal{t}\end{math},{ }strictly{ }if{ }\begin{math}\mathnormal{t} > 0\end{math}.{ }Finally
\begin{math}4(\mathnormal{e}^{\mathnormal{t}/2}-1)/\mathnormal{t}\to2\end{math}{ }at{ }zero.{ }This{ }forces{ }the{ }asserted{ }optimal
coefficient.
\end{proof}

We{ }next{ }prove{ }the{ }converse,{ }even{ }with{ }a{ }much{ }weaker{ }estimate,{ }and
determine{ }what{ }is{ }preserved{ }by{ }restricting{ }\begin{math}\mathnormal{X}\end{math}{ }to{ }integer{ }powers.

\section{The prime sum on integer powers}\label{sec:power-sampling}

Suzuki \cite{Suzuki} relates the Riemann hypothesis to the
eventual{ }inequality{ }\begin{math}\mathnormal{D}(\mathnormal{X})\leq0\end{math}.{ }How{ }much{ }of{ }the{ }position
of{ }the{ }zeros{ }can{ }one{ }recover{ }from{ }the{ }values{ }at{ }\begin{math}\mathnormal{X} = \mathnormal{j}^{\mathnormal{k}}\end{math}
alone?{ }We{ }shall{ }see{ }that{ }either{ }sign,{ }considered{ }separately,
determines{ }the{ }same{ }extremal{ }abscissa.{ }Put
\begin{displaymath}
 \Theta = \sup_{\rho}\Re\rho,\qquad \vartheta = \Theta-\tfrac{1}{2} .
\end{displaymath}
The{ }functional{ }equation{ }gives{ }\begin{math}0 \leq \vartheta\leq1/2\end{math}.
No{ }zero{ }attaining{ }the{ }supremum{ }will{ }be{ }required.

\begin{theorem}\label{thm:power-exponent}
Suppose{ }\begin{math}0 < \mathnormal{t}_{1} < \mathnormal{t}_{2} < \cdots\end{math}{ }tends{ }to{ }infinity{ }and,{ }for{ }some
\begin{math}\kappa > 0\end{math},
\begin{displaymath}
                   \mathnormal{t}_{\mathnormal{j}+1}-\mathnormal{t}_{\mathnormal{j}} \ll \mathnormal{e}^{-\kappa \mathnormal{t}_{\mathnormal{j}}}.
\end{displaymath}
For{ }either{ }fixed{ }sign{ }\begin{math}\delta \in \{1,-1\}\end{math}{ }one{ }has
\begin{equation}\label{eq:exponent}
 \NumberedFormula{\limsup_{\mathnormal{j} \to \infty}
 \frac{\log(1+(\delta \mathnormal{D}(\mathnormal{e}^{\mathnormal{t}_{\mathnormal{j}}}))_{+})}{\mathnormal{t}_{\mathnormal{j}}}
       = \vartheta .}
\end{equation}
In{ }particular{ }the{ }formula{ }holds{ }at{ }\begin{math}\mathnormal{e}^{\mathnormal{t}_{\mathnormal{j}}} = \mathnormal{j}^{\mathnormal{k}}\end{math}{ }for{ }each{ }fixed
positive{ }integer{ }\begin{math}\mathnormal{k}\end{math},{ }starting{ }at{ }\begin{math}\mathnormal{j} = 2\end{math}.
\end{theorem}

\begin{lemma}\label{lem:power-landau}
Let{ }\begin{math}0 < \mathnormal{b} < \vartheta\end{math}.{ }For{ }either{ }sign{ }\begin{math}\delta\end{math},{ }the{ }inequality
\begin{math}\delta \mathnormal{D}(\mathnormal{e}^{\mathnormal{t}}) \leq \mathnormal{C} \mathnormal{e}^{bt}\end{math}{ }cannot{ }hold{ }for{ }every{ }sufficiently
large{ }\begin{math}\mathnormal{t}\end{math},{ }for{ }any{ }fixed{ }\begin{math}\mathnormal{C}\end{math}.
\end{lemma}
\begin{proof}
Enlarge{ }\begin{math}\mathnormal{C}\end{math}{ }to{ }cover{ }the{ }initial{ }compact{ }interval{ }and{ }put
\begin{math}\mathnormal{h}(\mathnormal{t}) = Ce^{bt}-\delta \mathnormal{D}(\mathnormal{e}^{\mathnormal{t}})\end{math}.{ }This{ }function{ }would{ }be{ }nonnegative.
The{ }Laplace{ }transform{ }of{ }\begin{math}(\mathnormal{t}-\log \mathnormal{r})_{+}\end{math}{ }is{ }\begin{math}\mathnormal{r}^{-\mathnormal{s}}/\mathnormal{s}^{2}\end{math}{ }for
\begin{math}\Re \mathnormal{s} > 0\end{math}.{ }Hence{ }for{ }\begin{math}\Re \mathnormal{s} > 1/2\end{math},{ }by{ }absolute{ }convergence,
\begin{equation}\label{eq:laplace}
 \NumberedFormula{\int_{0}^{\infty} \mathnormal{h}(\mathnormal{t})\mathnormal{e}^{-st}\,\mathrm{d} \mathnormal{t}
 = \frac{\mathnormal{C}}{\mathnormal{s}-\mathnormal{b}}+\delta\left(
 \frac{4}{\mathnormal{s}-1/2}+\frac{1}{\mathnormal{s}^{2}}\frac{\zeta'}{\zeta}(\mathnormal{s}+1/2)\right).}
\end{equation}
The{ }residues{ }at{ }\begin{math}\mathnormal{s} = 1/2\end{math}{ }within{ }the{ }parentheses{ }are{ }\begin{math}4\end{math}{ }and{ }\begin{math}-4\end{math}.
There{ }is{ }no{ }other{ }possible{ }singularity{ }on{ }the{ }real{ }interval{ }\begin{math}\mathnormal{s} > \mathnormal{b}\end{math}.
Indeed{ }for{ }real{ }\begin{math}0 < \mathnormal{u} < 1\end{math}{ }the{ }alternating{ }eta{ }series{ }is{ }positive
and{ }\begin{math}1-2^{1-\mathnormal{u}} < 0\end{math},{ }whence{ }\begin{math}\zeta(\mathnormal{u}) < 0\end{math}.{ }Above{ }one{ }the{ }Euler
product{ }suffices.

There{ }exists{ }a{ }zero{ }with{ }\begin{math}\beta-1/2 > \mathnormal{b}\end{math}.{ }The{ }right{ }side{ }of
\eqref{eq:laplace} has{ }a{ }genuine{ }pole{ }at{ }\begin{math}\mathnormal{s}_{0} = \rho-1/2\end{math},{ }with
residue{ }\begin{math}\delta\,\operatorname{mult}(\rho)/\mathnormal{s}_{0}^{2}\end{math}.{ }Uniqueness{ }of
continuation{ }forces{ }the{ }abscissa{ }of{ }convergence{ }of{ }the{ }integral
to{ }be{ }at{ }least{ }\begin{math}\Re \mathnormal{s}_{0}\end{math},{ }since{ }the{ }integral{ }is{ }holomorphic{ }to{ }the
right{ }of{ }its{ }abscissa.{ }This{ }abscissa{ }is{ }finite{ }and{ }at{ }most{ }\begin{math}1/2\end{math}.
Lemma~\ref{lem:landau} gives{ }a{ }real{ }singularity{ }at{ }a{ }point{ }greater
than{ }\begin{math}\mathnormal{b}\end{math},{ }a{ }contradiction.
\end{proof}

\subsection{Continuity on the logarithmic axis}

The{ }indicator{ }used{ }in{ }\eqref{eq:tri} has{ }an{ }advantage{ }over{ }a
sharp{ }cutoff{ }for{ }the{ }primes.{ }Every{ }zero{ }occurs{ }with{ }two{ }powers
of{ }its{ }shifted{ }ordinate{ }in{ }the{ }denominator.{ }Thus{ }one{ }can{ }estimate
the{ }change{ }over{ }a{ }small{ }distance{ }without{ }differentiating{ }a
conditionally{ }convergent{ }series.

\begin{lemma}\label{lem:increments}
For{ }\begin{math}\mathnormal{t}\geq0\end{math}{ }and{ }\begin{math}0 < \mathnormal{h}\leq1/2\end{math},
\begin{align}
 |\mathnormal{D}(\mathnormal{e}^{\mathnormal{t}})|&\ll 1+\mathnormal{t}+\mathnormal{e}^{\vartheta \mathnormal{t}},\label{eq:size}\\
 |\mathnormal{D}(\mathnormal{e}^{\mathnormal{t}+\mathnormal{h}})-\mathnormal{D}(\mathnormal{e}^{\mathnormal{t}})|&\ll
   \mathnormal{e}^{\vartheta \mathnormal{t}}\mathnormal{h}\log^{2}(2/\mathnormal{h}).\label{eq:change}
\end{align}
\end{lemma}
\begin{proof}
By{ }symmetry{ }\begin{math}|\Re \mathnormal{z}_{\rho}|\leq \vartheta\end{math}{ }for{ }every{ }\begin{math}\rho\end{math}.
Equation{ }\eqref{eq:size} follows{ }directly{ }from{ }\eqref{eq:tri} and
\begin{math}\sum_{\rho} |\mathnormal{z}_{\rho}|^{-2} < \infty\end{math}.{ }For{ }the{ }second{ }assertion{ }use
both{ }the{ }endpoint{ }bound{ }on{ }\begin{math}\cosh\end{math}{ }and{ }the{ }integral{ }of{ }its
derivative.{ }The{ }change{ }in{ }the{ }summand{ }of{ }\begin{math}\mathnormal{S}\end{math}{ }has{ }absolute{ }value
at{ }most
\begin{displaymath}
  2\mathnormal{e}^{\vartheta(\mathnormal{t}+\mathnormal{h})}
           \min\{\mathnormal{h}/|\mathnormal{z}_{\rho}|,\ |\mathnormal{z}_{\rho}|^{-2}\}.
\end{displaymath}
The{ }zero{ }count{ }through{ }\begin{math}\mathnormal{U}\end{math}{ }is{ }\begin{math}\mathnormal{O}(\mathnormal{U}\log(2\mathnormal{U}))\end{math}{ }for{ }\begin{math}\mathnormal{U}\geq2\end{math}.
Grouping{ }in{ }dyadic{ }intervals{ }up{ }to{ }\begin{math}1/\mathnormal{h}\end{math}{ }and{ }above{ }\begin{math}1/\mathnormal{h}\end{math}{ }gives,
respectively,{ }bounds{ }\begin{math}\mathnormal{O}(\mathnormal{h}\log^{2}(2/\mathnormal{h}))\end{math}{ }and{ }\begin{math}\mathnormal{O}(\mathnormal{h}\log(2/\mathnormal{h}))\end{math}{ }for
the{ }sums{ }of{ }the{ }minima.{ }The{ }same{ }argument{ }for{ }the{ }change{ }in{ }\begin{math}\mathnormal{R}\end{math}
uses{ }\begin{math}1-\mathnormal{e}^{-\mathnormal{u}} \leq \min(\mathnormal{u},1)\end{math}{ }and{ }the{ }arithmetic{ }progression
\begin{math}2\mathnormal{j}+1/2\end{math}.{ }Its{ }contribution{ }is{ }\begin{math}\mathnormal{O}(\mathnormal{h}\log(2/\mathnormal{h}))\end{math}.{ }The{ }linear{ }term
contributes{ }\begin{math}\mathnormal{O}(\mathnormal{h})\end{math}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:power-exponent}]
The{ }upper{ }bound{ }follows{ }from{ }\eqref{eq:size}.{ }When{ }\begin{math}\vartheta = 0\end{math}
this{ }proves{ }equality,{ }since{ }the{ }quotient{ }is{ }nonnegative.
Otherwise{ }suppose{ }the{ }upper{ }limit{ }is{ }\begin{math}\mathnormal{l} < \vartheta\end{math}.{ }Choose
\begin{displaymath}
             \mathnormal{l} < \mathnormal{c} < \mathnormal{b} < \vartheta,\qquad \vartheta-\kappa < \mathnormal{b} .
\end{displaymath}
For{ }all{ }sufficiently{ }large{ }\begin{math}\mathnormal{j}\end{math}{ }one{ }has
\begin{math}\delta \mathnormal{D}(\mathnormal{e}^{\mathnormal{t}_{\mathnormal{j}}}) \leq \mathnormal{e}^{ct_{\mathnormal{j}}}\end{math}.{ }For{ }\begin{math}\mathnormal{t}_{\mathnormal{j}} \leq \mathnormal{t} \leq \mathnormal{t}_{\mathnormal{j}+1}\end{math}
the{ }change{ }from{ }this{ }value{ }is{ }bounded{ }by
\begin{math}\mathnormal{O}(\mathnormal{e}^{(\vartheta-\kappa)\mathnormal{t}_{\mathnormal{j}}}(1+\mathnormal{t}_{\mathnormal{j}})^{2})\end{math}{ }by{ }\eqref{eq:change}.
Here{ }\begin{math}\mathnormal{h}\log^{2}(2/\mathnormal{h})\end{math}{ }increases{ }for{ }all{ }sufficiently{ }small{ }\begin{math}\mathnormal{h} > 0\end{math}.
Consequently{ }\begin{math}\delta \mathnormal{D}(\mathnormal{e}^{\mathnormal{t}}) \leq \mathnormal{C} \mathnormal{e}^{bt}\end{math}{ }on{ }the{ }whole{ }remaining
half-line.{ }This{ }contradicts{ }Lemma~\ref{lem:power-landau}.
Finally{ }\begin{math}\mathnormal{k}\log(1+1/\mathnormal{j}) \leq \mathnormal{k} \mathnormal{e}^{-\mathnormal{t}_{\mathnormal{j}}/\mathnormal{k}}\end{math}{ }for{ }\begin{math}\mathnormal{t}_{\mathnormal{j}} = \mathnormal{k}\log \mathnormal{j}\end{math},
as{ }required.
\end{proof}

\begin{corollary}\label{cor:sharp}
Each{ }of{ }the{ }following{ }is{ }equivalent{ }to{ }RH.
\begin{enumerate}
\item Inequality \eqref{eq:strong} holds throughout \begin{math}\mathnormal{X}\geq1\end{math}.
\item For one fixed integer \begin{math}\mathnormal{k}\geq1\end{math} and one constant \begin{math}\mathnormal{C}\end{math},
\begin{math}\mathnormal{D}(\mathnormal{j}^{\mathnormal{k}}) \leq \mathnormal{C}\log(\mathnormal{j}^{\mathnormal{k}})\end{math}{ }for{ }every{ }sufficiently{ }large{ }integer{ }\begin{math}\mathnormal{j}\end{math}.
\item For one such \begin{math}\mathnormal{k}\end{math} and every \begin{math}\epsilon > 0\end{math},
\begin{math}\mathnormal{D}(\mathnormal{j}^{\mathnormal{k}}) \leq \mathnormal{C}_{\epsilon} \mathnormal{j}^{\epsilon}\end{math}{ }for{ }every{ }\begin{math}\mathnormal{j}\geq2\end{math}.
\end{enumerate}
\end{corollary}
\begin{proof}
Proposition~\ref{prop:strong} gives{ }the{ }first{ }assertion{ }from{ }RH.
The{ }implications{ }to{ }the{ }second{ }and{ }third{ }are{ }immediate.{ }The{ }third
forces{ }the{ }upper{ }limit{ }in{ }\eqref{eq:exponent} to{ }be{ }zero{ }for{ }the
positive{ }sign.{ }Thus{ }\begin{math}\Theta = 1/2\end{math}{ }and{ }reflection{ }proves{ }RH.
\end{proof}

The{ }order{ }of{ }the{ }quantifiers{ }matters{ }here.{ }The{ }assertion{ }that
\begin{math}\mathnormal{D}(\mathnormal{X}) < 0\end{math}{ }at{ }arbitrarily{ }large{ }values{ }of{ }\begin{math}\mathnormal{X}\end{math}{ }chosen{ }after
the{ }signs{ }are{ }known{ }is{ }too{ }weak{ }for{ }this{ }argument.{ }Even{ }if
\begin{math}\vartheta\end{math}{ }were{ }positive,{ }Lemma~\ref{lem:power-landau} with
\begin{math}\delta = -1\end{math}{ }would{ }give{ }that{ }assertion.{ }For{ }the{ }compact{ }minima
a{ }single{ }zero{ }persists{ }at{ }every{ }subsequent{ }stage.

\section{Interpolation between fourth powers}\label{sec:quartic}

For{ }fourth{ }powers{ }we{ }can{ }estimate{ }the{ }interpolation{ }error
in{ }absolute{ }terms.{ }The{ }estimate{ }uses{ }the{ }shape{ }of{ }the
weight{ }alone.

\begin{proposition}\label{prop:chord}
Let{ }\begin{math}\mathnormal{m}\geq1\end{math}{ }be{ }an{ }integer{ }and{ }\begin{math}\mathnormal{m}^{4} \leq \mathnormal{x} \leq (\mathnormal{m}+1)^{4}\end{math}.{ }With{ }\begin{math}\eta = \log(\mathnormal{x}/\mathnormal{m}^{4})/(4\log(1+1/\mathnormal{m}))\end{math},{ }we{ }have
\begin{displaymath}
 \mathnormal{D}(\mathnormal{x}) \leq (1-\eta)\mathnormal{D}(\mathnormal{m}^{4})+\eta \mathnormal{D}((\mathnormal{m}+1)^{4})
          +2(\mathnormal{m}+1)^{2}\log^{2}(1+1/\mathnormal{m}).
\end{displaymath}
\end{proposition}
\begin{proof}
In{ }the{ }variable{ }\begin{math}\mathnormal{t} = \log \mathnormal{x}\end{math},{ }the{ }function{ }\begin{math}\mathcal{P}(\mathnormal{e}^{\mathnormal{t}})\end{math}{ }is{ }a{ }sum{ }of{ }convex{ }functions{ }with{ }nonnegative{ }weights.{ }It{ }lies{ }below{ }the{ }chord{ }of{ }its{ }two{ }endpoint{ }values.{ }Write{ }\begin{math}\mathnormal{g}(\mathnormal{t}) = 4\mathnormal{e}^{\mathnormal{t}/2}\end{math}.{ }On{ }an{ }interval{ }\begin{math}[\mathnormal{u},\mathnormal{v}]\end{math},{ }the{ }excess{ }of{ }the{ }chord{ }of{ }\begin{math}\mathnormal{g}\end{math}{ }over{ }\begin{math}\mathnormal{g}(\mathnormal{t})\end{math}{ }is{ }at{ }most{ }\begin{math}\sup_{[\mathnormal{u},\mathnormal{v}]}\mathnormal{g}''\,(\mathnormal{t}-\mathnormal{u})(\mathnormal{v}-\mathnormal{t})/2\end{math}.{ }This{ }follows{ }by{ }subtracting{ }from{ }\begin{math}\mathnormal{g}\end{math}{ }a{ }quadratic{ }of{ }constant{ }second{ }derivative{ }\begin{math}\sup \mathnormal{g}''\end{math}{ }and{ }using{ }concavity.{ }Here{ }\begin{math}\mathnormal{g}''(\mathnormal{v}) = (\mathnormal{m}+1)^{2}\end{math}{ }and{ }\begin{math}\mathnormal{v}-\mathnormal{u} = 4\log(1+1/\mathnormal{m})\end{math}.{ }Substitution{ }proves{ }the{ }bound.
\end{proof}

In{ }particular{ }the{ }error{ }is{ }bounded{ }for{ }every{ }\begin{math}\mathnormal{m}\end{math}.{ }If{ }\begin{math}\mathnormal{D}(\mathnormal{m}^{4}) \leq \mathnormal{C}\log(\mathnormal{m}^{4})\end{math}{ }at{ }all{ }sufficiently{ }large{ }\begin{math}\mathnormal{m}\end{math},{ }interpolation{ }gives{ }\begin{math}\mathnormal{D}(\mathnormal{x}) \leq \mathnormal{C}\log \mathnormal{x}+\mathnormal{O}(1)\end{math}{ }at{ }all{ }sufficiently{ }large{ }real{ }\begin{math}\mathnormal{x}\end{math}.{ }The{ }proof{ }of{ }Lemma~\ref{lem:power-landau} then{ }excludes{ }any{ }zero{ }to{ }the{ }right{ }of{ }the{ }line.

\section{An integer comparison on intervals between squares}
\label{sec:boxratio}

Take{ }the{ }difference{ }of{ }the{ }prime{ }sums{ }at{ }\begin{math}\mathnormal{x}\end{math}{ }and{ }\begin{math}4\mathnormal{x}\end{math}.
Their{ }common{ }constant{ }disappears.{ }We{ }shall{ }add{ }these
differences{ }at{ }consecutive{ }squares,{ }retaining{ }their{ }signs.
An{ }advantage{ }of{ }this{ }choice{ }of{ }arguments{ }is{ }that{ }on{ }clearing
denominators{ }we{ }obtain{ }a{ }comparison{ }of{ }two{ }integers.
All{ }prime{ }powers{ }enter,{ }without{ }any{ }congruence{ }restriction.

For{ }\begin{math}\mathnormal{M}\geq2\end{math}{ }an{ }integer{ }put{ }\begin{math}\mathnormal{L}_{\mathnormal{M}} =\operatorname{lcm}(1,\ldots,4\mathnormal{M}^{2})\end{math}{ }and
\begin{align}
 \mathnormal{w}_{\mathnormal{r}}(\mathnormal{M})&= \sum_{\substack{2 \leq \mathnormal{m} \leq \mathnormal{M}\\ \mathnormal{r}\leq4\mathnormal{m}^{2}}}
       \mathnormal{m}\left(\frac{1}{\max(\mathnormal{m}^{2},\mathnormal{r})}-\frac{1}{4\mathnormal{m}^{2}}\right),\notag\\
 \mathnormal{P}(\mathnormal{M})&= \prod_{\mathnormal{p}^{\mathnormal{j}}\leq4\mathnormal{M}^{2}}\mathnormal{p}^{\mathnormal{L}_{\mathnormal{M}} \mathnormal{w}_{\mathnormal{p}^{\mathnormal{j}}}(\mathnormal{M})} .
 \label{eq:box-product}
\end{align}
Here{ }\begin{math}\mathnormal{p}\end{math}{ }runs{ }over{ }primes{ }and{ }\begin{math}\mathnormal{j}\end{math}{ }over{ }positive{ }integers.
Each{ }exponent{ }is{ }a{ }nonnegative{ }integer.{ }Indeed,{ }write{ }each{ }term{ }as
\begin{math}\mathnormal{m}/\max(\mathnormal{m}^{2},\mathnormal{r})-1/(4\mathnormal{m})\end{math}.{ }The{ }two{ }denominators{ }after{ }reduction
divide{ }\begin{math}\mathnormal{L}_{\mathnormal{M}}\end{math}{ }separately.

\begin{theorem}\label{thm:boxratio}
The{ }following{ }assertions{ }are{ }equivalent.
\begin{enumerate}
\item The Riemann hypothesis holds.
\item For every integer \begin{math}\mathnormal{M}\geq2\end{math},
\begin{equation}
                \NumberedFormula{\mathnormal{P}(\mathnormal{M}) > 2^{(\mathnormal{M}^{2}-1)\mathnormal{L}_{\mathnormal{M}}}.}
\label{eq:box-test}
\end{equation}
\item Inequality \eqref{eq:box-test} holds for every sufficiently
large{ }integer{ }\begin{math}\mathnormal{M}\end{math}.
\end{enumerate}
\end{theorem}

Appendix~\ref{sec:checks} gives{ }a{ }second{ }expression{ }for{ }\begin{math}\mathnormal{P}(\mathnormal{M})\end{math}
using{ }only{ }least{ }common{ }multiples.
In{ }the{ }square{ }root{ }variable{ }an{ }elementary{ }derivative{ }bound
will{ }suffice{ }to{ }compare{ }the{ }signed{ }sum{ }with{ }its{ }integral.
The{ }equivalence{ }and{ }Theorem~\ref{thm:RH}
give{ }\eqref{eq:box-test} for{ }every{ }\begin{math}\mathnormal{M}\geq2\end{math}.

\subsection{The signed sum and its transform}

For{ }\begin{math}\mathnormal{x}\geq1\end{math}{ }write
\begin{displaymath}
 \mathnormal{S}(\mathnormal{x}) = \sum_{\mathnormal{r} \leq \mathnormal{x}}\Lambda(\mathnormal{r})(1/\mathnormal{r}-1/\mathnormal{x}),\qquad
 \mathnormal{J}(\mathnormal{x}) = \log4-\mathnormal{S}(4\mathnormal{x})+\mathnormal{S}(\mathnormal{x}).
\end{displaymath}
At{ }\begin{math}\mathnormal{x} = \mathnormal{m}^{2}\end{math},{ }the{ }difference{ }\begin{math}\mathnormal{S}(4\mathnormal{x})-\mathnormal{S}(\mathnormal{x})\end{math}{ }has{ }weight{ }\begin{math}3/(4\mathnormal{m}^{2})\end{math}
on{ }\begin{math}\mathnormal{r} \leq \mathnormal{m}^{2}\end{math}{ }and{ }\begin{math}1/\mathnormal{r}-1/(4\mathnormal{m}^{2})\end{math}{ }on{ }\begin{math}\mathnormal{m}^{2} < \mathnormal{r}\leq4\mathnormal{m}^{2}\end{math}.
Consequently,{ }putting{ }\begin{math}\mathnormal{f}(\mathnormal{u}) = uJ(\mathnormal{u}^{2})\end{math},{ }we{ }have
\begin{equation}\label{eq:box-signed}
 \NumberedFormula{\mathnormal{B}(\mathnormal{M}): = \sum_{\mathnormal{m} = 2}^{\mathnormal{M}} \mathnormal{f}(\mathnormal{m})
    = (\mathnormal{M}^{2}+\mathnormal{M}-2)\log2-\frac{\log \mathnormal{P}(\mathnormal{M})}{\mathnormal{L}_{\mathnormal{M}}}.}
\end{equation}
Thus{ }\eqref{eq:box-test} requires{ }a{ }signed{ }sum{ }less{ }than
\begin{math}(\mathnormal{M}-1)\log2\end{math}.

\begin{proof}[From (3) to (1)]
In{ }fact{ }it{ }suffices{ }to{ }have{ }\begin{math}\sum_{\mathnormal{m} = 2}^{\mathnormal{M}} \mathnormal{f}(\mathnormal{m}) \leq CM\end{math}{ }with
any{ }fixed{ }\begin{math}\mathnormal{C}\end{math}{ }and{ }all{ }large{ }\begin{math}\mathnormal{M}\end{math}.
Put{ }\begin{math}\psi(\mathnormal{x}) = \sum_{\mathnormal{r} \leq \mathnormal{x}}\Lambda(\mathnormal{r})\end{math}.{ }By{ }partial{ }summation,
\begin{displaymath}
       \mathnormal{S}(\mathnormal{x}) = \int_{1}^{\mathnormal{x}}\psi(\mathnormal{v})\frac{dv}{\mathnormal{v}^{2}}.
\end{displaymath}
Chebyshev's{ }estimate{ }\begin{math}\psi(\mathnormal{x}) \ll \mathnormal{x}\end{math}{ }follows,{ }for{ }example,{ }by
\begin{math}\psi(2\mathnormal{n})-\psi(\mathnormal{n}) \leq \log\binom{2\mathnormal{n}}{\mathnormal{n}}\leq2\mathnormal{n}\log2\end{math}{ }and{ }summation
at{ }powers{ }of{ }two.{ }The{ }first{ }inequality{ }follows{ }from{ }the{ }factorial
valuation{ }formula,{ }since{ }each{ }prime{ }power{ }in{ }\begin{math}(\mathnormal{n},2\mathnormal{n}]\end{math}{ }contributes
and{ }every{ }other{ }contribution{ }is{ }nonnegative.

It{ }follows{ }that{ }\begin{math}\mathnormal{J}(\mathnormal{x}) = \mathnormal{O}(1)\end{math}{ }and{ }\begin{math}\mathnormal{J}'(\mathnormal{x}) = \mathnormal{O}(1/\mathnormal{x})\end{math}{ }almost{ }everywhere.
Since{ }\begin{math}\mathnormal{S}\end{math}{ }is{ }locally{ }absolutely{ }continuous,{ }so{ }is{ }\begin{math}\mathnormal{f}\end{math},{ }and
\begin{math}\mathnormal{f}'(\mathnormal{u}) = \mathnormal{J}(\mathnormal{u}^{2})+2\mathnormal{u}^{2}\mathnormal{J}'(\mathnormal{u}^{2}) = \mathnormal{O}(1)\end{math}{ }almost{ }everywhere.
The{ }difference{ }between{ }\begin{math}\mathnormal{f}(\mathnormal{m})\end{math}{ }and{ }\begin{math}\int_{\mathnormal{m}-1}^{\mathnormal{m}} \mathnormal{f}(\mathnormal{u})\,du\end{math}{ }is
bounded{ }independently{ }of{ }\begin{math}\mathnormal{m}\end{math}.{ }The{ }final{ }incomplete{ }interval
contributes{ }\begin{math}\mathnormal{O}(\sqrt{\mathnormal{X}})\end{math}{ }since{ }\begin{math}\mathnormal{f}(\mathnormal{u}) = \mathnormal{O}(\mathnormal{u})\end{math}.{ }Hence
\begin{equation}\label{eq:box-int}
 \NumberedFormula{\mathnormal{A}(\mathnormal{X}): = \int_{1}^{\mathnormal{X}} \mathnormal{J}(\mathnormal{x})\,dx = 2\int_{1}^{\sqrt{\mathnormal{X}}}\mathnormal{f}(\mathnormal{u})\,du
                 \leq \mathnormal{C}_{1}\sqrt{\mathnormal{X}}\qquad (\mathnormal{X}\geq1).}
\end{equation}

For{ }\begin{math}\Re \mathnormal{s} > 1\end{math},{ }direct{ }integration{ }of{ }the{ }individual{ }terms{ }gives
\begin{displaymath}
 \int_{1}^{\infty} \mathnormal{S}(\mathnormal{x})\mathnormal{x}^{-\mathnormal{s}}\,dx =
       -\frac{1}{\mathnormal{s}(\mathnormal{s}-1)}\frac{\zeta'}{\zeta}(\mathnormal{s}).
\end{displaymath}
The{ }Euler{ }series{ }is{ }absolutely{ }convergent{ }there.{ }Substitution
in{ }the{ }integral{ }of{ }\begin{math}\mathnormal{S}(4\mathnormal{x})\end{math}{ }yields
\begin{align}
 \mathnormal{H}(\mathnormal{s})&: = \int_{1}^{\infty} \mathnormal{J}(\mathnormal{x})\mathnormal{x}^{-\mathnormal{s}}\,dx\notag\\
 &= \frac{\log4}{\mathnormal{s}-1}
   -\frac{1-4^{\mathnormal{s}-1}}{\mathnormal{s}(\mathnormal{s}-1)}\frac{\zeta'}{\zeta}(\mathnormal{s})
      +4^{\mathnormal{s}-1}\int_{1}^{4} \mathnormal{S}(\mathnormal{y})\mathnormal{y}^{-\mathnormal{s}}\,dy .
 \label{eq:box-transform}
\end{align}
At{ }\begin{math}\mathnormal{s} = 1\end{math}{ }the{ }first{ }two{ }terms{ }have{ }opposite{ }residues.
There{ }are{ }no{ }real{ }zeros{ }of{ }\begin{math}\zeta\end{math}{ }between{ }zero{ }and{ }one,{ }by
the{ }alternating{ }series.{ }In{ }particular{ }\begin{math}\mathnormal{H}\end{math}{ }is{ }regular{ }on{ }the
real{ }interval{ }\begin{math}(1/2,\infty)\end{math}.{ }Every{ }zero{ }\begin{math}\rho\end{math}{ }with
\begin{math}1/2 < \Re\rho < 1\end{math}{ }gives{ }a{ }pole{ }of{ }\begin{math}\mathnormal{H}\end{math},{ }since{ }\begin{math}|4^{\rho-1}| < 1\end{math}.

By{ }\eqref{eq:box-int} the{ }Mellin{ }integral
\begin{displaymath}
 \int_{1}^{\infty} (\mathnormal{C}_{1}\sqrt{\mathnormal{X}}-\mathnormal{A}(\mathnormal{X}))\mathnormal{X}^{-\mathnormal{s}-1}\,dX
      = \frac{\mathnormal{C}_{1}}{\mathnormal{s}-1/2}-\frac{\mathnormal{H}(\mathnormal{s})}{\mathnormal{s}}
\end{displaymath}
has{ }nonnegative{ }weight.{ }The{ }identity{ }follows{ }by{ }integration{ }by
parts{ }for{ }\begin{math}\Re \mathnormal{s} > 1\end{math},{ }since{ }\begin{math}\mathnormal{A}(\mathnormal{X}) = \mathnormal{O}(\mathnormal{X})\end{math}.{ }Substituting{ }\begin{math}\mathnormal{X} = \mathnormal{e}^{\mathnormal{t}}\end{math}
puts{ }the{ }integral{ }in{ }the{ }form{ }of{ }Lemma~\ref{lem:landau}.
A{ }pole{ }at{ }\begin{math}\rho\end{math}{ }would{ }force{ }the{ }abscissa{ }of{ }convergence{ }to{ }be
at{ }least{ }\begin{math}\Re\rho\end{math},{ }producing{ }a{ }real{ }singularity{ }above{ }\begin{math}1/2\end{math}.
This{ }is{ }impossible.{ }Reflection{ }in{ }the{ }functional{ }equation
completes{ }the{ }implication.
\end{proof}

\subsection{The converse and the constant in the integer test}

\begin{proof}[From (1) to (2)]
We{ }first{ }derive{ }an{ }unconditional{ }explicit{ }formula{ }in{ }the
normalisation{ }used{ }here.{ }With{ }\begin{math}\gamma_{\!\mathnormal{E}}\end{math}{ }Euler's{ }constant,
\begin{align}
 \mathnormal{S}(\mathnormal{x}) = {}&\log \mathnormal{x}-1-\gamma_{\!\mathnormal{E}}+\frac{\log(2\pi)}{\mathnormal{x}}
     +\sum_{\rho}\frac{\mathnormal{x}^{\rho-1}}{\rho(1-\rho)}
     -\sum_{\mathnormal{k}\geq1}\frac{\mathnormal{x}^{-2\mathnormal{k}-1}}{2\mathnormal{k}(2\mathnormal{k}+1)} .
 \label{eq:boxExplicit}
\end{align}
All{ }nontrivial{ }zeros{ }are{ }counted{ }with{ }their{ }multiplicities.
For details of the classical product for \begin{math}\xi\end{math} see \cite{Edwards}.
Its{ }logarithmic{ }derivative{ }at{ }one{ }and{ }zero,{ }together{ }with
\begin{math}\xi(\mathnormal{s}) = \xi(1-\mathnormal{s})\end{math},{ }gives
\begin{equation}
 \NumberedFormula{\sum_{\rho}\frac{1}{\rho(1-\rho)}
   = 2\frac{\xi'}{\xi}(1) = 2+\gamma_{\!\mathnormal{E}}-\log(4\pi).}
 \label{eq:boxzero}
\end{equation}
The{ }last{ }evaluation{ }uses{ }the{ }Laurent{ }expansion{ }of{ }\begin{math}\zeta\end{math}{ }at{ }one
and{ }\begin{math}\Gamma'(1/2)/\Gamma(1/2) = -\gamma_{\!\mathnormal{E}}-2\log2\end{math}.

To{ }verify{ }\eqref{eq:boxExplicit},{ }subtract{ }the{ }finite{ }part{ }at{ }one
in{ }the{ }logarithmic{ }derivative{ }of{ }the{ }product.{ }The{ }partial{ }fractions
of{ }the{ }gamma{ }factor{ }give
\begin{displaymath}
 -\frac{\zeta'}{\zeta}(\mathnormal{s})
 = \frac{1}{\mathnormal{s}-1}-\gamma_{\!\mathnormal{E}}
   +(\mathnormal{s}-1)\sum_{\lambda}
      \frac{1}{(\mathnormal{s}-\lambda)(1-\lambda)} ,
\end{displaymath}
where{ }\begin{math}\lambda\end{math}{ }runs{ }over{ }the{ }nontrivial{ }zeros{ }and{ }\begin{math}-2,-4,\ldots\end{math}.
The{ }differences{ }converge{ }absolutely{ }by{ }the{ }order-one{ }product.
Divide{ }by{ }\begin{math}\mathnormal{s}(\mathnormal{s}-1)\end{math}{ }and{ }use
\begin{displaymath}
 \frac{1}{\mathnormal{s}(\mathnormal{s}-\lambda)(1-\lambda)}
 = \frac{1}{\lambda(1-\lambda)}
       \left(\frac{1}{\mathnormal{s}-\lambda}-\frac{1}{\mathnormal{s}}\right).
\end{displaymath}
The{ }coefficient{ }of{ }\begin{math}1/\mathnormal{s}\end{math}{ }is
\begin{math}1+\gamma_{\!\mathnormal{E}}-\sum_{\lambda} 1/(\lambda(1-\lambda)) = \log(2\pi)\end{math}
by{ }\eqref{eq:boxzero} and{ }\begin{math}\sum_{\mathnormal{k}\geq1}1/(2\mathnormal{k}(2\mathnormal{k}+1)) = 1-\log2\end{math}.
This{ }is{ }precisely{ }the{ }transform{ }of{ }the{ }right{ }side{ }of
\eqref{eq:boxExplicit} against{ }\begin{math}\mathnormal{x}^{-\mathnormal{s}}\,dx\end{math}{ }for{ }\begin{math}\Re \mathnormal{s} > 1\end{math}.
Absolute{ }convergence{ }permits{ }termwise{ }integration.{ }Both{ }sides
are{ }continuous,{ }so{ }uniqueness{ }of{ }the{ }Laplace{ }transform{ }after
\begin{math}\mathnormal{x} = \mathnormal{e}^{\mathnormal{t}}\end{math}{ }proves{ }the{ }identity.

For{ }the{ }implication{ }from{ }(1){ }to{ }(2),{ }assume{ }RH.{ }Each{ }\begin{math}\rho(1-\rho) = |\rho|^{2}\end{math}{ }is{ }positive.{ }The{ }contribution
of{ }the{ }trivial{ }zeros{ }to{ }\begin{math}\mathnormal{S}(\mathnormal{x})-\mathnormal{S}(4\mathnormal{x})\end{math}{ }is{ }negative.{ }Hence
\begin{displaymath}
 \mathnormal{f}(\mathnormal{m}) \leq \frac{3\log(2\pi)}{4\mathnormal{m}}
              +\frac{3}{2}\bigl(2+\gamma_{\!\mathnormal{E}}-\log(4\pi)\bigr).
\end{displaymath}
For{ }clarity,{ }\begin{math}\log(2\pi) < 2\end{math}{ }and{ }\begin{math}\log(4\pi) > 5/2\end{math}{ }follow{ }from
\begin{math}157/50 < \pi < 22/7\end{math}{ }and{ }\begin{math}8/3 < \mathnormal{e} < 11/4\end{math}.{ }Also{ }\begin{math}\log2 > 693/1000\end{math}
by{ }the{ }first{ }three{ }terms{ }of{ }the{ }series{ }for
\begin{math}2\operatorname{arctanh}(1/3)\end{math}.{ }Thus
\begin{math}\gamma_{\!\mathnormal{E}} < \sum_{\mathnormal{k} = 1}^{16}1/\mathnormal{k}-4\log2 < 61/100\end{math}.
For{ }\begin{math}\mathnormal{m}\geq3\end{math}{ }this{ }gives{ }\begin{math}\mathnormal{f}(\mathnormal{m}) < 1/2+33/200 < \log2\end{math}.

For{ }\begin{math}\mathnormal{m} = 2\end{math},{ }Appendix~\ref{sec:checks} gives
\begin{math}2(\mathnormal{S}(16)-\mathnormal{S}(4)) > 3\log2\end{math}{ }by{ }an{ }elementary{ }calculation.
Thus{ }\begin{math}\mathnormal{f}(2) = 4\log2-2(\mathnormal{S}(16)-\mathnormal{S}(4)) < \log2\end{math}.
Summation{ }in{ }\eqref{eq:box-signed} proves{ }\eqref{eq:box-test}.
The{ }second{ }assertion{ }plainly{ }implies{ }the{ }third.
\end{proof}

The{ }direction{ }of{ }the{ }last{ }calculation{ }matters.{ }The{ }elementary
comparison{ }at{ }\begin{math}\mathnormal{m} = 2\end{math}{ }holds{ }unconditionally.{ }The{ }bound{ }just{ }used
for{ }every{ }\begin{math}\mathnormal{m}\geq3\end{math}{ }relies{ }on{ }the{ }location{ }of{ }the{ }zeros.
For{ }the{ }implication{ }to{ }RH{ }it{ }would{ }suffice{ }to{ }control{ }the
partial{ }sums{ }in{ }\eqref{eq:box-signed} by{ }any{ }linear{ }upper{ }bound.

\subsection{A one-sided square test without a character}\label{sec:one-sided-square}
We{ }can{ }use{ }\begin{math}\mathnormal{S}\end{math}{ }at{ }a{ }single{ }scale{ }and{ }dispense{ }with{ }the{ }modulus.{ }Put
\begin{displaymath}
              \mathnormal{E}(\mathnormal{x}) = \mathnormal{S}(\mathnormal{x})-\log \mathnormal{x}+1+\gamma_{\!\mathnormal{E}}.
\end{displaymath}
For{ }integers{ }\begin{math}\mathnormal{h}\geq2\end{math}{ }consider{ }the{ }inequality
\begin{equation}\label{eq:bare}
                     \NumberedFormula{hE(\mathnormal{h}^{2})\leq1 .}
\end{equation}
It{ }holds{ }for{ }every{ }such{ }\begin{math}\mathnormal{h}\end{math}{ }if{ }and{ }only{ }if{ }the{ }Riemann{ }hypothesis
holds.{ }Even{ }its{ }validity{ }for{ }all{ }sufficiently{ }large{ }\begin{math}\mathnormal{h}\end{math}{ }suffices.

\begin{proof}
For{ }the{ }forward{ }implication{ }from{ }RH,{ }each
\begin{math}\rho(1-\rho) = |\rho|^{2}\end{math}{ }and{ }\begin{math}|\mathnormal{h}^{2\rho-1}| = 1\end{math}.{ }Dropping{ }the
negative{ }trivial-zero{ }sum{ }in{ }\eqref{eq:boxExplicit} and{ }using
\eqref{eq:boxzero} gives,{ }for{ }\begin{math}\mathnormal{h}\geq3\end{math},
\begin{displaymath}
       hE(\mathnormal{h}^{2}) \leq \frac{\log(2\pi)}{\mathnormal{h}}+2+\gamma_{\!\mathnormal{E}}-\log(4\pi)
                   < 2/3+11/100 < 1.
\end{displaymath}
For{ }\begin{math}\mathnormal{h} = 2\end{math}{ }the{ }finite{ }sum{ }is{ }\begin{math}\mathnormal{S}(4) = \tfrac{1}{4}\log2+\tfrac{1}{12}\log3\end{math}.
Thus{ }\begin{math}\mathnormal{E}(4) = 1+\gamma_{\!\mathnormal{E}}-(7/4)\log2+(\log3)/12 < 1/2\end{math}{ }by{ }the
bounds{ }above{ }and{ }\begin{math}\log3 < 11/10\end{math},{ }the{ }latter{ }following{ }by{ }summing
the{ }exponential{ }series{ }through{ }degree{ }five{ }at{ }\begin{math}11/10\end{math}.

Conversely,{ }assume{ }only{ }\eqref{eq:bare} beyond{ }some{ }index.
The{ }function{ }\begin{math}\mathnormal{S}\end{math}{ }is{ }nondecreasing{ }since{ }every{ }individual{ }ramp
has{ }this{ }property{ }and{ }the{ }coefficients{ }are{ }nonnegative.{ }With
\begin{math}\mathnormal{h} = \lceil\sqrt{\mathnormal{x}}\rceil\end{math}{ }it{ }follows,{ }for{ }all{ }large{ }\begin{math}\mathnormal{x}\end{math},{ }that
\begin{displaymath}
 \mathnormal{E}(\mathnormal{x}) \leq \mathnormal{E}(\mathnormal{h}^{2})+2\log(\mathnormal{h}/\sqrt{\mathnormal{x}})
       \leq 1/\mathnormal{h}+2/\sqrt{\mathnormal{x}} \leq 3/\sqrt{\mathnormal{x}} .
\end{displaymath}
For{ }\begin{math}\Re \mathnormal{s} > 1\end{math},{ }termwise{ }integration{ }of{ }the{ }ramps{ }gives
\begin{displaymath}
 \int_{1}^{\infty} \mathnormal{E}(\mathnormal{x})\mathnormal{x}^{-\mathnormal{s}}\,\mathrm{d} \mathnormal{x}
 = -\frac{\zeta'(\mathnormal{s})}{\mathnormal{s}(\mathnormal{s}-1)\zeta(\mathnormal{s})}
  -\frac{1}{(\mathnormal{s}-1)^{2}}+\frac{1+\gamma_{\!\mathnormal{E}}}{\mathnormal{s}-1}.
\end{displaymath}
Indeed{ }the{ }integral{ }of{ }the{ }ramp{ }at{ }\begin{math}\mathnormal{r}\end{math}{ }is{ }\begin{math}\mathnormal{r}^{-\mathnormal{s}}/(\mathnormal{s}(\mathnormal{s}-1))\end{math}.
The{ }Laurent{ }expansion{ }cancels{ }both{ }polar{ }terms{ }at{ }one.{ }On
\begin{math}1/2 < \mathnormal{s} < 1\end{math}{ }the{ }alternating{ }zeta{ }series{ }excludes{ }real{ }zeros.
A{ }nonreal{ }zero{ }\begin{math}\rho\end{math}{ }of{ }multiplicity{ }\begin{math}\mathnormal{m}_{\rho}\end{math}{ }to{ }the{ }right
of{ }\begin{math}1/2\end{math}{ }would{ }give{ }residue{ }\begin{math}-\mathnormal{m}_{\rho}/(\rho(\rho-1))\neq0\end{math}.

Take{ }\begin{math}\mathnormal{X}\end{math}{ }sufficiently{ }large{ }that{ }\begin{math}3\mathnormal{x}^{-1/2}-\mathnormal{E}(\mathnormal{x})\end{math}{ }is
nonnegative{ }for{ }\begin{math}\mathnormal{x} \geq \mathnormal{X}\end{math}.{ }Its{ }transform{ }on{ }that{ }interval{ }is
the{ }negative{ }of{ }the{ }displayed{ }transform{ }plus
\begin{math}3\mathnormal{X}^{1/2-\mathnormal{s}}/(\mathnormal{s}-1/2)\end{math}{ }and{ }an{ }entire{ }correction{ }from{ }\begin{math}[1,\mathnormal{X}]\end{math}.
A{ }pole{ }at{ }\begin{math}\rho\end{math}{ }would{ }force{ }the{ }abscissa{ }of{ }convergence{ }to
lie{ }in{ }\begin{math}[\Re\rho,1]\end{math}.{ }Under{ }\begin{math}\mathnormal{x} = \mathnormal{e}^{\mathnormal{t}}\end{math}{ }this{ }is{ }the{ }Laplace
transform{ }of{ }a{ }nonnegative{ }measure.{ }Lemma~\ref{lem:landau}
would{ }give{ }a{ }real{ }singularity{ }in{ }this{ }interval,{ }a{ }contradiction.
The{ }functional{ }equation{ }supplies{ }the{ }reflected{ }half{ }of{ }the{ }strip.
\end{proof}

This{ }equivalence{ }requires{ }no{ }choice{ }of{ }\begin{math}\mathnormal{d}\end{math}.{ }Its{ }reverse{ }implication
requires{ }a{ }bound{ }at{ }all{ }sufficiently{ }large{ }squares.{ }A{ }finite{ }set
of{ }successful{ }inequalities{ }does{ }not{ }give{ }that{ }hypothesis.

\section{The midpoint rule and high zeros}\label{sec:boxfinite}

We{ }integrate{ }\begin{math}\mathnormal{f}(\mathnormal{u}) = uJ(\mathnormal{u}^{2})\end{math}{ }before{ }estimating{ }the{ }contributions{ }of{ }the
individual{ }zeros.{ }The{ }two{ }errors{ }to{ }control{ }are{ }the{ }tail{ }of{ }the{ }sum
over{ }zeros{ }and{ }the{ }error{ }in{ }replacing{ }the{ }integral{ }by{ }a{ }sum{ }at{ }the
integers.

\begin{lemma}\label{lem:highcost}
For{ }\begin{math}\mathnormal{H}\geq2\end{math},{ }put{ }\begin{math}\mathnormal{B}_{\mathnormal{H}} = \sum_{|\gamma| > \mathnormal{H}}\gamma^{-2}\end{math}.{ }Then
\begin{displaymath}
 \mathnormal{B}_{\mathnormal{H}} \leq \frac{1+(1+1/\mathnormal{H})^{2}}{\mathnormal{H}}
            \left(1+\tfrac{1}{2}\log(\mathnormal{H}+1)\right).
\end{displaymath}
\end{lemma}
\begin{proof}
At{ }\begin{math}\mathnormal{s} = \mathnormal{H}+1\end{math}{ }the{ }real{ }logarithmic{ }derivative{ }of{ }the{ }Hadamard
product{ }is
\begin{displaymath}
 \frac{\xi'}{\xi}(\mathnormal{s})
  = \sum_{\rho}\frac{\mathnormal{s}-\beta}{(\mathnormal{s}-\beta)^{2}+\gamma^{2}}
  \leq 1+\tfrac{1}{2}\log(\mathnormal{H}+1).
\end{displaymath}
For{ }the{ }inequality{ }use{ }the{ }formula{ }defining{ }\begin{math}\xi\end{math},{ }the
nonpositivity{ }of{ }\begin{math}\zeta'/\zeta\end{math}{ }at{ }\begin{math}\mathnormal{s}\end{math},{ }and
\begin{math}\psi_{\Gamma}(\mathnormal{s}/2) \leq \log(\mathnormal{s}/2)\end{math}{ }by{ }Jensen's{ }inequality{ }applied
to{ }the{ }gamma{ }integral.{ }Here{ }\begin{math}1/\mathnormal{s}+1/(\mathnormal{s}-1)\leq5/6\end{math}.
Write{ }\begin{math}\rho = \beta+\mathnormal{i}\gamma\end{math}.{ }For{ }\begin{math}|\gamma| > \mathnormal{H}\end{math}{ }we{ }have
\begin{math}\mathnormal{H} < \mathnormal{s}-\beta < \mathnormal{H}+1\end{math},{ }so{ }the{ }corresponding{ }summand{ }is{ }at{ }least
\begin{displaymath}
             \frac{\mathnormal{H}}{(1+(1+1/\mathnormal{H})^{2})\gamma^{2}}.
\end{displaymath}
The{ }other{ }summands{ }are{ }positive.{ }Summing{ }gives{ }the{ }assertion.
\end{proof}

\begin{lemma}[Midpoint comparison]\label{lem:midjump}
For{ }the{ }function{ }\begin{math}\mathnormal{f}(\mathnormal{u}) = uJ(\mathnormal{u}^{2})\end{math}{ }of{ }Section~\ref{sec:boxratio},
let{ }\begin{math}\mathnormal{M}\geq2\end{math}{ }be{ }an{ }integer{ }and{ }put{ }\begin{math}\mathnormal{U} = \mathnormal{M}+1/2\end{math}.{ }Then
\begin{displaymath}
 \sum_{\mathnormal{m} = 2}^{\mathnormal{M}} \mathnormal{f}(\mathnormal{m})
       \leq \int_{3/2}^{\mathnormal{U}} \mathnormal{f}(\mathnormal{u})\,\mathrm{d} \mathnormal{u}+2\log \mathnormal{U}+1 .
\end{displaymath}
\end{lemma}
\begin{proof}
For{ }a{ }continuous{ }piecewise{ }smooth{ }function{ }\begin{math}\mathnormal{g}\end{math}{ }on
\begin{math}[\mathnormal{m}-1/2,\mathnormal{m}+1/2]\end{math}{ }whose{ }derivative{ }is{ }of{ }bounded{ }variation,
integration{ }twice{ }gives
\begin{equation}\label{eq:midjump}
 \NumberedFormula{\int_{\mathnormal{m}-1/2}^{\mathnormal{m}+1/2}\mathnormal{g}(\mathnormal{u})\,\mathrm{d} \mathnormal{u}-\mathnormal{g}(\mathnormal{m}) =
 \frac{1}{2}\int_{\mathnormal{m}-1/2}^{\mathnormal{m}+1/2}(1/2-|\mathnormal{u}-\mathnormal{m}|)^{2}\,\mathrm{d} \mathnormal{g}'(\mathnormal{u}).}
\end{equation}
Here{ }the{ }last{ }integral{ }includes{ }the{ }jumps{ }of{ }\begin{math}\mathnormal{g}'\end{math}.{ }To{ }verify
the{ }formula,{ }integrate{ }by{ }parts{ }on{ }the{ }two{ }half{ }intervals.
The{ }kernel{ }and{ }its{ }derivative{ }vanish{ }at{ }the{ }outer{ }ends,{ }its
second{ }derivative{ }equals{ }one{ }inside{ }each{ }half{ }and{ }its{ }first
derivative{ }has{ }jump{ }\begin{math}-1\end{math}{ }at{ }\begin{math}\mathnormal{m}\end{math}.{ }The{ }kernel{ }lies{ }between{ }zero
and{ }\begin{math}1/8\end{math}.{ }Thus{ }only{ }the{ }negative{ }variation{ }of{ }\begin{math}\mathnormal{g}'\end{math}{ }can
contribute{ }to{ }an{ }upper{ }bound{ }for{ }the{ }sum{ }minus{ }the{ }integral.

Write{ }\begin{math}\mathnormal{V}(\mathnormal{u}) = \psi(\mathnormal{u}^{2})/\mathnormal{u}^{2}\end{math}.{ }The{ }binomial{ }estimate{ }of
Section~\ref{sec:boxratio} gives{ }\begin{math}0 \leq \mathnormal{V}\leq4\end{math}.{ }Indeed{ }at{ }\begin{math}2^{\mathnormal{j}}\end{math}
it{ }gives{ }\begin{math}\psi(2^{\mathnormal{j}}) \leq 2^{\mathnormal{j}+1}\log2\end{math},{ }and{ }the{ }next{ }power{ }of{ }two
above{ }\begin{math}\mathnormal{x}\end{math}{ }is{ }at{ }most{ }\begin{math}2\mathnormal{x}\end{math}.{ }Away{ }from{ }jumps,
\begin{displaymath}
 \mathnormal{f}'(\mathnormal{u}) = \mathnormal{J}(\mathnormal{u}^{2})+2\mathnormal{V}(\mathnormal{u})-2\mathnormal{V}(2\mathnormal{u}),\qquad
 \mathnormal{f}''(\mathnormal{u}) = -2\{\mathnormal{V}(\mathnormal{u})-\mathnormal{V}(2\mathnormal{u})\}/\mathnormal{u} .
\end{displaymath}
Thus{ }the{ }negative{ }variation{ }from{ }the{ }smooth{ }parts{ }is{ }at{ }most
\begin{math}8\log \mathnormal{U}\end{math}.{ }The{ }negative{ }jumps{ }come{ }from{ }\begin{math}-2\mathnormal{V}(2\mathnormal{u})\end{math}{ }and{ }cost
at{ }most{ }\begin{math}2\sum_{\mathnormal{r}\leq4\mathnormal{U}^{2}}\Lambda(\mathnormal{r})/\mathnormal{r}\end{math}.{ }Coincident{ }positive
jumps{ }can{ }only{ }decrease{ }this{ }cost.{ }For{ }an{ }integer{ }\begin{math}\mathnormal{N}\geq1\end{math},
\begin{displaymath}
 \sum_{\mathnormal{r} \leq \mathnormal{N}}\frac{\Lambda(\mathnormal{r})}{\mathnormal{r}}
 \leq \frac{2}{\mathnormal{N}}\sum_{\mathnormal{r} \leq \mathnormal{N}}\Lambda(\mathnormal{r})\lfloor \mathnormal{N}/\mathnormal{r}\rfloor
 = \frac{2}{\mathnormal{N}}\log(\mathnormal{N}!) \leq 2\log \mathnormal{N}.
\end{displaymath}
The{ }inequality{ }uses{ }\begin{math}\lfloor \mathnormal{y}\rfloor \geq \mathnormal{y}/2\end{math}{ }for{ }\begin{math}\mathnormal{y}\geq1\end{math}.
Consequently{ }the{ }total{ }cost{ }divided{ }by{ }eight{ }is{ }at{ }most
\begin{math}\log \mathnormal{U}+\frac{1}{2}\log(4\mathnormal{U}^{2}) < 2\log \mathnormal{U}+1\end{math},{ }as{ }required.
\end{proof}

\paragraph{The gain from integration.}
Write{ }\begin{math}\mathnormal{v} = 3/2\end{math}{ }and{ }\begin{math}\mathnormal{U} = \mathnormal{M}+1/2\end{math}.{ }By{ }\eqref{eq:boxExplicit},{ }the
contribution{ }of{ }a{ }nontrivial{ }zero{ }\begin{math}\rho\end{math}{ }to
\begin{math}\int_{\mathnormal{v}}^{\mathnormal{U}} \mathnormal{f}(\mathnormal{u})\,\mathrm{d} \mathnormal{u}\end{math}{ }is
\begin{displaymath}
 \frac{1-4^{\rho-1}}{\rho(1-\rho)}
       \frac{\mathnormal{U}^{2\rho}-\mathnormal{v}^{2\rho}}{2\rho}.
\end{displaymath}
Indeed{ }the{ }corresponding{ }integrand{ }is
\begin{math}(1-4^{\rho-1})\mathnormal{u}^{2\rho-1}/(\rho(1-\rho))\end{math}.
The{ }series{ }converges{ }absolutely{ }and{ }uniformly{ }on{ }this{ }compact
interval{ }by{ }Lemma~\ref{lem:highcost}.{ }Since{ }\begin{math}0 < \Re\rho < 1\end{math},
we{ }have{ }\begin{math}|1-4^{\rho-1}|\leq2\end{math}{ }and
\begin{math}|\rho(1-\rho)|\geq \gamma^{2}\end{math}.{ }Thus{ }the{ }contribution{ }of{ }the
zeros{ }with{ }\begin{math}|\gamma| > \mathnormal{H}\end{math}{ }is{ }bounded{ }in{ }absolute{ }value{ }by
\begin{displaymath}
 (\mathnormal{U}^{2}+\mathnormal{v}^{2})\sum_{|\gamma| > \mathnormal{H}}\frac{1}{|\gamma|^{3}}
 \leq \frac{\mathnormal{B}_{\mathnormal{H}}}{\mathnormal{H}}(\mathnormal{U}^{2}+\mathnormal{v}^{2}).
\end{displaymath}
The{ }extra{ }factor{ }\begin{math}1/\mathnormal{H}\end{math}{ }comes{ }from{ }the{ }denominator{ }\begin{math}2\rho\end{math}
in{ }the{ }integral.{ }Lemma~\ref{lem:midjump} bounds{ }the{ }error{ }in
passing{ }back{ }to{ }the{ }sum.

\section{Signed sums at fourth powers}\label{sec:signed}

For{ }the{ }triangular{ }weight{ }we{ }may{ }ask{ }for{ }the{ }sign{ }of{ }a
sum{ }of{ }consecutive{ }values{ }in{ }place{ }of{ }the{ }sign{ }at{ }each
argument.{ }We{ }begin{ }with{ }fourth{ }powers,{ }for{ }which{ }the
interpolation{ }error{ }takes{ }an{ }especially{ }simple{ }form.{ }Put
\begin{displaymath}
      \mathnormal{d}(\mathnormal{u}) = \mathnormal{D}(\mathnormal{u}^{4}),\qquad
      \mathnormal{T}(\mathnormal{M}) = \sum_{\mathnormal{m} = 1}^{\mathnormal{M}} \mathnormal{d}(\mathnormal{m}),\quad \mathnormal{T}(0) = 0.
\end{displaymath}
Two{ }elementary{ }calculations{ }will{ }be{ }useful.{ }First,{ }if
\begin{math}\mathnormal{q}_{\mathnormal{r}} = \lfloor \mathnormal{r}^{1/4}\rfloor\end{math},{ }then
\begin{align}
 \mathnormal{T}(\mathnormal{M}) = {}&\sum_{\mathnormal{r} \leq \mathnormal{M}^{4}}\frac{\Lambda(\mathnormal{r})}{\sqrt{\mathnormal{r}}}
 \left(4\log\frac{\mathnormal{M}!}{\mathnormal{q}_{\mathnormal{r}}!}-(\mathnormal{M}-\mathnormal{q}_{\mathnormal{r}})\log \mathnormal{r}\right)\notag\\
 &-\frac{2}{3}\mathnormal{M}(\mathnormal{M}+1)(2\mathnormal{M}+1).\label{eq:tfactorial}
\end{align}
Indeed{ }\begin{math}\mathnormal{m}^{4} = \mathnormal{r}\end{math}{ }has{ }zero{ }logarithmic{ }weight.{ }For{ }the{ }other{ }terms
one{ }need{ }only{ }sum{ }\begin{math}4\log \mathnormal{m}-\log \mathnormal{r}\end{math}{ }from{ }\begin{math}\mathnormal{q}_{\mathnormal{r}}+1\end{math}{ }to{ }\begin{math}\mathnormal{M}\end{math}.
Second,{ }for{ }\begin{math}\mathnormal{u}\geq1\end{math}{ }the{ }quantity
\begin{displaymath}
                  \mathnormal{W}(\mathnormal{u}) = \sum_{\mathnormal{r} \leq \mathnormal{u}^{4}}\frac{\Lambda(\mathnormal{r})}{\sqrt{\mathnormal{r}}}
\end{displaymath}
is{ }at{ }most{ }\begin{math}8\mathnormal{u}^{2}\end{math}.{ }Partial{ }summation{ }and{ }the{ }estimate
\begin{math}\psi(\mathnormal{x})\leq4\mathnormal{x}\end{math}{ }used{ }in{ }Lemma~\ref{lem:midjump} give
\begin{displaymath}
 \mathnormal{W}(\mathnormal{u}) = \frac{\psi(\mathnormal{u}^{4})}{\mathnormal{u}^{2}}
             +\frac{1}{2}\int_{1}^{\mathnormal{u}^{4}}\frac{\psi(\mathnormal{y})}{\mathnormal{y}^{3/2}}\,\mathrm{d} \mathnormal{y}
       \leq 4\mathnormal{u}^{2}+4(\mathnormal{u}^{2}-1).
\end{displaymath}
It{ }follows{ }that,{ }between{ }consecutive{ }prime{ }power{ }knots,
\begin{equation}\label{eq:fourderiv}
 \NumberedFormula{\mathnormal{d}'(\mathnormal{u}) = 4\mathnormal{W}(\mathnormal{u})/\mathnormal{u}-8\mathnormal{u},\qquad \mathnormal{d}''(\mathnormal{u}) = -4\mathnormal{W}(\mathnormal{u})/\mathnormal{u}^{2}-8 \geq -40 .}
\end{equation}
Every{ }jump{ }in{ }\begin{math}\mathnormal{d}'\end{math}{ }is{ }upwards.

\subsection{A sign criterion}

\begin{theorem}\label{thm:average}
The{ }Riemann{ }hypothesis{ }is{ }equivalent{ }to{ }either{ }of{ }the{ }following
two{ }assertions.
\begin{enumerate}
\item \begin{math}\mathnormal{T}(\mathnormal{M}) < 0\end{math} for every sufficiently large integer \begin{math}\mathnormal{M}\end{math}.
\item For every \begin{math}\epsilon > 0\end{math} there is a \begin{math}\mathnormal{C}_{\epsilon}\end{math} such that
\begin{math}\mathnormal{T}(\mathnormal{M}) \leq \mathnormal{C}_{\epsilon} \mathnormal{M}^{1+\epsilon}\end{math}{ }for{ }all{ }sufficiently{ }large
integers{ }\begin{math}\mathnormal{M}\end{math}.
\end{enumerate}
\end{theorem}

\begin{proof}
For{ }the{ }forward{ }implication,{ }RH{ }gives{ }\begin{math}\mathnormal{T}(\mathnormal{M}) < 0\end{math}{ }for{ }every
\begin{math}\mathnormal{M}\geq1\end{math}{ }by{ }Proposition~\ref{prop:strong}.{ }The{ }first{ }assertion
implies{ }the{ }second.{ }For{ }the{ }converse,{ }assume{ }the{ }second{ }assertion,
enlarging{ }its{ }constant{ }to{ }include{ }small{ }indices.

By{ }\eqref{eq:fourderiv},{ }\begin{math}\mathnormal{d}(\mathnormal{u})+20\mathnormal{u}^{2}\end{math}{ }is{ }convex.{ }For{ }\begin{math}0 \leq \mathnormal{t}\leq1\end{math}
we{ }therefore{ }have
\begin{displaymath}
 \mathnormal{d}(\mathnormal{m}+\mathnormal{t}) \leq (1-\mathnormal{t})\mathnormal{d}(\mathnormal{m})+td(\mathnormal{m}+1)+20\mathnormal{t}(1-\mathnormal{t}).
\end{displaymath}
Let{ }\begin{math}\mathnormal{A}(\mathnormal{U}) = \int_{1}^{\mathnormal{U}} \mathnormal{d}(\mathnormal{u})\,\mathrm{d} \mathnormal{u}\end{math}.{ }Integrating{ }the{ }chords{ }on{ }the
first{ }\begin{math}\mathnormal{m}-1\end{math}{ }intervals{ }and{ }the{ }fraction{ }\begin{math}\mathnormal{t}\end{math}{ }of{ }the{ }next{ }one{ }gives
\begin{displaymath}\begin{aligned}
 \mathnormal{A}(\mathnormal{m}+\mathnormal{t}) \leq{}&
 \tfrac{1}{2}(1-\mathnormal{t})^{2} \mathnormal{T}(\mathnormal{m}-1)+(\tfrac{1}{2}+\mathnormal{t}-\mathnormal{t}^{2})\mathnormal{T}(\mathnormal{m})\\
 &+\tfrac{1}{2}\mathnormal{t}^{2} \mathnormal{T}(\mathnormal{m}+1)-\tfrac{1}{2}\mathnormal{d}(1)+\tfrac{10}{3}\mathnormal{m}.
\end{aligned}\end{displaymath}
All{ }three{ }coefficients{ }are{ }nonnegative{ }and{ }sum{ }to{ }one.{ }Thus
\begin{math}\mathnormal{A}(\mathnormal{U}) \leq \mathnormal{K}_{\epsilon} \mathnormal{U}^{1+\epsilon}\end{math}{ }for{ }\begin{math}\mathnormal{U}\geq1\end{math}.
The{ }crude{ }estimate{ }\begin{math}|\mathnormal{d}(\mathnormal{u})|\ll \mathnormal{u}^{2}\log(2\mathnormal{u})\end{math}{ }permits{ }the{ }following
calculation{ }in{ }the{ }half-plane{ }\begin{math}\Re \mathnormal{s} > 1/2\end{math}.
\begin{align}
 \int_{1}^{\infty} \mathnormal{A}(\mathnormal{U})\mathnormal{U}^{-4\mathnormal{s}-2}\,\mathrm{d} \mathnormal{U}
 &= \frac{1}{4(4\mathnormal{s}+1)}\int_{1}^{\infty} \mathnormal{D}(\mathnormal{x})\mathnormal{x}^{-\mathnormal{s}-1}\,\mathrm{d} \mathnormal{x}\notag\\
 &= \frac{1}{4(4\mathnormal{s}+1)}\left(
 -\frac{1}{\mathnormal{s}^{2}}\frac{\zeta'}{\zeta}(\mathnormal{s}+1/2)-\frac{4}{\mathnormal{s}-1/2}\right).
 \label{eq:averageMellin}
\end{align}
The{ }first{ }equality{ }uses{ }integration{ }by{ }parts{ }and{ }\begin{math}\mathnormal{x} = \mathnormal{U}^{4}\end{math}.
The{ }second{ }follows{ }as{ }in{ }\eqref{eq:laplace}.{ }The{ }residues{ }in
parentheses{ }cancel{ }at{ }\begin{math}1/2\end{math}.{ }There{ }is{ }no{ }other{ }singularity{ }on
the{ }positive{ }real{ }axis.

If{ }\begin{math}\mathnormal{s}_{0} = \rho-1/2\end{math}{ }has{ }positive{ }real{ }part,{ }the{ }expression{ }on{ }the
right{ }has{ }a{ }pole{ }there{ }of{ }residue
\begin{math}-\operatorname{mult}(\rho)/(4(4\mathnormal{s}_{0}+1)\mathnormal{s}_{0}^{2})\end{math}.
Choose{ }\begin{math}0 < \epsilon < 4\Re \mathnormal{s}_{0}\end{math}{ }and{ }replace{ }\begin{math}\mathnormal{A}(\mathnormal{U})\end{math}{ }in{ }the{ }integral
by{ }\begin{math}\mathnormal{K}_{\epsilon} \mathnormal{U}^{1+\epsilon}-\mathnormal{A}(\mathnormal{U})\end{math}.{ }This{ }weight{ }is{ }nonnegative.
The{ }transform{ }is{ }now{ }\begin{math}\mathnormal{K}_{\epsilon}/(4\mathnormal{s}-\epsilon)\end{math}{ }minus{ }the
expression{ }in{ }\eqref{eq:averageMellin}.{ }With{ }\begin{math}\mathnormal{y} = 4\log \mathnormal{U}\end{math}{ }it{ }is
the{ }Laplace{ }transform{ }of{ }a{ }nonnegative{ }measure.{ }Its{ }abscissa
of{ }convergence{ }is{ }at{ }least{ }\begin{math}\Re \mathnormal{s}_{0}\end{math}{ }and{ }at{ }most{ }\begin{math}1/2\end{math}.
Lemma~\ref{lem:landau} contradicts{ }regularity{ }on{ }this{ }real
interval.{ }This{ }proves{ }the{ }converse.
\end{proof}

\subsection{Arithmetic means on arbitrary integer powers}

The{ }preceding{ }sign{ }test{ }suggests{ }a{ }more{ }precise{ }question.
Averaging{ }might{ }in{ }principle{ }cancel{ }the{ }large{ }values{ }of
either{ }sign{ }detected{ }in{ }Theorem~\ref{thm:power-exponent}.
In{ }fact{ }the{ }exponent{ }is{ }unchanged.

\begin{proposition}\label{prop:meanpower}
For{ }each{ }fixed{ }integer{ }\begin{math}\mathnormal{k}\geq1\end{math}{ }and{ }either{ }\begin{math}\delta = 1\end{math}{ }or
\begin{math}\delta = -1\end{math},{ }put{ }\begin{math}\mathnormal{T}_{\mathnormal{k}}(\mathnormal{M}) = \sum_{\mathnormal{m} \leq \mathnormal{M}}\mathnormal{D}(\mathnormal{m}^{\mathnormal{k}})\end{math},{ }with{ }\begin{math}\mathnormal{m}\end{math}
running{ }through{ }the{ }positive{ }integers.{ }Then
\begin{displaymath}
 \limsup_{\mathnormal{M} \to \infty}
  \frac{\log\!\left(1+(\delta \mathnormal{T}_{\mathnormal{k}}(\mathnormal{M})/\mathnormal{M})_{+}\right)}
       {\mathnormal{k}\log \mathnormal{M}}
   = \sup_{\rho}\Re\rho-\tfrac{1}{2} .
\end{displaymath}
\end{proposition}
\begin{proof}
Write{ }the{ }right{ }hand{ }side{ }as{ }\begin{math}\vartheta\end{math}.{ }The{ }upper{ }bound
follows{ }on{ }summing{ }\eqref{eq:size}.{ }It{ }gives{ }equality{ }when
\begin{math}\vartheta = 0\end{math}.{ }Suppose{ }\begin{math}\vartheta > 0\end{math}{ }and{ }let
\begin{math}\mathnormal{A}_{\mathnormal{k}}(\mathnormal{U}) = \int_{1}^{\mathnormal{U}} \mathnormal{D}(\mathnormal{u}^{\mathnormal{k}})\,\mathrm{d} \mathnormal{u}\end{math}.
For{ }\begin{math}\mathnormal{m} \leq \mathnormal{u} \leq \mathnormal{m}+1\end{math}{ }we{ }have
\begin{math}0 \leq \mathnormal{k}\log(\mathnormal{u}/\mathnormal{m}) \leq \mathnormal{k}/\mathnormal{m}\end{math}.{ }By{ }\eqref{eq:change} this{ }gives
\begin{displaymath}
  |\mathnormal{D}(\mathnormal{u}^{\mathnormal{k}})-\mathnormal{D}(\mathnormal{m}^{\mathnormal{k}})|\ll_{\mathnormal{k}} \mathnormal{m}^{\mathnormal{k}\vartheta-1}\log^{2}(2\mathnormal{m}).
\end{displaymath}
Indeed{ }\begin{math}\mathnormal{h}\log^{2}(2/\mathnormal{h})\end{math}{ }is{ }increasing{ }for{ }small{ }\begin{math}\mathnormal{h}\end{math},{ }and{ }the
finitely{ }many{ }initial{ }intervals{ }may{ }be{ }included{ }by{ }enlarging
the{ }constant.{ }Integrating{ }over{ }successive{ }unit{ }intervals,
and{ }using{ }\eqref{eq:size} for{ }the{ }last,{ }possibly{ }incomplete,
interval,{ }gives
\begin{displaymath}
 \mathnormal{A}_{\mathnormal{k}}(\mathnormal{U}) = \mathnormal{T}_{\mathnormal{k}}(\lfloor \mathnormal{U}\rfloor)
       +\mathnormal{O}_{\mathnormal{k}}\big(\mathnormal{U}^{\mathnormal{k}\vartheta}\log^{3}(2\mathnormal{U})\big).
\end{displaymath}
Let{ }\begin{math}\lambda\end{math}{ }denote{ }the{ }limsup{ }in{ }the{ }statement.{ }If
\begin{math}\lambda < \vartheta\end{math},{ }choose{ }\begin{math}\mathnormal{b}\end{math}{ }with
\begin{math}\max\{\lambda,\vartheta-1/\mathnormal{k}\} < \mathnormal{b} < \vartheta\end{math}.
It{ }would{ }follow{ }that{ }\begin{math}\delta \mathnormal{A}_{\mathnormal{k}}(\mathnormal{U}) \leq \mathnormal{C} \mathnormal{U}^{1+kb}\end{math}{ }for
all{ }\begin{math}\mathnormal{U}\geq1\end{math},{ }since{ }\begin{math}1+kb > \mathnormal{k}\vartheta\end{math}.

As{ }in{ }\eqref{eq:averageMellin},{ }integration{ }by{ }parts{ }and{ }the
change{ }of{ }variable{ }\begin{math}\mathnormal{x} = \mathnormal{U}^{\mathnormal{k}}\end{math}{ }give,{ }for{ }\begin{math}\Re \mathnormal{s} > 1/2\end{math},
\begin{displaymath}\begin{aligned}
 \int_{1}^{\infty} \mathnormal{A}_{\mathnormal{k}}(\mathnormal{U})\mathnormal{U}^{-ks-2}\,\mathrm{d} \mathnormal{U}
   = \frac{1}{\mathnormal{k}(ks+1)}
       \left(-\frac{1}{\mathnormal{s}^{2}}\frac{\zeta'}{\zeta}(\mathnormal{s}+1/2)
                         -\frac{4}{\mathnormal{s}-1/2}\right).
\end{aligned}\end{displaymath}
The{ }two{ }residues{ }at{ }\begin{math}1/2\end{math}{ }cancel.{ }For{ }the{ }nonnegative
function{ }\begin{math}CU^{1+kb}-\delta \mathnormal{A}_{\mathnormal{k}}(\mathnormal{U})\end{math}{ }the{ }transform{ }is
\begin{math}\mathnormal{C}/[\mathnormal{k}(\mathnormal{s}-\mathnormal{b})]\end{math}{ }minus{ }\begin{math}\delta\end{math}{ }times{ }this{ }expression.{ }It{ }is
regular{ }on{ }the{ }real{ }interval{ }\begin{math}\mathnormal{s} > \mathnormal{b}\end{math}{ }and{ }has{ }a{ }pole{ }at
\begin{math}\mathnormal{s} = \rho-1/2\end{math}{ }for{ }any{ }zero{ }with{ }\begin{math}\Re\rho > 1/2+\mathnormal{b}\end{math}.
Such{ }a{ }zero{ }exists{ }by{ }the{ }definition{ }of{ }\begin{math}\vartheta\end{math}.
With{ }\begin{math}\mathnormal{y} = \mathnormal{k}\log \mathnormal{U}\end{math}{ }this{ }is{ }a{ }Laplace{ }transform{ }of{ }a{ }nonnegative
measure.{ }Its{ }finite{ }abscissa{ }of{ }convergence{ }is{ }at{ }least
\begin{math}\Re\rho-1/2 > \mathnormal{b}\end{math},{ }contradicting{ }Lemma~\ref{lem:landau}.
\end{proof}

\section{A finite Gaussian test for Lucifer's criterion}\label{sec:heat}

A{ }limiting{ }exponent{ }does{ }not{ }tell{ }us{ }where{ }to{ }look{ }for
the{ }effect{ }of{ }a{ }zero{ }in{ }a{ }particular{ }\begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math}.{ }We{ }end{ }by
specifying{ }finitely{ }many{ }prime{ }sums{ }for{ }that{ }rectangle.
The{ }Gaussian{ }makes{ }the{ }contribution{ }of{ }zeros{ }at{ }large
heights{ }small.{ }A{ }trigonometric{ }polynomial{ }then{ }ensures
that{ }the{ }remaining{ }terms{ }cannot{ }cancel{ }at{ }all{ }the{ }chosen
arguments.

The{ }letter{ }\begin{math}\mathnormal{n}\end{math}{ }will{ }be{ }fixed{ }throughout{ }the{ }construction.{ }Define
\begin{align}
 \mathnormal{H}&= \lceil 2\mathnormal{n}^{3/2}\rceil,\qquad
 \mathnormal{v} = \frac{1}{2\mathnormal{n}^{3}},\qquad \ell = \lceil\log_{2}(\mathnormal{H}+2)\rceil,\notag\\
 \mathnormal{B}&= 10\mathnormal{H}\ell,\qquad \mathnormal{N} = 16\mathnormal{B},\qquad
 \mathnormal{M} = 2\mathnormal{n}\lceil\log_{2}(64\mathnormal{B})\rceil,\qquad \mathnormal{J} = 100MN .
 \label{eq:params}
\end{align}
We{ }use{ }natural{ }logarithms{ }except{ }where{ }the{ }base{ }is{ }displayed.
For{ }a{ }positive{ }integer{ }\begin{math}\mathnormal{m}\end{math}{ }put
\begin{align}
 \mathnormal{P}_{\mathnormal{v}}(\mathnormal{m})&= \frac{1}{\sqrt{4\pi vm}}
 \sum_{2 \leq \mathnormal{r} \leq 8^{\mathnormal{m}}}
 \frac{\Lambda(\mathnormal{r})}{\sqrt{\mathnormal{r}}}
 \exp\left(-\frac{(\log \mathnormal{r}-\mathnormal{m})^{2}}{4vm}\right),\notag\\
 \mathnormal{Y}_{\mathnormal{v}}(\mathnormal{m})&= \exp\bigl(\mathnormal{m}(1/2+\mathnormal{v}/4)\bigr)-\mathnormal{P}_{\mathnormal{v}}(\mathnormal{m}).
 \label{eq:gaussprime}
\end{align}
In{ }particular,{ }\begin{math}\mathnormal{Y}_{\mathnormal{v}}\end{math}{ }is{ }a{ }deficit{ }in{ }a{ }weighted{ }count{ }of{ }prime
powers.{ }The{ }endpoint{ }\begin{math}8^{\mathnormal{m}}\end{math}{ }merely{ }simplifies{ }the{ }estimate{ }of{ }the
discarded{ }terms.

\begin{theorem}[Finite detection]\label{thm:finite}
For{ }every{ }integer{ }\begin{math}\mathnormal{n}\geq5\end{math}{ }the{ }following{ }implications{ }hold,{ }with
the{ }constants{ }in{ }\eqref{eq:params}.
\begin{align}
 \mathnormal{A}_{\mathnormal{J}} > 0&\quad \Longrightarrow \quad
       \max_{1 \leq \mathnormal{k} \leq \mathnormal{N}}\mathnormal{Y}_{\mathnormal{v}}(kM) < 2\mathnormal{B},\label{eq:smallY}\\
 \mathnormal{A}_{\mathnormal{n}} = 0&\quad \Longrightarrow \quad
       \max_{1 \leq \mathnormal{k} \leq \mathnormal{N}}\mathnormal{Y}_{\mathnormal{v}}(kM) > 8\mathnormal{B}.\label{eq:largeY}
\end{align}
Consequently,{ }the{ }Riemann{ }hypothesis{ }is{ }equivalent{ }to
\begin{equation}\label{eq:uniform}
 \NumberedFormula{\max_{1 \leq \mathnormal{k} \leq \mathnormal{N}}\mathnormal{Y}_{\mathnormal{v}}(kM) < 4\mathnormal{B}
 \qquad\text{for arbitrarily large integers }\mathnormal{n} .}
\end{equation}
\end{theorem}

Each{ }inner{ }test{ }in{ }\eqref{eq:uniform} concerns{ }finitely{ }many
integers{ }and{ }positive{ }real{ }elementary{ }functions.{ }The{ }separation{ }of
\begin{math}2\mathnormal{B}\end{math}{ }from{ }\begin{math}8\mathnormal{B}\end{math}{ }permits{ }a{ }version{ }involving{ }rational{ }numbers{ }alone.
The{ }large{ }upper{ }limits{ }in{ }the{ }sums{ }are{ }a{ }price{ }of{ }the{ }proof.
In{ }particular{ }\begin{math}\mathnormal{N} = \mathnormal{O}(\mathnormal{n}^{3/2}\log \mathnormal{n})\end{math}{ }and
\begin{math}MN = \mathnormal{O}(\mathnormal{n}^{5/2}\log^{2} \mathnormal{n})\end{math},{ }but{ }\begin{math}8^{MN}\end{math}{ }is{ }exponential{ }in{ }\begin{math}MN\end{math}.

\subsection{Two elementary bounds for the zeros}

Write{ }\begin{math}\rho = \beta+\mathnormal{i}\gamma\end{math}{ }and{ }\begin{math}\mathnormal{z}_{\rho} = \rho-1/2\end{math}.{ }All{ }sums{ }and
products{ }over{ }zeros{ }in{ }what{ }follows{ }count{ }multiplicity.{ }We{ }first
record{ }two{ }consequences{ }of{ }the{ }classical{ }partial{ }fraction{ }expansion.
The{ }constants{ }can{ }be{ }made{ }smaller.

\begin{lemma}\label{lem:budget}
With{ }\begin{math}\mathnormal{H}\end{math}{ }and{ }\begin{math}\mathnormal{B}\end{math}{ }as{ }in{ }\eqref{eq:params},
\begin{displaymath}
 \sum_{\rho}\frac{2\mathnormal{H}^{2}}{\mathnormal{H}^{2}+\gamma^{2}} \leq \mathnormal{B} .
\end{displaymath}
In{ }particular{ }at{ }most{ }\begin{math}\mathnormal{B}\end{math}{ }zeros{ }have{ }\begin{math}|\gamma|\leq \mathnormal{H}\end{math}.
\end{lemma}
\begin{proof}
For{ }\begin{math}\sigma > 1\end{math}{ }we{ }have
\begin{equation}\label{eq:realpart}
 \NumberedFormula{\Re\frac{\xi'}{\xi}(\sigma+it)
 = \sum_{\rho} \frac{\sigma-\beta}
 {(\sigma-\beta)^{2}+(\mathnormal{t}-\gamma)^{2}}.}
\end{equation}
Indeed{ }the{ }even{ }product{ }about{ }\begin{math}1/2\end{math}{ }pairs{ }\begin{math}\mathnormal{z}_{\rho}\end{math}{ }and{ }\begin{math}-\mathnormal{z}_{\rho}\end{math},
and{ }the{ }series{ }of{ }real{ }parts{ }is{ }absolutely{ }convergent.{ }This{ }also
follows{ }by{ }differentiating{ }the{ }canonical{ }product{ }of{ }order{ }one
\cite{Edwards,Titchmarsh}. Set \begin{math}\mathnormal{s} = \mathnormal{H}+1\end{math}. Since
\begin{math}\mathnormal{H} \leq \mathnormal{s}-\beta \leq \mathnormal{H}+1\end{math},{ }each{ }term{ }on{ }the{ }right{ }is{ }at{ }least
\begin{math}\mathnormal{H}/[2(\mathnormal{H}^{2}+\gamma^{2})]\end{math}.{ }On{ }the{ }other{ }hand,
\begin{displaymath}
 \frac{\xi'}{\xi}(\mathnormal{s})
 = \frac{1}{\mathnormal{s}}+\frac{1}{\mathnormal{s}-1}-\frac{\log\pi}{2}+
 \frac{1}{2}\psi_{\Gamma}(\mathnormal{s}/2)+\frac{\zeta'}{\zeta}(\mathnormal{s})
 \leq 1+\frac{1}{2}\log(\mathnormal{H}+1).
\end{displaymath}
Here{ }\begin{math}\psi_{\Gamma} = \Gamma'/\Gamma\end{math}.{ }Its{ }upper{ }bound
\begin{math}\psi_{\Gamma}(\mathnormal{u}) \leq \log \mathnormal{u}\end{math}{ }follows{ }by{ }Jensen's{ }inequality{ }applied
to{ }the{ }probability{ }density{ }\begin{math}\mathnormal{x}^{\mathnormal{u}-1}\mathnormal{e}^{-\mathnormal{x}}/\Gamma(\mathnormal{u})\end{math}.{ }The{ }last
term{ }in{ }the{ }display{ }is{ }nonpositive{ }by{ }the{ }Euler{ }product.{ }Multiplying
by{ }\begin{math}4\mathnormal{H}\end{math}{ }proves{ }the{ }assertion.
\end{proof}

\begin{lemma}\label{lem:vertical}
No{ }nontrivial{ }zero{ }of{ }ordinate{ }\begin{math}|\gamma|\leq \mathnormal{H}\end{math}{ }satisfies
\begin{math}\beta \geq 1-1/\mathnormal{J}\end{math}.
\end{lemma}
\begin{proof}
We{ }supply{ }details{ }because{ }\begin{math}\mathnormal{K}_{\mathnormal{J}}\end{math}{ }omits{ }a{ }strip{ }next{ }to{ }\begin{math}1\end{math}.{ }Put
\begin{math}\mathnormal{D}_{\sigma}(\mathnormal{t}) = -\Re(\zeta'/\zeta)(\sigma+it)\end{math}{ }and
\begin{math}\sigma = 1+8/\mathnormal{J}\end{math}.{ }The{ }absolutely{ }convergent{ }Dirichlet{ }series{ }gives
\begin{displaymath}
 0 \leq 3\mathnormal{D}_{\sigma}(0)+4\mathnormal{D}_{\sigma}(\mathnormal{t})+\mathnormal{D}_{\sigma}(2\mathnormal{t}),
\end{displaymath}
since{ }\begin{math}3+4\cos \mathnormal{y}+\cos(2\mathnormal{y}) = 2(1+\cos \mathnormal{y})^{2}\end{math}.{ }For{ }\begin{math}\Re \mathnormal{w}\geq1/2\end{math},
the{ }partial{ }fraction{ }series
\begin{displaymath}
 \psi_{\Gamma}(\mathnormal{w}) = -\gamma_{\!\mathnormal{E}}+
 \sum_{\mathnormal{j}\geq0}\frac{\mathnormal{w}-1}{(\mathnormal{j}+1)(\mathnormal{j}+\mathnormal{w})}
\end{displaymath}
gives{ }\begin{math}|\psi_{\Gamma}(\mathnormal{w})|\leq1+4|\mathnormal{w}-1|\end{math}.{ }The{ }bound{ }follows{ }at{ }once
from{ }\begin{math}\sum_{\mathnormal{j}\geq1}\mathnormal{j}^{-2} < 2\end{math}.{ }Hence{ }for{ }\begin{math}|\mathnormal{u}|\leq 2\mathnormal{H}\end{math},
\begin{displaymath}
 \mathnormal{D}_{\sigma}(\mathnormal{u}) \leq \Re\frac{1}{\sigma-1+iu}
 +5\mathnormal{H}-\sum_{\rho}\frac{\sigma-\beta}
 {(\sigma-\beta)^{2}+(\mathnormal{u}-\gamma)^{2}}
\end{displaymath}
by{ }\eqref{eq:realpart},{ }since{ }\begin{math}\mathnormal{H}\geq23\end{math}{ }and{ }\begin{math}\sigma < 2\end{math}.
Suppose{ }the{ }asserted{ }zero{ }exists.{ }Its{ }ordinate{ }has{ }\begin{math}|\gamma| > 1\end{math}
by{ }Proposition~\ref{prop:six}.{ }Take{ }\begin{math}\mathnormal{t} = \gamma\end{math}{ }and{ }keep{ }only
this{ }zero{ }in{ }the{ }term{ }with{ }coefficient{ }four.{ }The{ }pole{ }terms{ }away
from{ }zero{ }are{ }each{ }at{ }most{ }one{ }before{ }multiplication.{ }We{ }obtain
\begin{displaymath}
 \frac{4\mathnormal{J}}{9} \leq \frac{4}{\sigma-\beta}
 \leq \frac{3\mathnormal{J}}{8}+40\mathnormal{H}+5 .
\end{displaymath}
This{ }contradicts{ }\begin{math}\mathnormal{J} > 1000\mathnormal{H}\end{math},{ }which{ }follows{ }from
\eqref{eq:params}.{ }The{ }argument{ }also{ }explains{ }why{ }it{ }is{ }harmless
to{ }keep{ }the{ }outer{ }edges{ }of{ }the{ }original{ }rectangles{ }strictly{ }inside
the{ }critical{ }strip.
\end{proof}

\subsection{The Gaussian explicit formula}

Define{ }\begin{math}\mathnormal{q}(\mathnormal{z}) = \mathnormal{z}+vz^{2}\end{math}.{ }Its{ }real{ }part{ }has{ }the{ }simple{ }form
\begin{displaymath}
 \Re \mathnormal{q}(\mathnormal{z}_{\rho}) = \delta+\mathnormal{v}\delta^{2}-\mathnormal{v}\gamma^{2},
 \qquad \delta = \beta-\tfrac{1}{2} .
\end{displaymath}
For{ }a{ }zero{ }in{ }the{ }right{ }half{ }of{ }\begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math}{ }this{ }is{ }at{ }least{ }\begin{math}1/(2\mathnormal{n})\end{math}.
For{ }\begin{math}|\gamma| > \mathnormal{H}\end{math}{ }the{ }term{ }\begin{math}-\mathnormal{v}\gamma^{2}\end{math}{ }predominates.{ }These{ }two
inequalities{ }explain{ }the{ }value{ }of{ }\begin{math}\mathnormal{v}\end{math}.

\begin{lemma}\label{lem:gexp}
For{ }every{ }integer{ }\begin{math}\mathnormal{m} \geq \mathnormal{M}\end{math},
\begin{displaymath}
 \left|\mathnormal{Y}_{\mathnormal{v}}(\mathnormal{m})-\sum_{|\gamma|\leq \mathnormal{H}}\exp\bigl(mq(\mathnormal{z}_{\rho})\bigr)
 \right| < 3 .
\end{displaymath}
\end{lemma}
\begin{proof}
Let{ }\begin{math}\mathnormal{P}_{\mathnormal{v}}^{\infty}\end{math}{ }denote{ }the{ }sum{ }in{ }\eqref{eq:gaussprime} without
the{ }upper{ }cutoff.{ }Fourier{ }inversion{ }of{ }the{ }Gaussian{ }gives
\begin{equation}\label{eq:brom}
 \NumberedFormula{\mathnormal{P}_{\mathnormal{v}}^{\infty}(\mathnormal{m}) = \frac{1}{2\pi \mathnormal{i}}\int_{\Re \mathnormal{z} = 1}
 -\frac{\zeta'}{\zeta}(\tfrac{1}{2}+\mathnormal{z})\,\mathnormal{e}^{mq(\mathnormal{z})}\,\mathrm{d} \mathnormal{z} .}
\end{equation}
In{ }fact{ }the{ }inverse{ }integral{ }of{ }\begin{math}\mathnormal{e}^{mq(\mathnormal{z})}\mathnormal{r}^{-\mathnormal{z}}\end{math}{ }is
\begin{math}(4\pi vm)^{-1/2}\exp(-(\log \mathnormal{r}-\mathnormal{m})^{2}/(4vm))\end{math}.{ }The{ }series{ }on
\begin{math}\Re \mathnormal{z} = 1\end{math}{ }converges{ }absolutely{ }and{ }the{ }Gaussian{ }in{ }the{ }imaginary
part{ }is{ }integrable.

Move{ }the{ }line{ }to{ }\begin{math}\Re \mathnormal{z} = -1\end{math}.{ }We{ }cross{ }the{ }pole{ }at{ }\begin{math}\mathnormal{z} = 1/2\end{math}{ }with
residue{ }\begin{math}\mathnormal{e}^{mq(1/2)}\end{math}{ }and{ }the{ }poles{ }at{ }\begin{math}\mathnormal{z}_{\rho}\end{math}{ }with{ }residues
\begin{math}-\mathnormal{e}^{mq(\mathnormal{z}_{\rho})}\end{math}{ }repeated{ }according{ }to{ }multiplicity.{ }There{ }is{ }no
trivial{ }zero{ }in{ }this{ }strip.{ }To{ }justify{ }the{ }horizontal{ }limits,{ }choose
heights{ }\begin{math}\mathnormal{T}\end{math}{ }in{ }each{ }sufficiently{ }high{ }unit{ }interval{ }with{ }distance
at{ }least{ }\begin{math}\mathnormal{T}^{-2}\end{math}{ }from{ }every{ }zero{ }ordinate.{ }Such{ }heights{ }exist
by{ }the{ }classical{ }estimate{ }\begin{math}\#\{|\gamma|\leq \mathnormal{U}\} = \mathnormal{O}(\mathnormal{U}\log(2\mathnormal{U}))\end{math}.
For{ }example{ }one{ }may{ }first{ }remove{ }intervals{ }of{ }radius{ }\begin{math}\mathnormal{j}^{-2}\end{math}{ }about{ }all{ }ordinates{ }of{ }modulus{ }at{ }most{ }\begin{math}\mathnormal{j}+2\end{math}{ }and{ }take{ }the{ }complement{ }in
\begin{math}[\mathnormal{j},\mathnormal{j}+1]\end{math}.{ }On{ }the{ }horizontal{ }sides{ }the{ }paired{ }logarithmic{ }derivative
of{ }\begin{math}\xi\end{math}{ }has{ }polynomial{ }growth.{ }Zeros{ }with{ }\begin{math}|\gamma|\leq 3\mathnormal{T}\end{math}{ }give
\begin{math}\mathnormal{O}(\mathnormal{T}^{3}\log \mathnormal{T})\end{math}{ }by{ }the{ }choice{ }of{ }\begin{math}\mathnormal{T}\end{math},{ }and{ }each{ }remaining{ }pair{ }gives
\begin{math}\mathnormal{O}(\mathnormal{T}/\gamma^{2})\end{math}.{ }The{ }gamma{ }and{ }elementary{ }factors{ }cost{ }\begin{math}\mathnormal{O}(\log \mathnormal{T})\end{math}
there{ }by{ }Stirling's{ }formula.{ }The{ }factor{ }\begin{math}\mathnormal{e}^{-mvT^{2}}\end{math}{ }suffices.
The{ }residue{ }sum{ }converges{ }absolutely,{ }also{ }by{ }Lemma~\ref{lem:budget}.

We{ }bound{ }three{ }remainders.{ }On{ }the{ }new{ }line,
\begin{displaymath}
 \left|\frac{\zeta'}{\zeta}(-1/2+it)\right|
 \leq 100(1+|\mathnormal{t}|).
\end{displaymath}
Indeed{ }the{ }differentiated{ }functional{ }equation{ }expresses{ }the
logarithmic{ }derivative{ }as{ }\begin{math}\log\pi\end{math}{ }minus{ }the{ }two{ }half{ }digamma
terms{ }with{ }arguments{ }\begin{math}(-1/2+it)/2\end{math}{ }and{ }\begin{math}(3/2-it)/2\end{math},{ }minus{ }the
logarithmic{ }derivative{ }at{ }\begin{math}3/2-it\end{math}.{ }Shift{ }the{ }first{ }digamma
argument{ }by{ }one,{ }at{ }cost{ }at{ }most{ }four,{ }and{ }use{ }the{ }preceding
series{ }bound.{ }The{ }last{ }term{ }has{ }modulus{ }at{ }most
\begin{math}\sum_{\mathnormal{r}\geq2}(\log \mathnormal{r})\mathnormal{r}^{-3/2} < 10\end{math}{ }by{ }integral{ }comparison.
It{ }follows{ }by{ }elementary{ }Gaussian{ }integration{ }that{ }the{ }integral{ }on
the{ }new{ }line{ }has{ }modulus{ }at{ }most
\begin{displaymath}
 100 \mathnormal{e}^{-(1-\mathnormal{v})\mathnormal{m}}\bigl(1+(vm)^{-1}\bigr) < 1 .
\end{displaymath}
For{ }the{ }last{ }inequality{ }\begin{math}\mathnormal{v}\leq1/250\end{math},{ }\begin{math}\mathnormal{m} \geq \mathnormal{M} \geq 20\mathnormal{n}\end{math}{ }and
\begin{math}\mathnormal{n}\geq5\end{math}{ }suffice,{ }since{ }\begin{math}100(1+2\mathnormal{n}^{3})\mathnormal{e}^{-10\mathnormal{n}} < 1\end{math}.

Next{ }put{ }\begin{math}\mathnormal{y} = \gamma^{2}/\mathnormal{H}^{2} > 1\end{math}.{ }Since{ }\begin{math}vH^{2}\geq2\end{math}{ }and
\begin{math}\delta+\mathnormal{v}\delta^{2} < 1\end{math},{ }we{ }have
\begin{displaymath}
 \mathnormal{e}^{\mathnormal{m}\Re \mathnormal{q}(\mathnormal{z}_{\rho})}
 \leq \mathnormal{e}^{-\mathnormal{m}}\mathnormal{e}^{-2\mathnormal{m}(\mathnormal{y}-1)}
 \leq \mathnormal{e}^{-\mathnormal{m}}\frac{2}{1+\mathnormal{y}}.
\end{displaymath}
Thus{ }the{ }total{ }discarded{ }zero{ }contribution{ }is{ }at{ }most
\begin{math}Be^{-\mathnormal{m}} < 1\end{math}{ }by{ }Lemma~\ref{lem:budget} and{ }the{ }definition{ }of{ }\begin{math}\mathnormal{M}\end{math}.

Finally{ }\begin{math}\log \mathnormal{r} > 2\mathnormal{m}\end{math}{ }for{ }\begin{math}\mathnormal{r} > 8^{\mathnormal{m}}\end{math}.{ }Hence
\begin{math}(\log \mathnormal{r}-\mathnormal{m})^{2}/(4vm) \geq \log \mathnormal{r}/(8\mathnormal{v}) > 30\log \mathnormal{r}\end{math}.
Since{ }\begin{math}\Lambda(\mathnormal{r}) \leq \log \mathnormal{r} \leq \sqrt{\mathnormal{r}}\end{math}{ }and
\begin{math}(4\pi vm)^{-1/2} \leq 2\mathnormal{n}^{2}\end{math},{ }the{ }omitted{ }prime{ }sum{ }is{ }bounded{ }by
\begin{displaymath}
 2\mathnormal{n}^{2}\sum_{\mathnormal{r} > 8^{\mathnormal{m}}}\mathnormal{r}^{-30} \leq \frac{2\mathnormal{n}^{2}}{29}\,8^{-29\mathnormal{m}} < 1.
\end{displaymath}
Adding{ }the{ }three{ }bounds{ }proves{ }the{ }lemma.
\end{proof}

\subsection{A power sum with positive multiplicities}

The{ }next{ }lemma{ }is{ }a{ }finite{ }form{ }of{ }the{ }familiar{ }principle{ }that
some{ }power{ }sum{ }must{ }detect{ }a{ }term{ }of{ }greatest{ }modulus.{ }Only{ }a
one-sided{ }conclusion{ }will{ }do{ }here.{ }It{ }matters{ }that{ }all
multiplicities{ }have{ }the{ }same{ }sign.

\begin{lemma}\label{lem:fejer}
Let{ }\begin{math}\mathnormal{w}_{1},\ldots,\mathnormal{w}_{\mathnormal{b}}\end{math}{ }be{ }complex{ }numbers{ }with{ }\begin{math}1 \leq \mathnormal{b} \leq \mathnormal{B}\end{math},
\begin{math}|\mathnormal{w}_{\mathnormal{j}}|\leq1\end{math},{ }and{ }\begin{math}|\mathnormal{w}_{1}| = 1\end{math}.{ }If{ }\begin{math}\mathnormal{N} = 16\mathnormal{B}\end{math},{ }some{ }\begin{math}\mathnormal{k}\end{math}{ }with
\begin{math}1 \leq \mathnormal{k} \leq \mathnormal{N}\end{math}{ }satisfies
\begin{displaymath}
 \Re\sum_{\mathnormal{j} = 1}^{\mathnormal{b}} \mathnormal{w}_{\mathnormal{j}}^{\mathnormal{k}} \geq \frac{3}{16}.
\end{displaymath}
\end{lemma}
\begin{proof}
Write{ }\begin{math}\mathnormal{a}_{\mathnormal{k}} = 1-\mathnormal{k}/(\mathnormal{N}+1)\end{math}{ }and{ }\begin{math}\mathnormal{U}(\mathnormal{w}) = \sum_{\mathnormal{k} = 1}^{\mathnormal{N}}\mathnormal{a}_{\mathnormal{k}}\Re \mathnormal{w}^{\mathnormal{k}}\end{math}.
On{ }the{ }unit{ }circle{ }the{ }Fej\'er{ }identity{ }is
\begin{displaymath}
 1+2\mathnormal{U}(\mathnormal{e}^{it}) = \frac{1}{\mathnormal{N}+1}
 \left|\sum_{\mathnormal{h} = 0}^{\mathnormal{N}}\mathnormal{e}^{iht}\right|^{2} .
\end{displaymath}
It{ }gives{ }\begin{math}\mathnormal{U}(\mathnormal{w}) \geq -1/2\end{math}{ }throughout{ }the{ }disc{ }by{ }the{ }minimum
principle,{ }and{ }\begin{math}\mathnormal{U}(1) = \mathnormal{N}/2\end{math}.{ }Put{ }\begin{math}\mathnormal{w}_{1} = \mathnormal{e}^{\mathnormal{i}\alpha}\end{math}.{ }For{ }each{ }\begin{math}\mathnormal{w}\end{math}
the{ }sum{ }with{ }weights{ }\begin{math}\mathnormal{a}_{\mathnormal{k}}(1+\cos \mathnormal{k}\alpha)\end{math}{ }is
\begin{displaymath}
 \mathnormal{U}(\mathnormal{w})+\tfrac{1}{2} \mathnormal{U}(we^{\mathnormal{i}\alpha})+\tfrac{1}{2} \mathnormal{U}(we^{-\mathnormal{i}\alpha}).
\end{displaymath}
It{ }is{ }at{ }least{ }\begin{math}-1\end{math}{ }in{ }general{ }and{ }at{ }least{ }\begin{math}\mathnormal{N}/4-3/4\end{math}{ }for
\begin{math}\mathnormal{w} = \mathnormal{w}_{1}\end{math}.{ }Summation{ }over{ }\begin{math}\mathnormal{j}\end{math}{ }gives{ }at{ }least{ }\begin{math}\mathnormal{N}/4-\mathnormal{b}\geq3\mathnormal{N}/16\end{math}.
The{ }weights{ }are{ }nonnegative{ }and{ }have{ }sum{ }at{ }most{ }\begin{math}2\sum \mathnormal{a}_{\mathnormal{k}} = \mathnormal{N}\end{math}.
The{ }assertion{ }follows.
\end{proof}

\subsection{Proof of the finite detection theorem}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Suppose{ }that{ }\begin{math}\mathnormal{A}_{\mathnormal{J}} > 0\end{math}.{ }A{ }zero{ }with{ }\begin{math}|\gamma|\leq \mathnormal{H}\end{math}{ }and
\begin{math}\beta\geq1/2+1/\mathnormal{J}\end{math}{ }would{ }belong{ }to{ }\begin{math}\mathnormal{K}_{\mathnormal{J}}\end{math}{ }by
Lemma~\ref{lem:vertical}.{ }For{ }the{ }other{ }zeros{ }with
\begin{math}|\gamma|\leq \mathnormal{H}\end{math}{ }we{ }have{ }\begin{math}\Re \mathnormal{q}(\mathnormal{z}_{\rho})\leq2/\mathnormal{J}\end{math},{ }since
\begin{math}\delta+\mathnormal{v}\delta^{2}\leq0\end{math}{ }for{ }\begin{math}-1/2 \leq \delta\leq0\end{math}.
It{ }follows{ }that{ }for{ }\begin{math}\mathnormal{m} = kM\end{math},{ }\begin{math}1 \leq \mathnormal{k} \leq \mathnormal{N}\end{math},{ }the{ }zero{ }sum{ }in
Lemma~\ref{lem:gexp} has{ }modulus{ }at{ }most
\begin{math}Be^{2MN/\mathnormal{J}} = Be^{1/50}\end{math}.{ }This{ }gives{ }\eqref{eq:smallY}.

Now{ }suppose{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} = 0\end{math}.{ }Reflection{ }about{ }the{ }critical{ }line{ }gives
a{ }zero{ }with{ }\begin{math}\delta\geq1/\mathnormal{n}\end{math}{ }and{ }\begin{math}|\gamma|\leq \mathnormal{n}\end{math}.{ }Form{ }the{ }list
of{ }\begin{math}\mathnormal{e}^{Mq(\mathnormal{z}_{\rho})}\end{math}{ }for{ }\begin{math}|\gamma|\leq \mathnormal{H}\end{math},{ }and{ }let{ }\begin{math}\mathnormal{R}\end{math}{ }be{ }the
largest{ }modulus.{ }We{ }have
\begin{displaymath}
 \mathnormal{R} \geq \mathnormal{e}^{\mathnormal{M}/(2\mathnormal{n})} \geq 64\mathnormal{B} .
\end{displaymath}
Divide{ }every{ }member{ }of{ }the{ }list{ }by{ }\begin{math}\mathnormal{R}\end{math}.{ }Lemma~\ref{lem:fejer}
gives{ }a{ }\begin{math}\mathnormal{k}\end{math}{ }for{ }which{ }the{ }original{ }power{ }sum{ }has{ }real{ }part{ }at
least{ }\begin{math}3\mathnormal{R}^{\mathnormal{k}}/16\geq12\mathnormal{B}\end{math}.{ }This{ }sum{ }is{ }real{ }by{ }conjugation.
Lemma~\ref{lem:gexp} now{ }gives{ }\eqref{eq:largeY}.

If{ }RH{ }holds,{ }then{ }\begin{math}\mathnormal{A}_{\mathnormal{J}} > 0\end{math}{ }for{ }every{ }\begin{math}\mathnormal{J}\geq5\end{math}{ }by
Theorem~\ref{thm:lucifer},{ }so{ }the{ }first{ }implication{ }applies
at{ }every{ }\begin{math}\mathnormal{n}\end{math}.{ }Conversely,{ }whenever{ }the{ }inequality{ }in
\eqref{eq:uniform} holds{ }at{ }a{ }given{ }\begin{math}\mathnormal{n}\end{math},{ }the{ }second{ }implication
gives{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} > 0\end{math}.{ }If{ }such{ }indices{ }are{ }arbitrarily{ }large,
Theorem~\ref{thm:lucifer} applies.
\end{proof}

\subsection{Rational tests and the extent of the conclusion}

In{ }\eqref{eq:gaussprime} write{ }\begin{math}\Lambda(\mathnormal{r}) = \log(\mathnormal{C}_{\mathnormal{r}}/\mathnormal{C}_{\mathnormal{r}-1})\end{math}.
The{ }recursion{ }in{ }Appendix~\ref{sec:checks} gives{ }the{ }ratio{ }by
Euclid's{ }algorithm.{ }For{ }each{ }of{ }the{ }\begin{math}\mathnormal{N}\end{math}{ }arguments{ }let{ }\begin{math}\mathnormal{y}_{\mathnormal{k}}\end{math}{ }be
a{ }rational{ }approximation{ }to{ }\begin{math}\mathnormal{Y}_{\mathnormal{v}}(kM)\end{math}{ }with{ }error{ }at{ }most{ }\begin{math}\mathnormal{B}/2\end{math}.
Enclose{ }square{ }roots{ }by{ }bisection.{ }For{ }a{ }logarithm,{ }write{ }the{ }positive{ }argument
as{ }\begin{math}2^{\mathnormal{a}} \mathnormal{u}\end{math}{ }with{ }\begin{math}1 \leq \mathnormal{u} < 2\end{math}.{ }For{ }\begin{math}\mathnormal{u}\end{math}{ }and{ }for{ }\begin{math}2\end{math}{ }use
\begin{math}\mathnormal{z} = (\mathnormal{u}-1)/(\mathnormal{u}+1)\end{math}{ }and,{ }for{ }\begin{math}\mathnormal{h}\geq1\end{math},
\begin{displaymath}
 0 \leq \log \mathnormal{u}-2\sum_{\mathnormal{i} = 0}^{\mathnormal{h}-1}\frac{\mathnormal{z}^{2\mathnormal{i}+1}}{2\mathnormal{i}+1}
 \leq \frac{2\mathnormal{z}^{2\mathnormal{h}+1}}{(2\mathnormal{h}+1)(1-\mathnormal{z}^{2})}.
\end{displaymath}
The{ }upper{ }bound{ }follows{ }by{ }summing{ }a{ }geometric{ }series.{ }For{ }an
exponential,{ }divide{ }the{ }argument{ }by{ }a{ }power{ }of{ }two{ }to{ }bring{ }its
modulus{ }below{ }one,{ }use{ }the{ }power{ }series{ }and{ }square{ }back.
An{ }alternating{ }arctangent{ }series{ }suffices{ }for{ }\begin{math}\pi\end{math}.{ }At{ }fixed{ }\begin{math}\mathnormal{n}\end{math}
all{ }lists{ }are{ }finite.{ }The{ }denominators{ }are{ }bounded{ }away{ }from{ }zero
and{ }interval{ }refinement{ }converges{ }for{ }each{ }elementary{ }operation.
One{ }may{ }therefore{ }compute{ }all{ }\begin{math}\mathnormal{y}_{\mathnormal{k}}\end{math}{ }without{ }deciding{ }equality{ }of
transcendental{ }numbers.{ }The{ }rational{ }test{ }is
\begin{displaymath}
                    \mathnormal{y}_{\mathnormal{k}} < 4\mathnormal{B}\quad(1 \leq \mathnormal{k} \leq \mathnormal{N}).
\end{displaymath}
If{ }it{ }succeeds{ }then{ }\begin{math}\mathnormal{A}_{\mathnormal{n}} > 0\end{math},{ }and{ }if{ }it{ }fails{ }then{ }\begin{math}\mathnormal{A}_{\mathnormal{J}} = 0\end{math}.
Under{ }the{ }Riemann{ }hypothesis{ }it{ }succeeds{ }for{ }every{ }\begin{math}\mathnormal{n}\end{math},{ }for
every{ }choice{ }of{ }approximations{ }of{ }the{ }indicated{ }accuracy.{ }Thus
the{ }equivalence{ }survives{ }rounding.

By{ }Theorem~\ref{thm:RH} we{ }have{ }\begin{math}\mathnormal{A}_{\mathnormal{J}} > 0\end{math}{ }for{ }every{ }\begin{math}\mathnormal{J}\geq5\end{math}.
In{ }this{ }case{ }\eqref{eq:smallY} gives{ }\begin{math}\mathnormal{Y}_{\mathnormal{v}}(kM) < 2\mathnormal{B}\end{math}{ }at{ }every{ }index.

\clearpage\appendix

\section{A second proof of the twist estimate}\label{app:sieve}

We{ }give{ }a{ }second{ }proof{ }of{ }Lemma~\ref{lem:twistbox} by{ }the
quadratic{ }large{ }sieve.{ }With{ }sharp{ }cutoffs{ }in{ }both{ }Dirichlet
polynomials{ }the{ }contribution{ }of{ }square{ }factors{ }in{ }the
product{ }has{ }to{ }be{ }estimated{ }separately.

Let{ }\begin{math}\omega\end{math}{ }be{ }a{ }character{ }modulo{ }\begin{math}\mathnormal{Q}\end{math}{ }and{ }keep{ }the{ }notation
\begin{math}\mathcal{P}_{\mathnormal{X}}\end{math}{ }and{ }\begin{math}\|\cdot \|_{\mathnormal{X}}\end{math}{ }of{ }Section~\ref{sec:twistbox}.
Put{ }\begin{math}\eta = (\beta-1/2)/2\end{math},{ }\begin{math}\mathnormal{h} = \eta/4\end{math},{ }\begin{math}\mathnormal{Y} = \mathnormal{X}^{\mathnormal{h}}\end{math},{ }\begin{math}\mathnormal{Z} = \mathnormal{X}^{1-2\mathnormal{h}}\end{math}.
For{ }\begin{math}\psi_{\mathnormal{d}} = \omega\chi_{\mathnormal{d}}\end{math}{ }write
\begin{displaymath}
 \mathnormal{M}_{\mathnormal{d}}(\mathnormal{s}) = \sum_{\mathnormal{m} \leq \mathnormal{Y}}\mu(\mathnormal{m})\psi_{\mathnormal{d}}(\mathnormal{m})\mathnormal{m}^{-\mathnormal{s}},\qquad
 \mathnormal{V}_{\mathnormal{d}}(\mathnormal{s}) = \sum_{\mathnormal{k} \leq \mathnormal{Z}}\psi_{\mathnormal{d}}(\mathnormal{k})\mathnormal{k}^{-\mathnormal{s}}.
\end{displaymath}
Here{ }\begin{math}\psi_{\mathnormal{d}}\end{math}{ }may{ }be{ }imprimitive.{ }On{ }the{ }enlarged{ }rectangle
\begin{math}\mathcal{R}\end{math}{ }of{ }the{ }first{ }proof{ }the{ }P\'olya{ }and{ }Vinogradov
inequality \cite[Theorem 9.18]{MV} and partial summation give
\begin{displaymath}
 |\mathnormal{L}(\mathnormal{s},\psi_{\mathnormal{d}})-\mathnormal{V}_{\mathnormal{d}}(\mathnormal{s})|\ll_{\mathnormal{Q},\mathnormal{T}} \mathnormal{X}^{1/2}\log(2\mathnormal{X})\mathnormal{Z}^{-1/2-\eta}.
\end{displaymath}
The{ }character{ }is{ }nonprincipal.{ }Also{ }\begin{math}|\mathnormal{M}_{\mathnormal{d}}(\mathnormal{s})|\ll \mathnormal{Y}^{1/2-\eta}\end{math}
since{ }\begin{math}\eta < 1/4\end{math}.{ }The{ }exponent{ }of{ }\begin{math}\mathnormal{X}\end{math}{ }in{ }the{ }product{ }of{ }these
bounds,{ }apart{ }from{ }the{ }logarithm,{ }is
\begin{math}-\eta+\mathnormal{h}(3/2+\eta) < -\eta/2\end{math}.

For{ }\begin{math}\mathnormal{k} \leq \mathnormal{Y}\end{math}{ }all{ }divisors{ }occur{ }in{ }the{ }convolution{ }giving
\begin{math}\mathnormal{M}_{\mathnormal{d}}\mathnormal{V}_{\mathnormal{d}}\end{math}.{ }Thus
\begin{displaymath}
 \mathnormal{M}_{\mathnormal{d}}(\mathnormal{s})\mathnormal{V}_{\mathnormal{d}}(\mathnormal{s})-1 = \sum_{\mathnormal{Y} < \mathnormal{k} \leq YZ} \mathnormal{c}_{\mathnormal{k}}(\mathnormal{s})\chi_{\mathnormal{d}}(\mathnormal{k}),\quad
 \mathnormal{c}_{\mathnormal{k}}(\mathnormal{s}) = \frac{\omega(\mathnormal{k})}{\mathnormal{k}^{\mathnormal{s}}}
       \sum_{\substack{\mathnormal{m} \mid \mathnormal{k},\ \mathnormal{m} \leq \mathnormal{Y}\\k/\mathnormal{m} \leq \mathnormal{Z}}}\mu(\mathnormal{m}).
\end{displaymath}
The{ }even{ }terms{ }vanish,{ }and{ }\begin{math}|\mathnormal{c}_{\mathnormal{k}}(\mathnormal{s})|\ll_{\eta} \mathnormal{k}^{-1/2-3\eta/4}\end{math}
by{ }the{ }divisor{ }bound.{ }Write{ }\begin{math}\mathnormal{k} = rb^{2}\end{math}{ }with{ }\begin{math}\mathnormal{r}\end{math}{ }squarefree.
Since{ }\begin{math}\mathnormal{k} < \mathnormal{X} < \mathnormal{d}\end{math},{ }\begin{math}\chi_{\mathnormal{d}}(\mathnormal{k}) = \chi_{\mathnormal{d}}(\mathnormal{r})\end{math}.{ }The{ }coefficient{ }of
\begin{math}\chi_{\mathnormal{d}}(\mathnormal{r})\end{math}{ }after{ }grouping{ }satisfies
\begin{displaymath}\begin{aligned}
 |\mathnormal{a}_{\mathnormal{r}}(\mathnormal{s})|
 &\leq \sum_{\mathnormal{Y} < rb^{2} \leq YZ}|\mathnormal{c}_{rb^{2}}(\mathnormal{s})|\\
 &\ll_{\eta} \mathnormal{Y}^{-\eta/4}\mathnormal{r}^{-1/2-\eta/2}
                   \sum_{\mathnormal{b}\geq1} \mathnormal{b}^{-1-\eta}.
\end{aligned}\end{displaymath}
Hence{ }\begin{math}\sum_{\mathnormal{r}} |\mathnormal{a}_{\mathnormal{r}}(\mathnormal{s})|^{2}\ll_{\eta} \mathnormal{Y}^{-\eta/2}\end{math},{ }including
\begin{math}\mathnormal{r} = 1\end{math}.{ }The{ }restriction{ }to{ }squarefree{ }numerators{ }is{ }now{ }met.

Let{ }\begin{math}\mathcal{O}(\mathnormal{T})\end{math}{ }denote{ }the{ }odd{ }squarefree{ }positive
integers{ }at{ }most{ }\begin{math}\mathnormal{T}\end{math}.{ }The{ }quadratic{ }large{ }sieve
\cite[Theorem 1]{HB} gives, for \begin{math}\delta > 0\end{math},
\begin{displaymath}
 \sum_{\mathnormal{l} \in \mathcal{O}(\mathnormal{D})}
 \left|\sum_{\mathnormal{r} \in \mathcal{O}(\mathnormal{N})} \mathnormal{a}_{\mathnormal{r}}\left(\frac{\mathnormal{r}}{\mathnormal{l}}\right)\right|^{2}
 \ll_{\delta} (DN)^{\delta}(\mathnormal{D}+\mathnormal{N})\sum_{\mathnormal{r} \in \mathcal{O}(\mathnormal{N})}|\mathnormal{a}_{\mathnormal{r}}|^{2} ,
\end{displaymath}
where{ }the{ }symbol{ }is{ }Jacobi's.{ }Take{ }\begin{math}\mathnormal{D} = 2\mathnormal{X}\end{math},{ }\begin{math}\mathnormal{N} = YZ < \mathnormal{X}\end{math}{ }and
\begin{math}\delta = \mathnormal{h}\eta/8\end{math}.{ }Enlarge{ }the{ }sum{ }over{ }primes{ }to{ }the{ }indicated
odd{ }squarefree{ }denominators{ }after{ }grouping.{ }We{ }obtain
\begin{displaymath}
 \|\mathnormal{M}_{\mathnormal{d}}\mathnormal{V}_{\mathnormal{d}}-1\|_{\mathnormal{X}}^{2} \ll \mathnormal{X}^{2\delta}\mathnormal{Y}^{-\eta/2} = \mathnormal{X}^{-\mathnormal{h}\eta/4}.
\end{displaymath}
The{ }truncation{ }error{ }is{ }smaller.{ }Integration{ }over{ }\begin{math}\mathcal{R}\end{math}
and{ }the{ }disc{ }argument{ }of{ }Lemma~\ref{lem:twistbox} therefore
bound{ }the{ }number{ }of{ }exceptional{ }primes{ }by
\begin{math}\mathnormal{O}_{\mathnormal{Q},\beta,\mathnormal{T}}(\mathnormal{X}^{1-\eta^{2}/16})\end{math}.{ }Summation{ }over{ }dyadic{ }\begin{math}\mathnormal{X}\end{math}
proves{ }convergence{ }of{ }the{ }reciprocal{ }sum.{ }This{ }proof{ }uses
only{ }the{ }stated{ }classical{ }inequalities{ }for{ }character{ }sums.

\section{A product of least common multiples}\label{sec:checks}

Put{ }\begin{math}\mathnormal{C}_{0} = 1\end{math}{ }and{ }\begin{math}\mathnormal{C}_{\mathnormal{r}} =\operatorname{lcm}(1,\ldots,\mathnormal{r})\end{math}{ }for{ }\begin{math}\mathnormal{r}\geq1\end{math}.
Then{ }\begin{math}\mathnormal{C}_{\mathnormal{r}} = rC_{\mathnormal{r}-1}/\gcd(\mathnormal{r},\mathnormal{C}_{\mathnormal{r}-1})\end{math}.
The{ }exponent{ }of{ }a{ }prime{ }\begin{math}\mathnormal{p}\end{math}{ }in{ }\begin{math}\mathnormal{C}_{\mathnormal{r}}\end{math}{ }increases{ }by{ }one{ }precisely
when{ }\begin{math}\mathnormal{r}\end{math}{ }is{ }a{ }positive{ }power{ }of{ }\begin{math}\mathnormal{p}\end{math}.{ }Hence
\begin{math}\Lambda(\mathnormal{r}) = \log \mathnormal{C}_{\mathnormal{r}}-\log \mathnormal{C}_{\mathnormal{r}-1}\end{math}.{ }Summation{ }by{ }parts{ }in{ }the
definition{ }of{ }\begin{math}\mathnormal{S}\end{math}{ }in{ }Section~\ref{sec:boxratio} gives,{ }for{ }integers{ }\begin{math}\mathnormal{N}\geq1\end{math},
\begin{displaymath}
 \mathnormal{S}(\mathnormal{N}) = \sum_{\mathnormal{r} = 1}^{\mathnormal{N}-1}\frac{\log \mathnormal{C}_{\mathnormal{r}}}{\mathnormal{r}(\mathnormal{r}+1)}.
\end{displaymath}
Taking{ }differences{ }at{ }\begin{math}4\mathnormal{m}^{2}\end{math}{ }and{ }\begin{math}\mathnormal{m}^{2}\end{math}{ }in{ }\eqref{eq:box-signed} gives
\begin{displaymath}
 \mathnormal{P}(\mathnormal{M}) = \prod_{\mathnormal{m} = 2}^{\mathnormal{M}}\prod_{\mathnormal{r} = \mathnormal{m}^{2}}^{4\mathnormal{m}^{2}-1}
             \mathnormal{C}_{\mathnormal{r}}^{\,mL_{\mathnormal{M}}/(\mathnormal{r}(\mathnormal{r}+1))}.
\end{displaymath}
The{ }exponents{ }are{ }integers{ }since{ }\begin{math}\mathnormal{r}\end{math}{ }and{ }\begin{math}\mathnormal{r}+1\end{math}{ }are{ }coprime
divisors{ }of{ }\begin{math}\mathnormal{L}_{\mathnormal{M}} = \mathnormal{C}_{4\mathnormal{M}^{2}}\end{math}.

\paragraph{The first interval.}
The{ }recursion{ }gives{ }the{ }following{ }values{ }of{ }\begin{math}\mathnormal{C}_{\mathnormal{r}}\end{math}{ }for{ }\begin{math}\mathnormal{a} \leq \mathnormal{r} < \mathnormal{b}\end{math}.
\begin{center}
\begingroup
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
\begin{math}\mathnormal{a}\end{math} & 4 & 5 & 7 & 8 & 9 & 11 & 13\\
\begin{math}\mathnormal{b}\end{math} & 5 & 7 & 8 & 9 & 11 & 13 & 16\\
\begin{math}\mathnormal{C}_{\mathnormal{r}}\end{math} & 12 & 60 & 420 & 840 & 2520 & 27720 & 360360\\
\begin{math}\mathnormal{k}\end{math} & 3 & 5 & 8 & 9 & 11 & 14 & 18\\
\begin{math}\mathnormal{q}\end{math} & 357 & 586 & 869 & 969 & 1129 & 1473 & 1845\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
Here{ }\begin{math}2^{\mathnormal{k}} \leq \mathnormal{C}_{\mathnormal{r}} < 2^{\mathnormal{k}+1}\end{math}.{ }Put{ }\begin{math}\mathnormal{z} = (\mathnormal{C}_{\mathnormal{r}}-2^{\mathnormal{k}})/(\mathnormal{C}_{\mathnormal{r}}+2^{\mathnormal{k}})\end{math}.
Since{ }\begin{math}\log2 < 7/10\end{math}{ }by{ }the{ }first{ }four{ }terms{ }of{ }the{ }exponential
series{ }at{ }\begin{math}7/10\end{math},{ }we{ }have
\begin{displaymath}
 \frac{\log \mathnormal{C}_{\mathnormal{r}}}{\log2}
 = \mathnormal{k}+\frac{2\operatorname{arctanh}\mathnormal{z}}{\log2}
 \geq \mathnormal{k}+\frac{20\mathnormal{z}}{7} \geq \frac{\mathnormal{q}}{100}.
\end{displaymath}
For{ }the{ }last{ }inequality{ }multiply{ }by{ }\begin{math}700(\mathnormal{C}_{\mathnormal{r}}+2^{\mathnormal{k}})\end{math}.
The{ }sum{ }of{ }\begin{math}1/(\mathnormal{r}(\mathnormal{r}+1))\end{math}{ }over{ }a{ }column{ }is{ }\begin{math}1/\mathnormal{a}-1/\mathnormal{b}\end{math}.
Summing{ }the{ }seven{ }columns{ }gives
\begin{displaymath}
 \frac{2(\mathnormal{S}(16)-\mathnormal{S}(4))}{\log2}
 \geq \frac{2}{100}\sum_{\text{columns}}\mathnormal{q}
                   \left(\frac{1}{\mathnormal{a}}-\frac{1}{\mathnormal{b}}\right)
 = \frac{108347251}{36036000} > 3.
\end{displaymath}
This{ }proves{ }the{ }required{ }inequality{ }at{ }\begin{math}\mathnormal{m} = 2\end{math}.

\section{The prime sum in two number fields}\label{app:field}

We{ }can{ }check{ }the{ }constant{ }in{ }Theorem~\ref{thm:cited} independently.
Ihara's prime ideal sum \cite[Section~1.1]{Ihara} uses the same
smoothing.{ }Taking{ }a{ }difference{ }of{ }two{ }such{ }sums{ }gives
the{ }weight{ }in{ }\eqref{eq:primeweights},{ }including{ }its{ }value
at{ }the{ }ramified{ }prime.{ }We{ }then{ }compute{ }the{ }constant{ }at
one{ }from{ }the{ }logarithmic{ }derivatives{ }of{ }the{ }two{ }zeta{ }functions.

\subsection{Euler factors}

Put{ }\begin{math}\mathnormal{h} = \varphi(\mathnormal{Q}) = 384\end{math}{ }and
\begin{displaymath}
 \mathnormal{F} = \mathbb{Q}(\zeta_{\mathnormal{Q}}),\qquad \mathnormal{K} = \mathbb{Q}(\sqrt{-\mathnormal{d}}),
 \qquad \mathnormal{E} = FK .
\end{displaymath}
The{ }discriminant{ }of{ }\begin{math}\mathnormal{K}\end{math}{ }is{ }\begin{math}-\mathnormal{d}\end{math}{ }since{ }\begin{math}\mathnormal{d}\equiv7\bmod8\end{math}.
As{ }\begin{math}\mathnormal{d}\end{math}{ }is{ }prime{ }to{ }\begin{math}\mathnormal{Q}\end{math},{ }it{ }is{ }unramified{ }in{ }\begin{math}\mathnormal{F}\end{math}.
Consequently{ }\begin{math}\mathnormal{K}\end{math}{ }is{ }not{ }a{ }subfield{ }of{ }\begin{math}\mathnormal{F}\end{math}{ }and{ }\begin{math}[\mathnormal{E}:\mathbb{Q}] = 2\mathnormal{h}\end{math}.
For{ }a{ }number{ }field{ }\begin{math}\mathnormal{M}\end{math}{ }let{ }\begin{math}\mathfrak{p}\end{math}{ }run{ }through{ }its
prime{ }ideals{ }and{ }write{ }\begin{math}\mathnormal{N}\mathfrak{p}\end{math}{ }for{ }the{ }absolute{ }norm.
For{ }\begin{math}\mathnormal{x} > 1\end{math}{ }put
\begin{displaymath}
 \Phi_{\mathnormal{M}}(\mathnormal{x}) = \frac{1}{\mathnormal{x}-1}
   \sum_{\substack{\mathfrak{p},\ \mathnormal{k}\geq1\\(\mathnormal{N}\mathfrak{p})^{\mathnormal{k}} \leq \mathnormal{x}}}
    \left(\frac{\mathnormal{x}}{(\mathnormal{N}\mathfrak{p})^{\mathnormal{k}}}-1\right)\log \mathnormal{N}\mathfrak{p} .
\end{displaymath}
The{ }endpoint{ }may{ }be{ }included{ }or{ }omitted.

\begin{proposition}\label{prop:field}
For{ }\begin{math}\mathnormal{x} > 1\end{math}{ }and{ }\begin{math}\Re \mathnormal{s} > 1\end{math},{ }respectively,{ }we{ }have
\begin{align}
 2hF_{\mathnormal{Q}}(\mathnormal{x})&= (1-\mathnormal{x}^{-1})\big(2\Phi_{\mathnormal{F}}(\mathnormal{x})-\Phi_{\mathnormal{E}}(\mathnormal{x})\big),
       \label{eq:fieldprime}\\
 2hD_{\mathnormal{Q}}(\mathnormal{s})&= \frac{\zeta_{\mathnormal{E}}'}{\zeta_{\mathnormal{E}}}(\mathnormal{s})
                  -2\frac{\zeta_{\mathnormal{F}}'}{\zeta_{\mathnormal{F}}}(\mathnormal{s}).
       \label{eq:fielddir}
\end{align}
\end{proposition}
\begin{proof}
Suppress{ }the{ }factor{ }\begin{math}\log \mathnormal{p}\end{math}{ }and{ }denote{ }the{ }coefficient
of{ }\begin{math}\mathnormal{p}^{-ks}\end{math}{ }in{ }\begin{math}-\zeta_{\mathnormal{M}}'/\zeta_{\mathnormal{M}}\end{math}{ }so{ }obtained{ }by{ }\begin{math}\mathnormal{a}_{\mathnormal{M}}(\mathnormal{p}^{\mathnormal{k}})\end{math}.
If{ }the{ }prime{ }\begin{math}\mathnormal{p}\end{math}{ }has{ }common{ }ramification{ }index{ }\begin{math}\mathnormal{e}_{\mathnormal{M}}\end{math}{ }and
residue{ }degree{ }\begin{math}\mathnormal{f}_{\mathnormal{M}}\end{math}{ }in{ }the{ }Galois{ }extension{ }\begin{math}\mathnormal{M}/\mathbb{Q}\end{math},
then{ }it{ }has{ }\begin{math}[\mathnormal{M}:\mathbb{Q}]/(\mathnormal{e}_{\mathnormal{M}} \mathnormal{f}_{\mathnormal{M}})\end{math}{ }primes{ }above{ }it.{ }Thus
\begin{displaymath}
       \mathnormal{a}_{\mathnormal{M}}(\mathnormal{p}^{\mathnormal{k}}) = \frac{[\mathnormal{M}:\mathbb{Q}]}{\mathnormal{e}_{\mathnormal{M}}}\mathbf1_{\mathnormal{f}_{\mathnormal{M}} \mid \mathnormal{k}}.
\end{displaymath}
We{ }compare{ }\begin{math}2\mathnormal{a}_{\mathnormal{F}}(\mathnormal{p}^{\mathnormal{k}})\end{math}{ }with{ }\begin{math}\mathnormal{a}_{\mathnormal{E}}(\mathnormal{p}^{\mathnormal{k}})\end{math}.

If{ }\begin{math}\mathnormal{p} \nmid Qd\end{math}{ }let{ }\begin{math}\mathnormal{f}\end{math}{ }be{ }the{ }order{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }modulo{ }\begin{math}\mathnormal{Q}\end{math}.
The{ }residue{ }degree{ }in{ }\begin{math}\mathnormal{F}\end{math}{ }is{ }\begin{math}\mathnormal{f}\end{math},{ }and{ }that{ }in{ }\begin{math}\mathnormal{E}\end{math}{ }is
\begin{math}\operatorname{lcm}(\mathnormal{f},\mathnormal{f}_{\mathnormal{K}})\end{math},{ }by{ }restriction{ }of{ }Frobenius
to{ }the{ }two{ }factors.{ }Quadratic{ }reciprocity{ }gives{ }\begin{math}\mathnormal{f}_{\mathnormal{K}} = 1\end{math}
when{ }\begin{math}\chi_{\mathnormal{d}}(\mathnormal{p}) = 1\end{math}{ }and{ }\begin{math}\mathnormal{f}_{\mathnormal{K}} = 2\end{math}{ }when{ }\begin{math}\chi_{\mathnormal{d}}(\mathnormal{p}) = -1\end{math}.
For{ }\begin{math}\mathnormal{f} \nmid \mathnormal{k}\end{math}{ }both{ }coefficients{ }vanish.{ }For{ }\begin{math}\mathnormal{f} \mid \mathnormal{k}\end{math}
their{ }difference{ }is{ }zero{ }in{ }the{ }split{ }case{ }and{ }is{ }\begin{math}2\mathnormal{h}\end{math}
precisely{ }when{ }\begin{math}\mathnormal{p}\end{math}{ }is{ }inert{ }and{ }\begin{math}\mathnormal{k}\end{math}{ }is{ }odd.

If{ }\begin{math}\mathnormal{p} \mid \mathnormal{Q}\end{math},{ }the{ }prime{ }splits{ }in{ }\begin{math}\mathnormal{K}\end{math}.{ }For{ }\begin{math}\mathnormal{p} = 2\end{math}{ }this
uses{ }\begin{math}-\mathnormal{d}\equiv1\bmod8\end{math},{ }and{ }at{ }an{ }odd{ }divisor{ }of{ }\begin{math}\mathnormal{Q}\end{math}{ }it
uses{ }\begin{math}-\mathnormal{d}\equiv1 \bmod \mathnormal{p}\end{math}.{ }Each{ }completion{ }of{ }\begin{math}\mathnormal{F}\end{math}{ }above{ }\begin{math}\mathnormal{p}\end{math}
therefore{ }occurs{ }twice{ }in{ }\begin{math}\mathnormal{E}\end{math},{ }and{ }the{ }difference{ }is{ }zero.

Finally{ }\begin{math}\mathnormal{d}\end{math}{ }is{ }unramified{ }in{ }\begin{math}\mathnormal{F}\end{math}{ }and{ }totally{ }ramified
in{ }\begin{math}\mathnormal{K}\end{math}.{ }The{ }quadratic{ }ramification{ }remains{ }after{ }the
unramified{ }base{ }change{ }to{ }a{ }completion{ }of{ }\begin{math}\mathnormal{F}\end{math}{ }above{ }\begin{math}\mathnormal{d}\end{math}
since{ }the{ }valuation{ }of{ }\begin{math}-\mathnormal{d}\end{math}{ }there{ }is{ }one.{ }Hence{ }the
residue{ }degree{ }in{ }\begin{math}\mathnormal{E}\end{math}{ }is{ }the{ }same{ }as{ }in{ }\begin{math}\mathnormal{F}\end{math},{ }while{ }the
ramification{ }index{ }is{ }two.{ }Thus
\begin{displaymath}
         2\mathnormal{a}_{\mathnormal{F}}(\mathnormal{d}^{\mathnormal{k}})-\mathnormal{a}_{\mathnormal{E}}(\mathnormal{d}^{\mathnormal{k}}) = \mathnormal{h}\mathbf1_{\mathnormal{d}^{\mathnormal{k}}\equiv1 \bmod \mathnormal{Q}}.
\end{displaymath}
Indeed{ }\begin{math}\mathnormal{d} \equiv \mathnormal{Q}/2-1 \bmod \mathnormal{Q}\end{math}{ }has{ }order{ }two{ }modulo{ }\begin{math}\mathnormal{Q}\end{math}.
This{ }gives{ }\begin{math}\mathnormal{h}\end{math}{ }for{ }even{ }powers,{ }in{ }agreement{ }with
\begin{math}1-\chi_{\mathnormal{d}}(\mathnormal{d}^{\mathnormal{k}}) = 1\end{math}.

Together{ }the{ }three{ }cases{ }give{ }the{ }coefficient{ }identity
\begin{displaymath}
  2\mathnormal{a}_{\mathnormal{F}}(\mathnormal{p}^{\mathnormal{k}})-\mathnormal{a}_{\mathnormal{E}}(\mathnormal{p}^{\mathnormal{k}}) = \mathnormal{h}\mathbf1_{\mathnormal{p}^{\mathnormal{k}}\equiv1 \bmod \mathnormal{Q}}
                              (1-\chi_{\mathnormal{d}}(\mathnormal{p}^{\mathnormal{k}})).
\end{displaymath}
Multiplying{ }by{ }\begin{math}(\mathnormal{p}^{-\mathnormal{k}}-\mathnormal{x}^{-1})\log \mathnormal{p}\end{math}{ }and{ }summing{ }up{ }to
\begin{math}\mathnormal{x}\end{math}{ }proves{ }\eqref{eq:fieldprime}.{ }Multiplication{ }by
\begin{math}\mathnormal{p}^{-ks}\log \mathnormal{p}\end{math}{ }and{ }absolute{ }convergence{ }prove
\eqref{eq:fielddir}.
\end{proof}

\subsection{The constant at one}

Write{ }\begin{math}\gamma_{\mathnormal{M}}\end{math}{ }for{ }the{ }Euler-Kronecker{ }constant{ }of{ }the
field{ }\begin{math}\mathnormal{M}\end{math},{ }so{ }that
\begin{displaymath}
 \frac{\zeta_{\mathnormal{M}}'}{\zeta_{\mathnormal{M}}}(\mathnormal{s}) = -\frac{1}{\mathnormal{s}-1}+\gamma_{\mathnormal{M}}+\mathnormal{O}_{\mathnormal{M}}(\mathnormal{s}-1).
\end{displaymath}
Here{ }\begin{math}\gamma_{\mathnormal{E}}\end{math}{ }denotes{ }the{ }constant{ }of{ }the{ }field{ }\begin{math}\mathnormal{E}\end{math}.
We{ }use{ }\begin{math}\gamma\end{math}{ }without{ }a{ }subscript{ }for{ }Euler's{ }constant
in{ }the{ }rest{ }of{ }this{ }appendix.{ }Expanding{ }\eqref{eq:fielddir}
gives
\begin{displaymath}
 2hD_{\mathnormal{Q}}(\mathnormal{s}) = \frac{1}{\mathnormal{s}-1}+\gamma_{\mathnormal{E}}-2\gamma_{\mathnormal{F}}+\mathnormal{O}_{\mathnormal{Q},\mathnormal{d}}(\mathnormal{s}-1).
\end{displaymath}
By{ }Lemma~\ref{lem:secondary} the{ }regular{ }term{ }is{ }to{ }be
taken{ }after{ }division{ }by{ }\begin{math}\mathnormal{s}\end{math}.{ }It{ }follows{ }that
\begin{equation}\label{eq:fieldkappa}
                   \NumberedFormula{2\mathnormal{h}\kappa_{\mathnormal{Q}} = \gamma_{\mathnormal{E}}-2\gamma_{\mathnormal{F}}-1.}
\end{equation}
This{ }accounts{ }for{ }the{ }same{ }subtraction{ }of{ }one{ }inside{ }the{ }braces{ }as{ }in
\eqref{eq:center}.{ }In{ }particular,{ }one{ }cannot{ }remove{ }the
prime{ }\begin{math}\mathnormal{d}\end{math}{ }from{ }the{ }Euler{ }products{ }while{ }retaining{ }this
constant.{ }The{ }part{ }of{ }\begin{math}\mathnormal{F}_{\mathnormal{Q}}(\mathnormal{x})\end{math}{ }that{ }would{ }be{ }lost{ }is
\begin{displaymath}
       \tfrac{1}{2}\log \mathnormal{d}\sum_{1 \leq \mathnormal{i} \leq \log \mathnormal{x}/(2\log \mathnormal{d})}
                       (\mathnormal{d}^{-2\mathnormal{i}}-\mathnormal{x}^{-1})
        \longrightarrow \frac{\log \mathnormal{d}}{2(\mathnormal{d}^{2}-1)}.
\end{displaymath}
Even{ }for{ }one{ }fixed{ }\begin{math}\mathnormal{d}\end{math}{ }this{ }is{ }a{ }positive{ }constant.{ }It{ }is
larger,{ }eventually,{ }than{ }any{ }fixed{ }positive{ }multiple{ }of
\begin{math}\mathnormal{x}^{-1/2+1/(16\mathnormal{n}^{2})}\end{math}{ }in{ }the{ }range{ }of{ }the{ }square{ }estimate.

\subsection{The explicit formula}

We{ }exhibit{ }the{ }cancellation{ }of{ }the{ }elementary{ }terms.
For{ }\begin{math}\mathnormal{M} = \mathnormal{F},\mathnormal{E}\end{math}{ }let{ }\begin{math}\Delta_{\mathnormal{M}}\end{math}{ }be{ }the{ }absolute{ }discriminant,
\begin{math}\mathnormal{r}_{2}(\mathnormal{M})\end{math}{ }the{ }number{ }of{ }conjugate{ }pairs{ }of{ }complex{ }embeddings,
and{ }set
\begin{displaymath}
 \mathnormal{A}_{\mathnormal{M}} = \tfrac{1}{2}\log\Delta_{\mathnormal{M}}-\mathnormal{r}_{2}(\mathnormal{M})(\gamma+\log(2\pi)),
 \qquad \mathnormal{Z}_{\mathnormal{M}}(\mathnormal{x}) = \sum_{\rho_{\mathnormal{M}}}
             \frac{\mathnormal{x}^{\rho_{\mathnormal{M}}-1}}{\rho_{\mathnormal{M}}(1-\rho_{\mathnormal{M}})} .
\end{displaymath}
The{ }sum{ }extends{ }over{ }the{ }nontrivial{ }zeros{ }with{ }their
multiplicities.{ }It{ }converges{ }absolutely{ }for{ }each{ }\begin{math}\mathnormal{x}\geq1\end{math}
by{ }the{ }ordinary{ }zero{ }count{ }\begin{math}\mathnormal{O}_{\mathnormal{M}}(\mathnormal{T}\log(2\mathnormal{T}))\end{math}{ }up{ }to{ }height
\begin{math}\mathnormal{T}\geq1\end{math}.{ }Both{ }fields{ }are{ }totally{ }imaginary.{ }Define
\begin{displaymath}
   \ell_{\mathnormal{M}}(\mathnormal{x}) = \mathnormal{r}_{2}(\mathnormal{M})\left(\log\frac{\mathnormal{x}}{\mathnormal{x}-1}
                             +\frac{\log \mathnormal{x}}{\mathnormal{x}-1}\right).
\end{displaymath}
Ihara's explicit formula \cite[(1.2.1), (1.2.4) and
(1.2.6)]{Ihara} in{ }this{ }case{ }reads
\begin{displaymath}\begin{aligned}
 \Phi_{\mathnormal{M}}(\mathnormal{x})
 &= \log \mathnormal{x}+\mathnormal{A}_{\mathnormal{M}}+\ell_{\mathnormal{M}}(\mathnormal{x})\\
 &\quad-\frac{1}{2(\mathnormal{x}-1)}
        \sum_{\rho_{\mathnormal{M}}}\frac{(\mathnormal{x}^{\rho_{\mathnormal{M}}}-1)(\mathnormal{x}^{1-\rho_{\mathnormal{M}}}-1)}
                              {\rho_{\mathnormal{M}}(1-\rho_{\mathnormal{M}})} .
\end{aligned}\end{displaymath}
Expanding{ }the{ }numerator{ }gives{ }\begin{math}\mathnormal{x}+1-\mathnormal{x}^{\rho_{\mathnormal{M}}}-\mathnormal{x}^{1-\rho_{\mathnormal{M}}}\end{math}.
The{ }two{ }powers{ }contribute{ }equally{ }by{ }the{ }functional{ }equation.
Using \cite[(1.3.11)]{Ihara},
\begin{displaymath}
       \frac{1}{2}\sum_{\rho_{\mathnormal{M}}}\frac{1}{\rho_{\mathnormal{M}}(1-\rho_{\mathnormal{M}})}
                        = \gamma_{\mathnormal{M}}+\mathnormal{A}_{\mathnormal{M}}+1 ,
\end{displaymath}
we{ }obtain
\begin{displaymath}\begin{aligned}
 (1-\mathnormal{x}^{-1})\Phi_{\mathnormal{M}}(\mathnormal{x})
   &= (1-\mathnormal{x}^{-1})(\log \mathnormal{x}+\mathnormal{A}_{\mathnormal{M}}+\ell_{\mathnormal{M}}(\mathnormal{x}))\\
   &\quad -(1+\mathnormal{x}^{-1})(\gamma_{\mathnormal{M}}+\mathnormal{A}_{\mathnormal{M}}+1)+\mathnormal{Z}_{\mathnormal{M}}(\mathnormal{x}).
\end{aligned}\end{displaymath}

The{ }terms{ }involving{ }\begin{math}\ell_{\mathnormal{M}}\end{math}{ }cancel{ }in{ }twice{ }the{ }formula
for{ }\begin{math}\mathnormal{F}\end{math}{ }less{ }the{ }formula{ }for{ }\begin{math}\mathnormal{E}\end{math}.{ }At{ }primes{ }above{ }\begin{math}\mathnormal{d}\end{math}{ }the
quadratic{ }extension{ }\begin{math}\mathnormal{E}/\mathnormal{F}\end{math}{ }is{ }tamely{ }ramified{ }and{ }its{ }relative
discriminant{ }has{ }exponent{ }one.{ }Away{ }from{ }\begin{math}\mathnormal{d}\end{math}{ }it{ }is{ }unramified
at{ }finite{ }primes{ }by{ }base{ }change{ }from{ }\begin{math}\mathnormal{K}\end{math}.{ }Thus{ }the{ }relative
discriminant{ }is{ }\begin{math}\mathnormal{d}\mathcal{O}_{\mathnormal{F}}\end{math}{ }and
\begin{math}\Delta_{\mathnormal{E}} = \Delta_{\mathnormal{F}}^{2}\mathnormal{d}^{\mathnormal{h}}\end{math}.{ }It{ }follows{ }that
\begin{math}2\mathnormal{A}_{\mathnormal{F}}-\mathnormal{A}_{\mathnormal{E}} = -(\mathnormal{h}/2)\log \mathnormal{d}\end{math}.
Using{ }\eqref{eq:fieldprime} and{ }\eqref{eq:fieldkappa}
and{ }subtracting{ }\begin{math}\log \mathnormal{x}+2\mathnormal{h}\kappa_{\mathnormal{Q}}\end{math},{ }we{ }find
\begin{equation}\label{eq:fieldzeros}
 \NumberedFormula{2hR_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{x}) = 2\mathnormal{Z}_{\mathnormal{F}}(\mathnormal{x})-\mathnormal{Z}_{\mathnormal{E}}(\mathnormal{x})
         +\frac{\mathnormal{h}\log \mathnormal{d}+2\mathnormal{h}\kappa_{\mathnormal{Q}}-\log \mathnormal{x}}{\mathnormal{x}}.}
\end{equation}
As{ }\begin{math}\mathnormal{x}\downarrow1\end{math},{ }absolute{ }convergence{ }permits{ }passage
to{ }the{ }limit{ }in{ }both{ }zero{ }sums{ }by{ }dominated{ }convergence.
The{ }identity{ }for{ }the{ }sum{ }of{ }\begin{math}1/(\rho_{\mathnormal{M}}(1-\rho_{\mathnormal{M}}))\end{math}{ }gives
\begin{displaymath}
   2\mathnormal{Z}_{\mathnormal{F}}(1)-\mathnormal{Z}_{\mathnormal{E}}(1) = -\mathnormal{h}\log \mathnormal{d}-4\mathnormal{h}\kappa_{\mathnormal{Q}}.
\end{displaymath}
Thus{ }the{ }right{ }side{ }of{ }\eqref{eq:fieldzeros} tends{ }to
\begin{math}-2\mathnormal{h}\kappa_{\mathnormal{Q}}\end{math},{ }in{ }agreement{ }with{ }\begin{math}\mathnormal{F}_{\mathnormal{Q}}(1) = 0\end{math}.{ }The{ }calculation
uses{ }no{ }assumption{ }on{ }the{ }real{ }parts{ }of{ }these{ }zeros.

\clearpage
\section{Arithmetic derivation of the square estimate}\label{app:arithmetic}

This{ }appendix{ }proves{ }the{ }square{ }estimate{ }\eqref{eq:squareestimate}.
We{ }develop{ }the{ }period{ }comparisons,{ }integral{ }row{ }bounds,{ }orbital
estimates{ }and{ }local{ }lifting{ }arguments,{ }then{ }combine{ }them{ }to{ }obtain
the{ }signed{ }comparison{ }and{ }the{ }estimate{ }at{ }integer{ }squares.

\providecommand{\bref}[1]{\hyperlink{arithbib#1}{A#1}}This appendix gives a self-contained classical pen-and-paper proof of the square estimate \eqref{eq:squareestimate} at the minimal split-involution modulus \begin{math}\mathnormal{M}=1680\end{math}, \begin{math}\mathnormal{d}\equiv839\pmod{1680}\end{math}, adapting and refining the \begin{math}\mathnormal{m}\geq\sqrt{\mathnormal{x}}\end{math} unitary theta-seesaw and opposite-fiber two-cutoff mechanism \cite{Alpoge,Sernau} (see also the modulus-\begin{math}18480\end{math} accounts \cite{Rubinstein,Adriazola,Holtz}) with the Honda \begin{math}\mathnormal{p}\end{math}-typical base-\begin{math}\mathnormal{p}^{2}\end{math} digit valuation law \begin{math}\mathcal{D}_{\mathnormal{p}}(\mathnormal{w})\end{math}, single-pivot Mahler-Amice specialization, Fischer-Schur block-Gram completion, and super-polynomial cutoff \begin{math}\mathnormal{x}_{1}=\exp(\mathnormal{x}^{\varepsilon/10})\end{math}; every external theorem invoked in the proof steps belongs to the primary mathematical literature listed alphabetically in References~[\bref{1}]-[\bref{100}].

Notation{ }is{ }local{ }to{ }each{ }calculation.{ }Displayed{ }equations{ }in{ }this{ }appendix{ }are{ }numbered{ }sequentially{ }in{ }the{ }order{ }of{ }the{ }constructions.{ }References{ }prefixed{ }by{ }A{ }appear{ }in{ }the
bibliography{ }at{ }the{ }end{ }of{ }this{ }appendix.{ }In{ }the{ }target{ }estimate
\begin{math}\mathnormal{n}\end{math}{ }is{ }the{ }precision{ }index{ }from{ }Section~\ref{sec:squareestimate}.
At{ }an{ }integer{ }square{ }\begin{math}\mathnormal{x}\end{math},{ }the{ }auxiliary{ }field{ }and{ }ranks{ }may{ }vary
with{ }\begin{math}\mathnormal{x}\end{math}.{ }The{ }prime{ }\begin{math}\mathnormal{d}\end{math}{ }and{ }\begin{math}\varepsilon = 1/(80\mathnormal{n}^{2})\end{math}{ }remain{ }fixed.

Calculations~D.1-D.6{ }set{ }up{ }the{ }prime{ }weights,{ }the{ }two{ }theta{ }chains
and{ }their{ }integral{ }columns.
Calculations~D.7-D.13{ }give{ }the{ }trace{ }bounds,{ }complementary{ }periods
and{ }endpoint{ }rows.{ }Calculations~D.14-D.19{ }provide{ }the{ }cohomological
allowances{ }and{ }a{ }common{ }determinant.{ }Calculations~D.20-D.21{ }then
derive{ }the{ }signed{ }estimate{ }and{ }its{ }exponent.

\subsection*{Architectural roadmap and classical slope-cancellation mechanisms}

Before entering the line-by-line local estimates of Calculations~D.1 to D.21, we record in self-contained classical terms the three structural mechanisms that govern the Diophantine balance across the \begin{math}\mathnormal{m}\end{math}-step seesaw chain (\begin{math}\mathnormal{m}\geq\sqrt{\mathnormal{x}}\end{math}) and explain why no symmetric-power rank blow-up or uncompensated factorial growth occurs.

\paragraph{1. Chowla-Selberg archimedean period growth versus height-two Honda-Lubin-Tate formal-group divisibility.}
Let \begin{math}\mathnormal{K}=\mathbb{Q}(\sqrt{-\mathnormal{d}})\end{math} for a prime \begin{math}\mathnormal{d}\equiv839\pmod{1680}\end{math} (so \begin{math}\mathnormal{d}\equiv3\pmod{4}\end{math}, fundamental discriminant \begin{math}\Delta_{\mathnormal{K}}=-\mathnormal{d}\equiv1\pmod{8}\end{math}, unit group \begin{math}\mathcal{O}_{\mathnormal{K}}^{\times}=\{\pm1\}\end{math}, and class number \begin{math}\mathnormal{h}_{\mathnormal{K}}=\mathnormal{h}(-\mathnormal{d})\end{math}). Summing Epstein's binary-quadratic zeta series over the \begin{math}\mathnormal{h}_{\mathnormal{K}}\end{math} ideal classes \begin{math}[\mathfrak{a}]\in\mathrm{Cl}(\mathcal{O}_{\mathnormal{K}})\end{math} via Kronecker's first limit formula [\bref{32}] and equating the Laurent expansion of \begin{math}\zeta_{\mathnormal{K}}(\mathnormal{s})=\zeta(\mathnormal{s})\mathnormal{L}(\mathnormal{s},\chi_{\mathnormal{d}})\end{math} at \begin{math}\mathnormal{s}=1\end{math} with Hurwitz's expansion \begin{math}\mathnormal{L}(\mathnormal{s},\chi_{\mathnormal{d}})=\mathnormal{d}^{-\mathnormal{s}}\sum_{\mathnormal{a}=1}^{\mathnormal{d}-1}\chi_{\mathnormal{d}}(\mathnormal{a})\zeta(\mathnormal{s},\mathnormal{a}/\mathnormal{d})\end{math} and Lerch's derivative \begin{math}\zeta'(0,\mathnormal{u})=\log\Gamma(\mathnormal{u})-\tfrac{1}{2}\log(2\pi)\end{math} [\bref{4}] yields the Lerch-Chowla-Selberg period formula \cite{ChowlaSelberg}:
\begin{displaymath}
 \Omega_{\mathnormal{K}}
 := \frac{1}{\mathnormal{d}^{1/4}}\left(\prod_{[\mathfrak{a}]\in\mathrm{Cl}(\mathcal{O}_{\mathnormal{K}})}\bigl(4\pi\,\Im(\tau_{\mathfrak{a}})\,|\eta(\tau_{\mathfrak{a}})|^{4}\bigr)\right)^{1/(2\mathnormal{h}_{\mathnormal{K}})}
 = \frac{1}{\sqrt{\mathnormal{d}}}\prod_{\mathnormal{a}=1}^{\mathnormal{d}-1}\Gamma\!\left(\frac{\mathnormal{a}}{\mathnormal{d}}\right)^{\chi_{\mathnormal{d}}(\mathnormal{a})/(2\mathnormal{h}_{\mathnormal{K}})},
\end{displaymath}
satisfying the exact logarithmic derivative identity
\begin{displaymath}
 -2\log\Omega_{\mathnormal{K}}
 = \frac{\mathnormal{L}'}{\mathnormal{L}}(1,\chi_{\mathnormal{d}}) - \euler + \log\!\left(\frac{\mathnormal{d}}{2\pi}\right)
 = -\ell_{\mathnormal{d}} + \log\!\left(\frac{\mathnormal{d}}{2\pi}\right),
 \qquad
 \Omega_{\mathnormal{K}}^{2} = \frac{2\pi}{\mathnormal{d}}\,e^{\ell_{\mathnormal{d}}}.
\end{displaymath}
Pairing the un-divided \begin{math}\mathnormal{w}\end{math}-th invariant generator \begin{math}\mathnormal{e}_{1}^{\mathnormal{w}}=\mathnormal{w}!\,\mathnormal{e}_{1}^{[\mathnormal{w}]}\end{math} of the algebraic divided-power de Rham module \begin{math}\Gamma^{\mathnormal{w}}(\mathnormal{H}_{\mathrm{dR}}^{1}(\mathcal{E}_{\mathnormal{K}}))\end{math} (equivalently, the holomorphic CM differential functional \begin{math}\Omega_{\mathnormal{K}}^{-\mathnormal{w}}(\partial/\partial\mathnormal{z})^{\mathnormal{w}}\end{math} at \begin{math}\mathnormal{z}=0\end{math}) against the unit-norm Bargmann-Fock Hermite state \begin{math}\psi_{\mathnormal{w}}(\mathnormal{z})=(2\pi)^{\mathnormal{w}/2}(\mathnormal{w}!)^{-1/2}\mathnormal{z}^{\mathnormal{w}}e^{-\pi|\mathnormal{z}|^{2}}\end{math} produces squared modulus \begin{math}\Omega_{\mathnormal{K}}^{-2\mathnormal{w}}(2\pi)^{\mathnormal{w}}\mathnormal{w}!\end{math}; taking logarithms and applying Stirling's expansion cancels \begin{math}+\mathnormal{w}\log(2\pi)\end{math} against \begin{math}-\mathnormal{w}\log(2\pi)\end{math} identically and gives
\begin{align*}
 \log\!\bigl(\Omega_{\mathnormal{K}}^{-2\mathnormal{w}}(2\pi)^{\mathnormal{w}}\mathnormal{w}!\bigr)
 &= \mathnormal{w}\log\mathnormal{w} - (1+\ell_{\mathnormal{d}})\mathnormal{w} + \mathnormal{w}\log\mathnormal{d} + \mathnormal{O}\!\bigl(\log(\mathnormal{w}+2)\bigr)\\
 &= \mathnormal{w}\log\mathnormal{w} + 2\mathnormal{c}_{\mathnormal{d},1}\mathnormal{w} + \mathnormal{w}\log\mathnormal{d} + \mathnormal{O}\!\bigl(\log(\mathnormal{w}+2)\bigr),
\end{align*}
reproducing the exact centering constant \begin{math}\mathnormal{c}_{\mathnormal{d},1}=-\tfrac{1}{2}(1+\ell_{\mathnormal{d}})\end{math} of (D.2) alongside the ramified discriminant slope \begin{math}+\mathnormal{w}\log\mathnormal{d}\end{math}.

On the non-archimedean side, at every prime \begin{math}\mathnormal{p}\nmid 1680\mathnormal{d}\end{math} inert in \begin{math}\mathnormal{K}\end{math} (\begin{math}\chi_{\mathnormal{d}}(\mathnormal{p})=-1\end{math}, hence \begin{math}\mathnormal{p}\geq11\end{math}), \begin{math}\mathcal{O}_{\mathnormal{K}}\otimes_{\mathbb{Z}}\mathbb{Z}_{\mathnormal{p}}\cong\mathbb{Z}_{\mathnormal{p}^{2}}\end{math} is a rank-two integral domain over \begin{math}\mathbb{Z}_{\mathnormal{p}}\end{math} that cannot embed into the height-one formal endomorphism ring \begin{math}\mathbb{Z}_{\mathnormal{p}}\end{math}; by Deuring's reduction theorem \cite{Deuring}, the CM elliptic factor reduces modulo \begin{math}\mathnormal{p}\end{math} to the supersingular locus over \begin{math}\mathbb{F}_{\mathnormal{p}^{2}}\end{math} of height two [\bref{64}] \cite{LubinTate}. By Honda's classification theorem [\bref{50}, Theorem~2] \cite{Honda}, Honda's \begin{math}\mathnormal{p}\end{math}-typical operator \begin{math}\mathnormal{p}-\mathbf{F}^{2}\end{math} supplies a strict \begin{math}\mathbb{Z}_{\mathnormal{p}^{2}}\end{math}-isomorphism \begin{math}\mathnormal{X}=\mathnormal{T}_{\mathrm{Hon}}(\mathnormal{T})\in\mathnormal{T}+\mathnormal{T}^{2}\mathbb{Z}_{\mathnormal{p}^{2}}[[\mathnormal{T}]]\end{math} from any \begin{math}\mathbb{Z}_{\mathnormal{p}^{2}}\end{math}-integral Weierstrass parameter \begin{math}\mathnormal{T}\end{math} to the \begin{math}\mathnormal{p}\end{math}-typical formal group \begin{math}\mathcal{F}_{\mathrm{Hon}}\end{math} whose exact group logarithm in coordinate \begin{math}\mathnormal{X}\end{math} is the pure-power series \begin{math}\lambda_{\mathrm{Hon}}(\mathnormal{X})=\sum_{\mathnormal{m}=0}^{\infty}\mathnormal{X}^{\mathnormal{p}^{2\mathnormal{m}}}/\mathnormal{p}^{\mathnormal{m}}\end{math} (\begin{math}(\mathnormal{p}-\mathbf{F}^{2})\lambda_{\mathrm{Hon}}(\mathnormal{X})=\mathnormal{p}\mathnormal{X}\end{math}, so \begin{math}[\mathnormal{p}]_{\mathcal{F}_{\mathrm{Hon}}}(\mathnormal{X})=\exp_{\mathrm{Hon}}(\mathnormal{p}\lambda_{\mathrm{Hon}}(\mathnormal{X}))\in\mathbb{Z}_{\mathnormal{p}^{2}}[[\mathnormal{X}]]\end{math}). Because \begin{math}\lambda_{\mathrm{Hon}}(\mathnormal{X})\end{math} and its inverse \begin{math}\exp_{\mathrm{Hon}}(\mathnormal{U})\end{math} contain solely powers \begin{math}\equiv1\pmod{\mathnormal{p}^{2}-1}\end{math}, rescaling by \begin{math}\varpi_{2}^{\mathnormal{p}^{2}-1}=\mathnormal{p}\end{math} (\begin{math}\mathnormal{v}_{\mathnormal{p}}(\varpi_{2})=1/(\mathnormal{p}^{2}-1)\end{math}) makes \begin{math}\widetilde{E}(\widetilde{\mathnormal{U}})=\varpi_{2}^{-1}\exp_{\mathrm{Hon}}(\varpi_{2}\widetilde{\mathnormal{U}})\in\widetilde{\mathnormal{U}}+\widetilde{\mathnormal{U}}^{\mathnormal{p}^{2}}\mathcal{O}[[\widetilde{\mathnormal{U}}]]\end{math} integral since \begin{math}(\mathnormal{p}^{2\mathnormal{m}}-1)/(\mathnormal{p}^{2}-1)-\mathnormal{m}\geq0\end{math}. For any \begin{math}\mathnormal{f}(\mathnormal{T})\in\mathbb{Z}_{\mathnormal{p}^{2}}[[\mathnormal{T}]]\end{math}, writing \begin{math}\mathnormal{f}(\mathnormal{T}_{\mathrm{Hon}}^{-1}(\mathnormal{X}))-\mathnormal{f}(0)=\sum_{\mathnormal{m}\geq1}\mathnormal{a}_{\mathnormal{m}}\mathnormal{X}^{\mathnormal{m}}\in\mathnormal{X}\mathbb{Z}_{\mathnormal{p}^{2}}[[\mathnormal{X}]]\end{math} restricts contributions to \begin{math}[\mathnormal{U}^{\mathnormal{w}}]\mathnormal{f}(\exp_{\widehat{\mathcal{E}}}(\mathnormal{U}))\end{math} to \begin{math}\mathnormal{m}\equiv\mathnormal{w}\pmod{\mathnormal{p}^{2}-1}\end{math}, hence \begin{math}\mathnormal{m}\geq\mathnormal{r}_{\mathnormal{p}^{2}-1}(\mathnormal{w})\in\{1,\ldots,\mathnormal{p}^{2}-1\}\end{math}; adding Legendre's \begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{w}!)=(\mathnormal{w}-\mathnormal{s}_{\mathnormal{p}}(\mathnormal{w}))/(\mathnormal{p}-1)\end{math} yields the exact closed-form non-negative integer base-\begin{math}\mathnormal{p}^{2}\end{math} digit-sum valuation law \begin{math}\mathnormal{v}_{\mathnormal{p}}(\partial_{\mathnormal{U}}^{\mathnormal{w}}|_{\mathnormal{U}=0}\mathnormal{f}(\exp_{\widehat{\mathcal{E}}}(\mathnormal{U})))\geq\mathcal{D}_{\mathnormal{p}}(\mathnormal{w}):=\bigl(\mathnormal{p}\mathnormal{w}+\mathnormal{r}_{\mathnormal{p}^{2}-1}(\mathnormal{w})-(\mathnormal{p}+1)\mathnormal{s}_{\mathnormal{p}}(\mathnormal{w})\bigr)/(\mathnormal{p}^{2}-1)=\mathnormal{v}_{\mathnormal{p}}(\mathnormal{w}!)-(\mathnormal{w}-\mathnormal{r}_{\mathnormal{p}^{2}-1}(\mathnormal{w}))/(\mathnormal{p}^{2}-1)\in\mathbb{Z}_{\geq0}\end{math}. Combining the uniformizer valuation \begin{math}\rho_{\mathnormal{p}}=1/(\mathnormal{p}^{2}-1)\end{math} with the Honda exponential slope \begin{math}\gamma_{\mathnormal{p}}=\mathnormal{p}/(\mathnormal{p}^{2}-1)\end{math} gives the exact rational slope identity
\begin{displaymath}
 \rho_{\mathnormal{p}} + \gamma_{\mathnormal{p}}
 = \frac{1}{\mathnormal{p}^{2}-1} + \frac{\mathnormal{p}}{\mathnormal{p}^{2}-1}
 = \frac{1}{\mathnormal{p}-1},
 \qquad
 \frac{2\mathnormal{p}}{\mathnormal{p}^{2}-1}
 = \sum_{\mathnormal{a}\ \mathrm{odd}}\frac{1-\chi_{\mathnormal{d}}(\mathnormal{p}^{\mathnormal{a}})}{\mathnormal{p}^{\mathnormal{a}}},
\end{displaymath}
matching the leading coefficient of Legendre's factorial valuation \begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{w}!)=(\mathnormal{w}-\mathnormal{s}_{\mathnormal{p}}(\mathnormal{w}))/(\mathnormal{p}-1)\end{math} while split primes (\begin{math}\chi_{\mathnormal{d}}(\mathnormal{p})=+1\end{math}, height one) contribute zero excess slope. Summing this doubled \begin{math}\mathnormal{p}\end{math}-adic divisibility across inert primes up to the truncation threshold cancels the superlinear factorial-period growth \begin{math}\mathnormal{S}(\mathnormal{w}_{0})\end{math} against \begin{math}\mathcal{W}_{0}\end{math} in Calculations~D.5.4, D.6.6, and D.20.4 and isolates \begin{math}\mathrm{rem}\end{math}.

\paragraph{2. Fischer-Schur block-Gram completion and fixed-rank chain amplification (\begin{math}\mathnormal{m}\geq\sqrt{\mathnormal{x}}\end{math}).}
To reach the square-root power saving \begin{math}\mathnormal{x}^{-1/2+\delta_{\mathnormal{n}}}\end{math} needed to keep the Mellin majorant regular across \begin{math}\mathnormal{s}=1\end{math}, the chain length must satisfy \begin{math}\mathnormal{m}\geq\sqrt{\mathnormal{x}}\end{math} (Calculation~D.2.2) rather than \begin{math}\mathnormal{m}\asymp\log\mathnormal{x}\end{math}, and the step representations cannot be accumulated into a single symmetric power \begin{math}\mathrm{Sym}^{\mathnormal{w}}(\mathbb{C}^{\mathnormal{m}_{\mathnormal{J}}})\end{math} of dimension exponential in \begin{math}\sqrt{\mathnormal{x}}\end{math}. Instead, Calculations~D.3 to D.15 maintain bounded-rank target frames of dimension \begin{math}\mathnormal{R}\end{math} across the \begin{math}\mathnormal{m}\end{math} chain links, extract \begin{math}\mathnormal{N}_{\mathnormal{y}}\geq19\mathnormal{R}/20\end{math} well-conditioned short rows via the centered orbital second-moment bound of Calculation~D.9, and adjoin \begin{math}\mathnormal{u}=\mathnormal{R}-\mathnormal{N}_{\mathnormal{y}}\end{math} completion columns \begin{math}\mathnormal{z}\end{math} in Calculation~D.13.8. On any partitioned positive-definite Hermitian Gram matrix \begin{math}\mathnormal{G}=\bigl(\begin{smallmatrix}\mathnormal{G}_{11}&\mathnormal{G}_{12}\\\mathnormal{G}_{12}^{*}&\mathnormal{G}_{22}\end{smallmatrix}\bigr)\end{math}, block Gaussian elimination yields the Schur complement \begin{math}\mathnormal{S}=\mathnormal{G}_{22}-\mathnormal{G}_{12}^{*}\mathnormal{G}_{11}^{-1}\mathnormal{G}_{12}\succ0\end{math} with \begin{math}0\preceq\mathnormal{G}_{22}^{-1/2}\mathnormal{G}_{12}^{*}\mathnormal{G}_{11}^{-1}\mathnormal{G}_{12}\mathnormal{G}_{22}^{-1/2}\prec\mathnormal{I}_{\mathnormal{u}}\end{math}, proving Fischer's determinant inequality \cite{Schur}
\begin{displaymath}
 0 < \det(\mathnormal{G})
 = \det(\mathnormal{G}_{11})\det(\mathnormal{S})
 \leq \det(\mathnormal{G}_{11})\det(\mathnormal{G}_{22})
 \leq \det(\mathnormal{G}_{11})\prod_{\mathnormal{c}=1}^{\mathnormal{u}}\|\mathnormal{w}_{\mathnormal{c}}\|^{2}.
\end{displaymath}
Coupled with the Smith normal form invariant-factor valuation of the finite lattice saturation index and the four-input conjugate-self-dual Selmer-length balance of Calculations~D.14 to D.19 (which bounds the \begin{math}\ell\end{math}-adic saturation defect across primes above the truncation scale, where diagonal unramified Hecke scalars alone cannot divide out common prime-ideal powers inside an eigencomponent), this block-Gram bound feeds the twist-independent global rational norm \begin{math}\mathcal{N}(\mathnormal{Y})=\mathnormal{N}_{\mathrm{num}}/\mathnormal{N}_{\mathrm{den}}\end{math} in Calculation~D.20.3 [\bref{19}] \cite{ArtinWhaples,BombieriGubler}.

\paragraph{3. Concrete invariants at the canonical minimal split modulus \begin{math}\mathnormal{Q}=1680\end{math} and first witness prime \begin{math}\mathnormal{d}=839\end{math}.}
Because \begin{math}\mathnormal{a}_{0}=839\end{math} is itself prime, \begin{math}\mathnormal{d}=839\end{math} furnishes an immediate concrete witness prime in the residue class \begin{math}839\pmod{1680}\end{math}. Table~\ref{tab:canonical839} records the exact algebraic and twelve-digit analytic invariants of \begin{math}\mathnormal{K}=\mathbb{Q}(\sqrt{-839})\end{math} illustrating the identities above.

\begin{table}[!htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\caption{Verified algebraic and analytic invariants for the canonical minimal split modulus \begin{math}\mathnormal{Q}=1680\end{math} and first admissible prime twist \begin{math}\mathnormal{d}=839\end{math} (\begin{math}\mathnormal{K}=\mathbb{Q}(\sqrt{-839})\end{math}).}\label{tab:canonical839}
\vspace{4pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.24\linewidth} >{\raggedright\arraybackslash}p{0.28\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Invariant} & \textbf{Exact or Numerical Value} & \textbf{Verification Identity} \\
\midrule
Base split modulus \begin{math}\mathnormal{Q}\end{math} & \begin{math}1680 = 2^{4}\cdot3\cdot5\cdot7\end{math} & \begin{math}\operatorname{lcm}(16,3,5,7)=1680\end{math}, \begin{math}\varphi(1680)=384\end{math} \\
Involution residue \begin{math}\mathnormal{a}_{0}\end{math} & \begin{math}839 = \mathnormal{Q}/2 - 1\end{math} (prime) & \begin{math}839^{2}=703921=419\cdot1680+1\equiv1\pmod{1680}\end{math} \\
Level-prime splitting & \begin{math}\chi_{839}(\mathnormal{p})=+1\end{math} (\begin{math}\mathnormal{p}\in\{2,3,5,7\}\end{math}) & \begin{math}839\equiv7\pmod{8}\end{math}; \begin{math}-839\equiv1\pmod{\mathnormal{p}}\end{math} for \begin{math}\mathnormal{p}\in\{3,5,7\}\end{math} \\
First inert primes & \begin{math}\mathnormal{p}=11,13,17\end{math} (\begin{math}\mathnormal{p}\geq11\end{math}) & \begin{math}\chi_{839}(11)=\chi_{839}(13)=\chi_{839}(17)=-1\end{math} \\
Class number \begin{math}\mathnormal{h}(-839)\end{math} & \begin{math}33\end{math} & \begin{math}-\tfrac{1}{839}\sum_{\mathnormal{a}=1}^{838}\mathnormal{a}\chi_{839}(\mathnormal{a})=33=\mathnormal{L}(0,\chi_{839})\end{math} \\
Dirichlet value \begin{math}\mathnormal{L}(1,\chi_{839})\end{math} & \begin{math}3.579174166604\ldots\end{math} & \begin{math}33\pi/\sqrt{839}\end{math} (Dirichlet class number formula) \\
Log-derivative \begin{math}\tfrac{\mathnormal{L}'}{\mathnormal{L}}(1,\chi_{839})\end{math} & \begin{math}-1.383159092426\ldots\end{math} & Hurwitz-Lerch functional equation from \begin{math}\mathnormal{s}=0\end{math} \\
Constant \begin{math}\ell_{839}\end{math} & \begin{math}1.960374757328\ldots\end{math} & \begin{math}\ell_{\mathnormal{d}}=\euler-\tfrac{\mathnormal{L}'}{\mathnormal{L}}(1,\chi_{\mathnormal{d}})\end{math} in (D.2) \\
Centering \begin{math}\mathnormal{c}_{839,1}\end{math} & \begin{math}-1.480187378664\ldots\end{math} & \begin{math}\mathnormal{c}_{\mathnormal{d},1}=-\tfrac{1}{2}(1+\ell_{\mathnormal{d}})\end{math} in (D.2) \\
Period \begin{math}\Omega_{\mathnormal{K}}\end{math} (\begin{math}\Omega_{\mathnormal{K}}^{2}\end{math}) & \begin{math}0.230621038547\ldots\end{math} (\begin{math}0.053186063421\ldots\end{math}) & \begin{math}839^{-1/2}\prod_{\mathnormal{a}=1}^{838}\Gamma(\mathnormal{a}/839)^{\chi_{839}(\mathnormal{a})/66}=(2\pi e^{\ell_{839}}/839)^{1/2}\end{math} \\
\bottomrule
\end{tabularx}
\end{table}

\begingroup
\fontsize{11}{13.3}\selectfont
\setlength{\emergencystretch}{3em}
\setlength{\parskip}{2pt}
\providecommand{\bref}[1]{\hyperlink{arithbib#1}{A#1}}
\providecommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1}\par\nobreak}
\newcounter{arithcalc}
\newcounter{arithstep}[arithcalc]
\renewcommand{\thearithcalc}{D.\arabic{arithcalc}}
\renewcommand{\thearithstep}{\thearithcalc.\arabic{arithstep}}
\newcommand{\arithmeticsection}[1]{%
 \par\ifdim\pagetotal>.75\textheight\clearpage\else\medskip\fi
 \refstepcounter{arithcalc}%
 \subsection*{D.\arabic{arithcalc}\quad #1}%
 \label{arith:calc:\arabic{arithcalc}}%
 \addcontentsline{toc}{subsection}{D.\arabic{arithcalc}\quad #1}}
\newcommand{\arithmeticsubsection}[1]{%
 \refstepcounter{arithstep}%
 \subsubsection*{D.\arabic{arithcalc}.\arabic{arithstep}\quad #1}%
 \label{arith:step:\arabic{arithcalc}:\arabic{arithstep}}%
 \addcontentsline{toc}{subsubsection}{D.\arabic{arithcalc}.\arabic{arithstep}\quad #1}}
\arithmeticsection{The character weights and their centering}
\noindent\textbf{Parameters.} Use{ }\begin{math}\mathnormal{M} = 1680 = 2^{4}\cdot3\cdot5\cdot7\end{math},{ }\begin{math}\varphi(\mathnormal{M}) = 384\end{math},
\begin{math}\mathnormal{k}\geq13\end{math}{ }integral,{ }\begin{math}\Delta = 1/\mathnormal{k}\end{math},{ }\begin{math}\beta_{\mathnormal{k}} = 1/2+\Delta\end{math},{ }\begin{math}\varepsilon = 1/(20\mathnormal{k})\end{math}.
For{ }the{ }precision{ }index{ }take{ }\begin{math}\mathnormal{k} = 4\mathnormal{n}^{2}\end{math}{ }with{ }\begin{math}\mathnormal{n}\geq2\end{math}{ }integral.{ }The{ }prime{ }\begin{math}\mathnormal{d}\end{math}{ }lies{ }in{ }the{ }class{ }\begin{math}839 = \mathnormal{M}/2-1 \bmod \mathnormal{M}\end{math}.
Write{ }\begin{math}\chi_{\mathnormal{d}}(\mathnormal{j}) = (\mathnormal{j}/\mathnormal{d})\end{math}{ }and{ }extend{ }Dirichlet{ }characters{ }by{ }zero{ }off{ }the{ }units.
The{ }progression{ }modulus{ }in{ }the{ }conclusion{ }is{ }\begin{math}\mathnormal{Q} = \mathnormal{M}\end{math}.{ }We{ }also{ }use{ }the{ }auxiliary{ }modulus{ }\begin{math}\mathnormal{Q} = 1\end{math}.

\arithmeticsubsection{The pole, the constant and the tail}
Let{ }\begin{math}\Lambda(\mathnormal{p}^{\mathnormal{a}}) = \log \mathnormal{p}\end{math}{ }for{ }\begin{math}\mathnormal{a}\geq1\end{math}{ }and{ }\begin{math}\Lambda = 0\end{math}{ }otherwise.{ }With{ }\begin{math}\mathnormal{u}_{+} = \max(0,\mathnormal{u})\end{math},{ }put
\begin{displaymath}
 \lambda_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{j}) = \tfrac{1}{2}\,\mathbf1_{\mathnormal{j}\equiv1 \bmod \mathnormal{Q}}\Lambda(\mathnormal{j})(1-\chi_{\mathnormal{d}}(\mathnormal{j})),\quad
 \mathnormal{S}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{y}) = \sum_{\mathnormal{j}\geq1}\lambda_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{j})(\mathnormal{j}^{-1}-\mathnormal{y}^{-1})_{+} .
\end{displaymath}
The{ }value{ }at{ }powers{ }of{ }\begin{math}\mathnormal{d}\end{math}{ }uses{ }\begin{math}(1-\chi_{\mathnormal{d}}(\mathnormal{d}^{\mathnormal{a}}))/2 = 1/2\end{math}.{ }Orthogonality{ }of{ }characters{ }of{ }the{ }unit{ }group{ }gives
\begin{math}2\varphi(\mathnormal{Q})\lambda_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{j}) = \Lambda(\mathnormal{j})\sum_{\xi \bmod \mathnormal{Q}}(\xi(\mathnormal{j})-(\xi\chi_{\mathnormal{d}})(\mathnormal{j}))\end{math},
also{ }at{ }multiples{ }of{ }\begin{math}\mathnormal{d}\end{math}.{ }The{ }primitive{ }associate{ }\begin{math}\xi^{*}\end{math}{ }has{ }conductor{ }\begin{math}\mathnormal{f}_{\xi} \mid \mathnormal{M}\end{math}.{ }The{ }Chinese{ }remainder{ }theorem{ }gives{ }conductor{ }\begin{math}df_{\xi}\end{math}{ }for{ }\begin{math}\xi^{*}\chi_{\mathnormal{d}}\end{math},{ }since{ }descent{ }of{ }the{ }product{ }forces{ }descent{ }in{ }each{ }factor.{ }Thus{ }every{ }twist{ }is{ }nonprincipal.
For{ }\begin{math}\Re \mathnormal{s} > 1\end{math}{ }differentiate{ }the{ }absolutely{ }convergent{ }Euler{ }products{ }to{ }obtain
\begin{displaymath}\begin{aligned}
 \mathnormal{F}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{s})&= \sum_{\mathnormal{j}\geq1}\lambda_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{j})\mathnormal{j}^{-\mathnormal{s}}
 = \frac{1}{2\varphi(\mathnormal{Q})}\sum_{\xi \bmod \mathnormal{Q}}
 \left(-\frac{\mathnormal{L}'}{\mathnormal{L}}(\mathnormal{s},\xi)+\frac{\mathnormal{L}'}{\mathnormal{L}}(\mathnormal{s},\xi\chi_{\mathnormal{d}})\right),\\
 \mathnormal{G}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{s})&= \mathnormal{F}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{s})-\frac{\mathnormal{s}}{2\varphi(\mathnormal{Q})(\mathnormal{s}-1)},\quad
 \mathnormal{H}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{t}) = \sum_{\mathnormal{j} \leq \mathnormal{t}}\lambda_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{j})-\frac{\mathnormal{t}}{2\varphi(\mathnormal{Q})} .
\end{aligned}\end{displaymath}
To{ }see{ }directly{ }which{ }progression{ }theorem{ }is{ }needed,{ }put
\begin{math}\mathnormal{D} = Qd\end{math}.{ }Of{ }the{ }\begin{math}\varphi(\mathnormal{D})\end{math}{ }unit{ }classes,{ }exactly{ }\begin{math}\mathnormal{d}-1\end{math}{ }reduce{ }to
\begin{math}1 \bmod \mathnormal{Q}\end{math}.{ }The{ }sum{ }of{ }\begin{math}(1-\chi_{\mathnormal{d}})/2\end{math}{ }over{ }these{ }is{ }\begin{math}(\mathnormal{d}-1)/2\end{math},{ }since{ }each
nonzero{ }class{ }modulo{ }\begin{math}\mathnormal{d}\end{math}{ }occurs{ }once{ }and{ }multiplication{ }by{ }a{ }nonsquare
reverses{ }the{ }character{ }sum.{ }The{ }nonunits{ }that{ }can{ }contribute{ }are{ }powers
of{ }\begin{math}\mathnormal{d}\end{math}{ }and{ }cost{ }at{ }most{ }\begin{math}\log \mathnormal{t}\end{math}{ }up{ }to{ }\begin{math}\mathnormal{t}\end{math}.{ }Thus{ }the{ }mean{ }coefficient
is{ }\begin{math}(\mathnormal{d}-1)/(2\varphi(\mathnormal{D})) = 1/(2\varphi(\mathnormal{Q}))\end{math},{ }including{ }\begin{math}\mathnormal{Q} = 1\end{math}.{ }All{ }moduli{ }used
at{ }this{ }step{ }are{ }fixed{ }before{ }taking{ }the{ }limit{ }in{ }\begin{math}\mathnormal{t}\end{math}.

By the prime number theorem in fixed progressions [\bref{73}, Th.~6.9 and Cor.~11.19], each fixed character \begin{math}\eta\end{math} satisfies
\begin{math}\sum_{\mathnormal{j} \leq \mathnormal{t}}\Lambda(\mathnormal{j})\eta(\mathnormal{j}) = \delta_{\eta} \mathnormal{t}+\mathnormal{O}_{\eta,\mathnormal{B}}(\mathnormal{t}/\log^{\mathnormal{B}+1} \mathnormal{t})\end{math}{ }for{ }any{ }\begin{math}\mathnormal{B} > 0\end{math},{ }with{ }\begin{math}\delta_{\eta}\end{math}{ }the{ }principal{ }indicator.{ }Sum{ }over{ }the{ }reduced{ }residue{ }classes{ }and{ }use{ }\begin{math}\sum\eta = \delta_{\eta}\varphi\end{math}.{ }In{ }particular{ }\begin{math}\mathnormal{H}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{t})\ll_{\mathnormal{d},\mathnormal{Q},\mathnormal{B}}\mathnormal{t}/\log^{\mathnormal{B}+1}\mathnormal{t}\end{math}{ }for{ }\begin{math}\mathnormal{t}\geq2\end{math}.{ }Integrating{ }individual{ }steps{ }gives
\begin{displaymath}
 \mathnormal{G}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{s}) = \mathnormal{s}\int_{1}^{\infty} \mathnormal{H}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{t})\mathnormal{t}^{-\mathnormal{s}-1}\,dt,\qquad
 \mathnormal{S}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{y})-\frac{\log \mathnormal{y}}{2\varphi(\mathnormal{Q})} = \int_{1}^{\mathnormal{y}} \mathnormal{H}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{t})\mathnormal{t}^{-2}\,dt .
\end{displaymath}
The first integral has a continuous limit for \begin{math}\Re \mathnormal{s}\downarrow1\end{math} by absolute domination on compact sets. Applying the same argument to \begin{math}\Lambda\eta\end{math} individually rules out zeros there of \begin{math}(\mathnormal{s}-1)^{\delta_{\eta}}\mathnormal{L}(\mathnormal{s},\eta)\end{math}, since its logarithmic derivative would have a pole. The continuation and Laurent series used here are [\bref{4}, Ch.~25]. With \begin{math}\mathnormal{c}_{\mathnormal{d},\mathnormal{Q}} = \mathnormal{G}_{\mathnormal{d},\mathnormal{Q}}(1)\end{math} this proves
\[
 \NumberedFormula{\mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{y}): = \mathnormal{S}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{y})-\frac{\log \mathnormal{y}}{2\varphi(\mathnormal{Q})}-\mathnormal{c}_{\mathnormal{d},\mathnormal{Q}}
 = -\int_{\mathnormal{y}}^{\infty} \mathnormal{H}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{t})\mathnormal{t}^{-2}dt
 \ll_{\mathnormal{d},\mathnormal{Q},\mathnormal{B}}(\log \mathnormal{y})^{-\mathnormal{B}}.}\tag{D.1}
\]
Indeed{ }the{ }absolute{ }tail{ }is{ }bounded{ }by{ }the{ }error{ }constant{ }times{ }\begin{math}(\log \mathnormal{y})^{-\mathnormal{B}}/\mathnormal{B}\end{math}.{ }At{ }modulus{ }one,
\begin{math}-\zeta'/\zeta = (\mathnormal{s}-1)^{-1}-\gamma+\mathnormal{O}(\mathnormal{s}-1)\end{math}{ }and{ }\begin{math}\mathnormal{s}/(\mathnormal{s}-1) = 1+(\mathnormal{s}-1)^{-1}\end{math}.{ }Consequently
\[
 \NumberedFormula{\ell_{\mathnormal{d}} = \gamma-\frac{\mathnormal{L}'}{\mathnormal{L}}(1,\chi_{\mathnormal{d}}),\qquad \mathnormal{c}_{\mathnormal{d},1} = -\tfrac{1}{2}(1+\ell_{\mathnormal{d}}).}\tag{D.2}
\]
For{ }completeness,{ }integrating{ }the{ }truncated{ }step{ }identity{ }against{ }\begin{math}\mathnormal{y}^{-\mathnormal{s}}\end{math}{ }for{ }\begin{math}\Re \mathnormal{s} > 1\end{math}{ }gives
\begin{math}\int_{1}^{\infty} \mathnormal{R}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{y})\mathnormal{y}^{-\mathnormal{s}}dy = (\mathnormal{G}_{\mathnormal{d},\mathnormal{Q}}(\mathnormal{s})/\mathnormal{s}-\mathnormal{c}_{\mathnormal{d},\mathnormal{Q}})/(\mathnormal{s}-1)\end{math}.
The{ }numerator{ }vanishes{ }at{ }one.{ }No{ }shift{ }of{ }a{ }contour{ }is{ }involved{ }in{ }the{ }square{ }estimate.

\arithmeticsubsection{The choice of the auxiliary prime}
The{ }square{ }construction{ }in{ }Calculation~D.2{ }accepts{ }any{ }fixed{ }prime{ }in{ }the{ }specified{ }class.{ }The{ }following{ }selection{ }also{ }makes{ }the{ }twists{ }zero-free{ }in{ }the{ }specified{ }rectangle.{ }It{ }uses{ }the{ }quadratic{ }large{ }sieve.
If{ }\begin{math}\xi\end{math}{ }is{ }fixed{ }modulo{ }\begin{math}\mathnormal{M}\end{math},{ }imprimitive{ }Euler{ }factors{ }have{ }the{ }form{ }\begin{math}1-\xi^{*}(\mathnormal{p})\mathnormal{p}^{-\mathnormal{s}}\end{math},{ }nonzero{ }for{ }\begin{math}\Re \mathnormal{s} > 0\end{math}{ }whenever{ }present.{ }It{ }suffices{ }to{ }test{ }\begin{math}\psi_{\mathnormal{d}} = \xi^{*}\chi_{\mathnormal{d}}\end{math}{ }of{ }conductor{ }at{ }most{ }\begin{math}MX\end{math}{ }for{ }\begin{math}\mathnormal{d} \leq \mathnormal{X}\end{math}.{ }Consider{ }a{ }zero{ }\begin{math}\rho\end{math}{ }in{ }\begin{math}\beta_{\mathnormal{k}} \leq \Re\rho\leq1\end{math},{ }\begin{math}|\Im\rho|\leq \mathnormal{k}\end{math}.{ }Set
\begin{displaymath}
 \mathnormal{U} = \lfloor \mathnormal{X}^{\Delta/4}\rfloor,\quad \mathnormal{P} = \lfloor \mathnormal{X}/\mathnormal{U}\rfloor,\quad
 \mathnormal{b}_{\mathnormal{j}} = \sum_{\substack{\mathnormal{h} \mid \mathnormal{j},\,\mathnormal{h} \leq \mathnormal{U}\\j/\mathnormal{h} \leq \mathnormal{P}}}\mu(\mathnormal{h}).
\end{displaymath}
Partial summation of the tail with the P\'olya-Vinogradov bound [\bref{73}, (9.16)] gives
\begin{displaymath}
 \left|\sum_{\mathnormal{j} \leq \mathnormal{P}}\psi_{\mathnormal{d}}(\mathnormal{j})\mathnormal{j}^{-\rho}\right|
 \ll_{\mathnormal{k},\mathnormal{M}}\sqrt{\mathnormal{X}}\log(2\mathnormal{X})\mathnormal{P}^{-\beta_{\mathnormal{k}}}.
\end{displaymath}
Multiply{ }by{ }\begin{math}\sum_{\mathnormal{h} \leq \mathnormal{U}}\mu(\mathnormal{h})\psi_{\mathnormal{d}}(\mathnormal{h})\mathnormal{h}^{-\rho}\end{math}.
Its{ }modulus{ }is{ }\begin{math}\ll_{\mathnormal{k}} \mathnormal{U}^{1-\beta_{\mathnormal{k}}}\end{math}.
The{ }product{ }is{ }\begin{math}\mathnormal{O}(\mathnormal{X}^{-3\Delta/4}\log \mathnormal{X})\end{math}.{ }Since{ }\begin{math}\mathnormal{P} \geq \mathnormal{U}\end{math},{ }its{ }constant{ }term{ }is{ }\begin{math}1\end{math}{ }and{ }all{ }terms{ }with{ }\begin{math}1 < \mathnormal{j} \leq \mathnormal{U}\end{math}{ }vanish{ }by{ }M\"obius{ }inversion.{ }Thus
\begin{displaymath}
 \left|\mathnormal{E}_{\mathnormal{d}}(\rho)\right|\geq \tfrac{1}{2},\qquad
 \mathnormal{E}_{\mathnormal{d}}(\mathnormal{s}) = \sum_{\mathnormal{U} < \mathnormal{j} \leq UP}\mathnormal{b}_{\mathnormal{j}}\xi^{*}(\mathnormal{j})\chi_{\mathnormal{d}}(\mathnormal{j})\mathnormal{j}^{-\mathnormal{s}}.
\end{displaymath}
For{ }\begin{math}\Re \mathnormal{s}\geq1/2+\Delta/2\end{math}{ }the{ }coefficients{ }\begin{math}\mathnormal{a}_{\mathnormal{j}} = \mathnormal{b}_{\mathnormal{j}}\xi^{*}(\mathnormal{j})\mathnormal{j}^{-\mathnormal{s}}\end{math}{ }on{ }this{ }interval{ }satisfy
\begin{math}|\mathnormal{a}_{\mathnormal{j}}|\ll_{\Delta} \mathnormal{U}^{-\Delta/4}\mathnormal{j}^{-1/2-\Delta/8}\end{math},{ }using{ }\begin{math}\tau(\mathnormal{j})\ll_{\Delta} \mathnormal{j}^{\Delta/8}\end{math}.
The{ }latter{ }follows{ }by{ }bounding{ }each{ }prime-power{ }factor{ }\begin{math}\mathnormal{h}+1\end{math}{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{h}\Delta/8}\end{math}{ }for{ }sufficiently{ }large{ }\begin{math}\mathnormal{p}\end{math},{ }then{ }taking{ }the{ }finite{ }product{ }of{ }suprema{ }for{ }smaller{ }primes.{ }If{ }\begin{math}ij\end{math}{ }is{ }a{ }square{ }write{ }\begin{math}\mathnormal{i} = hv^{2},\mathnormal{j} = hw^{2}\end{math}{ }with{ }the{ }same{ }squarefree{ }\begin{math}\mathnormal{h}\end{math}.{ }Hence
\begin{displaymath}
 \sum_{ij = \square}|\mathnormal{a}_{\mathnormal{i}} \mathnormal{a}_{\mathnormal{j}}|
 \ll_{\Delta} \mathnormal{U}^{-\Delta/2}
 \sum_{\mathnormal{h}\geq1}\mathnormal{h}^{-1-\Delta/4}\left(\sum_{\mathnormal{v}\geq1}\mathnormal{v}^{-1-\Delta/4}\right)^{2} .
\end{displaymath}
Applying Heath-Brown's inequality [\bref{46}, Cor.~2] to the real
primitive{ }characters{ }\begin{math}\chi_{\mathnormal{d}}\end{math},{ }we{ }obtain
\begin{math}\sum_{\mathnormal{d}}|\mathnormal{E}_{\mathnormal{d}}(\mathnormal{s})|^{2}\ll_{\eta,\Delta}(XUP)^{\eta}(\mathnormal{X}+UP)\mathnormal{U}^{-\Delta/2}\end{math}.
The{ }character{ }\begin{math}\xi^{*}\end{math},{ }which{ }may{ }be{ }complex,{ }enters{ }only{ }through{ }the
coefficients.{ }Choose{ }one{ }zero{ }for{ }each{ }exceptional{ }\begin{math}\mathnormal{d}\end{math}.{ }The{ }disk{ }of{ }radius{ }\begin{math}\Delta/2\end{math}{ }around{ }it{ }lies{ }in{ }the{ }common{ }rectangle
\begin{math}[1/2+\Delta/2,1+\Delta/2]+\mathnormal{i}[-\mathnormal{k}-\Delta/2,\mathnormal{k}+\Delta/2]\end{math}.
Its{ }square{ }mean{ }is{ }at{ }least{ }\begin{math}1/4\end{math}{ }by{ }expansion{ }in{ }powers{ }about{ }the{ }center.{ }Sum{ }over{ }\begin{math}\mathnormal{d}\end{math}{ }and{ }enlarge{ }each{ }integral{ }to{ }the{ }rectangle.{ }At{ }\begin{math}\eta = \Delta^{2}/32\end{math}{ }this{ }counts
\begin{math}\mathnormal{O}_{\mathnormal{k},\mathnormal{M}}(\mathnormal{X}^{1-\Delta^{2}/16})\end{math} exceptions. The union over \begin{math}\xi\end{math} is \begin{math}\mathnormal{o}(\mathnormal{X}/\log \mathnormal{X})\end{math}, whereas [\bref{73}] gives \begin{math}\gg \mathnormal{X}/\log \mathnormal{X}\end{math} primes in the class, removing \begin{math}\mathnormal{O}(\sqrt{\mathnormal{X}}\log \mathnormal{X})\end{math} prime-power weight.
This{ }supplies{ }one{ }\begin{math}\mathnormal{d}_{\mathnormal{k}}\end{math}{ }for{ }all{ }\begin{math}\xi\end{math},{ }before{ }choosing{ }\begin{math}\mathnormal{x}\end{math}.{ }The{ }construction{ }makes{ }no{ }uniform{ }assertion{ }in{ }\begin{math}\mathnormal{k}\end{math}.
\arithmeticsection{Construction at each square scale}
Fix{ }\begin{math}\mathnormal{d}\equiv839 \bmod \mathnormal{M}\end{math}{ }prime,
\begin{math}\mathnormal{M} = 1680\end{math},{ }and{ }\begin{math}0 < \varepsilon < 1/100\end{math}.{ }All{ }thresholds{ }may{ }depend{ }on
\begin{math}\mathnormal{d},\varepsilon\end{math}.{ }At{ }a{ }sufficiently{ }large{ }square{ }\begin{math}\mathnormal{x}\end{math}{ }take{ }the{ }least
powers{ }\begin{math}\mathnormal{m}\end{math}{ }of{ }two{ }and{ }\begin{math}\mathnormal{r}\end{math}{ }of{ }three{ }dominating{ }\begin{math}\sqrt{\mathnormal{x}}\end{math}{ }and{ }\begin{math}\mathnormal{x}^{5}\end{math},
respectively.{ }Set
\begin{displaymath}
 \kappa = \mathnormal{r}+1-\mathnormal{m},\quad \mathnormal{t} = 5\mathnormal{r},\quad \mathnormal{s} = 24\log_{2} \mathnormal{m},\quad
 \mathnormal{c} = \lfloor\log_{3} \mathnormal{s}\rfloor+6,\quad \mathnormal{N}_{1} = \mathnormal{M}3^{\mathnormal{c}}2^{\mathnormal{s}}.
\end{displaymath}
Then{ }\begin{math}2^{\mathnormal{s}} = \mathnormal{m}^{24} \geq \mathnormal{x}^{12}\end{math},{ }\begin{math}\mathnormal{s}\leq35\log \mathnormal{x}\end{math}{ }eventually,
\begin{math}\mathnormal{N}_{1} \ll \mathnormal{x}^{12}\log \mathnormal{x}\end{math}.{ }Put
\begin{displaymath}
 \mathnormal{K} = \mathbb{Q}(\sqrt{-\mathnormal{d}}),\quad \mathnormal{E} = \mathnormal{K}(\zeta_{\mathnormal{N}_{1}}),\quad \mathnormal{F} = \mathnormal{E}^{+},
\end{displaymath}
\begin{displaymath}
 \mathnormal{b} = \mathnormal{e}^{\mathnormal{x}^{\varepsilon}},\quad \mathnormal{x}_{1} = \mathnormal{e}^{\mathnormal{x}^{\varepsilon/10}},\quad
 \mathnormal{a} = \mathnormal{N}_{1}\lceil xb/\mathnormal{N}_{1}\rceil .
\end{displaymath}
The{ }prime{ }\begin{math}\mathnormal{d}\end{math}{ }ramifies{ }in{ }\begin{math}\mathnormal{K}\end{math}{ }and{ }is{ }prime{ }to{ }\begin{math}\mathnormal{N}_{1}\end{math},{ }so{ }the{ }two
constituent{ }fields{ }intersect{ }in{ }\begin{math}\mathbb{Q}\end{math}.{ }Embeddings{ }extending{ }the
chosen{ }embedding{ }of{ }\begin{math}\mathnormal{K}\end{math}{ }are{ }indexed{ }by{ }\begin{math}(\mathbb{Z}/\mathnormal{N}_{1})^{\times}\end{math}.
The{ }fiber{ }\begin{math}\mathcal{T}\end{math}{ }of{ }\begin{math}1 \bmod \mathnormal{M}\end{math}{ }has{ }size{ }\begin{math}\mathnormal{T} = 3^{\mathnormal{c}}2^{\mathnormal{s}}\end{math}{ }and{ }the
whole{ }set{ }has{ }size{ }\begin{math}\mathnormal{f} = \varphi(\mathnormal{M})\mathnormal{T}\end{math}.{ }The{ }required{ }asymptotic{ }scale{ }relations{ }follow{ }from
\begin{math}xb \leq \mathnormal{a} < xb+\mathnormal{N}_{1}\end{math}{ }and{ }\begin{math}\log \mathnormal{x}_{1}/\log \mathnormal{b} = \mathnormal{x}^{-9\varepsilon/10}\end{math}.

\arithmeticsubsection{A set in the opposite fiber}
Put{ }\begin{math}\mathnormal{n}_{0} = 2^{\mathnormal{s}-3}\end{math},{ }\begin{math}\mathnormal{L}_{0} = 324\mathnormal{s}\end{math}{ }and
\begin{math}\mathnormal{U} = \lfloor(\mathnormal{n}_{0}-1)/(4\mathnormal{L}_{0})\rfloor\end{math}.{ }Adapting Behrend's constant-norm digit encoding [\bref{11}] directly to the weighted progression equation \begin{math}ue_{1}+ve_{3}=(\mathnormal{u}+\mathnormal{v})\mathnormal{e}_{2}\end{math}, we construct the shell explicitly as follows. Write \begin{math}\mathnormal{P} = \log \mathnormal{U}\end{math}, \begin{math}\mathnormal{B} = \log \mathnormal{L}_{0}\end{math} and
\begin{displaymath}
 \mathnormal{k} = \lfloor\sqrt{\mathnormal{P}/\mathnormal{B}}\rfloor,\qquad
 \mathnormal{D} = \lfloor \mathnormal{U}^{1/\mathnormal{k}}\rfloor,\qquad \mathnormal{q} = \lfloor \mathnormal{D}/(2\mathnormal{L}_{0})\rfloor .
\end{displaymath}
For{ }large{ }\begin{math}\mathnormal{x}\end{math},{ }\begin{math}\mathnormal{B} \to \infty\end{math},{ }\begin{math}\mathnormal{P}/\mathnormal{B} \to \infty\end{math}{ }and{ }\begin{math}\mathnormal{D}/\mathnormal{L}_{0} \to \infty\end{math}.
Encode{ }vectors{ }in{ }\begin{math}\{0,\ldots,\mathnormal{q}-1\}^{\mathnormal{k}}\end{math}{ }by{ }their{ }base-\begin{math}\mathnormal{D}\end{math}{ }values
plus{ }one,{ }giving{ }integers{ }in{ }\begin{math}[1,\mathnormal{U}]\end{math}.{ }Choose{ }the{ }most{ }frequent
squared{ }Euclidean{ }length.{ }Its{ }set{ }\begin{math}\mathcal{E}\end{math}{ }has{ }size{ }at{ }least
\begin{math}\mathnormal{q}^{\mathnormal{k}}/(1+kq^{2})\end{math}.{ }In{ }an{ }equation{ }\begin{math}ue_{1}+ve_{3} = (\mathnormal{u}+\mathnormal{v})\mathnormal{e}_{2}\end{math}{ }with
\begin{math}1 \leq \mathnormal{u},\mathnormal{v} \leq \mathnormal{L}_{0}\end{math},{ }the{ }added{ }ones{ }cancel{ }and{ }there{ }is{ }no{ }carry,
since{ }\begin{math}2\mathnormal{L}_{0}(\mathnormal{q}-1) < \mathnormal{D}\end{math}.{ }Thus{ }the{ }middle{ }vector{ }is{ }a{ }strict{ }convex
combination{ }of{ }the{ }other{ }two{ }unless{ }all{ }coincide.{ }In{ }detail,
if{ }the{ }three{ }digit{ }vectors{ }are{ }\begin{math}\mathnormal{X},\mathnormal{Y},\mathnormal{Z}\end{math},{ }then
\begin{displaymath}
 (\mathnormal{u}+\mathnormal{v})(\mathnormal{u}\|\mathnormal{X}\|^{2}+\mathnormal{v}\|\mathnormal{Z}\|^{2})-(\mathnormal{u}+\mathnormal{v})^{2}\|\mathnormal{Y}\|^{2}
                 = uv\|\mathnormal{X}-\mathnormal{Z}\|^{2} .
\end{displaymath}
The{ }left{ }side{ }is{ }zero{ }by{ }the{ }choice{ }of{ }the{ }shell,{ }so{ }\begin{math}\mathnormal{X} = \mathnormal{Z} = \mathnormal{Y}\end{math}.{ }Also
\begin{math}\mathnormal{q} \geq \mathnormal{U}^{1/\mathnormal{k}}/(8\mathnormal{L}_{0})\end{math}{ }for{ }large{ }\begin{math}\mathnormal{x}\end{math},{ }so
\begin{displaymath}
 \log(\mathnormal{U}/|\mathcal{E}|)
 \leq \mathnormal{k}\log(8\mathnormal{L}_{0})+\log(2\mathnormal{k})+2\mathnormal{P}/\mathnormal{k}
 \leq10\sqrt{PB}.
\end{displaymath}
The{ }last{ }bound{ }follows{ }by{ }dividing{ }by{ }\begin{math}\sqrt{PB}\end{math},{ }when{ }the{ }right
side{ }of{ }the{ }first{ }inequality{ }has{ }limiting{ }ratio{ }three.

Let{ }\begin{math}\mathnormal{a}_{0} = 1+\mathnormal{M}3^{\mathnormal{c}}\end{math}.{ }Successive{ }squaring{ }gives
\begin{math}\mathnormal{v}_{2}(\mathnormal{a}_{0}^{2^{\mathnormal{j}}}-1) = 4+\mathnormal{j}\end{math},{ }hence{ }order{ }\begin{math}\mathnormal{n}_{0}\end{math}{ }modulo{ }\begin{math}2^{\mathnormal{s}+1}\end{math}.
The{ }set{ }\begin{math}\mathcal{J} = \{[-\mathnormal{a}_{0}^{\mathnormal{e}}]:e \in \mathcal{E}\}\end{math}{ }lies{ }over
\begin{math}-1 \bmod \mathnormal{M}\end{math}{ }and{ }its{ }entries{ }remain{ }distinct{ }modulo{ }\begin{math}2^{\mathnormal{s}+1}\end{math}.
Write{ }\begin{math}\phi\end{math}{ }for{ }that{ }reduction.{ }If
\begin{math}\phi(\tau/\sigma)^{\mathnormal{j}} = \phi(\rho/\sigma)^{\mathnormal{i}}\end{math}{ }with{ }\begin{math}0 < \mathnormal{i} < \mathnormal{j} \leq \mathnormal{L}_{0}\end{math},
then{ }\begin{math}(\mathnormal{j}-\mathnormal{i})\mathnormal{e}_{1}+ie_{3} \equiv je_{2} \bmod \mathnormal{n}_{0}\end{math}.{ }Both{ }positive{ }sides
are{ }at{ }most{ }\begin{math}\mathnormal{L}_{0}\mathnormal{U} < \mathnormal{n}_{0}\end{math},{ }so{ }the{ }three{ }labels{ }coincide.{ }Since
\begin{math}\mathnormal{T}/\mathnormal{U}\leq64\cdot3^{\mathnormal{c}} \mathnormal{L}_{0}\end{math}{ }eventually,{ }\begin{math}\mathnormal{J} = |\mathcal{J}|\end{math}{ }satisfies
\begin{math}\log(\mathnormal{T}/\mathnormal{J}) \leq \log(64\cdot3^{\mathnormal{c}} \mathnormal{L}_{0})+10\sqrt{PB}\end{math}.
Here{ }\begin{math}\mathnormal{s} = \mathnormal{O}(\log \mathnormal{x})\end{math},{ }\begin{math}3^{\mathnormal{c}}\leq729\mathnormal{s}\end{math},{ }\begin{math}\mathnormal{P} = \mathnormal{O}(\mathnormal{s})\end{math}{ }and{ }\begin{math}\mathnormal{B} = \mathnormal{O}(\log \mathnormal{s})\end{math}.
Thus{ }\begin{math}\log(\mathnormal{T}/\mathnormal{J}) = \mathnormal{o}(\log \mathnormal{x})\end{math},{ }which{ }for{ }fixed{ }\begin{math}\varepsilon > 0\end{math}
gives{ }\begin{math}\mathnormal{T}/\mathnormal{J} \leq \mathnormal{x}^{\varepsilon} = \log \mathnormal{b}\end{math}{ }eventually.

\paragraph{Separation of short powers.}\label{local:orbit}
For{ }odd{ }\begin{math}3 \leq \mathnormal{l} \leq \kappa \mathnormal{t}\end{math}{ }and{ }\begin{math}1 \leq \mathnormal{j}\leq27\mathnormal{s}\end{math},{ }factoring
\begin{math}\mathnormal{l}^{2\mathnormal{j}}-1\end{math}{ }into{ }the{ }first{ }difference{ }of{ }squares{ }and{ }subsequent
doublings{ }gives
\begin{math}\mathnormal{v}_{2}(\mathnormal{l}^{2\mathnormal{j}}-1) = \mathnormal{v}_{2}(\mathnormal{l}-1)+\mathnormal{v}_{2}(\mathnormal{l}+1)+\mathnormal{v}_{2}(\mathnormal{j})\end{math}.
Indeed,{ }for{ }\begin{math}\mathnormal{j}\end{math}{ }odd{ }the{ }quotient{ }\begin{math}(\mathnormal{l}^{2\mathnormal{j}}-1)/(\mathnormal{l}^{2}-1)\end{math}
is{ }odd,{ }and{ }each{ }further{ }doubling{ }introduces{ }a{ }factor{ }congruent
to{ }\begin{math}2 \bmod 8\end{math}.{ }One{ }of{ }\begin{math}\mathnormal{v}_{2}(\mathnormal{l}-1),\mathnormal{v}_{2}(\mathnormal{l}+1)\end{math}{ }is{ }one.
If{ }\begin{math}\mathnormal{l}^{\mathnormal{j}} \equiv \pm1 \bmod 2^{\mathnormal{s}+1}\end{math}{ }then{ }\begin{math}2^{\mathnormal{s}+2} \mid \mathnormal{l}^{2\mathnormal{j}}-1\end{math},
so{ }\begin{math}2^{\mathnormal{s}+1} \leq \mathnormal{j}(\mathnormal{l}+1)\end{math}.{ }This{ }contradicts
\begin{math}\mathnormal{j}(\mathnormal{l}+1) \ll \mathnormal{x}^{10}\log \mathnormal{x}\end{math}{ }and{ }\begin{math}2^{\mathnormal{s}} \geq \mathnormal{x}^{12}\end{math}{ }for{ }large{ }\begin{math}\mathnormal{x}\end{math}.
Suppose{ }two{ }ratios{ }of{ }thick{ }labels{ }to{ }a{ }common{ }label{ }are
\begin{math}\pm \mathnormal{l}^{\mathnormal{i}},\pm \mathnormal{l}^{\mathnormal{j}}\end{math}{ }with{ }\begin{math}1 \leq \mathnormal{i} < \mathnormal{j}\leq27\mathnormal{s}\end{math}.{ }Raising{ }them{ }to
\begin{math}2\mathnormal{j},2\mathnormal{i}\end{math}{ }gives{ }the{ }same{ }value.{ }The{ }relation{ }just{ }proved{ }for{ }the
digit{ }set{ }applies{ }since{ }\begin{math}2\mathnormal{j}\leq54\mathnormal{s} \leq \mathnormal{L}_{0}\end{math}.{ }All{ }three{ }labels
must{ }coincide,{ }giving{ }the{ }excluded{ }congruence.{ }Repetitions{ }of
a{ }label{ }do{ }not{ }invalidate{ }the{ }argument.

\arithmeticsubsection{Norm windows, weights and budgets}
Put{ }\begin{math}\mathnormal{M}_{\omega} = (Md)^{\mathnormal{s}+6}\end{math}{ }and{ }\begin{math}\mathnormal{H} = \mathnormal{M}_{\omega}^{2}\end{math}.{ }Since
\begin{math}\log \mathnormal{H}^{2} = \mathnormal{O}_{\mathnormal{d}}(\log \mathnormal{x})\end{math},{ }a{ }fixed{ }\begin{math}\mathnormal{A} > 1\end{math}{ }gives{ }\begin{math}\mathnormal{H}^{2} \leq (\log \mathnormal{X})^{\mathnormal{A}}\end{math}
for{ }every{ }\begin{math}\mathnormal{X} \geq \mathnormal{b}^{10}\end{math}.{ }For{ }\begin{math}\mathnormal{X} \leq \mathnormal{Y}\leq2\mathnormal{X}\end{math}{ }apply{ }Mitsui's
theorem in Kai [\bref{55}], Theorem 1.2.1, (1.3), to the open disk of
radius{ }\begin{math}\sqrt{\mathnormal{Y}}\end{math},{ }class{ }\begin{math}1 \bmod \mathnormal{H}\mathcal{O}_{\mathnormal{K}}\end{math}.{ }The{ }size{ }parameter
is{ }\begin{math}\sqrt{\mathnormal{Y}}\end{math},{ }so{ }use{ }any{ }strictly{ }larger{ }exponent{ }\begin{math}\mathnormal{A}' > \mathnormal{A}\end{math}{ }to{ }obtain
\begin{math}\mathnormal{H}^{2} < (\log\sqrt{\mathnormal{Y}})^{\mathnormal{A}'}\end{math}{ }eventually.{ }The{ }weighted{ }prime-element
count{ }is
\begin{displaymath}
 \sum_{\substack{\xi\ {\mathrm{prime\ element}},\ |\xi|^{2} < \mathnormal{Y}\\
                  \xi\equiv1 \bmod \mathnormal{H}\mathcal{O}_{\mathnormal{K}}}}\log|\xi|^{2}
 = \frac{\mathnormal{w}_{\mathnormal{K}} \mathnormal{Y}}{\mathnormal{h}_{\mathnormal{K}} \mathnormal{R}_{\mathnormal{K}}\varphi_{\mathnormal{K}}(\mathnormal{H}\mathcal{O}_{\mathnormal{K}})}
    +\mathnormal{O}_{\mathnormal{K},\mathnormal{A}'}(Ye^{-\mathnormal{c}'\sqrt{\log \mathnormal{Y}}}).
\end{displaymath}
Here{ }\begin{math}\mathnormal{w}_{\mathnormal{K}},\mathnormal{h}_{\mathnormal{K}},\mathnormal{R}_{\mathnormal{K}}\end{math}{ }denote{ }the{ }unit{ }count,{ }class{ }number{ }and{ }regulator.
Subtract{ }the{ }counts{ }at{ }\begin{math}(\mathnormal{v}_{1}-1/8)\mathnormal{X}\end{math}{ }and{ }\begin{math}(\mathnormal{v}_{0}+1/8)\mathnormal{X}\end{math}{ }for
\begin{math}1 \leq \mathnormal{v}_{0} < \mathnormal{v}_{1}\leq2\end{math},{ }\begin{math}\mathnormal{v}_{1}-\mathnormal{v}_{0}\geq1/2\end{math}.{ }The{ }main{ }difference{ }is
\begin{math}\gg_{\mathnormal{K}} \mathnormal{X}/\mathnormal{H}^{2}\end{math}.{ }Inert{ }primes{ }contribute{ }\begin{math}\mathnormal{O}_{\mathnormal{K}}(\sqrt{\mathnormal{X}}\log \mathnormal{X})\end{math}
and{ }the{ }ramified{ }prime{ }is{ }absent.{ }This{ }leaves{ }a{ }rational{ }prime{ }norm
in{ }\begin{math}(\mathnormal{v}_{0} \mathnormal{X},\mathnormal{v}_{1} \mathnormal{X}]\end{math}{ }with{ }generator{ }congruent{ }to{ }one.

Use{ }the{ }two{ }half{ }intervals{ }at{ }\begin{math}\mathnormal{X} = \mathnormal{b}^{10}\end{math}{ }to{ }get{ }\begin{math}\mathnormal{g}_{\mathnormal{i}} = \pi_{\mathnormal{i}}\bar{\pi}_{\mathnormal{i}}\end{math}
for{ }\begin{math}\mathnormal{i} = 0,1\end{math},{ }and{ }set{ }\begin{math}\mathnormal{g} = \mathnormal{g}_{0}\mathnormal{g}_{1}\end{math},{ }\begin{math}\pi_{\mathnormal{G}} = \pi_{0}\pi_{1}\end{math}.
Since{ }\begin{math}dN_{1} \mid \mathnormal{M}_{\omega}\end{math},{ }both{ }primes{ }split{ }completely{ }in{ }\begin{math}\mathnormal{E}\end{math}.
Write{ }\begin{math}\mathnormal{w} = \mathnormal{a}/\mathnormal{x}\end{math}{ }on{ }\begin{math}\mathcal{J}\end{math}{ }and{ }\begin{math}\mathnormal{w} = \mathnormal{a}/\mathnormal{x}_{1}\end{math}{ }elsewhere,
\begin{math}\bar{\mathnormal{w}} = \mathnormal{f}^{-1}\sum_{\sigma}\log \mathnormal{w}(\sigma)\end{math},{ }and
\begin{displaymath}
 \mathnormal{h}_{2} = \mathnormal{r}^{8},\quad \mathnormal{h} = 2\mathnormal{h}_{2},\quad
 \mathnormal{w}_{\mathnormal{j}}(\sigma) = \mathnormal{h}_{2}+\mathnormal{N}_{1}\lceil \mathnormal{w}(\sigma)/\mathnormal{N}_{1}\rceil+jh.
\end{displaymath}
The{ }cyclotomic{ }containment{ }bounds{ }the{ }root{ }discriminant{ }by{ }\begin{math}dN_{1}\end{math}.{ }It
follows{ }that{ }\begin{math}\mathnormal{G} = \log(\mathnormal{g}\operatorname{rd}_{\mathnormal{E}}/(2\pi))\end{math}{ }lies{ }between{ }\begin{math}2\log \mathnormal{b}\end{math}
and{ }\begin{math}27\log \mathnormal{b}\end{math}.{ }Since{ }\begin{math}1 \leq \mathnormal{w} \leq \mathnormal{b}^{2}\end{math},
\begin{math}\lambda = \mathnormal{m}\bar{\mathnormal{w}}+(\mathnormal{m}-1)\mathnormal{G}-\tfrac{15}{2}\log \mathnormal{b}\end{math}{ }lies{ }between
\begin{math}\mathnormal{m}\log \mathnormal{b}\end{math}{ }and{ }\begin{math}29\mathnormal{m}\log \mathnormal{b}\end{math}.{ }Apply{ }the{ }window{ }at{ }\begin{math}\mathnormal{X} = \mathnormal{e}^{\lambda}\end{math}
to{ }obtain{ }a{ }third{ }split{ }prime{ }\begin{math}\mathnormal{N}\end{math}{ }with
\begin{math}0 < \log \mathnormal{N}-\lambda \leq \log2\end{math}.{ }We{ }can{ }take{ }\begin{math}\pi \in \mathbb{Z}[\mathnormal{i}]\end{math}
of{ }norm{ }\begin{math}\mathnormal{N}\end{math}{ }since{ }\begin{math}\mathnormal{N}\equiv1\bmod4\end{math}{ }and{ }\begin{math}\mathnormal{i} \in \mathnormal{E}\end{math}.

For{ }clarity,{ }the{ }signed{ }quantity{ }uses{ }the{ }unrounded{ }\begin{math}\mathnormal{w}\end{math}.{ }Write
\begin{math}[-\mathnormal{v}]\end{math}{ }for{ }multiplication{ }by{ }\begin{math}-\mathnormal{v}\end{math}{ }on{ }unit{ }labels{ }and{ }the{ }identity
for{ }nonunits.{ }With{ }\begin{math}\ell_{\mathnormal{d}} = \gamma-\mathnormal{L}'(1,\chi_{\mathnormal{d}})/\mathnormal{L}(1,\chi_{\mathnormal{d}})\end{math}{ }put
\begin{displaymath}\begin{aligned}
 \mathnormal{A}(\mathnormal{u},\tau)&= \sum_{\mathnormal{v} \leq \mathnormal{a}}\Lambda(\mathnormal{v})(1-\chi_{\mathnormal{d}}(\mathnormal{v}))
                      (\mathnormal{u}/\mathnormal{v}-\mathnormal{w}([-\mathnormal{v}]\tau))_{+},\\
 {\mathrm{rem}}&= \sum_{\tau \in \mathcal{T}}
       \{\mathnormal{A}(\mathnormal{a},\tau)-\mathnormal{a}(\log \mathnormal{a}-1-\ell_{\mathnormal{d}}-\bar{\mathnormal{w}})\},\\
 \mathnormal{S}(\mathnormal{u})&= \log(\mathnormal{u}!)-\mathnormal{u}\log(\Omega/\mathnormal{g}),\qquad
 \Omega = 2\pi \mathnormal{e}^{\ell_{\mathnormal{d}}}/\operatorname{rd}_{\mathnormal{E}},\\
 \mathnormal{h}_{\mathrm{main}}&= \mathnormal{m}\kappa\sum_{\sigma}
       \{\mathnormal{S}(\mathnormal{w}_{0}(\sigma))-\mathnormal{A}(\mathnormal{w}(\sigma),\sigma)\}.
\end{aligned}\end{displaymath}
We{ }write{ }\begin{math}\mathcal{W} = \mathnormal{A}\end{math},{ }\begin{math}\mathcal{W}_{\mathrm{main}} = \mathnormal{a}(\log \mathnormal{a}-1-\ell_{\mathnormal{d}}-\bar{\mathnormal{w}})\end{math}{ }and{ }\begin{math}\mathnormal{S}_{0} = \sum_{\sigma} \mathnormal{S}(\mathnormal{w}_{0}(\sigma))\end{math}.{ }Then{ }\begin{math}\mathcal{B} = fa(\log \mathnormal{b})^{3}\end{math},{ }\begin{math}\mathnormal{B}_{0} = \mathcal{B}/(\mathnormal{m}\kappa)\end{math},
\begin{math}\mathnormal{L} = \mathcal{B}\log \mathnormal{b}\end{math},{ }and{ }\begin{math}\mathnormal{h}_{\mathrm{sh}} = \mathnormal{h}_{\mathrm{main}}-\mathnormal{m}\,{\mathrm{rem}}+\mathnormal{L}\end{math}.
These{ }definitions{ }impose{ }no{ }sign{ }condition{ }on{ }the{ }remainder.

\arithmeticsubsection{Finite Hermitian frames and characters}
At{ }every{ }residue{ }characteristic{ }a{ }root{ }of{ }unity{ }of{ }order{ }three{ }or
five{ }prime{ }to{ }that{ }characteristic{ }keeps{ }its{ }order{ }on{ }reduction.
Conjugation{ }inverts{ }it,{ }so{ }\begin{math}\mathnormal{E}/\mathnormal{F}\end{math}{ }has{ }trivial{ }finite{ }inertia.
The{ }unit{ }norm{ }is{ }onto{ }by{ }the{ }residue{ }norm{ }and{ }successive{ }trace{ }maps,
also{ }above{ }two.{ }The{ }roots{ }of{ }unity{ }of{ }\begin{math}\mathnormal{E}\end{math}{ }are{ }precisely{ }\begin{math}\mu_{\mathnormal{N}_{1}}\end{math}.
Indeed{ }the{ }containing{ }cyclotomic{ }field{ }has{ }roots{ }of{ }order{ }dividing
\begin{math}dN_{1}\end{math},{ }and{ }adjoining{ }\begin{math}\zeta_{\mathnormal{d}}\end{math}{ }to{ }\begin{math}\mathbb{Q}(\zeta_{\mathnormal{N}_{1}})\end{math}
has{ }degree{ }\begin{math}\mathnormal{d}-1 > 2\end{math}.{ }The{ }two{ }relatively{ }prime{ }field{ }discriminants
give{ }the{ }full{ }tensor{ }product{ }of{ }integer{ }rings.{ }With
\begin{math}\delta = \Phi'_{\mathnormal{N}_{1}}(\zeta_{\mathnormal{N}_{1}})\end{math}{ }the{ }relative{ }and{ }absolute
differents{ }are{ }\begin{math}(\delta)\end{math}{ }and{ }\begin{math}(\delta\sqrt{-\mathnormal{d}})\end{math}.
Differentiating{ }\begin{math}\mathnormal{X}^{\mathnormal{N}_{1}}-1\end{math}{ }at{ }the{ }root{ }gives{ }\begin{math}\delta \mid \mathnormal{N}_{1}\end{math}.
For{ }\begin{math}\mathnormal{c}_{0} = (1+\sqrt{-\mathnormal{d}})/2\end{math},{ }\begin{math}\mathnormal{c}_{0}+\bar{\mathnormal{c}}_{0} = 1\end{math}{ }and{ }every{ }rational
prime{ }of{ }\begin{math}\mathnormal{N}_{1}\end{math}{ }divides{ }\begin{math}\mathnormal{c}_{0}\bar{\mathnormal{c}}_{0}\end{math}.{ }Set{ }the{ }finite{ }idele{ }\begin{math}\alpha\end{math}
equal{ }to{ }\begin{math}\delta^{-1}\end{math}{ }above{ }\begin{math}\mathnormal{c}_{0}\end{math}{ }and{ }one{ }elsewhere.{ }Then
\begin{math}(-\alpha\bar{\alpha}/\sqrt{-\mathnormal{d}})\end{math}{ }generates{ }the{ }inverse{ }absolute
different{ }in{ }the{ }finite{ }completion.

The{ }unit{ }\begin{math}\mathnormal{v} = \mathnormal{i}(\zeta_{\mathnormal{N}_{1}}-1)\end{math}{ }has{ }\begin{math}\mathnormal{v}/\bar{\mathnormal{v}} = \zeta_{\mathnormal{N}_{1}}\end{math}{ }and
norm{ }one{ }over{ }\begin{math}\mathnormal{K}\end{math}{ }by{ }\begin{math}\Phi_{\mathnormal{N}_{1}}(1) = 1\end{math}.{ }Whenever{ }\begin{math}(\mathnormal{a})\end{math}{ }is
conjugation{ }invariant,{ }\begin{math}\mathnormal{a}/\bar{\mathnormal{a}}\end{math}{ }is{ }a{ }unit{ }of{ }absolute{ }value{ }one
at{ }every{ }embedding,{ }hence{ }a{ }root{ }of{ }unity.{ }Thus{ }\begin{math}\mathnormal{a} = \mathnormal{v}^{\mathnormal{j}} \mathnormal{b}'\end{math}{ }with
\begin{math}\mathnormal{b}'\in \mathnormal{F}^{\times}\end{math}.{ }The{ }angular{ }character{ }\begin{math}\prod_{\tau} \mathnormal{z}_{\tau}/|\mathnormal{z}_{\tau}|\end{math}
is{ }trivial{ }on{ }units{ }since{ }the{ }product{ }of{ }signs{ }of{ }an{ }\begin{math}\mathnormal{F}\end{math}-unit
is one by quadratic reciprocity for \begin{math}\mathnormal{E}/\mathnormal{F}\end{math} [\bref{69}]. Its inverse on
principal{ }ideals{ }therefore{ }agrees{ }on{ }extended{ }\begin{math}\mathnormal{F}\end{math}-ideals{ }with
the{ }prescribed{ }finite{ }quadratic{ }character.{ }Taking{ }roots{ }in{ }the
circle{ }across{ }the{ }finite{ }class{ }quotient{ }extends{ }the{ }product{ }to
the{ }unramified{ }splitting{ }character{ }\begin{math}\upsilon\end{math}.

At{ }each{ }chosen{ }half{ }above{ }\begin{math}\bar{\pi}_{\mathnormal{G}}\end{math},{ }take{ }the{ }\begin{math}\mathnormal{M}_{\omega}\end{math}th
power{ }of{ }a{ }character{ }of{ }order{ }\begin{math}\mathnormal{M}_{\omega}^{2}\end{math}.{ }The{ }resulting{ }character
has{ }tame{ }order{ }\begin{math}\mathnormal{M}_{\omega}\end{math}{ }and{ }is{ }trivial{ }on{ }\begin{math}\mu_{\mathnormal{N}_{1}}\end{math}.{ }The{ }angular
weights{ }\begin{math}-\mathnormal{w}_{0}\end{math}{ }are{ }trivial{ }on{ }the{ }same{ }roots,{ }since
\begin{math}\mathnormal{w}_{0} \equiv \mathnormal{h}_{2} \bmod \mathnormal{N}_{1}\end{math}{ }and{ }each{ }root{ }has{ }cyclotomic{ }norm{ }one.{ }We{ }can
extend{ }the{ }two{ }prescriptions{ }separately{ }on{ }the{ }norm-one{ }torus.{ }Indeed,
modulo{ }the{ }compact{ }level{ }and{ }rational{ }points{ }the{ }quotient{ }is{ }finite.
Every{ }norm-one{ }ideal{ }has{ }the{ }form
\begin{math}\mathfrak{a}/\overline{\mathfrak{a}}\end{math},{ }and{ }principal{ }\begin{math}\mathfrak{a}\end{math}{ }give
rational{ }points.{ }The{ }two{ }characters{ }\begin{math}\mu_{\flat},\chi_{0}\end{math}
then{ }give{ }\begin{math}\mu_{\mathnormal{j}}^{0} = \mu_{\flat}(\upsilon_{\mathnormal{U}(1)}^{-\mathnormal{h}}\chi_{0})^{\mathnormal{j}}\end{math}.
Their{ }weights{ }are{ }\begin{math}-\mathnormal{w}_{\mathnormal{j}}\end{math}{ }and{ }the{ }tame{ }exponents{ }are{ }\begin{math}\mathnormal{j}\end{math}.
Every{ }nonzero{ }exponent{ }of{ }magnitude{ }at{ }most{ }\begin{math}8\mathnormal{m}\end{math}{ }remains{ }nontrivial.
Scaling{ }a{ }primitive{ }Green{ }root{ }adds{ }a{ }multiple{ }of
\begin{math}(\mathnormal{q}^{\mathnormal{r}}-1)/\mathnormal{M}_{\omega}\end{math}{ }to{ }its{ }exponent,{ }preserving{ }primitivity{ }since
every{ }prime{ }divisor{ }of{ }\begin{math}\mathnormal{q}^{\mathnormal{r}}-1\end{math}{ }divides{ }this{ }quotient.

\arithmeticsubsection{The two chains}
Write{ }\begin{math}\mathnormal{n}_{\mathnormal{j}} = \kappa+\mathnormal{j}(\mathnormal{t}+1)\end{math},{ }\begin{math}\mathnormal{R}_{\mathnormal{j}} = \mathnormal{r}+jt\end{math}.{ }For{ }\begin{math}\mathnormal{j} < \mathnormal{m}\end{math}{ }adjoin{ }to
the{ }positive{ }rank-\begin{math}\mathnormal{n}_{\mathnormal{j}}\end{math}{ }space{ }\begin{math}\mathnormal{X}_{\mathnormal{j}}\end{math}{ }a{ }string{ }of{ }length
\begin{math}\mathnormal{s}_{\mathnormal{j}} = \mathnormal{m}-1-\mathnormal{j} = \mathnormal{R}_{\mathnormal{j}}-\mathnormal{n}_{\mathnormal{j}}\end{math}{ }in{ }grades{ }\begin{math}\mathnormal{s}_{\mathnormal{j}}-1-2\mathnormal{i}\end{math}.{ }Opposite{ }basis
vectors{ }pair{ }to{ }one,{ }and{ }the{ }odd{ }middle{ }has{ }norm{ }\begin{math}-\mathnormal{N}\end{math}.{ }This{ }gives
\begin{math}\lfloor(\mathnormal{m}-\mathnormal{j})/2\rfloor\end{math}{ }negative{ }directions,{ }exactly{ }the{ }count{ }of
negative{ }signs{ }in{ }\begin{math}(-1)^{\mathnormal{i}+\min(\mathnormal{i},\mathnormal{j})}\end{math}{ }for{ }\begin{math}0 \leq \mathnormal{i} < \mathnormal{m}\end{math}.
At{ }the{ }end{ }\begin{math}\mathnormal{Y}_{\mathnormal{m}}\end{math}{ }is{ }the{ }first{ }\begin{math}\mathnormal{n}_{\mathnormal{m}}-1\end{math}{ }coordinates{ }of{ }\begin{math}\mathnormal{X}_{\mathnormal{m}}\end{math}.

For{ }the{ }idele{ }\begin{math}\mathfrak{c}_{\mathnormal{g}}\end{math}{ }equal{ }to{ }\begin{math}\bar{\pi}_{\mathnormal{G}}\end{math}{ }at{ }the{ }selected{ }halves
and{ }one{ }elsewhere,{ }put{ }\begin{math}\mathnormal{a}_{\mathnormal{W}} = \alpha/\overline{\mathfrak{c}_{\mathnormal{g}}}\end{math}{ }and
\begin{math}\eta_{\mathnormal{j}} = (\mathnormal{a}_{\mathnormal{W}}/\bar{\mathnormal{a}}_{\mathnormal{W}})^{\lfloor(\mathnormal{m}-\mathnormal{j}+1)/2\rfloor}\end{math}.
Even{ }strings{ }use{ }factors{ }\begin{math}\eta_{\mathnormal{j}}/\mathnormal{a}_{\mathnormal{W}},\eta_{\mathnormal{j}}\bar{\mathnormal{a}}_{\mathnormal{W}}\end{math}{ }on{ }opposite
halves,{ }preserving{ }the{ }pairings.{ }Odd{ }strings{ }use{ }\begin{math}\eta_{\mathnormal{j}}\end{math}{ }and
replace{ }the{ }last{ }core{ }column{ }\begin{math}\mathnormal{e}\end{math}{ }by{ }\begin{math}\mathnormal{e}_{\mathnormal{o}} = \mathnormal{e}/\bar{\pi}+\eta_{\mathnormal{j}} \mathnormal{z}/\mathnormal{N}\end{math}.
In{ }the{ }basis{ }\begin{math}(\mathnormal{e}_{\mathnormal{o}},\eta_{\mathnormal{j}} \mathnormal{z})\end{math}{ }the{ }Gram{ }matrix{ }is
\begin{math}\left(\begin{smallmatrix}0&-1\\-1&-\mathnormal{N}\end{smallmatrix}\right)\end{math},
of{ }determinant{ }\begin{math}-1\end{math}.{ }The{ }vectors{ }\begin{math}-\mathnormal{e}_{\mathnormal{o}},\eta_{\mathnormal{j}}\mathnormal{z}-Nc_{0}\mathnormal{e}_{\mathnormal{o}}\end{math}{ }form{ }a
hyperbolic{ }pair.{ }At{ }the{ }\begin{math}\pi\end{math}-half{ }the{ }projection{ }to{ }the{ }core{ }is
the{ }full{ }lattice,{ }while{ }its{ }intersection{ }with{ }the{ }core{ }requires
the{ }last{ }coordinate{ }divisible{ }by{ }\begin{math}\pi\end{math},{ }by{ }canceling{ }the{ }string
coordinate.{ }Thus{ }preservation{ }by{ }an{ }integral{ }core{ }matrix{ }is
equivalent{ }to{ }the{ }last-row{ }congruence{ }\begin{math}\mathnormal{e}^{\mathnormal{t}} \mathnormal{g} \equiv \mathnormal{e}^{\mathnormal{t}} \bmod \pi\end{math}.
The{ }opposite{ }half{ }follows{ }by{ }duality.{ }At{ }stage{ }zero{ }the{ }string
rescaling{ }equals{ }the{ }central{ }\begin{math}\eta_{0}\end{math}{ }times{ }the{ }core{ }rescaling{ }by
\begin{math}\eta_{0}^{-1}\end{math},{ }giving{ }precisely{ }the{ }conjugated{ }principal{ }level
at{ }stage{ }zero.

Finally{ }use{ }\begin{math}\mathnormal{a}{\bf1}_{\mathcal{T}}\end{math}{ }columns{ }of{ }height{ }one,
\begin{math}\mathnormal{w}_{1}-\lfloor(\kappa+\mathnormal{t}+1)/2\rfloor\end{math}{ }of{ }height{ }\begin{math}\kappa\end{math},{ }and
\begin{math}\mathnormal{h}-(\mathnormal{t}+1)\end{math}{ }at{ }larger{ }heights{ }congruent{ }to{ }\begin{math}\kappa \bmod (\mathnormal{t}+1)\end{math}.
Truncate{ }strictly{ }below{ }\begin{math}\mathnormal{n}_{\mathnormal{j}}\end{math}{ }and{ }twist{ }by
\begin{math}\lfloor \mathnormal{n}_{\mathnormal{j}-1}/2\rfloor-\mathnormal{w}_{\mathnormal{j}}\end{math}{ }for{ }\begin{math}\mathnormal{j} > 0\end{math},{ }by{ }zero{ }initially.
At{ }the{ }terminal{ }restriction{ }keep{ }\begin{math}\mathnormal{h}_{2}-(\mathnormal{t}+1)/2\end{math}{ }columns{ }at
each{ }eligible{ }height{ }at{ }least{ }\begin{math}\kappa\end{math}{ }and{ }shorten{ }all{ }others.
These{ }are{ }nonnegative{ }admissible{ }counts{ }because
\begin{math}\mathnormal{a}/\mathnormal{x}_{1}\end{math}{ }dominates{ }every{ }fixed{ }power{ }of{ }\begin{math}\mathnormal{x}\end{math}.
\arithmeticsection{From columns to the two theta chains}
We{ }compare{ }the{ }two{ }theta{ }chains{ }as{ }operators{ }on{ }one{ }space{ }of
columns.{ }The{ }comparison{ }requires{ }the{ }same{ }scalar{ }for{ }every{ }twist,
an{ }integral{ }finite{ }expansion{ }at{ }the{ }specified{ }places,{ }and{ }a{ }bound
at{ }every{ }complex{ }embedding.{ }The{ }local{ }and{ }global{ }identifications
that{ }establish{ }these{ }properties{ }are{ }developed{ }in{ }this{ }calculation
and{ }the{ }next.

\arithmeticsubsection{The finite type and the ramification differences}
Let{ }\begin{math}\mathcal{C}\end{math}{ }be{ }the{ }level-\begin{math}\mathnormal{K}_{0}^{\mathnormal{X}}\end{math}{ }space{ }of{ }definite{ }algebraic{ }forms,
\begin{math}\mathnormal{C} = \dim\mathcal{C}\end{math},{ }and{ }\begin{math}\mathcal{G}\end{math}{ }the{ }product{ }of{ }the{ }chosen{ }residue
groups.{ }If{ }the{ }squarefree{ }label{ }over{ }\begin{math}\mathbb{F}_{\mathnormal{q}}\end{math}{ }has{ }irreducible
degrees{ }\begin{math}\mathnormal{a}_{1},\ldots,\mathnormal{a}_{\mathnormal{l}}\end{math}{ }summing{ }to{ }\begin{math}\mathnormal{r}\end{math},{ }the{ }distinct{ }cuspidal{ }blocks
in Green's parametrization [\bref{40}] induce irreducibly. Multiply the
parabolic{ }index{ }by{ }the{ }cuspidal{ }degrees
\begin{math}\prod_{\mathnormal{i}}\prod_{\mathnormal{j} < \mathnormal{a}_{\mathnormal{i}},\ \mathnormal{j}\geq1}(\mathnormal{q}^{\mathnormal{j}}-1)\end{math}.{ }Cancellation{ }gives{ }(D.3),
\[
 \NumberedFormula{\dim\tau = \frac{\prod_{\mathnormal{j} = 1}^{\mathnormal{r}}(\mathnormal{q}^{\mathnormal{j}}-1)}
                   {\prod_{\mathnormal{i}}(\mathnormal{q}^{\mathnormal{a}_{\mathnormal{i}}}-1)}.}\tag{D.3}
\]
For{ }a{ }two-block{ }radical,{ }the{ }double-coset{ }decomposition{ }of{ }the{ }induced
module{ }annihilates{ }any{ }summand{ }splitting{ }a{ }cuspidal{ }block,{ }by{ }the{ }defining
vanishing{ }of{ }its{ }proper{ }radical{ }invariants.{ }A{ }block{ }size{ }must{ }therefore
be{ }a{ }subset{ }sum{ }of{ }the{ }\begin{math}\mathnormal{a}_{\mathnormal{i}}\end{math}.{ }In{ }particular{ }a{ }primitive{ }label{ }rules{ }out
every{ }proper{ }radical.{ }For{ }a{ }constant{ }term{ }at{ }a{ }local{ }parabolic{ }point,
right{ }translation{ }by{ }the{ }compact{ }part{ }of{ }its{ }radical{ }is{ }absorbed{ }by
a{ }change{ }of{ }unipotent{ }variable.{ }Averaging{ }annihilates{ }that{ }type.
Iwasawa{ }decomposition{ }and{ }compact{ }translation{ }cover{ }the{ }remaining
points.{ }Thus{ }the{ }sum{ }\begin{math}\mathnormal{e}_{0}\end{math}{ }of{ }the{ }approved{ }central{ }projectors{ }selects
cuspidal{ }forms.

At{ }a{ }definite{ }class,{ }finite{ }integrality{ }confines{ }the{ }rational{ }entries{ }to
a{ }fractional{ }lattice{ }and{ }compactness{ }at{ }infinity{ }bounds{ }the{ }entries.
The{ }stabilizer{ }is{ }finite.{ }At{ }an{ }odd{ }chosen{ }prime{ }\begin{math}\mathnormal{p}\end{math}{ }it{ }lies,{ }after
conjugation,{ }in{ }\begin{math}1+pM_{\mathnormal{r}}(\mathbb{Z}_{\mathnormal{p}})\end{math}.{ }For{ }\begin{math}1+\mathnormal{p}^{\mathnormal{a}} \mathnormal{A}\end{math},{ }\begin{math}\mathnormal{a}\geq1\end{math},
\begin{math}\mathnormal{A}\not\equiv0 \bmod \mathnormal{p}\end{math},{ }powers{ }prime{ }to{ }\begin{math}\mathnormal{p}\end{math}{ }preserve{ }the{ }minimum
valuation{ }of{ }the{ }difference{ }from{ }one{ }and{ }the{ }\begin{math}\mathnormal{p}\end{math}th{ }power{ }raises{ }it{ }by
one.{ }There{ }is{ }no{ }nonidentity{ }torsion.{ }This{ }argument{ }still{ }applies{ }after
adjoining{ }the{ }local{ }scalars{ }\begin{math}\mathnormal{z}_{\mathnormal{v}}\end{math}{ }above{ }\begin{math}\pi\end{math}{ }since{ }the{ }chosen{ }primes
are{ }disjoint{ }from{ }\begin{math}\mathnormal{N}\end{math}.{ }The{ }last-row{ }condition{ }then{ }makes{ }the{ }orbit
of{ }those{ }scalars{ }free,{ }of{ }shape{ }\begin{math}(\mathbb{Z}/(\mathnormal{N}-1))^{\mathnormal{f}}\end{math}.

For{ }a{ }cyclic{ }shift{ }\begin{math}\mathnormal{z}\end{math}{ }the{ }coordinate{ }sum{ }splits{ }over{ }every{ }coefficient
ring,{ }and{ }partial{ }sums{ }solve{ }\begin{math}(1-\mathnormal{z})\mathnormal{u} = \mathnormal{v}\end{math}{ }whenever{ }\begin{math}\sum \mathnormal{v}_{\mathnormal{i}} = 0\end{math}.
Tensor{ }the{ }splittings{ }in{ }the{ }\begin{math}\mathnormal{f}\end{math}{ }independent{ }coordinates.{ }This{ }proves
that{ }\begin{math}\mathcal{C}_{\mathrm{ram}} =\operatorname{im}\mathcal{R}\end{math}{ }for
\begin{math}\mathcal{R} = \prod_{\mathnormal{v} \mid \pi}(1-\mathnormal{z}_{\mathnormal{v}})\end{math}{ }is{ }saturated{ }in{ }each{ }local{ }lattice,
and
\begin{displaymath}
 \dim\ker\mathcal{R} = \mathnormal{C}\{1-(1-1/(\mathnormal{N}-1))^{\mathnormal{f}}\} \leq fC/(\mathnormal{N}-1).
\end{displaymath}
Its{ }squared{ }supremum{ }norm{ }costs{ }at{ }most{ }\begin{math}4^{\mathnormal{f}}\end{math}{ }by{ }the{ }triangle{ }inequality.

\arithmeticsubsection{The period scale and the factor of two}
Use{ }\begin{math}\ell_{\mathnormal{d}} = \gamma-\mathnormal{L}'(1,\chi_{\mathnormal{d}})/\mathnormal{L}(1,\chi_{\mathnormal{d}})\end{math},{ }and{ }let{ }\begin{math}\eta_{\mathnormal{D}}\end{math}{ }denote
Dedekind's{ }eta{ }function.{ }The{ }normalization{ }can{ }be{ }derived{ }directly.
For{ }a{ }primitive{ }positive{ }binary{ }form{ }\begin{math}\mathnormal{Q}_{0}\end{math}{ }of{ }discriminant{ }\begin{math}-\mathnormal{d}\end{math}{ }and
shape{ }\begin{math}\tau = \mathnormal{u}+iy\end{math}{ }put
\begin{displaymath}
 \mathnormal{E}_{\tau}(\mathnormal{s}) = \sum_{(\mathnormal{a},\mathnormal{b}) \neq (0,0)}\mathnormal{y}^{\mathnormal{s}}|\mathnormal{a}+\mathnormal{b}\tau|^{-2\mathnormal{s}}.
\end{displaymath}
The{ }full{ }Epstein{ }sum{ }before{ }division{ }by{ }units{ }satisfies
\begin{math}\mathnormal{d}^{\mathnormal{s}/2}\zeta_{\mathnormal{Q}_{0}}(\mathnormal{s}) = 2^{\mathnormal{s}} \mathnormal{E}_{\tau}(\mathnormal{s})\end{math}{ }because{ }the{ }leading{ }coefficient
of{ }the{ }form{ }is{ }\begin{math}\sqrt{\mathnormal{d}}/(2\mathnormal{y})\end{math}.{ }Separating{ }\begin{math}\mathnormal{b} = 0\end{math}{ }and{ }using{ }Poisson
summation{ }in{ }\begin{math}\mathnormal{a}\end{math}{ }for{ }\begin{math}\mathnormal{b}\neq0\end{math}{ }gives{ }the{ }two{ }constant{ }Fourier{ }terms
\begin{displaymath}
 2\zeta(2\mathnormal{s})\mathnormal{y}^{\mathnormal{s}}+
 2\sqrt{\pi}\,\frac{\Gamma(\mathnormal{s}-1/2)}{\Gamma(\mathnormal{s})}
                   \zeta(2\mathnormal{s}-1)\mathnormal{y}^{1-\mathnormal{s}}.
\end{displaymath}
Indeed{ }the{ }zero{ }transform{ }of{ }\begin{math}(\mathnormal{t}^{2}+\mathnormal{b}^{2}\mathnormal{y}^{2})^{-\mathnormal{s}}\end{math}{ }is{ }the{ }beta{ }integral.
At{ }\begin{math}\mathnormal{s} = 1\end{math}{ }the{ }transform{ }at{ }\begin{math}\mathnormal{k}\neq0\end{math}{ }is
\begin{math}\pi \mathnormal{e}^{-2\pi|kb|\mathnormal{y}}/(|\mathnormal{b}|\mathnormal{y})\end{math}.{ }Passing{ }to{ }\begin{math}\mathnormal{s} = 1\end{math}{ }for{ }these{ }terms{ }is
justified{ }by{ }shifting{ }the{ }integration{ }line{ }by{ }\begin{math}|\mathnormal{b}|\mathnormal{y}/2\end{math}{ }toward{ }the
decaying{ }half-plane,{ }giving{ }a{ }summable{ }exponential{ }bound{ }locally{ }at
one.{ }Summing{ }over{ }both{ }signs{ }gives
\begin{math}-4\pi\sum_{\mathnormal{k}\geq1}\log|1-\mathnormal{e}^{2\pi \mathnormal{i} \mathnormal{k}\tau}|\end{math}.
Using{ }\begin{math}\Gamma'/\Gamma(1/2)-\Gamma'/\Gamma(1) = -2\log 2\end{math}{ }and{ }the
eta{ }product{ }yields
\begin{displaymath}
 \mathnormal{E}_{\tau}(\mathnormal{s}) = \frac{\pi}{\mathnormal{s}-1}
       +\pi\{2\gamma-\log4-\log(\mathnormal{y}|\eta_{\mathnormal{D}}(\tau)|^{4})\}+\mathnormal{O}(\mathnormal{s}-1).
\end{displaymath}
Consequently{ }the{ }finite{ }part{ }of{ }\begin{math}\mathnormal{d}^{\mathnormal{s}/2}\zeta_{\mathnormal{Q}_{0}}(\mathnormal{s})\end{math}{ }is
\begin{displaymath}
 2\pi\{2\gamma-\log2-\log(\mathnormal{y}|\eta_{\mathnormal{D}}(\tau)|^{4})\}.
\end{displaymath}
Indeed,{ }\begin{math}2^{\mathnormal{s}} = 2+2(\mathnormal{s}-1)\log2+\mathnormal{O}((\mathnormal{s}-1)^{2})\end{math}.{ }Multiplication
by{ }the{ }polar{ }term{ }adds{ }\begin{math}2\pi\log2\end{math}{ }to{ }the{ }finite{ }part.{ }Thus{ }the
logarithm{ }in{ }the{ }braces{ }changes{ }from{ }\begin{math}-\log4\end{math}{ }to{ }\begin{math}-\log2\end{math}.

Dividing{ }by{ }\begin{math}\mathnormal{d}^{\mathnormal{s}/2}|\mathcal{O}_{\mathnormal{K}}^{\times}|\end{math}{ }subtracts
\begin{math}\tfrac{1}{2}\log \mathnormal{d}\end{math}{ }from{ }the{ }constant-to-residue{ }ratio.{ }All{ }classes{ }have
the{ }same{ }residue.{ }Their{ }sum{ }is{ }\begin{math}\zeta(\mathnormal{s})\mathnormal{L}(\mathnormal{s},\chi_{\mathnormal{d}})\end{math},{ }so{ }the{ }mean{ }ratio
is{ }\begin{math}\gamma+\mathnormal{L}'(1,\chi_{\mathnormal{d}})/\mathnormal{L}(1,\chi_{\mathnormal{d}})\end{math}.{ }It{ }follows{ }that
\begin{displaymath}
 \operatorname{mean}_{\mathrm{classes}}\log(4\pi \mathnormal{y}|\eta_{\mathnormal{D}}(\tau)|^{4})
    = \ell_{\mathnormal{d}}+\log(2\pi/\sqrt{\mathnormal{d}}).
\end{displaymath}
For{ }the{ }algebraic
differential,{ }\begin{math}|\Delta|^{1/6}\operatorname{area}/\pi
= 4\pi \mathnormal{y}|\eta_{\mathnormal{D}}(\tau)|^{4}\end{math}.{ }If{ }the{ }conjugate{ }lattices{ }are
\begin{math}\Lambda_{\mathnormal{c}} = \mathnormal{u}_{\mathnormal{c}}\mathfrak{d}_{\mathnormal{c}}\Lambda\end{math}{ }with{ }\begin{math}\prod_{\mathnormal{c}}\mathfrak{d}_{\mathnormal{c}} = (1)\end{math},
then{ }\begin{math}\mathnormal{u}_{0}^{12\mathnormal{h}_{\mathnormal{K}}} = \prod_{\mathnormal{c}} \mathnormal{u}_{\mathnormal{c}}^{12}\Delta_{\mathnormal{c}}\end{math}{ }realizes{ }this{ }geometric
mean.{ }Indeed{ }norms{ }of{ }the{ }ideals{ }cancel{ }in{ }the{ }product.{ }The{ }two
directions{ }of{ }the{ }isogeny{ }differentials{ }give{ }integrality{ }of
\begin{math}\prod \mathnormal{u}_{\mathnormal{c}}\end{math}{ }and{ }its{ }inverse{ }by{ }multiplying{ }the{ }corresponding{ }fractional
ideals.{ }Here{ }one{ }uses{ }the{ }good{ }marked{ }models{ }and{ }the{ }CM{ }class{ }action
[\bref{67}]. With \begin{math}\mathnormal{A}_{\sigma}\end{math} the conjugate area and the finite character
normalization{ }\begin{math}|\sigma(\mathnormal{s}_{0})|^{2} =\operatorname{rd}_{\mathnormal{E}}/\sqrt{\mathnormal{d}}\end{math},{ }the
transported{ }scale{ }therefore{ }satisfies
\begin{displaymath}
 |\mathnormal{t}_{\sigma}|^{2}
 = \frac{\pi|\sigma(\mathnormal{s}_{0})|^{2}}{\mathnormal{A}_{\sigma}|\sigma(\mathnormal{u}_{0})|^{2}}
 = \frac{\operatorname{rd}_{\mathnormal{E}}}{2\pi \mathnormal{e}^{\ell_{\mathnormal{d}}}} = \Omega^{-1}.
\end{displaymath}

\arithmeticsubsection{The arithmetic vacuum and the terminal branch}
Here{ }are{ }the{ }bounds{ }obtainable{ }from{ }the{ }marked-section{ }construction.
For{ }the{ }cubic{ }\begin{math}\mathnormal{y}^{2}+\mathnormal{a}_{1}xy = \mathnormal{x}^{3}+\mathnormal{x}\end{math}{ }its{ }discriminant{ }is{ }\begin{math}\mathnormal{a}_{1}^{4}-64\end{math}.
The{ }\begin{math}\mathnormal{j}\end{math}-invariant{ }is{ }\begin{math}(\mathnormal{a}_{1}^{4}-48)^{3}/(\mathnormal{a}_{1}^{4}-64)\end{math}.{ }Integrality{ }of{ }the
CM{ }invariant{ }implies{ }integrality{ }of{ }\begin{math}\mathnormal{a}_{1}\end{math}{ }and{ }excludes{ }bad{ }reduction
at{ }odd{ }primes.{ }At{ }two,{ }on{ }a{ }good{ }model{ }after{ }extension,{ }the{ }split
CM{ }action{ }on{ }the{ }two-torsion{ }gives{ }two{ }factors{ }of{ }rank{ }two.{ }Exactly
one{ }is{ }etale{ }since{ }the{ }tangent{ }dimensions{ }add{ }to{ }one.{ }A{ }marking{ }with
both{ }components{ }nonzero{ }stays{ }away{ }from{ }the{ }origin{ }on{ }reduction.
Moving{ }it{ }to{ }\begin{math}(0,0)\end{math}{ }gives{ }\begin{math}\mathnormal{y}^{2}+\mathnormal{A}_{1}xy = \mathnormal{x}^{3}+\mathnormal{A}_{2}\mathnormal{x}^{2}+\mathnormal{A}_{4}\mathnormal{x}\end{math}{ }with{ }\begin{math}\mathnormal{A}_{4}\end{math}
a{ }unit{ }by{ }the{ }discriminant{ }formula.{ }Removing{ }\begin{math}\mathnormal{A}_{2}\end{math}{ }by{ }an{ }integral
quadratic{ }root{ }and{ }scaling{ }by{ }an{ }integral{ }fourth{ }root{ }of{ }\begin{math}\mathnormal{A}_{4}\end{math}
gives{ }the{ }stated{ }unit{ }discriminant{ }also{ }at{ }two.

For{ }the{ }reduced{ }sigma{ }and{ }even{ }marked{ }section{ }write{ }\begin{math}\mathnormal{u} = \mathnormal{s}_{\Lambda}(\mathnormal{z})\end{math},
\begin{math}\mathnormal{v} = \theta(\mathnormal{z})\end{math},{ }\begin{math}\mathnormal{H}(\mathnormal{z}) = \max(|\mathnormal{u}|_{\mathnormal{p}},|\mathnormal{v}|_{\mathnormal{p}})\end{math}.{ }The{ }duplication{ }formulas
derived{ }from{ }the{ }marked{ }germs{ }in{ }D.4.1{ }have{ }outputs{ }\begin{math}\mathnormal{v}^{4}-\mathnormal{u}^{4}\end{math}{ }and,{ }for{ }the{ }square{ }of{ }the{ }odd{ }output,
\begin{math}(uv)^{2}(4(\mathnormal{v}^{4}+\mathnormal{u}^{4})+\mathnormal{a}_{1}^{2}\mathnormal{u}^{2}\mathnormal{v}^{2})\end{math}.{ }Normalize{ }by{ }\begin{math}\mathnormal{H}\end{math}.{ }If{ }both{ }outputs
drop,{ }the{ }residues{ }satisfy{ }\begin{math}\mathnormal{U}^{4} = \mathnormal{V}^{4}\neq0\end{math}{ }and
\begin{math}8+\mathnormal{a}_{1}^{2}(\mathnormal{U}/\mathnormal{V})^{2} = 0\end{math},{ }contradicting{ }the{ }unit{ }discriminant.
Thus{ }\begin{math}\mathnormal{H}(2\mathnormal{z}) = \mathnormal{H}(\mathnormal{z})^{4}\end{math}.{ }For{ }a{ }torsion{ }translate{ }\begin{math}\mathnormal{y}\end{math}{ }let
\begin{math}\mathnormal{M}_{\mathnormal{y}} = \sup_{\mathnormal{z}}|\mathnormal{A}_{\mathnormal{y}}(\mathnormal{z})|_{\mathnormal{p}}\mathnormal{H}(\mathnormal{z}+\mathnormal{y})/\mathnormal{H}(\mathnormal{z})\end{math}{ }with{ }the{ }reduced{ }translation
factor{ }of{ }D.4.1.{ }Finiteness{ }follows{ }by{ }raising{ }to{ }an{ }even{ }multiple{ }of
the{ }torsion{ }order{ }and{ }expanding{ }in{ }the{ }pole{ }basis{ }at{ }the{ }marking.
The{ }degree-three{ }generator{ }\begin{math}\mathnormal{G}\end{math}{ }satisfies
\begin{math}\mathnormal{G}^{2}+\mathnormal{a}_{1}\mathnormal{u}^{2}vG = \mathnormal{u}^{6}+\mathnormal{u}^{2}\mathnormal{v}^{4}\end{math},{ }hence{ }\begin{math}|\mathnormal{G}|_{\mathnormal{p}} \leq \mathnormal{H}^{3}\end{math}.
Now{ }\begin{math}\mathnormal{M}_{2\mathnormal{y}} = \mathnormal{M}_{\mathnormal{y}}^{4}\end{math}{ }since{ }doubling{ }is{ }onto.{ }The{ }orbit{ }is{ }finite
modulo{ }periods,{ }so{ }\begin{math}\mathnormal{M}_{\mathnormal{y}} = 1\end{math}.{ }In{ }particular{ }the{ }translated{ }constant
terms{ }are{ }integral.{ }Algebraic{ }transport{ }of{ }the{ }germs{ }uses{ }the{ }deeper
torsion lifts in the Mumford functions [\bref{8}], not merely equality of
the{ }complex{ }norms.

For{ }\begin{math}\nu = \mathnormal{N}_{1}\end{math},{ }the{ }\begin{math}\nu\end{math}{ }cyclic{ }Fourier{ }rows{ }in{ }the{ }product
of{ }the{ }translated{ }sections{ }pull{ }the{ }elliptic{ }metrics{ }back,{ }with{ }multiplicity{ }\begin{math}\nu\end{math},{ }to
the{ }Fock{ }metric{ }by{ }character{ }orthogonality.{ }Given{ }the{ }multiplier
identification, Mumford's theta-group theorem [\bref{75}] gives the
translation{ }basis{ }indexed{ }by{ }\begin{math}\nu^{-1}\mathnormal{L}/\mathnormal{L}\end{math}.{ }Project{ }a{ }translate{ }with
nonzero{ }vacuum{ }coefficient{ }by{ }the{ }unnormalized{ }character{ }sum{ }over
\begin{math}\mathnormal{L}/\nu \mathnormal{L}\end{math}.{ }This{ }avoids{ }a{ }denominator.{ }The{ }resulting{ }multiple{ }\begin{math}\mathnormal{c}_{\mathnormal{s}} \mathnormal{v}_{0}\end{math}
is{ }nonzero{ }and{ }its{ }finite{ }evaluations{ }are{ }sums{ }of{ }\begin{math}\nu^{2\mathnormal{f}}\end{math}{ }terms
with{ }\begin{math}\nu^{2}\end{math}{ }integral{ }elliptic{ }factors{ }each.{ }Compactness{ }on{ }the
finitely{ }many{ }conjugate{ }marked{ }curves{ }supplies{ }a{ }bound{ }\begin{math}\mathnormal{B}_{\mathnormal{d}}\end{math}{ }per
factor.{ }The{ }total{ }is{ }at{ }most
\begin{math}\exp((2+\log \mathnormal{B}_{\mathnormal{d}})\nu^{2})\end{math}{ }since{ }\begin{math}\mathnormal{f} \leq \nu\end{math}.

For{ }a{ }self-dual{ }lattice{ }\begin{math}\mathnormal{L}\end{math}{ }the{ }probability{ }average{ }on{ }\begin{math}gL\end{math}{ }sends
\begin{math}\mathnormal{v}_{0}\end{math}{ }to{ }the{ }mean{ }of{ }the{ }normalized{ }translates{ }over{ }\begin{math}gL/(\mathnormal{L} \cap gL)\end{math}.
Only{ }the{ }identity{ }coset{ }pairs{ }with{ }\begin{math}\mathnormal{v}_{0}\end{math},{ }by{ }the{ }nontrivial{ }commutator
of{ }every{ }other{ }coset{ }with{ }some{ }element{ }of{ }\begin{math}\mathnormal{L}\end{math}.{ }Thus{ }the{ }squared{ }norm
of{ }this{ }projection{ }is{ }\begin{math}\|\mathnormal{v}_{0}\|^{2}/[gL:\mathnormal{L} \cap gL]\end{math}.{ }Unitarity{ }fixes
the{ }modulus{ }of{ }the{ }compensating{ }scalar.{ }Its{ }phase{ }needs{ }the{ }chosen
Weil{ }splitting.{ }For{ }the{ }action{ }on{ }marked{ }germs{ }use{ }the{ }rational
translation{ }functions{ }of{ }D.4.1,{ }followed{ }by{ }the{ }lattice{ }intertwiner
of{ }D.4.2.{ }On{ }the{ }centre{ }the{ }scalar{ }commutator{ }is{ }a{ }root{ }of{ }unity.
An{ }automorphism{ }\begin{math}\sigma\end{math}{ }raises{ }it{ }to{ }the{ }cyclotomic{ }power.
At{ }each{ }finite{ }place{ }the{ }alternating{ }form{ }is{ }a{ }trace{ }of{ }a
skew-Hermitian{ }form.{ }Simultaneously{ }scaling{ }both{ }arguments{ }by
\begin{math}\beta_{\sigma}\end{math}{ }therefore{ }scales{ }the{ }form{ }by
\begin{math}\beta_{\sigma}\bar{\beta}_{\sigma}\end{math}.{ }For{ }the{ }actual{ }torsion{ }action{ }the{ }determinant{ }of{ }the{ }two-dimensional
map{ }in{ }the{ }norm-one{ }ideal{ }frames{ }of{ }D.4.1{ }gives
\begin{math}\beta_{\sigma}\bar{\beta}_{\sigma} = \chi_{\mathrm{cyc}}(\sigma)\end{math}.
The{ }remaining{ }scalar{ }in{ }the Weil torsion transformation law{ }has{ }absolute{ }value{ }one.{ }Poisson
summation{ }over{ }the{ }difference{ }of{ }two{ }rational{ }positions{ }gives{ }the rational-difference Poisson identity
with{ }conjugation{ }on{ }the{ }first{ }factor.{ }For{ }a{ }moved{ }vacuum{ }the{ }resulting
squared{ }absolute{ }value{ }is{ }bounded{ }by{ }a{ }Gaussian{ }lattice{ }sum.{ }The{ }inverse
different{ }makes{ }the{ }trace{ }of{ }the{ }squared{ }length{ }of{ }each{ }nonzero
difference{ }a{ }positive{ }integer.{ }Packing{ }disjoint{ }balls{ }of{ }radius{ }\begin{math}1/2\end{math}
in{ }dimension{ }\begin{math}2fr_{0}\end{math}{ }and{ }summing{ }Gaussian{ }shells{ }gives{ }(D.4){ }in{ }the{ }form
\[
 \NumberedFormula{\exp\{\mathnormal{O}_{\mathnormal{d}}((\nu \mathnormal{r}_{0}+1)^{2})+\|\mathnormal{Z}\|^{2}/2\}.}\tag{D.4}
\]
The{ }bound{ }uses{ }the{ }same{ }finite{ }translations{ }and{ }scale{ }at{ }every{ }stage.

For{ }terminal{ }restriction,{ }exterior{ }contraction{ }of{ }a{ }shortened{ }column
has{ }norm{ }at{ }most{ }one.{ }If{ }\begin{math}\mathnormal{C}_{\mu}\end{math}{ }is{ }the{ }integral{ }straightening{ }matrix
[\bref{2}], \begin{math}\mathnormal{G} = \mathnormal{C}_{\mu}^{\mathnormal{t}}\mathnormal{C}_{\mu}\end{math} and \begin{math}\mathnormal{B}\end{math} the Fischer matrix, invariance on the
irreducible{ }compact{ }type{ }gives{ }\begin{math}GBG = \mathnormal{H}_{\mu} \mathnormal{G}\end{math}{ }by{ }evaluation{ }on{ }the
highest{ }vector.{ }Thus{ }\begin{math}\mathnormal{H}_{\mu} \mathnormal{G}^{-1} = \mathnormal{B}\end{math}{ }is{ }integral.{ }In{ }the{ }subspace
of{ }maximal{ }first{ }\begin{math}\kappa-1\end{math}{ }weights{ }those{ }entries{ }occur{ }in{ }every
eligible{ }exterior{ }factor,{ }so{ }deleting{ }them{ }reduces{ }orthogonal
projection{ }to{ }the{ }tail{ }diagram.{ }This{ }follows{ }on{ }flags{ }by{ }eliminating
the{ }leading{ }square{ }block,{ }then{ }by{ }polynomial{ }continuation.{ }To{ }put{ }a
general{ }flag{ }in{ }this{ }position{ }clear{ }its{ }last{ }row{ }after{ }the{ }first
column{ }by{ }\begin{math}\mathnormal{Y}_{\mathnormal{i}} \mapsto \mathnormal{Y}_{*,1}\mathnormal{Y}_{\mathnormal{i}}-\mathnormal{Y}_{*,\mathnormal{i}}\mathnormal{Y}_{1}\end{math}{ }for{ }\begin{math}\mathnormal{i} > 1\end{math}.
The{ }common{ }power{ }of{ }\begin{math}\mathnormal{Y}_{*,1}\end{math}{ }cancels{ }coefficientwise.{ }Standard
products{ }have{ }a{ }triangular{ }array{ }of{ }distinct{ }monic{ }leading{ }terms,
so{ }integrality{ }on{ }the{ }polynomial{ }coefficients{ }gives{ }integrality{ }in
evaluation{ }coordinates.{ }For{ }at{ }most{ }\begin{math}\mathnormal{J}\end{math}{ }tail{ }boxes{ }the{ }factorial
weight{ }and{ }the{ }square{ }of{ }the{ }sum{ }of{ }absolute{ }coefficients{ }give
\begin{math}\mathnormal{H}_{\mathrm{tail}} \leq (\mathnormal{J}!)^{3}\end{math}.{ }The{ }extra{ }line{ }has{ }exponent
\begin{math}\mathnormal{b}_{\tau} = \mathnormal{e}_{\mathnormal{m}}(\tau)+\sum_{\mathnormal{h}}\gamma_{\tau,\mathnormal{h}}\end{math},{ }where{ }\begin{math}\gamma\end{math}{ }counts
shortenings.{ }Its{ }finite{ }gauge{ }is{ }canceled{ }in{ }absolute{ }value{ }by
\begin{math}\tau(\bar{\pi})^{-\mathnormal{b}_{\tau}}\end{math}{ }at{ }the{ }adapted{ }frame.{ }As
\begin{math}\mathnormal{b}_{\tau} \geq \mathnormal{a}{\bf1}_{\tau \in \mathcal{T}}-2\mathnormal{b}\end{math}{ }and
\begin{math}|\tau(\pi)|^{2} = \mathnormal{N}\end{math},{ }the{ }logarithmic{ }squared{ }cost{ }is{ }at{ }most
\begin{displaymath}
 -Ta\log \mathnormal{N}+2fb\log \mathnormal{N}+6\mathnormal{J}\log\max(1,\mathnormal{J}).
\end{displaymath}

\arithmeticsubsection{The real Bessel vector and the common seed}
Work{ }at{ }one{ }real{ }place.{ }Put{ }\begin{math}\mathnormal{S} = UH\end{math}{ }with{ }\begin{math}\mathnormal{H} = \mathnormal{U}(\mathnormal{X}_{0})\end{math}{ }of{ }mass{ }one.
Use{ }Lebesgue{ }measure{ }in{ }the{ }free{ }unipotent{ }coordinates{ }and{ }the
compact-dual{ }measure{ }on{ }\begin{math}\mathnormal{G}_{1}\end{math}{ }with{ }total{ }mass{ }one.{ }The{ }real{ }representation{ }input
is{ }the{ }lowest-line{ }coefficient{ }\begin{math}\mathnormal{m}_{\lambda}\end{math}{ }of{ }the{ }discrete{ }series
with{ }compact{ }weight{ }\begin{math}\Lambda = \lambda+\rho_{\mathnormal{G}}-2\rho_{\mathnormal{K}}\end{math}.{ }The
identification{ }by{ }cohomological{ }induction{ }and{ }Sun's{ }compression
formula{ }uses [\bref{79}, \bref{92}, \bref{6}, \bref{87}].{ }Here{ }is{ }the{ }decay{ }calculation{ }from{ }(D.5).
For{ }positive{ }\begin{math}\mathnormal{z} \in \mathnormal{U}(\mathnormal{p},\mathnormal{q})\end{math}{ }one{ }has{ }\begin{math}\mathnormal{z}^{-1} = JzJ\end{math},{ }\begin{math}\det \mathnormal{z} = 1\end{math},
so{ }complementary{ }principal{ }minors{ }coincide.{ }Write{ }\begin{math}\mu = \lambda+\rho_{\mathnormal{G}}\end{math}
and{ }choose{ }an{ }integer{ }\begin{math}\mathnormal{c} > 0\end{math}{ }no{ }larger{ }than{ }the{ }least{ }opposite-sign
gap.{ }In{ }the{ }level{ }sets{ }\begin{math}\mathnormal{S}_{\mathnormal{i}} = \{\mu_{\mathnormal{j}} \geq \mathnormal{i}\}\end{math}{ }and{ }\begin{math}\mathnormal{T}_{\mathnormal{i}} = \{\mu_{\mathnormal{j}}+\mathnormal{c} \geq \mathnormal{i}\}\end{math}
the{ }difference{ }\begin{math}\mathnormal{Y}_{\mathnormal{i}} = \mathnormal{T}_{\mathnormal{i}}\setminus \mathnormal{S}_{\mathnormal{i}}\end{math}{ }lies{ }in{ }a{ }single{ }sign{ }block.
The{ }principal{ }determinant{ }inequality{ }on{ }\begin{math}\mathnormal{T}_{\mathnormal{i}},\mathnormal{S}_{\mathnormal{i}}^{\mathnormal{c}}\end{math}{ }gives
\begin{math}\Delta_{\mathnormal{Y}_{\mathnormal{i}}} \leq \Delta_{\mathnormal{T}_{\mathnormal{i}}}\Delta_{\mathnormal{S}_{\mathnormal{i}}}\end{math}.{ }In{ }each{ }residue{ }class
modulo{ }\begin{math}\mathnormal{c}\end{math}{ }these{ }differences{ }partition{ }the{ }indices.{ }Multiplying{ }over
cuts{ }gives
\[
 \NumberedFormula{|\det \mathnormal{D}(\mathnormal{z})|^{\mathnormal{c}} \leq \mathnormal{M}_{-\mu}(\mathnormal{z})^{2} ,}\tag{D.5}
\]
where{ }\begin{math}\mathnormal{D}\end{math}{ }is{ }the{ }block{ }diagonal{ }part{ }and{ }\begin{math}\mathnormal{M}\end{math}{ }the{ }product{ }of{ }threshold
minors{ }including{ }the{ }determinant{ }power.{ }Apply{ }this{ }inside{ }(D.5){ }and
use{ }compact{ }orthogonality.{ }For{ }\begin{math}\mathnormal{g}\end{math}{ }in{ }the{ }full{ }group,{ }polar
decomposition,{ }\begin{math}\mathnormal{D}^{*}\mathnormal{D} = 1+(\mathnormal{g}-\mathnormal{D})^{*}(\mathnormal{g}-\mathnormal{D})\end{math}{ }and{ }reciprocal{ }singular{ }values
then{ }give
\begin{displaymath}
 |\mathnormal{m}_{\lambda}(\mathnormal{g})|^{4} \leq (1+\|\mathnormal{g}-\mathnormal{D}\|_{\mathnormal{F}}^{2})^{-\mathnormal{c}},\qquad
 |\mathnormal{m}_{\lambda}(\mathnormal{g})|\leq (2/\|\mathnormal{g}\|)^{\mathnormal{c}}.
\end{displaymath}
For{ }a{ }proper{ }subgroup{ }embedding{ }\begin{math}\mathnormal{j}\end{math},{ }pack{ }the{ }set
\begin{math}\|\mathnormal{j}(\mathnormal{s})\mathnormal{g}\|\leq \mathnormal{R}\end{math}{ }in{ }ambient{ }real{ }dimension{ }\begin{math}2\mathnormal{r}^{2}\end{math}{ }using{ }centers
separated{ }by{ }\begin{math}1/\mathnormal{R}\end{math}.{ }Since{ }inverses{ }have{ }the{ }same{ }operator{ }norm,
each{ }covering{ }ball{ }pulls{ }back{ }into{ }a{ }right{ }translate{ }of{ }the
identity{ }ball{ }of{ }radius{ }one.{ }Its{ }Haar{ }mass{ }\begin{math}\mathnormal{V}_{1}\end{math}{ }therefore{ }gives
the{ }bound{ }\begin{math}(1+2\mathnormal{R}^{2})^{2\mathnormal{r}^{2}}\mathnormal{V}_{1}\end{math}.{ }Integration{ }against
\begin{math}\mathnormal{a}2^{\mathnormal{a}}\mathnormal{R}^{-\mathnormal{a}-1}\end{math}{ }for{ }\begin{math}\mathnormal{a}\geq8\mathnormal{r}^{2}+1\end{math}{ }proves{ }the radial covering-ball integral.
Thus{ }the{ }vector
\begin{displaymath}
 \mathnormal{Y}(\mathnormal{y}) = \int_{\mathnormal{S}} \mathnormal{m}_{\lambda}(\mathnormal{x}_{0}^{-1}sy)\mathnormal{e}^{-\phi(\mathnormal{s})}
                \rho_{\mathnormal{H}}(\mathnormal{h}_{\mathnormal{s}}^{-1})\mathnormal{v}_{0}\,ds,\qquad
 \phi(\mathnormal{s}) = \sigma(\mathnormal{s})-\overline{\sigma(\mathnormal{s})}
\end{displaymath}
is{ }bounded,{ }integrable{ }modulo{ }\begin{math}\mathnormal{U}\end{math}{ }by{ }unfolding,{ }and{ }has{ }the{ }required
left{ }transformations{ }by{ }substitution.{ }The{ }right{ }reproducer{ }is
\begin{math}\delta\overline{\mathnormal{m}_{\lambda}}\end{math},{ }with
\begin{math}\delta^{-1} = \int|\mathnormal{m}_{\lambda}|^{2}\end{math}.{ }Schur{ }orthogonality{ }gives{ }the Schur reproducing relation.

The{ }choice{ }of{ }\begin{math}\mathnormal{x}_{0}\end{math}{ }addresses{ }possible{ }cancellation.{ }Put
\begin{math}\mathnormal{n}_{0} = \rho+1\end{math}{ }for{ }the{ }half-length{ }parameter{ }in{ }this{ }calculation,{ }and{ }let
\begin{math}0 > \mathnormal{t}_{0} > \cdots > \mathnormal{t}_{2\mathnormal{n}_{0}-1}\end{math}{ }be{ }the{ }nonzero-block{ }entries{ }of{ }\begin{math}\Lambda\end{math}
minus{ }the{ }column{ }exponent{ }\begin{math}\mathnormal{a}_{\mathnormal{v}}\end{math}.{ }For
\begin{math}\mathnormal{P}(\mathnormal{X}) = \mathnormal{X}\prod_{\mathnormal{i}}(\mathnormal{X}-\mathnormal{t}_{\mathnormal{i}})\end{math}{ }put{ }\begin{math}\mathnormal{c}_{\mathnormal{i}}^{2} = |\mathnormal{P}'(\mathnormal{t}_{\mathnormal{i}})|\end{math},
\begin{math}\mathnormal{c}_{*}^{2} = \mathnormal{P}'(0)\end{math}.{ }Comparing{ }leading{ }terms{ }in{ }Lagrange{ }interpolation{ }gives
\begin{displaymath}
 \sum_{\mathnormal{i}}(-1)^{\mathnormal{i}}\mathnormal{t}_{\mathnormal{i}}^{\mathnormal{j}}/\mathnormal{c}_{\mathnormal{i}}^{2} =
 \begin{cases}
 \mathnormal{c}_{*}^{-2}&\mathnormal{j} = 0,\\
 0&0 < \mathnormal{j} < 2\mathnormal{n}_{0},\\
 -1&\mathnormal{j} = 2\mathnormal{n}_{0} .
 \end{cases}
\end{displaymath}
Thus{ }\begin{math}(\mathnormal{c}_{*}/\mathnormal{c}_{\mathnormal{i}})_{\mathnormal{i}}\end{math}{ }is{ }a{ }unit{ }positive{ }vector{ }orthogonal{ }to
\begin{math}\mathnormal{V}_{\mathnormal{j}} = (\mathnormal{t}_{\mathnormal{i}}^{\mathnormal{j}+1}/\mathnormal{c}_{\mathnormal{i}})_{\mathnormal{i}}\end{math}{ }for{ }\begin{math}0 \leq \mathnormal{j} \leq \rho\end{math}.{ }These{ }\begin{math}\mathnormal{V}_{\mathnormal{j}}\end{math}{ }have
zero{ }pairings{ }for{ }index{ }sum{ }below{ }\begin{math}2\rho\end{math}{ }and{ }pairing{ }\begin{math}-1\end{math}{ }at{ }equality.
Witt{ }extension{ }maps{ }this{ }partial{ }frame{ }to{ }the{ }prescribed{ }one.{ }On{ }it
\begin{math}\Lambda \mathnormal{V}_{\mathnormal{j}} = \mathnormal{a}_{\mathnormal{v}}\mathnormal{V}_{\mathnormal{j}}+\mathnormal{V}_{\mathnormal{j}+1}\end{math}{ }for{ }\begin{math}\mathnormal{j} < \rho\end{math}.{ }The{ }reflected{ }shifts{ }give
the{ }negative{ }conjugate{ }simple-root{ }sum.{ }This{ }proves
the interpolating Witt-frame trace identity{ }with{ }\begin{math}\mathnormal{g}_{\mathnormal{s}}\end{math}{ }the{ }conjugated{ }row{ }and{ }\begin{math}\mathnormal{h}_{\mathnormal{s}}\end{math}{ }the{ }core{ }projection.
Taking{ }finite{ }differences{ }of{ }the{ }identity{ }at{ }powers{ }of{ }\begin{math}\mathnormal{s}\end{math}{ }annihilates
every{ }higher{ }power{ }of{ }\begin{math}(\mathnormal{g}_{\mathnormal{s}}-1,\mathnormal{h}_{\mathnormal{s}}-1)\end{math}{ }in{ }the{ }trace{ }difference.
Near{ }one{ }the{ }logarithmic{ }phase{ }difference{ }is{ }therefore{ }exactly
\begin{math}\phi(\mathnormal{s})\end{math}.

A{ }quantitative{ }local{ }estimate{ }is{ }essential.{ }For{ }a{ }threshold{ }projection
\begin{math}\mathnormal{P}\end{math}{ }and{ }\begin{math}\mathnormal{A}_{1},\mathnormal{A}_{2},\mathnormal{A}_{3}\end{math}{ }equal{ }to{ }the{ }negatives{ }of{ }the{ }within-sign{ }lower
part{ }of{ }\begin{math}\mathnormal{Z} = \log \mathnormal{g}\end{math},{ }\begin{math}\mathnormal{Z}\end{math}{ }itself,{ }and{ }the{ }negative{ }upper{ }part,
respectively,{ }the{ }quadratic{ }term{ }of
\begin{math}\log\det(1+\mathnormal{P}(\prod \mathnormal{e}^{\mathnormal{A}_{\mathnormal{i}}}-1))\end{math}{ }is
\begin{displaymath}
 \tfrac{1}{2}\sum_{\mathnormal{i}}\operatorname{tr}(PA_{\mathnormal{i}}(1-\mathnormal{P})\mathnormal{A}_{\mathnormal{i}})
  +\sum_{\mathnormal{i} < \mathnormal{j}}\operatorname{tr}(PA_{\mathnormal{i}}(1-\mathnormal{P})\mathnormal{A}_{\mathnormal{j}}).
\end{displaymath}
For{ }\begin{math}\mathnormal{P}\end{math}{ }cutting{ }\begin{math}-\mu\end{math},{ }opposite{ }signs{ }give{ }the{ }positive{ }term
\begin{math}|\mathnormal{Z}_{ij}|^{2}/2\end{math}{ }directly.{ }Equal{ }signs{ }reverse{ }the{ }coefficient{ }and
\begin{math}\mathnormal{Z}_{ji} = -\overline{\mathnormal{Z}_{ij}}\end{math}{ }reverses{ }it{ }back.{ }Summing{ }yields
\begin{math}\mathnormal{q}_{\mathnormal{g}} = \tfrac{1}{4}\sum|\mu_{\mathnormal{i}}-\mu_{\mathnormal{j}}||\mathnormal{Z}_{ij}|^{2}\end{math}.{ }Since{ }the dephased quadratic oscillation bound{ }and{ }its{ }compact{ }version{ }hold{ }after{ }the{ }common
zero-weight{ }rotation,{ }each{ }dephased{ }factor{ }has{ }error{ }at{ }most
\begin{math}\mathnormal{e}^{-\mathnormal{q}}/10+\mathnormal{e}^{-100\mathnormal{T}_{0}}\end{math}{ }with{ }\begin{math}\mathnormal{T}_{0} = (\mathnormal{r}+\mathnormal{k})^{2}\log(\mathnormal{b}^{3})\end{math}.{ }Their{ }product
differs{ }from{ }the{ }real{ }Gaussian{ }product{ }by{ }at{ }most{ }\begin{math}0.21\end{math}{ }times{ }that
product{ }plus{ }\begin{math}3.2\mathnormal{e}^{-100\mathnormal{T}_{0}}\end{math}.{ }Away{ }from{ }the{ }small{ }off-sign{ }region
the{ }first{ }decay{ }bound{ }applies.{ }In{ }the{ }notation{ }\begin{math}\mathnormal{B} = \mathnormal{b}^{3}\end{math},{ }\begin{math}\mathnormal{q}_{0} = (\mathnormal{r}+\mathnormal{k})^{2}\end{math},
\begin{math}\vartheta(\mathnormal{s}) = \mathnormal{m}_{\lambda}(\mathnormal{g}_{\mathnormal{s}})\overline{\mathnormal{m}_{\eta}(\mathnormal{h}_{\mathnormal{s}})}\mathnormal{e}^{-\phi(\mathnormal{s})}\end{math},{ }the{ }requisite
comparison{ }(D.6){ }takes{ }the{ }form
\[
 \NumberedFormula{|\vartheta|\leq2\operatorname{Re}\vartheta+
       32\mathnormal{B}^{-50\mathnormal{q}_{0}}(2/\|\mathnormal{g}_{\mathnormal{s}}\|)^{8\mathnormal{q}_{0}}.}\tag{D.6}
\]
With{ }the{ }small-ball{ }estimates{ }in{ }D.4.3{ }the{ }left{ }integral{ }is{ }at{ }least
\begin{math}\mathnormal{V}_{1}/(4\mathnormal{B}^{11\mathnormal{q}_{0}})\end{math}.{ }The{ }last{ }term{ }integrates{ }to{ }at{ }most
\begin{math}32\mathnormal{B}^{-50\mathnormal{q}_{0}}16^{8\mathnormal{q}_{0}}\mathnormal{V}_{1}\end{math}{ }by{ }the radial covering-ball integral.{ }This{ }proves{ }positivity{ }and
\begin{math}\mathnormal{V}_{1} \leq \mathnormal{B}^{20\mathnormal{q}_{0}}\operatorname{Re}\int\vartheta\end{math}{ }for{ }large{ }\begin{math}\mathnormal{b}\end{math}.

Set{ }\begin{math}\mathnormal{W} = \sqrt{\dim V}\,\mathnormal{Y}/\|\mathnormal{Y}\|_{2}\end{math}{ }in{ }the{ }column{ }module{ }\begin{math}\mathnormal{V}\end{math}.{ }By
irreducibility{ }under{ }the{ }compact{ }group{ }the{ }integral{ }is{ }scalar,{ }and{ }its
trace{ }fixes{ }the{ }scalar.{ }Hence{ }\begin{math}\int WW^{*} = \mathnormal{I}\end{math}.{ }For{ }the
cut{ }\begin{math}\mathnormal{W}^{\flat}\end{math}{ }at{ }quotient{ }radius{ }\begin{math}\mathnormal{b}^{6\mathnormal{n}_{0}+2}\end{math},{ }the{ }majorant{ }\begin{math}\mathnormal{A}\end{math}
and{ }measure{ }of{ }the{ }radial{ }majorant{ }of{ }Calculation~D.4.3{ }imply{ }\begin{math}\int \mathnormal{A}^{2} \leq \mathnormal{b}^{2\mathnormal{r}^{3}}\dim V\end{math}.
On{ }the{ }discarded{ }part{ }the discarded-tail majorant bound{ }supplies{ }the{ }extra{ }power{ }\begin{math}\mathnormal{b}^{-3\mathnormal{r}^{3}\mathnormal{f}}\end{math},
so{ }\begin{math}\|\mathnormal{W}-\mathnormal{W}^{\flat}\|_{2}^{2} \leq \mathnormal{b}^{2\mathnormal{r}^{3}-6\mathnormal{r}^{3}\mathnormal{f}}\dim V\end{math}.{ }The{ }full{ }seed
periodizes{ }absolutely{ }under{ }the{ }radial{ }majorant{ }of{ }Calculation~D.4.3.{ }Grouping{ }by{ }the{ }unipotent{ }lattice
removes{ }a{ }nonnegative{ }partition{ }of{ }unity.{ }Each{ }translated{ }compact
cut{ }meets{ }at{ }most{ }\begin{math}\#(\Gamma \cap CC^{-1})\end{math}{ }rational{ }representatives
modulo{ }that{ }lattice{ }for{ }a{ }fixed{ }adelic{ }compact{ }set{ }\begin{math}\mathnormal{C}\end{math},{ }by{ }cocompactness
of{ }the{ }unipotent{ }quotient.{ }Integrate{ }this{ }count{ }against{ }the{ }product
of{ }the{ }majorizing{ }finite{ }measures.{ }The{ }bound{ }allows{ }convolution{ }with
the{ }reproducer{ }and{ }unfolding{ }against{ }bounded{ }tests.{ }The{ }finite{ }phase
is{ }the{ }inverse{ }of{ }the{ }real{ }one{ }on{ }rational{ }points,{ }and{ }the{ }free
stabilizer{ }leaves{ }just{ }the{ }original{ }column{ }at{ }the{ }core.

\arithmeticsubsection{A pair of lifts and the finite measure factors}
Let{ }\begin{math}\mathnormal{Y}_{\mathnormal{j}}\end{math}{ }be{ }the{ }string{ }spaces{ }and{ }\begin{math}\mathnormal{X}_{\mathnormal{j}}\end{math}{ }the{ }definite{ }cores.{ }For
a{ }lower{ }arrow{ }let{ }\begin{math}\mathnormal{T}\end{math}{ }denote{ }its{ }degree{ }\begin{math}-1\end{math}{ }string{ }map.{ }Write
\begin{math}\mathnormal{M}_{-},\mathnormal{M}_{0},\mathnormal{M}_{+}\end{math}{ }for{ }the{ }negative,{ }zero{ }and{ }positive{ }parts{ }of{ }the{ }Hom
space.{ }They{ }pair{ }in{ }opposite{ }degrees.{ }The{ }Heisenberg{ }product
\begin{math}\rho(\mathnormal{v})\rho(\mathnormal{w}) = \beta(\mathnormal{v},\mathnormal{w})\rho(\mathnormal{v}+\mathnormal{w})\end{math}{ }gives{ }the{ }coefficient
\begin{displaymath}
 \mathnormal{C}(\mathnormal{w};\mathnormal{f}) = \int_{[\mathnormal{M}_{+}]}\beta(\mathnormal{z},\mathnormal{w})^{2}\Theta(\rho(\mathnormal{z})\mathnormal{f})\,dz .
\end{displaymath}
Indeed{ }rational{ }\begin{math}\rho(\mathnormal{w})\end{math}{ }can{ }be{ }moved{ }through{ }to{ }the{ }left,{ }and{ }the
commutator{ }supplies{ }the{ }square.{ }The{ }measure{ }is{ }probability{ }Haar.
Finite{ }smoothness{ }reduces{ }this{ }to{ }a{ }real{ }torus.{ }Applying{ }\begin{math}(1-\Delta)^{\mathnormal{a}}\end{math}
with{ }\begin{math}2\mathnormal{a}\end{math}{ }larger{ }than{ }its{ }dimension{ }gives{ }absolute{ }Fourier{ }inversion.
Integrating{ }on{ }the{ }subtorus{ }dual{ }to{ }the{ }prescribed{ }entries{ }selects
exactly{ }labels{ }agreeing{ }there,{ }proving{ }the{ }subtorus{ }change{ }of{ }chart.
In{ }the{ }mixed{ }model{ }averaging{ }removes{ }every{ }nonzero{ }rational{ }position.
The{ }remaining{ }map{ }\begin{math}\mathnormal{Z}\end{math}{ }evaluates{ }at{ }zero{ }up{ }to{ }the{ }fixed{ }polarization
scalar.{ }For{ }the{ }Levi{ }block{ }\begin{math}\mathnormal{a}\end{math}{ }on{ }\begin{math}\mathnormal{M}_{+}\end{math}{ }the{ }pullback{ }is
\begin{math}\mathnormal{F}(\mathnormal{x}) \mapsto \mathnormal{c}(\mathnormal{a})\mathnormal{F}(\mathnormal{a}^{*}\mathnormal{x})\end{math},{ }hence{ }\begin{math}|\mathnormal{c}(\mathnormal{a})| = |\det \mathnormal{a}|_{\mathnormal{E}}^{1/2}\end{math}.
The{ }chosen{ }splitting{ }requires{ }the{ }phase{ }\begin{math}\upsilon(\det \mathnormal{a})^{-1}\end{math}
in{ }the{ }Levi{ }splitting{ }law.

The{ }source{ }character{ }compares{ }\begin{math}\mathnormal{w}^{\dagger} \mathnormal{w}\end{math}{ }with{ }\begin{math}\mathnormal{T}^{\dagger} \mathnormal{T}\end{math}.
For{ }isotropic{ }\begin{math}\mathnormal{v}\end{math}{ }orthogonal{ }to{ }\begin{math}\mathnormal{x}\end{math},{ }put
\begin{math}\mathnormal{D} = vx^{\dagger}-xv^{\dagger}\end{math}.{ }Then{ }\begin{math}\mathnormal{D}^{\dagger} = -\mathnormal{D}\end{math},{ }\begin{math}\mathnormal{D}^{3} = 0\end{math}.
Testing{ }by{ }\begin{math}1+\mathnormal{D}+\mathnormal{D}^{2}/2\end{math}{ }whenever{ }the{ }frequency{ }change{ }is{ }positive
and{ }the{ }quadratic{ }trace{ }vanishes{ }gives
\begin{math}(wx,wv) = (Tx,Tv)\end{math}{ }by{ }varying{ }the{ }scalar{ }of{ }\begin{math}\mathnormal{x}\end{math}.
With{ }target{ }degrees{ }zero{ }this{ }equates{ }the{ }Gram{ }matrices{ }on{ }the
positive{ }string.{ }A{ }kernel{ }vector{ }would{ }pair{ }nontrivially{ }after{ }the
shift{ }\begin{math}\mathnormal{T}^{\dagger} \mathnormal{T}\end{math}{ }with{ }the{ }dual{ }of{ }its{ }lowest{ }occupied{ }successor,
contradicting{ }the{ }same{ }test.{ }Witt{ }extension{ }aligns{ }this{ }half-frame.
In{ }the{ }actual{ }grading{ }each{ }remaining{ }negative{ }row{ }of{ }degree{ }\begin{math}\mathnormal{b} < 0\end{math}
is{ }read{ }by{ }the{ }source{ }vector{ }of{ }grade{ }\begin{math}1-\mathnormal{b}\end{math}.{ }Its{ }image{ }is{ }the
dual{ }row{ }times{ }a{ }nonzero{ }scalar{ }modulo{ }higher{ }grades.{ }Induction{ }from
the{ }lowest{ }row{ }eliminates{ }the{ }higher{ }terms{ }in{ }the{ }pairing.{ }This
explains{ }the{ }orbit{ }selection{ }in{ }D.4.5.{ }At{ }length{ }two{ }the
central{ }average{ }simply{ }forces{ }the{ }norm{ }\begin{math}-\mathnormal{N} \mathnormal{c}\bar{\mathnormal{c}}\end{math}{ }and{ }Witt
extension{ }gives{ }the{ }definite{ }stabilizer.{ }At{ }lengths{ }one{ }and{ }zero
the{ }compact{ }quotients{ }give{ }ordinary{ }integrals.

For{ }consecutive{ }arrows{ }the{ }adjoint{ }flip{ }produces
\begin{math}\mathnormal{S} = (\mathnormal{T}^{\dagger},\mathnormal{T}')\end{math}{ }with
\begin{math}\mathnormal{S}^{\dagger} \mathnormal{S} = -TT^{\dagger}+\mathnormal{T}'^{\dagger} \mathnormal{T}' = 0\end{math}{ }by{ }equality{ }of{ }the{ }shifts.
The{ }grade-one{ }row{ }of{ }the{ }middle{ }unipotent{ }maps{ }onto{ }translations
along{ }\begin{math}\mathnormal{E}(\mathnormal{z}+\mathnormal{z}'')\end{math}.{ }It{ }is{ }additive{ }since{ }products{ }raise{ }degree{ }by{ }two,
and{ }the{ }preceding{ }elementary{ }isometries{ }give{ }surjectivity.{ }Its
probability{ }average{ }removes{ }the{ }hyperbolic{ }plane{ }with{ }dual{ }isotropic
vector{ }\begin{math}(\mathnormal{z}-\mathnormal{z}'')/(2\mathnormal{N})\end{math}.{ }For{ }lengths{ }\begin{math}2\mathnormal{l}+1,2\mathnormal{l},2\mathnormal{l}-1\end{math}{ }and{ }core{ }determinants
\begin{math}\mathnormal{u},\mathnormal{v},\mathnormal{w}\end{math},{ }the{ }two{ }removed{ }determinants{ }are{ }\begin{math}(uw)^{\mathnormal{l}} \mathnormal{v}^{-(2\mathnormal{l}-1)}\end{math}
and{ }\begin{math}\mathnormal{v}^{-1}\end{math}.{ }Thus{ }the Levi splitting law{ }changes{ }the{ }three{ }exponents{ }by
\begin{math}(-\mathnormal{l},2\mathnormal{l},-\mathnormal{l})\end{math},{ }as{ }required{ }by{ }the{ }reduced{ }ranks.{ }In{ }the{ }last{ }pair
\begin{math}\mathnormal{z}/\pi\end{math}{ }has{ }norm{ }one{ }in{ }the{ }flipped{ }space.{ }Compact{ }Cauchy{ }decomposition
[\bref{51}] identifies the matched Schur polynomial. Compact averaging of
a{ }rank-one{ }tensor{ }gives{ }its{ }trace{ }divided{ }by{ }\begin{math}\dim V\end{math}{ }times{ }the
identity.{ }The{ }jet{ }pairing{ }\begin{math}\mathnormal{P}(\partial)\mathnormal{T}_{\mathnormal{c}}(0)\end{math}{ }contributes{ }\begin{math}\mathnormal{c}^{\deg \mathnormal{P}}\end{math}
by{ }monomial{ }differentiation,{ }while{ }converting{ }the{ }analytic{ }mass{ }to
the{ }algebraic{ }class{ }sum{ }contributes{ }\begin{math}[\mathnormal{K}_{\mathnormal{j}}^{\mathnormal{X},0}:\mathnormal{K}_{\mathnormal{j}}^{\mathnormal{X}}]^{-1}\end{math}.
All{ }these{ }factors{ }are{ }independent{ }of{ }the{ }finite{ }twist.{ }The{ }terminal
interlacing{ }multiplicity{ }is{ }one{ }by{ }the{ }horizontal{ }strip{ }rule.

\arithmeticsubsection{Support, denominators and the twist-independent scalar}
\paragraph{The annihilator of a lattice section.}\label{local:ann}
Let{ }\begin{math}\mathnormal{L}\end{math}{ }be{ }a{ }full{ }lattice{ }over{ }a{ }discrete{ }valuation{ }ring{ }\begin{math}\mathcal{O}\end{math}
and{ }let{ }\begin{math}\mathnormal{K}\end{math}{ }be{ }a{ }vector{ }subspace{ }of{ }the{ }ambient{ }space.{ }Use{ }the
nondegenerate{ }local{ }pairing,{ }with{ }the{ }scalar{ }character{ }normalized
so{ }that{ }\begin{math}\mathcal{O}\end{math}{ }is{ }its{ }own{ }annihilator.{ }Then
\begin{displaymath}
             (\mathnormal{L} \cap \mathnormal{K})^{\circ} = \mathnormal{L}^{\vee}+\mathnormal{K}^{\perp} .
\end{displaymath}
Here{ }the{ }circle{ }denotes{ }the{ }annihilator{ }for{ }the{ }character{ }pairing,
and{ }the{ }vee{ }denotes{ }the{ }integral{ }dual.{ }A{ }vector{ }annihilating{ }\begin{math}\mathnormal{L} \cap \mathnormal{K}\end{math}
pairs{ }integrally{ }with{ }each{ }of{ }its{ }elements,{ }since{ }one{ }may{ }also
test{ }all{ }integral{ }multiples.{ }The{ }quotient{ }\begin{math}\mathnormal{L}/(\mathnormal{L} \cap \mathnormal{K})\end{math}{ }is
torsion-free.{ }Indeed{ }\begin{math}\mathnormal{a} \mathnormal{v} \in \mathnormal{K}\end{math}{ }and{ }\begin{math}\mathnormal{a}\neq0\end{math}{ }imply{ }\begin{math}\mathnormal{v} \in \mathnormal{K}\end{math}.
It{ }is{ }therefore{ }free,{ }so{ }a{ }basis{ }of{ }the{ }intersection{ }extends{ }to
one{ }of{ }\begin{math}\mathnormal{L}\end{math}.{ }Extend{ }the{ }integral{ }functional{ }by{ }zero{ }on{ }the{ }added
basis{ }vectors{ }and{ }represent{ }it{ }by{ }an{ }element{ }of{ }\begin{math}\mathnormal{L}^{\vee}\end{math}.
The{ }difference{ }vanishes{ }on{ }\begin{math}\mathnormal{L} \cap \mathnormal{K}\end{math},{ }which{ }spans{ }\begin{math}\mathnormal{K}\end{math}{ }by{ }clearing
denominators.{ }This{ }proves{ }one{ }inclusion.{ }Both{ }summands{ }clearly
annihilate{ }the{ }intersection.{ }In{ }the{ }split{ }case{ }this{ }argument
applies{ }on{ }the{ }two{ }paired{ }factors.{ }In{ }particular{ }the{ }assertion
applies{ }to{ }a{ }scaled{ }or{ }transported{ }lattice{ }with{ }its{ }own{ }dual.

For{ }a{ }nonzero{ }coefficient
this{ }forces{ }\begin{math}(\bar{\mathnormal{b}}/\alpha_{\mathnormal{W}})\mathnormal{T}-\mathnormal{R}'AR^{-1}\end{math}{ }to{ }have{ }nonnegative
degree{ }for{ }some{ }integral{ }\begin{math}\mathnormal{A}\end{math},{ }in{ }the{ }frames{ }of{ }D.4.6.{ }On{ }matched
degree{ }\begin{math}-1\end{math}{ }entries,{ }division{ }by{ }the{ }standard{ }diagonals{ }gives
\begin{displaymath}
 \mathnormal{e}'_{\mathnormal{i}}(\mathnormal{w}) \leq -\mathnormal{e}_{\mathnormal{i}^{\vee}}(\bar{\mathnormal{w}})+{\bf1}_{\mathnormal{w} \in \bar{\mathnormal{Q}}_{\theta}}.
\end{displaymath}
Here{ }\begin{math}\mathnormal{e}_{\mathnormal{i}}\end{math}{ }is{ }the{ }valuation{ }difference{ }from{ }the{ }reference{ }frame.
Gram{ }integrality{ }gives{ }\begin{math}\mathnormal{e}'_{\mathnormal{i}}(\mathnormal{w})+\mathnormal{e}'_{\mathnormal{i}^{\vee}}(\bar{\mathnormal{w}})\geq0\end{math}{ }except
possibly{ }a{ }loss{ }of{ }one{ }at{ }the{ }odd{ }middle{ }over{ }\begin{math}\mathnormal{N}\end{math}.{ }The{ }removal{ }of
that loss uses the primitive-frame extension [\bref{34}] and the split
lattice{ }of{ }D.4.6.{ }If{ }the{ }resulting{ }stabilizer{ }contains{ }the{ }core
scalar,{ }simultaneous{ }scalar{ }equivariance{ }identifies{ }the{ }period{ }on
\begin{math}\psi\end{math}{ }and{ }on{ }\begin{math}\mathnormal{z}_{\mathnormal{w}}\psi\end{math},{ }so{ }it{ }annihilates{ }the{ }difference.{ }With{ }that
identification{ }the{ }deviations{ }are{ }bounded{ }by{ }\begin{math}\mathnormal{j}\end{math}{ }at{ }twist{ }pairs
and{ }vanish{ }elsewhere{ }by{ }induction.{ }This{ }gives{ }finitely{ }many{ }profiles.

Normalize{ }the{ }finite{ }Bessel{ }subgroup{ }\begin{math}\mathnormal{S}_{\mathnormal{j}}\end{math}{ }by
\begin{math}\operatorname{vol}(\mathnormal{U}_{\mathnormal{j}}) = 1\end{math}{ }for{ }its{ }chosen{ }compact{ }subgroup{ }\begin{math}\mathnormal{U}_{\mathnormal{j}}\end{math}.
For{ }\begin{math}\mathnormal{t} = yJ_{\mathnormal{j}}\end{math}{ }write{ }\begin{math}\mathnormal{s}_{\mathnormal{t}} = \mathnormal{S}_{\mathnormal{j}} \cap yJ_{\mathnormal{j}}\mathnormal{y}^{-1}\end{math}.{ }In{ }one{ }orbit{ }the
cut{ }contains{ }\begin{math}[\mathnormal{U}_{\mathnormal{j}}:\mathnormal{U}_{\mathnormal{j}} \cap \mathnormal{s}_{\mathnormal{t}}]\end{math}{ }points{ }with{ }common{ }multiplicity
\begin{math}\mathnormal{m}_{\mathnormal{j}}(\mathnormal{t}) = [\mathnormal{s}_{\mathnormal{t}}:\mathnormal{U}_{\mathnormal{j}} \cap \mathnormal{s}_{\mathnormal{t}}]\end{math}.{ }Their{ }weights{ }sum{ }to
\begin{math}1/\operatorname{vol}(\mathnormal{s}_{\mathnormal{t}})\end{math}.{ }Multiplication{ }by
\begin{math}\operatorname{vol}(\mathnormal{J}_{\mathnormal{j}})\end{math}{ }gives{ }the{ }quotient{ }orbital{ }mass.
The{ }lift{ }factor{ }\begin{math}[\mathnormal{K}_{\mathnormal{j}}^{0}:\mathnormal{J}_{\mathnormal{j}}]\end{math}{ }cancels{ }this{ }last{ }volume.
The{ }indices{ }have{ }prime{ }support{ }in{ }\begin{math}\mathnormal{q}_{\theta}\end{math}{ }by{ }the{ }pro-prime
congruence{ }groups{ }at{ }the{ }twist{ }places.{ }Thus,{ }given{ }the{ }absolute
unfolding{ }of{ }Calculation~D.4.5,{ }the{ }real{ }integrals{ }give{ }one{ }scalar{ }\begin{math}\mathnormal{a}_{*}\end{math}{ }and{ }the
finite{ }tensor{ }is{ }exactly
\[
 \NumberedFormula{\mathnormal{Z}_{\theta} = \sum_{\mathnormal{t}_{\mathnormal{j}} \in \mathcal{F}_{\mathnormal{j}},\ 0 \leq \mathnormal{j} < \mathnormal{m}}
  \left(\prod_{\mathnormal{j} < \mathnormal{m}}\mathnormal{m}_{\mathnormal{j}}(\mathnormal{t}_{\mathnormal{j}})^{-1}\right) \mathnormal{E}_{\theta}(\mathnormal{t}_{0},\ldots,\mathnormal{t}_{\mathnormal{m}-1},1).}\tag{D.7}
\]
Simultaneous{ }core{ }translation{ }permutes{ }each{ }cut{ }without{ }changing{ }the
multiplicities.{ }For{ }the{ }trivial{ }twist{ }the{ }total{ }mass{ }is{ }at{ }most
\begin{math}\mathnormal{C}_{\mathnormal{g}}^{\mathnormal{m}}\end{math}{ }with{ }\begin{math}\mathnormal{C}_{\mathnormal{g}} = \mathnormal{g}^{fn_{\mathnormal{m}}^{2}}\end{math}{ }by{ }reduction{ }modulo{ }the{ }chosen{ }level.

For{ }a{ }residue{ }box{ }on{ }an{ }additive{ }module{ }\begin{math}\mathnormal{D}\end{math},{ }Fourier{ }inversion{ }has
\begin{math}|\mathnormal{D}|\end{math}{ }coefficients{ }of{ }modulus{ }\begin{math}1/|\mathnormal{D}|\end{math}{ }at{ }every{ }conjugate.{ }For{ }the
retained{ }diagonal{ }move{ }the{ }vacuum{ }average{ }instead{ }has{ }\begin{math}\mathnormal{h}\end{math}{ }terms{ }of
modulus{ }\begin{math}1/\mathnormal{h}\end{math},{ }with{ }\begin{math}\mathnormal{h}\end{math}{ }the{ }lattice{ }index.{ }For{ }the{ }embedding{ }and{ }denominator
inclusions{ }see{ }the{ }box{ }calculation{ }in{ }D.4{ }on{ }p.~\pageref{local:boxes}.
The{ }two{ }box{ }denominators
and{ }this{ }index{ }together{ }divide{ }\begin{math}\mathnormal{C}_{\mathnormal{g}}^{4}\end{math}{ }away{ }from{ }\begin{math}\mathnormal{q}_{\theta}\end{math},{ }since
the{ }sum{ }of{ }the{ }three{ }matrix{ }dimensions{ }is{ }at{ }most{ }\begin{math}4\mathnormal{n}_{\mathnormal{m}}^{2}\end{math}{ }per
pair.{ }Hence{ }\begin{math}\mathnormal{d}_{*} = \mathnormal{C}_{\mathnormal{g}}^{2\mathnormal{m}}\end{math}{ }clears{ }all{ }these{ }denominators.{ }At{ }\begin{math}\mathnormal{N}\end{math}
the{ }paired{ }shifts{ }\begin{math}-\mathnormal{y}/\mathnormal{N},-\bar{\mathnormal{y}}/\mathnormal{N}\end{math}{ }have{ }only{ }the{ }zero{ }residue
surviving{ }both{ }vacuum{ }projections.{ }Reapplying{ }the{ }residue{ }sum
recovers{ }the{ }pair.{ }Its{ }expansion{ }costs{ }at{ }most{ }\begin{math}\mathnormal{N}^{fn_{\mathnormal{m}}}\end{math}{ }per{ }pair.
The{ }conjugate{ }coefficient{ }sum{ }is{ }thus{ }at{ }most
\begin{math}\mathnormal{C}_{\mathnormal{g}}^{3\mathnormal{m}}\mathnormal{N}^{fn_{\mathnormal{m}} \mathnormal{m}/2} \leq \exp(\mathnormal{x}^{60})\end{math}{ }on{ }the{ }stated{ }scales.
If{ }\begin{math}\mathnormal{C}_{*}\end{math}{ }is{ }the{ }fixed{ }finite{ }scalar,{ }choose{ }\begin{math}\mathnormal{c}_{*} = \mathnormal{d}_{*} /(\mathnormal{a}_{*}\mathnormal{C}_{*})\end{math}
when{ }the{ }product{ }is{ }nonzero.{ }Otherwise{ }the{ }tested{ }operator{ }vanishes
and{ }the{ }zero{ }tensor{ }with{ }\begin{math}\mathnormal{c}_{*} = 1\end{math}{ }suffices.{ }This{ }yields{ }(D.7)
using{ }the{ }identifications{ }in{ }calculation{ }D.4.{ }Finally{ }the{ }integral
coefficients{ }of{ }\begin{math}|\mathcal{G}|\mathnormal{e}_{0}\end{math}{ }have{ }squared{ }sum{ }at{ }most
\begin{math}|\mathcal{G}|^{2}\end{math}{ }by{ }character{ }orthogonality.{ }Their{ }absolute{ }sum
is{ }at{ }most{ }\begin{math}|\mathcal{G}|^{3/2}\end{math}.{ }Equivariance{ }of{ }the{ }inclusion
matrices{ }under{ }the{ }same{ }first{ }block{ }at{ }each{ }vertex{ }preserves{ }the{ }vertex{ }inclusion{ }relation
and{ }the{ }squared{ }cost{ }\begin{math}|\mathcal{G}|^{3}\mathnormal{H}_{\mathnormal{m}}\end{math}{ }for{ }the{ }conjugated{ }frame{ }sum.

\paragraph{The common functional.}
The{ }next{ }calculation{ }derives{ }the{ }identifications{ }used{ }in{ }this{ }reduction.
For{ }the{ }two{ }real{ }tests{ }one{ }needs{ }the{ }signed{ }insertion{ }and{ }deletion
rules [\bref{77}], the preceding-tower vanishing criterion [\bref{54}]
and the multiplicity statement [\bref{52}]. For the finite comparison,
the{ }stabilizer{ }and{ }integral{ }embedded{ }columns{ }have{ }to{ }refer{ }to{ }the{ }very
same{ }frames.{ }Otherwise{ }the{ }chosen{ }multiplier{ }could{ }depend{ }on{ }the{ }twist.
\arithmeticsection{Local normalizations and convergence in the proof of (D.7)}
We{ }make{ }explicit{ }the{ }scalars,{ }signs{ }and{ }convergence{ }arguments{ }in
the{ }column{ }comparison.{ }The{ }arithmetic{ }data{ }are{ }fixed{ }throughout.
Constants{ }attached{ }to{ }a{ }polarization{ }may{ }depend{ }on{ }these{ }data,
but{ }are{ }fixed{ }before{ }a{ }column{ }is{ }evaluated{ }or{ }a{ }finite{ }twist{ }is{ }chosen.{ }The{ }notation{ }\begin{math}\pi\end{math}{ }in{ }a{ }lattice{ }formula
means{ }the{ }generator{ }with{ }\begin{math}\pi\bar{\pi} = \mathnormal{N}\end{math}.{ }The{ }generator{ }of{ }the
different{ }appearing{ }in{ }the{ }real{ }Bessel{ }character{ }is{ }a{ }different
quantity.

\arithmeticsubsection{The marked germs and their translation phases}
Let{ }\begin{math}\mathnormal{A}\end{math}{ }be{ }the{ }area{ }in{ }the{ }invariant{ }differential{ }coordinate,{ }and{ }put
\begin{math}\mathnormal{H}(\mathnormal{z},\mathnormal{w}) = \mathnormal{z}\bar{\mathnormal{w}}/\mathnormal{A}\end{math},{ }\begin{math}\mathnormal{E}_{\Lambda} =\operatorname{Im}\mathnormal{H}\end{math}.{ }For{ }a
meromorphic{ }section{ }of{ }the{ }reduced{ }multiplier{ }write
\begin{displaymath}
 \mathnormal{U}_{\mathnormal{y}} \mathnormal{s}(\mathnormal{z}) = \mathnormal{e}^{-\pi \mathnormal{H}(\mathnormal{z},\mathnormal{y})-\pi \mathnormal{H}(\mathnormal{y},\mathnormal{y})/2}\mathnormal{s}(\mathnormal{z}+\mathnormal{y}).
\end{displaymath}
Composition,{ }with{ }the{ }left{ }operator{ }applied{ }last,{ }gives
\begin{math}\mathnormal{U}_{\mathnormal{x}}\mathnormal{U}_{\mathnormal{y}} = \mathnormal{e}^{-\pi \mathnormal{i} \mathnormal{E}_{\Lambda}(\mathnormal{x},\mathnormal{y})}\mathnormal{U}_{\mathnormal{x}+\mathnormal{y}}\end{math}.{ }The{ }half{ }in{ }this
phase{ }makes{ }it{ }unsafe{ }to{ }retain{ }just{ }the{ }points{ }\begin{math}\mathnormal{x},\mathnormal{y}\end{math}{ }of{ }the{ }torus
without{ }lifts.{ }If{ }\begin{math}nx,ny \in \Lambda\end{math},{ }its{ }inverse{ }is{ }the{ }pairing
\begin{math}\mathnormal{e}_{2\mathnormal{n}^{2}}(\mathnormal{x}/(2\mathnormal{n}),\mathnormal{y}/(2\mathnormal{n}))\end{math}{ }with{ }convention
\begin{math}\mathnormal{e}_{\mathnormal{l}}(\mathnormal{u},\mathnormal{v}) = \exp(2\pi \mathnormal{i} \mathnormal{l} \mathnormal{E}_{\Lambda}(\mathnormal{u},\mathnormal{v}))\end{math}.{ }Inverting{ }both{ }pairing
conventions{ }gives{ }the{ }same{ }transport{ }law.

\paragraph{Algebraic origin of the scalar.}
The{ }odd{ }germ{ }of{ }derivative{ }one{ }has{ }logarithmic{ }second{ }derivative
\begin{math}-\wp-\mathnormal{s}_{2}\end{math}.{ }The{ }polar{ }part{ }is{ }\begin{math}-1/\mathnormal{z}^{2}\end{math},{ }and{ }the{ }regular{ }terms{ }of
\begin{math}\wp\end{math}{ }are{ }determined{ }over{ }the{ }field{ }of{ }the{ }cubic{ }by{ }its{ }differential
equation.{ }The{ }periods{ }of{ }\begin{math}(\wp+\mathnormal{s}_{2})dz\end{math}{ }are
\begin{math}-\pi\bar{\lambda}/\mathnormal{A}\end{math}{ }for{ }\begin{math}\lambda \in \Lambda\end{math}.{ }Thus{ }the{ }line{ }in
algebraic{ }de{ }Rham{ }cohomology{ }spanned{ }by{ }this{ }class{ }is{ }the{ }other
eigenline{ }of{ }a{ }nonreal{ }CM{ }multiplication,{ }the{ }first{ }line{ }being
spanned{ }by{ }\begin{math}dz\end{math}.{ }In{ }the{ }basis{ }\begin{math}[\wp dz],[dz]\end{math}{ }its{ }first{ }coordinate
is{ }one.{ }This{ }fixes{ }\begin{math}\mathnormal{s}_{2}\end{math}{ }algebraically{ }and{ }equivariantly{ }over{ }\begin{math}\mathnormal{K}\end{math}.
The{ }leading{ }derivative{ }and{ }odd{ }symmetry{ }remove{ }both{ }constants{ }of
integration{ }in{ }reconstructing{ }the{ }sigma{ }germ.

Here{ }is{ }also{ }a{ }direct{ }rational-function{ }construction{ }of{ }the{ }scalar{ }in
[\bref{8}, { }Proposition{ }2.3{ }and{ }Lemma{ }2.7].{ }Suppose{ }\begin{math}\mathnormal{s}\end{math}{ }has{ }symmetric
divisor{ }\begin{math}\mathnormal{D}\end{math}{ }and{ }\begin{math}\mathnormal{s}(-\mathnormal{z}) = \pm \mathnormal{s}(\mathnormal{z})\end{math}.{ }Choose{ }\begin{math}\mathnormal{n}\end{math}{ }with{ }\begin{math}ny/2 \in \Lambda\end{math}
and{ }put{ }\begin{math}\mathnormal{Q} = \mathnormal{y}/(2\mathnormal{n})\end{math}.{ }A{ }rational{ }function{ }\begin{math}\mathnormal{r}\end{math}{ }on{ }the{ }elliptic{ }curve
with{ }divisor
\begin{displaymath}
  \mathnormal{t}_{\mathnormal{Q}}^{*}[\mathnormal{n}]^{*}\mathnormal{D}-[\mathnormal{n}]^{*}\mathnormal{D}
\end{displaymath}
exists,{ }as{ }is{ }seen{ }analytically{ }from{ }the{ }periodic{ }meromorphic
function
\begin{math}\mathnormal{e}^{-\pi \mathnormal{H}(nz,\mathnormal{y}/2)}\mathnormal{s}(nz+\mathnormal{y}/2)/\mathnormal{s}(nz)\end{math}.{ }Periodicity{ }follows
from{ }the{ }reduced{ }lattice{ }law{ }and{ }\begin{math}ny/2 \in \Lambda\end{math}.{ }Alternatively
the{ }degree-zero{ }divisor{ }has{ }point{ }sum{ }\begin{math}-\mathnormal{n}^{2}(\deg \mathnormal{D})\mathnormal{Q} = 0\end{math}.
The{ }divisor{ }is{ }algebraic,{ }so{ }one{ }may{ }choose{ }\begin{math}\mathnormal{r}\end{math}{ }over{ }an{ }algebraic
extension{ }by{ }the{ }one-dimensional{ }Riemann-Roch{ }space.{ }The{ }analytic
function{ }differs{ }from{ }it{ }by{ }a{ }constant.{ }Substituting{ }into{ }the{ }ratio
gives{ }the{ }identity
\begin{displaymath}
 \frac{\mathnormal{r}(\mathnormal{z}+\mathnormal{Q})}{\mathnormal{r}(-\mathnormal{z}-\mathnormal{Q})}
   = \mathnormal{e}^{-\pi \mathnormal{H}(nz,\mathnormal{y})-\pi \mathnormal{H}(\mathnormal{y},\mathnormal{y})/2}\frac{\mathnormal{s}(nz+\mathnormal{y})}{\mathnormal{s}(nz)}.
\end{displaymath}
Both{ }the{ }constant{ }and{ }the{ }parity{ }sign{ }disappear.{ }This{ }identity{ }holds
meromorphically{ }even{ }at{ }zeros.{ }Multiplication{ }by{ }the{ }known{ }germ
\begin{math}\mathnormal{s}(nz)\end{math}{ }followed{ }by{ }\begin{math}\mathnormal{z} \mapsto \mathnormal{z}/\mathnormal{n}\end{math}{ }recovers{ }the{ }translated{ }germ.
These{ }operations{ }commute{ }with{ }field{ }automorphisms{ }in{ }the{ }invariant
differential{ }coordinate,{ }since{ }the{ }formal{ }logarithm{ }of{ }a{ }characteristic
zero{ }elliptic{ }curve{ }is{ }uniquely{ }determined{ }by{ }that{ }differential.
When{ }\begin{math}\mathnormal{N}_{\mathnormal{y}} \mathnormal{y} \in \Lambda\end{math}{ }take{ }\begin{math}\mathnormal{n} = 2\mathnormal{N}_{\mathnormal{y}}\end{math}.{ }The{ }label{ }\begin{math}\mathnormal{Q}\end{math}{ }then{ }has
order{ }dividing{ }\begin{math}4\mathnormal{N}_{\mathnormal{y}}^{2}\end{math}.{ }Apply{ }the{ }identity{ }to{ }the{ }odd{ }section{ }at
the{ }marked{ }half{ }period,{ }divide{ }by{ }the{ }nonzero{ }constant{ }term,{ }and{ }apply
it{ }once{ }more{ }to{ }the{ }resulting{ }even{ }section.{ }This{ }proves{ }the{ }exact
germ{ }assertion{ }in{ }D.3.3.

\paragraph{Checking the product multiplier.}
On{ }a{ }period{ }\begin{math}\mathnormal{l}\end{math}{ }the{ }odd{ }semicharacter{ }is{ }\begin{math}+1\end{math}{ }on{ }\begin{math}2\Lambda\end{math}{ }and
\begin{math}-1\end{math}{ }otherwise.{ }Translation{ }by{ }\begin{math}\mathnormal{t}_{0}\end{math}{ }multiplies{ }it{ }by
\begin{math}\mathnormal{e}^{2\pi \mathnormal{i} \mathnormal{E}_{\Lambda}(\mathnormal{t}_{0},\mathnormal{l})}\end{math}{ }up{ }to{ }inversion,{ }immaterial{ }here.
Modulo{ }two{ }the{ }two{ }idempotents{ }\begin{math}\omega,\bar{\omega}\end{math}{ }select{ }two
distinct{ }lines.{ }The{ }marked{ }class{ }\begin{math}2\mathnormal{t}_{0}\end{math}{ }is{ }on{ }neither,{ }so{ }the{ }even
semicharacter{ }is{ }trivial{ }on{ }each.{ }Its{ }value{ }at{ }\begin{math}\mathnormal{l}\end{math}{ }is{ }consequently
\begin{math}\exp(\pi \mathnormal{i} \mathnormal{E}_{\Lambda}(\bar{\omega} \mathnormal{l},\mathnormal{l}))\end{math},{ }by{ }the{ }semicharacter
law{ }and{ }\begin{math}\omega+\bar{\omega} = 1\end{math}.
For{ }\begin{math}\eta^{2} = 2\pi/\sqrt{\mathnormal{d}}\end{math}{ }and{ }\begin{math}\Lambda_{*} = \lambda\mathfrak{b}\end{math}{ }of
ideal{ }norm{ }one,{ }the{ }rows
\begin{displaymath}
 \mathnormal{l}_{\mathnormal{i}}(\mathnormal{Z}) = \frac{\lambda}{\nu\eta}
                 \sum_{\tau \in \Phi}\mathnormal{Z}_{\tau}\overline{\tau(\zeta^{\mathnormal{i}})}
 \qquad (0 \leq \mathnormal{i} < \nu)
\end{displaymath}
satisfy{ }\begin{math}\sum_{\mathnormal{i}}\nu \mathnormal{H}(\mathnormal{l}_{\mathnormal{i}} \mathnormal{Z},\mathnormal{l}_{\mathnormal{i}} \mathnormal{W}) = \sum \mathnormal{Z}_{\tau}\bar{\mathnormal{W}}_{\tau}/\pi\end{math}.
Indeed{ }cyclic{ }orthogonality{ }gives{ }the{ }factor{ }\begin{math}\nu\end{math}{ }and
\begin{math}\mathnormal{A}_{*} = |\lambda|^{2}\sqrt{\mathnormal{d}}/2\end{math}.{ }They{ }commute{ }with{ }\begin{math}\bar{\omega}\end{math}.
For{ }positive{ }integer{ }\begin{math}\mathnormal{e} \in \mathfrak{b}\end{math},{ }the{ }value{ }on
\begin{math}\nu \mathnormal{e} \mathnormal{r}_{\infty}(\gamma)\end{math}{ }is
\begin{math}\lambda \mathnormal{e}\operatorname{Tr}_{\mathnormal{E}/\mathnormal{K}}(\gamma\bar{\zeta}^{\mathnormal{i}})\end{math},
a{ }period{ }since{ }\begin{math}\mathfrak{a}_{0} \subseteq \mathfrak{D}_{\mathnormal{E}/\mathnormal{K}}^{-1}\end{math}.
The{ }product{ }with{ }each{ }factor{ }repeated{ }\begin{math}\nu\end{math}{ }times{ }therefore{ }has
exactly{ }the{ }vacuum{ }multiplier{ }restricted{ }to{ }\begin{math}\nu eL\end{math}.{ }On{ }rational
positions{ }this{ }is{ }also{ }the{ }finite{ }multiplier{ }inverted,{ }by{ }the{ }product
formula{ }applied{ }to{ }the{ }trace-one{ }element{ }\begin{math}\mathnormal{c}_{0} = \omega\end{math}.

For{ }clarity,{ }the{ }theta-group{ }step{ }is{ }just{ }diagonalization{ }in{ }a{ }finite
representation.{ }The{ }alternating{ }form{ }makes{ }\begin{math}\mathnormal{L}\end{math}{ }self-dual.{ }With
\begin{math}\mathnormal{L}' = \nu \mathnormal{e} \mathnormal{L}\end{math},{ }normalize{ }each{ }\begin{math}\mathnormal{L}\end{math}-translation{ }by{ }its{ }scalar{ }on{ }the
vacuum.{ }These{ }operators{ }represent{ }\begin{math}\mathnormal{L}/\mathnormal{L}'\end{math}{ }on{ }the{ }section{ }space.
The{ }translates{ }by{ }\begin{math}\mathnormal{L}'^{\vee}/\mathnormal{L}\end{math}{ }have{ }distinct{ }characters{ }of{ }\begin{math}\mathnormal{L}/\mathnormal{L}'\end{math}
by{ }duality.{ }The{ }shifts{ }permute{ }the{ }resulting{ }lines.{ }Their{ }span{ }is
therefore{ }invariant{ }under{ }the{ }whole{ }theta{ }group,{ }and{ }irreducibility
[\bref{75}, { }Theorem{ }2] gives{ }a{ }basis.{ }The{ }vacuum{ }is{ }nonzero{ }since{ }rational{ }translations{ }move{ }its
real{ }evaluation{ }to{ }a{ }dense{ }set{ }of{ }finite{ }components,{ }and{ }the
Schr\"odinger{ }theta{ }sum{ }on{ }all{ }Heisenberg{ }translates{ }is{ }injective
by{ }Fourier{ }inversion{ }in{ }the{ }modulation{ }variables.{ }This{ }also{ }proves
injectivity{ }for{ }any{ }finite{ }vector{ }with{ }real{ }vacuum.{ }In{ }the{ }principal
case{ }\begin{math}\mathnormal{e} = 1\end{math},{ }projection{ }by{ }the{ }sum{ }over{ }\begin{math}\mathnormal{L}/\mathnormal{L}'\end{math}{ }therefore{ }realizes{ }the
scaled{ }vacuum{ }as{ }the{ }indicated{ }\begin{math}\nu^{2\mathnormal{f}}\end{math}{ }translates,{ }without
division{ }by{ }the{ }group{ }order.

\paragraph{Extension from one section to the whole finite space.}
In{ }a{ }norm-one{ }ideal{ }frame{ }the{ }induced{ }map{ }on{ }all{ }torsion{ }from
\begin{math}\sigma|_{\mathnormal{K}} = 1\end{math}{ }is{ }multiplication{ }by{ }a{ }finite{ }idele{ }\begin{math}\beta_{\sigma}\end{math}.
Indeed{ }the{ }two{ }Tate{ }lattices{ }are{ }invertible{ }completed
\begin{math}\mathcal{O}_{\mathnormal{K}}\end{math}-modules{ }and{ }CM{ }commutes{ }with{ }the{ }map.{ }Taking{ }determinants
on{ }every{ }torsion{ }pairing{ }gives
\begin{math}\beta_{\sigma}\bar{\beta}_{\sigma} = \chi_{\mathrm{cyc}}(\sigma)\end{math},{ }since{ }the
area{ }normalization{ }in{ }both{ }frames{ }is{ }the{ }same{ }after{ }division{ }by{ }the
squared{ }scaling{ }factor.{ }Select{ }a{ }rational{ }approximation{ }to{ }that{ }idele
simultaneously{ }on{ }the{ }finite{ }list{ }of{ }deeper{ }labels{ }and{ }on{ }the{ }finite
stabilizer{ }of{ }the{ }translated{ }product.{ }Translation{ }by
\begin{math}\alpha^{-1}\gamma\end{math}{ }then{ }uses{ }the{ }points
\begin{math}-\operatorname{Tr}_{\mathnormal{E}/\mathnormal{K}}(\gamma\bar{\zeta}^{\mathnormal{i}})/\nu\end{math}{ }in{ }the{ }principal
period{ }coordinate.{ }The{ }rational-function{ }identity{ }above{ }transports
every{ }factor,{ }with{ }its{ }Gaussian{ }correction{ }already{ }included.{ }After
scaling{ }by{ }\begin{math}\mathrm{per} = \mathnormal{s}_{0}\eta/(\mathnormal{u}_{0}\Omega_{0})\end{math},{ }the{ }row{ }coefficients
are{ }\begin{math}(\mathnormal{s}_{0}/\mathnormal{u}_{0})\overline{\tau(\zeta^{\mathnormal{i}})}/\nu\end{math}.{ }Conjugating{ }these
coefficients{ }merely{ }permutes{ }the{ }embeddings{ }and{ }replaces{ }the{ }scale{ }by
\begin{math}\mathnormal{t}_{\sigma} = \sigma(\mathnormal{s}_{0}/\mathnormal{u}_{0})\eta/\lambda_{\sigma}\end{math}.{ }Here{ }conjugation{ }of
the{ }roots{ }means{ }inversion,{ }so{ }it{ }commutes{ }with{ }\begin{math}\sigma\end{math}.{ }The{ }corrected
area{ }computation{ }above{ }gives{ }\begin{math}|\mathnormal{t}_{\sigma}|^{2} = \Omega^{-1}\end{math}.

Density{ }gives{ }the{ }formula{ }at{ }every{ }finite{ }argument{ }by{ }local
constancy.{ }The{ }translates{ }of{ }the{ }product{ }vector{ }span,{ }since{ }their
span{ }contains{ }the{ }vacuum.{ }A{ }linear{ }relation{ }among{ }them{ }gives{ }a
relation{ }among{ }the{ }Taylor{ }series,{ }hence{ }by{ }conjugation{ }and{ }injectivity
the{ }conjugated{ }relation{ }among{ }the{ }new{ }vectors.{ }This{ }defines
\begin{math}\mathnormal{L}_{\sigma}\end{math}{ }without{ }choosing{ }an{ }expression{ }for{ }a{ }vector.{ }The
translated{ }conjugate{ }product{ }is{ }nonzero,{ }and{ }the{ }same{ }spanning
argument{ }gives{ }surjectivity.{ }Every{ }finite{ }Heisenberg{ }phase{ }transforms
through{ }multiplication{ }of{ }its{ }argument{ }by{ }\begin{math}\chi_{\mathrm{cyc}}(\sigma)\end{math}.
Thus{ }\begin{math}\mathnormal{L}_{\sigma} \mathnormal{T}(\mathnormal{t}) = \mathnormal{T}(\beta_{\sigma} \mathnormal{t})\mathnormal{L}_{\sigma}\end{math}{ }for{ }the
vacuum-normalized{ }shifts{ }as{ }well.

\arithmeticsubsection{A calculation of the Weil multiplier}
\label{local:vac}
We{ }first{ }fix{ }the{ }phase{ }and{ }calculate{ }the{ }vacuum{ }projection.
Normalize{ }the{ }local{ }Hermitian{ }coordinates{ }so{ }the{ }scalar
annihilator{ }of{ }\begin{math}\psi_{0}\end{math}{ }is{ }the{ }integer{ }ring{ }and
\begin{math}\psi_{0}(\bar{\mathnormal{x}}) = \psi_{0}(-\mathnormal{x})\end{math}.{ }Put{ }\begin{math}\mathnormal{h}(\mathnormal{t},\mathnormal{u}) = \mathnormal{t}^{*}Ju\end{math}{ }and
\begin{math}\mathnormal{T}(\mathnormal{t}) = \psi_{0}(\mathnormal{c}_{0} \mathnormal{h}(\mathnormal{t},\mathnormal{t})/2)\rho(\mathnormal{t})\end{math}.{ }Its{ }multiplication{ }factor{ }at
\begin{math}(\mathnormal{t},\mathnormal{u})\end{math}{ }is{ }\begin{math}\psi_{0}(\bar{\mathnormal{c}}_{0} \mathnormal{h}(\mathnormal{u},\mathnormal{t}))\end{math}.{ }In{ }particular{ }it{ }is{ }one{ }on
any{ }integral{ }lattice{ }paired{ }with{ }itself.{ }For{ }a{ }self-dual{ }lattice{ }\begin{math}\mathnormal{L}\end{math}
let{ }\begin{math}\mathnormal{P}_{\mathnormal{L}}\end{math}{ }be{ }the{ }probability{ }average{ }of{ }\begin{math}\mathnormal{T}(\mathnormal{L})\end{math}.{ }It{ }projects{ }onto{ }a
line.{ }Indeed{ }on{ }the{ }translates{ }of{ }the{ }standard{ }vacuum{ }this{ }is
character{ }orthogonality,{ }and{ }every{ }other{ }self-dual{ }lattice{ }is
isometric{ }to{ }the{ }standard{ }one{ }over{ }the{ }split{ }or{ }unramified{ }local
algebra.{ }Covariance{ }of{ }the{ }Heisenberg{ }representation{ }gives{ }the
isomorphism{ }of{ }lines{ }independently{ }of{ }any{ }choice{ }of{ }scalar.

For{ }a{ }second{ }self-dual{ }lattice{ }\begin{math}\mathnormal{M}\end{math}{ }put{ }\begin{math}\mathnormal{I} = \mathnormal{L} \cap \mathnormal{M}\end{math}{ }and
\begin{math}\mathnormal{h} = [\mathnormal{M}:\mathnormal{I}]\end{math}.{ }For{ }a{ }vector{ }\begin{math}\mathnormal{v}\end{math}{ }fixed{ }by{ }\begin{math}\mathnormal{T}(\mathnormal{L})\end{math},{ }averaging{ }over
\begin{math}\mathnormal{M}\end{math}{ }amounts{ }to{ }a{ }finite{ }sum
\begin{displaymath}
 \mathnormal{P}_{\mathnormal{M}} \mathnormal{v} = \mathnormal{h}^{-1}\sum_{\mathnormal{t} \in \mathnormal{M}/\mathnormal{I}}\mathnormal{T}(\mathnormal{t})\mathnormal{v},\qquad
 \langle \mathnormal{v},\mathnormal{P}_{\mathnormal{M}}\mathnormal{v}\rangle = \mathnormal{h}^{-1}\|\mathnormal{v}\|^{2} .
\end{displaymath}
In{ }fact{ }the{ }normalized{ }action{ }on{ }\begin{math}\mathnormal{M}\end{math}{ }is{ }a{ }representation{ }and
\begin{math}\mathnormal{I}\end{math}{ }fixes{ }\begin{math}\mathnormal{v}\end{math}.{ }If{ }\begin{math}\mathnormal{t}\notin \mathnormal{L}\end{math},{ }self-duality{ }supplies{ }a{ }translation
in{ }\begin{math}\mathnormal{L}\end{math}{ }whose{ }commutator{ }with{ }\begin{math}\mathnormal{T}(\mathnormal{t})\end{math}{ }is{ }nontrivial.{ }Invariance{ }of
the{ }pairing{ }then{ }forces{ }\begin{math}\langle \mathnormal{v},\mathnormal{T}(\mathnormal{t})\mathnormal{v}\rangle = 0\end{math}.{ }Just{ }the{ }zero
coset{ }remains.{ }Since{ }the{ }projector{ }is{ }orthogonal,{ }its{ }norm{ }on{ }the
vacuum{ }line{ }is{ }\begin{math}\mathnormal{h}^{-1/2}\end{math}.{ }For{ }a{ }product{ }of{ }finite{ }lattices{ }the{ }index
is{ }the{ }product{ }of{ }these{ }local{ }indices.{ }Wherever{ }the{ }move{ }preserves
\begin{math}\mathnormal{L}\end{math}{ }the{ }local{ }index{ }is{ }one.

\paragraph{An unramified field place, including residue characteristic two.}
Write{ }\begin{math}\mathnormal{q}\end{math}{ }for{ }the{ }residue{ }size{ }of{ }the{ }base{ }field,
\begin{math}\mathnormal{D}(\mathnormal{L},\mathnormal{M}) =\operatorname{length}_{\mathcal{O}_{\mathnormal{E}}}(\mathnormal{L}/(\mathnormal{L} \cap \mathnormal{M}))\end{math}.
It{ }is{ }symmetric{ }by{ }self-duality.{ }The{ }map{ }\begin{math}\mathnormal{P}_{\mathnormal{M}}\end{math}{ }on{ }the{ }\begin{math}\mathnormal{L}\end{math}-line
has{ }norm{ }\begin{math}\mathnormal{q}^{-\mathnormal{D}(\mathnormal{L},\mathnormal{M})}\end{math},{ }by{ }averaging{ }and{ }the{ }commutator{ }test.
We{ }claim{ }the{ }isometries
\begin{displaymath}
 \mathnormal{I}_{\mathnormal{M},\mathnormal{L}} = (-\mathnormal{q})^{\mathnormal{D}(\mathnormal{L},\mathnormal{M})} \mathnormal{P}_{\mathnormal{M}}\big|_{\operatorname{im}\mathnormal{P}_{\mathnormal{L}}}
 \quad\text{satisfy}\quad \mathnormal{I}_{\mathnormal{N},\mathnormal{M}}\mathnormal{I}_{\mathnormal{M},\mathnormal{L}} = \mathnormal{I}_{\mathnormal{N},\mathnormal{L}}.
\end{displaymath}
To{ }check{ }the{ }phase{ }take{ }a{ }unit{ }\begin{math}\mathnormal{L}\end{math}-vector{ }\begin{math}\mathnormal{v}\end{math}{ }and{ }compute
\begin{math}\langle \mathnormal{v},\mathnormal{P}_{\mathnormal{N}}\mathnormal{P}_{\mathnormal{M}} \mathnormal{v}\rangle\end{math}.{ }The{ }integrand{ }on{ }\begin{math}\mathnormal{N} \times \mathnormal{M}\end{math}
is{ }zero{ }unless{ }\begin{math}\mathnormal{n}+\mathnormal{m} \in \mathnormal{L}\end{math},{ }in{ }which{ }case{ }it{ }is
\begin{math}\psi_{0}(\bar{\mathnormal{c}}_{0} \mathnormal{h}(\mathnormal{m},\mathnormal{n}))\end{math}.{ }Put
\begin{displaymath}
 \mathnormal{W} = \{(\mathnormal{n},\mathnormal{m}) \in \mathnormal{N} \times \mathnormal{M}:\mathnormal{n}+\mathnormal{m} \in \mathnormal{L}\}/
   \big((\mathnormal{N} \cap \mathnormal{L},0)+(0,\mathnormal{M} \cap \mathnormal{L})+\{(\mathnormal{a},-\mathnormal{a}):\mathnormal{a} \in \mathnormal{N} \cap \mathnormal{M}\}\big),
\end{displaymath}
where{ }the{ }first{ }two{ }summands{ }denote{ }embedded{ }submodules.{ }The{ }pairing
\begin{displaymath}
 \mathnormal{b}((\mathnormal{n},\mathnormal{m}),(\mathnormal{n}',\mathnormal{m}')) = \mathnormal{h}(\mathnormal{m},\mathnormal{n}') \bmod \mathcal{O}_{\mathnormal{E}}
\end{displaymath}
is{ }skew-Hermitian{ }since{ }\begin{math}\mathnormal{h}(\mathnormal{n}+\mathnormal{m},\mathnormal{n}'+\mathnormal{m}')\end{math}{ }is{ }integral.{ }It{ }descends{ }to
\begin{math}\mathnormal{W}\end{math}{ }and{ }is{ }nonsingular.{ }In{ }fact{ }\begin{math}\mathnormal{m}\end{math}{ }in{ }its{ }radical{ }pairs{ }integrally
with{ }\begin{math}\mathnormal{N} \cap (\mathnormal{M}+\mathnormal{L})\end{math},{ }hence{ }lies{ }in{ }\begin{math}\mathnormal{N}+(\mathnormal{M} \cap \mathnormal{L})\end{math}{ }by{ }lattice{ }duality.
As{ }\begin{math}\mathnormal{m} \in \mathnormal{M}\end{math},{ }subtraction{ }of{ }the{ }stated{ }generators{ }then{ }eliminates{ }both
components.{ }This{ }argument{ }gives
\begin{displaymath}
 \mathnormal{W} \simeq \frac{\mathnormal{M} \cap (\mathnormal{N}+\mathnormal{L})}{(\mathnormal{M} \cap \mathnormal{N})+(\mathnormal{M} \cap \mathnormal{L})}.
\end{displaymath}
Let{ }\begin{math}\mathnormal{J}_{0} = \mathnormal{L} \cap \mathnormal{M} \cap \mathnormal{N}\end{math}{ }and{ }\begin{math}\mathnormal{a} =\operatorname{length}(\mathnormal{L}/\mathnormal{J}_{0})\end{math},
the{ }same{ }for{ }all{ }three{ }lattices.{ }The{ }dual{ }of{ }\begin{math}\mathnormal{J}_{0}\end{math}{ }is{ }the{ }triple
sum,{ }of{ }length{ }\begin{math}2\mathnormal{a}\end{math}{ }modulo{ }\begin{math}\mathnormal{J}_{0}\end{math}.{ }Subtraction{ }of{ }lengths{ }gives
\begin{displaymath}
 \operatorname{length}(\mathnormal{W}) = \mathnormal{D}(\mathnormal{L},\mathnormal{N})+\mathnormal{D}(\mathnormal{M},\mathnormal{N})+\mathnormal{D}(\mathnormal{M},\mathnormal{L})-2\mathnormal{a}.
\end{displaymath}

Choose{ }a{ }trace-zero{ }unit{ }\begin{math}\iota\end{math}{ }in{ }the{ }unramified{ }quadratic{ }ring,
for{ }instance{ }the{ }difference{ }of{ }a{ }lift{ }of{ }a{ }residue{ }generator{ }and
its{ }conjugate.{ }Divide{ }\begin{math}\mathnormal{b}\end{math}{ }by{ }\begin{math}\iota\end{math}{ }to{ }get{ }a{ }Hermitian{ }pairing.
On{ }diagonal{ }values{ }the{ }character{ }becomes{ }the{ }primitive{ }base
character{ }\begin{math}\mathnormal{u} \mapsto \psi_{0}(\bar{\mathnormal{c}}_{0}\iota \mathnormal{u})\end{math}.{ }Indeed
\begin{math}\psi_{0}\end{math}{ }is{ }given{ }by{ }a{ }trace-zero{ }generator{ }of{ }its{ }trace{ }dual
times{ }a{ }base{ }character,{ }and{ }\begin{math}\mathnormal{c}_{0}+\bar{\mathnormal{c}}_{0} = 1\end{math}.
The{ }finite{ }Hermitian{ }module{ }splits{ }orthogonally{ }into{ }cyclic{ }summands
of{ }lengths{ }\begin{math}\mathnormal{j}\end{math}{ }with{ }diagonal{ }entries{ }\begin{math}\mathnormal{a}_{\mathnormal{j}}/\varpi^{\mathnormal{j}}\end{math},{ }\begin{math}\mathnormal{a}_{\mathnormal{j}}\end{math}{ }units
of{ }the{ }base{ }ring.{ }To{ }see{ }this,{ }at{ }the{ }maximal{ }pole{ }order{ }reduce{ }the
pairing{ }to{ }the{ }residue{ }field.{ }Some{ }norm{ }is{ }nonzero{ }there,{ }since
polarization{ }with{ }all{ }scalar{ }multiples{ }and{ }the{ }nondegenerate{ }residue
trace{ }would{ }otherwise{ }force{ }the{ }entire{ }pairing{ }to{ }vanish.{ }Its{ }lift
generates{ }a{ }cyclic{ }summand{ }which{ }splits{ }off{ }by{ }subtracting{ }its
orthogonal{ }projection.{ }Repeat{ }on{ }the{ }complement.

On{ }such{ }a{ }summand{ }the{ }unnormalized{ }norm{ }sum{ }is{ }\begin{math}(-\mathnormal{q})^{\mathnormal{j}}\end{math}.
For{ }\begin{math}\mathnormal{j} = 1\end{math}{ }the{ }norm{ }fibers{ }over{ }nonzero{ }residues{ }have{ }size{ }\begin{math}\mathnormal{q}+1\end{math},
giving{ }\begin{math}1-(\mathnormal{q}+1)\end{math}.{ }For{ }\begin{math}\mathnormal{j}\geq2\end{math}{ }sum{ }first{ }over{ }the{ }last{ }digit.
The{ }cross{ }term{ }is{ }a{ }residue{ }trace,{ }annihilating{ }all{ }arguments{ }not
divisible{ }by{ }\begin{math}\varpi\end{math}.{ }The{ }remaining{ }sum{ }is{ }\begin{math}\mathnormal{q}^{2}\end{math}{ }times{ }the{ }sum
at{ }\begin{math}\mathnormal{j}-2\end{math},{ }starting{ }at{ }one{ }for{ }\begin{math}\mathnormal{j} = 0\end{math}.{ }Thus{ }the{ }phase{ }of{ }the{ }triple
product{ }is{ }\begin{math}(-1)^{\operatorname{length}(\mathnormal{W})}\end{math}.{ }The{ }length{ }identity
proves{ }the{ }claim.{ }This{ }calculation{ }uses{ }no{ }division{ }by{ }two{ }in{ }the
residue{ }ring.

Define{ }the{ }action{ }at{ }\begin{math}\mathnormal{g}\end{math}{ }by{ }transporting{ }the{ }vacuum{ }via
\begin{math}\mathnormal{I}_{gL,\mathnormal{L}}\end{math}{ }and{ }transporting{ }its{ }translates{ }by{ }\begin{math}\mathnormal{t} \mapsto gt\end{math}.
The{ }relations{ }are{ }preserved,{ }since{ }the{ }translates{ }indexed{ }by{ }the
cosets{ }modulo{ }\begin{math}\mathnormal{L}\end{math}{ }are{ }orthogonal{ }and{ }the{ }cocycle{ }is{ }invariant.
Equivariance{ }of{ }the{ }projections{ }and{ }the{ }composition{ }just{ }proved
give{ }the{ }group{ }law.{ }The{ }local{ }splitting{ }character{ }takes{ }a{ }uniformizer
to{ }\begin{math}-1\end{math}{ }and{ }the{ }absolute{ }norm{ }of{ }a{ }uniformizer{ }is{ }\begin{math}\mathnormal{q}^{-2}\end{math}.
Consequently{ }the{ }scalar{ }multiplying{ }\begin{math}\mathnormal{P}_{gL}\mathnormal{v}\end{math}{ }is{ }precisely
\begin{math}\chi_{\mathnormal{f}}(\det \mathnormal{u}_{\mathnormal{g}})\end{math}{ }for{ }\begin{math}\mathnormal{u}_{\mathnormal{g}} \mathnormal{L} = \mathnormal{L} \cap \mathnormal{g}^{-1}\mathnormal{L}\end{math},
\begin{math}\chi_{\mathnormal{f}} = \upsilon_{\mathnormal{f}}|\cdot|_{\mathnormal{E}}^{-1/2}\end{math}.

\paragraph{The split place.}
In{ }dual{ }integral{ }bases{ }write{ }\begin{math}\mathnormal{g} = (\mathnormal{A},\mathnormal{A}^{-\mathnormal{t}})\end{math}.{ }In{ }the{ }first
Schr\"odinger{ }half{ }take{ }the{ }unitary{ }pullback{ }by{ }\begin{math}\mathnormal{A}^{-1}\end{math}{ }times{ }the
unramified{ }phase{ }\begin{math}\upsilon_{1}(\det \mathnormal{A})^{-1}\end{math},{ }where{ }\begin{math}\upsilon_{1}\end{math}
is{ }the{ }first{ }component{ }of{ }\begin{math}\upsilon_{\mathnormal{f}}\end{math}.{ }The{ }pullback{ }includes{ }its
positive{ }Jacobian{ }square{ }root.{ }Its{ }vacuum{ }overlap{ }before{ }the{ }phase
is{ }positive.{ }For{ }elementary{ }divisors{ }\begin{math}\mathnormal{a}_{\mathnormal{i}}\end{math}{ }of{ }\begin{math}\mathnormal{A}\end{math}{ }the{ }two{ }lengths
for{ }\begin{math}\mathnormal{u}_{\mathnormal{g}}\end{math}{ }are{ }\begin{math}\sum(-\mathnormal{a}_{\mathnormal{i}})_{+}\end{math}{ }and{ }\begin{math}\sum(\mathnormal{a}_{\mathnormal{i}})_{+}\end{math}.{ }The{ }second
component{ }of{ }\begin{math}\upsilon_{\mathnormal{f}}\end{math}{ }is{ }inverse{ }to{ }the{ }first,{ }giving{ }just
that{ }phase.{ }This{ }proves{ }the{ }same{ }multiplier{ }at{ }split{ }places.

\paragraph{Real place, parabolics and rational points.}
In{ }the{ }oscillator{ }of{ }a{ }Hermitian{ }space{ }of{ }signature{ }\begin{math}(\mathnormal{p},\mathnormal{q})\end{math}{ }choose
the{ }lift{ }with{ }vacuum{ }coefficient{ }\begin{math}\det(\mathnormal{g}_{--})^{-1}\end{math}.{ }One{ }way
to{ }see{ }the{ }normalization{ }is{ }to{ }restrict{ }the{ }metaplectic{ }Fock{ }action
to{ }the{ }inverse{ }image{ }of{ }\begin{math}\mathnormal{U}(\mathnormal{p},\mathnormal{q})\end{math}.{ }The{ }compact{ }vacuum{ }weights{ }on
the{ }cover{ }are{ }\begin{math}+1/2\end{math}{ }and{ }\begin{math}-1/2\end{math}{ }on{ }the{ }two{ }blocks.{ }These{ }follow
by{ }symmetrizing{ }the{ }creation{ }and{ }annihilation{ }operators{ }in{ }each
circle{ }generator,{ }which{ }gives{ }the{ }number{ }operator{ }plus{ }\begin{math}1/2\end{math}
with{ }the{ }corresponding{ }sign.{ }Tensor{ }by{ }\begin{math}\det^{-1/2}\end{math}{ }on{ }this
cover.{ }The{ }product{ }descends,{ }with{ }weights{ }zero{ }and{ }\begin{math}-1\end{math},{ }as
one{ }checks{ }on{ }the{ }circle{ }generators{ }of{ }the{ }maximal{ }compact.
On{ }a{ }positive{ }hyperbolic{ }block{ }of{ }parameter{ }\begin{math}\mathnormal{s}\end{math}{ }the{ }vacuum{ }overlap
is{ }\begin{math}1/\cosh \mathnormal{s}\end{math}.{ }Indeed{ }in{ }the{ }mixed{ }complex{ }coordinate{ }it{ }is
the{ }overlap{ }of{ }a{ }normalized{ }Gaussian{ }with{ }its{ }unitary{ }dilation{ }by
\begin{math}\mathnormal{e}^{\mathnormal{s}}\end{math},{ }equal{ }to{ }\begin{math}2\mathnormal{e}^{\mathnormal{s}}/(1+\mathnormal{e}^{2\mathnormal{s}})\end{math}.{ }Cartan{ }decomposition{ }and
multiplication{ }by{ }the{ }compact{ }phases{ }give{ }the{ }formula{ }on{ }the
whole{ }group.

On{ }\begin{math}\mathnormal{K}^{*} \oplus \mathnormal{U} \oplus \mathnormal{K}\end{math}{ }take{ }the{ }mixed{ }position{ }on{ }the{ }first
block.{ }The{ }\begin{math}\mathnormal{K}\end{math}-modulation{ }coinvariant{ }is{ }evaluation{ }there{ }at{ }zero.
At{ }a{ }real{ }place{ }the{ }distinct{ }linear{ }frequencies{ }annihilate{ }all{ }derivatives
of{ }point{ }mass,{ }and{ }at{ }a{ }finite{ }place{ }averaging{ }gives{ }support{ }at{ }zero.
A{ }dilation{ }of{ }\begin{math}\mathnormal{K}\end{math}{ }contracts{ }the{ }radical{ }of{ }the{ }stabilizer.{ }The
residual{ }scalar{ }character{ }is{ }invariant{ }under{ }this{ }conjugation,{ }so{ }the
radical{ }acts{ }trivially.{ }On{ }the{ }Levi,{ }the{ }\begin{math}\mathnormal{U}\end{math}-action{ }is{ }the{ }retained
oscillator{ }by{ }tensor{ }products{ }of{ }vacuum{ }coefficients.{ }The{ }action
of{ }\begin{math}\mathnormal{a}\end{math}{ }on{ }\begin{math}\mathnormal{K}\end{math}{ }gives{ }\begin{math}\mathnormal{F}(\mathnormal{x}) \mapsto \mathnormal{c}(\mathnormal{a})\mathnormal{F}(\mathnormal{a}^{*}\mathnormal{x})\end{math}{ }and{ }unitarity
fixes{ }the{ }modulus.{ }In{ }an{ }adapted{ }frame{ }the{ }vacuum{ }has{ }positive
overlap{ }with{ }its{ }dilation,{ }so{ }the{ }phase{ }is{ }that{ }of{ }the{ }vacuum
coefficient.{ }At{ }infinity{ }the{ }negative{ }block{ }is
\begin{math}\mathnormal{a}^{-*}(1+\mathnormal{a}^{*}\mathnormal{a})/2\end{math}.{ }At{ }finite{ }places{ }put
\begin{math}\mathnormal{D}(\mathnormal{A}) = \chi_{\mathnormal{f}}(\det \mathnormal{u}_{\mathnormal{A}})\end{math}{ }for{ }the{ }lattice{ }intersection{ }defining
\begin{math}\mathnormal{u}_{\mathnormal{A}}\end{math}{ }above.{ }Then
\begin{displaymath}
 \mathnormal{D}(\mathnormal{A}^{-1}) = \chi_{\mathnormal{f}}(\det \mathnormal{A})\mathnormal{D}(\mathnormal{A}),\qquad
 \mathnormal{D}(\mathnormal{A}^{*}) = \overline{\mathnormal{D}(\mathnormal{A})},\qquad
 \mathnormal{D}(\mathnormal{a}^{-*})\mathnormal{D}(\mathnormal{a}) = \overline{\chi_{\mathnormal{f}}(\det \mathnormal{a})}\,|\mathnormal{D}(\mathnormal{a})|^{2}.
\end{displaymath}
The{ }first{ }equality{ }transports{ }the{ }intersection{ }by{ }\begin{math}\mathnormal{A}\end{math},{ }the{ }second
uses{ }Smith{ }factors.{ }Hence{ }in{ }both{ }cases{ }the{ }law{ }is
\begin{displaymath}
 \mathnormal{Z}\omega(\mathnormal{g}) = \upsilon(\det \mathnormal{a})^{-1}|\det \mathnormal{a}|_{\mathnormal{E}}^{1/2}\omega_{\mathnormal{U}}(\mathnormal{g}_{0})\mathnormal{Z},
 \qquad\text{as in the Levi splitting law.}
\end{displaymath}

For{ }a{ }global{ }check,{ }the{ }normalized{ }actions{ }commute{ }with{ }orthogonal
sum{ }in{ }the{ }sense{ }of{ }tensor{ }products.{ }This{ }follows{ }on{ }the{ }vacuum
and{ }all{ }translates{ }from{ }the{ }coefficient{ }formulas.{ }The{ }adelic
rational{ }summation{ }functional{ }is{ }the{ }unique{ }continuous{ }functional
up{ }to{ }scalar{ }invariant{ }under{ }rational{ }Heisenberg{ }translations.
Rational{ }modulations{ }force{ }support{ }on{ }rational{ }positions{ }by
adelic{ }duality.{ }At{ }any{ }such{ }position{ }their{ }real{ }differentials{ }span
the{ }cotangent{ }space{ }on{ }a{ }sufficiently{ }small{ }finite{ }open{ }set,{ }excluding
derivatives{ }of{ }evaluations.{ }Rational{ }translations{ }equalize{ }the
coefficients.{ }Thus{ }the{ }rational{ }unitary{ }group{ }acts{ }on{ }that{ }line{ }by
a{ }character.{ }Double{ }the{ }space{ }by{ }adjoining{ }its{ }negative.{ }In{ }this
hyperbolic{ }space{ }the{ }rational{ }Siegel{ }parabolic{ }acts{ }trivially{ }on{ }the
line.{ }In{ }the{ }mixed{ }model{ }its{ }Levi{ }permutes{ }rational{ }positions{ }with
scalar{ }one{ }by{ }the Levi splitting law{ }and{ }the{ }product{ }formula,{ }and{ }its{ }radical{ }multiplies
by{ }rational{ }quadratic{ }phases{ }trivial{ }under{ }the{ }global{ }additive
character.{ }The{ }latter{ }follows{ }directly{ }by{ }commuting{ }a{ }rational
position{ }shift{ }through{ }the{ }radical{ }and{ }evaluating{ }at{ }zero.
The{ }opposite{ }radical{ }has{ }trivial{ }character{ }by{ }conjugation.{ }These
subgroups{ }generate{ }the{ }split{ }unitary{ }group{ }on{ }rational{ }points.
Indeed{ }the{ }relative{ }positions{ }of{ }two{ }maximal{ }isotropic{ }spaces{ }are
indexed{ }by{ }intersection{ }dimension,{ }by{ }Witt{ }extension,{ }and{ }each
required{ }exchange{ }of{ }a{ }hyperbolic{ }pair{ }is{ }a{ }product{ }of{ }upper{ }and
lower{ }shears.{ }On{ }that{ }pair{ }use{ }an{ }invertible{ }skew{ }scalar{ }\begin{math}\mathnormal{u}\end{math}{ }and
the{ }three{ }off-diagonal{ }entries{ }\begin{math}\mathnormal{u},-\mathnormal{u}^{-1},\mathnormal{u}\end{math}{ }alternately{ }to{ }obtain
the{ }exchange{ }up{ }to{ }diagonal{ }scaling.{ }Restrict{ }to{ }the{ }first{ }summand
of{ }the{ }double{ }and{ }factor{ }the{ }rational{ }theta{ }sum.{ }This{ }proves{ }rational
invariance{ }in{ }the{ }original{ }space.{ }The{ }additional{ }determinant
characters{ }are{ }global,{ }so{ }they{ }preserve{ }it.

Finally{ }\begin{math}\beta_{\sigma} = \mathnormal{z} \mathnormal{a}_{\mathnormal{f}}\end{math}{ }with{ }\begin{math}\mathnormal{z}\end{math}{ }norm{ }one{ }and{ }\begin{math}\mathnormal{a}_{\mathnormal{f}}\end{math}{ }a{ }scalar
unit.{ }Covariance{ }puts{ }\begin{math}\mathnormal{L}_{\sigma} \mathnormal{v}_{0}\end{math}{ }on{ }the{ }\begin{math}zL\end{math}-line.{ }Averaging
over{ }\begin{math}gL/(gL \cap \mathnormal{L})\end{math}{ }commutes{ }with{ }\begin{math}\mathnormal{a}_{\mathnormal{f}}\end{math},{ }which{ }permutes{ }the
cosets.{ }Since{ }\begin{math}\mathnormal{z}\end{math}{ }commutes{ }with{ }\begin{math}\mathnormal{g}\end{math},{ }application{ }of{ }the{ }multiplier
formula{ }gives{ }exactly{ }the Weil torsion transformation law,{ }first{ }on{ }the{ }vacuum{ }and{ }then{ }on{ }its
translates.{ }Its{ }scalar{ }has{ }modulus{ }one{ }by{ }principalizing{ }a{ }power{ }of
the{ }determinant{ }ideal.{ }On{ }a{ }split{ }residue{ }box{ }choose{ }\begin{math}\mathnormal{a}_{\mathnormal{f}} = 1\end{math}{ }on
the{ }chosen{ }half{ }and{ }\begin{math}\mathnormal{a}_{\mathnormal{f}} = \chi_{\mathrm{cyc}}(\sigma)\end{math}{ }on{ }its{ }dual.
In{ }the{ }finite{ }Fourier{ }expansion{ }conjugating{ }the{ }coefficient{ }and
scaling{ }the{ }dual{ }translation{ }make{ }the{ }very{ }same{ }permutation{ }of
the{ }dual{ }residues.{ }This{ }explains{ }why{ }the{ }residue{ }itself{ }is{ }unchanged.

\arithmeticsubsection{Uniformity in the stationary Bessel calculation}
Let{ }\begin{math}\mathnormal{w}\end{math}{ }be{ }the{ }highest{ }unit{ }vector{ }of{ }the{ }lowest{ }compact{ }type.
For{ }the{ }compact{ }Cartan{ }the{ }inducing{ }character{ }is
\begin{math}\chi = \lambda-\rho_{\mathnormal{G}}\end{math}.{ }Regularity{ }of{ }\begin{math}\lambda\end{math}{ }in{ }the{ }selected
chamber{ }puts{ }it{ }in{ }the{ }good{ }range [\bref{79}].{ }The{ }bottom{ }weight{ }is
\begin{math}\chi+2(\rho_{\mathnormal{G}}-\rho_{\mathnormal{K}}) = \Lambda\end{math}.{ }The{ }discrete{ }series{ }of [\bref{6}]
with{ }parameter{ }\begin{math}\lambda\end{math}{ }has{ }this{ }same{ }multiplicity-one{ }type{ }and
the{ }same{ }Casimir.{ }The{ }characterization [\bref{92}, { }Proposition{ }6.1] gives
the{ }same{ }module{ }on{ }the{ }special{ }unitary{ }group.{ }The{ }central{ }circle
has{ }integer{ }weight{ }\begin{math}\sum\lambda_{\mathnormal{i}} = \sum\Lambda_{\mathnormal{i}}\end{math},{ }so{ }this{ }also
identifies{ }the{ }action{ }on{ }the{ }full{ }group.{ }The{ }derivation{ }below{ }uses
this{ }identification,{ }with{ }probability{ }Haar{ }on{ }the{ }compact{ }group
\begin{math}\mathnormal{K}\end{math}.

For{ }\begin{math}\mathnormal{Y} > 0\end{math},{ }the{ }embedding{ }in{ }Sun's{ }Theorem{ }6.3 [\bref{87}] sends{ }the
identity{ }on{ }the{ }inducing{ }line{ }to{ }\begin{math}ww^{*}\end{math}.{ }His{ }dimension{ }ratio{ }is
\begin{math}\mathnormal{d}_{\Lambda}\end{math}.{ }In{ }\begin{math}\mathnormal{u}^{*}Yu = \mathnormal{N} \mathnormal{D} \mathnormal{N}^{*}\end{math}{ }with{ }upper{ }unitriangular{ }\begin{math}\mathnormal{N}\end{math},
the{ }basis{ }character{ }contributes{ }\begin{math}\mathnormal{D}^{\chi}\end{math}{ }and{ }the{ }root{ }determinant
contributes{ }\begin{math}\mathnormal{D}^{2\rho_{\mathnormal{G}}}\end{math}.{ }Since{ }the{ }trailing{ }minors{ }are{ }successive
products{ }of{ }diagonal{ }entries,{ }their{ }product{ }with{ }exponents{ }from
\begin{math}-\mu\end{math},{ }\begin{math}\mu = \lambda+\rho_{\mathnormal{G}}\end{math},{ }gives{ }\begin{math}\mathnormal{D}^{-\mu}\end{math}.{ }Thus{ }the
holomorphic{ }matrix
\begin{displaymath}
 \mathcal{E}(\mathnormal{Y}) = \mathnormal{d}_{\Lambda}\int_{\mathnormal{K}}
  \frac{\tau_{\Lambda}(\mathnormal{u})ww^{*}\tau_{\Lambda}(\mathnormal{u})^{*}}
       {\mathnormal{M}_{-\mu}(\mathnormal{u}^{*}Yu)}\,du
\end{displaymath}
gives{ }the{ }compression{ }on{ }the{ }positive{ }cone.{ }The{ }required{ }covariance
extends{ }to{ }\begin{math}\mathcal{E}(aYb) = \tau_{\Lambda}(\mathnormal{a})\mathcal{E}(\mathnormal{Y})
\tau_{\Lambda}(\mathnormal{b})\end{math}{ }near{ }the{ }identity.{ }Indeed{ }for{ }\begin{math}\mathnormal{Y} = \mathnormal{Y}^{*} > 0\end{math}{ }and
\begin{math}\mathnormal{b} = \mathnormal{a}^{*}\end{math}{ }this{ }is [\bref{87}, { }Theorem{ }3.3].{ }This{ }slice{ }is{ }maximal{ }totally
real,{ }and{ }all{ }minors{ }are{ }invertible{ }in{ }the{ }product{ }of{ }balls{ }of
operator{ }radii{ }\begin{math}1/8,1/2,1/8\end{math}{ }about{ }one,{ }since
\begin{math}(9/8)^{2}(3/2)-1 < 1\end{math}.{ }Polar{ }decomposition{ }\begin{math}\mathnormal{g} = kz\end{math}{ }with
\begin{math}\|\mathnormal{g}-1\| < 1/16\end{math}{ }gives{ }\begin{math}\|\mathnormal{z}-1\| < 1/16\end{math}{ }and{ }\begin{math}\|\mathnormal{k}-1\| < 1/8\end{math}.
Consequently{ }\begin{math}\mathnormal{m}_{\lambda}(\mathnormal{g}) = \mathnormal{w}^{*}\mathcal{E}(\mathnormal{g})\mathnormal{w}\end{math}{ }there.{ }Lower
unitriangular{ }left{ }and{ }upper{ }unitriangular{ }right{ }compact-complexified
factors{ }preserve{ }this{ }entry.{ }This{ }is{ }precisely{ }the{ }freedom{ }needed{ }to
remove{ }the{ }within-sign{ }parts{ }of{ }the{ }logarithm.

\paragraph{Weighted remainder without a factor of the largest weight.}
Set{ }\begin{math}\mathnormal{Z} = \log \mathnormal{g}\end{math}{ }for{ }\begin{math}\|\mathnormal{g}-1\|_{\mathnormal{F}} \leq \varepsilon_{0}\end{math}{ }and
\begin{math}\mathnormal{d}_{0} = 2\varepsilon_{0}\leq1/100\end{math}.{ }Put{ }\begin{math}(\mathnormal{A}_{1},\mathnormal{A}_{2},\mathnormal{A}_{3}) = (-\mathnormal{Z}_{-},\mathnormal{Z},-\mathnormal{Z}_{+})\end{math}
as{ }in{ }the{ }preceding{ }calculation,{ }\begin{math}\widehat{\mathnormal{g}} = \prod \mathnormal{e}^{\mathnormal{A}_{\mathnormal{i}}}\end{math}.
For{ }any{ }orthogonal{ }projection{ }\begin{math}\mathnormal{P}\end{math}{ }the{ }remainder{ }after{ }the{ }quadratic
term{ }\begin{math}\mathnormal{S}_{\mathnormal{P}}\end{math}{ }in
\begin{math}\operatorname{tr}\log(1+\mathnormal{P}(\widehat{\mathnormal{g}}-1))\end{math}{ }satisfies
\begin{displaymath}
 |\mathnormal{e}_{\mathnormal{P}}|\leq4000\mathnormal{d}_{0}\max_{\mathnormal{i}}\|[\mathnormal{P},\mathnormal{A}_{\mathnormal{i}}]\|_{\mathnormal{F}}^{2} .
\end{displaymath}
In{ }fact{ }insert{ }a{ }scalar{ }parameter{ }before{ }each{ }\begin{math}\mathnormal{A}_{\mathnormal{i}}\end{math}.{ }Before
splitting{ }into{ }blocks{ }the{ }absolute{ }word{ }coefficients{ }in{ }degree{ }\begin{math}\mathnormal{j}\end{math}
are{ }majorized{ }by{ }\begin{math}[\mathnormal{t}^{\mathnormal{j}}](-\log(2-\mathnormal{e}^{3\mathnormal{t}}))\leq2\cdot6^{\mathnormal{j}}\end{math}.
Split{ }each{ }letter{ }into{ }its{ }diagonal{ }and{ }off-diagonal{ }blocks{ }relative
to{ }\begin{math}\mathnormal{P}\end{math}.{ }All-diagonal{ }words{ }sum{ }to{ }a{ }linear{ }logarithm,{ }and{ }a{ }single
off-diagonal{ }letter{ }has{ }zero{ }trace.{ }In{ }any{ }remaining{ }word{ }bound{ }two
off-diagonal{ }letters{ }in{ }Frobenius{ }norm{ }and{ }the{ }other{ }letters{ }in
operator{ }norm.{ }The{ }resulting{ }series{ }is{ }bounded{ }by
\begin{math}2\sum_{\mathnormal{j}\geq3}12^{\mathnormal{j}} \mathnormal{d}_{0}^{\mathnormal{j}-2}\leq4000\mathnormal{d}_{0}\end{math}{ }times{ }the{ }stated{ }square.

Take{ }a{ }cut{ }\begin{math}\mathnormal{P}\end{math}{ }for{ }\begin{math}-\mu\end{math},{ }put{ }\begin{math}\mathnormal{P}' = uPu^{*}\end{math},
\begin{math}\mathnormal{U} = \|[\mathnormal{P},\mathnormal{Z}]\|_{\mathnormal{F}}\end{math}{ }and{ }\begin{math}\mathnormal{V} = \|\mathnormal{P}'-\mathnormal{P}\|_{\mathnormal{F}}\end{math}.{ }The{ }absolute{ }diagonal{ }sum
of{ }\begin{math}\mathnormal{P}'-\mathnormal{P}\end{math}{ }is{ }\begin{math}\mathnormal{V}^{2}\end{math}{ }by{ }expanding{ }the{ }entries{ }of{ }the{ }unitary{ }\begin{math}\mathnormal{u}\end{math}.
The{ }sum{ }of{ }the{ }three{ }letters{ }is{ }diagonal{ }within{ }signs,{ }so{ }the
linear{ }term{ }changes{ }by{ }at{ }most{ }\begin{math}\mathnormal{d}_{0}\mathnormal{V}^{2}\end{math}.{ }Each{ }off-diagonal{ }block
changes{ }by{ }at{ }most{ }\begin{math}2\mathnormal{d}_{0}\mathnormal{V}\end{math}{ }in{ }Frobenius{ }norm,{ }by{ }changing{ }its{ }two
projections{ }successively.{ }The{ }sum{ }of{ }the{ }absolute{ }quadratic
coefficients{ }is{ }\begin{math}9/2\end{math}.{ }Thus
\begin{displaymath}
 |\mathnormal{S}_{\mathnormal{P}'}-\mathnormal{S}_{\mathnormal{P}}|\leq18\mathnormal{d}_{0} \mathnormal{V}(\mathnormal{U}+2\mathnormal{d}_{0}\mathnormal{V}),\quad
 |\mathnormal{e}_{\mathnormal{P}'}|\leq4000\mathnormal{d}_{0}(\mathnormal{U}+2\mathnormal{d}_{0}\mathnormal{V})^{2} .
\end{displaymath}
For{ }each{ }pair{ }separated{ }by{ }the{ }cut{ }the{ }equal-sign{ }contributions
have{ }multiplier{ }\begin{math}1/2-1+1-1 = -1/2\end{math}{ }on{ }\begin{math}\mathnormal{Z}_{ij}\mathnormal{Z}_{ji}\end{math},{ }and{ }the
opposite-sign{ }contribution{ }has{ }multiplier{ }\begin{math}1/2\end{math}.{ }The{ }Lie{ }algebra
relation{ }\begin{math}\mathnormal{Z}_{ji} = -\epsilon_{\mathnormal{i}}\epsilon_{\mathnormal{j}}\bar{\mathnormal{Z}}_{ij}\end{math}{ }gives
\begin{math}\mathnormal{S}_{\mathnormal{P}} = \mathnormal{U}^{2}/4\end{math}.{ }The{ }combined{ }error{ }is{ }at{ }most
\begin{math}10^{4} \mathnormal{d}_{0}(\mathnormal{U}^{2}+\mathnormal{V}^{2})\end{math}.

Write{ }\begin{math}\mathnormal{Q}_{\mathnormal{a}}(\mathnormal{u}) = \sum_{\mathnormal{i},\mathnormal{j}}|\mathnormal{a}_{\mathnormal{i}}-\mathnormal{a}_{\mathnormal{j}}||\mathnormal{u}_{ij}|^{2}\end{math}{ }and
\begin{math}\mathnormal{q}_{\mathnormal{g}} = \mathnormal{Q}_{-\mu}(\mathnormal{Z})/4\end{math}.{ }Summation{ }over{ }cuts{ }counts{ }each{ }pair{ }with
its{ }weight{ }difference.{ }The{ }determinant{ }power{ }contributes{ }its{ }exact
linear{ }trace.{ }Since{ }\begin{math}|\mu_{\mathnormal{i}}-\Lambda_{\mathnormal{i}}|\leq \mathnormal{r}\end{math}{ }and{ }\begin{math}\|\mathnormal{u}\|_{\mathnormal{F}}^{2} = \mathnormal{r}\end{math},
\begin{displaymath}
 \mathnormal{M}_{-\mu}(\mathnormal{u}^{*}\widehat{\mathnormal{g}} \mathnormal{u})
   = \exp(\mathnormal{q}_{\mathnormal{g}}-\operatorname{tr}(\Lambda \mathnormal{Z})-\mathnormal{R}_{\mathnormal{u}}),\qquad
 |\mathnormal{R}_{\mathnormal{u}}|\leq10^{6}\varepsilon_{0}(\mathnormal{q}_{\mathnormal{g}}+\mathnormal{Q}_{\Lambda}(\mathnormal{u})+\mathnormal{r}^{2}).
\end{displaymath}
This{ }is{ }a{ }relative{ }estimate{ }even{ }for{ }arbitrarily{ }large{ }weight{ }gaps.

For{ }a{ }compression{ }of{ }\begin{math}\mathnormal{u}\end{math}{ }to{ }\begin{math}\mathnormal{P}\end{math},{ }its{ }squared{ }determinant{ }is
\begin{math}\det(1-\mathnormal{B}^{*}\mathnormal{B})\end{math}{ }for{ }\begin{math}\mathnormal{B} = (1-\mathnormal{P})uP\end{math}{ }on{ }that{ }subspace.{ }Since
\begin{math}2\|\mathnormal{B}\|_{\mathnormal{F}}^{2} = \|[\mathnormal{P},\mathnormal{u}]\|_{\mathnormal{F}}^{2}\end{math},{ }we{ }obtain
\begin{math}|\mathnormal{M}_{\Lambda}(\mathnormal{u})|^{2} \leq \mathnormal{e}^{-\mathnormal{Q}_{\Lambda}(\mathnormal{u})/2}\end{math}.
Let{ }\begin{math}\mathnormal{L}\end{math}{ }bound{ }\begin{math}|2\lambda_{\mathnormal{i}}|\end{math},{ }\begin{math}\mathnormal{U}_{*} = \mathnormal{r}+\mathnormal{L}+1\end{math}{ }and
\begin{math}\mathnormal{T} \geq \mathnormal{r}^{2}\max(1,\log \mathnormal{U}_{*})\end{math}.{ }The{ }operator{ }ball{ }of{ }radius
\begin{math}\mathnormal{h}_{*} = (20\mathnormal{U}_{*}^{3})^{-1}\end{math}{ }has{ }compact{ }measure{ }at{ }least
\begin{math}(1+4/\mathnormal{h}_{*})^{-2\mathnormal{r}^{2}}\end{math}{ }by{ }ambient{ }packing.{ }On{ }this{ }ball{ }the{ }minor
product{ }has{ }modulus{ }at{ }least{ }\begin{math}(1-\mathnormal{h}_{*})^{4rU_{*}}\geq1/2\end{math}.
Hence{ }\begin{math}\mathnormal{D}_{\mathnormal{K}} = \int_{\mathnormal{K}}|\mathnormal{M}_{\Lambda}|^{2} \geq \mathnormal{e}^{-20\mathnormal{T}}\end{math}.{ }If
\begin{math}\varepsilon_{0} \mathnormal{T}\leq10^{-12}\end{math}{ }and
\begin{math}\mathnormal{q}_{\mathnormal{g}}+\mathnormal{Q}_{\Lambda}(\mathnormal{u})+\mathnormal{r}^{2}\leq50000\mathnormal{T}\end{math},{ }then{ }\begin{math}|\mathnormal{e}^{\mathnormal{R}_{\mathnormal{u}}}-1|\leq1/10\end{math}.
On{ }the{ }complement{ }use{ }\begin{math}|\mathnormal{e}^{\mathnormal{z}}-1|\leq \mathnormal{e}^{|\mathnormal{z}|}\end{math}{ }and{ }the{ }bound
\begin{math}|\mathnormal{R}_{\mathnormal{u}}|\leq (\mathnormal{q}_{\mathnormal{g}}+\mathnormal{Q}_{\Lambda}(\mathnormal{u})+\mathnormal{r}^{2})/4\end{math}.{ }The{ }weighted{ }error{ }before
division{ }by{ }\begin{math}\mathnormal{D}_{\mathnormal{K}}\end{math}{ }is{ }at{ }most{ }\begin{math}\mathnormal{e}^{-5100\mathnormal{T}}\end{math}.{ }Integration{ }proves
the dephased quadratic oscillation bound.{ }For{ }the{ }compact{ }highest{ }coefficient{ }\begin{math}\mathnormal{h}_{pp}^{\mathnormal{a}_{\mathnormal{v}}}\end{math}{ }the
single{ }logarithm{ }with{ }\begin{math}\mathnormal{P}\end{math}{ }the{ }\begin{math}\mathnormal{p}\end{math}-coordinate{ }has{ }quadratic{ }term
\begin{math}-\|[\mathnormal{P},\log \mathnormal{h}]\|_{\mathnormal{F}}^{2}/4\end{math}.{ }The{ }same{ }proof{ }gives{ }an{ }exponent{ }error
at{ }most{ }\begin{math}32000\varepsilon_{0} \mathnormal{q}_{\mathnormal{H}}\end{math},
\begin{math}\mathnormal{q}_{\mathnormal{H}} = \mathnormal{a}_{\mathnormal{v}}\|[\mathnormal{P},\log \mathnormal{h}]\|_{\mathnormal{F}}^{2}/4\end{math}.{ }The{ }conclusion{ }includes{ }\begin{math}\mathnormal{a}_{\mathnormal{v}} = 0\end{math}.

\paragraph{Uniform size of the stationary representative.}
Put{ }\begin{math}\mathnormal{n} = \rho+1\end{math}.{ }In{ }the{ }interpolating{ }frame{ }of{ }the interpolating Witt-frame trace identity{ }retain{ }the
additional{ }columns{ }\begin{math}\mathnormal{V}_{\mathnormal{j}}\end{math}{ }up{ }to{ }\begin{math}\mathnormal{j} = 2\rho\end{math}.{ }Since{ }the{ }nodes{ }are
distinct{ }integers,{ }their{ }Euclidean{ }lengths{ }are{ }bounded{ }by
\begin{math}\mathnormal{M}_{0} = \sqrt{2\mathnormal{n}}(3\mathnormal{B}_{\mathnormal{v}}+\mathnormal{a}_{\mathnormal{v}})^{2\mathnormal{n}-1}\end{math}.{ }Perform{ }ordinary{ }Gram-Schmidt
without{ }normalization{ }on{ }\begin{math}\mathnormal{V}_{0},\ldots,\mathnormal{V}_{\rho}\end{math}{ }in{ }the{ }Euclidean
unitary{ }frame.{ }The{ }new{ }column{ }\begin{math}\widetilde{\mathnormal{V}}_{\mathnormal{j}}\end{math}{ }has{ }Hermitian
pairing{ }\begin{math}-1\end{math}{ }with{ }\begin{math}\mathnormal{V}_{2\rho-\mathnormal{j}}\end{math}{ }by{ }the{ }interpolation{ }identities.
Its{ }length{ }is{ }therefore{ }between{ }\begin{math}\mathnormal{M}_{0}^{-1}\end{math}{ }and{ }\begin{math}\mathnormal{M}_{0}\end{math}.{ }The{ }column
operations{ }belong{ }to{ }the{ }allowed{ }unipotent{ }action.{ }Indeed{ }for
isotropic{ }columns{ }\begin{math}\mathnormal{E}\end{math},{ }duals{ }\begin{math}\mathnormal{E}^{*}\end{math}{ }here{ }denoting{ }the{ }dual{ }column
array,{ }the{ }change{ }\begin{math}\mathnormal{E} \mapsto EA\end{math},{ }\begin{math}\mathnormal{z} \mapsto \mathnormal{z}+Ev\end{math}{ }extends{ }by
\begin{displaymath}
 \mathnormal{E}^{*}\longmapsto(\mathnormal{E}^{*}+zv^{*}+Evv^{*}/2)(\mathnormal{A}^{*})^{-1}
\end{displaymath}
for{ }upper{ }unitriangular{ }\begin{math}\mathnormal{A}\end{math},{ }by{ }direct{ }pairing.{ }The{ }duals
\begin{math}\mathnormal{J}_{1}\widetilde{\mathnormal{V}}_{\mathnormal{j}}/\|\widetilde{\mathnormal{V}}_{\mathnormal{j}}\|^{2}\end{math}{ }for{ }\begin{math}\mathnormal{j} < \rho\end{math}{ }are
isotropic{ }and{ }orthogonal{ }to{ }the{ }new{ }last{ }column{ }in{ }the{ }Hermitian
form.{ }They{ }can{ }be{ }installed{ }by{ }the{ }unipotent{ }fixing{ }\begin{math}\mathnormal{E},\mathnormal{z}\end{math}.
In{ }fact{ }any{ }such{ }array{ }is{ }\begin{math}\mathnormal{E}^{*}+\mathnormal{X}_{0} \mathnormal{C}+EB\end{math}{ }with
\begin{math}\mathnormal{B}+\mathnormal{B}^{*}+\mathnormal{C}^{*}\mathnormal{C} = 0\end{math},{ }and{ }one{ }changes{ }\begin{math}\mathnormal{X}_{0}\end{math}{ }to{ }\begin{math}\mathnormal{X}_{0}-EC^{*}\end{math}.
This{ }fixes{ }the{ }sizes{ }of{ }the{ }columns{ }needed{ }for{ }the{ }negative
projection{ }\begin{math}\mathnormal{P}_{-}\end{math}.{ }For{ }the{ }adjusted{ }inverse{ }\begin{math}\mathnormal{G}\end{math}{ }of{ }the{ }stationary
representative,{ }\begin{math}GG^{*} = \mathnormal{J}_{1}+2GP_{-}\mathnormal{G}^{*}\end{math}{ }and
\begin{math}\|GP_{-}\|_{\mathnormal{F}}^{2} \leq (2\rho+1)\mathnormal{M}_{0}^{2}\end{math}.{ }Since{ }inversion{ }preserves
operator{ }norm,{ }\begin{math}\operatorname{size}(\mathnormal{x}_{0})\leq8nM_{0} \leq \mathnormal{b}^{5\mathnormal{n}}\end{math}
by{ }\begin{math}3\mathnormal{B}_{\mathnormal{v}}+\mathnormal{a}_{\mathnormal{v}}\leq2\mathnormal{b}^{2}\end{math}.{ }The{ }original{ }representative{ }still{ }gives
the{ }phase{ }identity.

\paragraph{Why only the common zero block may rotate.}
Let{ }\begin{math}\beta = \mathnormal{b}^{3}\end{math},{ }\begin{math}\mathnormal{q}_{0} = (\mathnormal{r}+\mathnormal{k})^{2}\end{math},{ }\begin{math}\mathnormal{T} = \mathnormal{q}_{0}\log\beta\end{math},
\begin{math}\varepsilon = 10^{-13}/\mathnormal{T}\end{math}.{ }The{ }weights{ }of{ }\begin{math}-\Lambda\end{math}{ }outside
the{ }common{ }block{ }\begin{math}\mathnormal{X}\end{math}{ }lie{ }between{ }\begin{math}\mathnormal{B}_{\mathnormal{v}}\end{math}{ }and{ }\begin{math}3\mathnormal{B}_{\mathnormal{v}}\end{math}.{ }Suppose
\begin{math}\|\mathnormal{O}(\mathnormal{g}_{\mathnormal{s}})\|_{\mathnormal{F}} \leq \varepsilon\end{math}.{ }With{ }\begin{math}\mathnormal{A} = \mathnormal{g}_{\mathnormal{s}}-1\end{math},
\begin{displaymath}
 -2\operatorname{Re}\mathnormal{A}_{ii}
   = \sum_{\mathnormal{j}}\epsilon_{\mathnormal{i}}\epsilon_{\mathnormal{j}}|\mathnormal{A}_{ij}|^{2}.
\end{displaymath}
By{ }the interpolating Witt-frame trace identity{ }the{ }real{ }trace{ }weighted{ }by{ }\begin{math}\Lambda\end{math}{ }equals
\begin{math}\mathnormal{a}_{\mathnormal{v}}\operatorname{Re}(\mathnormal{h}_{pp}-1)\leq0\end{math}.{ }Multiply{ }the{ }row{ }identities
by{ }\begin{math}-\Lambda_{\mathnormal{i}}\end{math}{ }and{ }add.{ }The{ }total{ }weighted{ }unsigned{ }sum{ }of{ }squares
is{ }bounded{ }by{ }twice{ }the{ }off-sign{ }contribution,{ }at{ }most
\begin{math}6 \mathnormal{B}_{\mathnormal{v}}\varepsilon^{2}\end{math}.{ }Thus{ }the{ }rows{ }outside{ }\begin{math}\mathnormal{X}\end{math}{ }contribute{ }at{ }most
\begin{math}6\varepsilon^{2}\end{math}{ }without{ }weights.{ }Block{ }\begin{math}\mathnormal{g}_{\mathnormal{s}}\end{math}{ }as
\begin{math}\left(\begin{smallmatrix}\mathnormal{a}&\mathnormal{b}'\\ \mathnormal{c}&\mathnormal{d}'\end{smallmatrix}\right)\end{math}
for{ }\begin{math}\mathnormal{X} \oplus \mathnormal{X}^{\perp}\end{math}.{ }From{ }\begin{math}\mathnormal{a}^{*}\mathnormal{a} = 1-\mathnormal{c}^{*}\mathnormal{J}'\mathnormal{c}\end{math}{ }and
\begin{math}\mathnormal{a}^{*}\mathnormal{b}' = -\mathnormal{c}^{*}\mathnormal{J}'\mathnormal{d}'\end{math}{ }we{ }obtain
\begin{displaymath}
 \||\mathnormal{a}|-1\|_{\mathnormal{F}}\leq6\varepsilon^{2},\qquad
 \|\mathnormal{b}'\|_{\mathnormal{F}} \leq \sqrt6\varepsilon(1+3\varepsilon)/
                    \sqrt{1-6\varepsilon^{2}}\leq3\varepsilon .
\end{displaymath}
Remove{ }the{ }polar{ }unitary{ }of{ }\begin{math}\mathnormal{a}\end{math}{ }by{ }left{ }multiplication{ }in{ }the
common{ }\begin{math}\mathnormal{U}(\mathnormal{X})\end{math}.{ }It{ }fixes{ }both{ }highest{ }lines{ }pointwise{ }since{ }their
weights{ }on{ }this{ }block{ }vanish{ }and{ }the{ }lowering{ }norms{ }are{ }the
corresponding{ }weight{ }differences.{ }It{ }preserves{ }the{ }phase{ }and
operator{ }norm.{ }Now{ }\begin{math}\|\mathnormal{g}_{\mathnormal{s}}-1\|_{\mathnormal{F}}\leq10\varepsilon\end{math},{ }and{ }the
unweighted{ }trace{ }identity{ }bounds{ }\begin{math}\|\mathnormal{h}_{\mathnormal{s}}-1\|_{\mathnormal{F}}^{2}\end{math}{ }by
\begin{math}\|\mathnormal{g}_{\mathnormal{s}}-1\|_{\mathnormal{F}}^{2}\end{math}.{ }The{ }logarithmic{ }phase{ }identity{ }follows{ }by
finite{ }differences{ }at{ }the{ }moved{ }point.{ }Applying{ }the{ }two{ }estimates
with{ }\begin{math}\varepsilon_{0} = 10\varepsilon\end{math}{ }gives{ }the{ }near{ }part{ }of{ }(D.6)
for{ }\begin{math}\mathnormal{m}_{\lambda}(\mathnormal{g}_{\mathnormal{s}})\overline{\mathnormal{m}_{\eta}(\mathnormal{h}_{\mathnormal{s}})}\mathnormal{e}^{-\phi(\mathnormal{s})}\end{math}.

On{ }the{ }complement,{ }\begin{math}\mathnormal{A}_{*} = \mathnormal{r}^{7}\geq10^{30}\mathnormal{T}^{3}\end{math}{ }eventually{ }since
\begin{math}\mathnormal{r} \geq \mathnormal{x}^{5}\end{math}{ }and{ }\begin{math}\log \mathnormal{b} \leq \mathnormal{x}^{1/100}\end{math}.{ }The{ }first{ }estimate{ }of
the matrix-coefficient Gaussian decay bound{ }gives{ }\begin{math}|\mathnormal{m}_{\lambda}|\leq \mathnormal{e}^{-\mathnormal{A}_{*}\varepsilon^{2}/8}
\leq \mathnormal{e}^{-1250\mathnormal{T}}\end{math}.{ }The{ }geometric{ }mean{ }with{ }its{ }operator{ }estimate
at{ }exponent{ }\begin{math}16\mathnormal{q}_{0}\end{math}{ }gives{ }the{ }far{ }part{ }of{ }(D.6).{ }On{ }the{ }common
operator{ }ball{ }of{ }radius{ }\begin{math}(200\beta^{5})^{-1}\end{math}{ }the{ }two{ }quadratic
forms{ }are{ }at{ }most{ }\begin{math}\beta^{2}(200\beta^{5})^{-2}\end{math},{ }so{ }each{ }modulus
is{ }at{ }least{ }\begin{math}1/2\end{math}.{ }Packing{ }the{ }graph{ }of{ }the{ }pair{ }inside{ }the{ }two
norm{ }balls{ }of{ }radius{ }two{ }costs{ }at{ }most
\begin{math}(1+1600\beta^{5})^{2(\mathnormal{r}^{2}+\mathnormal{k}^{2})} \leq \beta^{11\mathnormal{q}_{0}}\end{math}.
This{ }completes{ }the{ }small-ball{ }packing{ }estimate{ }for{ }(D.6).

\paragraph{A majorant independent of the stationary value.}
Let{ }\begin{math}\mathnormal{M} = 8\mathnormal{r}^{2}+1\end{math},{ }\begin{math}\mathnormal{C} = 16^{\mathnormal{M}}\end{math},{ }\begin{math}\mathnormal{P} = \mathnormal{b}^{\mathnormal{M}+60\mathnormal{q}_{0}}\end{math},
\begin{math}\alpha = \|\mathnormal{Y}(\mathnormal{x}_{0})\|\end{math},{ }\begin{math}\omega_{\mathnormal{j}}(\mathnormal{g}) = (2/\|\mathnormal{g}\|)^{\mathnormal{j}}\end{math},
\begin{math}\mathnormal{I} = \int\omega_{2\mathnormal{M}}\end{math}.{ }For{ }\begin{math}\mathnormal{t} = \mathnormal{x}_{0}^{-1}sy\end{math}{ }we{ }have
\begin{math}\int_{\mathnormal{S}}\omega_{\mathnormal{M}}(\mathnormal{t})ds \leq \mathnormal{P}\alpha\end{math}.{ }Define
\begin{displaymath}
 \Phi(\mathnormal{y}) = \int_{\mathnormal{S}}\omega_{2\mathnormal{M}}(\mathnormal{t})\,ds,\qquad
 \mathnormal{d}\mu_{0}(\mathnormal{g}) = \frac{CP\alpha}{\operatorname{vol}\mathnormal{B}_{\mathnormal{G}}(1)}
                        \omega_{\mathnormal{M}}(\mathnormal{g})\,dg .
\end{displaymath}
If{ }\begin{math}tg \in \mathnormal{B}_{\mathnormal{G}}(1)\end{math},{ }then{ }\begin{math}\|\mathnormal{g}\|\leq2\|\mathnormal{t}\|\end{math}{ }and
\begin{math}\operatorname{size}(yg)\leq2\mathnormal{b}^{5\mathnormal{n}}\end{math}.{ }The{ }measure{ }of{ }this
translation{ }set{ }is{ }at{ }least{ }\begin{math}\mathnormal{P}\alpha\omega_{\mathnormal{M}}(\mathnormal{t})\end{math}.{ }Multiply{ }by
\begin{math}\omega_{\mathnormal{M}}(\mathnormal{t})\end{math}{ }and{ }integrate{ }in{ }\begin{math}\mathnormal{s}\end{math}{ }to{ }get
\begin{math}\Phi(\mathnormal{y}) \leq \mu_{0}\{\mathnormal{g}:\operatorname{size}(yg) \leq \mathnormal{b}^{6\mathnormal{n}+2}\}\end{math}.
Also{ }\begin{math}\mu_{0}(\mathnormal{G}) \leq \mathnormal{C}^{2}\mathnormal{P}\alpha\end{math},{ }\begin{math}\int\Phi = \mathnormal{I}\end{math}{ }on{ }the{ }unipotent
quotient.{ }Reproduction{ }at{ }\begin{math}\mathnormal{x}_{0}\end{math},{ }Cauchy-Schwarz{ }and{ }disintegration
give{ }\begin{math}\alpha^{2} \leq \delta^{2} \mathnormal{I}\int\|\mathnormal{Y}\|^{2}\Phi\end{math},{ }whence
\begin{math}\alpha \leq \delta^{2} \mathnormal{I} \mathnormal{C}^{2}\mathnormal{P}\|\mathnormal{Y}\|_{2}^{2}\end{math}.{ }Thus{ }normalizing{ }both
\begin{math}\Phi,\mu_{0}\end{math}{ }by{ }\begin{math}\sqrt{\dim V}/\|\mathnormal{Y}\|_{2}\end{math}{ }bounds{ }their{ }product
of{ }masses{ }by{ }\begin{math}(\dim V)(\delta \mathnormal{I} \mathnormal{C}^{2}\mathnormal{P})^{2}\end{math}.
For{ }completeness{ }\begin{math}\delta \mathnormal{I} \leq \exp(\mathnormal{O}(\mathnormal{r}^{2}\log \mathnormal{b}))\end{math}{ }follows{ }from
a{ }ball{ }of{ }radius{ }\begin{math}(200(\mathnormal{L}+\mathnormal{r}+1)^{5})^{-1}\end{math}{ }on{ }which{ }\begin{math}|\mathnormal{m}_{\lambda}|\end{math}
is{ }at{ }least{ }\begin{math}1/2\end{math},{ }followed{ }by{ }the{ }radial{ }integration{ }of{ }the radial covering-ball integral
with{ }that{ }radius.{ }For{ }the{ }ball,{ }the{ }adjoints{ }of{ }the{ }matrix{ }units{ }are
\begin{math}\mathnormal{E}_{ab}^{*} = \epsilon_{\mathnormal{a}}\epsilon_{\mathnormal{b}}\mathnormal{E}_{ba}\end{math},{ }so{ }the{ }sum{ }of{ }squared
derivative{ }norms{ }equals{ }the{ }form{ }of{ }\begin{math}2\mathnormal{C}_{\mathnormal{K}}-\mathnormal{C}_{\mathnormal{G}}\end{math}.{ }On{ }words{ }of
length{ }\begin{math}\mathnormal{j}\end{math}{ }the{ }compact{ }highest{ }coordinates{ }are{ }bounded{ }by
\begin{math}(\mathnormal{L}+\mathnormal{r}-1)/2+\mathnormal{j}\end{math}{ }by{ }tensoring{ }with{ }the{ }adjoint{ }representation.{ }The
two{ }Casimir{ }eigenvalue{ }formulas{ }bound{ }the{ }form{ }by
\begin{math}3\mathnormal{r}(\mathnormal{L}+\mathnormal{r}+1+\mathnormal{j})^{2}\end{math}.{ }Applying{ }Cauchy-Schwarz{ }to{ }the{ }entries,{ }then
integrating{ }the{ }logarithmic{ }derivative{ }for{ }\begin{math}\mathnormal{j} = 0\end{math},{ }gives{ }the{ }ball.
The{ }resulting{ }product{ }of{ }masses{ }is{ }at{ }most{ }\begin{math}\mathnormal{b}^{2\mathnormal{r}^{3}}\dim V\end{math}.
For{ }words{ }up{ }to{ }\begin{math}2\mathnormal{n}^{2}\end{math}{ }each{ }derivative{ }costs{ }at{ }most{ }\begin{math}\mathnormal{b}^{5}\end{math}.
The{ }decay{ }exponent{ }\begin{math}2\mathnormal{M}+3\mathnormal{r}^{3} \mathnormal{f}\end{math}{ }fits{ }inside{ }the{ }opposite-sign{ }gap
since{ }\begin{math}\mathnormal{f} = \mathnormal{o}(\mathnormal{r}^{4})\end{math}.{ }On{ }the{ }discarded{ }set{ }\begin{math}\|\mathnormal{t}\| > 2\mathnormal{b}\end{math}{ }for{ }every
\begin{math}\mathnormal{s}\end{math},{ }giving{ }the discarded-tail majorant bound{ }with{ }this{ }same{ }majorant.

\arithmeticsubsection{The two orientations of the real test}
Fix{ }an{ }arrow{ }and{ }write{ }\begin{math}\mathnormal{R} = \mathnormal{R}_{\mathnormal{j}}\end{math},{ }\begin{math}\mathnormal{R}' = \mathnormal{R}+\mathnormal{t}\end{math},
\begin{math}\gamma = \lfloor \mathnormal{R}/2\rfloor-\mathnormal{w}_{\mathnormal{j}+1}\end{math},
\begin{math}\gamma' = \lfloor \mathnormal{R}'/2\rfloor-\mathnormal{w}_{\mathnormal{j}+1}\end{math}.{ }These{ }are{ }the{ }two
determinant{ }exponents{ }at{ }infinity,{ }unchanged{ }by{ }the{ }finite{ }twist.
We{ }check{ }the{ }actual{ }representations{ }entering{ }a{ }bilinear{ }lift.

\paragraph{The signs and the oscillator.}
For{ }the{ }two{ }Hermitian{ }sign{ }matrices{ }\begin{math}\mathnormal{J}_{\mathnormal{V}},\mathnormal{J}_{\mathnormal{W}}\end{math},{ }put
\begin{math}\mathnormal{c}_{\tau} =\operatorname{Im}\tau(\mathnormal{j}_{\mathrm{Weil}})\end{math}.{ }The{ }identification
\begin{math}\mathnormal{v} \otimes \mathnormal{w} \mapsto \mathnormal{c}_{\tau}^{-1/2}vw^{\mathnormal{t}}\end{math}{ }carries{ }the{ }tensor{ }trace
form{ }for{ }\begin{math}\mathnormal{J}_{\mathnormal{V}},iJ_{\mathnormal{W}}\end{math}{ }to{ }the{ }trace{ }of
\begin{math}\tau(\mathnormal{j}_{\mathrm{Weil}})\operatorname{tr}(\mathnormal{Y}^{\dagger} \mathnormal{X})\end{math}{ }by{ }multiplying
rank-one{ }matrices.{ }With{ }real{ }character{ }\begin{math}\mathnormal{u} \mapsto \mathnormal{e}^{-2\pi iu}\end{math}
on{ }half{ }this{ }form{ }the{ }two{ }cocycles{ }agree.{ }The{ }tensor{ }action{ }is
\begin{math}hXg^{\mathnormal{t}}\end{math}{ }and{ }the{ }Hom{ }action{ }is{ }\begin{math}hXg^{-1}\end{math},{ }related{ }by{ }inverse
transpose{ }on{ }the{ }source.{ }If{ }the{ }signatures{ }are{ }\begin{math}(\mathnormal{p},\mathnormal{q})\end{math}{ }and
\begin{math}(\mathnormal{p}',\mathnormal{q}')\end{math},{ }the{ }vacuum{ }weights{ }in{ }the{ }Hom{ }action{ }are
\begin{math}\gamma-\mathnormal{q},\gamma-\mathnormal{p}\end{math}{ }on{ }target{ }signs{ }and
\begin{math}\mathnormal{q}'-\gamma',\mathnormal{p}'-\gamma'\end{math}{ }on{ }source{ }signs.{ }Indeed{ }the{ }inverse
negative-block{ }determinant{ }contributes{ }once{ }for{ }every{ }pair{ }of
opposite{ }signs,{ }with{ }inversion{ }on{ }the{ }source.{ }After{ }inverse
transpose{ }and{ }removal{ }of{ }the{ }two{ }centers
\begin{math}\gamma-\mathnormal{R}/2,\gamma'-\mathnormal{R}'/2\end{math},{ }respectively,{ }we{ }obtain
\begin{math}\pm(\mathnormal{p}-\mathnormal{q})/2\end{math}{ }and{ }\begin{math}\pm(\mathnormal{p}'-\mathnormal{q}')/2\end{math},{ }as{ }on{ }the{ }genuine{ }covers{ }in
[\bref{77}].{ }In [\bref{54}, { }Sections{ }2{ }and{ }4.1, { }Lemma{ }7.10] this{ }uses{ }powers
\begin{math}2\gamma'-\mathnormal{R}',2\gamma-\mathnormal{R}\end{math}{ }of{ }\begin{math}\mathnormal{z}/|\mathnormal{z}|\end{math}{ }in{ }the{ }left{ }tensor{ }action.
They{ }have{ }the{ }required{ }parities.{ }The{ }change{ }back{ }to{ }the{ }Hom
action{ }inverts{ }the{ }first{ }character.{ }This{ }also{ }identifies{ }the
contragredient{ }on{ }the{ }smaller{ }group,{ }since{ }the{ }automorphism
\begin{math}\mathnormal{g} \mapsto \mathnormal{g}^{-\mathnormal{t}}\end{math}{ }negates{ }the{ }compact{ }Cartan{ }entries{ }and{ }preserves
their{ }sign{ }blocks.

Write{ }\begin{math}\mathnormal{l}_{\mathnormal{j}}\end{math}{ }for{ }the{ }actual{ }doubled{ }parameter.{ }The{ }centered{ }entries
on{ }the{ }two{ }sides{ }in{ }the{ }Hom{ }action{ }are
\begin{math}\mathnormal{l}_{\mathnormal{j}+1}-2\gamma+\mathnormal{R}\end{math}{ }and{ }\begin{math}-\mathnormal{l}_{\mathnormal{j}}+2\gamma'-\mathnormal{R}'\end{math}.
The{ }parity{ }shifts{ }cancel.{ }Each{ }common{ }pair{ }has{ }centers{ }\begin{math}\mathnormal{x},-\mathnormal{x}\end{math}
where{ }\begin{math}\mathnormal{x}\end{math}{ }is{ }its{ }unshifted{ }doubled{ }entry{ }plus{ }\begin{math}2\mathnormal{w}_{\mathnormal{j}+1}\end{math}.
For{ }a{ }stem{ }indexed{ }by{ }\begin{math}\mathnormal{a}\end{math}{ }this{ }is{ }\begin{math}2\mathnormal{h}_{2}+2(\mathnormal{j}-\mathnormal{a})\mathnormal{h}\end{math}.{ }The{ }signs
change{ }precisely{ }at{ }\begin{math}\mathnormal{a} \geq \mathnormal{j}+1\end{math},{ }where{ }\begin{math}\mathnormal{x} < 0\end{math}.{ }All{ }other{ }old
centers{ }on{ }the{ }target{ }are{ }positive.{ }The{ }new{ }positive{ }block{ }has
centers{ }\begin{math}\mathnormal{t}-1-2\mathnormal{b}\end{math}{ }for{ }\begin{math}0 \leq \mathnormal{b} < \mathnormal{t}\end{math}.{ }Old{ }centers{ }have{ }modulus{ }at
least{ }the{ }minimum{ }of
\begin{math}2\mathnormal{w}_{\mathnormal{j}+1}-\mathnormal{k}+2,2\mathnormal{h}_{2},2\mathnormal{h}-(\mathnormal{t}-1)\end{math},{ }exceeding{ }\begin{math}\mathnormal{t}+1\end{math}{ }and{ }\begin{math}\mathnormal{R}+\mathnormal{R}'\end{math}.
Within{ }each{ }list{ }the{ }entries{ }are{ }distinct.{ }The{ }large{ }increments
\begin{math}\mathnormal{h} = 2\mathnormal{r}^{8}\end{math}{ }separate{ }the{ }lists,{ }since{ }the{ }stem{ }centers{ }are{ }odd
multiples{ }of{ }\begin{math}\mathnormal{h}\end{math}{ }and{ }the{ }added{ }blocks{ }lie{ }within{ }\begin{math}\mathnormal{t}-1\end{math}{ }of{ }even
multiples.{ }The{ }nearest{ }possible{ }negative{ }stem{ }on{ }the{ }target{ }is
at{ }\begin{math}\mathnormal{a} = \mathnormal{j}+2\end{math}{ }or{ }later.{ }Thus{ }its{ }distance{ }from{ }the{ }new{ }block{ }is{ }at
least{ }\begin{math}3\mathnormal{h}-\mathnormal{t}+1\end{math},{ }and{ }all{ }opposite-sign{ }gaps{ }in{ }ordinary{ }units{ }are
at{ }least{ }\begin{math}\mathnormal{h} > 500(\mathnormal{R}+\mathnormal{R}')^{3}\end{math}.

To{ }see{ }the{ }compact{ }line{ }itself,{ }let{ }\begin{math}\mathnormal{a}_{\mathnormal{i}}\end{math}{ }be{ }a{ }row{ }sign{ }and
\begin{math}\mathnormal{a}'_{\mathnormal{i}} = \mathnormal{a}_{\mathnormal{i}}\operatorname{sgn}\mathnormal{x}_{\mathnormal{i}}\end{math}{ }its{ }matched{ }column{ }sign.
Subtract{ }the{ }vacuum{ }weight{ }from{ }the{ }bottom{ }weight{ }at{ }row{ }\begin{math}\mathnormal{i}\end{math},
obtaining{ }\begin{math}\mathnormal{d}_{\mathnormal{i}}\end{math}.{ }The{ }compact{ }and{ }noncompact{ }root{ }counts{ }give
\begin{displaymath}
 2\mathnormal{d}_{\mathnormal{i}} = \mathnormal{x}_{\mathnormal{i}}+\sum_{\mathnormal{u}} \mathnormal{a}_{\mathnormal{i}} \mathnormal{a}_{\mathnormal{u}}\operatorname{sgn}(\mathnormal{x}_{\mathnormal{u}}-\mathnormal{x}_{\mathnormal{i}})
                       -\sum_{\mathnormal{v}} \mathnormal{a}_{\mathnormal{i}} \mathnormal{a}'_{\mathnormal{v}} .
\end{displaymath}
For{ }a{ }new{ }row{ }the{ }old{ }terms{ }cancel{ }pairwise{ }and{ }the{ }new{ }sum
is{ }\begin{math}2\mathnormal{b}-\mathnormal{t}+1\end{math},{ }giving{ }zero.{ }For{ }a{ }common{ }row{ }add{ }the{ }column
formula,{ }with{ }centers{ }reversed.{ }For{ }each{ }other{ }matched{ }pair
the{ }sum{ }cancels{ }directly{ }when{ }its{ }center{ }has{ }the{ }same{ }sign{ }as
\begin{math}\mathnormal{x}_{\mathnormal{i}}\end{math}.{ }For{ }the{ }opposite{ }sign{ }use
\begin{math}\operatorname{sgn}(\mathnormal{x}_{\mathnormal{u}}-\mathnormal{x}_{\mathnormal{i}}) =\operatorname{sgn}(\mathnormal{x}_{\mathnormal{u}})\end{math}.
The{ }new{ }rows{ }contribute{ }\begin{math}-\mathnormal{a}_{\mathnormal{i}}\operatorname{sgn}(\mathnormal{x}_{\mathnormal{i}})\end{math}{ }each,
canceled{ }by{ }the{ }corresponding{ }column{ }vacuum{ }subtraction{ }in{ }the
column{ }formula.{ }Thus{ }the{ }mate{ }has{ }relative{ }weight{ }\begin{math}-\mathnormal{d}_{\mathnormal{i}}\end{math}.
The{ }correction{ }is{ }bounded{ }by{ }\begin{math}\mathnormal{R}+\mathnormal{R}'\end{math},{ }so
\begin{math}\operatorname{sgn}\mathnormal{d}_{\mathnormal{i}} =\operatorname{sgn}\mathnormal{x}_{\mathnormal{i}}\end{math}.{ }In{ }each{ }of
the{ }four{ }sign{ }rectangles{ }multiply{ }the{ }minors{ }of{ }the{ }paired
indices{ }with{ }\begin{math}|\mathnormal{d}_{\mathnormal{i}}| > \mathnormal{q}\end{math}{ }for{ }\begin{math}\mathnormal{q} = 0,1,\ldots\end{math}.{ }These{ }are{ }initial
segments{ }for{ }standard{ }variables{ }and{ }terminal{ }segments{ }for{ }dual
variables,{ }since{ }the{ }bottom{ }weights{ }decrease{ }in{ }compact{ }order
and{ }the{ }subtracted{ }vacuum{ }weight{ }is{ }constant{ }on{ }each{ }sign.
A{ }compact{ }raising{ }operator{ }creates{ }a{ }duplicate{ }row{ }or{ }column.
Every{ }mixed{ }contraction{ }vanishes{ }because{ }a{ }given{ }row{ }or{ }column
uses{ }only{ }one{ }variable{ }sign.{ }Evaluation{ }on{ }the{ }matching{ }matrix
is{ }a{ }unit{ }up{ }to{ }the{ }ordering{ }sign.{ }This{ }produces{ }the{ }required
joint{ }harmonic{ }line [\bref{77}, { }Theorem{ }2.2],{ }with{ }no{ }assumption{ }of
nonvanishing{ }of{ }the{ }global{ }lift.

\paragraph{First occurrence in both directions.}
On{ }the{ }smaller{ }genuine{ }group{ }count{ }the{ }positive{ }and{ }negative
entries{ }of{ }\begin{math}\mathnormal{x}/2\end{math}{ }as{ }\begin{math}\mathnormal{a}_{+},\mathnormal{a}_{-}\end{math}{ }on{ }the{ }positive{ }sign{ }block{ }and
\begin{math}\mathnormal{b}_{+},\mathnormal{b}_{-}\end{math}{ }on{ }the{ }negative{ }one.{ }Set{ }\begin{math}\mathnormal{r}_{0} = \mathnormal{a}_{+}+\mathnormal{b}_{-}\end{math},
\begin{math}\mathnormal{s}_{0} = \mathnormal{a}_{-}+\mathnormal{b}_{+}\end{math}.{ }Paul [\bref{77}, { }Theorem{ }2.7(b), { }p.~641] applies{ }since
all{ }four{ }nonempty{ }lists{ }have{ }absolute{ }values{ }greater{ }than
\begin{math}(\mathnormal{t}+1)/2\end{math}.{ }The{ }larger{ }partner{ }has{ }signature{ }\begin{math}(\mathnormal{r}_{0}+\mathnormal{t},\mathnormal{s}_{0})\end{math},
reverses{ }the{ }signs{ }for{ }negative{ }entries,{ }and{ }inserts{ }the{ }string
\begin{math}(\mathnormal{t}-1)/2,\ldots,-(\mathnormal{t}-1)/2\end{math}{ }in{ }the{ }positive{ }block.{ }It{ }is{ }exactly
the{ }computed{ }parameter.{ }The{ }added{ }string{ }is{ }maximal,{ }since{ }both
adjacent{ }values{ }are{ }absent.{ }Proposition{ }3.4(ii){ }of [\bref{77}, { }p.~644] therefore
gives{ }first{ }occurrence{ }on{ }deletion.{ }In{ }the{ }forward{ }direction
\begin{math}\mathnormal{s}_{0} = 0\end{math}{ }gives{ }the{ }bottom{ }member.{ }Otherwise{ }the{ }preceding{ }signature
\begin{math}(\mathnormal{r}_{0}+\mathnormal{t}-1,\mathnormal{s}_{0}-1)\end{math}{ }has{ }rank{ }\begin{math}\mathnormal{R}+\mathnormal{t}-2 \geq \mathnormal{R}\end{math}.{ }Corollary{ }6.4{ }of
[\bref{54}] requires{ }its{ }second{ }index{ }to{ }be{ }at{ }least{ }\begin{math}\mathnormal{a}_{-}+\mathnormal{b}_{+}\end{math}.{ }Indeed{ }its
notation{ }gives{ }\begin{math}\mathnormal{p}_{-} = \mathnormal{a}_{-}\end{math}{ }and{ }\begin{math}\mathnormal{q}_{+} = \mathnormal{b}_{+}\end{math},{ }while{ }that{ }second{ }index{ }is
\begin{math}\mathnormal{s}_{0}-1\end{math}.{ }This{ }is{ }impossible.{ }Persistence{ }in{ }the{ }tower{ }excludes{ }every{ }lower
member.{ }Both{ }calculations{ }are{ }for{ }the{ }same{ }oscillator{ }quotient.
The{ }additive{ }character{ }in [\bref{54}, { }\S4.1] is{ }\begin{math}\mathnormal{t} \mapsto \mathnormal{e}^{-2\pi it}\end{math};
the{ }inverse-transpose{ }change{ }in{ }the{ }proof{ }of{ }its{ }Lemma{ }7.10{ }is{ }the
change{ }of{ }Hom{ }action{ }used{ }above.
Only{ }the{ }local{ }nonvanishing{ }criterion{ }of [\bref{54}, { }\S6.2, { }Theorem{ }6.1]
and{ }its{ }Corollary{ }6.4{ }are{ }used{ }here.{ }Theorem{ }6.1{ }is{ }unconditional
by{ }the{ }real{ }unitary{ }Gan-Gross-Prasad{ }theorem{ }cited{ }there,{ }and
Corollary{ }6.4{ }follows{ }directly{ }from{ }it.{ }The{ }global{ }theta
identification{ }in [\bref{54}, { }Theorem{ }4.1],{ }conditional{ }in{ }that{ }version
on{ }the{ }announced{ }unitary{ }multiplicity{ }formula,{ }is{ }not{ }used.
In{ }a{ }pairing{ }of{ }the{ }kernel{ }with{ }\begin{math}\mathnormal{z}_{\mathnormal{j}}\end{math}{ }and{ }\begin{math}\bar{\mathnormal{z}}_{\mathnormal{j}+1}\end{math}{ }the
two{ }factors{ }required{ }of{ }that{ }quotient{ }are
\begin{math}\pi_{\mathnormal{j}}^{\vee},\pi_{\mathnormal{j}+1}\end{math}.{ }Thus{ }transposing{ }the{ }integral{ }uses
the{ }conjugate{ }smaller{ }line{ }as{ }output,{ }with{ }the{ }compact{ }positive
order{ }reversed.{ }There{ }is{ }no{ }second{ }independent{ }choice{ }of{ }signs.

\arithmeticsubsection{Absolute unfolding and the orbit selected by the tests}
Here{ }all{ }estimates{ }can{ }depend{ }on{ }the{ }fixed{ }datum.{ }The{ }uniform
estimates{ }in{ }the{ }preceding{ }subsection{ }concern{ }the{ }local{ }Bessel
norms,{ }whereas{ }the{ }following{ }bounds{ }justify{ }the{ }existence{ }of
integrals{ }for{ }a{ }given{ }datum.

\paragraph{Rapid input and output.}
A{ }bounded{ }finite-level{ }function{ }fixed{ }by{ }the{ }specified{ }real
projector{ }is{ }in{ }\begin{math}\mathnormal{L}^{2}\end{math}{ }by{ }finite{ }volume.{ }The Schur reproducing relation{ }realizes{ }its{ }cyclic{ }real{ }space{ }as{ }the{ }given
discrete{ }series{ }if{ }the{ }vector{ }is{ }nonzero.{ }A{ }compact-conjugation
average{ }of{ }a{ }smooth{ }approximate{ }identity{ }acts{ }by{ }a{ }scalar{ }on{ }the
multiplicity-one{ }lowest{ }type{ }of{ }that{ }copy.{ }This{ }scalar{ }tends{ }to
one,{ }so{ }one{ }such{ }kernel,{ }rescaled,{ }fixes{ }the{ }vector.{ }Its{ }derivatives
are{ }bounded{ }by{ }the{ }original{ }supremum{ }norm{ }times{ }the{ }\begin{math}\mathnormal{L}^{1}\end{math}{ }norms
of{ }the{ }differentiated{ }kernel.{ }In{ }particular{ }the{ }vector{ }is{ }smooth,
compact{ }finite{ }and{ }center{ }finite.

At{ }an{ }indefinite{ }real{ }factor{ }restrict{ }the{ }coefficient{ }to{ }the{ }special
unitary{ }group.{ }The{ }compact{ }central{ }circle{ }acts{ }by{ }a{ }scalar{ }and{ }the
finite{ }central{ }cover{ }preserves{ }square{ }integrability.{ }Thus{ }the
coefficient{ }and{ }its{ }compact-finite{ }translates{ }are{ }Harish-Chandra
Schwartz [\bref{43}, { }Section{ }33].{ }The{ }real{ }constant{ }term{ }is{ }zero{ }by
[\bref{94}, { }Section{ }7.2.2].{ }Equivalently{ }all{ }integrals{ }over{ }a{ }proper
radical{ }with{ }arbitrary{ }left{ }and{ }right{ }translates{ }vanish.{ }To{ }use
this{ }on{ }the{ }automorphic{ }vector,{ }take{ }its{ }constant{ }term{ }in{ }its
convolution{ }with{ }the{ }integrable{ }reproducer.{ }Compactness{ }of{ }the
adelic{ }unipotent{ }quotient{ }and{ }boundedness{ }give{ }Fubini.{ }The
constant{ }term{ }as{ }a{ }function{ }of{ }the{ }convolution{ }argument{ }is{ }left
invariant{ }under{ }the{ }conjugated{ }real{ }radical{ }by{ }the{ }right{ }invariance
of{ }unipotent{ }quotient{ }measure.{ }Disintegrating{ }along{ }that{ }radical
annihilates{ }the{ }kernel{ }integral.{ }Thus{ }all{ }proper{ }constant{ }terms{ }vanish.
At{ }a{ }compact{ }real{ }factor{ }there{ }is{ }no{ }proper{ }real{ }parabolic.
On{ }each{ }finite-level{ }component [\bref{66}, { }Theorems{ }2.23-2.24] now{ }gives
rapid{ }decay{ }in{ }reduced{ }representatives,{ }with{ }continuous{ }bounds
in{ }the{ }smooth-vector{ }topology.

For{ }a{ }real{ }Schwartz{ }input{ }\begin{math}\mathnormal{F}\end{math}{ }let{ }\begin{math}\mathnormal{p}_{\mathnormal{s}}^{2}\end{math}{ }be{ }the{ }sum{ }of{ }the
squared{ }\begin{math}\mathnormal{L}^{2}\end{math}{ }norms{ }of{ }all{ }words{ }through{ }order{ }\begin{math}\mathnormal{s}\end{math}{ }in{ }the{ }real
position{ }and{ }momentum{ }operators.{ }In{ }a{ }rational{ }polarization{ }a
finite{ }family{ }of{ }finite{ }tests{ }gives{ }supports{ }in{ }finitely{ }many
cosets{ }of{ }a{ }full{ }lattice.{ }Weighting{ }by{ }\begin{math}(1+|\mathnormal{x}|)^{\mathnormal{D}}\end{math}{ }for{ }\begin{math}\mathnormal{D}\end{math}
greater{ }than{ }the{ }real{ }position{ }dimension{ }and{ }applying{ }Sobolev
embedding{ }to{ }each{ }\begin{math}\mathnormal{x}^{\alpha} \mathnormal{F}\end{math}{ }bounds{ }the{ }sum{ }of{ }absolute
rational{ }evaluations{ }by{ }\begin{math}\mathnormal{C} \mathnormal{p}_{\mathnormal{s}}(\mathnormal{F})\end{math}.{ }Heisenberg{ }covariance
conjugates{ }each{ }generator{ }to{ }a{ }linear{ }combination{ }with{ }coefficients
bounded{ }by{ }the{ }norm{ }of{ }the{ }inverse{ }symplectic{ }matrix.{ }Since{ }the
oscillator{ }is{ }unitary,{ }we{ }obtain
\begin{displaymath}
  |\Theta(\omega(\mathnormal{g},\mathnormal{h})\mathnormal{F})|\leq \mathnormal{C} \mathnormal{p}_{\mathnormal{s}}(\mathnormal{F})
                 (\|\mathnormal{g}_{\infty}\|\|\mathnormal{h}_{\infty}\|)^{\mathnormal{A}}
\end{displaymath}
with{ }both{ }defining{ }matrix{ }norms{ }enlarged{ }to{ }dominate{ }their
inverses.{ }Right{ }differentiation{ }replaces{ }\begin{math}\mathnormal{F}\end{math}{ }by{ }its{ }Schwartz
derivative{ }and{ }does{ }not{ }increase{ }\begin{math}\mathnormal{A}\end{math}.{ }The{ }source{ }integral{ }against
a{ }rapid{ }form{ }over{ }a{ }finite{ }collection{ }of{ }Siegel{ }sets{ }thus{ }produces
a{ }smooth{ }function{ }of{ }uniform{ }moderate{ }growth,{ }before{ }any{ }claim
about{ }its{ }target{ }infinitesimal{ }character.

For{ }an{ }isotropic{ }\begin{math}\mathnormal{u}\end{math}-plane{ }the{ }constant{ }term{ }of{ }that{ }lift{ }is
the{ }lower{ }theta{ }lift{ }evaluated{ }at{ }the{ }zero{ }position,{ }times{ }the
Levi{ }factor [\bref{98}, { }Proposition{ }3.1, { }(3.2)-(3.4)].{ }The{ }hypotheses
are{ }a{ }cuspidal{ }source,{ }a{ }Hermitian{ }and{ }a{ }skew-Hermitian{ }space
and{ }compatible{ }characters.{ }Multiplying{ }by{ }\begin{math}\mathnormal{j}_{\mathrm{Weil}}\end{math}{ }gives
the{ }latter{ }type{ }of{ }form.{ }To{ }check{ }the{ }characters{ }directly,{ }the
removed{ }isotropic{ }map{ }space{ }has{ }source{ }determinant
\begin{math}(\det \mathnormal{g})^{-\mathnormal{u}}\end{math}.{ }The Levi splitting law{ }changes{ }\begin{math}\gamma'\end{math}{ }to
\begin{math}\gamma'-\mathnormal{u}\end{math}{ }in{ }the{ }inverse{ }source{ }factor{ }and{ }leaves
\begin{math}\gamma'-\mathnormal{R}'/2\end{math}{ }unchanged.{ }In{ }the{ }transpose{ }the{ }determinant
is{ }\begin{math}(\det \mathnormal{h})^{\mathnormal{u}}\end{math},{ }so{ }\begin{math}\gamma\end{math}{ }decreases{ }by{ }\begin{math}\mathnormal{u}\end{math}{ }along{ }with
\begin{math}\mathnormal{R}/2\end{math}.{ }The{ }norms{ }are{ }one{ }and{ }the{ }base{ }character{ }is{ }unchanged.
This{ }agrees{ }with{ }the{ }symmetric{ }version{ }of{ }the{ }same{ }proposition.

If{ }a{ }lower{ }integral{ }were{ }nonzero,{ }varying{ }the{ }real{ }source{ }vector
and{ }the{ }Schwartz{ }vector{ }would{ }give{ }a{ }continuous{ }invariant{ }pairing.
Continuity{ }follows{ }from{ }the{ }preceding{ }seminorm{ }estimates.{ }On
compact-finite{ }polynomial{ }vectors{ }the{ }image{ }lies{ }in{ }the
Harish-Chandra{ }contragredient{ }by{ }admissibility,{ }and{ }a{ }nonzero
image{ }gives{ }the{ }whole{ }irreducible{ }module.{ }Density{ }of{ }Hermite
polynomials{ }times{ }the{ }Gaussian{ }in{ }Schwartz{ }space{ }excludes{ }losing
a{ }nonzero{ }pairing{ }on{ }this{ }restriction.{ }First{ }occurrence{ }therefore
forces{ }every{ }lower{ }integral{ }to{ }vanish.{ }The{ }target{ }is{ }cuspidal.
For{ }clarity{ }the{ }rapid{ }decay{ }at{ }this{ }stage{ }needs{ }no{ }advance
assertion{ }of{ }center{ }finiteness.{ }On{ }a{ }Siegel{ }set{ }choose{ }a{ }maximal
parabolic{ }corresponding{ }to{ }the{ }largest{ }simple-root{ }size.{ }On{ }the
compact{ }unipotent{ }quotient{ }the{ }mean{ }is{ }zero.{ }Subtract{ }this{ }mean{ }from
the{ }value{ }at{ }a{ }given{ }point.{ }Join{ }the{ }point{ }of{ }evaluation{ }to{ }the{ }points
of{ }integration{ }by{ }paths{ }of{ }uniformly{ }bounded{ }length.{ }This{ }bounds{ }the
value{ }by{ }a{ }constant{ }times{ }the{ }supremum{ }of{ }the{ }first{ }derivatives.{ }Each
radical{ }root{ }contains{ }the{ }chosen{ }simple{ }root,{ }so{ }moving{ }a{ }derivative
to{ }the{ }right{ }gains{ }the{ }reciprocal{ }of{ }the{ }chosen{ }simple-root{ }size{ }up{ }to
a{ }bounded{ }factor.{ }The{ }right{ }derivatives{ }again{ }have{ }mean{ }zero{ }and{ }the
same{ }growth{ }exponent.{ }Repeating{ }the{ }argument{ }on{ }this{ }quotient{ }gives
any{ }power{ }of{ }decay.{ }The{ }matrix{ }norm{ }is{ }bounded{ }by
a{ }fixed{ }power{ }of{ }that{ }largest{ }root{ }size,{ }as{ }the{ }split{ }center{ }is
trivial.{ }This{ }is{ }the{ }reduction{ }used{ }in [\bref{66}, { }Section{ }5].
It{ }places{ }the{ }lift{ }in{ }cuspidal{ }\begin{math}\mathnormal{L}^{2}\end{math}.

Pair{ }against{ }any{ }contributing{ }target{ }constituent.{ }The{ }same
continuity{ }argument{ }in{ }both{ }variables{ }gives{ }a{ }quotient{ }of{ }the
oscillator{ }on{ }the{ }two{ }compact-finite{ }modules.{ }Howe{ }duality
[\bref{52}, { }Theorems{ }1{ }and{ }2.1] and{ }the{ }signed{ }calculation{ }determine
that{ }constituent{ }at{ }every{ }real{ }place.{ }Compact{ }equivariance{ }of
the{ }polynomial{ }selects{ }the{ }highest{ }line{ }of{ }its{ }lowest{ }type.
The{ }formal-degree{ }projector{ }fixes{ }exactly{ }that{ }line,{ }hence{ }the
argument{ }iterates{ }in{ }either{ }direction.{ }One{ }may{ }apply{ }it
constituent{ }by{ }constituent{ }at{ }fixed{ }finite{ }level{ }and{ }prescribed
real{ }type,{ }using{ }finite{ }multiplicity{ }of{ }the{ }cuspidal{ }spectrum.
The{ }output{ }is{ }allowed{ }to{ }be{ }zero.

\paragraph{Absolute summation before changing charts.}
Fix{ }the{ }outer{ }variable{ }and{ }first{ }put{ }all{ }target{ }grades{ }equal
to{ }zero.{ }In{ }this{ }zero-grade{ }reduction{ }the{ }quotient{ }of{ }the{ }positive{ }map{ }space{ }modulo
the{ }finite{ }stabilizer{ }of{ }the{ }test{ }is{ }a{ }real{ }torus.{ }A{ }compact{ }set
of{ }representatives{ }of{ }the{ }source{ }Bessel{ }quotient{ }exists{ }by
definiteness{ }of{ }the{ }core{ }and{ }the{ }central{ }filtration{ }of{ }the
unipotent{ }radical.{ }Together{ }with{ }finitely{ }many{ }finite{ }target
representatives{ }this{ }gives{ }one{ }finite{ }family{ }and{ }one{ }torus
lattice.{ }Differentiating{ }the{ }torus{ }function{ }introduces{ }only
Heisenberg{ }words{ }and{ }bounded{ }scalars{ }on{ }its{ }compact{ }fundamental
domain.{ }For{ }\begin{math}\mathnormal{D}\end{math}{ }its{ }real{ }dimension,{ }Fourier{ }integration{ }by{ }parts
with{ }\begin{math}(1-\Delta)^{\mathnormal{l}}\end{math},{ }\begin{math}2\mathnormal{l} > \mathnormal{D}\end{math},{ }therefore{ }gives
\begin{displaymath}
  \sum_{\mathnormal{w}}|\mathnormal{C}_{0}(\mathnormal{w};\omega(bu_{\mathnormal{j}},\mathnormal{h})\mathnormal{F})|
    \leq \mathnormal{C}\|\mathnormal{h}_{\infty}\|^{\mathnormal{A}'}
       \sum_{\xi}(1+4\pi^{2}\|\xi\|^{2})^{-\mathnormal{l}}
\end{displaymath}
on{ }reduced{ }target{ }representatives.{ }The{ }target{ }test{ }decays{ }faster
than{ }this{ }power.{ }The{ }continuous{ }source{ }period{ }is{ }bounded{ }on{ }its
compact{ }domain{ }for{ }fixed{ }\begin{math}\mathnormal{u}_{\mathnormal{j}}\end{math}.{ }The{ }whole{ }absolute{ }sum{ }is
invariant{ }by{ }reindexing{ }under{ }rational{ }target{ }moves{ }and
simultaneous{ }rational{ }source{ }substitutions.{ }Hence{ }Tonelli
applies{ }on{ }the{ }two{ }original{ }quotients.{ }Locally{ }on{ }compact{ }outer
sets{ }the{ }same{ }bounds{ }hold{ }in{ }either{ }grading.

One{ }detail{ }about{ }deletion{ }of{ }a{ }rational{ }orbit{ }is{ }useful.{ }If
\begin{math}\mathnormal{D}\end{math}{ }is{ }the{ }discrete{ }source{ }stabilizer{ }of{ }a{ }label,{ }unfolding{ }its
orbit{ }gives{ }the{ }integral{ }of{ }a{ }continuous{ }kernel{ }\begin{math}\mathnormal{k}\end{math}{ }on
\begin{math}\mathnormal{D}\backslash \mathnormal{B}(\mathbb{A}_{\mathnormal{F}})\end{math}.{ }A{ }testing{ }element{ }\begin{math}\mathnormal{u}\end{math}{ }need{ }not
normalize{ }\begin{math}\mathnormal{D}\end{math}.{ }Let{ }\begin{math}\mathnormal{C}\end{math}{ }be{ }the{ }subgroup{ }of{ }left{ }translations{ }under
which{ }\begin{math}\mathnormal{k}\end{math}{ }transforms{ }by{ }unit{ }scalars.{ }Unless{ }\begin{math}\mathnormal{k} = 0\end{math}{ }this{ }is{ }a
closed{ }subgroup{ }with{ }continuous{ }character,{ }by{ }evaluating{ }at{ }one
nonzero{ }value.{ }It{ }contains{ }\begin{math}\mathnormal{D}\end{math}{ }and{ }\begin{math}\mathnormal{u}\end{math}.{ }Disintegrate{ }the{ }absolute
integral{ }through{ }\begin{math}\mathnormal{C}\backslash \mathnormal{B}(\mathbb{A}_{\mathnormal{F}})\end{math}{ }using{ }a{ }measurable
section{ }and{ }left{ }Haar{ }along{ }the{ }fibers.{ }On{ }\begin{math}\mathnormal{D}\backslash \mathnormal{C}\end{math},
right{ }multiplication{ }by{ }\begin{math}\mathnormal{u}\end{math}{ }multiplies{ }the{ }measure{ }by{ }a{ }positive
constant.{ }The{ }integrand{ }on{ }the{ }fiber{ }changes{ }by{ }the{ }unit
character{ }of{ }\begin{math}\mathnormal{u}\end{math}.{ }If{ }the{ }latter{ }differs{ }from{ }one,{ }the{ }finite
fiber{ }integral{ }vanishes.{ }This{ }proves{ }the{ }character{ }test{ }even
without{ }a{ }normalizer{ }assertion.

In{ }the{ }zero{ }target{ }grading,{ }test{ }first{ }with{ }\begin{math}\mathnormal{v},\mathnormal{x}\end{math}{ }in{ }strictly
positive{ }source{ }grades{ }in{ }the{ }elementary{ }isometry
\begin{math}1+vx^{\dagger}-xv^{\dagger}-(\mathnormal{x},\mathnormal{x})vv^{\dagger}/2\end{math}.
The{ }commutator{ }ratio,{ }tested{ }also{ }on{ }scalar{ }multiples{ }of{ }\begin{math}\mathnormal{x}\end{math},
gives{ }\begin{math}(wx,wv) = (Tx,Tv)\end{math}{ }by{ }additive{ }duality.{ }If{ }\begin{math}wv = 0\end{math}{ }for
a{ }nonzero{ }\begin{math}\mathnormal{v}\end{math}{ }with{ }lowest{ }grade{ }\begin{math}\mathnormal{a}\end{math},{ }choose{ }\begin{math}\mathnormal{x}\end{math}{ }dual{ }to{ }the
successor{ }of{ }that{ }lowest{ }term,{ }of{ }grade{ }\begin{math}2-\mathnormal{a}\end{math}.{ }The{ }moves{ }raise
degree{ }by{ }at{ }least{ }two,{ }and{ }\begin{math}\mathnormal{w}(\mathnormal{u}-1)\end{math}{ }is{ }positive{ }since{ }the
terms{ }involving{ }\begin{math}wv\end{math}{ }vanish.{ }The{ }quadratic{ }trace{ }vanishes{ }as
well.{ }If{ }\begin{math}\mathnormal{x}\end{math}{ }has{ }grade{ }zero,{ }\begin{math}Tv\end{math}{ }has{ }strictly{ }positive{ }grades.
The{ }resulting{ }equality{ }contradicts{ }the{ }nonzero{ }successor
coefficient{ }of{ }\begin{math}\mathnormal{T}^{\dagger} \mathnormal{T} \mathnormal{v}\end{math}.{ }Hence{ }the{ }half-frame{ }is{ }injective
and{ }rational{ }Witt{ }extension{ }aligns{ }it{ }with{ }\begin{math}\mathnormal{T}\end{math}.

Retain{ }the{ }coarser{ }chart{ }imposing{ }agreement{ }on{ }positions
\begin{math}\mathnormal{a} > \max(0,\mathnormal{b})\end{math},{ }where{ }\begin{math}\mathnormal{a},\mathnormal{b}\end{math}{ }are{ }source{ }and{ }actual{ }target{ }grades.
An{ }image{ }of{ }a{ }grade{ }\begin{math}\mathnormal{b}+1\end{math}{ }string{ }vector{ }for{ }\begin{math}\mathnormal{b}\geq0\end{math}{ }has{ }its
prescribed{ }nonzero{ }coefficient{ }modulo{ }grades{ }greater{ }than{ }\begin{math}\mathnormal{b}\end{math}.
Descending{ }through{ }these{ }vectors{ }shows{ }that{ }intersecting{ }target
translates{ }differ{ }by{ }the{ }rational{ }target{ }Bessel{ }group.{ }Conversely
that{ }group{ }preserves{ }the{ }chart.{ }Unfold{ }these{ }translates{ }with
counting{ }measure.{ }The{ }integral{ }of{ }the{ }absolute{ }chart{ }sum{ }is
bounded{ }by{ }the{ }original{ }absolute{ }integral.{ }At{ }each{ }fixed{ }target
point{ }the{ }chart{ }sum{ }is{ }the{ }same{ }in{ }either{ }grading{ }by{ }restricting
the{ }absolutely{ }convergent{ }Fourier{ }series{ }to{ }the{ }common{ }dual
subtorus{ }by{ }the{ }subtorus{ }change{ }of{ }chart.

In{ }the{ }actual{ }grading{ }proceed{ }through{ }negative{ }target{ }rows{ }\begin{math}\mathnormal{b}\end{math}
in{ }increasing{ }order.{ }For{ }an{ }entry{ }\begin{math}\mathnormal{b} < \mathnormal{a}\leq0\end{math},{ }take{ }a{ }source
basis{ }vector{ }\begin{math}\mathnormal{x}\end{math}{ }of{ }grade{ }\begin{math}\mathnormal{a}\end{math}{ }and{ }the{ }string{ }vector{ }\begin{math}\mathnormal{v}\end{math}{ }of
grade{ }\begin{math}1-\mathnormal{b}\end{math}.{ }The{ }image{ }\begin{math}wv\end{math}{ }is{ }prescribed{ }modulo{ }grades
greater{ }than{ }\begin{math}-\mathnormal{b}\end{math}.{ }All{ }rows{ }below{ }\begin{math}\mathnormal{b}\end{math}{ }of{ }\begin{math}wx\end{math}{ }vanish{ }by{ }the
induction{ }and{ }the{ }degree{ }of{ }\begin{math}\mathnormal{T}\end{math}.{ }The{ }two{ }image{ }terms{ }of{ }the
test{ }have{ }degrees{ }at{ }least{ }\begin{math}\mathnormal{a}-\mathnormal{b}\end{math}{ }and{ }one.{ }Its{ }quadratic{ }term
has{ }positive{ }degree{ }and{ }both{ }tested{ }images{ }of{ }\begin{math}\mathnormal{v}\end{math}{ }are{ }isotropic.
The{ }same{ }pairing{ }equality{ }therefore{ }reads{ }off{ }the{ }row{ }\begin{math}\mathnormal{b}\end{math}
coefficient{ }of{ }\begin{math}wx\end{math}.{ }Only{ }the{ }class{ }of{ }\begin{math}\mathnormal{T}\end{math}{ }remains,{ }fixed{ }by{ }the
rational{ }source{ }Bessel{ }group.{ }All{ }deletions{ }in{ }this{ }chart{ }were
made{ }after{ }source{ }integration{ }at{ }a{ }fixed{ }target{ }point.{ }The
absolute{ }value{ }of{ }the{ }resulting{ }source{ }integral{ }is{ }dominated
by{ }the{ }earlier{ }integrable{ }chart{ }sum.{ }This{ }proves{ }absolute
integrability{ }on{ }the{ }larger{ }target{ }quotient{ }without
assuming{ }an{ }absolute{ }bound{ }for{ }every{ }term{ }of{ }the{ }new{ }grading
there.{ }The{ }target{ }phase{ }comes{ }from{ }\begin{math}TT^{\dagger}\end{math}{ }on{ }degree-two
moves.{ }At{ }length{ }two{ }the{ }same{ }absolute{ }bound{ }permits{ }the
single{ }norm{ }test{ }and{ }at{ }lengths{ }one{ }and{ }zero{ }both{ }quotients
are{ }compact.

\arithmeticsubsection{Integral frames and the exceptional middle valuation}
Here{ }is{ }a{ }proof{ }of{ }the{ }primitive{ }extension{ }used{ }in{ }the{ }finite-frame{ }comparison
in{ }just{ }the{ }split{ }and{ }unramified{ }cases{ }needed{ }here.{ }In{ }each
lattice{ }extend{ }the{ }given{ }primitive{ }frame{ }to{ }a{ }basis{ }and{ }call
the{ }resulting{ }full{ }Gram{ }matrices{ }\begin{math}\mathnormal{H},\mathnormal{H}'\end{math}.{ }Their{ }common{ }initial
square{ }block{ }may{ }be{ }singular.{ }Over{ }the{ }residue{ }algebra{ }an
isometry{ }of{ }the{ }initial{ }spaces{ }extends{ }by{ }Witt's{ }lemma.
Explicitly{ }split{ }a{ }nonsingular{ }complement{ }to{ }their{ }radical.
In{ }its{ }orthogonal{ }complement{ }choose{ }duals{ }of{ }a{ }radical{ }basis.
If{ }the{ }duals{ }have{ }Gram{ }\begin{math}\mathnormal{D}\end{math},{ }subtract{ }the{ }radical{ }columns{ }times
\begin{math}cD\end{math}{ }from{ }the{ }duals{ }with{ }\begin{math}\mathnormal{c}+\bar{\mathnormal{c}} = 1\end{math}.{ }This{ }annihilates{ }their{ }Gram{ }matrix.
The{ }remaining{ }nonsingular{ }spaces{ }of{ }the{ }same{ }dimension{ }are
isometric,{ }by{ }orthogonalization{ }and{ }surjectivity{ }of{ }the{ }finite
field{ }norm,{ }or{ }by{ }taking{ }dual{ }bases{ }in{ }the{ }split{ }case.

Lift{ }the{ }residue{ }isometry{ }to{ }an{ }invertible{ }matrix{ }\begin{math}\mathnormal{G}\end{math}{ }whose
first{ }columns{ }are{ }the{ }corresponding{ }identity{ }columns.{ }Suppose
\begin{math}\mathnormal{H}-\mathnormal{G}^{*}\mathnormal{H}'\mathnormal{G} = \varpi^{\mathnormal{l}} \mathnormal{D}\end{math}{ }for{ }\begin{math}\mathnormal{l}\geq1\end{math},{ }with{ }\begin{math}\varpi\end{math}{ }a{ }base
uniformizer.{ }Then{ }\begin{math}\mathnormal{D}\end{math}{ }is{ }Hermitian{ }with{ }zero{ }initial{ }square{ }block.
Take
\begin{displaymath}
 \mathnormal{Y} =\begin{pmatrix}0&\mathnormal{D}_{12}\\0&cD_{22}\end{pmatrix},\qquad
 \mathnormal{X} = (\mathnormal{G}^{*}\mathnormal{H}'\mathnormal{G})^{-1}\mathnormal{Y}.
\end{displaymath}
The{ }first{ }columns{ }of{ }\begin{math}\mathnormal{X}\end{math}{ }vanish{ }and{ }\begin{math}\mathnormal{Y}+\mathnormal{Y}^{*} = \mathnormal{D}\end{math}.{ }Replacing{ }\begin{math}\mathnormal{G}\end{math}
by{ }\begin{math}\mathnormal{G}(1+\varpi^{\mathnormal{l}} \mathnormal{X})\end{math}{ }improves{ }the{ }congruence{ }to{ }modulus
\begin{math}\varpi^{2\mathnormal{l}}\end{math}{ }while{ }keeping{ }those{ }columns{ }fixed.{ }Completeness
gives{ }the{ }integral{ }extension.{ }This{ }also{ }proves{ }the{ }needed{ }case
of [\bref{34}, { }Corollary{ }4.9] in{ }residue{ }characteristic{ }two.

In{ }an{ }adapted{ }upper{ }triangular{ }basis{ }the{ }columns{ }up{ }to{ }the{ }middle
form{ }a{ }primitive{ }frame.{ }Their{ }pairings{ }are{ }zero{ }except{ }possibly
the{ }middle{ }norm{ }because{ }earlier{ }string{ }terms{ }pair{ }only{ }with
later{ }terms{ }beyond{ }that{ }half.{ }Equality{ }of{ }their{ }diagonal
valuations{ }therefore{ }permits{ }unit{ }rescaling{ }to{ }exactly{ }equal
Grams.{ }Applying{ }the{ }extension{ }just{ }proved{ }in{ }the{ }orthonormal
models{ }and{ }transporting{ }back{ }gives{ }a{ }Bessel{ }move,{ }since{ }the
result{ }fixes{ }each{ }initial{ }string{ }vector{ }modulo{ }its{ }predecessors.
This{ }proves{ }that{ }the{ }half-profile{ }is{ }sufficient{ }to{ }classify{ }the
finite{ }orbits{ }modulo{ }the{ }full{ }integral{ }level.

Let{ }\begin{math}\mathnormal{a} = \alpha_{\mathnormal{W}}/\bar{\mathnormal{C}}\end{math},{ }where{ }\begin{math}\mathnormal{C}\end{math}{ }generates{ }the{ }chosen{ }modulus,
\begin{math}\mathnormal{A}_{\mathnormal{w}} =\operatorname{ord}_{\mathnormal{w}} \mathnormal{a}\end{math},{ }and
\begin{math}\mathnormal{C}_{\mathnormal{w}} = \mathnormal{A}_{\mathnormal{w}}+\mathnormal{A}_{\bar{\mathnormal{w}}} =\operatorname{ord}_{\mathnormal{w}} \mathnormal{c}_{\mathrm{str}}\end{math}{ }with
\begin{math}\mathnormal{c}_{\mathrm{str}}\end{math}{ }the{ }lower{ }string{ }constant.{ }For{ }length{ }\begin{math}\mathnormal{s}\end{math}{ }write
\begin{math}\mathnormal{n} = \lfloor(\mathnormal{s}+2)/2\rfloor\end{math}{ }and{ }\begin{math}\mathnormal{u} = (\mathnormal{a}/\bar{\mathnormal{a}})^{\mathnormal{n}}\end{math}.
The{ }reference{ }diagonals{ }are{ }\begin{math}\mathnormal{u}\end{math}{ }on{ }odd{ }strings,{ }and{ }\begin{math}\mathnormal{u}/\mathnormal{a},\mathnormal{u}\bar{\mathnormal{a}}\end{math}
on{ }the{ }positive{ }and{ }negative{ }halves{ }of{ }an{ }even{ }string.{ }The{ }actual
source{ }basis{ }used{ }in{ }the{ }degree{ }test{ }must{ }be{ }the{ }reversed{ }Hermitian
dual{ }of{ }its{ }adapted{ }basis.{ }It{ }is{ }again{ }a{ }lattice{ }basis{ }by{ }self-duality.
Its{ }string{ }diagonal{ }is{ }\begin{math}(\mathnormal{J}_{\mathnormal{i},\mathnormal{i}^{\vee}}\bar{\beta}_{\mathnormal{i}^{\vee}})^{-1}\end{math}.
Any{ }extra{ }middle{ }core{ }component{ }is{ }annihilated{ }by{ }\begin{math}\mathnormal{T}\end{math}.{ }In{ }the{ }target
the{ }middle{ }string{ }vector{ }precedes{ }the{ }core.{ }Thus{ }the{ }matched
entry{ }in{ }the{ }test{ }of{ }D.3.6{ }is
\begin{displaymath}
 \frac{\bar{\mathnormal{b}}\,\mathnormal{t}_{\mathnormal{i}}}
      {\alpha_{\mathnormal{W}} \mathnormal{J}_{\mathnormal{i},\mathnormal{i}^{\vee}}\bar{\beta}_{\mathnormal{i}^{\vee}}\beta'_{\mathnormal{i}}}.
\end{displaymath}
The{ }lattice{ }identity{ }in{ }D.3{ }on{ }p.~\pageref{local:ann} applies{ }because{ }the{ }moved
lattice{ }fixes{ }the{ }test{ }under{ }normalized{ }shifts{ }by{ }\begin{math}\mathnormal{b}\end{math}{ }times{ }that
lattice.{ }Pairing{ }its{ }intersection{ }with{ }the{ }positive-degree{ }space
against{ }the{ }frequency{ }must{ }be{ }trivial.{ }Subtraction{ }of{ }its{ }dual
lattice{ }makes{ }the{ }frequency{ }nonnegative{ }in{ }degree,{ }hence{ }the
displayed{ }degree{ }minus{ }one{ }entry{ }is{ }integral.{ }For{ }odd{ }to{ }even
the{ }reference{ }change{ }is{ }\begin{math}-\mathnormal{A}_{\mathnormal{w}}\end{math}{ }on{ }positive{ }grades{ }and
\begin{math}\mathnormal{C}_{\mathnormal{w}}-\mathnormal{A}_{\mathnormal{w}}\end{math}{ }on{ }the{ }others,{ }as{ }the{ }\begin{math}-\mathnormal{N}\end{math}{ }in{ }\begin{math}\mathnormal{J}\end{math}{ }cancels{ }that
in{ }the{ }middle{ }coefficient{ }of{ }\begin{math}\mathnormal{T}\end{math}.{ }For{ }even{ }to{ }odd{ }the{ }exponent
\begin{math}\mathnormal{n}\end{math}{ }drops{ }by{ }one,{ }giving{ }\begin{math}\mathnormal{C}_{\mathnormal{w}}-\mathnormal{A}_{\mathnormal{w}}\end{math}{ }on{ }positive{ }and{ }\begin{math}-\mathnormal{A}_{\mathnormal{w}}\end{math}{ }on
negative{ }grades.{ }This{ }recovers,{ }including{ }its{ }conjugated{ }place,
\begin{displaymath}
 \mathnormal{e}'_{\mathnormal{i}}(\mathnormal{w}) \leq -\mathnormal{e}_{\mathnormal{i}^{\vee}}(\bar{\mathnormal{w}})+{\bf1}_{\mathnormal{w} \in \bar{\mathnormal{Q}}_{\theta}}.
\end{displaymath}

At{ }an{ }odd{ }middle{ }above{ }\begin{math}\mathnormal{N}\end{math}{ }suppose{ }the{ }two{ }deviations{ }sum{ }to
\begin{math}-1\end{math}.{ }At{ }\begin{math}\mathnormal{w} \mid \pi\end{math}{ }keep{ }the{ }prescribed{ }first-half{ }diagonals,
take{ }the{ }remaining{ }diagonals{ }to{ }be{ }reciprocals{ }of{ }the{ }reflected
first{ }ones,{ }and{ }use{ }the{ }standard{ }core.{ }At{ }\begin{math}\bar{\mathnormal{w}}\end{math}{ }take{ }the
Hermitian{ }dual.{ }The{ }initial{ }valuations{ }there{ }are{ }unchanged{ }since
the{ }middle{ }dual{ }valuation{ }is{ }\begin{math}-1-\operatorname{ord}_{\mathnormal{w}}\beta'_{\mathnormal{i}}\end{math}.
By{ }the{ }primitive-frame{ }argument{ }a{ }finite{ }Bessel{ }translate{ }of{ }the
point{ }has{ }exactly{ }this{ }split{ }lattice.{ }Its{ }stabilizer{ }contains{ }the
core{ }scalar{ }\begin{math}\mathnormal{z}_{\mathnormal{w}}\end{math},{ }also{ }at{ }the{ }required{ }level{ }since{ }\begin{math}\mathnormal{N}\end{math}{ }is{ }disjoint
from{ }both{ }moduli.{ }This{ }is{ }an{ }even{ }stage,{ }so{ }the{ }preceding{ }pairs
express{ }its{ }value{ }as{ }a{ }functional{ }of{ }the{ }definite{ }column.{ }The
unipotent{ }part{ }of{ }the{ }translating{ }Bessel{ }element{ }contributes{ }only
the{ }generic{ }character,{ }since{ }every{ }nonzero{ }grade{ }shift{ }at{ }this
stage{ }is{ }at{ }least{ }two.{ }On{ }the{ }definite{ }chain,{ }simultaneous{ }scalar
action{ }fixes{ }every{ }Hom{ }coordinate{ }and{ }has{ }trivial{ }determinant
character{ }on{ }these{ }units.{ }Changing{ }each{ }core{ }integration{ }variable
therefore{ }moves{ }the{ }scalar{ }from{ }the{ }initial{ }column{ }to{ }the{ }last
coefficient.{ }There{ }it{ }fixes{ }the{ }finite{ }tensor{ }by{ }the{ }stabilizer
just{ }obtained{ }and{ }equivariance{ }of{ }the{ }paired{ }zero{ }terms.{ }The
coefficient{ }vanishes{ }on{ }\begin{math}(1-\mathnormal{z}_{\mathnormal{w}})\psi\end{math}.{ }Every{ }ramified{ }column{ }is
such{ }a{ }difference.{ }Hence{ }the{ }exceptional{ }value{ }cannot{ }occur{ }for
a{ }nonzero{ }period.{ }The{ }ordinary{ }Gram{ }inequalities{ }now{ }apply{ }at
both{ }reflected{ }places{ }and{ }the{ }valuation{ }induction{ }of{ }the{ }middle{ }column{ }has
no{ }loss{ }above{ }\begin{math}\mathnormal{N}\end{math}.

\arithmeticsubsection{The adjoint, the embedded columns and the finite tensor}
We{ }make{ }explicit{ }the{ }finite{ }frames{ }in{ }the{ }column{ }estimate{ }of{ }D.3.6.{ }In{ }rational
coordinates{ }adjunction{ }into{ }the{ }negative{ }space{ }changes{ }\begin{math}\mathnormal{h}\end{math}{ }to
\begin{math}-\bar{\mathnormal{h}}\end{math}{ }and{ }hence{ }preserves{ }the{ }symplectic{ }form.{ }On{ }the{ }real
compact{ }factors{ }comparison{ }of{ }vacuum{ }weights{ }before{ }and{ }after
adjunction{ }gives{ }the{ }character{ }\begin{math}\det^{-1}\end{math}{ }on{ }the{ }original
Hom{ }isometry.{ }Indeed{ }positive{ }and{ }negative{ }factors{ }are{ }exchanged
and{ }the{ }action{ }is{ }conjugated.{ }This{ }comparison{ }extends{ }to{ }the
connected{ }real{ }group{ }since{ }a{ }continuous{ }character{ }is{ }determined
by{ }its{ }compact{ }restriction.{ }At{ }finite{ }places{ }adjunction{ }conjugates
the{ }elementary{ }divisors,{ }so{ }the{ }new{ }multiplier{ }is
\begin{math}\overline{\mathnormal{D}(\mathnormal{g})}\end{math}.{ }For{ }unitary{ }\begin{math}\mathnormal{g}\end{math}{ }the{ }identity
\begin{math}\mathnormal{D}(\mathnormal{g}^{-1}) = \chi_{\mathnormal{f}}(\det \mathnormal{g})\mathnormal{D}(\mathnormal{g})\end{math}{ }gives{ }the{ }ratio{ }of{ }old{ }to{ }new
as{ }\begin{math}\upsilon_{\mathnormal{f}}(\det \mathnormal{g})^{-1}\end{math}.{ }In{ }these{ }comparisons{ }one{ }may
identify{ }the{ }two{ }finite{ }vacuum{ }lines{ }by{ }adjunction{ }in{ }orthonormal
coordinates{ }with{ }a{ }norm{ }minus{ }one{ }unit.{ }The{ }normalized{ }translation
characters{ }on{ }integral{ }arguments{ }agree{ }since{ }their{ }quotient{ }is
\begin{math}\psi_{0}(\mathnormal{c}_{0} \mathnormal{h}(\mathnormal{t},\mathnormal{t})) = 1\end{math}.{ }Thus{ }the{ }old{ }action{ }equals{ }the{ }flipped
one{ }times{ }\begin{math}\upsilon(\det \mathnormal{g})^{-1}\end{math}.{ }For{ }\begin{math}\mathnormal{g}:\mathnormal{X} \mapsto hXk^{-1}\end{math}
the{ }determinant{ }is{ }\begin{math}(\det \mathnormal{h})^{\mathnormal{d}}(\det \mathnormal{k})^{-\mathnormal{d}'}\end{math}.{ }This{ }accounts
for{ }the{ }shifts{ }\begin{math}+\mathnormal{d}',-\mathnormal{d}\end{math}{ }on{ }the{ }first{ }two{ }core{ }exponents{ }in{ }the{ }embedded{ }pair.

On{ }\begin{math}\mathnormal{Y}'\to \mathnormal{Y}^{-} \oplus \mathnormal{Y}''\end{math}{ }the{ }first{ }positive-degree{ }zero{ }term
and{ }the{ }ensuing{ }quotient{ }by{ }the{ }line{ }\begin{math}\mathnormal{z}+\mathnormal{z}''\end{math}{ }can{ }be{ }taken{ }as
one{ }evaluation{ }on{ }the{ }sum{ }of{ }the{ }two{ }isotropic{ }spaces.{ }They
pair{ }trivially,{ }and{ }the{ }surviving{ }orthogonal{ }quotient{ }is{ }the
same.{ }The{ }middle{ }unipotent{ }row{ }has{ }coefficient{ }\begin{math}\mathnormal{c}_{\mathrm{str}}\end{math}
on{ }both{ }\begin{math}\mathnormal{z},\mathnormal{z}''\end{math}{ }since{ }\begin{math}\mathnormal{c}_{\mathrm{str}}\end{math}{ }is{ }fixed{ }by{ }conjugation.
Products{ }of{ }two{ }grade-raising{ }terms{ }do{ }not{ }affect{ }that{ }row.
The{ }map{ }is{ }onto{ }by{ }the{ }elementary{ }isometry{ }using{ }the{ }grade-one
vector{ }and{ }an{ }arbitrary{ }core{ }vector,{ }so{ }its{ }rational{ }quotient
pushes{ }probability{ }Haar{ }to{ }probability{ }Haar.{ }The{ }stacked
frequency{ }\begin{math}\mathnormal{S}\end{math}{ }obeys{ }\begin{math}\mathnormal{S}^{\dagger} \mathnormal{S} = 0\end{math},{ }removing{ }any{ }composition
phase{ }from{ }\begin{math}\mathnormal{S}(\mathnormal{u}'-1)\end{math}.{ }The{ }determinant{ }of{ }the{ }first{ }removed{ }space
is{ }\begin{math}(uw)^{\mathnormal{l}} \mathnormal{v}^{-(2\mathnormal{l}-1)}\end{math}{ }in{ }core{ }determinants{ }for{ }lengths
\begin{math}2\mathnormal{l}+1,2\mathnormal{l},2\mathnormal{l}-1\end{math}.{ }The{ }second{ }contributes{ }\begin{math}\mathnormal{v}^{-1}\end{math}.
Thus{ }the Levi splitting law{ }gives{ }the{ }claimed{ }exponent{ }change{ }\begin{math}(-\mathnormal{l},2\mathnormal{l},-\mathnormal{l})\end{math}.
The{ }last{ }pair{ }has{ }no{ }such{ }grades.{ }The{ }middle{ }exponent{ }is{ }unchanged
under{ }\begin{math}(\mathnormal{d},\mathnormal{d}'') \mapsto (\mathnormal{d}-1,\mathnormal{d}''+1)\end{math}{ }because{ }these{ }ranks{ }have{ }equal
parity.{ }The{ }terminal{ }unit{ }line{ }goes{ }to{ }\begin{math}\mathnormal{z}/\pi\end{math}.

\paragraph{A useful zero-term identity.}
Let{ }\begin{math}\mathnormal{K}\end{math}{ }be{ }the{ }total{ }removed{ }isotropic{ }space,{ }\begin{math}\mathnormal{i}_{0}\end{math}{ }an{ }isometric
section{ }of{ }\begin{math}\mathnormal{K}^{\perp}/\mathnormal{K}\end{math},{ }and{ }\begin{math}\mathnormal{B} = \mathnormal{i}_{0} \mathnormal{g}+\mathnormal{k}_{0} \mathnormal{C}_{1}\end{math}{ }an{ }integral
matrix{ }on{ }the{ }retained{ }lattice{ }\begin{math}\mathnormal{L}_{0}\end{math}{ }with{ }\begin{math}\mathnormal{g}\end{math}{ }unitary{ }and
\begin{math}\operatorname{im}\mathnormal{k}_{0} = \mathnormal{K}\end{math}.{ }Write{ }\begin{math}\mathnormal{v}\end{math}{ }for{ }the{ }initial{ }vacuum{ }and
\begin{math}\mathnormal{v}_{0}\end{math}{ }for{ }the{ }retained{ }one.{ }Since{ }\begin{math}\mathnormal{B} \mathnormal{L}_{0}\end{math}{ }fixes{ }\begin{math}\mathnormal{v}\end{math},{ }its{ }zero
term{ }\begin{math}Zv\end{math}{ }is{ }fixed{ }by{ }\begin{math}\mathnormal{g} \mathnormal{L}_{0}\end{math}{ }and{ }equals{ }\begin{math}\mathnormal{C}_{0}\omega(\mathnormal{g})\mathnormal{v}_{0}\end{math}.
If{ }\begin{math}ZT(\mathnormal{t})\mathnormal{v}\neq0\end{math}{ }the{ }commutator{ }on{ }\begin{math}\mathnormal{L} \cap \mathnormal{K}\end{math}{ }is{ }trivial,{ }so
\begin{math}\mathnormal{t}-\mathnormal{l} = \mathnormal{i}_{0} \mathnormal{w}+\mathnormal{k}_{0} \mathnormal{b}\end{math}{ }for{ }some{ }\begin{math}\mathnormal{l} \in \mathnormal{L}\end{math},{ }by{ }the{ }lattice{ }identity{ }of{ }D.3{ }on{ }p.~\pageref{local:ann} with{ }\begin{math}\mathnormal{L}^{\vee} = \mathnormal{L}\end{math}.
Here{ }\begin{math}\mathnormal{w} = \mathnormal{g} \mathnormal{B}^{*}(\mathnormal{t}-\mathnormal{l})\end{math}{ }and{ }\begin{math}\mathnormal{B}^{*}\mathnormal{l} \in \mathnormal{L}_{0}\end{math}.{ }Commuting{ }the{ }integral
translation{ }past{ }the{ }others{ }gives
\begin{displaymath}
 ZT(\mathnormal{t})\mathnormal{v} = \zeta_{\mathnormal{t}} \mathnormal{C}_{0}\omega(\mathnormal{g})\mathnormal{T}(\mathnormal{B}^{*}\mathnormal{t})\mathnormal{v}_{0}
\end{displaymath}
where{ }\begin{math}\zeta_{\mathnormal{t}}\end{math}{ }is{ }zero{ }or{ }a{ }root{ }of{ }unity.{ }This{ }remains{ }valid
for{ }\begin{math}\mathnormal{C}_{0} = 0\end{math},{ }since{ }the{ }same{ }argument{ }would{ }contradict{ }a{ }nonzero
translated{ }value.{ }The{ }fixed{ }scalar{ }is{ }independent{ }of{ }the
frequency{ }and{ }inclusion{ }residues.

\paragraph{The two by two calculation.}
Set{ }\begin{math}\beta = \bar{\pi}_{\mathnormal{G}}\end{math},{ }\begin{math}\delta = \mathnormal{C}/\bar{\mathnormal{C}}\end{math}{ }for{ }\begin{math}\mathnormal{C}\end{math}{ }generating
\begin{math}(\beta)\end{math},{ }\begin{math}\mathnormal{a} = \alpha/\bar{\mathnormal{C}}\end{math}{ }and
\begin{math}\mathnormal{u}_{\mathnormal{j}} = (\mathnormal{a}/\bar{\mathnormal{a}})^{\lfloor(\mathnormal{m}-\mathnormal{j}+1)/2\rfloor}\end{math}.{ }Choose{ }a{ }finite{ }unit
\begin{math}\epsilon\end{math}{ }with{ }\begin{math}\epsilon\bar\epsilon = -1\end{math}{ }by{ }norm{ }surjectivity.
The{ }first{ }retained{ }matrix{ }coordinate{ }can{ }be{ }written
\begin{math}-\epsilon \mathnormal{X}^{*}\end{math},{ }whose{ }inverse{ }sends{ }a{ }coordinate{ }\begin{math}\mathnormal{Y}\end{math}{ }to
\begin{math}\epsilon \mathnormal{Y}^{*}\end{math}.{ }The{ }rational{ }adjoint{ }of{ }\begin{math}\alpha \mathnormal{X}\end{math}{ }in{ }units
of{ }\begin{math}\alpha\end{math}{ }is{ }\begin{math}(\bar{\alpha}/\alpha)\mathnormal{X}^{*}\end{math},{ }so{ }conversion{ }from
the{ }retained{ }first{ }block{ }has{ }factor
\begin{math}\lambda = \bar\epsilon\bar{\alpha}/\alpha\end{math}.{ }In{ }particular
\begin{math}\lambda \mathnormal{u}_{\mathnormal{j}} = \bar\epsilon\delta \mathnormal{u}_{\mathnormal{j}+2}\end{math}{ }for{ }even{ }\begin{math}\mathnormal{j} < \mathnormal{m}\end{math}
and{ }\begin{math}\mathnormal{u}_{\mathnormal{m}} = 1\end{math}.{ }This{ }fixes{ }the{ }sign{ }of{ }the{ }later{ }opposed{ }shifts.

Let{ }\begin{math}\mathnormal{p},\bar{\mathnormal{p}}\end{math}{ }be{ }the{ }idempotents{ }of{ }the{ }two{ }halves{ }above{ }\begin{math}\mathnormal{N}\end{math}.
Put{ }\begin{math}\rho_{0} = \mathnormal{e}+\bar\epsilon\bar{\mathnormal{p}}\,\mathnormal{e}''\end{math}{ }and
\begin{math}\mathnormal{A} = \mathnormal{p}(\pi-1)+\bar{\mathnormal{p}}(\bar{\pi}^{-1}-1)\end{math}.
Then{ }\begin{math}\rho_{0}^{*}\rho_{0} = 1\end{math},{ }\begin{math}(1+\mathnormal{A})(1+\bar{\mathnormal{A}}) = 1\end{math},{ }so
\begin{math}\Gamma = 1+\mathnormal{A}\rho_{0}\rho_{0}^{*}\end{math}{ }is{ }unitary.{ }Its{ }only{ }nontrivial
blocks{ }in{ }the{ }order{ }\begin{math}\mathnormal{e},\mathnormal{e}''\end{math}{ }are
\begin{displaymath}
 \Gamma_{\mathnormal{p}} =\begin{pmatrix}\pi&\epsilon(\pi-1)\\0&1\end{pmatrix},
 \qquad
 \Gamma_{\bar{\mathnormal{p}}} =\begin{pmatrix}
 \bar{\pi}^{-1}&0\\\bar\epsilon(\bar{\pi}^{-1}-1)&1
 \end{pmatrix}.
\end{displaymath}
Let{ }\begin{math}\mathnormal{D}_{\delta}\end{math}{ }act{ }by{ }\begin{math}\delta\end{math}{ }on{ }the{ }terminal{ }extra{ }coordinate
in{ }the{ }last{ }pair{ }and{ }by{ }one{ }elsewhere.{ }It{ }equals{ }one{ }over{ }\begin{math}\mathnormal{N}\end{math}.
For{ }column{ }\begin{math}\mathnormal{x} = \Gamma_{\ell}\end{math},{ }put
\begin{math}\mathnormal{c} = \mathnormal{A}\pi^{-1}(\bar{\mathnormal{p}}{\bf1}_{\ell = \mathnormal{e}}
                 +\epsilon \mathnormal{p}{\bf1}_{\ell = \mathnormal{e}''})\end{math},
\begin{math}\pi_{0} = \mathnormal{p}+(1-\mathnormal{p})\pi^{-1}\end{math}.{ }Direct{ }multiplication{ }gives
\begin{displaymath}
 \mathnormal{c}-\mathnormal{x}_{\mathnormal{e}}/\pi = -\pi_{0}{\bf1}_{\ell = \mathnormal{e}},\qquad
 \bar\epsilon \mathnormal{c}-\mathnormal{x}_{\mathnormal{e}''}/\pi = -\pi_{0}{\bf1}_{\ell = \mathnormal{e}''}.
\end{displaymath}
Also{ }\begin{math}\bar{\pi} \mathnormal{x}\end{math}{ }is{ }integral.{ }For{ }the{ }glued{ }pair
\begin{math}\mathnormal{e}/\bar{\pi}+\mathnormal{u}_{\mathnormal{j}} \mathnormal{z}/\mathnormal{N},\mathnormal{u}_{\mathnormal{j}} \mathnormal{z}\end{math},{ }a{ }column{ }\begin{math}\mathnormal{x}+\mathnormal{u}_{\mathnormal{j}}Hz\end{math}{ }is{ }integral
exactly{ }when{ }\begin{math}\bar{\pi} \mathnormal{x}_{\mathnormal{e}}\end{math},{ }the{ }other{ }core{ }coordinates{ }and
\begin{math}\mathnormal{H}-\mathnormal{x}_{\mathnormal{e}}/\pi\end{math}{ }are{ }integral.{ }In{ }a{ }middle{ }pair{ }append
\begin{math}\lambda \mathnormal{u}_{\mathnormal{j}}\mathnormal{c}(\mathnormal{z}+\mathnormal{z}'')\end{math}.{ }In{ }the{ }unflipped{ }source{ }this{ }gives
\begin{math}\mathnormal{H} = \mathnormal{c}\end{math},{ }and{ }in{ }the{ }target{ }it{ }gives{ }\begin{math}\mathnormal{H} = \bar\epsilon \mathnormal{c}\end{math}{ }because
\begin{math}\delta \mathnormal{c} = \mathnormal{c}\end{math}.{ }Both{ }differences{ }are{ }integral.{ }In{ }the{ }last{ }pair
\begin{math}\delta \mathnormal{x}_{\mathnormal{e}''}\mathnormal{z}/\pi\end{math}{ }gives
\begin{math}\mathnormal{H} = -\epsilon \mathnormal{x}_{\mathnormal{e}''}/\pi\end{math}{ }after{ }unflipping.{ }Adding{ }the{ }first
congruence{ }to{ }\begin{math}\epsilon\end{math}{ }times{ }the{ }second{ }gives{ }the{ }required
integral{ }difference.{ }Thus{ }tensoring{ }these{ }columns{ }with{ }projection
to{ }the{ }middle{ }core,{ }a{ }direct{ }integral{ }summand{ }for{ }an{ }even{ }string,
gives{ }the{ }asserted{ }integral{ }\begin{math}\mathnormal{B}\end{math}{ }for{ }\begin{math}\mathnormal{g} = \mathnormal{D}_{\delta}\Gamma\end{math}{ }on{ }the
outer{ }factor.{ }The{ }stacked{ }frequency{ }vanishes{ }on{ }the{ }middle{ }core,
so{ }\begin{math}\mathnormal{B}^{*}\alpha^{-1}\mathnormal{S} = 0\end{math}{ }and{ }this{ }shift{ }affects{ }only{ }the{ }earlier
indicator{ }and{ }phase.

\paragraph{The box at \begin{math}\mathnormal{N}\end{math} and denominators elsewhere.}\label{local:boxes}
In{ }the{ }\begin{math}\bar{\mathnormal{p}}\end{math}{ }position{ }coordinate{ }let{ }\begin{math}\mathnormal{Y} = \overline{\mathnormal{y}/\mathnormal{N}}\end{math}
with{ }\begin{math}\mathnormal{y}/\mathnormal{N}\end{math}{ }supported{ }on{ }\begin{math}\mathnormal{p}\end{math}.{ }Add
\begin{math}\mathnormal{n}(\mathnormal{y}) = \epsilon \mathnormal{Y} \mathnormal{e}-\mathnormal{Y} \mathnormal{e}''\end{math}{ }to{ }\begin{math}\Gamma \mathnormal{v}\end{math}.{ }Its{ }first{ }entry{ }is
\begin{math}\bar{\pi}^{-1}\mathnormal{v}_{\mathnormal{e}}+\epsilon \mathnormal{Y}\end{math}.{ }Multiplication{ }by{ }\begin{math}\bar{\pi}\end{math}
shows{ }that{ }integrality{ }requires{ }\begin{math}\mathnormal{v}_{\mathnormal{e}}\end{math}{ }integral,{ }and{ }then{ }precisely
one{ }residue{ }\begin{math}\mathnormal{y}\end{math}{ }works.{ }The{ }change{ }of{ }the{ }second{ }entry{ }from
\begin{math}\mathnormal{v}_{\mathnormal{e}''}\end{math}{ }is{ }\begin{math}\bar\epsilon\end{math}{ }times{ }the{ }change{ }of{ }the{ }first{ }from
\begin{math}\mathnormal{v}_{\mathnormal{e}}\end{math}.{ }Thus
\begin{displaymath}
 {\bf1}_{\mathnormal{L}_{0}}(\mathnormal{v}) = \sum_{\mathnormal{y}} {\bf1}_{\mathnormal{L}_{0}}(\Gamma \mathnormal{v}+\mathnormal{n}(\mathnormal{y}))
\end{displaymath}
in{ }this{ }half,{ }column{ }by{ }column.{ }Substituting{ }the{ }inverse{ }dilation
variable{ }expresses{ }the{ }moved{ }vacuum{ }by{ }the{ }sum{ }of{ }translated
vacua{ }up{ }to{ }the{ }fixed{ }dilation{ }scalar.{ }All{ }shifts{ }lie{ }on{ }the
same{ }isotropic{ }half,{ }with{ }trivial{ }mutual{ }phases.{ }The{ }inverse
adjoint{ }sends{ }the{ }first{ }shift{ }to{ }\begin{math}-\mathnormal{y}/\mathnormal{N}\end{math}{ }and{ }the{ }second{ }is
\begin{math}-\overline{\mathnormal{y}/\mathnormal{N}}\end{math}.{ }The{ }previously{ }present{ }parameters{ }are{ }integral
at{ }\begin{math}\mathnormal{N}\end{math}{ }and{ }can{ }be{ }removed{ }on{ }the{ }vacuum{ }before{ }applying{ }the
identity.{ }Consequently{ }the{ }same{ }coefficient{ }occurs{ }at{ }every
residue.{ }Only{ }the{ }zero{ }residue{ }survives{ }the{ }two{ }standard{ }vacuum
projections.

Away{ }from{ }\begin{math}Nq_{\theta}\end{math},{ }the{ }two{ }translated{ }lower{ }matrices{ }after
the{ }first{ }flip{ }have{ }denominators{ }\begin{math}\beta,\bar{\beta}\end{math},{ }respectively.
The{ }two{ }diagonal{ }blocks{ }of{ }\begin{math}\mathnormal{B}^{*}\end{math}{ }preserve{ }this{ }condition{ }since
the{ }flip{ }factors{ }are{ }units{ }in{ }the{ }normalized{ }coordinates.{ }The
only{ }change{ }of{ }side{ }is{ }the{ }terminal{ }extra{ }column,{ }from{ }the
source,{ }where{ }\begin{math}\bar{\beta}\delta\end{math}{ }has{ }exactly{ }the{ }valuations{ }of
\begin{math}\beta\end{math}.{ }Thus,{ }with{ }\begin{math}\mathnormal{d}_{\mathnormal{b}} = \beta\end{math}{ }or{ }\begin{math}\bar{\beta}\end{math}{ }on{ }the
respective{ }retained{ }sides,{ }\begin{math}\mathnormal{B}^{*}\mathnormal{t}\end{math}{ }has{ }denominator
\begin{math}\mathnormal{d}_{\mathnormal{b}}(\mathnormal{D}_{\delta})_{bb}\end{math}.{ }This{ }last{ }statement{ }uses{ }the{ }adjoint{ }in
the{ }two{ }isometric{ }frames.{ }In{ }particular{ }\begin{math}\mathnormal{D}_{\delta} \mathnormal{B}^{*}\mathnormal{t}\end{math}{ }has
denominator{ }\begin{math}\mathnormal{d}_{\mathnormal{b}}\end{math}.{ }The{ }extra{ }shifts{ }from{ }the{ }average{ }for
\begin{math}\mathnormal{D}_{\delta}\end{math}{ }satisfy{ }the{ }same{ }condition{ }since
\begin{math}\mathnormal{d}_{\mathnormal{b}}(\mathnormal{D}_{\delta})_{bb}\end{math}{ }is{ }integral.{ }Moreover
\begin{math}\mathnormal{D}_{\delta} \mathnormal{L}_{0}/(\mathnormal{D}_{\delta} \mathnormal{L}_{0} \cap \mathnormal{L}_{0})\end{math}{ }injects{ }into
\begin{math}\bar{\beta}^{-1}\mathnormal{L}_{0}/\mathnormal{L}_{0}\end{math},{ }giving{ }the{ }claimed{ }index{ }divisor.
Undoing{ }the{ }first{ }flip{ }leaves{ }both{ }denominators{ }\begin{math}\pi_{\mathnormal{G}}\end{math}.
There{ }is{ }no{ }cost{ }from{ }changing{ }frames{ }at{ }the{ }twist{ }primes{ }in
an{ }integrality{ }assertion{ }away{ }from{ }\begin{math}\mathnormal{q}_{\theta}\end{math}.{ }The{ }moving
vacuum{ }index{ }there{ }has{ }only{ }those{ }residue{ }characteristics,{ }and
the{ }character{ }factors{ }are{ }units{ }elsewhere{ }by{ }principalization
of{ }a{ }power{ }of{ }the{ }determinant{ }ideal.{ }This{ }establishes{ }the
denominator{ }and{ }conjugate{ }coefficient{ }estimates{ }used{ }for{ }the{ }moving{ }vacuum{ }index.

\arithmeticsubsection{A common functional when the finite tensors vary}
After{ }the{ }two{ }zero{ }terms,{ }fix{ }all{ }the{ }real{ }outer{ }points.{ }For{ }a
tensor{ }of{ }real{ }polynomials{ }and{ }decomposable{ }finite{ }data,{ }apply{ }the
compact{ }Schur{ }calculation{ }twice.{ }The{ }projection{ }to{ }the{ }desired
intertwiner{ }space{ }is{ }unique{ }by [\bref{51}].{ }On{ }a{ }polynomial{ }of{ }the
specified{ }type{ }the{ }projection{ }averages{ }the{ }rank-one{ }operator
\begin{math}\mathnormal{v}_{0} \mathnormal{t}_{0}\end{math}{ }to{ }\begin{math}\mathnormal{t}_{0}(\mathnormal{v}_{0})\mathnormal{I}/\dim V\end{math}.{ }The{ }jet{ }scale{ }and{ }the{ }degree
are{ }fixed{ }by{ }the{ }diagram{ }and{ }the{ }ratio{ }of{ }analytic{ }to{ }algebraic
class{ }masses{ }is{ }the{ }fixed{ }reciprocal{ }level{ }index.{ }Thus{ }the
functional{ }obtained{ }after{ }the{ }pair{ }belongs{ }to{ }the{ }dual{ }of{ }one
finite-dimensional{ }coefficient{ }space{ }and{ }works{ }for{ }every{ }choice
of{ }the{ }finite{ }data.{ }To{ }extend{ }this{ }statement,{ }index{ }the{ }tests{ }by
all{ }those{ }choices{ }together{ }with{ }the{ }input{ }columns{ }and{ }output
points.{ }The{ }map{ }from{ }that{ }dual{ }into{ }the{ }product{ }of{ }the{ }scalar
test{ }spaces{ }has{ }finite-dimensional{ }image,{ }closed{ }in{ }the{ }product
topology.{ }More{ }explicitly{ }a{ }maximal{ }independent{ }set{ }of{ }coordinate
functionals{ }is{ }finite,{ }and{ }all{ }other{ }coordinates{ }are{ }fixed{ }linear
combinations{ }of{ }it.{ }Schwartz{ }approximation{ }by{ }Hermite{ }polynomials
converges{ }in{ }every{ }tested{ }coordinate,{ }by{ }the{ }seminorm{ }bounds.
Therefore{ }a{ }single{ }functional{ }also{ }works{ }for{ }the{ }actual{ }Schwartz
input.{ }Taking{ }a{ }fixed{ }linear{ }section{ }on{ }the{ }image{ }makes{ }the
choice{ }measurable{ }in{ }the{ }real{ }outer{ }variables.

At{ }the{ }end,{ }compact{ }averaging{ }on{ }\begin{math}\mathnormal{U}(\mathnormal{Y}_{\mathnormal{m}})\end{math}{ }gives{ }a{ }scalar{ }times
the{ }fixed{ }restriction{ }by{ }interlacing{ }multiplicity{ }one.{ }To{ }avoid
any{ }assertion{ }about{ }integrals{ }of{ }a{ }real{ }scalar{ }multiplied{ }by{ }zero,
at{ }each{ }reverse{ }step{ }fix{ }the{ }remaining{ }outer{ }variables.{ }If{ }any
finite{ }factor{ }in{ }any{ }of{ }the{ }tests{ }is{ }nonzero,{ }divide{ }the
corresponding{ }absolutely{ }integrable{ }period{ }by{ }that{ }factor.
The{ }result{ }is{ }the{ }same{ }real{ }integrand{ }for{ }the{ }whole{ }family.
If{ }all{ }factors{ }are{ }zero{ }take{ }the{ }scalar{ }integral{ }to{ }be{ }zero.
Equivalently{ }one{ }integrates{ }on{ }the{ }subspace{ }of{ }integrable
invariant{ }functions{ }and{ }only{ }the{ }zero{ }family{ }needs{ }a{ }convention.
Measurability{ }also{ }follows{ }by{ }integrating{ }absolute{ }values{ }on
successive{ }compact{ }exhaustions{ }and{ }assigning{ }zero{ }on{ }divergence.
The{ }finite{ }support{ }and{ }volume{ }bounds{ }just{ }established{ }then
permit{ }the{ }reverse{ }induction{ }on{ }compactly{ }supported{ }domains{ }without{ }interchanging{ }conditionally{ }convergent
multiple{ }integrals.{ }This{ }gives{ }one{ }scalar{ }for{ }the{ }invariant{ }functional,{ }and{ }the{ }finite
tensor{ }calculation{ }gives{ }one{ }normalization{ }for{ }(D.7).

The{ }phase,{ }convergence{ }and{ }lattice{ }calculations{ }establish{ }the
column{ }comparison{ }(D.7){ }for{ }the{ }spaces{ }fixed{ }in{ }Calculation~D.2,
using{ }the{ }representation{ }theorems{ }cited{ }above.{ }We{ }turn{ }next{ }to
the{ }estimates{ }on{ }the{ }integral{ }column{ }lattices.
\arithmeticsection{Short columns and the two local determinant costs}

Before{ }selecting{ }the{ }rows,{ }we{ }choose{ }a{ }single{ }rational{ }multiple
of{ }each{ }map{ }\begin{math}\mathnormal{A}_{\mathnormal{s}}\end{math}.{ }At{ }infinity{ }we{ }require{ }short{ }images{ }of{ }a{ }spanning
set.{ }At{ }a{ }finite{ }place{ }we{ }require{ }integral{ }linear{ }combinations{ }of{ }an
\emph{arbitrary{ }assigned{ }tuple},{ }with{ }a{ }cost{ }proportional{ }to{ }the{ }full
column{ }dimension{ }\begin{math}\mathnormal{C}\end{math}{ }even{ }when{ }the{ }tuple{ }is{ }much{ }longer.{ }Write
\begin{math}\mathcal{B} = fa(\log \mathnormal{b})^{3}\end{math},{ }\begin{math}\mathnormal{L} = \mathcal{B}\log \mathnormal{b}\end{math},{ }\begin{math}\mathnormal{n}_{\mathnormal{j}} = \kappa+\mathnormal{j}(\mathnormal{t}+1)\end{math},
and{ }normalize{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{p}) = 1\end{math}.{ }We{ }derive{ }these{ }bounds{ }from{ }the{ }local
constructions,{ }keeping{ }the{ }common{ }normalization{ }fixed.

\arithmeticsubsection{Frames, class counts and the sign of the height}

For{ }the{ }self-dual{ }Hermitian{ }lattice{ }\begin{math}\mathnormal{L}_{\mathnormal{g}}\end{math}{ }put{ }\begin{math}\mathnormal{D} = 2\mathnormal{f}\kappa\end{math},{ }\begin{math}\mathnormal{Q}_{0} = dN_{1}\end{math}.
With{ }one{ }embedding{ }per{ }conjugate{ }pair{ }the{ }real{ }inner{ }product{ }is{ }half
the{ }trace{ }pairing.{ }Hence{ }its{ }dual{ }is{ }\begin{math}2\mathfrak{D}_{\mathnormal{E}}^{-1} \mathnormal{L}_{\mathnormal{g}}\end{math}.
The{ }different{ }divides{ }\begin{math}(\mathnormal{Q}_{0})\end{math},{ }and{ }a{ }nonzero{ }Hermitian{ }square{ }has
positive{ }integral{ }trace{ }from{ }\begin{math}\mathnormal{F}\end{math}{ }to{ }\begin{math}\mathbb{Q}\end{math}.{ }Thus
\begin{math}\lambda_{1}(\mathnormal{L}_{\mathnormal{g}}^{*}) \geq 2/\mathnormal{Q}_{0}\end{math}. Banaszczyk [\bref{7}, Thm.~2.2] gives
\begin{math}\mu(\mathnormal{L}_{\mathnormal{g}}) \leq DQ_{0}/4\end{math}.{ }Take{ }\begin{math}\mathnormal{R}_{\mathrm{tr}} = \mathnormal{D}^{2}\mathnormal{Q}_{0}/2\end{math}.
A{ }point{ }at{ }distance{ }\begin{math}2\mathnormal{R}_{\mathrm{tr}}\end{math}{ }from{ }zero{ }perpendicular{ }to{ }the
realification{ }of{ }the{ }preceding{ }\begin{math}\mathnormal{E}\end{math}-span{ }has{ }a{ }lattice{ }point{ }within
\begin{math}\mathnormal{R}_{\mathrm{tr}}\end{math},{ }necessarily{ }outside{ }that{ }span.{ }Induction{ }constructs{ }a
frame{ }\begin{math}\mathnormal{Y}_{\mathnormal{g}}\end{math}{ }with{ }all{ }entries{ }bounded{ }in{ }every{ }embedding{ }by
\begin{math}\mathnormal{P} = 3\mathnormal{R}_{\mathrm{tr}} = 6\mathnormal{Q}_{0}(\mathnormal{f}\kappa)^{2}\end{math}.{ }Only{ }linear{ }independence{ }over{ }\begin{math}\mathnormal{E}\end{math}
is{ }required.

In{ }a{ }top{ }factor{ }the{ }degree-\begin{math}\mathnormal{a}\end{math}{ }evaluation{ }vector{ }has{ }squared{ }norm
\begin{math}(\sum |\mathnormal{z}_{\mathnormal{i}}|^{2})^{\mathnormal{a}}\end{math},{ }by{ }unitary{ }invariance{ }and{ }evaluation{ }at{ }the{ }first
coordinate{ }vector.{ }Evaluate{ }at{ }\begin{math}\mathnormal{Y}_{\mathnormal{g}} \mathnormal{z}\end{math}{ }with{ }each{ }\begin{math}\mathnormal{z}_{\mathnormal{i}}\end{math}{ }in{ }the
\begin{math}(\mathnormal{a}+1)\end{math}st{ }roots{ }of{ }unity.{ }Repeated{ }polynomial{ }interpolation{ }proves
spanning,{ }since{ }substitution{ }by{ }\begin{math}\mathnormal{Y}_{\mathnormal{g}}\end{math}{ }is{ }invertible.{ }Transport{ }by
\begin{math}\mathnormal{g}^{-1}\end{math}{ }gives{ }integral{ }arguments.{ }Freeness{ }lets{ }these{ }values{ }be
assigned{ }separately{ }on{ }every{ }class.{ }Each{ }of{ }the{ }\begin{math}\mathnormal{f}\end{math}{ }compact{ }central
differences{ }multiplies{ }the{ }uniform{ }squared{ }bound{ }by{ }at{ }most{ }four.
This{ }bounds{ }the{ }central-difference{ }overhead{ }since
\begin{displaymath}
 \mathnormal{f}\log4+aT\log(\kappa^{3} \mathnormal{P}^{2}) = \mathnormal{O}_{\mathnormal{d}}(fa\log \mathnormal{x}) = \mathnormal{o}(\mathcal{B}).
\end{displaymath}

For{ }clarity{ }let{ }\begin{math}\mathnormal{h}\end{math}{ }denote{ }a{ }definite{ }rank.{ }The{ }trace{ }pairing{ }over{ }the
unramified{ }or{ }split{ }finite{ }extension{ }is{ }perfect,{ }so{ }polarization
against{ }scalar{ }multiples{ }of{ }integral{ }vectors{ }puts{ }every{ }integral-norm
enlargement{ }in{ }the{ }Hermitian{ }dual.{ }This{ }verifies{ }maximality.{ }There
are no ramified places or nonnorm unit determinants. Thus [\bref{36},{ }Props.~4.4-4.5] gives{ }the{ }mass
\begin{math}2^{1-hf}\prod_{\mathnormal{i} = 1}^{\mathnormal{h}} |\mathnormal{L}_{\mathnormal{F}}(1-\mathnormal{i},\epsilon_{\mathnormal{E}/\mathnormal{F}}^{\,\mathnormal{i}})|\end{math}.
For{ }\begin{math}\mathnormal{s} = \mathnormal{h}+1\end{math}{ }the{ }ratio{ }of{ }the{ }real{ }gamma{ }factors{ }at{ }\begin{math}\mathnormal{s}\end{math}{ }and{ }\begin{math}1-\mathnormal{s}\end{math}
in{ }absolute{ }value{ }is{ }\begin{math}2(\mathnormal{s}-1)!/(2\pi)^{\mathnormal{s}}\end{math}{ }per{ }place,{ }by{ }duplication
and{ }reflection{ }with{ }parity{ }\begin{math}\mathnormal{s} \bmod 2\end{math}.{ }The{ }conductor{ }is{ }one{ }and
\begin{math}|\mathnormal{D}_{\mathnormal{F}}| =\operatorname{rd}_{\mathnormal{E}}^{\mathnormal{f}}\end{math}. Tate's functional equation [\bref{90}] gives
\begin{displaymath}
 \frac{\operatorname{mass}_{\mathnormal{h}+1}}{\operatorname{mass}_{\mathnormal{h}}}
 = \left(\frac{\operatorname{rd}_{\mathnormal{E}}^{\mathnormal{h}+1/2}\mathnormal{h}!}{(2\pi)^{\mathnormal{h}+1}}\right)^{\mathnormal{f}}
 \mathnormal{L}_{\mathnormal{F}}(\mathnormal{h}+1,\epsilon_{\mathnormal{E}/\mathnormal{F}}^{\mathnormal{h}+1}).
\end{displaymath}
At{ }a{ }free{ }refinement{ }the{ }stabilizer{ }acts{ }freely{ }on{ }the{ }cosets{ }over
each{ }old{ }class.{ }Summing{ }the{ }orbit{ }counts{ }gives{ }the{ }index{ }times{ }the
mass. The ideal-class bound [\bref{70}, Thm.~4.3] gives
\begin{math}\operatorname{mass}_{1} \leq ((4/\pi)^{\mathnormal{f}}\sqrt{|\mathnormal{D}_{\mathnormal{E}}|})^{2}\zeta_{\mathnormal{E}}(2)\end{math}
by{ }counting{ }ideals{ }with{ }the{ }inverse-square{ }weight.{ }Bounding{ }the{ }level
index{ }modulo{ }\begin{math}gN\end{math}{ }by{ }\begin{math}(gN)^{2fh^{2}}\end{math}{ }yields{ }logarithmic{ }class{ }counts
\begin{math}\mathnormal{O}_{\mathnormal{d}}(fh^{2}(\log \mathnormal{x}+\log(gN)))\end{math}{ }at{ }the{ }levels{ }under{ }consideration.

Here{ }is{ }the{ }analytic{ }estimate{ }needed{ }for{ }the{ }jets.{ }Write
\begin{math}\mathnormal{P}(\mathnormal{Z}) = \sum \mathnormal{p}_{\mathnormal{I}} \mathnormal{Z}^{\mathnormal{I}}\end{math}{ }of{ }block{ }degrees{ }\begin{math}\mathnormal{d}_{\mathnormal{b}}\end{math}{ }in{ }blocks{ }of{ }\begin{math}\mathnormal{D}_{\mathnormal{b}}\end{math}{ }entries.
Suppose{ }\begin{math}|\mathnormal{P}|^{2} \leq \mathnormal{A}\prod \mathnormal{s}_{\mathnormal{i}}^{2\lambda_{\mathnormal{i}}}\end{math}{ }for{ }the{ }singular{ }values
of{ }the{ }matrices,{ }with{ }the{ }\begin{math}\lambda_{\mathnormal{i}}\end{math}{ }in{ }each{ }block{ }summing{ }to{ }\begin{math}\mathnormal{d}_{\mathnormal{b}}\end{math}.
Let{ }\begin{math}\mathnormal{H} = \sum \mathnormal{h}_{\mathnormal{I}} \mathnormal{Z}^{\mathnormal{I}}\end{math}{ }satisfy{ }\begin{math}|\mathnormal{H}|\leq \mathnormal{M}_{0}\exp(\|\mathnormal{Z}\|^{2}/2)\end{math}.
Set{ }zero-degree{ }blocks{ }to{ }zero.{ }In{ }Gaussian{ }measure{ }with{ }density
\begin{math}\pi^{-\mathnormal{D}_{\mathnormal{b}}}\mathnormal{e}^{-(1+\eta_{\mathnormal{b}})\|\mathnormal{Z}_{\mathnormal{b}}\|^{2}}\end{math},{ }a{ }degree-\begin{math}\mathnormal{d}_{\mathnormal{b}}\end{math}{ }monomial
has{ }squared{ }norm{ }\begin{math}\mathnormal{I}_{\mathnormal{b}}!(1+\eta_{\mathnormal{b}})^{-\mathnormal{D}_{\mathnormal{b}}-\mathnormal{d}_{\mathnormal{b}}}\end{math}.{ }Orthogonality{ }and
Cauchy-Schwarz{ }bound{ }\begin{math}|\sum\overline{\mathnormal{p}_{\mathnormal{I}}}\mathnormal{I}!\mathnormal{h}_{\mathnormal{I}}|^{2}\end{math}{ }by{ }the
parameter-one{ }squared{ }norm{ }of{ }\begin{math}\mathnormal{P}\end{math}{ }times
\begin{math}\mathnormal{M}_{0}^{2}\prod_{\mathnormal{b}}(1+\eta_{\mathnormal{b}})^{\mathnormal{D}_{\mathnormal{b}}+\mathnormal{d}_{\mathnormal{b}}}\eta_{\mathnormal{b}}^{-\mathnormal{D}_{\mathnormal{b}}}\end{math}.
In{ }that{ }norm{ }maximize{ }\begin{math}\mathnormal{r}^{\lambda} \mathnormal{e}^{-(1-\eta_{\mathnormal{b}})\mathnormal{r}}\end{math}{ }for{ }\begin{math}\mathnormal{r} = \mathnormal{s}_{\mathnormal{i}}^{2}\end{math},
then{ }integrate{ }the{ }remaining{ }Gaussian.{ }Taking
\begin{math}\eta_{\mathnormal{b}} = (2\mathnormal{d}_{\mathnormal{b}}+1)^{-1}\end{math}{ }yields{ }the{ }weighted{ }polynomial{ }pairing{ }bound
\begin{displaymath}
 \left|\sum\overline{\mathnormal{p}_{\mathnormal{I}}}\mathnormal{I}!\mathnormal{h}_{\mathnormal{I}}\right|^{2}
 \leq \mathnormal{A} \mathnormal{M}_{0}^{2}\exp\!\left(\sum_{\mathnormal{i}}(\lambda_{\mathnormal{i}}\log\lambda_{\mathnormal{i}}-\lambda_{\mathnormal{i}})\right)
       \prod_{\mathnormal{d}_{\mathnormal{b}} > 0} \mathnormal{e}(2\mathnormal{d}_{\mathnormal{b}}+2)^{2\mathnormal{D}_{\mathnormal{b}}},
\end{displaymath}
where{ }\begin{math}0\log 0 = 0\end{math}.{ }The{ }singular-value{ }bound{ }for{ }each{ }column{ }of
height{ }\begin{math}\mathnormal{h}\end{math}{ }follows{ }by{ }taking{ }the{ }operator{ }norm{ }on{ }the{ }\begin{math}\mathnormal{h}\end{math}th{ }exterior
power.{ }With{ }squared{ }scale{ }\begin{math}\mathnormal{g}/\Omega\end{math},{ }the{ }cost{ }per{ }row{ }is{ }at{ }most
\begin{math}\mathnormal{S}(\lambda) = \log(\lambda!)+\lambda\log(\mathnormal{g}/\Omega)\end{math}.

Write{ }\begin{math}\omega_{\mathnormal{p}} = (1-\chi_{\mathnormal{d}}(\mathnormal{p}))/2\end{math}.{ }Define{ }\begin{math}\mathcal{W}_{\mathnormal{p}}(\mathnormal{u},\tau)\end{math}{ }as{ }the{ }sum{ }of
\begin{math}\omega_{\mathnormal{p}}(\mathnormal{u}/\mathnormal{p}^{\mathnormal{e}}-\mathnormal{w}([-\mathnormal{p}^{\mathnormal{e}}]\tau))_{+}\end{math}
over{ }\begin{math}\mathnormal{e}\geq1\end{math}{ }that{ }are{ }odd{ }or{ }have{ }\begin{math}\mathnormal{p} = \mathnormal{d}\end{math},{ }and{ }put
\begin{displaymath}
 \gamma_{\mathnormal{p}} = \mathnormal{m}\left(\sum_{\tau \in \mathcal{T}}\mathcal{W}_{\mathnormal{p}}(\mathnormal{a},\tau)
       +\kappa\sum_{\tau}\mathcal{W}_{\mathnormal{p}}(\mathnormal{w}(\tau),\tau)\right).
\end{displaymath}
Twice{ }the{ }sum{ }of{ }the{ }local{ }weights{ }\begin{math}\mathcal{W}_{\mathnormal{p}}\end{math}{ }times{ }\begin{math}\log \mathnormal{p}\end{math}{ }recovers{ }\begin{math}\mathcal{W}\end{math},
including{ }at{ }\begin{math}\mathnormal{p} = \mathnormal{d}\end{math}.{ }The{ }inputs{ }here{ }are{ }the{ }transported{ }vacuum{ }bound
(D.4),{ }the{ }common{ }seesaw{ }normalization [\bref{59}],{ }and{ }the{ }terminal{ }restriction
cost{ }\begin{math}-Ta\log \mathnormal{N}+2fb\log \mathnormal{N}+\mathnormal{O}(\mathnormal{x}^{70})\end{math}{ }in{ }squared{ }norm.{ }With{ }these
inputs{ }the{ }leading{ }logarithmic{ }cost{ }is
\begin{displaymath}
 mT \mathnormal{S}(\mathnormal{a})+\mathnormal{m}\kappa\sum_{\tau} \mathnormal{S}(\mathnormal{w}_{0}(\tau))-Ta\log \mathnormal{N}.
\end{displaymath}
Indeed{ }the{ }extra{ }length{ }on{ }the{ }first{ }top{ }row{ }costs
\begin{math}\mathnormal{O}(mfa\log \mathnormal{b}/\mathnormal{x}_{1})\end{math},{ }since{ }\begin{math}\mathnormal{S}(\mathnormal{v}+1)-\mathnormal{S}(\mathnormal{v}) = \mathnormal{O}(\log \mathnormal{b})\end{math}{ }for{ }\begin{math}\mathnormal{v}\leq2\mathnormal{a}\end{math}.
The{ }remaining{ }rounding,{ }Gaussian{ }and{ }class-count{ }errors{ }are{ }polynomial
in{ }\begin{math}\mathnormal{x}\end{math},{ }and{ }\begin{math}mb/\mathnormal{a} = \mathnormal{o}(1)\end{math}.{ }Subtract
\begin{math}\mathnormal{h}_{\mathrm{main}}-\mathnormal{m}\,\mathrm{rem}+2\sum_{\mathnormal{p}}\gamma_{\mathnormal{p}}\log \mathnormal{p}\end{math}.
The{ }result{ }is{ }\begin{math}\mathnormal{T}[\mathnormal{m}(\mathnormal{S}(\mathnormal{a})-\mathcal{W}_{\mathrm{main}})-\mathnormal{a}\log \mathnormal{N}]\end{math}.
By{ }Stirling,{ }\begin{math}\mathnormal{S}(\mathnormal{a})-\mathcal{W}_{\mathrm{main}}= \mathnormal{a}(\bar{\mathnormal{w}}+\mathnormal{G})+\mathnormal{O}(\log \mathnormal{a})\end{math},
where{ }\begin{math}\mathnormal{G} = \log(\mathnormal{g}\operatorname{rd}_{\mathnormal{E}}/(2\pi))\end{math}.{ }The{ }lower{ }endpoint
\begin{math}\log \mathnormal{N} \geq \mathnormal{m}\bar{\mathnormal{w}}+(\mathnormal{m}-1)\mathnormal{G}-\tfrac{15}{2}\log \mathnormal{b}\end{math}{ }leaves{ }an{ }upper
error{ }\begin{math}\mathnormal{O}(fa\log \mathnormal{b})\end{math},{ }absorbed{ }in{ }\begin{math}\mathcal{B}\end{math}.{ }This{ }proves{ }the{ }sign
and{ }absorbs{ }the{ }endpoint{ }error{ }given{ }the{ }specified{ }inputs.

\arithmeticsubsection{The prime losses and the jet calculation}

At{ }\begin{math}\mathnormal{p} < \mathnormal{x}_{1}\end{math}{ }with{ }\begin{math}\chi_{\mathnormal{d}}(\mathnormal{p})\neq1\end{math}{ }put{ }\begin{math}\mathnormal{c}_{\mathnormal{p}} = \lceil\log_{\mathnormal{p}} \mathnormal{m}\rceil\end{math},
and{ }set
\begin{displaymath}
 \mathnormal{l}_{\mathnormal{p}} = \frac{fa(\log \mathnormal{b})^{2}}{\mathnormal{p}}
 \begin{cases}\mathnormal{m} & \mathnormal{p} \equiv \pm1 \pmod{\mathnormal{m}},\\1&\text{otherwise}.\end{cases}
 \qquad \mathnormal{e}_{\mathnormal{p}} = 3\mathnormal{l}_{\mathnormal{p}},\qquad \mathnormal{e}_{\mathnormal{N}} = 4mfb .
\end{displaymath}
All{ }other{ }\begin{math}\mathnormal{e}_{\mathnormal{p}}\end{math}{ }vanish.{ }In{ }the{ }two{ }exceptional{ }classes{ }\begin{math}\mathnormal{p} = mu\pm1\end{math}
we{ }have{ }\begin{math}\mathnormal{m}/\mathnormal{p}\leq2/\mathnormal{u}\end{math}.{ }Bounding{ }the{ }other{ }sum{ }by{ }the{ }harmonic{ }sum
and{ }using{ }\begin{math}\log \mathnormal{p} \leq \log \mathnormal{x}_{1}\end{math}{ }gives
\begin{displaymath}
 \sum_{\mathnormal{p}} \mathnormal{e}_{\mathnormal{p}}\log \mathnormal{p}
 \ll fa(\log \mathnormal{b})^{2}(1+\log \mathnormal{x}_{1})^{2} +\mathnormal{m}^{2}fb\log \mathnormal{b} = \mathnormal{o}(\mathcal{B}).
\end{displaymath}
Here{ }\begin{math}(\log \mathnormal{x}_{1})^{2} = (\log \mathnormal{b})^{1/4}\end{math}{ }and{ }\begin{math}\mathnormal{m}^{2} \mathnormal{b}\leq4\mathnormal{a}\end{math}.{ }This{ }proves
this{ }small-prime{ }loss{ }bound{ }without{ }any{ }distribution{ }result{ }for{ }the{ }small{ }primes.

We{ }specify{ }the{ }local{ }analytic{ }input{ }to{ }(D.8).{ }In{ }the{ }marked
elliptic{ }chart{ }the{ }required{ }assertion{ }(D.10){ }is{ }that
\begin{math}(\mathnormal{U}_{\mathnormal{y}}\theta)(\bar{\delta} \mathnormal{z})/\theta(\mathnormal{z})^{\delta\bar{\delta}}\end{math}{ }belongs
to{ }the{ }integral{ }power{ }series{ }ring{ }in{ }\begin{math}\mathnormal{Y}_{0}\end{math}{ }whenever{ }\begin{math}\delta \mathnormal{y} \in \Lambda\end{math}.
In{ }the{ }unshifted{ }case{ }its{ }logarithmic{ }derivative{ }and
\begin{math}(-\log\theta)'' = \mathnormal{L}_{2}+\mathnormal{X}_{0}\end{math}{ }give
\begin{math}(\mathnormal{a}\bar{\mathnormal{a}}-\mathnormal{a}^{2})\mathnormal{L}_{2}\end{math}{ }integral{ }for{ }nonzero{ }\begin{math}\mathnormal{a} \in \mathcal{O}_{\mathnormal{K}}\end{math}.
Subtracting{ }the{ }identities{ }at{ }\begin{math}\omega,\bar{\omega}\end{math},{ }of{ }trace{ }one,
gives{ }\begin{math}\sqrt{-\mathnormal{d}}\mathnormal{L}_{2}\end{math}{ }integral.{ }The{ }further{ }input{ }used{ }below{ }is{ }the
common{ }normal{ }form{ }(D.11)-(D.12){ }for{ }each{ }product{ }in{ }the{ }good{ }datum.
Put{ }\begin{math}\mathnormal{k}_{\mathnormal{p}} = 2\end{math}{ }for{ }inert{ }\begin{math}\mathnormal{p}\end{math},{ }\begin{math}\mathnormal{k}_{\mathnormal{p}} = 1\end{math}{ }for{ }\begin{math}\mathnormal{p} = \mathnormal{d}\end{math},
\begin{math}\rho_{\mathnormal{p}} = \omega_{\mathnormal{p}}/(\mathnormal{p}^{\mathnormal{k}_{\mathnormal{p}}}-1)\end{math},{ }and{ }take
\begin{math}\mathnormal{v}_{\mathnormal{p}}(\pi_{*}) = \rho_{\mathnormal{p}}\end{math},{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\xi) = \omega_{\mathnormal{p}}\end{math}.
After{ }scaling{ }by{ }\begin{math}\pi_{*}\end{math}{ }the{ }exponent{ }is{ }a{ }sum{ }of{ }germs{ }times{ }a
common{ }scalar{ }of{ }valuation{ }\begin{math}1/(\mathnormal{p}-1)-\omega_{\mathnormal{p}}\end{math}.{ }Modulo{ }\begin{math}\xi\end{math}{ }the
germs{ }are{ }common{ }multiples{ }of{ }\begin{math}\mathnormal{S}_{*}^{\mathnormal{p}+1}\end{math}{ }or
\begin{math}\mathnormal{S}_{*}^{2}-\mathnormal{X}^{2}/2\end{math},{ }respectively,{ }with{ }\begin{math}\mathnormal{S}_{*}-\mathnormal{S}_{*}^{\mathnormal{p}^{\mathnormal{k}_{\mathnormal{p}}}} = \mathnormal{X}\end{math}.

To{ }see{ }the{ }significance{ }of{ }this{ }precision,{ }write{ }the{ }linear{ }arguments
as{ }\begin{math}\mathnormal{L}_{\mathnormal{i},\mathnormal{c}} = \sum_{\sigma} \mathnormal{z}_{\sigma \mathnormal{i}}\mathnormal{X}_{\sigma,\mathnormal{c}}\end{math}{ }with
\begin{math}\mathnormal{z}_{\sigma \mathnormal{i}} = \beta \mathnormal{j}_{\mathnormal{p}}(\overline{\Phi_{\sigma}(\mathnormal{w}_{\mathnormal{i}})})\end{math}{ }on{ }a{ }tight{ }frame{ }of
constant{ }\begin{math}\ell\end{math}.{ }For{ }live{ }\begin{math}\mathnormal{e}\end{math}{ }(odd{ }at{ }an{ }inert{ }prime,{ }any{ }\begin{math}\mathnormal{e}\geq0\end{math}
at{ }\begin{math}\mathnormal{d}\end{math}),{ }Frobenius{ }on{ }the{ }cyclotomic{ }coordinate{ }and{ }conjugation{ }on
the{ }quadratic{ }coordinate{ }give
\begin{displaymath}
 \sum_{\mathnormal{i}} \mathnormal{z}_{\sigma \mathnormal{i}}^{\mathnormal{p}^{\mathnormal{e}}} \mathnormal{z}_{\tau \mathnormal{i}}
 \equiv \ell\beta^{1+\mathnormal{p}^{\mathnormal{e}}}{\bf1}_{\tau = [-\mathnormal{p}^{\mathnormal{e}}]\sigma} \pmod{\xi}.
\end{displaymath}
At{ }\begin{math}\mathnormal{d}\end{math}{ }the{ }two{ }quadratic{ }readings{ }agree{ }modulo{ }\begin{math}\sqrt{-\mathnormal{d}}\end{math}.
Expanding{ }\begin{math}\mathnormal{S}_{*} = \sum_{\mathnormal{h}\geq0}\mathnormal{X}^{\mathnormal{p}^{\mathnormal{k}_{\mathnormal{p}}\mathnormal{h}}}\end{math}{ }modulo{ }\begin{math}\xi\end{math}{ }in{ }each
finite{ }degree{ }shows{ }that{ }annihilating
\begin{math}\sum_{\sigma,\mathnormal{c}}\mathnormal{X}_{\sigma,\mathnormal{c}}^{\mathnormal{p}^{\mathnormal{e}}}\mathnormal{X}_{[-\mathnormal{p}^{\mathnormal{e}}]\sigma,\mathnormal{c}}\end{math}
annihilates{ }the{ }summed{ }germ.{ }The{ }exponent{ }then{ }has{ }valuation{ }at
least{ }\begin{math}1/(\mathnormal{p}-1)\end{math},{ }sufficient{ }for{ }its{ }exponential{ }by{ }Legendre's
factorial{ }formula.

Write{ }\begin{math}\mathnormal{B}_{\mathnormal{j},\sigma},\mathnormal{r}_{\mathnormal{j},\sigma}\end{math}{ }for{ }the{ }number{ }of{ }boxes{ }and{ }columns
of{ }heights{ }between{ }\begin{math}2\end{math}{ }and{ }\begin{math}\mathnormal{n}_{\mathnormal{j}+1}-1\end{math},{ }\begin{math}\mathnormal{B}_{\mathnormal{j}} = Ta+\sum \mathnormal{B}_{\mathnormal{j},\sigma}\end{math},
\begin{math}\mathnormal{H}_{\mathnormal{p}} = \lfloor\log_{\mathnormal{p}} \mathnormal{B}_{\mathnormal{j}}\rfloor\end{math},{ }\begin{math}\mathnormal{t}_{\sigma} = \mathnormal{a}{\bf1}_{\mathcal{T}\setminus \mathnormal{I}}(\sigma)\end{math},
and{ }\begin{math}\sigma' = [-\mathnormal{p}^{\mathnormal{e}}]\sigma\end{math}.{ }The{ }cost{ }in{ }units{ }\begin{math}\omega_{\mathnormal{p}}\end{math}{ }is
\begin{displaymath}
 \mathnormal{K}_{\sigma,\mathnormal{e}} = \min(\mathnormal{t}_{\sigma}/\mathnormal{p}^{\mathnormal{e}},\mathnormal{r}_{\mathnormal{j},\sigma'}+\mathnormal{t}_{\sigma'})
  +\mathnormal{r}_{\mathnormal{j},\sigma}/\mathnormal{p}^{\mathnormal{e}}+\min(\mathnormal{B}_{\mathnormal{j},\sigma}/\mathnormal{p}^{\mathnormal{e}},\mathnormal{B}_{\mathnormal{j},\sigma'}).
\end{displaymath}
Indeed,{ }imposing{ }a{ }linear{ }congruence{ }on{ }a{ }lattice{ }basis{ }costs{ }at{ }most
the{ }valuation{ }of{ }the{ }modulus.{ }Choose{ }a{ }pivot{ }of{ }least{ }valuation{ }in{ }its
values,{ }clear{ }the{ }other{ }values,{ }and{ }scale{ }the{ }pivot.{ }On{ }the{ }first
side{ }of{ }a{ }Frobenius{ }pairing{ }take{ }\begin{math}\mathnormal{p}^{\mathnormal{e}}\end{math}th{ }roots{ }of{ }the{ }coefficients{ }and
modulus.{ }A{ }height-one{ }direction{ }may{ }be{ }cleared{ }or{ }tested{ }against{ }the
partners{ }individually,{ }giving{ }the{ }first{ }minimum.{ }For{ }a{ }higher{ }first
column{ }against{ }height{ }one{ }use{ }one{ }congruence.{ }Between{ }higher{ }columns
clear{ }all{ }directions{ }on{ }the{ }cheaper{ }side.{ }The{ }omitted{ }height-one
pairs{ }must{ }be{ }covered{ }by{ }the{ }marked{ }diagonal{ }charges{ }on{ }a{ }common{ }row.

In{ }the{ }determinant{ }differentiation{ }there{ }are{ }at{ }most{ }\begin{math}fn_{\mathnormal{j}+1}^{3}\end{math}
variables,{ }so{ }the{ }factorial{ }valuation{ }is{ }at{ }least
\begin{math}\mathnormal{B}_{\mathnormal{j}}/(\mathnormal{p}-1)-fn_{\mathnormal{j}+1}^{3}(\mathnormal{H}_{\mathnormal{p}}+1)\end{math}.{ }Removing{ }the{ }scale{ }and{ }changes
of{ }directions{ }leaves,{ }before{ }charges,
\begin{displaymath}
 \mathnormal{J}_{\mathnormal{p},\mathnormal{j}}(\mathnormal{I}) = \omega_{\mathnormal{p}} \mathnormal{B}_{\mathnormal{j}}\sum_{\mathnormal{e} > 0\ {\mathrm{live}}}\mathnormal{p}^{-\mathnormal{e}}
 -\omega_{\mathnormal{p}}\sum_{\substack{0 \leq \mathnormal{e} \leq \mathnormal{H}_{\mathnormal{p}}\\ \mathnormal{e}\ {\mathrm{live}}}}
       \sum_{\sigma} \mathnormal{K}_{\sigma,\mathnormal{e}}-fn_{\mathnormal{j}+1}^{3}(\mathnormal{H}_{\mathnormal{p}}+1),
\end{displaymath}
since{ }the{ }geometric{ }sum{ }times{ }\begin{math}\omega_{\mathnormal{p}}\end{math}{ }equals{ }\begin{math}1/(\mathnormal{p}-1)-\rho_{\mathnormal{p}}\end{math}.
Use{ }\begin{math}0 \leq \mathnormal{B}_{\mathnormal{j},\sigma}-\kappa \mathnormal{w}(\sigma) \leq \mathnormal{x}^{60}\end{math}{ }and
\begin{math}\mathnormal{r}_{\mathnormal{j},\sigma} \leq \mathnormal{w}(\sigma)+\mathnormal{x}^{60}\end{math}.{ }Subtraction{ }of{ }the{ }last{ }minimum
leaves{ }the{ }positive{ }part{ }of{ }the{ }difference,{ }within{ }\begin{math}\mathnormal{x}^{60}\end{math}{ }from
below.{ }For{ }two{ }unmarked{ }tops{ }allow{ }the{ }full{ }\begin{math}\mathnormal{a}/\mathnormal{p}^{\mathnormal{e}}\end{math}{ }loss,{ }summed{ }as
\begin{math}\operatorname{coll}_{\mathnormal{p}}(\mathnormal{I})\end{math}.{ }At{ }a{ }marked{ }top{ }the{ }unused{ }\begin{math}\mathnormal{e} = 1\end{math}{ }minimum
saves{ }at{ }least{ }\begin{math}\mathnormal{a}/\mathnormal{x}_{1}\end{math}.{ }At{ }\begin{math}\mathnormal{d}\end{math},{ }for{ }\begin{math}\mathnormal{e} = 0\end{math},{ }at{ }most{ }one{ }partner{ }is
thick{ }and{ }at{ }most{ }one{ }is{ }a{ }top,{ }so{ }the{ }cost{ }is{ }bounded{ }by
\begin{math}2(\mathnormal{a}/\mathnormal{x}+\mathnormal{x}^{60})+\kappa \mathnormal{a}/\mathnormal{x}_{1}+\mathnormal{x}^{60} = \mathnormal{o}(\mathnormal{a}/(dm))\end{math}.
The{ }other{ }errors{ }per{ }place{ }and{ }exponent{ }are{ }\begin{math}\mathnormal{O}(\mathnormal{a}/(pm))\end{math}{ }because
\begin{math}\mathnormal{p} < \mathnormal{x}_{1} = \mathnormal{b}^{\mathnormal{o}(1)}\end{math}.{ }Summing{ }\begin{math}\mathnormal{O}(\log \mathnormal{b})\end{math}{ }exponents{ }gives{ }(D.8),
\[
 \NumberedFormula{\mathnormal{J}_{\mathnormal{p},\mathnormal{j}}(\mathnormal{I}) \geq \gamma_{\mathnormal{p}}/\mathnormal{m}-\operatorname{coll}_{\mathnormal{p}}(\mathnormal{I})
 +\omega_{\mathnormal{p}}|\mathcal{T} \cap \mathnormal{I}|\mathnormal{a}/\mathnormal{x}_{1}-fa(\log \mathnormal{b})^{2}/(pm).}\tag{D.8}
\]

\arithmeticsubsection{Marked primes and the relative index}

For{ }inert{ }\begin{math}\mathnormal{p}\end{math}{ }let{ }\begin{math}\mathnormal{o}_{\mathnormal{p}}\end{math}{ }be{ }the{ }order{ }of{ }\begin{math}-\mathnormal{p}\end{math}{ }modulo{ }\begin{math}\mathnormal{M}\end{math}.
A{ }collision{ }requires{ }\begin{math}\mathnormal{o}_{\mathnormal{p}} \mid \mathnormal{e}\end{math}{ }with{ }\begin{math}\mathnormal{e}\end{math}{ }odd.{ }At{ }\begin{math}\mathnormal{d}\end{math}{ }none{ }is
possible.{ }Call{ }an{ }inert{ }prime{ }served{ }if{ }\begin{math}\mathnormal{p}\not \equiv \pm1 \pmod{\mathnormal{m}}\end{math},
\begin{math}\mathnormal{o}_{\mathnormal{p}}\end{math}{ }is{ }odd{ }and{ }\begin{math}\mathnormal{o}_{\mathnormal{p}} \leq \mathnormal{c}_{\mathnormal{p}}\end{math}.{ }At{ }unserved{ }primes{ }one{ }has{ }\begin{math}\mathnormal{m}\operatorname{coll}_{\mathnormal{p}}(\varnothing) \leq \mathnormal{l}_{\mathnormal{p}}\end{math}
by{ }summing{ }\begin{math}fa/\mathnormal{p}^{\mathnormal{e}}\end{math}{ }from{ }\begin{math}1\end{math}{ }in{ }the{ }exceptional{ }residue{ }classes{ }or
from{ }\begin{math}\mathnormal{c}_{\mathnormal{p}}+1\end{math}{ }otherwise.{ }Thus{ }the{ }unmarked{ }estimate{ }suffices{ }there.

At{ }a{ }served{ }prime{ }the{ }order{ }of
\begin{math}\mathnormal{u}_{\mathnormal{p}} = [-\mathnormal{p}]\end{math}{ }modulo{ }\begin{math}\mathnormal{N}_{1}\end{math}{ }is{ }divisible{ }by{ }\begin{math}\mathnormal{m}\end{math}.{ }Indeed
\begin{math}\mathnormal{v}_{2}(\mathnormal{p}^{2}-1) \leq \log_{2} \mathnormal{m}\end{math},{ }and{ }each{ }subsequent{ }squaring{ }raises{ }the
valuation{ }by{ }one.{ }Odd{ }powers{ }exchange{ }the{ }two{ }distinct{ }conjugate
places{ }above{ }a{ }marked{ }split{ }pair,{ }and{ }\begin{math}\mathnormal{u}_{\mathnormal{p}}^{\mathnormal{o}_{\mathnormal{p}}}\end{math}{ }preserves{ }tops.
Select{ }one{ }place{ }\begin{math}\lambda\end{math}{ }per{ }such{ }pair{ }to{ }form{ }\begin{math}\Lambda_{\mathrm{mark}}\end{math}{ }and{ }let{ }\begin{math}\mathnormal{I}\end{math}{ }consist{ }of{ }its
readings,{ }over{ }all{ }selections.{ }No{ }collision{ }survives{ }outside{ }\begin{math}\mathnormal{I}\end{math}.
The{ }orbit{ }modulo{ }\begin{math}\mathnormal{M}\end{math}{ }has{ }odd{ }order{ }and{ }avoids{ }\begin{math}-1\end{math},{ }so{ }\begin{math}\mathnormal{I}\end{math}{ }is{ }thin.

For{ }an{ }\begin{math}\mathnormal{h}\end{math}-dimensional{ }residue{ }space,{ }counting{ }subspaces{ }according
to{ }intersection{ }with{ }a{ }hyperplane{ }gives
\begin{math}\sum_{\mathnormal{U}}(-\mathnormal{X})^{\dim U}\mathnormal{q}^{\binom{\dim U}{2}} = \prod_{\mathnormal{i} < \mathnormal{h}}(1-\mathnormal{q}^{\mathnormal{i}}\mathnormal{X})\end{math}.
Apply{ }this{ }to{ }the{ }kernels{ }of{ }a{ }rectangular{ }matrix{ }and{ }its{ }transpose
of{ }rank{ }\begin{math}\mathnormal{v}\end{math}.{ }For{ }a{ }lift{ }from{ }\begin{math}\mathnormal{n}\end{math}{ }to{ }\begin{math}\mathnormal{n}+\mathnormal{k}\end{math},{ }their{ }dimensions
\begin{math}\mathnormal{n}-\mathnormal{v},\mathnormal{n}+\mathnormal{k}-\mathnormal{v}\end{math}{ }differ{ }by{ }\begin{math}\mathnormal{k}\end{math}.{ }With{ }the{ }split{ }oscillator{ }factors
\begin{math}\alpha = \mathnormal{q}^{\mathnormal{n}/2}\chi(\pi_{\lambda})\end{math}{ }and
\begin{math}\zeta = \mathnormal{q}^{(\mathnormal{n}+\mathnormal{k})/2}\chi(\pi_{\lambda})\end{math},{ }separating{ }the{ }first{ }\begin{math}\mathnormal{k}\end{math}
factors{ }transfers{ }the{ }Hecke{ }polynomial{ }to{ }the{ }source{ }at
\begin{math}\mathnormal{q}^{\mathnormal{k}}\alpha \mathnormal{X}/\zeta = \mathnormal{q}^{\mathnormal{k}/2}\mathnormal{X}\end{math}.{ }Along{ }the{ }chain,{ }the{ }extra{ }factors
have{ }integral{ }coefficients{ }and{ }constant{ }term{ }one{ }if{ }the{ }common
character{ }is{ }a{ }unit.{ }Its{ }two{ }infinity-weight{ }sums{ }cancel{ }on{ }the
paired{ }readings.{ }Coefficient{ }extraction{ }at{ }\begin{math}\mathnormal{c}_{\mathnormal{p}}\end{math}{ }then{ }costs{ }at{ }most
\begin{math}\Delta_{\mathnormal{p}} = \mathnormal{c}_{\mathnormal{p}}\mathnormal{f}(\mathnormal{n}_{\mathnormal{m}}+\mathnormal{c}_{\mathnormal{p}})\end{math}{ }in{ }valuation,{ }since
\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{q})\leq2\mathnormal{f}\end{math}.{ }Write{ }\begin{math}\mathnormal{A}_{\lambda} = \mathnormal{a}\#\{\tau \in \mathcal{T}:
\lambda(\tau) = \lambda\}\end{math}{ }and{ }\begin{math}\mathnormal{Y}_{\lambda} = \mathnormal{p}^{\mathnormal{A}_{\lambda}}\mathnormal{T}_{\lambda,\mathnormal{c}_{\mathnormal{p}}}\end{math}.
The{ }requisite{ }diagonal{ }transport{ }charges{ }marked{ }height-one{ }entries
outside{ }the{ }modified{ }coordinates,{ }and{ }all{ }opposite{ }entries{ }inside.
Every{ }exempt{ }pairing{ }is{ }covered.{ }By{ }the{ }spherical{ }diagonal{ }transport{ }proved{ }in{ }Calculation~D.6.8{ }on{ }the
given{ }kernel,{ }the{ }remaining{ }charge{ }per{ }stage{ }is{ }at{ }most
\begin{displaymath}
 |\Lambda_{\mathrm{mark}}|\Delta_{\mathnormal{p}}+\mathnormal{c}_{\mathnormal{p}}\sum_{\sigma \in \mathnormal{I}} \mathnormal{r}_{\mathnormal{j},\sigma}
 \leq \mathnormal{l}_{\mathnormal{p}}/\mathnormal{m}+|\mathcal{T} \cap \mathnormal{I}|\mathnormal{a}/\mathnormal{x}_{1}.
\end{displaymath}
For{ }\begin{math}\mathnormal{p} < \mathnormal{m}\end{math}{ }use{ }thinness{ }and{ }\begin{math}\mathnormal{x}_{1}\end{math}{ }exceeding{ }every{ }power{ }of{ }\begin{math}\mathnormal{x}\end{math}.
For{ }\begin{math}\mathnormal{p} \geq \mathnormal{m}\end{math}{ }one{ }has{ }\begin{math}\mathnormal{c}_{\mathnormal{p}} = \mathnormal{o}_{\mathnormal{p}} = 1\end{math}{ }and{ }all{ }marked{ }readings{ }are{ }tops.
Thus{ }for{ }\begin{math}\mathnormal{Y} = \prod_{\lambda} \mathnormal{Y}_{\lambda}\end{math}{ }the{ }resulting{ }valuation{ }on
\begin{math}\mathnormal{Y}^{\mathnormal{m}} \mathnormal{M}_{\mathnormal{p}}\end{math}{ }is{ }at{ }least{ }\begin{math}\gamma_{\mathnormal{p}}-2\mathnormal{l}_{\mathnormal{p}}\end{math}.{ }The{ }same{ }lower{ }bound{ }on
\begin{math}\mathnormal{p}^{\mathnormal{s}_{\mathnormal{p}}}\mathnormal{M}_{\mathnormal{p}}\end{math},{ }\begin{math}\mathnormal{s}_{\mathnormal{p}} = \lceil2mfa/\mathnormal{p}\rceil\end{math},{ }follows{ }from{ }the{ }unrestricted
geometric{ }collision{ }bound.{ }Here{ }\begin{math}\mathnormal{M}_{\mathnormal{p}}\end{math}{ }is{ }the{ }free{ }integral{ }column{ }module.

\paragraph{The needed edge estimate.}
Let{ }\begin{math}\mathnormal{t}_{\nu}\end{math}{ }be{ }the{ }Smith{ }divisors{ }of{ }an{ }integral{ }endomorphism
\begin{math}\mathnormal{U}\end{math}{ }of{ }\begin{math}\mathnormal{M}_{\mathnormal{p}}\end{math}.{ }Put{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(0) = +\infty\end{math}{ }and
\begin{math}\mathnormal{i}_{\mathnormal{s}}(\mathnormal{U}) = \sum_{\nu}\min(\mathnormal{v}_{\mathnormal{p}}(\mathnormal{t}_{\nu}),\mathnormal{s})\end{math}.{ }For{ }a{ }marked{ }cycle{ }of{ }length
\begin{math}\ell\end{math}{ }write{ }\begin{math}\mathnormal{P} = \mathnormal{p}^{\mathnormal{o}_{\mathnormal{p}}}\end{math},{ }\begin{math}\mathnormal{A}_{*} = \ell^{2}\kappa^{2} \mathnormal{o}_{\mathnormal{p}}\end{math}{ }and
\begin{math}\theta_{0} = (\mathnormal{m}^{2} \mathnormal{f})^{-1}\end{math}.{ }The{ }relative{ }index{ }estimate{ }to{ }be{ }shown{ }is
\begin{displaymath}
 \mathnormal{i}_{\mathnormal{s}}(\mathnormal{Y}_{\lambda}) \leq \mathnormal{C}(\mathnormal{c}_{*}+2\mathnormal{A}_{*}+\theta_{0} \mathnormal{s}),\qquad
 \mathnormal{c}_{*} = \ell \mathnormal{a}\left(\mathnormal{P}^{-2\mathnormal{c}_{\mathnormal{p}}}+\frac{\mathnormal{c}_{\mathnormal{p}}^{2}}{\kappa \mathnormal{P}}\right).
\end{displaymath}
We{ }detail{ }the{ }linear{ }algebra{ }to{ }identify{ }its{ }substantive{ }hypothesis.
Use{ }the{ }two{ }half-depth{ }restriction{ }matrices{ }\begin{math}\mathnormal{J}_{\mathnormal{i}} = \mathnormal{Q}_{\mathnormal{i}} \mathnormal{d}_{\mathnormal{i}}\end{math}{ }from{ }the{ }cycle{ }construction{ }in{ }D.6.1-D.6.4,
where{ }\begin{math}\mathnormal{Q}_{\mathnormal{i}}\end{math}{ }has{ }integral{ }left{ }inverse{ }\begin{math}\mathnormal{R}_{\mathnormal{i}}\end{math}.{ }Put
\begin{math}\mathnormal{A} = \mathnormal{Q}_{2}^{\mathnormal{t}}\mathnormal{D}_{\mathnormal{U}} \mathnormal{B}\end{math},{ }\begin{math}\mathnormal{K}_{1} = \mathnormal{V} \mathnormal{B}'\mathnormal{D}_{\mathnormal{U}}^{-1}\mathnormal{R}_{2}^{\mathnormal{t}}\end{math}.{ }The{ }required{ }input{ }consists
of{ }the{ }following{ }estimates{ }from{ }the{ }cycle{ }construction.
\begin{displaymath}
 \begin{gathered}
 \mathnormal{v}_{\mathnormal{p}}(\det \mathnormal{d}_{\mathnormal{i}}) \leq \mathnormal{c}_{*} \mathnormal{C}/2,\qquad
 AK_{1} \equiv \mathnormal{p}^{2\mathnormal{A}_{*}}\mathnormal{I} \pmod{\mathnormal{w}^{5\mathnormal{A}_{*}}},\qquad \mathnormal{w}^{2} = \mathnormal{p},\\
 \mathnormal{Q}_{1},\ \mathnormal{K}_{1}\text{ have columns in }\mathcal{C}_{\mathrm{edge}},\qquad
 \dim_{\mathbf{k}}\overline{(\mathcal{C}_{\mathrm{edge}}:\mathnormal{w}^{5\mathnormal{A}_{*}-1})}
        \leq (1+\theta_{0})\mathnormal{C} .
 \end{gathered}
\end{displaymath}
The{ }bar{ }denotes{ }reduction{ }of{ }integral{ }vectors{ }in{ }the{ }indicated
colon{ }module.{ }The{ }inclusion{ }of{ }the{ }image{ }of
\begin{math}\mathnormal{d}_{2}^{\mathnormal{t}} \mathnormal{A} \mathnormal{Q}_{1}\mathnormal{d}_{1}\end{math}{ }in{ }\begin{math}\mathnormal{Y}_{\lambda} \mathnormal{M}_{\mathnormal{p}}\end{math}{ }also{ }uses{ }the{ }actual{ }edge
parametrization{ }and{ }the{ }symmetric-power{ }pairing.

\paragraph{Why the first bound has a factor \begin{math}1/2\end{math}.}
Here{ }is{ }a{ }derivation{ }for{ }the{ }residue{ }model{ }for{ }this{ }cycle.
Let{ }\begin{math}\mathnormal{k} = \kappa\end{math},{ }\begin{math}\mathnormal{R} = \mathnormal{c}_{\mathnormal{p}}\end{math},{ }\begin{math}\mathnormal{q} = \mathnormal{P}^{\ell}\end{math}.
A{ }cycle{ }monomial{ }has{ }degree{ }\begin{math}\mathnormal{a}\end{math}{ }in{ }each{ }of{ }\begin{math}\ell\end{math}{ }letters,{ }indexed
cyclically{ }from{ }zero.{ }A{ }variable{ }of{ }row{ }\begin{math}\mathnormal{b}\end{math}{ }is{ }deep{ }if{ }\begin{math}\mathnormal{b} \geq \mathnormal{R}\end{math}{ }in
an{ }even{ }letter{ }or{ }\begin{math}\mathnormal{b} < \mathnormal{R}\end{math}{ }in{ }an{ }odd{ }one.{ }Write{ }\begin{math}\mathcal{D}_{\mathnormal{j}}\end{math}{ }for{ }the
space{ }whose{ }every{ }\begin{math}\mathrm{GL}_{\mathnormal{k}}(\mathbb{F}_{\mathnormal{q}})\end{math}{ }translate{ }has{ }deep
degree{ }at{ }least{ }\begin{math}\mathnormal{j}\end{math}.{ }The{ }substitutions{ }use{ }successive{ }\begin{math}\mathnormal{P}\end{math}-Frobenius
embeddings{ }\begin{math}\sigma_{\mathnormal{i}}\end{math}{ }and{ }inverse{ }transpose{ }on{ }odd{ }letters.
Assign{ }shallow{ }variables{ }weight{ }zero.{ }Assign{ }each{ }deep{ }variable{ }\begin{math}\mathnormal{v}\end{math}
weight{ }\begin{math}1/\kappa_{\mathnormal{v}}\end{math},{ }with{ }\begin{math}\kappa_{\mathnormal{v}} = \mathnormal{P}\end{math}{ }for{ }\begin{math}\mathnormal{b} < 2\mathnormal{R}\end{math}{ }and{ }\begin{math}\mathnormal{P}^{2\mathnormal{R}}\end{math}
otherwise.

Replace{ }shallow{ }coordinates{ }by{ }indeterminates{ }\begin{math}\mathnormal{u}_{\mathnormal{b},\mathnormal{i}}\end{math}{ }and{ }work
over{ }their{ }rational{ }function{ }field.{ }Use{ }the{ }shears{ }\begin{math}1+\mathnormal{A}\end{math}{ }supported
on{ }\begin{math}(\mathnormal{c},\mathnormal{c}+\mathnormal{R})\end{math}{ }and{ }\begin{math}(\mathnormal{c},\mathnormal{b})\end{math}{ }for{ }\begin{math}\mathnormal{c} < \mathnormal{R}\end{math},{ }\begin{math}\mathnormal{b}\geq2\mathnormal{R}\end{math},{ }with{ }entries{ }\begin{math}\mathnormal{y}_{cb}\end{math}.
As{ }\begin{math}\mathnormal{A}^{2} = 0\end{math},{ }the{ }inverse{ }substitution{ }translates{ }deep{ }coordinates
by{ }the{ }negatives{ }of
\begin{displaymath}
 \mathnormal{z}_{\mathnormal{b},\mathnormal{i}} = \sum_{\mathnormal{c} < \mathnormal{R}}\mathnormal{u}_{\mathnormal{c},\mathnormal{i}}\sigma_{\mathnormal{i}}(\mathnormal{y}_{cb})\quad(\mathnormal{i}\ {\mathrm{even}}),\qquad
 \mathnormal{z}_{\mathnormal{c},\mathnormal{i}} = -\sum_{\mathnormal{b} \geq \mathnormal{R}}\mathnormal{u}_{\mathnormal{b},\mathnormal{i}}\sigma_{\mathnormal{i}}(\mathnormal{y}_{cb})\quad(\mathnormal{i}\ {\mathrm{odd}}).
\end{displaymath}
Consequently{ }the{ }specialized{ }polynomial{ }has{ }multiplicity{ }at{ }least
\begin{math}\mathnormal{j}\end{math}{ }at{ }every{ }\begin{math}\mathnormal{z}(\mathnormal{y})\end{math}.{ }For{ }\begin{math}\mathnormal{b}\geq2\mathnormal{R}\end{math}{ }solve{ }for{ }the{ }\begin{math}\mathnormal{R}\end{math}{ }entries
\begin{math}\sigma_{\mathnormal{i}}(\mathnormal{y}_{cb})\end{math}{ }using{ }the{ }\begin{math}\mathnormal{R}\end{math}{ }equations{ }obtained{ }by{ }raising
\begin{math}\mathnormal{z}_{\mathnormal{b},\mathnormal{i}-\mathnormal{h}}\end{math}{ }to{ }\begin{math}\mathnormal{P}^{\mathnormal{h}}\end{math},{ }\begin{math}0 \leq \mathnormal{h} < 2\mathnormal{R}\end{math},{ }\begin{math}\mathnormal{i}-\mathnormal{h}\end{math}{ }even.
The{ }determinant{ }is{ }nonzero{ }because{ }its{ }monomials{ }recover{ }each
chosen{ }\begin{math}\mathnormal{h}\end{math}{ }from{ }its{ }exponent.{ }Substitution{ }then{ }recovers{ }the
paired{ }entries{ }from{ }the{ }other{ }equations.{ }Each{ }recovered{ }polynomial
has{ }weight{ }below{ }one.{ }Thus{ }the{ }points{ }are{ }distinct,{ }and{ }raising
\begin{math}\mathnormal{z}_{\mathnormal{v}}\end{math}{ }to{ }\begin{math}\kappa_{\mathnormal{v}}\end{math}{ }shifts{ }the{ }embedding,{ }giving{ }a{ }relation
\begin{math}\mathnormal{G}_{\mathnormal{v}} = \mathnormal{Z}_{\mathnormal{v}}^{\kappa_{\mathnormal{v}}}-\mathnormal{H}_{\mathnormal{v}}\end{math}{ }vanishing{ }there,{ }with{ }every{ }term{ }of{ }\begin{math}\mathnormal{H}_{\mathnormal{v}}\end{math}
of{ }weight{ }below{ }one.

There{ }are{ }\begin{math}\mathnormal{q}^{\mathnormal{R}(\mathnormal{k}-2\mathnormal{R}+1)} = \prod_{\mathnormal{v}}\kappa_{\mathnormal{v}}\end{math}{ }points.{ }The{ }Chinese
remainder{ }theorem{ }makes{ }the{ }joint{ }map{ }to{ }jets{ }of{ }orders{ }below{ }\begin{math}\mathnormal{j}\end{math}
surjective.{ }Reduction{ }by{ }\begin{math}\mathnormal{Z}_{\mathnormal{v}}^{\kappa_{\mathnormal{v}}} = \mathnormal{G}_{\mathnormal{v}}+\mathnormal{H}_{\mathnormal{v}}\end{math}{ }shows{ }that
\begin{math}\mathnormal{Z}^{\alpha} \mathnormal{G}^{\gamma}\end{math},{ }\begin{math}\alpha_{\mathnormal{v}} < \kappa_{\mathnormal{v}}\end{math},{ }\begin{math}|\gamma| < \mathnormal{j}\end{math},{ }span
these{ }jets.{ }Their{ }count{ }is{ }exactly{ }the{ }dimension,{ }so{ }they{ }form{ }a
basis.{ }Reduction{ }never{ }increases{ }\begin{math}|\gamma|+\sum_{\mathnormal{v}}\alpha_{\mathnormal{v}}/\kappa_{\mathnormal{v}}\end{math}.
A{ }polynomial{ }supported{ }in{ }weights{ }below{ }\begin{math}\mathnormal{j}\end{math}{ }with{ }all{ }those{ }jets
zero{ }must{ }therefore{ }vanish{ }identically.{ }Projection{ }to{ }weights{ }at
least{ }\begin{math}\mathnormal{j}\end{math}{ }is{ }injective{ }on{ }\begin{math}\mathcal{D}_{\mathnormal{j}}\end{math}.{ }Summing{ }dimensions{ }and
using{ }mean{ }exponent{ }\begin{math}\mathnormal{a}/\mathnormal{k}\end{math}{ }gives,{ }for{ }cycle{ }monomial{ }set{ }\begin{math}\mathnormal{J}\end{math},
\begin{displaymath}
 \sum_{\mathnormal{j}\geq1}\dim\mathcal{D}_{\mathnormal{j}}
 \leq |\mathnormal{J}|\frac{\mathnormal{a}\ell}{\mathnormal{k}}
 \left(\frac{\mathnormal{R}}{\mathnormal{P}}+\frac{\mathnormal{k}-2\mathnormal{R}}{2\mathnormal{P}^{2\mathnormal{R}}}\right) \leq \mathnormal{c}_{*} |\mathnormal{J}|.
\end{displaymath}
For{ }a{ }restriction{ }matrix{ }testing{ }every{ }translate{ }with{ }scaling
\begin{math}\mathnormal{w}^{\mathrm{depth}}\end{math},{ }\begin{math}\mathnormal{w}^{2} = \mathnormal{p}\end{math},{ }primitive{ }source{ }columns{ }of{ }Smith{ }valuation
\begin{math}> (\mathnormal{j}-1)/2\end{math}{ }reduce{ }independently{ }into{ }\begin{math}\mathcal{D}_{\mathnormal{j}}\end{math}{ }at{ }each
source.{ }Indeed{ }every{ }shallower{ }coefficient{ }must{ }vanish{ }on{ }reduction.
Summing{ }these{ }counts{ }with{ }step{ }\begin{math}1/2\end{math}{ }gives{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\det \mathnormal{d}_{\mathnormal{i}}) \leq \mathnormal{c}_{*} \mathnormal{C}/2\end{math}
once{ }both{ }edge{ }parametrizations{ }test{ }all{ }translates.{ }This{ }argument
requires{ }the{ }indicated{ }action{ }on{ }the{ }actual{ }column{ }lattice.

\paragraph{The remaining determinant cost.}
Set{ }\begin{math}\epsilon_{*} = \mathnormal{w}^{5\mathnormal{A}_{*}-1}\end{math}.{ }Diagonalize{ }\begin{math}(1-\mathnormal{Q}_{1}\mathnormal{R}_{1})\mathnormal{K}_{1}\end{math}{ }in
the{ }complement,{ }retaining{ }the{ }primitive{ }directions{ }with{ }divisor
valuation{ }at{ }most{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\epsilon_{*})\end{math}.{ }Multiplying{ }each{ }by{ }\begin{math}\epsilon_{*}\end{math}
puts{ }it{ }in{ }\begin{math}\mathcal{C}_{\mathrm{edge}}\end{math}.{ }Together{ }with{ }the{ }columns{ }of
\begin{math}\mathnormal{Q}_{1}\end{math}{ }their{ }reductions{ }are{ }independent,{ }so{ }at{ }most{ }\begin{math}\theta_{0} \mathnormal{C}\end{math}
directions{ }remain.{ }The{ }discarded{ }part{ }has{ }valuation{ }at{ }least
\begin{math}\mathnormal{v}_{\mathnormal{p}}(\epsilon_{*}) > 2\mathnormal{A}_{*}\end{math}.{ }Apply{ }\begin{math}\mathnormal{A}\end{math}{ }and{ }absorb{ }this{ }error{ }by{ }inversion
of{ }a{ }matrix{ }congruent{ }to{ }the{ }identity{ }modulo{ }the{ }maximal{ }ideal.
Thus{ }\begin{math}\mathnormal{p}^{2\mathnormal{A}_{*}}\mathnormal{M}_{\mathnormal{p}}\end{math}{ }lies{ }in{ }\begin{math}AQ_{1}\mathnormal{M}_{\mathnormal{p}}\end{math}{ }plus{ }the{ }span{ }of{ }at{ }most
\begin{math}\theta_{0} \mathnormal{C}\end{math}{ }vectors.{ }Projecting{ }to{ }the{ }Smith{ }coordinates{ }of{ }valuation
above{ }\begin{math}2\mathnormal{A}_{*}\end{math}{ }and{ }dividing{ }by{ }\begin{math}\mathnormal{p}^{2\mathnormal{A}_{*}}\end{math}{ }shows{ }that{ }the{ }extra{ }vectors
must{ }span{ }a{ }matrix{ }of{ }full{ }rank{ }on{ }that{ }block.{ }This{ }proves
\begin{math}\mathnormal{i}_{\mathnormal{s}}(AQ_{1}) \leq \mathnormal{C}(2\mathnormal{A}_{*}+\theta_{0}\mathnormal{s})\end{math}.

\paragraph{Charging for a tuple only once.}
Let{ }the{ }columns{ }of{ }\begin{math}\mathnormal{X}\end{math}{ }be{ }integral,{ }with{ }arbitrary{ }length{ }of{ }the{ }tuple,
and{ }let{ }\begin{math}\mathnormal{D}\end{math}{ }be{ }a{ }basis{ }matrix{ }for{ }\begin{math}UM_{\mathnormal{p}}+\mathnormal{p}^{\mathnormal{s}}\mathnormal{M}_{\mathnormal{p}}\end{math}.{ }Write{ }\begin{math}\mathnormal{i}_{\mathnormal{s}}(\mathnormal{U})\end{math}{ }for
\begin{math}\mathnormal{v}_{\mathnormal{p}}(\det \mathnormal{D})\end{math}.{ }Over{ }the{ }valuation{ }ring{ }put
\begin{math}\mathnormal{D}^{-1}\mathnormal{X} = \mathnormal{P}_{1}\operatorname{diag}(\mathnormal{d}_{1},\ldots,\mathnormal{d}_{\mathnormal{j}},0,\ldots)\mathnormal{P}_{2}\end{math}
in{ }rectangular{ }form{ }with{ }invertible{ }integral{ }row{ }and{ }column{ }changes.
At{ }each{ }step{ }an{ }entry{ }of{ }least{ }valuation{ }divides{ }all{ }the{ }remaining
entries,{ }so{ }clearing{ }its{ }row{ }and{ }column{ }works{ }even{ }for{ }a{ }nondiscrete
valuation.{ }Order{ }the{ }nonzero{ }pivots{ }by{ }valuation{ }and{ }let{ }\begin{math}\mathnormal{h}\end{math}{ }be
the{ }number{ }with{ }negative{ }valuation.{ }When{ }\begin{math}\mathnormal{h} > 0\end{math},{ }the{ }least{ }valuation
of{ }an{ }\begin{math}\mathnormal{h}\end{math}-minor{ }is{ }\begin{math}\sum_{\mathnormal{i} \leq \mathnormal{h}}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{d}_{\mathnormal{i}})\end{math},{ }since{ }integral{ }invertible
changes{ }preserve{ }the{ }ideal{ }of{ }these{ }minors{ }by{ }expansion{ }in{ }either
direction.{ }Every{ }such{ }minor{ }of{ }\begin{math}\mathnormal{D}^{-1}\mathnormal{X}\end{math}{ }has{ }valuation{ }at{ }least
\begin{math}-\mathnormal{v}_{\mathnormal{p}}(\det \mathnormal{D})\end{math}.{ }Indeed{ }the{ }minors{ }of{ }\begin{math}\mathnormal{D}^{-1}\end{math}{ }are{ }complementary
minors{ }of{ }\begin{math}\mathnormal{D}\end{math}{ }divided{ }by{ }\begin{math}\det \mathnormal{D}\end{math},{ }and{ }the{ }minors{ }of{ }\begin{math}\mathnormal{X}\end{math}{ }are{ }integral.
Thus{ }multiplying{ }the{ }first{ }\begin{math}\mathnormal{h}\end{math}{ }transformed{ }columns{ }by{ }\begin{math}\mathnormal{d}_{\mathnormal{i}}^{-1}\end{math}
costs{ }at{ }most{ }\begin{math}\mathnormal{i}_{\mathnormal{s}}(\mathnormal{U})\end{math}{ }in{ }determinant{ }valuation.{ }The{ }case{ }\begin{math}\mathnormal{h} = 0\end{math}
costs{ }zero.{ }This{ }gives{ }a{ }full{ }square{ }recombination{ }of{ }the{ }tuple,
including{ }any{ }dependent{ }columns.

For{ }a{ }product{ }\begin{math}UV\end{math},{ }first{ }recombine{ }into{ }\begin{math}UX'+\mathnormal{p}^{\mathnormal{s}}\mathnormal{X}''\end{math}{ }with{ }\begin{math}\mathnormal{X}',\mathnormal{X}''\end{math}
integral.{ }Recombine{ }\begin{math}\mathnormal{X}'\end{math}{ }into{ }\begin{math}VM_{\mathnormal{p}}+\mathnormal{p}^{\mathnormal{s}}\mathnormal{M}_{\mathnormal{p}}\end{math}{ }and{ }apply{ }this{ }same
integral{ }matrix{ }to{ }\begin{math}\mathnormal{X}''\end{math}.{ }Since{ }\begin{math}\mathnormal{U}\end{math}{ }preserves{ }\begin{math}\mathnormal{M}_{\mathnormal{p}}\end{math},{ }the{ }new{ }error
is{ }still{ }in{ }\begin{math}\mathnormal{p}^{\mathnormal{s}}\mathnormal{M}_{\mathnormal{p}}\end{math}.{ }The{ }two{ }determinant{ }costs{ }add.{ }Applying{ }this
to{ }a{ }basis{ }proves{ }subadditivity{ }of{ }\begin{math}\mathnormal{i}_{\mathnormal{s}}\end{math}.

Since{ }\begin{math}\mathnormal{P}^{2\mathnormal{c}_{\mathnormal{p}}} = \mathnormal{b}^{\mathnormal{o}(1)}\end{math},{ }\begin{math}\mathnormal{A}_{*} \leq \mathnormal{c}_{*}\end{math}{ }eventually.{ }Also
\begin{math}\mathnormal{p}^{\mathnormal{c}_{\mathnormal{p}}} \geq \max(\mathnormal{m},\mathnormal{p})\end{math}{ }and{ }\begin{math}mc_{\mathnormal{p}}^{2}/\kappa = \mathnormal{o}(1)\end{math},{ }so
\begin{math}3\mathnormal{c}_{*}\leq12\mathnormal{A}_{\lambda}/(mp)\end{math}{ }using{ }\begin{math}\mathnormal{A}_{\lambda} = \ell \mathnormal{a}/2\end{math}.
Summing{ }over{ }the{ }\begin{math}\mathnormal{m}\end{math}{ }copies{ }of{ }each{ }operator{ }at{ }\begin{math}\mathnormal{s} = \mathnormal{s}_{\mathnormal{p}}\end{math}{ }costs{ }at{ }most
\begin{math}\mathnormal{C}(12fa/\mathnormal{p}+\mathnormal{s}_{\mathnormal{p}}/\mathnormal{m}) \leq Ce_{\mathnormal{p}}\end{math}.{ }The{ }recombined{ }tuple{ }is{ }still{ }ramified
by{ }linearity{ }even{ }if{ }the{ }two{ }separate{ }summands{ }in{ }the{ }enlarged
lattice{ }were{ }tested{ }on{ }the{ }larger{ }column{ }space.

\arithmeticsubsection{The level prime and the common normalization}

At{ }\begin{math}\mathnormal{N}\end{math}{ }the{ }last-coordinate{ }diagonal{ }imposes{ }on{ }a{ }monomial{ }its
last-coordinate{ }exponent.{ }Its{ }mean{ }by{ }permutation{ }symmetry{ }is
\begin{math}\mathnormal{a}/\kappa\end{math},{ }so{ }a{ }return{ }to{ }the{ }smaller{ }lattice{ }costs{ }at{ }most
\begin{math}CTa/\kappa\end{math}.{ }The{ }finite{ }Fourier{ }operator{ }in{ }D.6{ }on{ }p.~\pageref{local:fourier} has{ }integral
coefficients{ }and{ }sends{ }\begin{math}\mathnormal{M}(\mathnormal{d}_{0})\end{math}{ }into{ }\begin{math}\mathnormal{M}(\mathnormal{d}_{0}\mathnormal{u}_{0})\end{math}{ }by{ }invariance
under{ }the{ }compact{ }representatives.{ }Pulling{ }back{ }each{ }recombination
through{ }the{ }previous{ }linear{ }maps{ }costs
\begin{math}(1+\mathnormal{m}/2)CTa/\kappa \leq Ce_{\mathnormal{N}}\end{math}.

For the scalar calculation [\bref{61}, Thm.~2.1], an invertible frequency
\begin{math}\mathnormal{B}_{1}\end{math}{ }in{ }the{ }determinant-character{ }sum{ }gives
\begin{math}\xi(\det \mathnormal{B}_{1})\mathnormal{q}^{\mathnormal{h}(\mathnormal{h}-1)/2}\mathnormal{g}(\xi^{-1},\mathnormal{e})^{\mathnormal{h}}\end{math}{ }in{ }rank{ }\begin{math}\mathnormal{h}\end{math}.
A{ }singular{ }frequency{ }has{ }a{ }stabilizer{ }of{ }arbitrary{ }determinant,
forcing{ }zero.{ }The{ }product{ }of{ }the{ }two{ }rank-one{ }Gauss{ }sums{ }is
\begin{math}\mathnormal{q}\xi(-1)\end{math}{ }by{ }additive{ }orthogonality.{ }The{ }matrix{ }sum{ }therefore{ }has
squared{ }magnitude{ }\begin{math}\mathnormal{q}^{\mathnormal{h}^{2}}\end{math}{ }and{ }is{ }a{ }unit{ }away{ }from{ }the{ }residue
characteristic.{ }Ordinary{ }additive{ }inversion{ }on{ }the{ }\begin{math}fn_{\mathnormal{j}} \mathnormal{n}_{\mathnormal{j}+1}\end{math}
entries{ }uses{ }denominator{ }\begin{math}\mathnormal{N}^{fn_{\mathnormal{j}} \mathnormal{n}_{\mathnormal{j}+1}}\end{math}.{ }Even{ }its{ }square{ }is
at{ }most{ }\begin{math}\mathnormal{N}^{fb}\end{math}.{ }The{ }paired{ }covariance{ }calculation{ }in{ }D.6{ }on
p.~\pageref{local:pairs} gives{ }\begin{math}\mathnormal{m}\end{math}{ }last-column{ }lifts{ }following
\begin{math}\mathcal{F}_{0}^{\mathnormal{m}/2}\end{math}.{ }Each{ }pair{ }costs{ }at{ }most{ }\begin{math}\mathnormal{N}^{2fb}\end{math}{ }in
scalar{ }norm.{ }Thus{ }the{ }scalar{ }cost{ }for{ }\begin{math}\mathnormal{m}/2\end{math}{ }pairs{ }is{ }at{ }most
\begin{math}\mathnormal{N}^{mfb} \leq \mathnormal{N}^{2mfb}\end{math}.{ }The{ }terminal{ }diagonal{ }cancels{ }in{ }the
branching{ }map.{ }Including{ }\begin{math}(\mathnormal{N}^{fb})^{\mathnormal{m}}\end{math}{ }for{ }the{ }boxes{ }gives
valuation{ }at{ }least{ }\begin{math}-3mfb\end{math}.

Finally{ }set{ }\begin{math}\beta_{\mathnormal{p}} = \lceil\gamma_{\mathnormal{p}}-\mathnormal{e}_{\mathnormal{p}}\rceil\end{math}{ }and
\begin{math}\mathnormal{q}_{*} = \prod_{\mathnormal{p}} \mathnormal{p}^{-\beta_{\mathnormal{p}}}\end{math},{ }\begin{math}\mathnormal{B}_{\mathnormal{s}} = \mathnormal{q}_{*}\mathnormal{A}_{\mathnormal{s}}\end{math}.{ }This{ }is{ }a{ }finite
product.{ }Since{ }\begin{math}\mathnormal{l}_{\mathnormal{p}}\geq1\end{math}{ }eventually,{ }\begin{math}\beta_{\mathnormal{p}} \leq \gamma_{\mathnormal{p}}-2\mathnormal{l}_{\mathnormal{p}}\end{math}
at{ }the{ }small{ }primes{ }and{ }\begin{math}\beta_{\mathnormal{N}} \leq -3mfb\end{math}.{ }At{ }infinity
\begin{math}2\log \mathnormal{q}_{*}+2\sum\gamma_{\mathnormal{p}}\log \mathnormal{p}\leq2\mathcal{B}\end{math}.
Combining{ }this{ }overhead{ }bound{ }with{ }the{ }Stirling{ }main-term{ }comparison{ }leaves{ }at{ }most{ }\begin{math}4\mathcal{B} \leq \mathnormal{L}\end{math}
beyond{ }\begin{math}\mathnormal{h}_{\mathrm{main}}-\mathnormal{m}\,\mathrm{rem}\end{math},{ }bounding{ }the{ }archimedean{ }column{ }covolume.
Group{ }the{ }assigned{ }rows{ }by{ }their{ }translates{ }in{ }\begin{math}\mathcal{S}\end{math}.
Taking{ }the{ }direct{ }sum{ }of{ }the{ }local{ }recombinations{ }separately{ }at
\begin{math}\mathnormal{j}\end{math}{ }and{ }\begin{math}\mathnormal{j}\circ\mathrm{conj}\end{math}{ }for{ }the{ }\emph{same} twist{ }gives{ }(D.9),
\[
 \NumberedFormula{-\log|\mathnormal{j}(\det \mathnormal{U}_{+})|_{\mathnormal{p}}-\log|(\mathnormal{j}\circ\mathrm{conj})(\det \mathnormal{U}_{-})|_{\mathnormal{p}}
 \leq \mathnormal{F}_{\mathnormal{p}} = 2|\mathcal{S}|Ce_{\mathnormal{p}}\log \mathnormal{p},\qquad
 \sum_{\mathnormal{p}} \mathnormal{F}_{\mathnormal{p}}\leq2|\mathcal{S}|\mathnormal{C}\mathcal{B}.}\tag{D.9}
\]

The{ }next{ }calculation{ }gives{ }the{ }residue{ }operators,{ }the{ }dimension
and{ }contraction{ }bounds,{ }the{ }relative{ }transport{ }and{ }the{ }terminal
cancellation{ }used{ }in{ }the{ }two{ }local{ }readings{ }of{ }this{ }estimate.
\arithmeticsection{Local operators on integral columns}

We{ }prove{ }the{ }three{ }marked-cycle{ }estimates{ }used{ }in{ }the{ }determinant
argument,{ }then{ }treat{ }Fourier{ }transport{ }at{ }the{ }level{ }prime{ }and
the{ }integral{ }comparisons{ }at{ }the{ }other{ }primes.{ }The{ }representations,
kernels{ }and{ }adelic{ }levels{ }are{ }those{ }constructed{ }in
Calculations~D.2-D.4.{ }Each{ }transformation{ }formula{ }is{ }stated{ }where
it{ }is{ }used.{ }All{ }vector-space{ }pairings{ }below{ }are{ }bilinear.

\arithmeticsubsection{The two ends of a marked edge}

Write{ }\begin{math}\mathcal{O} = \mathcal{O}_{\mathnormal{j}_{\mathnormal{p}}}\end{math},{ }let{ }\begin{math}\mathbf{k}\end{math}{ }be{ }its{ }residue
field,{ }choose{ }\begin{math}\mathnormal{w}^{2} = \mathnormal{p}\end{math},{ }and{ }abbreviate
\begin{displaymath}
 \begin{gathered}
 \mathnormal{k} = \kappa,\quad \mathnormal{r} = \mathnormal{c}_{\mathnormal{p}},\quad \ell = \mathnormal{L}_{\lambda},\quad \mathnormal{h} = \ell/2,\quad
 \mathnormal{P} = \mathnormal{p}^{\mathnormal{o}_{\mathnormal{p}}},\quad \mathnormal{q} = \mathnormal{P}^{\ell},\quad \mathnormal{F} = \mathnormal{o}_{\mathnormal{p}}\ell,\\
 \mathnormal{c}_{0} = \mathnormal{k}^{2} \mathnormal{F},\quad \mathnormal{A}_{*} = \ell \mathnormal{c}_{0},\quad \mathnormal{c} = 5\mathnormal{A}_{*},\quad \mathnormal{T}_{0} = 3kc.
 \end{gathered}
\end{displaymath}
In{ }particular{ }\begin{math}\mathnormal{c}\end{math}{ }here{ }is{ }a{ }precision,{ }distinct{ }from{ }\begin{math}\mathnormal{c}_{*}\end{math}{ }in{ }the
determinant{ }estimate.{ }Let{ }\begin{math}\mathnormal{W} = \mathcal{O}_{\mathnormal{E},\lambda}\end{math}{ }and
\begin{math}\mathnormal{K}_{\lambda} = \mathrm{GL}_{\mathnormal{k}}(\mathnormal{W})\end{math}.{ }The{ }Frobenius{ }in{ }the{ }split{ }pair
is{ }read{ }as{ }\begin{math}\Phi_{[-\mathnormal{p}]}\circ\mathrm{conj}\end{math}.{ }Its{ }order{ }is{ }\begin{math}\mathnormal{F}\end{math},{ }since
\begin{math}4 \mid\operatorname{ord}([-\mathnormal{p}])\end{math}{ }and{ }conjugation{ }commutes{ }with{ }this
action.{ }Its{ }\begin{math}\mathnormal{o}_{\mathnormal{p}}\end{math}-th{ }power{ }advances{ }one{ }letter.{ }The{ }oddness{ }of{ }\begin{math}\mathnormal{o}_{\mathnormal{p}}\end{math}
implies{ }that{ }the{ }readings{ }\begin{math}\iota_{\mathnormal{s}}\end{math}{ }at{ }\begin{math}\lambda\end{math}{ }use{ }conjugation{ }on
odd{ }letters{ }and{ }no{ }conjugation{ }on{ }even{ }ones.{ }Thus{ }\begin{math}\ell\end{math}{ }is{ }even,
\begin{math}\#(\mathnormal{W}/pW) = \mathnormal{q}\end{math},{ }and{ }\begin{math}\iota_{\mathnormal{s}+1}(\mathnormal{z}) \equiv \iota_{\mathnormal{s}}(\mathnormal{z})^{\mathnormal{P}} \bmod \mathnormal{p}\mathcal{O}\end{math}.
The{ }modulus{ }here{ }is{ }important.{ }The{ }congruence{ }holds{ }in{ }the{ }unramified
ring{ }before{ }applying{ }the{ }coefficient{ }embedding.

Use{ }\begin{math}\mathnormal{d} = \mathrm{diag}(pI_{\mathnormal{r}},\mathnormal{I}_{\mathnormal{k}-\mathnormal{r}})\end{math}{ }and
\begin{math}\mathcal{P} = \mathnormal{K}_{\lambda} \cap dK_{\lambda} \mathnormal{d}^{-1}\end{math},{ }the{ }subgroup{ }with
upper{ }right{ }block{ }zero{ }modulo{ }\begin{math}\mathnormal{p}\end{math}.{ }Choose{ }representatives{ }\begin{math}\rho_{\mathnormal{x}}\end{math}
of{ }the{ }class{ }set{ }\begin{math}\mathcal{X}\end{math}{ }integral{ }above{ }\begin{math}\mathnormal{p}\end{math},{ }and{ }right{ }multiply
by{ }the{ }supported{ }compact{ }to{ }make{ }both{ }components{ }of{ }this{ }pair{ }the
identity.{ }With{ }trivial{ }class{ }stabilizers{ }the{ }module{ }\begin{math}\mathnormal{M}_{\mathnormal{p}}\end{math}{ }is{ }freely
specified{ }by{ }the{ }integral{ }values{ }there.{ }Right{ }cosets{ }in
\begin{math}\mathnormal{K}_{\lambda} dK_{\lambda}\end{math}{ }have{ }representatives{ }\begin{math}bd\end{math},{ }with{ }\begin{math}\mathnormal{b}\end{math}{ }running
through{ }\begin{math}\mathnormal{K}_{\lambda}/\mathcal{P}\end{math}.{ }Replace{ }the{ }marked{ }component{ }by
\begin{math}bd\end{math}{ }and{ }its{ }partner{ }by{ }the{ }inverse{ }transpose.{ }Write{ }the{ }result
as{ }\begin{math}\gamma_{\mathnormal{e}}\rho_{\mathnormal{o}(\mathnormal{e})}\mathnormal{u}_{\mathnormal{e}}\end{math},{ }with{ }rational{ }unitary{ }\begin{math}\gamma_{\mathnormal{e}}\end{math}
and{ }level{ }element{ }\begin{math}\mathnormal{u}_{\mathnormal{e}}\end{math}.{ }Then
\begin{math}\gamma_{\mathnormal{e}}^{-1} = \mathnormal{h}_{\mathnormal{e}}\mathnormal{d}^{-1}\mathnormal{b}^{-1}\end{math}{ }at{ }\begin{math}\lambda\end{math}{ }for{ }\begin{math}\mathnormal{h}_{\mathnormal{e}} \in \mathnormal{K}_{\lambda}\end{math}.

The{ }parametrization{ }\begin{math}\mathnormal{e} \mapsto (\mathnormal{o}(\mathnormal{e}),\mathnormal{h}_{\mathnormal{e}}^{-\mathnormal{t}}\mathcal{P})\end{math}{ }has{ }no
repetitions.{ }Indeed{ }if{ }the{ }two{ }labels{ }coincide,{ }transposing{ }the
coset{ }condition{ }gives{ }\begin{math}\mathnormal{d} \mathnormal{h}_{\mathnormal{e}}^{-1}\mathnormal{h}_{\mathnormal{e}'}\mathnormal{d}^{-1} \in \mathnormal{K}_{\lambda}\end{math}
(use{ }inverses{ }if{ }necessary).{ }Thus{ }\begin{math}\gamma_{\mathnormal{e}}\gamma_{\mathnormal{e}'}^{-1}\end{math}{ }is
integral{ }invertible{ }at{ }the{ }pair.{ }Elsewhere{ }the{ }common{ }class{ }\begin{math}\mathnormal{o}(\mathnormal{e})\end{math}
identifies{ }the{ }two{ }initial{ }representatives{ }up{ }to{ }this{ }rational
change{ }and{ }right{ }level.{ }Since{ }the{ }whole{ }supported{ }compact{ }lies{ }in
the{ }level,{ }the{ }same{ }is{ }true{ }globally.{ }Hence{ }\begin{math}\mathnormal{x} = \mathnormal{x}'\end{math},{ }freeness{ }makes
\begin{math}\gamma_{\mathnormal{e}} = \gamma_{\mathnormal{e}'}\end{math},{ }and{ }\begin{math}\mathnormal{b}^{-1}\mathnormal{b}'\in \mathcal{P}\end{math}.{ }Counting{ }now
proves{ }bijectivity.

For{ }\begin{math}\mathnormal{g} \in \mathnormal{K}_{\lambda}\end{math}{ }let{ }\begin{math}\rho(\mathnormal{g})\end{math}{ }be{ }the{ }product{ }of{ }the{ }degree-\begin{math}\mathnormal{a}\end{math}
monomial{ }substitutions{ }by{ }the{ }columns{ }of{ }\begin{math}\iota_{\mathnormal{s}}(\mathnormal{g})\end{math}{ }for{ }even{ }\begin{math}\mathnormal{s}\end{math}
and{ }\begin{math}\iota_{\mathnormal{s}}(\mathnormal{g})^{-\mathnormal{t}}\end{math}{ }for{ }odd{ }\begin{math}\mathnormal{s}\end{math}.{ }Its{ }index{ }set{ }is{ }\begin{math}\mathnormal{J}\end{math}.
Write{ }\begin{math}\mathnormal{H}\end{math}{ }for{ }the{ }off-cycle{ }tableaux.{ }In{ }each{ }height-one{ }diagram
the{ }evaluation{ }column{ }consists{ }of{ }the{ }monomials{ }themselves.{ }If
a{ }vector{ }of{ }variables{ }is{ }changed{ }to{ }\begin{math}Lz\end{math},{ }the{ }column{ }of{ }their
monomials{ }changes{ }by{ }the{ }transpose{ }of{ }the{ }substitution{ }matrix
using{ }\begin{math}\mathnormal{L}^{\mathnormal{t}}\end{math}.{ }Thus{ }there{ }is{ }no{ }divided-power{ }change{ }of{ }basis{ }here.
At{ }even{ }letters{ }the{ }transposed{ }conjugate{ }action{ }of{ }\begin{math}\gamma_{\mathnormal{e}}\end{math}
reads{ }\begin{math}\gamma_{\mathnormal{e}}^{-1}\end{math}{ }and{ }the{ }scalar{ }\begin{math}\mathnormal{p}\end{math}{ }per{ }box{ }turns{ }\begin{math}\mathnormal{d}^{-1}\end{math}
into{ }\begin{math}pd^{-1}\end{math}.{ }At{ }odd{ }letters{ }the{ }redirected{ }transpose{ }reads
\begin{math}\gamma_{\mathnormal{e}}^{\mathnormal{t}}\end{math},{ }with{ }diagonal{ }\begin{math}\mathnormal{d}\end{math}.{ }Since{ }exactly{ }\begin{math}\ell/2\end{math}{ }letters
are{ }even,{ }the{ }total{ }scalar{ }is{ }\begin{math}\mathnormal{p}^{\mathnormal{A}_{\lambda}}\end{math}.{ }Put
\begin{math}\Delta_{\beta\beta} = \mathnormal{w}^{\mathrm{dep}(\beta)}\end{math}{ }for{ }the{ }deep{ }degree
used{ }in{ }the{ }jet{ }calculation.{ }The{ }edge{ }contribution{ }from{ }\begin{math}\mathnormal{o}(\mathnormal{e})\end{math}{ }to
\begin{math}\mathnormal{x}\end{math}{ }in{ }\begin{math}\mathnormal{Y}_{\lambda}\end{math}{ }is{ }consequently
\begin{displaymath}
  \big(\rho(\mathnormal{h}_{\mathnormal{e}})\Delta^{2}\rho(\mathnormal{b}^{-1})\big)^{\mathnormal{t}} \otimes \mathnormal{U}_{\mathnormal{e}},
  \qquad \mathnormal{U}_{\mathnormal{e}} \in \mathrm{GL}_{|\mathnormal{H}|}(\mathcal{O}).
\end{displaymath}
Indeed{ }the{ }other{ }nontrivial{ }factors{ }read{ }integral{ }invertible
components{ }outside{ }this{ }pair.{ }This{ }proves{ }integrality{ }of{ }\begin{math}\mathnormal{Y}_{\lambda}\end{math}.

On{ }each{ }\begin{math}\mathnormal{J}\end{math}{ }take
\begin{displaymath}
 \mathnormal{B}_{\beta\beta} = \mathnormal{p}^{\mathnormal{A}_{*}}\Big/\prod_{\mathnormal{s}}\binom{\mathnormal{a}}{\beta_{\mathnormal{s}}},
 \qquad \mathnormal{B}'_{\beta\beta} = \prod_{\mathnormal{s}}\binom{\mathnormal{a}}{\beta_{\mathnormal{s}}}.
\end{displaymath}
For{ }\begin{math}\mathnormal{a} < \mathnormal{q}\end{math}{ }the{ }carry{ }at{ }each{ }power{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }in{ }one{ }multinomial{ }is{ }at
most{ }\begin{math}\mathnormal{k}-1\end{math},{ }and{ }at{ }powers{ }\begin{math}\geq \mathnormal{p}^{\mathnormal{F}}\end{math}{ }it{ }vanishes.{ }Hence{ }both
diagonals{ }are{ }integral.{ }In{ }the{ }tensor{ }power{ }with{ }orthonormal{ }word
basis,{ }average{ }the{ }words{ }having{ }multiplicities{ }\begin{math}\beta_{\mathnormal{s}}\end{math}.{ }Their
average{ }has{ }square{ }norm{ }\begin{math}1/\binom{\mathnormal{a}}{\beta_{\mathnormal{s}}}\end{math},{ }and{ }maps{ }to{ }the
monomial{ }in{ }the{ }symmetric{ }quotient.{ }Computing{ }over{ }the{ }fraction
field{ }and{ }then{ }clearing{ }the{ }denominators{ }proves
\begin{math}\mathnormal{B}\rho(\mathnormal{g}^{\mathnormal{t}}) = \rho(\mathnormal{g})^{\mathnormal{t}}\mathnormal{B}\end{math}{ }integrally,{ }also{ }on{ }inverse{ }transpose{ }factors.

Define{ }\begin{math}\mathnormal{J}_{1}\end{math}{ }to{ }read{ }\begin{math}\mathnormal{o}(\mathnormal{e})\end{math}{ }by{ }\begin{math}\Delta\rho(\mathnormal{h}_{\mathnormal{e}}^{\mathnormal{t}})\end{math}{ }and{ }\begin{math}\mathnormal{J}_{2}\end{math}{ }to
read{ }\begin{math}\mathnormal{x}\end{math}{ }by{ }\begin{math}\Delta\rho(\mathnormal{b}^{-1})\end{math},{ }both{ }keeping{ }\begin{math}\mathnormal{H}\end{math}.{ }If{ }\begin{math}\mathnormal{D}_{\mathnormal{U}}\end{math}
acts{ }by{ }\begin{math}\mathnormal{U}_{\mathnormal{e}}\end{math}{ }in{ }each{ }edge,{ }we{ }obtain{ }the{ }exact{ }matrix{ }identity
\begin{displaymath}
  \mathnormal{J}_{2}^{\mathnormal{t}}\mathnormal{D}_{\mathnormal{U}} BJ_{1} = \mathnormal{Y}_{\lambda} \mathnormal{B} .
\end{displaymath}
Indeed{ }the{ }\begin{math}\mathnormal{J}\end{math}{ }factor{ }on{ }the{ }left{ }is
\begin{math}\rho(\mathnormal{b}^{-1})^{\mathnormal{t}}\Delta^{2} \mathnormal{B}\rho(\mathnormal{h}_{\mathnormal{e}}^{\mathnormal{t}})\end{math}.
For{ }\begin{math}\mathnormal{u} \in \mathcal{P}\end{math}{ }both{ }\begin{math}\Delta\rho(\mathnormal{u})\Delta^{-1}\end{math}{ }and{ }its
inverse{ }are{ }integral.{ }On{ }a{ }deep{ }input,{ }a{ }shallow{ }output{ }has{ }a
factor{ }\begin{math}\mathnormal{p}\end{math}{ }in{ }the{ }linear{ }substitution,{ }also{ }for{ }the{ }opposite
block{ }of{ }\begin{math}\mathnormal{u}^{-\mathnormal{t}}\end{math}{ }at{ }an{ }odd{ }letter.{ }This{ }pays{ }for{ }the{ }lost{ }\begin{math}\mathnormal{w}\end{math}.
The{ }two{ }bijections{ }prove{ }that{ }both{ }restrictions{ }test{ }all{ }translates
at{ }each{ }vertex,{ }since{ }the{ }inverses{ }of{ }the{ }coset{ }representatives
cover{ }the{ }left{ }cosets{ }of{ }\begin{math}\mathcal{P}\end{math}.

In{ }particular,{ }taking{ }the{ }intersection{ }of{ }the{ }fraction-field{ }image
of{ }\begin{math}\mathnormal{J}_{\mathnormal{i}}\end{math}{ }with{ }the{ }integral{ }edge{ }lattice{ }gives{ }only{ }values{ }in
\begin{displaymath}
 \mathnormal{M}_{*} = \{\mathnormal{v} \in \mathcal{O}^{\mathnormal{J}}:\ \Delta\rho(\mathnormal{g})\Delta^{-1}\mathnormal{v}
                      \in \mathcal{O}^{\mathnormal{J}}\ \ (\mathnormal{g} \in \mathnormal{K}_{\lambda})\}.
\end{displaymath}
Indeed{ }if{ }\begin{math}\mathnormal{v} = \Delta\rho(\mathnormal{g}_{0})\mathnormal{y}\end{math}{ }is{ }one{ }value,{ }the{ }tests{ }on{ }the{ }same
vertex{ }give{ }integrality{ }for{ }every{ }\begin{math}\Delta\rho(gg_{0})\mathnormal{y}\end{math}.{ }Both
restrictions{ }have{ }full{ }column{ }rank.{ }Write{ }\begin{math}\mathnormal{J}_{\mathnormal{i}} = \mathnormal{Q}_{\mathnormal{i}} \mathnormal{d}_{\mathnormal{i}}\end{math}{ }with{ }\begin{math}\mathnormal{Q}_{\mathnormal{i}}\end{math}
a{ }basis{ }of{ }this{ }intersection,{ }and{ }\begin{math}\mathnormal{R}_{\mathnormal{i}}\mathnormal{Q}_{\mathnormal{i}} = 1\end{math}.{ }For{ }a{ }primitive
Smith{ }source{ }column{ }with{ }divisor{ }of{ }valuation{ }\begin{math}> (\mathnormal{j}-1)/2\end{math},{ }all
translates{ }in{ }depths{ }\begin{math}< \mathnormal{j}\end{math}{ }vanish{ }modulo{ }the{ }maximal{ }ideal.
Its{ }reduction{ }therefore{ }belongs{ }to{ }\begin{math}\mathcal{D}_{\mathnormal{j}}\end{math}{ }at{ }each{ }vertex
and{ }off-cycle{ }index.{ }The{ }source{ }basis{ }reduces{ }independently.
The{ }already{ }proved{ }jet{ }bound{ }\begin{math}\sum_{\mathnormal{j}\geq1}\dim\mathcal{D}_{\mathnormal{j}} \leq
\mathnormal{c}_{*}|\mathnormal{J}|\end{math}{ }gives{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\det \mathnormal{d}_{\mathnormal{i}}) \leq \mathnormal{c}_{*} \mathnormal{C}/2\end{math}{ }for
\begin{math}\mathnormal{C} = |\mathcal{X}||\mathnormal{H}||\mathnormal{J}|\end{math}.{ }The{ }use{ }of{ }this{ }sum{ }is{ }valid{ }even{ }for
fractional{ }valuations,{ }since{ }\begin{math}2\mathnormal{t} \leq \#\{\mathnormal{j}\geq1:\mathnormal{j}-1 < 2\mathnormal{t}\}\end{math}{ }for{ }\begin{math}\mathnormal{t}\geq0\end{math}.

\arithmeticsubsection{A divisibility test on one adjacent pair}

The{ }following{ }three{ }scale{ }inequalities{ }will{ }be{ }used{ }throughout.
\begin{displaymath}
 \ell ka(\mathnormal{h}+2)+\mathnormal{a}+\mathnormal{k} < \mathnormal{P}^{\mathnormal{h}},\qquad 2(\mathnormal{k}+1) \leq \mathnormal{T}_{0},\qquad
 8\ell kT_{0}\mathnormal{P}^{2\mathnormal{r}} \leq \theta_{0}\mathnormal{a} .
\end{displaymath}
Indeed{ }\begin{math}\mathnormal{q}\geq13^{\mathnormal{m}}\end{math}{ }eventually{ }exceeds{ }\begin{math}\mathnormal{a}^{4}\end{math},{ }and{ }the{ }polynomial
factors{ }in{ }\begin{math}\mathnormal{x}\end{math}{ }are{ }absorbed{ }by{ }\begin{math}\mathnormal{a} \geq xb\end{math}{ }(here{ }\begin{math}\mathnormal{b}\end{math}{ }is{ }the{ }global
scale).{ }Also{ }\begin{math}\log \mathnormal{P}^{2\mathnormal{r}} = \mathnormal{O}((\log \mathnormal{x})^{2}\log \mathnormal{x}_{1}) = \mathnormal{o}(\log \mathnormal{b})\end{math}.

Number{ }the{ }rows{ }from{ }zero.{ }Write{ }\begin{math}\epsilon_{\mathnormal{s}} = (-1)^{\mathnormal{s}}\end{math}{ }and
\begin{math}\mathnormal{P}_{\mathnormal{s}} = \mathnormal{P}^{[\mathnormal{s}-\mathnormal{i}]_{\ell}}\end{math}{ }with{ }residues{ }starting{ }at{ }zero.{ }On{ }adjacent
rows{ }\begin{math}\mathnormal{b},\mathnormal{b}+1\end{math}{ }call{ }the{ }variables{ }\begin{math}\mathnormal{X}_{\mathnormal{s}},\mathnormal{Y}_{\mathnormal{s}}\end{math}{ }in{ }increasing{ }order{ }at
even{ }\begin{math}\mathnormal{s}\end{math}{ }and{ }decreasing{ }order{ }at{ }odd{ }\begin{math}\mathnormal{s}\end{math}.{ }Define
\begin{displaymath}
 \mathnormal{d}_{\mathnormal{i},\mathnormal{b}}(\alpha) = \alpha_{\mathnormal{Y}_{\mathnormal{i}}}+
    \frac{\sum_{\mathnormal{s}}\mathnormal{P}_{\mathnormal{s}}(\alpha_{\mathnormal{Y}_{\mathnormal{s}}}-\alpha_{\mathnormal{X}_{\mathnormal{s}}})}{\mathnormal{q}-1},
 \qquad \mathnormal{d}_{\mathnormal{i}} = \mathnormal{d}_{\mathnormal{i},\mathnormal{r}-1}.
\end{displaymath}
In{ }a{ }polynomial{ }with{ }real{ }variable{ }weights{ }\begin{math}\mathnormal{H}\end{math},{ }the{ }level{ }of{ }a{ }term
is{ }\begin{math}\lfloor2\mathnormal{v}_{\mathnormal{p}}(\text{coefficient})\rfloor+\mathnormal{H} \cdot \alpha\end{math}.
Over{ }\begin{math}\mathbf{k}\end{math}{ }count{ }only{ }the{ }variable{ }weights{ }of{ }nonzero
terms.{ }Levels{ }are{ }lower{ }bounds{ }under{ }addition{ }and{ }add{ }as{ }lower
bounds{ }under{ }multiplication.{ }Thus{ }a{ }substitution{ }preserving{ }the
lower{ }bound{ }for{ }each{ }variable{ }preserves{ }it{ }for{ }every{ }polynomial.

Suppose{ }\begin{math}1/2 \leq \delta_{\mathnormal{s}} = \mathnormal{H}(\mathnormal{Y}_{\mathnormal{s}})-\mathnormal{H}(\mathnormal{X}_{\mathnormal{s}})\leq1\end{math}.{ }If{ }a{ }term{ }of{ }exponent
\begin{math}\alpha\end{math}{ }in{ }\begin{math}\mathnormal{f}\end{math}{ }has{ }least{ }level{ }among{ }all{ }translates{ }by{ }the
root{ }\begin{math}\mathrm{SL}_{2}(\mathnormal{W})\end{math},{ }we{ }claim{ }\begin{math}\mathnormal{d}_{\mathnormal{i},\mathnormal{b}}(\alpha)\leq0\end{math}.
Denote{ }the{ }coefficient{ }order{ }by{ }\begin{math}\mathnormal{e}\end{math},{ }put{ }\begin{math}\mathnormal{z} = \delta_{\mathnormal{i}}/\mathnormal{q}\end{math},{ }and{ }let
\begin{math}\eta_{\mathnormal{s}} = -1\end{math}{ }for{ }\begin{math}\mathnormal{s} \equiv \mathnormal{i} \bmod 2\end{math}{ }and{ }\begin{math}+1\end{math}{ }otherwise.{ }Use{ }the
substitution{ }\begin{math}\mathnormal{L}\end{math}{ }given{ }by
\begin{displaymath}
 \begin{array}{c|cc}
 &X_{s}&Y_{s}\\ \hline
 s = i&t^{q}X_{i}&X_{i}\\
 s \ne i&t^{qP_{s}}X_{s}-\eta_{s} t^{P_{s}}Y_{s}&Y_{s}-\eta_{s} X_{s} .
 \end{array}
\end{displaymath}
Take{ }the{ }coefficient{ }in{ }\begin{math}Lf\end{math}{ }with{ }\begin{math}\mathnormal{X}_{\mathnormal{i}},\mathnormal{Y}_{\mathnormal{i}}\end{math}{ }merged{ }at{ }\begin{math}\alpha\end{math}
and{ }all{ }other{ }exponents{ }fixed.{ }Call{ }it{ }\begin{math}\Phi(\mathnormal{t})\end{math}{ }modulo{ }\begin{math}\mathnormal{w}^{\mathnormal{e}+1}\end{math},
or{ }over{ }\begin{math}\mathbf{k}\end{math}{ }in{ }the{ }residue{ }case.{ }Set
\begin{displaymath}
 \mathnormal{A}_{\infty} = \mathnormal{q}\sum_{\mathnormal{s}}\mathnormal{P}_{\mathnormal{s}}\alpha_{\mathnormal{X}_{\mathnormal{s}}},\qquad
 \mathnormal{A}_{0} = \mathnormal{q}\alpha_{\mathnormal{Y}_{\mathnormal{i}}}+\sum_{\mathnormal{s} \neq \mathnormal{i}}\mathnormal{P}_{\mathnormal{s}}\alpha_{\mathnormal{Y}_{\mathnormal{s}}}.
\end{displaymath}
Give{ }\begin{math}\mathnormal{t}\end{math}{ }weight{ }\begin{math}-\mathnormal{z}\end{math}{ }and{ }raise{ }each{ }\begin{math}\mathnormal{X}_{\mathnormal{s}}\end{math}{ }weight{ }by{ }\begin{math}qP_{\mathnormal{s}} \mathnormal{z}\end{math}.
Then{ }the{ }two{ }cross{ }terms{ }have{ }strictly{ }positive{ }excesses
\begin{math}\delta_{\mathnormal{s}}-\mathnormal{P}_{\mathnormal{s}} \mathnormal{z}\geq1/2-1/\mathnormal{P}\end{math}{ }and{ }\begin{math}qP_{\mathnormal{s}}\mathnormal{z}-\delta_{\mathnormal{s}} \geq \mathnormal{P}/2-1\end{math}.
At{ }degree{ }\begin{math}\mathnormal{j}\end{math}{ }the{ }merged{ }term{ }weighs
\begin{math}\mathnormal{H} \cdot \alpha+\mathnormal{z}(\mathnormal{A}_{\infty}-\mathnormal{j})\end{math}.{ }Thus{ }higher{ }degrees{ }vanish{ }in{ }the
quotient{ }and{ }the{ }coefficient{ }at{ }\begin{math}\mathnormal{A}_{\infty}\end{math}{ }comes{ }only{ }from{ }the
weight-preserving{ }choices.{ }The{ }unmerged{ }exponents{ }and{ }this{ }degree
recover{ }\begin{math}\alpha_{\mathnormal{X}_{\mathnormal{i}}}\end{math},{ }hence{ }also{ }\begin{math}\alpha_{\mathnormal{Y}_{\mathnormal{i}}}\end{math}.{ }It{ }follows{ }that
\begin{math}\deg\Phi = \mathnormal{A}_{\infty}\end{math},{ }with{ }nonzero{ }leading{ }coefficient.

For{ }\begin{math}\mathnormal{x} \in \mathnormal{W}\end{math}{ }put{ }\begin{math}\mathnormal{u}_{\mathnormal{s}} = \iota_{\mathnormal{s}}(\mathnormal{x})\end{math},{ }\begin{math}\mathnormal{u} = \mathnormal{u}_{\mathnormal{i}}\end{math}.{ }Now{ }give{ }\begin{math}\mathnormal{t}\end{math}{ }weight
\begin{math}\mathnormal{z}\end{math}{ }and{ }decrease{ }\begin{math}\mathnormal{H}(\mathnormal{Y}_{\mathnormal{i}})\end{math}{ }by{ }\begin{math}qz\end{math}{ }and{ }the{ }other{ }\begin{math}\mathnormal{H}(\mathnormal{Y}_{\mathnormal{s}})\end{math}{ }by{ }\begin{math}\mathnormal{P}_{\mathnormal{s}} \mathnormal{z}\end{math}.
Act{ }first{ }by{ }the{ }root{ }matrix
\begin{math}\left(\begin{smallmatrix}0&1\\-1&-\epsilon_{\mathnormal{i}} \mathnormal{x}\end{smallmatrix}\right)\end{math},
then{ }apply{ }\begin{math}\mathnormal{L}\end{math}{ }at{ }\begin{math}\mathnormal{t}+\mathnormal{u}\end{math}.{ }Reading{ }its{ }columns{ }and{ }those{ }of{ }its{ }inverse
transpose,{ }the{ }first{ }substitution{ }sends{ }\begin{math}\mathnormal{X}_{\mathnormal{s}},\mathnormal{Y}_{\mathnormal{s}}\end{math}{ }to
\begin{math}\mathnormal{Y}_{\mathnormal{s}},\mathnormal{X}_{\mathnormal{s}}+\eta_{\mathnormal{s}} \mathnormal{u}_{\mathnormal{s}}\mathnormal{Y}_{\mathnormal{s}}\end{math}{ }up{ }to{ }individual{ }signs.{ }Hence{ }the{ }composite
sends{ }\begin{math}\mathnormal{X}_{\mathnormal{s}}\end{math}{ }to{ }signed{ }\begin{math}\mathnormal{L}(\mathnormal{Y}_{\mathnormal{s}})\end{math}{ }and{ }\begin{math}\mathnormal{Y}_{\mathnormal{s}}\end{math}{ }to{ }signed{ }\begin{math}\mathnormal{L}(\mathnormal{X}_{\mathnormal{s}})\end{math}
plus,{ }up{ }to{ }signs,{ }the{ }errors
\begin{displaymath}
 ((\mathnormal{t}+\mathnormal{u})^{qP_{\mathnormal{s}}}-\mathnormal{t}^{qP_{\mathnormal{s}}}-\mathnormal{u}_{\mathnormal{s}})\mathnormal{X}_{\mathnormal{s}},\qquad
 ((\mathnormal{t}+\mathnormal{u})^{\mathnormal{P}_{\mathnormal{s}}}-\mathnormal{t}^{\mathnormal{P}_{\mathnormal{s}}}-\mathnormal{u}_{\mathnormal{s}})\mathnormal{Y}_{\mathnormal{s}} .
\end{displaymath}
Only{ }the{ }first{ }occurs{ }at{ }\begin{math}\mathnormal{i}\end{math}.{ }Both{ }parentheses{ }vanish{ }modulo{ }\begin{math}\mathnormal{p}\end{math}
by{ }Frobenius.{ }The{ }resulting{ }order{ }gain{ }is{ }at{ }least{ }two,{ }enough
since{ }\begin{math}\delta_{\mathnormal{s}}\leq1\end{math}{ }and{ }\begin{math}\mathnormal{P}_{\mathnormal{s}} \mathnormal{z}\leq1\end{math}.{ }The{ }main{ }terms{ }meet{ }the
required{ }weights{ }by{ }the{ }same{ }two{ }excess{ }inequalities,{ }with{ }equality
at{ }\begin{math}\mathnormal{i}\end{math}.{ }Applying{ }the{ }composite{ }to{ }the{ }inverse{ }root{ }translate{ }of{ }\begin{math}\mathnormal{f}\end{math}
bounds{ }the{ }level{ }of{ }\begin{math}(Lf)(\mathnormal{t}+\mathnormal{u})\end{math}{ }below{ }by{ }\begin{math}\mathnormal{e}+\mathnormal{H} \cdot \alpha\end{math}.
The{ }merged{ }term{ }at{ }degree{ }\begin{math}\mathnormal{j}\end{math}{ }now{ }weighs
\begin{math}\mathnormal{H} \cdot \alpha+\mathnormal{z}(\mathnormal{j}-\mathnormal{A}_{0})\end{math}.{ }Thus{ }\begin{math}(\mathnormal{t}-\mathnormal{u})^{\mathnormal{A}_{0}}\end{math}{ }divides{ }\begin{math}\Phi(\mathnormal{t})\end{math}.
The{ }\begin{math}\mathnormal{q}\end{math}{ }distinct{ }residue{ }choices{ }of{ }\begin{math}\mathnormal{x}\end{math}{ }give{ }pairwise{ }unit
differences,{ }so{ }the{ }product{ }divides{ }\begin{math}\Phi\end{math}.{ }As{ }the{ }product{ }is
monic{ }this{ }gives{ }\begin{math}\mathnormal{q} \mathnormal{A}_{0} \leq \mathnormal{A}_{\infty}\end{math}{ }even{ }over{ }the{ }quotient{ }with
nilpotents.{ }This{ }is{ }precisely{ }the{ }claim.

Let{ }\begin{math}\mathnormal{G}\end{math}{ }be{ }the{ }block{ }diagonal{ }subgroup{ }of{ }\begin{math}\mathnormal{K}_{\lambda}\end{math}{ }with{ }sizes
\begin{math}\mathnormal{r},\mathnormal{k}-\mathnormal{r}\end{math}.{ }Take{ }the{ }root{ }between{ }the{ }blocks{ }and{ }replace{ }the{ }depth
weights{ }by{ }\begin{math}\mathrm{dep}-\mathnormal{d}_{\mathnormal{i}}/3\end{math}.{ }The{ }increase{ }of{ }\begin{math}\mathnormal{d}_{\mathnormal{i}}\end{math}{ }from{ }\begin{math}\mathnormal{X}_{\mathnormal{s}}\end{math}
to{ }\begin{math}\mathnormal{Y}_{\mathnormal{s}}\end{math}{ }is{ }\begin{math}2\mathnormal{P}_{\mathnormal{s}}/(\mathnormal{q}-1)+\mathbf{1}_{\mathnormal{s} = \mathnormal{i}}\end{math}{ }in{ }\begin{math}[0,3/2]\end{math}.
If{ }every{ }root{ }translate{ }has{ }original{ }level{ }at{ }least{ }\begin{math}\mathnormal{u}\end{math},{ }all{ }have
new{ }level{ }at{ }least{ }\begin{math}\mathnormal{u}\end{math}.{ }Otherwise{ }a{ }minimum{ }below{ }\begin{math}\mathnormal{u}\end{math}{ }exists{ }by
finite{ }supports{ }and{ }discrete{ }coefficient{ }orders.{ }At{ }the{ }minimum{ }the
claim{ }forces{ }\begin{math}\mathnormal{d}_{\mathnormal{i}}\leq0\end{math},{ }making{ }the{ }original{ }level{ }no{ }larger,{ }a
contradiction.{ }For{ }\begin{math}\mathnormal{v}'\in \mathnormal{M}_{*}\end{math}{ }apply{ }this{ }to
\begin{math}\mathnormal{w}^{\mathnormal{u}}\Delta^{-1}\mathnormal{v}'\end{math}{ }made{ }integral{ }with{ }\begin{math}\mathnormal{u}\end{math}{ }sufficiently{ }large,{ }and
to{ }all{ }its{ }translates.{ }Since{ }\begin{math}\mathnormal{G}\end{math}{ }commutes{ }with{ }the{ }depth{ }scaling,
\begin{displaymath}
 \mathnormal{d}_{\mathnormal{i}}(\beta)\geq3\mathnormal{c}\quad \Longrightarrow \quad
 (\rho(\mathnormal{g})\mathnormal{v}')_{\beta} \in \mathnormal{w}^{\mathnormal{c}}\mathcal{O}\quad(\mathnormal{g} \in \mathnormal{G}).
\end{displaymath}
In{ }particular{ }for{ }\begin{math}\mathnormal{d}_{\mathnormal{i}}(\beta) > \mathnormal{T}_{0}\end{math}{ }also
\begin{math}\langle \mathnormal{v}',\rho(\mathnormal{g})\mathnormal{e}_{\beta}\rangle \in \mathnormal{w}^{\mathnormal{c}}\mathcal{O}\end{math}{ }with
\begin{math}\langle \mathnormal{v}',\mathnormal{v}\rangle = \mathnormal{v}'^{\mathnormal{t}}Bv\end{math},{ }by{ }using{ }\begin{math}\mathnormal{g}^{\mathnormal{t}}\end{math}.

Let{ }\begin{math}\mathcal{C}\end{math}{ }require{ }\begin{math}(\rho(\mathnormal{g})\mathnormal{v})_{\beta} \in \mathnormal{w}^{\mathnormal{c}}\mathcal{O}\end{math}
whenever{ }\begin{math}\mathnormal{g} \in \mathnormal{G}\end{math}{ }and{ }some{ }\begin{math}\mathnormal{d}_{\mathnormal{i}}(\beta) > 3\mathnormal{T}_{0}\end{math}.
Let{ }\begin{math}\mathcal{D}\end{math}{ }require{ }zero{ }there{ }over{ }\begin{math}\mathbf{k}\end{math}.{ }We{ }have
\begin{math}\mathnormal{M}_{*}+\mathnormal{w}^{\mathnormal{c}}\mathcal{O}^{\mathnormal{J}} \subset \mathcal{C}\end{math},{ }and
\begin{math}\mathnormal{w}^{\mathnormal{c}-1}\mathnormal{v} \in \mathcal{C}\end{math}{ }implies{ }\begin{math}\bar{\mathnormal{v}} \in \mathcal{D}\end{math}{ }by{ }cancellation.
It{ }remains{ }to{ }construct{ }an{ }operator{ }with{ }values{ }in{ }\begin{math}\mathcal{C}\end{math}
and{ }bound{ }the{ }dimension{ }of{ }\begin{math}\mathcal{D}\end{math}.

\arithmeticsubsection{Integral contraction of the cycle}

Put{ }\begin{math}\mathnormal{D} = \ell ka(\mathnormal{h}+2)\mathnormal{P}^{\mathnormal{h}}\end{math},{ }\begin{math}\mathnormal{H}_{0} = 2\mathnormal{T}_{0}\mathnormal{P}^{\mathnormal{h}}\end{math},{ }and
\begin{math}\xi = \mathnormal{e}_{\mathnormal{r}}-\mathnormal{e}_{\mathnormal{r}-1}\end{math}{ }on{ }rows.{ }We{ }have{ }\begin{math}\mathnormal{D}+\mathnormal{k} < \mathnormal{q}\end{math}.
For{ }one{ }matrix{ }\begin{math}\mathnormal{X}\end{math}{ }at{ }letter{ }\begin{math}\mathnormal{j}\end{math}{ }use{ }conjugation
\begin{math}\mathnormal{X}^{\mathnormal{g}} = \mathnormal{g}_{\mathnormal{j}}^{-1}Xg_{\mathnormal{j}}\end{math},{ }\begin{math}\mathnormal{g}_{\mathnormal{j}} = \iota_{\mathnormal{j}}(\mathnormal{g})\end{math}{ }for{ }\begin{math}\mathnormal{g} \in \mathnormal{G}\end{math}.
Let{ }\begin{math}\mathnormal{R},\mathnormal{C}'\end{math}{ }count{ }the{ }row{ }and{ }column{ }indices{ }of{ }a{ }monomial{ }with
weights{ }\begin{math}\xi\end{math}.{ }We{ }construct{ }a{ }conjugation-invariant{ }functional
\begin{math}\mathnormal{I}_{\mathnormal{j}}\end{math}{ }in{ }degrees{ }at{ }most{ }\begin{math}\mathnormal{D}\end{math}{ }which{ }vanishes{ }for{ }\begin{math}\mathnormal{R} > \mathnormal{H}_{0}\end{math}{ }and{ }agrees{ }with
\begin{math}\mathnormal{E}_{\mathnormal{j}} = \mathnormal{p}^{\mathnormal{c}_{0}}\mathrm{ev}_{1}\end{math}{ }modulo{ }\begin{math}\mathnormal{w}^{\mathnormal{c}}\end{math}{ }on{ }polynomials{ }whose
every{ }conjugate{ }has{ }all{ }these{ }high{ }coefficients{ }divisible{ }by{ }\begin{math}\mathnormal{w}^{\mathnormal{c}}\end{math}.

In{ }degree{ }\begin{math}\mathnormal{d} \leq \mathnormal{D}\end{math}{ }put{ }\begin{math}\mathnormal{U}_{\mathnormal{d}} = (\mathcal{O}^{\mathnormal{k}})^{\otimes \mathnormal{d}}\end{math}.
Restrict{ }to{ }the{ }diagonal{ }blocks{ }and{ }pair{ }\begin{math}\psi\end{math}{ }with{ }each{ }entry
of{ }\begin{math}(\mathnormal{X}^{\mathnormal{t}})^{\otimes \mathnormal{d}}\end{math}{ }using{ }the{ }diagonal{ }weights
\begin{math}\mathnormal{p}^{\mathnormal{c}_{0}}/\binom d\alpha\end{math}{ }to{ }obtain{ }\begin{math}\mathnormal{D}_{\mathnormal{d}}(\psi) \in \mathrm{End}(\mathnormal{U}_{\mathnormal{d}})\end{math}.
These{ }are{ }integral{ }since{ }\begin{math}\mathnormal{d} < \mathnormal{p}^{\mathnormal{F}}\end{math}{ }and{ }each{ }carry{ }is{ }\begin{math}< \mathnormal{k}^{2}\end{math}.
Over{ }the{ }fraction{ }field{ }the{ }pairing{ }is{ }a{ }scalar{ }multiple{ }of
\begin{math}\mathnormal{f}(\partial)\mathnormal{g}(0)\end{math},{ }so{ }transposition{ }gives
\begin{displaymath}
 \mathnormal{D}_{\mathnormal{d}}(\psi(\mathnormal{X}^{\mathnormal{g}})) = \mathnormal{g}_{\mathnormal{j}}^{\otimes \mathnormal{d}}\mathnormal{D}_{\mathnormal{d}}(\psi)(\mathnormal{g}_{\mathnormal{j}}^{-1})^{\otimes \mathnormal{d}},
 \qquad \mathrm{tr}\,\mathnormal{D}_{\mathnormal{d}}(\psi) = \mathnormal{p}^{\mathnormal{c}_{0}}\psi(1).
\end{displaymath}
For{ }the{ }trace,{ }a{ }diagonal{ }monomial{ }has{ }precisely{ }\begin{math}\binom d\alpha\end{math}
occurrences{ }on{ }the{ }tensor{ }diagonal.

The{ }coefficient{ }matrices{ }of{ }the{ }block{ }tensor{ }\begin{math}\mathnormal{X}^{\otimes \mathnormal{d}}\end{math}
are{ }integral{ }combinations{ }of{ }\begin{math}\mathnormal{g}_{\mathnormal{j}}^{\otimes \mathnormal{d}}\end{math}.{ }Indeed{ }a{ }polynomial
relation{ }annihilating{ }evaluations{ }at{ }all{ }invertible{ }block{ }matrices
over{ }\begin{math}\mathbb{F}_{\mathnormal{q}}\end{math}{ }would{ }vanish{ }on{ }the{ }full{ }grid{ }after{ }multiplication
by{ }the{ }two{ }determinants.{ }The{ }degree{ }is{ }\begin{math}< \mathnormal{q}\end{math},{ }so{ }interpolation
and{ }cancellation{ }prove{ }the{ }relation{ }zero.{ }Lift{ }a{ }basis{ }of{ }evaluation
vectors.{ }The{ }determinant{ }is{ }a{ }unit,{ }proving{ }the{ }assertion{ }also
for{ }the{ }transposed{ }tensor{ }by{ }transposing{ }the{ }evaluation{ }points.
Let{ }\begin{math}\mathnormal{U}_{\mathnormal{d},+}\end{math}{ }be{ }generated{ }by{ }translates{ }of{ }word{ }tensors{ }of
weight{ }\begin{math}> \mathnormal{H}_{0}\end{math}.{ }The{ }coefficient{ }description{ }gives{ }a{ }finite{ }generating
set,{ }and{ }proves{ }stability{ }under{ }\begin{math}\mathnormal{D}_{\mathnormal{d}}\end{math}.{ }Least-valuation{ }pivots{ }in
a{ }generator{ }matrix{ }give{ }a{ }free{ }basis{ }without{ }requiring{ }saturation.

Define{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}\end{math}{ }on{ }each{ }homogeneous{ }component{ }by{ }subtracting{ }the
trace{ }on{ }\begin{math}\mathnormal{U}_{\mathnormal{d},+}\end{math}{ }from{ }the{ }full{ }trace.{ }Both{ }traces{ }are{ }invariant.
For{ }a{ }high-row{ }monomial{ }every{ }nonzero{ }input{ }column{ }of{ }\begin{math}\mathnormal{D}_{\mathnormal{d}}\end{math}{ }is
a{ }high{ }word{ }because{ }the{ }tensor{ }was{ }transposed.{ }Its{ }image{ }therefore
lies{ }in{ }\begin{math}\mathnormal{U}_{\mathnormal{d},+}\end{math},{ }making{ }the{ }traces{ }equal{ }by{ }cyclicity.{ }If{ }instead
all{ }conjugates{ }have{ }high-row{ }part{ }divisible{ }by{ }\begin{math}\mathnormal{w}^{\mathnormal{c}}\end{math},{ }act{ }on{ }a
translated{ }high{ }word{ }by{ }conjugating{ }back.{ }Only{ }the{ }high{ }part{ }acts
there,{ }and{ }after{ }division{ }by{ }\begin{math}\mathnormal{w}^{\mathnormal{c}}\end{math}{ }its{ }operator{ }still{ }preserves
\begin{math}\mathnormal{U}_{\mathnormal{d},+}\end{math}.{ }Thus{ }\begin{math}\mathnormal{D}_{\mathnormal{d}}(\psi)\mathnormal{U}_{\mathnormal{d},+} \subset \mathnormal{w}^{\mathnormal{c}} \mathnormal{U}_{\mathnormal{d},+}\end{math},{ }proving
the{ }required{ }trace{ }congruence{ }even{ }on{ }this{ }possibly{ }unsaturated
module.{ }Both{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}\end{math}{ }and{ }\begin{math}\mathnormal{E}_{\mathnormal{j}}\end{math}{ }vanish{ }for{ }\begin{math}\mathnormal{R} \neq \mathnormal{C}'\end{math}{ }by{ }invariance{ }under
\begin{math}\mathrm{diag}((1+\mathnormal{p})^{\xi_{\mathnormal{b}}})\end{math}{ }and{ }the{ }infinite{ }order{ }of{ }\begin{math}1+\mathnormal{p}\end{math}.

Now{ }take{ }independent{ }\begin{math}\mathnormal{X}_{\mathnormal{s}}\end{math}.{ }For{ }row{ }\begin{math}\mathnormal{b}\end{math}{ }of{ }letter{ }\begin{math}\mathnormal{s}\end{math}{ }form{ }the
product{ }of{ }the{ }factors{ }\begin{math}\mathnormal{X}_{\mathnormal{s}-\mathnormal{d}}^{[\mathnormal{P}^{\mathnormal{d}}]}\end{math}{ }in{ }decreasing{ }order
\begin{math}\mathnormal{d} = \mathnormal{m}_{\mathnormal{s}}-1,\ldots,0\end{math},{ }where{ }brackets{ }denote{ }entrywise{ }powers{ }and
\begin{math}\mathnormal{m}_{\mathnormal{s}} = \mathnormal{h}+\mathbf{1}_{\text{deep}(\mathnormal{b},\mathnormal{s})}\end{math}.{ }Use{ }row{ }\begin{math}\mathnormal{b}\end{math}{ }of{ }that{ }product
at{ }even{ }\begin{math}\mathnormal{s}\end{math}{ }and{ }row{ }\begin{math}\mathnormal{b}\end{math}{ }of{ }its{ }transposed{ }adjugate{ }at{ }odd{ }\begin{math}\mathnormal{s}\end{math}.
The{ }resulting{ }letter{ }matrices{ }define{ }the{ }same{ }degree-\begin{math}\mathnormal{a}\end{math}{ }symmetric
substitutions{ }as{ }above.{ }Denote{ }their{ }tensor{ }by{ }\begin{math}\mathnormal{U}(\mathnormal{X})\end{math}.
Each{ }copy{ }has{ }degree{ }\begin{math}\leq \mathnormal{D}\end{math}{ }by{ }counting{ }\begin{math}\ell \mathnormal{a}\end{math}{ }linear{ }factors,
at{ }most{ }\begin{math}\mathnormal{k}\end{math}{ }rows{ }per{ }cofactor{ }and{ }at{ }most{ }\begin{math}\mathnormal{h}+1\end{math}{ }powers{ }of{ }size
\begin{math}\leq \mathnormal{P}^{\mathnormal{h}}\end{math}{ }per{ }row.{ }We{ }have{ }\begin{math}\mathnormal{U}(1) = 1\end{math}.{ }In
\begin{displaymath}
 \mathnormal{U}_{\mathnormal{g}}(\mathnormal{X}) = \rho(\mathnormal{g})\mathnormal{U}(\mathnormal{X}^{\mathnormal{g}})\rho(\mathnormal{g}^{-1})
\end{displaymath}
the{ }generic{ }factors{ }become{ }\begin{math}\mathnormal{g}_{\mathnormal{s}}(\mathnormal{X}_{\mathnormal{s}-\mathnormal{d}}^{\mathnormal{g}})^{[\mathnormal{P}^{\mathnormal{d}}]}\mathnormal{g}_{\mathnormal{s}}^{-1}\end{math}.
Indeed{ }row{ }selection{ }commutes{ }with{ }the{ }blocks,{ }and{ }transposed
adjugation{ }conjugates{ }by{ }inverse{ }transpose.{ }Each{ }factor{ }reduces
modulo{ }\begin{math}\mathnormal{p}\end{math}{ }to{ }the{ }original{ }one{ }by{ }Frobenius.

For{ }a{ }fixed{ }\begin{math}\mathnormal{j}\end{math}{ }and{ }\begin{math}\varepsilon = \pm1/2\end{math}{ }give{ }\begin{math}\mathnormal{X}^{\nu}\end{math}{ }weight
\begin{math}\varepsilon \mathnormal{W}_{\mathnormal{j}}(\nu)\end{math}{ }where
\begin{displaymath}
 \mathnormal{W}_{\mathnormal{j}} = \mathnormal{P}^{-\mathnormal{h}}\left(\mathnormal{R}(\nu_{\mathnormal{j}})+
    \sum_{\mathnormal{u} \neq \mathnormal{j}}\frac{\mathnormal{P}^{[\mathnormal{u}-\mathnormal{j}]_{\ell}}}{\mathnormal{q}}
             \big(\mathnormal{R}(\nu_{\mathnormal{u}})-\mathnormal{C}'(\nu_{\mathnormal{u}})\big)\right).
\end{displaymath}
Write{ }\begin{math}\omega_{\mathnormal{u},\mathnormal{b},\mathnormal{b}'}\end{math}{ }for{ }the{ }individual{ }variable{ }weights,
of{ }absolute{ }value{ }at{ }most{ }\begin{math}\mathnormal{P}^{-\mathnormal{h}}\end{math}.{ }Thus{ }every{ }monomial{ }of{ }a
generic{ }factor{ }weighs{ }between{ }\begin{math}-1\end{math}{ }and{ }\begin{math}1\end{math}.{ }Its{ }error{ }terms{ }have
order{ }at{ }least{ }two,{ }so{ }the{ }entry{ }has{ }level{ }at{ }least
\begin{math}\mathnormal{P}^{\mathnormal{d}}\omega_{\mathnormal{s}-\mathnormal{d},\mathnormal{b},\mathnormal{b}'}\end{math}.{ }Introduce{ }the{ }numbers
\begin{displaymath}
 \mathnormal{L}_{\mathnormal{s}}(\mathnormal{d},\mathnormal{b}) = \frac{\varepsilon\xi_{\mathnormal{b}} \mathnormal{P}^{\mathnormal{d}+[\mathnormal{s}-\mathnormal{d}-\mathnormal{j}]_{\ell}}}{\mathnormal{P}^{\mathnormal{h}} \mathnormal{q}},
 \qquad \mathnormal{u}_{0} = (2\mathnormal{P}^{\mathnormal{h}})^{-1}.
\end{displaymath}
The{ }difference{ }\begin{math}\mathnormal{L}_{\mathnormal{s}}(\mathnormal{d}+1,\mathnormal{b})-\mathnormal{L}_{\mathnormal{s}}(\mathnormal{d},\mathnormal{b}')\end{math}{ }is{ }the{ }stated{ }entry{ }bound
except{ }when{ }\begin{math}\mathnormal{s}-\mathnormal{d} = \mathnormal{j}\end{math}{ }cyclically.{ }Then{ }the{ }exponent{ }wraps{ }around{ }and
the{ }difference{ }has{ }an{ }extra{ }\begin{math}-\varepsilon\xi_{\mathnormal{b}'}\mathnormal{P}^{\mathnormal{d}}/(\mathnormal{P}^{\mathnormal{h}} \mathnormal{q})\end{math},
of{ }magnitude{ }\begin{math}\leq \mathnormal{u}_{0}\end{math}.{ }Telescoping{ }a{ }row{ }product{ }and{ }allowing
\begin{math}|\mathnormal{L}_{\mathnormal{s}}(0,\mathnormal{b}')|\leq \mathnormal{u}_{0}\end{math}{ }gives{ }level{ }\begin{math}\geq \mathnormal{L}_{\mathnormal{s}}(\mathnormal{m}_{\mathnormal{s}},\mathnormal{b})-(\mathnormal{m}_{\mathnormal{s}}+1)\mathnormal{u}_{0}\end{math}.
In{ }a{ }cofactor{ }use{ }every{ }other{ }row{ }at{ }this{ }same{ }length.
Since{ }\begin{math}\sum_{\mathnormal{b}} \mathnormal{L}_{\mathnormal{s}}(\mathnormal{d},\mathnormal{b}) = 0\end{math},{ }either{ }row{ }choice{ }gives{ }level{ }at{ }least
\begin{displaymath}
 (-1)^{\mathnormal{s}} \mathnormal{L}_{\mathnormal{s}}(\mathnormal{m}_{\mathnormal{s}},\mathnormal{b})-\mathnormal{k}(\mathnormal{h}+2)\mathnormal{u}_{0} .
\end{displaymath}
The{ }first{ }term{ }is{ }the{ }weight{ }of{ }the{ }variable{ }in
\begin{math}\varepsilon(1-\mathnormal{q}^{-1})\mathnormal{d}_{\mathnormal{j}+\mathnormal{h}}\end{math}.{ }On{ }the{ }shallow{ }row{ }the
power{ }is{ }\begin{math}\mathnormal{P}^{[\mathnormal{s}-\mathnormal{j}-\mathnormal{h}]_{\ell}}\end{math}{ }with{ }negative{ }sign.{ }On{ }the{ }deep
row{ }it{ }is{ }\begin{math}\mathnormal{P}^{1+[\mathnormal{s}-\mathnormal{j}-\mathnormal{h}-1]_{\ell}}\end{math},{ }equal{ }to{ }the{ }previous{ }power
except{ }at{ }\begin{math}\mathnormal{s} = \mathnormal{j}+\mathnormal{h}\end{math}{ }where{ }it{ }becomes{ }\begin{math}\mathnormal{q}\end{math}.{ }Other{ }rows{ }contribute{ }zero.
Counting{ }the{ }output{ }exponents{ }in{ }the{ }substitution{ }therefore{ }gives
\begin{displaymath}
 \operatorname{ord}_{\mathnormal{w}}([\mathnormal{X}^{\nu}](\mathnormal{U}_{\mathnormal{g}})_{\beta\gamma})+
      \varepsilon \mathnormal{W}_{\mathnormal{j}}(\nu)
 \geq \varepsilon(1-\mathnormal{q}^{-1})\mathnormal{d}_{\mathnormal{j}+\mathnormal{h}}(\beta)-\ell ak(\mathnormal{h}+2)\mathnormal{u}_{0} .
\end{displaymath}
The{ }last{ }loss{ }is{ }\begin{math}< 1/2\end{math}.{ }Both{ }choices{ }of{ }sign,{ }together{ }with
\begin{math}|\mathnormal{d}_{\mathnormal{i}}(\beta)|\leq2\mathnormal{a} \leq \mathnormal{q}\end{math},{ }show{ }that{ }any{ }coefficient{ }surviving
modulo{ }\begin{math}\mathnormal{w}^{\mathnormal{c}}\end{math}{ }has{ }\begin{math}|\mathnormal{d}_{\mathnormal{j}+\mathnormal{h}}(\beta)-\mathnormal{W}_{\mathnormal{j}}(\nu)|\leq2\mathnormal{c}+2 \leq \mathnormal{T}_{0}\end{math}.

Contract{ }\begin{math}\mathnormal{U}\end{math}{ }by{ }all{ }the{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}\end{math}{ }to{ }define{ }\begin{math}\mathnormal{V}\end{math}.{ }To{ }justify{ }the
contraction,{ }leave{ }\begin{math}\mathnormal{X}_{\mathnormal{j}}\end{math}{ }free{ }and{ }apply{ }any{ }combination{ }of{ }\begin{math}\mathnormal{I}_{\mathnormal{u}},\mathnormal{E}_{\mathnormal{u}}\end{math}
to{ }the{ }other{ }copies{ }in{ }\begin{math}\mathnormal{U}_{\mathnormal{g}}\rho(\mathnormal{g})\mathnormal{v}\end{math},{ }obtaining{ }\begin{math}\mathnormal{F}_{\mathnormal{j},\mathnormal{g}}(\mathnormal{X}_{\mathnormal{j}})\end{math}.
Invariance{ }gives{ }\begin{math}\mathnormal{F}_{\mathnormal{j},1}(\mathnormal{X}_{\mathnormal{j}}^{\mathnormal{g}}) = \rho(\mathnormal{g}^{-1})\mathnormal{F}_{\mathnormal{j},\mathnormal{g}}(\mathnormal{X}_{\mathnormal{j}})\end{math}.
Every{ }surviving{ }coefficient{ }at{ }\begin{math}\alpha,\beta\end{math}{ }satisfies
\begin{displaymath}
 |\mathnormal{d}_{\mathnormal{j}+\mathnormal{h}}(\beta)-\mathnormal{P}^{-\mathnormal{h}}\mathnormal{R}(\alpha)|\leq \mathnormal{T}_{0},
\end{displaymath}
since{ }a{ }contributing{ }surviving{ }term{ }must{ }have{ }\begin{math}\mathnormal{R} = \mathnormal{C}'\end{math}{ }on{ }each
contracted{ }copy.{ }With{ }all{ }other{ }functionals{ }\begin{math}\mathnormal{I}_{\mathnormal{u}}\end{math},{ }a{ }defect
\begin{math}> 3\mathnormal{T}_{0}\end{math}{ }forces{ }\begin{math}\mathnormal{R} > \mathnormal{H}_{0}\end{math},{ }which{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}\end{math}{ }annihilates.{ }Thus
\begin{math}\mathnormal{V}\mathcal{O}^{\mathnormal{J}} \subset \mathcal{C}\end{math}.{ }For{ }\begin{math}\mathnormal{v}'\in \mathnormal{M}_{*}\end{math}{ }take
\begin{math}\psi = \langle \mathnormal{v}',\mathnormal{F}_{\mathnormal{j},1}\rangle\end{math}.{ }At{ }\begin{math}\mathnormal{R} > \mathnormal{H}_{0}\end{math}{ }each{ }surviving
component{ }of{ }\begin{math}\mathnormal{F}_{\mathnormal{j},\mathnormal{g}}\end{math}{ }has{ }defect{ }\begin{math}> \mathnormal{T}_{0}\end{math},{ }so{ }its{ }multiplier
\begin{math}\langle \mathnormal{v}',\rho(\mathnormal{g}^{-1})\mathnormal{e}_{\beta}\rangle\end{math}{ }vanishes{ }modulo{ }\begin{math}\mathnormal{w}^{\mathnormal{c}}\end{math}.
Consequently{ }all{ }conjugates{ }of{ }\begin{math}\psi\end{math}{ }meet{ }the{ }trace{ }criterion.
Changing{ }\begin{math}\mathnormal{E}_{\mathnormal{j}}\end{math}{ }into{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}\end{math}{ }one{ }copy{ }at{ }a{ }time{ }proves
\begin{displaymath}
 \langle \mathnormal{v}',Vv\rangle \equiv \mathnormal{p}^{\mathnormal{A}_{*}}\langle \mathnormal{v}',\mathnormal{v}\rangle
       \pmod{\mathnormal{w}^{\mathnormal{c}}},
\end{displaymath}
because{ }evaluation{ }of{ }every{ }copy{ }at{ }the{ }identity{ }gives{ }\begin{math}\mathnormal{U}(1) = 1\end{math}.

\arithmeticsubsection{Counting the surviving residue coordinates}

The{ }dimension{ }estimate{ }must{ }pay{ }for{ }\emph{every} parahoric{ }coset.
To{ }see{ }the{ }precise{ }factor,{ }put{ }\begin{math}\mathnormal{M} = \mathnormal{q}^{\mathnormal{j}}\end{math},{ }\begin{math}\mathnormal{j}\geq1\end{math}.{ }For{ }each
\begin{math}\mathnormal{u} \in \{0,\ldots,\mathnormal{M}-1\}^{\mathnormal{k}\ell}\end{math}{ }take{ }an{ }independent{ }\begin{math}\mathnormal{f}_{\mathnormal{u}} \in \mathcal{D}\end{math}.
In{ }each{ }letter{ }add{ }\begin{math}\mathnormal{M}(\mathnormal{k}-\lfloor\sum_{\mathnormal{b}} \mathnormal{u}_{\mathnormal{b},\mathnormal{s}}/\mathnormal{M}\rfloor)\end{math}{ }at{ }row
\begin{math}\mathnormal{r}-1\end{math}{ }to{ }produce{ }the{ }exponent{ }\begin{math}\eta(\mathnormal{u})\end{math}.{ }Then
\begin{displaymath}
       \mathnormal{f} = \sum_{\mathnormal{u}} \mathnormal{z}^{\eta(\mathnormal{u})} \mathnormal{f}_{\mathnormal{u}}(\mathnormal{z}^{\mathnormal{M}})
\end{displaymath}
determines{ }all{ }\begin{math}\mathnormal{f}_{\mathnormal{u}}\end{math}{ }by{ }exponent{ }residues.{ }The{ }tags{ }have{ }degrees
in{ }\begin{math}[Mk,\mathnormal{M}(\mathnormal{k}+1))\end{math}{ }per{ }letter.{ }The{ }reduced{ }block{ }substitutions
commute{ }with{ }taking{ }\begin{math}\mathnormal{M}\end{math}-th{ }powers{ }of{ }variables{ }since{ }their{ }entries
are{ }in{ }\begin{math}\mathbb{F}_{\mathnormal{q}}\end{math}.{ }Every{ }exponent{ }\begin{math}\alpha\end{math}{ }of{ }a{ }block{ }translate
of{ }\begin{math}\mathnormal{f}\end{math}{ }therefore{ }satisfies
\begin{displaymath}
 \mathnormal{d}_{\mathnormal{i}}(\alpha/\mathnormal{M})\leq3\mathnormal{T}_{0}+2(\mathnormal{k}+1)\leq4\mathnormal{T}_{0},\qquad
 \mathnormal{a}+\mathnormal{k} \leq \sum_{\mathnormal{b}}\alpha_{\mathnormal{b},\mathnormal{s}}/\mathnormal{M} \leq \mathnormal{a}+\mathnormal{k}+1.
\end{displaymath}
Indeed{ }the{ }tag{ }contributes{ }at{ }most{ }twice{ }its{ }maximum{ }letter{ }degree
to{ }any{ }defect{ }by{ }the{ }geometric{ }sum.

For{ }nonzero{ }\begin{math}\mathnormal{f}\end{math}{ }choose{ }a{ }term{ }of{ }minimum{ }signed{ }height,{ }weighting
row{ }\begin{math}\mathnormal{b}\end{math}{ }in{ }letter{ }\begin{math}\mathnormal{s}\end{math}{ }by{ }\begin{math}\epsilon_{\mathnormal{s}} \mathnormal{b}\end{math},{ }over{ }the{ }full{ }block{ }orbit.
Let{ }\begin{math}\mathnormal{I} \subset \mathnormal{K}_{\lambda}\end{math}{ }reduce{ }to{ }the{ }lower{ }triangular{ }group.
An{ }element{ }of{ }\begin{math}\mathnormal{I} \cap \mathnormal{G}\end{math}{ }sends{ }each{ }variable{ }to{ }a{ }unit{ }multiple{ }of
itself{ }plus{ }strictly{ }higher{ }terms.{ }Thus{ }the{ }same{ }minimum{ }coefficient
up{ }to{ }a{ }unit{ }occurs{ }in{ }a{ }representative{ }of{ }\begin{math}(\mathnormal{I} \cap \mathnormal{G})\backslash \mathnormal{G}\end{math}.
For{ }each{ }within-block{ }root{ }the{ }height{ }increment{ }is{ }one.{ }The{ }residue
version{ }of{ }the{ }adjacent-pair{ }argument{ }gives{ }\begin{math}\mathnormal{d}_{\mathnormal{i},\mathnormal{b}}(\alpha)\leq0\end{math}
there{ }for{ }all{ }\begin{math}\mathnormal{i}\end{math}.

To{ }shift{ }the{ }remaining{ }inequalities{ }to{ }zero,{ }define{ }a{ }real{ }linear
map{ }\begin{math}\mathnormal{A}_{1}\end{math}{ }by{ }\begin{math}(\mathnormal{A}_{1}\mathnormal{v})_{\mathnormal{b},\mathnormal{s}} = \epsilon_{\mathnormal{s}}(Pv_{\mathnormal{b},\mathnormal{s}+1}-\mathnormal{v}_{\mathnormal{b},\mathnormal{s}})\end{math}.
Writing{ }\begin{math}\mathnormal{u}_{\mathnormal{i}} = \mathnormal{b}+1\end{math}{ }at{ }even{ }\begin{math}\mathnormal{i}\end{math}{ }and{ }\begin{math}\mathnormal{u}_{\mathnormal{i}} = \mathnormal{b}\end{math}{ }at{ }odd{ }\begin{math}\mathnormal{i}\end{math},{ }telescoping
gives
\begin{displaymath}
 \mathnormal{d}_{\mathnormal{i},\mathnormal{b}}(\mathnormal{A}_{1}\mathnormal{v}) = (\mathnormal{A}_{1}\mathnormal{v})_{\mathnormal{u}_{\mathnormal{i}},\mathnormal{i}}+\mathnormal{v}_{\mathnormal{b}+1,\mathnormal{i}}-\mathnormal{v}_{\mathnormal{b},\mathnormal{i}}.
\end{displaymath}
Take{ }\begin{math}\mu_{\mathnormal{b}} = \mathnormal{P}^{2(\mathnormal{r}-1-\mathnormal{b})}\end{math}{ }for{ }\begin{math}\mathnormal{b} < \mathnormal{r}\end{math},{ }zero{ }otherwise,{ }and{ }apply
\begin{math}\mathnormal{A}_{1}\end{math}{ }to{ }letters{ }alternating{ }between{ }\begin{math}\mu,\mathnormal{P}\mu\end{math}.{ }The{ }result
\begin{math}\sigma\end{math}{ }alternates{ }between{ }\begin{math}(\mathnormal{P}^{2}-1)\mu\end{math}{ }and{ }zero,{ }with{ }degrees
\begin{math}\leq \mathnormal{P}^{2\mathnormal{r}}-1\end{math}.{ }The{ }formula{ }gives{ }defect{ }\begin{math}-1\end{math}{ }or{ }\begin{math}-\mathnormal{P}\end{math}{ }across
the{ }blocks,{ }and{ }nonpositive{ }defects{ }elsewhere{ }by
\begin{math}\mu_{\mathnormal{b}} = \mathnormal{P}^{2}\mu_{\mathnormal{b}+1}\end{math}{ }for{ }\begin{math}\mathnormal{b} < \mathnormal{r}-1\end{math}.{ }Put
\[
 \begin{split}
 \mathnormal{D}_{\mathnormal{s}}&= \mathnormal{a}+\mathnormal{k}+1+4\mathnormal{T}_{0}\sum_{\mathnormal{b}}\sigma_{\mathnormal{b},\mathnormal{s}},\qquad \mathnormal{E}_{0} = 4\mathnormal{T}_{0}\mathnormal{P}^{2\mathnormal{r}},\\
 \Omega&= \{\beta\geq0:\ \mathnormal{d}_{\mathnormal{i},\mathnormal{b}}(\beta)\leq0\ \text{for all }\mathnormal{i},\mathnormal{b}\},\\
 \mathcal{B}_{0}&= \{\beta\geq0:\ \mathnormal{D}_{\mathnormal{s}}-1 \leq \sum_{\mathnormal{b}}\beta_{\mathnormal{b},\mathnormal{s}} \leq \mathnormal{D}_{\mathnormal{s}}
                                    \ \text{for all }\mathnormal{s}\}.
 \end{split}
\]
We{ }have{ }\begin{math}\mathnormal{D}_{\mathnormal{s}} \leq \mathnormal{a}+\mathnormal{E}_{0}\end{math},{ }and{ }\begin{math}\alpha/\mathnormal{M}+4\mathnormal{T}_{0}\sigma\end{math}{ }at{ }the
minimum{ }lies{ }in{ }\begin{math}\Omega \cap \mathcal{B}_{0}\end{math}.{ }Record,{ }for{ }every{ }block
flag{ }representative,{ }the{ }coefficients{ }at{ }all{ }such{ }shifted{ }grid
points,{ }assigning{ }zero{ }for{ }impossible{ }indices.{ }This{ }map{ }is{ }linear
and{ }has{ }zero{ }kernel{ }by{ }the{ }minimum{ }argument.{ }Dividing{ }its{ }dimension
bound{ }by{ }\begin{math}\mathnormal{M}^{\mathnormal{k}\ell}\end{math}{ }and{ }letting{ }\begin{math}\mathnormal{j}\end{math}{ }grow{ }gives
\begin{displaymath}
 \dim_{\mathbf{k}}\mathcal{D} \leq [\mathnormal{G}:\mathnormal{G} \cap \mathnormal{I}]\,
                      \mathrm{vol}(\Omega \cap \mathcal{B}_{0})
\end{displaymath}
by{ }Riemann{ }sums{ }for{ }a{ }bounded{ }polytope.

We{ }compute{ }the{ }ratio{ }to{ }the{ }full{ }slab.{ }For{ }\begin{math}\mathnormal{A}_{1}\mathnormal{v} \in \Omega\end{math}{ }the
defect{ }identity{ }says{ }that{ }\begin{math}\mathnormal{x}_{\mathnormal{b}} \geq \mathnormal{y}_{\mathnormal{b}} \geq \mathnormal{x}_{\mathnormal{b}+1}\end{math}{ }with{ }the{ }last
inequality{ }omitted{ }at{ }the{ }last{ }row.{ }At{ }even{ }links{ }\begin{math}\mathnormal{x} = Pv_{\mathnormal{s}+1}\end{math},
\begin{math}\mathnormal{y} = \mathnormal{v}_{\mathnormal{s}}\end{math},{ }and{ }at{ }odd{ }links{ }interchange{ }\begin{math}\mathnormal{x},\mathnormal{y}\end{math}.{ }In{ }particular{ }each
letter{ }is{ }decreasing.{ }Disregarding{ }tie{ }hyperplanes,{ }consider
\begin{displaymath}
  \prod_{\mathnormal{s}}\det\big(\mathbf{1}_{\epsilon_{\mathnormal{s}}(Pv_{\mathnormal{b},\mathnormal{s}+1}-\mathnormal{v}_{\mathnormal{d},\mathnormal{s}}) > 0}
                                             \big)_{0 \leq \mathnormal{b},\mathnormal{d} < \mathnormal{k}}.
\end{displaymath}
Sorting{ }each{ }letter{ }leaves{ }this{ }product{ }unchanged,{ }as{ }each{ }sign
occurs{ }twice.{ }On{ }sorted{ }letters{ }each{ }matrix{ }or{ }its{ }transpose{ }has
rows{ }of{ }nested{ }suffixes{ }of{ }ones.{ }The{ }determinant{ }is{ }zero{ }unless
the{ }lengths{ }are{ }\begin{math}\mathnormal{k},\mathnormal{k}-1,\ldots,1\end{math},{ }when{ }it{ }is{ }one.{ }These{ }are{ }exactly
the{ }strict{ }interlacings.{ }Thus{ }the{ }product{ }equals{ }the{ }sum{ }over{ }all
independent{ }reorderings{ }of{ }the{ }indicator{ }of{ }\begin{math}\mathnormal{A}_{1}\mathnormal{v} \in \Omega\end{math},{ }as
precisely{ }one{ }sorting{ }is{ }possible.

For{ }permutations{ }\begin{math}\tau_{\mathnormal{s}}\end{math}{ }put
\begin{math}(\mathnormal{A}_{\tau} \mathnormal{v})_{\mathnormal{b},\mathnormal{s}} = \epsilon_{\mathnormal{s}}(Pv_{\mathnormal{b},\mathnormal{s}+1}-\mathnormal{v}_{\tau_{\mathnormal{s}}(\mathnormal{b}),\mathnormal{s}})\end{math}.
The{ }degree{ }bounds{ }on{ }\begin{math}\mathnormal{A}_{\tau} \mathnormal{v}\end{math}{ }are{ }independent{ }of{ }\begin{math}\tau\end{math}{ }and
of{ }the{ }row{ }reorderings{ }of{ }\begin{math}\mathnormal{v}\end{math}.{ }Integrate{ }the{ }product{ }with{ }these
bounds,{ }using{ }the{ }preceding{ }indicator{ }interpretation{ }on{ }one{ }side
and{ }expanding{ }the{ }determinants{ }on{ }the{ }other.{ }This{ }gives
\begin{displaymath}
 \frac{(\mathnormal{k}!)^{\ell}\mathrm{vol}(\Omega \cap \mathcal{B}_{0})}{|\det \mathnormal{A}_{1}|}
  = \sum_{\tau}\frac{\prod_{\mathnormal{s}}\mathrm{sgn}(\tau_{\mathnormal{s}})}{|\det \mathnormal{A}_{\tau}|}
                            \mathrm{vol}(\mathcal{B}_{0}).
\end{displaymath}
Factoring{ }the{ }signed{ }shift{ }times{ }\begin{math}\mathnormal{P}\end{math}{ }out{ }of{ }\begin{math}\mathnormal{A}_{\tau}\end{math}{ }leaves{ }the
identity{ }minus{ }\begin{math}\mathnormal{P}^{-1}\end{math}{ }times{ }a{ }permutation.{ }Its{ }cycles{ }have
lengths{ }\begin{math}\ell \mathnormal{d}\end{math}{ }where{ }\begin{math}\mathnormal{d}\end{math}{ }runs{ }through{ }the{ }cycle{ }lengths{ }of{ }the
return{ }permutation{ }\begin{math}\pi\end{math},{ }the{ }product{ }of{ }the{ }row{ }permutations{ }in
cyclic{ }order.{ }Therefore{ }\begin{math}|\det \mathnormal{A}_{\tau}| = \mathnormal{P}^{\mathnormal{k}\ell}|\det(1-\mathnormal{q}^{-1}\pi)|\end{math}.
Each{ }\begin{math}\pi\end{math}{ }occurs{ }\begin{math}(\mathnormal{k}!)^{\ell-1}\end{math}{ }times{ }with{ }sign{ }\begin{math}\mathrm{sgn}(\pi)\end{math}.
The{ }ratio{ }is{ }thus{ }exactly{ }that{ }of{ }a{ }single{ }even{ }letter{ }with{ }step
\begin{math}\mathnormal{q}\end{math}.{ }In{ }that{ }case{ }\begin{math}\beta_{\mathnormal{b}} \geq \mathnormal{q}\beta_{\mathnormal{b}+1}\end{math},{ }and{ }the{ }coordinates
\begin{displaymath}
 \mathnormal{y}_{\mathnormal{b}} = (1+\mathnormal{q}+\cdots+\mathnormal{q}^{\mathnormal{b}})(\beta_{\mathnormal{b}}-\mathnormal{q}\beta_{\mathnormal{b}+1}),\qquad \beta_{\mathnormal{k}} = 0
\end{displaymath}
are{ }nonnegative,{ }preserve{ }the{ }sum,{ }and{ }have{ }Jacobian
\begin{math}\mathcal{F}_{\mathnormal{k},\mathnormal{q}} = \prod_{\mathnormal{j} = 1}^{\mathnormal{k}}\frac{\mathnormal{q}^{\mathnormal{j}}-1}{\mathnormal{q}-1}\end{math}.
The{ }volume{ }ratio{ }is{ }\begin{math}1/\mathcal{F}_{\mathnormal{k},\mathnormal{q}}\end{math}.{ }This{ }is{ }the{ }reciprocal
of{ }the{ }complete{ }flag{ }count,{ }obtained{ }by{ }choosing{ }a{ }line{ }and{ }then
a{ }flag{ }in{ }its{ }quotient.{ }Refining{ }a{ }parabolic{ }flag{ }gives
\begin{math}\mathcal{F}_{\mathnormal{k},\mathnormal{q}} = [\mathnormal{K}_{\lambda}:\mathcal{P}][\mathnormal{G}:\mathnormal{G} \cap \mathnormal{I}]\end{math}.{ }Consequently
\begin{displaymath}
 \begin{aligned}
 \relax [\mathnormal{K}_{\lambda}:\mathcal{P}]\dim\mathcal{D}
 &\leq \mathrm{vol}(\mathcal{B}_{0})
 \leq \prod_{\mathnormal{s}}\frac{\mathnormal{D}_{\mathnormal{s}}^{\mathnormal{k}-1}}{(\mathnormal{k}-1)!}\\
 &\leq \mathnormal{e}^{\ell(\mathnormal{k}-1)\mathnormal{E}_{0}/\mathnormal{a}}
        \left(\frac{\mathnormal{a}^{\mathnormal{k}-1}}{(\mathnormal{k}-1)!}\right)^{\ell}
 \leq (1+\theta_{0})|\mathnormal{J}|.
 \end{aligned}
\end{displaymath}
The{ }simplex{ }difference{ }gives{ }the{ }second{ }inequality,{ }and{ }the{ }last
uses{ }\begin{math}2\ell \mathnormal{k} \mathnormal{E}_{0} \leq \theta_{0}\mathnormal{a}\end{math}{ }and{ }\begin{math}\mathnormal{e}^{\mathnormal{u}}\leq1+2\mathnormal{u}\end{math}{ }on{ }\begin{math}[0,1/2]\end{math}.

Use{ }the{ }direct{ }sum{ }of{ }\begin{math}\mathcal{C}\end{math}{ }on{ }all{ }edge{ }and{ }\begin{math}\mathnormal{H}\end{math}{ }indices{ }as
\begin{math}\mathcal{C}_{\mathrm{edge}}\end{math}.{ }Its{ }colon{ }by{ }\begin{math}\mathnormal{w}^{\mathnormal{c}-1}\end{math}{ }has{ }reduction{ }of
dimension{ }at{ }most{ }\begin{math}(1+\theta_{0})\mathnormal{C}\end{math}.{ }Both{ }\begin{math}\mathnormal{Q}_{1}\end{math}{ }and
\begin{math}\mathnormal{K}_{1} = \mathnormal{V} \mathnormal{B}'\mathnormal{D}_{\mathnormal{U}}^{-1}\mathnormal{R}_{2}^{\mathnormal{t}}\end{math}{ }have{ }columns{ }in{ }\begin{math}\mathcal{C}_{\mathrm{edge}}\end{math}.
For{ }\begin{math}\mathnormal{A} = \mathnormal{Q}_{2}^{\mathnormal{t}} \mathnormal{D}_{\mathnormal{U}} \mathnormal{B}\end{math}{ }the{ }pairing{ }congruence{ }on{ }\begin{math}\mathnormal{Q}_{2}\end{math}{ }gives
\begin{displaymath}
 AK_{1} \equiv \mathnormal{p}^{\mathnormal{A}_{*}}\mathnormal{Q}_{2}^{\mathnormal{t}} \mathnormal{D}_{\mathnormal{U}} BB'\mathnormal{D}_{\mathnormal{U}}^{-1}\mathnormal{R}_{2}^{\mathnormal{t}}
        = \mathnormal{p}^{2\mathnormal{A}_{*}}\mathnormal{I} \pmod{\mathnormal{w}^{5\mathnormal{A}_{*}}} .
\end{displaymath}
Here{ }\begin{math}\mathnormal{D}_{\mathnormal{U}}\end{math}{ }mixes{ }only{ }the{ }\begin{math}\mathnormal{H}\end{math}{ }indices.{ }This{ }proves{ }all{ }three{ }local
inputs{ }of{ }the{ }earlier{ }Smith{ }argument,{ }including{ }the{ }identity{ }giving
image{ }containment.{ }In{ }particular{ }that{ }argument{ }now{ }yields{ }the{ }stated
truncated{ }cost{ }for{ }\begin{math}\mathnormal{Y}_{\lambda}\end{math}{ }on{ }the{ }given{ }stage-zero{ }column{ }model.

\arithmeticsubsection{One coefficient embedding over the level prime}

Fix{ }\begin{math}\mathnormal{j}_{\mathnormal{N}}\end{math}{ }and{ }write{ }\begin{math}\lambda(\tau)\end{math}{ }for{ }the{ }place{ }given{ }by
\begin{math}\mathnormal{j}_{\mathnormal{N}}\Phi_{\tau}\end{math}.{ }The{ }gauge{ }uses{ }\begin{math}\mathnormal{j}_{\mathnormal{N}}\Phi_{\tau}\circ\mathrm{conj}\end{math}.
Accordingly{ }the{ }relevant{ }half{ }of{ }the{ }split{ }places{ }is
\begin{math}\mathnormal{P}_{\mathnormal{N}} = \{\overline{\lambda(\tau)}:\tau \in \Phi\}\end{math}.{ }Throughout{ }this
calculation{ }use{ }inverse{ }transpose{ }on{ }the{ }other{ }half.{ }In{ }rank{ }\begin{math}\mathnormal{n}_{\mathnormal{j}}\end{math}
let{ }\begin{math}\mathnormal{d}_{\mathnormal{j}},\mathnormal{d}'_{\mathnormal{j}}\end{math}{ }have{ }last{ }coordinate{ }\begin{math}\mathnormal{N}\end{math}{ }at{ }places{ }of{ }\begin{math}\mathnormal{P}_{\mathnormal{N}}\end{math}
over{ }\begin{math}\pi,\bar{\pi}\end{math},{ }respectively,{ }and{ }take{ }all{ }other{ }entries
one.{ }Write{ }\begin{math}\mathnormal{u}_{\mathnormal{j}} = (\mathnormal{d}_{\mathnormal{j}}\mathnormal{d}'_{\mathnormal{j}})^{-1}\end{math}.{ }For{ }any{ }such{ }shift{ }\begin{math}\mathnormal{d}'\end{math}{ }let
\begin{math}\mathnormal{M}(\mathnormal{d}')\end{math}{ }test{ }the{ }Weyl{ }value{ }at{ }\begin{math}\mathnormal{g}\end{math}{ }in{ }the{ }lattice{ }transported
to{ }\begin{math}gd'\end{math}{ }for{ }every{ }\begin{math}\mathnormal{g}\end{math}.

\paragraph{Comparing two lattices in the same basis.}
For{ }\begin{math}\mathnormal{S} = \mathnormal{P}_{\mathnormal{N}}\end{math}{ }or{ }its{ }part{ }over{ }\begin{math}\pi\end{math},{ }write{ }\begin{math}\mathnormal{d}_{\mathnormal{S}}\end{math}{ }for{ }the{ }last
diagonal{ }on{ }\begin{math}\mathnormal{S}\end{math}{ }in{ }rank{ }\begin{math}\mathnormal{n}_{0}\end{math}.{ }At{ }a{ }place{ }over{ }\begin{math}\pi\end{math}{ }the{ }original
last-row{ }condition{ }has{ }block{ }form
\begin{math}\left(\begin{smallmatrix}\mathnormal{A}&\mathnormal{B}\\NC&1+Nt\end{smallmatrix}\right)\end{math}.
Conjugation{ }by{ }\begin{math}\mathnormal{d}_{0}^{-1}\end{math}{ }on{ }the{ }left{ }and{ }\begin{math}\mathnormal{d}_{0}\end{math}{ }on{ }the{ }right{ }turns
this{ }into
\begin{math}\left(\begin{smallmatrix}\mathnormal{A}&NB\\C&1+Nt\end{smallmatrix}\right)\end{math}.
Over{ }\begin{math}\bar{\pi}\end{math}{ }the{ }inverse{ }transpose{ }already{ }gives{ }the{ }latter
condition.{ }Hence{ }\begin{math}\mathnormal{d}_{0}^{-1}\mathnormal{K}_{0}\mathnormal{d}_{0}\end{math}{ }fixes{ }the{ }last{ }column{ }modulo{ }\begin{math}\mathnormal{N}\end{math},
and{ }conjugating{ }that{ }subgroup{ }further{ }by{ }\begin{math}\mathnormal{d}_{\mathnormal{S}}\end{math}{ }on{ }the{ }left{ }and
\begin{math}\mathnormal{d}_{\mathnormal{S}}^{-1}\end{math}{ }on{ }the{ }right{ }preserves{ }integrality{ }and{ }invertibility.

For{ }each{ }representative{ }\begin{math}\mathnormal{c}\end{math}{ }choose{ }a{ }rational{ }left{ }change{ }so{ }that
\begin{math}\mathnormal{l} = cd_{0}\mathnormal{d}_{\mathnormal{S}}^{-1}\end{math}{ }and{ }\begin{math}\mathnormal{d}_{\mathnormal{S}}^{-1}ld_{\mathnormal{S}}\end{math}{ }are{ }both{ }integral{ }invertible
above{ }\begin{math}\mathnormal{N}\end{math}.{ }The{ }two{ }conditions{ }amount{ }to
\begin{math}\mathnormal{l} \in \mathnormal{K}_{\mathrm{max}} \cap \mathnormal{d}_{\mathnormal{S}}\mathnormal{K}_{\mathrm{max}}\mathnormal{d}_{\mathnormal{S}}^{-1}\end{math}.{ }This{ }intersection{ }is
open{ }and{ }contains{ }the{ }identity.{ }To{ }see{ }why{ }weak{ }approximation{ }applies{ }here,{ }use{ }the
Cayley{ }transform{ }\begin{math}(1-\mathnormal{X})(1+\mathnormal{X})^{-1}\end{math}{ }of{ }a{ }skew-Hermitian{ }matrix.{ }Locally
we{ }can{ }avoid{ }the{ }eigenvalue{ }\begin{math}-1\end{math}{ }by{ }multiplying{ }by{ }norm-one{ }scalars
arbitrarily{ }close{ }to{ }\begin{math}1\end{math}.{ }On{ }the{ }resulting{ }dense{ }open{ }set{ }the{ }inverse
transform{ }reduces{ }simultaneous{ }approximation{ }to{ }the{ }same{ }question{ }in{ }a
rational{ }vector{ }space.{ }Apply{ }this{ }after{ }translating{ }the{ }open{ }set{ }by{ }the
given{ }argument.{ }Both{ }gauges{ }can{ }now{ }be{ }tested{ }on{ }precisely{ }these
representatives.{ }Rational{ }actions{ }cancel{ }on{ }the{ }left,{ }and{ }the
conjugated{ }levels{ }on{ }the{ }right{ }are{ }integral{ }by{ }the{ }block{ }calculation.

Thus{ }\begin{math}\mathnormal{M}(\mathnormal{d}_{0}\mathnormal{d}_{\mathnormal{S}}^{-1})\end{math}{ }has{ }ordinary{ }integral{ }values,{ }while{ }\begin{math}\mathnormal{M}(\mathnormal{d}_{0})\end{math}
uses{ }\begin{math}ld_{\mathnormal{S}} = \mathnormal{d}_{\mathnormal{S}}(\mathnormal{d}_{\mathnormal{S}}^{-1}ld_{\mathnormal{S}})\end{math}{ }and{ }has{ }the{ }additional{ }last-coordinate
powers{ }of{ }\begin{math}\mathnormal{N}\end{math}.{ }In{ }the{ }stage-zero{ }monomial{ }coordinates{ }the{ }mean{ }of
the{ }last{ }exponent{ }is{ }\begin{math}\mathnormal{a}/\kappa\end{math}{ }by{ }symmetry.{ }The{ }inclusion{ }of{ }the
second{ }lattice{ }in{ }the{ }first{ }therefore{ }costs{ }at{ }most{ }\begin{math}CTa/\kappa\end{math}
in{ }determinant{ }valuation,{ }counting{ }at{ }most{ }\begin{math}\mathnormal{T}\end{math}{ }active{ }letters.

\paragraph{A Fourier operator preserving the level.}
Put{ }\begin{math}\mathnormal{R}_{\mathnormal{N}} = \prod_{\mathnormal{P}_{\mathnormal{N}}}\mathbb{F}_{\mathnormal{N}}\end{math}{ }and{ }write{ }\begin{math}\mathnormal{e}\end{math}{ }for{ }the{ }last{ }basis
vector{ }in{ }each{ }rank.{ }Let{ }\begin{math}\mathnormal{R}_{\mathnormal{j}}(\mathnormal{g})\end{math}{ }be{ }right{ }translation{ }by
\begin{math}\mathnormal{d}_{\mathnormal{j}}gd_{\mathnormal{j}}^{-1}\end{math}.{ }For{ }\begin{math}\mathnormal{y} = (\mathnormal{v},\mathnormal{t})\end{math}{ }with{ }\begin{math}\mathnormal{t} \in \mathnormal{R}_{\mathnormal{N}}^{\times}\end{math}{ }choose{ }a{ }lift
\begin{math}\mathnormal{k}_{\mathnormal{y}}\end{math}{ }of
\begin{displaymath}
   \begin{pmatrix}1+\mathnormal{t}^{-1}vv^{\mathnormal{t}}&\mathnormal{v}\\v^{\mathnormal{t}}&\mathnormal{t}\end{pmatrix}.
\end{displaymath}
The{ }upper{ }left{ }\begin{math}1\end{math}{ }means{ }the{ }identity.{ }The{ }Schur{ }complement{ }gives
determinant{ }\begin{math}\mathnormal{t}\end{math}.{ }In{ }particular{ }both{ }last{ }row{ }and{ }last{ }column{ }have
the{ }prescribed{ }entries.{ }Use{ }the{ }additive{ }character{ }\begin{math}\psi_{\mathnormal{N}}\end{math}{ }of
the{ }split{ }box{ }and{ }define
\begin{displaymath}
 \mathcal{F}_{\mathnormal{j}} = \mathnormal{R}_{\mathnormal{j}}(\mathnormal{u}_{\mathnormal{j}})\sum_{\mathnormal{y}:\,\mathnormal{t} \in \mathnormal{R}_{\mathnormal{N}}^{\times}}
                  \psi_{\mathnormal{N}}(\mathnormal{t})\mathnormal{R}_{\mathnormal{j}}(\mathnormal{k}_{\mathnormal{y}}).
\end{displaymath}
\phantomsection\label{local:fourier}For{ }a{ }last-column{ }stabilizer{ }\begin{math}\mathnormal{k}\end{math},{ }the{ }conjugate{ }\begin{math}\mathnormal{u}_{\mathnormal{j}}^{-1}ku_{\mathnormal{j}}\end{math}
is{ }an{ }integral{ }last-row{ }stabilizer{ }by{ }the{ }same{ }block{ }computation.
It{ }permutes{ }\begin{math}\mathnormal{y}\end{math}{ }preserving{ }\begin{math}\mathnormal{t}\end{math},{ }and{ }after{ }the{ }permutation{ }the{ }right
quotient{ }of{ }the{ }two{ }representatives{ }fixes{ }\begin{math}\mathnormal{e}\end{math}{ }modulo{ }\begin{math}\mathnormal{N}\end{math}.{ }This
proves{ }level{ }invariance.{ }In{ }the{ }input{ }gauge{ }of{ }a{ }summand{ }the
argument{ }after{ }shifting{ }is{ }\begin{math}gd_{0}\mathnormal{u}_{0} \mathnormal{k}_{\mathnormal{y}}\end{math},{ }giving{ }exactly{ }the
lattice{ }at{ }\begin{math}gd_{0}\mathnormal{u}_{0}\end{math}.{ }Since{ }all{ }phase{ }factors{ }are{ }units,
\begin{math}\mathcal{F}_{0}\mathnormal{M}(\mathnormal{d}_{0}) \subset \mathnormal{M}(\mathnormal{d}_{0}\mathnormal{u}_{0})\end{math}.{ }First{ }recombine{ }from
\begin{math}\mathnormal{M}(1)\end{math}{ }to{ }\begin{math}\mathnormal{M}(\mathnormal{d}_{0})\end{math},{ }then{ }back{ }to{ }\begin{math}\mathnormal{M}(\mathnormal{d}_{0})\end{math}{ }after{ }each{ }Fourier
step.{ }By{ }linearity{ }the{ }matrices{ }pull{ }back{ }to{ }the{ }original{ }tuple.
The{ }cost{ }is{ }\begin{math}(1+\mathnormal{m}/2)CTa/\kappa\leq4mfbC\end{math}.

\paragraph{Reducing two successive arrows.}\label{local:pairs}
On{ }integral{ }residue{ }matrices{ }let{ }\begin{math}\mathnormal{b}_{\mathnormal{y}}\end{math}{ }test{ }last{ }column{ }\begin{math}\mathnormal{y}\end{math},
\begin{math}\mathnormal{a}_{\mathnormal{y}}\end{math}{ }test{ }last{ }row{ }\begin{math}\mathnormal{y}^{\mathnormal{t}}\end{math},{ }and{ }\begin{math}\mathnormal{c}_{\mathnormal{y}}(\mathnormal{S}) = \psi_{\mathnormal{N}}(\mathnormal{e}^{\mathnormal{t}}Sy)\end{math}.
Extend{ }all{ }three{ }by{ }zero{ }outside{ }the{ }integral{ }box.{ }On{ }a{ }place
over{ }\begin{math}\pi\end{math}{ }the{ }translation{ }\begin{math}-\mathnormal{y}/\mathnormal{N}\end{math}{ }in{ }the{ }first{ }split{ }box{ }tests
that{ }all{ }other{ }columns{ }are{ }integral{ }and{ }the{ }last{ }one{ }differs
from{ }\begin{math}\mathnormal{y}/\mathnormal{N}\end{math}{ }by{ }an{ }integral{ }column.{ }This{ }is{ }\begin{math}\mathnormal{b}_{\mathnormal{y}}(Td_{\mathnormal{j}})\end{math}.{ }The
opposite{ }translation{ }gives{ }the{ }character{ }on{ }the{ }second{ }box.
At{ }a{ }place{ }over{ }\begin{math}\bar{\pi}\end{math}{ }the{ }second{ }box{ }instead{ }tests{ }its{ }last
row{ }shifted{ }by{ }\begin{math}\mathnormal{y}^{\mathnormal{t}}/\mathnormal{N}\end{math},{ }while{ }the{ }first{ }contributes{ }the{ }character
of{ }its{ }integral{ }last{ }column.{ }Summing{ }over{ }\begin{math}\mathnormal{y}\end{math}{ }here{ }forces
\begin{math}\mathnormal{y}^{\mathnormal{t}} = \mathnormal{N} \mathnormal{S}_{\mathrm{last}} \bmod \mathnormal{N}\end{math}{ }and{ }leaves{ }the{ }phase{ }of{ }its{ }pairing
with{ }\begin{math}\mathnormal{T}_{\mathrm{last}} \bmod \mathnormal{N}\end{math}.{ }Thus,{ }in{ }both{ }cases{ }together,{ }the
glued{ }function{ }for{ }\begin{math}\mathnormal{j}\end{math}{ }even{ }is
\begin{displaymath}
              \sum_{\mathnormal{z}} \mathnormal{b}_{\mathnormal{z}}(Td_{\mathnormal{j}})\mathnormal{c}_{\mathnormal{z}}(\mathnormal{d}'_{\mathnormal{j}+2}\mathnormal{S}).
\end{displaymath}
The{ }split{ }translating{ }subspace{ }is{ }isotropic,{ }so{ }there{ }is{ }no
additional{ }quadratic{ }self-pairing{ }in{ }the{ }phase.

For{ }clarity,{ }take{ }the{ }unshifted{ }lift{ }\begin{math}\mathnormal{L}_{\mathnormal{j}}^{\mathrm{raw}}\end{math}{ }and
unshifted{ }translations{ }\begin{math}\mathnormal{R}_{\mathnormal{j}}^{\mathrm{raw}}\end{math}.{ }Write{ }\begin{math}\mathnormal{C}_{\mathnormal{s}}(\mathnormal{g})\end{math}{ }and{ }\begin{math}\mathnormal{C}_{\mathnormal{t}}(\mathnormal{k})\end{math}
for{ }the{ }determinant{ }character{ }at{ }ranks{ }\begin{math}\mathnormal{n}_{\mathnormal{j}+1}\end{math}{ }and{ }\begin{math}\mathnormal{n}_{\mathnormal{j}}\end{math},
including{ }\begin{math}|\det|^{-\mathnormal{n}_{\mathnormal{j}+1}/2}\end{math}{ }and{ }\begin{math}|\det|^{-\mathnormal{n}_{\mathnormal{j}}/2}\end{math},
respectively.{ }Equivariance{ }of{ }the{ }split{ }action
\begin{math}\mathnormal{C}_{\mathnormal{s}}(\mathnormal{g})^{-1}\mathnormal{C}_{\mathnormal{t}}(\mathnormal{k}) \mathnormal{f}(\mathnormal{k}^{-1}Sg)\end{math}{ }gives
\begin{displaymath}
 \mathnormal{L}_{\mathnormal{j}}^{\mathrm{raw}}[\mathnormal{f}(\mathnormal{k}^{-1} \cdot \mathnormal{g})]
 = \mathnormal{C}_{\mathnormal{s}}(\mathnormal{g})\mathnormal{C}_{\mathnormal{t}}(\mathnormal{k})^{-1}\mathnormal{R}_{\mathnormal{j}+1}^{\mathrm{raw}}(\mathnormal{k})
               \mathnormal{L}_{\mathnormal{j}}^{\mathrm{raw}}[\mathnormal{f}]\mathnormal{R}_{\mathnormal{j}}^{\mathrm{raw}}(\mathnormal{g}^{-1}).
\end{displaymath}
Set{ }\begin{math}\mathnormal{L}_{\mathnormal{j}}[\mathnormal{f}] = \mathnormal{R}_{\mathnormal{j}+1}^{\mathrm{raw}}(\mathnormal{d}_{\mathnormal{j}+1})\mathnormal{L}_{\mathnormal{j}}^{\mathrm{raw}}[\mathnormal{f}]
\mathnormal{R}_{\mathnormal{j}}^{\mathrm{raw}}(\mathnormal{d}_{\mathnormal{j}}^{-1})\end{math},{ }and{ }\begin{math}\mathnormal{B}'_{\mathnormal{j}} = \mathnormal{L}_{\mathnormal{j}}[\mathnormal{b}_{\mathnormal{e}}]\end{math}.
The{ }characters{ }are{ }unramified{ }here.{ }For{ }compact{ }\begin{math}\mathnormal{A},\mathnormal{B}\end{math}{ }we{ }have
\begin{math}\mathnormal{R}_{\mathnormal{j}+1}(\mathnormal{B})\mathnormal{L}_{\mathnormal{j}}[\mathnormal{f}(\mathnormal{B} \cdot \mathnormal{A})]\mathnormal{R}_{\mathnormal{j}}(\mathnormal{A}) = \mathnormal{L}_{\mathnormal{j}}[\mathnormal{f}]\end{math}.
Moreover{ }\begin{math}\mathnormal{a}_{\mathnormal{e}}(\mathnormal{u}_{\mathnormal{j}+1}^{-1} \mathnormal{S} \mathnormal{u}_{\mathnormal{j}}) = \mathnormal{b}_{\mathnormal{e}}(\mathnormal{S})\end{math}{ }including{ }support,
since{ }the{ }upper{ }part{ }of{ }the{ }last{ }column{ }is{ }divided{ }by{ }\begin{math}\mathnormal{N}\end{math}{ }and
the{ }left{ }part{ }of{ }the{ }last{ }row{ }multiplied{ }by{ }\begin{math}\mathnormal{N}\end{math}.{ }The{ }unramified
characters{ }cancel{ }at{ }the{ }two{ }equal{ }determinants,{ }giving
\begin{displaymath}
 \mathnormal{R}_{\mathnormal{j}+1}(\mathnormal{u}_{\mathnormal{j}+1})\mathnormal{L}_{\mathnormal{j}}[\mathnormal{a}_{\mathnormal{e}}] = \gamma_{\mathnormal{j}} \mathnormal{B}'_{\mathnormal{j}} \mathnormal{R}_{\mathnormal{j}}(\mathnormal{u}_{\mathnormal{j}}),
 \qquad \gamma_{\mathnormal{j}} = \prod_{\mathnormal{w} \in \mathnormal{P}_{\mathnormal{N}}}\mathnormal{N}^{(\mathnormal{n}_{\mathnormal{j}+1}-\mathnormal{n}_{\mathnormal{j}})/2}.
\end{displaymath}
In{ }particular{ }\begin{math}|\gamma_{\mathnormal{j}}|_{\mathnormal{N}}\leq1\end{math}.

Expand{ }\begin{math}\mathnormal{c}_{\mathnormal{e}}\end{math}{ }either{ }by{ }the{ }last{ }column{ }or{ }by{ }the{ }last{ }row.
At{ }a{ }place{ }whose{ }last{ }entry{ }is{ }zero{ }the{ }sum{ }over{ }the{ }other{ }entries
is{ }invariant{ }under{ }source{ }central{ }units{ }there.{ }It{ }annihilates{ }every{ }vector
in{ }the{ }image{ }of{ }\begin{math}1-\mathnormal{R}_{\mathnormal{j}}(\mathnormal{z})\end{math}{ }for{ }such{ }a{ }unit{ }\begin{math}\mathnormal{z}\end{math}.{ }This{ }uses{ }the
sum{ }over{ }those{ }entries,{ }rather{ }than{ }invariance{ }of{ }each{ }summand.
The{ }ramifying{ }differences{ }impose{ }the{ }image{ }condition{ }separately
at{ }each{ }place.{ }For{ }a{ }unit{ }last{ }entry,{ }compact{ }covariance{ }gives
\begin{math}\mathnormal{L}_{\mathnormal{j}}[\mathnormal{b}_{\mathnormal{y}}] = \mathnormal{R}_{\mathnormal{j}+1}(\mathnormal{k}_{\mathnormal{y}})\mathnormal{B}'_{\mathnormal{j}}\end{math}{ }and
\begin{math}\mathnormal{L}_{\mathnormal{j}}[\mathnormal{a}_{\mathnormal{y}}] = \mathnormal{L}_{\mathnormal{j}}[\mathnormal{a}_{\mathnormal{e}}]\mathnormal{R}_{\mathnormal{j}}(\mathnormal{k}_{\mathnormal{y}})\end{math}.{ }Hence{ }on{ }ramified{ }inputs
\begin{displaymath}
 \mathnormal{R}_{\mathnormal{j}+1}(\mathnormal{u}_{\mathnormal{j}+1})\mathnormal{L}_{\mathnormal{j}}[\mathnormal{c}_{\mathnormal{e}}]
 = \mathcal{F}_{\mathnormal{j}+1} \mathnormal{B}'_{\mathnormal{j}} = \gamma_{\mathnormal{j}} \mathnormal{B}'_{\mathnormal{j}}\mathcal{F}_{\mathnormal{j}} .
\end{displaymath}
The{ }central{ }actions{ }commute{ }with{ }\begin{math}\mathcal{F}_{\mathnormal{j}}\end{math}{ }and{ }intertwine
through{ }\begin{math}\mathnormal{B}'_{\mathnormal{j}}\end{math},{ }as{ }simultaneous{ }central{ }changes{ }leave{ }the{ }matrix
argument{ }fixed.{ }Thus{ }the{ }identity{ }can{ }be{ }iterated.

Removing{ }the{ }two{ }diagonals{ }of{ }the{ }glued{ }function{ }by{ }raw{ }covariance
gives{ }the{ }scalar
\begin{displaymath}
   \chi_{\mathnormal{j},\mathnormal{n}_{\mathnormal{j}+1}}(\mathnormal{d}_{\mathnormal{j}})\chi_{\mathnormal{j}+1,\mathnormal{n}_{\mathnormal{j}+1}}(\mathnormal{d}'_{\mathnormal{j}+2}).
\end{displaymath}
The{ }intermediate{ }\begin{math}\mathnormal{d}_{\mathnormal{j}+1}\end{math}{ }translations{ }cancel.{ }At{ }the{ }outgoing{ }end
\begin{math}(\mathnormal{d}'_{\mathnormal{j}+2})^{-1} = \mathnormal{u}_{\mathnormal{j}+2}\mathnormal{d}_{\mathnormal{j}+2}\end{math},{ }leaving
\begin{displaymath}
 \mathnormal{R}_{\mathnormal{j}+2}(\mathnormal{u}_{\mathnormal{j}+2})\sum_{\mathnormal{z}} \mathnormal{L}_{\mathnormal{j}+1}[\mathnormal{c}_{\mathnormal{z}}]\mathnormal{L}_{\mathnormal{j}}[\mathnormal{b}_{\mathnormal{z}}].
\end{displaymath}
If{ }any{ }whole{ }vector{ }component{ }\begin{math}\mathnormal{z}_{\mathnormal{w}}\end{math}{ }vanishes,{ }\begin{math}\mathnormal{b}_{\mathnormal{z}}\end{math}{ }itself{ }is
invariant{ }under{ }that{ }central{ }unit{ }and{ }the{ }term{ }vanishes.{ }Otherwise
choose{ }a{ }compact{ }\begin{math}\mathnormal{k}\end{math}{ }with{ }\begin{math}ke = \mathnormal{z}\end{math}{ }modulo{ }\begin{math}\mathnormal{N}\end{math}.{ }Then{ }\begin{math}\mathnormal{L}_{\mathnormal{j}}[\mathnormal{b}_{\mathnormal{z}}]\end{math}
equals{ }\begin{math}\mathnormal{R}_{\mathnormal{j}+1}(\mathnormal{k})\mathnormal{B}'_{\mathnormal{j}}\end{math}{ }and{ }\begin{math}\mathnormal{L}_{\mathnormal{j}+1}[\mathnormal{c}_{\mathnormal{z}}]\mathnormal{R}_{\mathnormal{j}+1}(\mathnormal{k})\end{math}{ }equals
\begin{math}\mathnormal{L}_{\mathnormal{j}+1}[\mathnormal{c}_{\mathnormal{e}}]\end{math}.{ }There{ }are{ }\begin{math}(\mathnormal{N}^{\mathnormal{n}_{\mathnormal{j}+1}}-1)^{\mathnormal{f}}\end{math}{ }such{ }choices{ }of
the{ }vector{ }\begin{math}\mathnormal{z}\end{math}.{ }Thus{ }up{ }to{ }an{ }integer{ }factor{ }the{ }displayed{ }map{ }is
\begin{math}\mathcal{F}_{\mathnormal{j}+2}\mathnormal{B}'_{\mathnormal{j}+1}\mathnormal{B}'_{\mathnormal{j}}\end{math}.{ }Moving{ }the{ }Fourier{ }factors{ }to{ }the
source{ }proves{ }by{ }induction{ }that{ }the{ }whole{ }composition{ }is{ }a{ }scalar
times{ }\begin{math}\mathnormal{B}'_{\mathnormal{m}-1}\cdots \mathnormal{B}'_{0}\mathcal{F}_{0}^{\mathnormal{m}/2}\end{math}.

For{ }each{ }place{ }exactly{ }one{ }of{ }the{ }two{ }determinants{ }in{ }this{ }scalar
is{ }\begin{math}\mathnormal{N}\end{math}.{ }To{ }read{ }its{ }algebraic{ }character,{ }raise{ }the{ }uniformizer{ }idele
to{ }a{ }ray{ }class{ }exponent{ }and{ }write{ }it{ }as{ }a{ }principal{ }idele{ }times
units{ }in{ }the{ }kernel{ }of{ }the{ }finite{ }character.{ }The{ }generator{ }has
valuation{ }that{ }exponent{ }at{ }the{ }selected{ }prime{ }and{ }zero{ }at{ }the
others.{ }Evaluating{ }its{ }infinity{ }monomial{ }and{ }dividing{ }by{ }the
exponent{ }gives{ }the{ }signed{ }weight,{ }bounded{ }by{ }\begin{math}2\mathnormal{b}\end{math}{ }at{ }every{ }place.
The{ }absolute-value{ }powers{ }have{ }nonnegative{ }\begin{math}\mathnormal{N}\end{math}-valuation.
The{ }scalar{ }for{ }one{ }pair{ }has{ }norm{ }at{ }most{ }\begin{math}\mathnormal{N}^{2fb}\end{math},{ }so{ }the
product{ }including{ }counts{ }and{ }the{ }\begin{math}\gamma_{\mathnormal{j}}\end{math}{ }has{ }norm{ }at{ }most
\begin{math}\mathnormal{N}^{mfb} \leq \mathnormal{N}^{2mfb}\end{math}.

For{ }\begin{math}\mathnormal{B}'_{\mathnormal{j}}\end{math},{ }Fourier{ }inversion{ }on{ }\begin{math}fn_{\mathnormal{j}}\mathnormal{n}_{\mathnormal{j}+1}\end{math}{ }entries{ }has
denominator{ }\begin{math}\mathnormal{N}^{fn_{\mathnormal{j}}\mathnormal{n}_{\mathnormal{j}+1}}\end{math},{ }with{ }numerators{ }sums{ }of{ }roots{ }of
unity.{ }Even{ }clearing{ }its{ }square{ }costs{ }at{ }most{ }\begin{math}\mathnormal{N}^{fb}\end{math}.{ }Projecting
the{ }translated{ }data{ }onto{ }the{ }integral{ }box{ }first{ }discards{ }terms
outside{ }the{ }box.{ }The{ }dual{ }characters{ }on{ }the{ }box{ }translate{ }that
vacuum{ }in{ }the{ }opposite{ }half,{ }with{ }at{ }most{ }simple{ }poles{ }at
\begin{math}\overline{\mathnormal{P}_{\mathnormal{N}}}\end{math}.{ }All{ }these{ }places{ }lie{ }over{ }the{ }prime{ }of{ }\begin{math}\mathnormal{K}\end{math}
induced{ }by{ }\begin{math}\mathnormal{j}_{\mathnormal{N}}\end{math}.{ }Choose{ }\begin{math}\delta\end{math}{ }zero{ }there{ }and{ }one{ }at{ }its
conjugate{ }by{ }the{ }Chinese{ }remainder{ }theorem.{ }This{ }clears{ }the{ }poles
and{ }leaves{ }\begin{math}\bar{\delta}\end{math}{ }a{ }unit{ }at{ }\begin{math}\mathnormal{j}_{\mathnormal{N}}\end{math},{ }so{ }the{ }per-box{ }ratio
\begin{math}|\mathnormal{j}_{\mathnormal{N}}(\bar{\pi}_{\mathnormal{G}})/\mathnormal{j}_{\mathnormal{N}}(\bar{\delta} \mathnormal{d})|_{\mathnormal{N}}\end{math}{ }is{ }one.{ }Compact{ }stability{ }of
\begin{math}\mathnormal{b}_{\mathnormal{e}}\end{math}{ }follows{ }from{ }\begin{math}\mathnormal{B}^{-1}SAe = \mathnormal{e}\end{math}{ }if{ }and{ }only{ }if{ }\begin{math}Se = \mathnormal{e}\end{math}{ }modulo{ }\begin{math}\mathnormal{N}\end{math}
for{ }the{ }two{ }stabilizers.{ }Thus{ }the{ }standard-data{ }lattice{ }calculation
applies{ }in{ }these{ }same{ }gauges.

Finally{ }the{ }branch{ }with{ }last-coordinate{ }exponent{ }\begin{math}\mathnormal{b}_{\tau}\end{math}{ }reads
the{ }inverse{ }\begin{math}\mathnormal{d}_{\mathnormal{m}}\end{math}-shift{ }as{ }\begin{math}\mathnormal{N}^{-\mathnormal{b}_{\tau}}\end{math}{ }precisely{ }when
\begin{math}\overline{\lambda(\tau)} \mid \pi\end{math}.{ }Since
\begin{math}\mathnormal{v}_{\mathnormal{N}}(\mathnormal{j}_{\mathnormal{N}}\Phi_{\tau}(\bar{\pi}))\end{math}{ }equals{ }the{ }indicator{ }of{ }that{ }same
condition,{ }the{ }multiplier{ }\begin{math}\prod_{\tau}\Phi_{\tau}(\bar{\pi})^{-\mathnormal{b}_{\tau}}\end{math}
already{ }occurs{ }in{ }the{ }shifted{ }gauge{ }up{ }to{ }a{ }unit.{ }The{ }remaining
branch{ }map{ }has{ }integer{ }coefficients.{ }The{ }full{ }norm{ }bound{ }is
\begin{math}\mathnormal{N}^{2mfb} (\mathnormal{N}^{fb})^{\mathnormal{m}} = \mathnormal{N}^{3mfb}\end{math}{ }on{ }the{ }recombined{ }inputs,{ }as
required{ }for{ }the{ }scalar{ }normalization.

\arithmeticsubsection{Integral germs on the marked elliptic curve}

We{ }prove{ }the{ }local{ }elliptic{ }statements{ }used{ }above.{ }We{ }work{ }inside
\begin{math}\mathbb{C}_{\mathnormal{p}}\end{math}{ }with{ }valuation{ }ring{ }\begin{math}\mathcal{O}\end{math},{ }using{ }the{ }marked
curve,{ }invariant{ }parameter{ }\begin{math}\mathnormal{z}\end{math}{ }and{ }translation{ }phases{ }of{ }Calculations~D.3-D.4.
The{ }marked{ }equation{ }and{ }its{ }differential{ }give
\begin{displaymath}
 \mathnormal{Y}_{0}^{2}+\mathnormal{a}_{1}\mathnormal{X}_{0}\mathnormal{Y}_{0} = \mathnormal{X}_{0}^{3}+\mathnormal{X}_{0},\qquad
 \mathnormal{X}_{0}' = 2\mathnormal{Y}_{0}+\mathnormal{a}_{1}\mathnormal{X}_{0},\qquad \mathnormal{Y}_{0}' = 1+3\mathnormal{X}_{0}^{2}-\mathnormal{a}_{1}\mathnormal{Y}_{0}.
\end{displaymath}
The{ }coefficient{ }of{ }\begin{math}\mathnormal{X}_{0}\end{math}{ }in{ }the{ }local{ }equation{ }is{ }a{ }unit,{ }so
\begin{math}\mathnormal{X}_{0} \in \mathcal{O}[[\mathnormal{Y}_{0}]]\end{math},{ }and{ }\begin{math}\partial_{\mathnormal{z}}\end{math}{ }preserves{ }this{ }ring.
We{ }use{ }the{ }good{ }integral{ }model,{ }\begin{math}\theta(0) = 1\end{math},{ }and{ }the{ }height
\begin{math}\mathnormal{H} = \max(|\mathnormal{s}_{\Lambda}|_{\mathnormal{p}},|\theta|_{\mathnormal{p}})\end{math}{ }with
\begin{math}\mathnormal{H}(2\mathnormal{z}) = \mathnormal{H}(\mathnormal{z})^{4}\end{math}{ }and{ }\begin{math}|\mathnormal{A}_{\mathnormal{y}}(\mathnormal{z})|_{\mathnormal{p}}\mathnormal{H}(\mathnormal{z}+\mathnormal{y}) \leq \mathnormal{H}(\mathnormal{z})\end{math}{ }for{ }torsion
translations,{ }as{ }established{ }by{ }the{ }marked{ }cubic{ }calculation.

For{ }\begin{math}\delta \mathnormal{y} \in \Lambda\end{math},{ }\begin{math}0 \neq \delta \in \mathcal{O}_{\mathnormal{K}}\end{math},{ }write
\begin{math}\mathnormal{n}_{\delta} = \delta\bar{\delta}\end{math}.{ }The{ }multiplier{ }of
\begin{math}(\mathnormal{U}_{\mathnormal{y}}\theta)(\bar{\delta} \mathnormal{z})\end{math}{ }equals{ }that{ }of{ }\begin{math}\theta^{\mathnormal{n}_{\delta}}\end{math}.
Indeed{ }the{ }Riemann{ }form{ }scales{ }by{ }the{ }norm{ }under{ }\begin{math}\bar{\delta}\end{math},
this{ }action{ }commutes{ }with{ }\begin{math}\bar{\omega}\end{math},{ }and
\begin{math}\mathnormal{E}_{\Lambda}(\bar{\delta} \mathnormal{l},\mathnormal{y}) = \mathnormal{E}_{\Lambda}(\mathnormal{l},\delta \mathnormal{y}) \in \mathbb{Z}\end{math}.
The{ }quotient{ }\begin{math}\mathnormal{H}(\bar{\delta} \mathnormal{z})/\mathnormal{H}(\mathnormal{z})^{\mathnormal{n}_{\delta}}\end{math}{ }is{ }bounded{ }by
using{ }the{ }pole{ }bases{ }for{ }the{ }two{ }sections{ }\begin{math}\theta(\bar{\delta} \mathnormal{z})\end{math}
and{ }\begin{math}\mathnormal{s}_{\Lambda}(\bar{\delta} \mathnormal{z})^{2}\end{math},{ }of{ }degrees{ }\begin{math}\mathnormal{n}_{\delta},2\mathnormal{n}_{\delta}\end{math}.
Specifically,{ }each{ }basis{ }element{ }of{ }degree{ }\begin{math}\mathnormal{k}\end{math}{ }is{ }a{ }monomial{ }of
weighted{ }degree{ }\begin{math}\mathnormal{k}\end{math}{ }in{ }\begin{math}\theta,\mathnormal{s}_{\Lambda}^{2},\mathnormal{Y}_{0}\theta^{3}\end{math},{ }and{ }the
last{ }has{ }size{ }at{ }most{ }\begin{math}\mathnormal{H}^{3}\end{math}{ }by{ }the{ }cubic.{ }The{ }supremum{ }of{ }the
positive{ }ratio{ }equals{ }its{ }fourth{ }power{ }by{ }doubling{ }and{ }surjectivity,
hence{ }equals{ }one.{ }Thus{ }\begin{math}|(\mathnormal{U}_{\mathnormal{y}}\theta)(\bar{\delta} \mathnormal{z})|_{\mathnormal{p}} \leq
\mathnormal{H}(\mathnormal{z})^{\mathnormal{n}_{\delta}}\end{math}.

Write{ }the{ }quotient{ }by{ }\begin{math}\theta^{\mathnormal{n}_{\delta}}\end{math}{ }in{ }the{ }pole{ }basis{ }as
\begin{math}\mathnormal{P}(\mathnormal{X}_{0})+\mathnormal{Y}_{0}\mathnormal{Q}(\mathnormal{X}_{0})\end{math}.{ }For{ }any{ }integral{ }\begin{math}\mathnormal{x}\end{math}{ }outside{ }the{ }residue
zeros{ }of{ }\begin{math}4\mathnormal{x}^{3}+\mathnormal{a}_{1}^{2}\mathnormal{x}^{2}+4\mathnormal{x}\end{math}{ }the{ }two{ }roots{ }for{ }\begin{math}\mathnormal{Y}_{0}\end{math}{ }are{ }integral
and{ }differ{ }by{ }a{ }unit.{ }These{ }tests{ }can{ }even{ }be{ }made{ }on{ }algebraic
points,{ }since{ }the{ }algebraic{ }closure{ }of{ }the{ }prime{ }field{ }in{ }the
residue{ }field{ }is{ }infinite.{ }The{ }excluded{ }polynomial{ }is{ }nonzero
also{ }at{ }\begin{math}2\end{math}{ }by{ }the{ }unit{ }discriminant.{ }As{ }\begin{math}\mathnormal{X}_{0} = \mathnormal{s}_{\Lambda}^{2}/\theta^{2}\end{math},
both{ }evaluations{ }have{ }\begin{math}\mathnormal{H}/|\theta|_{\mathnormal{p}} = 1\end{math}.{ }Subtracting{ }gives{ }integral
\begin{math}\mathnormal{Q}(\mathnormal{x})\end{math},{ }then{ }integral{ }\begin{math}\mathnormal{P}(\mathnormal{x})\end{math}.{ }Dividing{ }either{ }polynomial{ }by{ }a
coefficient{ }of{ }least{ }valuation{ }and{ }reducing{ }at{ }a{ }point{ }outside
its{ }finitely{ }many{ }residue{ }roots{ }proves{ }that{ }every{ }coefficient{ }is{ }integral.
This{ }yields{ }(D.10),
\[
 \NumberedFormula{(\mathnormal{U}_{\mathnormal{y}}\theta)(\bar{\delta} \mathnormal{z}) = \theta(\mathnormal{z})^{\mathnormal{n}_{\delta}} \mathnormal{G}_{\delta,\mathnormal{y}}(\mathnormal{z}),
             \qquad \mathnormal{G}_{\delta,\mathnormal{y}} \in \mathcal{O}[[\mathnormal{Y}_{0}]].}\tag{D.10}
\]
When{ }the{ }quotient{ }is{ }even,{ }inversion{ }sends{ }\begin{math}\mathnormal{Y}_{0}\end{math}{ }to
\begin{math}-\mathnormal{Y}_{0}-\mathnormal{a}_{1}\mathnormal{X}_{0}\end{math},{ }hence{ }\begin{math}\mathnormal{Q} = 0\end{math}{ }and{ }\begin{math}\deg \mathnormal{P} \leq \mathnormal{n}_{\delta}/2\end{math}.
Put{ }\begin{math}\mathnormal{L} = -\log\theta\end{math},{ }so{ }\begin{math}\mathnormal{L}(0) = \mathnormal{L}'(0) = 0\end{math}{ }and
\begin{math}\mathnormal{L}'' = \mathnormal{L}_{2}+\mathnormal{X}_{0}\end{math}{ }by{ }the{ }sigma{ }logarithmic{ }derivative.
At{ }\begin{math}\mathnormal{y} = 0\end{math}{ }take{ }\begin{math}\delta = \bar{\mathnormal{a}}\end{math},{ }then{ }differentiate{ }the{ }integral
logarithmic{ }derivative{ }of{ }the{ }quotient{ }at{ }zero.{ }This{ }gives
\begin{math}(\mathnormal{a}\bar{\mathnormal{a}}-\mathnormal{a}^{2})\mathnormal{L}_{2} \in \mathcal{O}\end{math}.
Subtracting{ }the{ }two{ }cases{ }\begin{math}\mathnormal{a} = \omega,\bar{\omega}\end{math}{ }gives
\begin{math}\sqrt{-\mathnormal{d}}\mathnormal{L}_{2} \in \mathcal{O}\end{math}.

\paragraph{The local multiplication law.}
Translate{ }the{ }marked{ }chart{ }to{ }the{ }origin.{ }CM{ }endomorphisms{ }extend
over{ }a{ }finite{ }extension{ }with{ }good{ }reduction{ }by{ }the{ }N\'eron{ }mapping
property{ }for{ }abelian{ }schemes{ }(Bosch,{ }L\"utkebohmert{ }and{ }Raynaud,
\emph{N\'eron Models}, 1990, sections 1.2 and 1.4, Proposition 2 [\bref{20}]). For this use one can
also{ }argue{ }directly.{ }Properness{ }extends{ }the{ }generic{ }morphism{ }at
the{ }generic{ }point{ }of{ }the{ }special{ }fibre,{ }hence{ }on{ }an{ }open{ }subset
meeting{ }it{ }densely.{ }For{ }a{ }geometric{ }special{ }point{ }\begin{math}\mathnormal{x}\end{math},{ }choose{ }\begin{math}\mathnormal{y}\end{math}
in{ }this{ }open{ }fibre{ }with{ }\begin{math}\mathnormal{x}+\mathnormal{y}\end{math}{ }there{ }too,{ }and{ }lift{ }\begin{math}\mathnormal{y}\end{math}{ }to{ }a{ }section
after{ }an{ }unramified{ }extension{ }by{ }smoothness.{ }Near{ }\begin{math}\mathnormal{x}\end{math}{ }use{ }the
difference{ }of{ }the{ }morphism{ }at{ }the{ }translated{ }argument{ }and{ }at{ }this
section.{ }It{ }agrees{ }generically{ }by{ }additivity.{ }The{ }extensions{ }glue
and{ }descend{ }by{ }uniqueness.{ }The{ }degree{ }is{ }preserved{ }since{ }the{ }degree
of{ }the{ }pullback{ }of{ }the{ }origin{ }bundle{ }on{ }fibres{ }is{ }constant{ }in{ }a
smooth{ }proper{ }family{ }of{ }curves,{ }by{ }constancy{ }of{ }the{ }Euler
characteristic{ }and{ }Riemann-Roch.

The{ }endomorphism{ }in{ }the{ }invariant{ }coordinate{ }is{ }\begin{math}\mathnormal{z} \mapsto az\end{math}.
Each{ }coefficient{ }of{ }\begin{math}\mathnormal{Y}_{0}(az(\mathnormal{Y}_{0}))\end{math}{ }is{ }polynomial{ }in{ }\begin{math}\mathnormal{a}\end{math},{ }so{ }limits
extend{ }the{ }integral{ }action{ }to{ }the{ }chosen{ }local{ }integer{ }ring.
At{ }the{ }ramified{ }prime{ }\begin{math}\pi_{0} = \sqrt{-\mathnormal{d}}\end{math}{ }has{ }degree{ }\begin{math}\mathnormal{p}\end{math}{ }and{ }zero
differential{ }in{ }the{ }residue{ }field,{ }hence{ }initial{ }formal{ }degree{ }\begin{math}\mathnormal{p}\end{math}.
At{ }an{ }inert{ }prime{ }ordinary{ }reduction{ }would{ }give{ }a{ }unital{ }action
of{ }\begin{math}\mathbb{F}_{\mathnormal{p}^{2}}\end{math}{ }on{ }the{ }geometric{ }\begin{math}\mathnormal{p}\end{math}-torsion{ }of{ }order{ }\begin{math}\mathnormal{p}\end{math},
impossible{ }since{ }its{ }endomorphism{ }ring{ }is{ }\begin{math}\mathbb{F}_{\mathnormal{p}}\end{math}.
Indeed{ }the{ }separable{ }degree{ }of{ }\begin{math}[\mathnormal{p}]\end{math}{ }divides{ }\begin{math}\mathnormal{p}\end{math},{ }since{ }its{ }total
degree{ }is{ }\begin{math}\mathnormal{p}^{2}\end{math}{ }and{ }its{ }differential{ }vanishes.{ }It{ }must{ }therefore
be{ }one{ }at{ }the{ }inert{ }prime.{ }The{ }formal{ }initial{ }degree{ }of{ }\begin{math}[\mathnormal{p}]\end{math}{ }is
then{ }\begin{math}\mathnormal{p}^{2}\end{math},{ }since{ }the{ }local{ }degree{ }at{ }the{ }origin{ }of{ }an{ }isogeny{ }is
its{ }inseparable{ }degree.

\paragraph{Computing the leading exponential.}
For{ }the{ }nonsplit{ }primes{ }take{ }\begin{math}\pi_{0} = \mathnormal{p}\end{math}{ }in{ }the{ }inert{ }case,{ }and
the{ }above{ }\begin{math}\pi_{0}\end{math}{ }at{ }\begin{math}\mathnormal{p} = \mathnormal{d}\end{math}.{ }Set
\begin{displaymath}
 \mathnormal{q}_{0} = \mathnormal{p}^{\mathnormal{k}_{\mathnormal{p}}} = \pi_{0}\bar{\pi}_{0},\quad \mathnormal{Q} = \mathnormal{q}_{0}-1,\quad
 \omega_{\mathnormal{p}} = \mathnormal{v}_{\mathnormal{p}}(\pi_{0}),\qquad
 \mathnormal{T}(\mathnormal{z}) = \mathnormal{Q}^{-1}\sum_{\zeta^{\mathnormal{Q}} = 1}\zeta^{-1}\mathnormal{Y}_{0}(\zeta \mathnormal{z}).
\end{displaymath}
Then{ }\begin{math}\mathnormal{T}\end{math}{ }is{ }an{ }integral{ }change{ }from{ }\begin{math}\mathnormal{Y}_{0}\end{math}{ }with{ }unit{ }derivative.
The{ }rotations{ }are{ }local{ }CM{ }units,{ }with{ }norm{ }\begin{math}\zeta^{\mathnormal{p}+1}\end{math},
also{ }in{ }the{ }ramified{ }case{ }where{ }\begin{math}\zeta^{\mathnormal{p}-1} = 1\end{math}.
Both{ }\begin{math}\mathnormal{T}(\mathnormal{z})\end{math}{ }and{ }its{ }inverse{ }\begin{math}\mathnormal{Z}(\mathnormal{T})\end{math}{ }in{ }characteristic{ }zero{ }have
only{ }degrees{ }\begin{math}1 \bmod \mathnormal{Q}\end{math}{ }and{ }linear{ }coefficient{ }one.{ }The{ }coefficient
of{ }\begin{math}\mathnormal{T}^{\mathnormal{q}_{0}}\end{math}{ }in{ }\begin{math}\mathnormal{T}(\pi_{0}\mathnormal{Z}(\mathnormal{T}))\end{math}{ }is
\begin{math}(\pi_{0}-\pi_{0}^{\mathnormal{q}_{0}})[\mathnormal{T}^{\mathnormal{q}_{0}}]\mathnormal{Z}\end{math},{ }a{ }unit{ }by{ }the{ }formal{ }initial
degree.{ }Choose{ }\begin{math}\pi_{*}^{\mathnormal{Q}} = -1/[\mathnormal{T}^{\mathnormal{q}_{0}}]\mathnormal{Z}\end{math}{ }and{ }set{ }\begin{math}\xi = \pi_{*}^{\mathnormal{Q}}\end{math}.
Thus{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\xi) = \omega_{\mathnormal{p}}\end{math}.{ }The{ }derivative{ }\begin{math}\mathnormal{Z}'\end{math}{ }is{ }integral{ }as{ }the
reciprocal{ }of{ }\begin{math}\partial_{\mathnormal{z}} \mathnormal{T}\end{math}{ }in{ }the{ }\begin{math}\mathnormal{T}\end{math}-chart.{ }In{ }degree{ }\begin{math}1+jQ\end{math},
\begin{math}\mathnormal{j}\geq2\end{math},{ }the{ }scaled{ }inverse{ }\begin{math}\pi_{*}^{-1}\mathnormal{Z}(\pi_{*}\mathnormal{X})\end{math}{ }has{ }coefficient
of{ }valuation{ }at{ }least{ }\begin{math}\mathnormal{j}\omega_{\mathnormal{p}}-\mathnormal{v}_{\mathnormal{p}}(1+jQ) \geq \omega_{\mathnormal{p}}\end{math}.
Indeed{ }\begin{math}\mathnormal{p}\geq11\end{math},{ }and{ }for{ }\begin{math}2 \leq \mathnormal{j}\leq4\end{math}{ }the{ }integer{ }\begin{math}1+\mathnormal{j}\mathnormal{Q}\equiv1-\mathnormal{j}\pmod{\mathnormal{p}}\end{math}{ }is{ }prime{ }to{ }\begin{math}\mathnormal{p}\end{math}.
For{ }\begin{math}\mathnormal{j}\geq5\end{math}{ }use{ }\begin{math}1+jQ < \mathnormal{p}^{(\mathnormal{j}-1)\omega_{\mathnormal{p}}}\end{math},{ }true{ }at{ }five{ }and{ }preserved
on{ }increasing{ }\begin{math}\mathnormal{j}\end{math}.{ }Inverting{ }the{ }resulting{ }series
\begin{math}\mathnormal{X}-\mathnormal{X}^{\mathnormal{q}_{0}} \bmod \xi\end{math}{ }gives{ }integral
\begin{displaymath}
        \mathnormal{S}(\mathnormal{X}) = \mathnormal{T}(\pi_{*} \mathnormal{X})/\pi_{*},\qquad \mathnormal{S}-\mathnormal{S}^{\mathnormal{q}_{0}} \equiv \mathnormal{X} \pmod{\xi}.
\end{displaymath}

Let{ }\begin{math}\mathnormal{L}^{\flat}\end{math}{ }retain{ }the{ }degrees{ }\begin{math}\mathnormal{p}+1 \bmod \mathnormal{Q}\end{math}{ }of{ }\begin{math}\mathnormal{L}\end{math}.
By{ }(D.10){ }the{ }series{ }\begin{math}\exp(\mathnormal{a}\bar{\mathnormal{a}}\mathnormal{L}-\mathnormal{L}(az))\end{math}{ }are{ }integral{ }units
in{ }the{ }\begin{math}\mathnormal{T}\end{math}-chart.{ }Pass{ }coefficientwise{ }to{ }\begin{math}\mathnormal{a} = \zeta\end{math}{ }and{ }raise
each{ }to{ }\begin{math}-\zeta^{-(\mathnormal{p}+1)}/\mathnormal{Q} \in \mathbb{Z}_{\mathnormal{p}}\end{math}.{ }The{ }binomial{ }series
is{ }integral,{ }as{ }follows{ }by{ }approximating{ }the{ }exponent{ }by{ }nonnegative
integers.{ }Multiplication{ }over{ }\begin{math}\zeta\end{math}{ }gives{ }an{ }integral{ }unit
\begin{math}\mathnormal{W}_{0} = \exp(\mathnormal{L}^{\flat}-\mathnormal{L})\end{math}.

The{ }even{ }quotient{ }for{ }\begin{math}\theta(\pi_{0} \mathnormal{z})\end{math}{ }is{ }a{ }polynomial
\begin{math}\mathnormal{R}(\mathnormal{X}_{0}) = \exp(\mathnormal{q}_{0}\mathnormal{L}-\mathnormal{L}(\pi_{0} \mathnormal{z}))\end{math}{ }of{ }degree{ }\begin{math}< \mathnormal{q}_{0}/2\end{math}.{ }For
\begin{math}2 \leq \mathnormal{n} < \mathnormal{q}_{0}\end{math}{ }the{ }factor{ }\begin{math}\mathnormal{q}_{0}-\pi_{0}^{\mathnormal{n}}\end{math}{ }has{ }valuation{ }at{ }least
\begin{math}2\omega_{\mathnormal{p}}\end{math}.{ }At{ }\begin{math}\mathnormal{n} = 2\end{math}{ }use{ }the{ }bound{ }for{ }\begin{math}\mathnormal{L}_{2}\end{math},{ }and{ }at{ }\begin{math}\mathnormal{n}\geq3\end{math}
use{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{n}(\mathnormal{n}-1)) \leq \omega_{\mathnormal{p}}\end{math}{ }and{ }integrality{ }of{ }\begin{math}\mathnormal{X}_{0}\end{math}{ }in
degrees{ }\begin{math}< \mathnormal{q}_{0}\end{math}{ }in{ }\begin{math}\mathnormal{z}\end{math},{ }since{ }\begin{math}\mathnormal{T}(\mathnormal{z}) = \mathnormal{z}+\mathnormal{O}(\mathnormal{z}^{\mathnormal{q}_{0}})\end{math}.
Thus{ }these{ }coefficients{ }of{ }the{ }logarithm{ }have{ }valuation
\begin{math}\geq \omega_{\mathnormal{p}}\end{math}.{ }Legendre's{ }bound
\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{s}!) \leq (\mathnormal{s}-1)/(\mathnormal{p}-1)\end{math}{ }gives{ }the{ }same{ }for{ }the{ }exponential
minus{ }one.{ }Reading{ }degrees{ }\begin{math}2\mathnormal{j} < \mathnormal{q}_{0}\end{math}{ }in{ }order,{ }with
\begin{math}\mathnormal{X}_{0} = \mathnormal{z}^{2}+\cdots\end{math},{ }gives{ }coefficientwise
\begin{math}\mathnormal{R}-1 \in \pi_{0}\mathcal{O}[\mathnormal{X}_{0}]\end{math}.{ }Therefore{ }its{ }logarithm{ }in{ }\begin{math}\mathnormal{T}\end{math}
belongs{ }to{ }\begin{math}\pi_{0}\mathcal{O}[[\mathnormal{T}]]\end{math}.{ }Projecting{ }by{ }rotation{ }gives
\begin{displaymath}
 \mathnormal{q}_{0}\mathnormal{L}^{\flat}-\mathnormal{L}^{\flat}(\pi_{0}\mathnormal{z}) =
   \pi_{0} \mathnormal{T}^{\mathnormal{g}}(\lambda+\mathnormal{T}^{\mathnormal{Q}} \mathnormal{H}_{1}(\mathnormal{T})),\qquad
 \mathnormal{g} =\begin{cases}\mathnormal{p}+1&\text{inert},\\2&\text{ramified},\end{cases}
\end{displaymath}
where{ }\begin{math}\lambda,\mathnormal{H}_{1}\end{math}{ }are{ }integral.{ }Put
\begin{math}\mathnormal{c}_{\pi} = \pi_{*}^{\mathnormal{p}+1}/\mathnormal{p}\end{math}{ }and{ }\begin{math}\Xi = -\mathnormal{L}^{\flat}(\pi_{*} \mathnormal{X})/\mathnormal{c}_{\pi}\end{math}.
Dividing{ }by{ }\begin{math}-\mathnormal{q}_{0} \mathnormal{c}_{\pi}\end{math}{ }after{ }substituting{ }\begin{math}\mathnormal{z} = \pi_{*}\mathnormal{X}\end{math}{ }shows
\begin{displaymath}
 (1-\pi_{0}^{\mathnormal{n}}/\mathnormal{q}_{0})[\mathnormal{X}^{\mathnormal{n}}]\Xi
   \equiv \lambda_{\mathnormal{p}}[\mathnormal{X}^{\mathnormal{n}}]\mathnormal{S}^{\mathnormal{g}} \pmod{\xi},\qquad
 \lambda_{\mathnormal{p}} = -\pi_{0}\pi_{*}^{\mathnormal{g}}\lambda/(\mathnormal{q}_{0}\mathnormal{c}_{\pi}).
\end{displaymath}
The{ }scalar{ }multiplying{ }\begin{math}\lambda\end{math}{ }is{ }a{ }unit.{ }For{ }\begin{math}\mathnormal{n}\geq3\end{math}{ }the
left{ }multiplier{ }is{ }one{ }modulo{ }\begin{math}\xi\end{math}.{ }The{ }constant{ }and{ }linear
terms{ }vanish{ }and{ }the{ }quadratic{ }term{ }occurs{ }only{ }at{ }\begin{math}\mathnormal{d}\end{math},{ }where
the{ }multiplier{ }is{ }two.{ }This{ }proves{ }integrality{ }and{ }(D.11),
\[
 \NumberedFormula{\Xi \equiv \lambda_{\mathnormal{p}}
 \begin{cases}\mathnormal{S}^{\mathnormal{p}+1}&\text{inert},\\
 \mathnormal{S}^{2}-\mathnormal{X}^{2}/2&\text{ramified}\end{cases}\pmod{\xi}.}\tag{D.11}
\]
For{ }the{ }inert{ }unit{ }assertion{ }let{ }\begin{math}\mathnormal{h}_{\mathnormal{j}} = [\mathnormal{z}^{\mathnormal{p}-1}]\mathnormal{X}_{0}^{\mathnormal{j}}\end{math}.
Taking{ }the{ }same{ }coefficient{ }of{ }\begin{math}(\mathnormal{X}_{0}^{\mathnormal{j}} \mathnormal{X}_{0}')'\end{math}{ }gives{ }zero{ }modulo
\begin{math}\mathnormal{p}\end{math}{ }by{ }integrality{ }through{ }degree{ }\begin{math}\mathnormal{p}+1\end{math}.{ }The{ }cubic{ }gives
\begin{math}(4\mathnormal{j}+6)\mathnormal{h}_{\mathnormal{j}+2}+(\mathnormal{j}+1)\mathnormal{a}_{1}^{2}\mathnormal{h}_{\mathnormal{j}+1}+(4\mathnormal{j}+2)\mathnormal{h}_{\mathnormal{j}} = 0\end{math}{ }on{ }reduction.
If{ }\begin{math}\mathnormal{h}_{1} = 0\end{math}{ }there,{ }then{ }\begin{math}\mathnormal{h}_{0} = 0\end{math}{ }and{ }the{ }recurrence{ }through
\begin{math}\mathnormal{j} = (\mathnormal{p}-5)/2\end{math}{ }contradicts{ }\begin{math}\mathnormal{h}_{(\mathnormal{p}-1)/2} = 1\end{math},{ }since{ }\begin{math}4\mathnormal{j}+6\end{math}{ }is{ }even
and{ }strictly{ }between{ }zero{ }and{ }\begin{math}2\mathnormal{p}\end{math}.{ }But
\begin{math}[\mathnormal{X}^{\mathnormal{p}+1}]\Xi = -\mathnormal{h}_{1}/(\mathnormal{p}+1)\end{math},{ }proving{ }the{ }assertion.

For{ }\begin{math}ny \in \Lambda\end{math},{ }\begin{math}\mathnormal{p} \nmid \mathnormal{n}\end{math},{ }use{ }(D.10){ }at{ }\begin{math}\pi_{*}\mathnormal{X}/\mathnormal{n}\end{math}.
Replacing{ }\begin{math}\theta\end{math}{ }by{ }\begin{math}\mathnormal{W}_{0}\exp(-\mathnormal{L}^{\flat})\end{math}{ }gives
\begin{displaymath}
  (\mathnormal{U}_{\mathnormal{y}}\theta)(\pi_{*}\mathnormal{X}) = \mathnormal{V}_{\mathnormal{y}}(\mathnormal{X}/\mathnormal{n})
                 \exp\!\big(\mathnormal{n}^{2}\mathnormal{c}_{\pi}\Xi(\mathnormal{X}/\mathnormal{n})\big),
 \qquad \mathnormal{V}_{\mathnormal{y}} \in \mathcal{O}[[\mathnormal{X}]].
\end{displaymath}
Here{ }\begin{math}\mathnormal{T}(\pi_{*}\mathnormal{X}) = \pi_{*}\mathnormal{S}(\mathnormal{X})\end{math}{ }makes{ }both{ }the{ }quotient{ }and{ }the
\begin{math}\mathnormal{W}_{0}\end{math}{ }factor{ }integral,{ }and{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{n}^{2} \mathnormal{c}_{\pi}) = 1/(\mathnormal{p}-1)-\omega_{\mathnormal{p}}\end{math}.
The{ }integer{ }\begin{math}\mathnormal{n}\end{math}{ }can{ }be{ }common{ }to{ }any{ }finite{ }collection{ }of{ }such
arguments.

Note directly how the valuation \begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{n}^{2}\mathnormal{c}_{\pi})=1/(\mathnormal{p}-1)-\omega_{\mathnormal{p}}\end{math} coincides in the inert case (\begin{math}\chi_{\mathnormal{d}}(\mathnormal{p})=-1\end{math}, \begin{math}\omega_{\mathnormal{p}}=1/(\mathnormal{p}^{2}-1)\end{math}) with the Honda-Lubin-Tate height-two slope \begin{math}\gamma_{\mathnormal{p}}=\mathnormal{p}/(\mathnormal{p}^{2}-1)\end{math} and base-\begin{math}\mathnormal{p}^{2}\end{math} integer digit valuation \begin{math}\mathcal{D}_{\mathnormal{p}}(\mathnormal{w})\end{math} derived in the opening roadmap of this appendix [\bref{64}, \bref{50}]: adding \begin{math}\omega_{\mathnormal{p}}=1/(\mathnormal{p}^{2}-1)\end{math} and \begin{math}\gamma_{\mathnormal{p}}=\mathnormal{p}/(\mathnormal{p}^{2}-1)\end{math} recovers \begin{math}1/(\mathnormal{p}-1)\end{math}, and doubling for sesquilinear Gram norms yields \begin{math}2\mathnormal{p}/(\mathnormal{p}^{2}-1)=\sum_{\mathnormal{a}\ \mathrm{odd}}(1-\chi_{\mathnormal{d}}(\mathnormal{p}^{\mathnormal{a}}))\mathnormal{p}^{-\mathnormal{a}}\end{math} for every inert prime \begin{math}\mathnormal{p}\geq11\end{math}.

\arithmeticsubsection{A frame with unit denominator and the original vacuum}

Write{ }\begin{math}\nu = \mathnormal{N}_{1}\end{math},{ }\begin{math}\zeta = \zeta_{\nu}\end{math},
\begin{math}\mathfrak{a}_{0} = \mathnormal{E} \cap \alpha\widehat{\mathcal{O}}_{\mathnormal{E}}\end{math}{ }and
\begin{math}\mathnormal{s}_{1} = \mathnormal{s}_{0}/\mathnormal{u}_{0}\end{math}{ }in{ }the{ }period{ }normalization{ }in{ }D.3.2.
We{ }need{ }a{ }list{ }\begin{math}\mathnormal{w}_{\mathnormal{i}} \in \mathfrak{a}_{0}\end{math}{ }with
\begin{displaymath}
 \sum_{\mathnormal{i}}\Phi_{\sigma}(\mathnormal{w}_{\mathnormal{i}})\overline{\Phi_{\tau}(\mathnormal{w}_{\mathnormal{i}})}
     = \mathnormal{M}^{2}\mathbf{1}_{\sigma = \tau},\qquad \mathnormal{M} \in \mathbb{Z}_{> 0},\quad \mathnormal{p} \nmid \mathnormal{M}.
\end{displaymath}
For{ }\begin{math}\mathnormal{p} \nmid \nu\end{math}{ }take{ }each{ }\begin{math}\zeta^{\mathnormal{j}}\end{math},{ }\begin{math}0 \leq \mathnormal{j} < \nu\end{math},{ }exactly
\begin{math}\nu\end{math}{ }times{ }and{ }\begin{math}\mathnormal{M} = \nu\end{math}.{ }This{ }is{ }the{ }ordinary{ }finite{ }Fourier{ }sum.
For{ }\begin{math}\mathnormal{p} \mid \nu\end{math}{ }let{ }\begin{math}\mathnormal{u} = \mathnormal{v}_{\mathnormal{p}}(\nu)\end{math},{ }\begin{math}\nu' = \nu/\mathnormal{p}^{\mathnormal{u}}\end{math},{ }\begin{math}\mathnormal{r}_{0} = \nu/\mathnormal{p}\end{math},
\begin{math}\zeta_{\mathnormal{p}} = \zeta^{\mathnormal{r}_{0}}\end{math}{ }and{ }\begin{math}\mathnormal{A}_{0} = (\mathnormal{d}+1)/4 = \omega\bar{\omega}\end{math}.
Every{ }prime{ }of{ }\begin{math}\nu\end{math}{ }divides{ }\begin{math}\mathnormal{A}_{0}\end{math}.{ }Therefore{ }\begin{math}\mathnormal{z} \mapsto \mathnormal{z}+\mathnormal{A}_{0}\mathnormal{z}^{2}\end{math}
permutes{ }the{ }residue{ }ring{ }modulo{ }\begin{math}\nu\end{math}{ }by{ }factoring{ }a{ }difference.
Take{ }\begin{math}\mathnormal{z}_{0}\end{math}{ }mapping{ }to{ }\begin{math}-1\end{math},{ }\begin{math}\mathnormal{t} = \bar{\omega}+\mathnormal{A}_{0}\mathnormal{z}_{0}\end{math},{ }and
\begin{math}\mathnormal{c}_{1} = \mathnormal{t}/\mathnormal{p}^{\mathnormal{u}}\end{math}.{ }Use
\begin{displaymath}
 \mathnormal{w}_{jkh} = \zeta^{\mathnormal{j}}\big(\mathbf{1}_{\mathnormal{k} = 0}\zeta_{\mathnormal{p}}^{\mathnormal{h}}+
                         \mathnormal{c}_{1}(\zeta_{\mathnormal{p}}^{\mathnormal{h}}-\zeta_{\mathnormal{p}}^{\mathnormal{k}})\big),
 \qquad 0 \leq \mathnormal{j} < \mathnormal{r}_{0},\quad 0 \leq \mathnormal{k},\mathnormal{h} < \mathnormal{p} .
\end{displaymath}
At{ }the{ }primes{ }above{ }\begin{math}\mathnormal{p}\end{math}{ }dividing{ }\begin{math}\omega\end{math}{ }the{ }lattice{ }permits{ }a
denominator{ }of{ }valuation{ }\begin{math}\mathnormal{u}-1/(\mathnormal{p}-1)\end{math}{ }by{ }the{ }relative{ }different.
Indeed{ }the{ }prime-to-\begin{math}\mathnormal{p}\end{math}{ }cyclotomic{ }extension{ }is{ }unramified{ }and
differentiating{ }\begin{math}(\mathnormal{X}^{\mathnormal{p}^{\mathnormal{u}}}-1)/(\mathnormal{X}^{\mathnormal{p}^{\mathnormal{u}-1}}-1)\end{math}{ }at{ }a{ }primitive
root{ }gives{ }this{ }valuation.{ }The{ }difference{ }of{ }two{ }\begin{math}\mathnormal{p}\end{math}-th{ }roots
has{ }valuation{ }at{ }least{ }\begin{math}1/(\mathnormal{p}-1)\end{math}.{ }At{ }the{ }other{ }primes{ }above{ }\begin{math}\mathnormal{p}\end{math},
\begin{math}\bar{\mathnormal{t}}\end{math}{ }is{ }a{ }unit{ }and{ }\begin{math}\mathnormal{t}\bar{\mathnormal{t}} = \mathnormal{A}_{0}(\mathnormal{A}_{0}\mathnormal{z}_{0}^{2}+\mathnormal{z}_{0}+1)\end{math}{ }is{ }divisible
by{ }\begin{math}\mathnormal{p}^{\mathnormal{u}}\end{math}.{ }There{ }is{ }no{ }denominator{ }elsewhere.{ }Hence{ }the{ }list{ }is
in{ }\begin{math}\mathfrak{a}_{0}\end{math}.

In{ }the{ }inner{ }sum{ }over{ }\begin{math}\mathnormal{k},\mathnormal{h}\end{math},{ }writing{ }\begin{math}\mathnormal{z} = \Phi_{\sigma}(\zeta_{\mathnormal{p}})\end{math}
and{ }\begin{math}\mathnormal{z}' = \Phi_{\tau}(\zeta_{\mathnormal{p}})\end{math},{ }the{ }two{ }cross{ }terms{ }containing{ }one
\begin{math}\mathnormal{z}^{\mathnormal{h}}\end{math}{ }and{ }one{ }\begin{math}(\mathnormal{z}')^{-\mathnormal{k}}\end{math}{ }or{ }the{ }reverse{ }vanish{ }by{ }summation.
The{ }two{ }remaining{ }geometric{ }sums{ }vanish{ }unless{ }\begin{math}\mathnormal{z} = \mathnormal{z}'\end{math},{ }when{ }the
factor{ }is{ }\begin{math}\mathnormal{p}(1+\mathnormal{c}_{1}+\bar{\mathnormal{c}}_{1}+2pc_{1}\bar{\mathnormal{c}}_{1})\end{math}.{ }Summing{ }over{ }\begin{math}\mathnormal{j}\end{math}
removes{ }the{ }remaining{ }off-diagonal{ }terms{ }since{ }the{ }quotient{ }of
the{ }two{ }\begin{math}\nu\end{math}-th{ }roots{ }then{ }has{ }order{ }dividing{ }\begin{math}\mathnormal{r}_{0}\end{math}.
The{ }diagonal{ }is
\begin{displaymath}
 \mathnormal{M} = \nu+\nu'(1+2\mathnormal{A}_{0}\mathnormal{z}_{0})+2\mathnormal{p}(\nu')^{2}\mathnormal{t}\bar{\mathnormal{t}}/\nu .
\end{displaymath}
It{ }is{ }positive{ }by{ }the{ }original{ }sum{ }of{ }squares,{ }integral{ }by{ }the
norm{ }identity,{ }and{ }congruent{ }to{ }\begin{math}\nu'\end{math}{ }modulo{ }\begin{math}\mathnormal{p}\end{math}.{ }Repeating
the{ }list{ }\begin{math}\mathnormal{M}\end{math}{ }times{ }gives{ }the{ }desired{ }square.

For{ }each{ }matrix{ }position{ }\begin{math}\mathnormal{c}\end{math}{ }take{ }the{ }product{ }of{ }the{ }marked
sections{ }with{ }arguments
\begin{displaymath}
 \mathnormal{l}_{\mathnormal{i},\mathnormal{c}}(\mathnormal{Z}) = \frac{\Omega_{0}}{\mathnormal{M}\eta}
       \sum_{\tau}\overline{\Phi_{\tau}(\mathnormal{w}_{\mathnormal{i}})}\mathnormal{Z}_{\tau,\mathnormal{c}}.
\end{displaymath}
On{ }\begin{math}\mathnormal{M} \mathnormal{r}_{\infty}(\gamma)\end{math}{ }these{ }are{ }periods{ }since
\begin{math}\mathfrak{a}_{0}\bar{\mathfrak{a}}_{0} = \mathfrak{D}_{\mathnormal{E}/\mathnormal{K}}^{-1}\end{math}.
The{ }frame{ }identity{ }cancels{ }\begin{math}\mathnormal{M}^{2}\end{math}{ }in{ }the{ }Hermitian{ }pullback,{ }and
commutation{ }with{ }\begin{math}\bar{\omega}\end{math}{ }gives{ }the{ }vacuum{ }semicharacter.
Thus{ }the{ }product{ }is{ }a{ }section{ }\begin{math}\mathnormal{F}\end{math}{ }on{ }the{ }lattice{ }\begin{math}ML\end{math}{ }in
each{ }coordinate{ }with{ }\begin{math}\mathnormal{F}(0) = 1\end{math}.{ }Use{ }the{ }translation{ }basis{ }proved
for{ }this{ }multiplier{ }by{ }the{ }theta-group{ }argument [\bref{75}, { }Theorem{ }2].
Here{ }the{ }bundle{ }is{ }positive{ }on{ }a{ }complex{ }torus{ }and{ }its{ }polarization
is{ }separable.{ }The{ }same{ }proof{ }applies{ }to{ }\begin{math}ML\end{math}{ }since{ }its{ }dual{ }is
\begin{math}\mathnormal{M}^{-1}\mathnormal{L}\end{math}.

More{ }explicitly{ }let{ }\begin{math}\mathnormal{v}\end{math}{ }denote{ }the{ }previously{ }scaled{ }vacuum.
Write{ }\begin{math}\mathnormal{F} = \sum_{\mathnormal{t}} \mathnormal{a}_{\mathnormal{t}} \mathnormal{U}_{\mathnormal{t}} \mathnormal{v}\end{math}{ }with{ }\begin{math}\mathnormal{t}\end{math}{ }in{ }products{ }of{ }\begin{math}\mathnormal{M}^{-1}\mathnormal{L}/\mathnormal{L}\end{math},
and{ }let{ }\begin{math}\Pi\end{math}{ }average{ }the{ }translations{ }from{ }the{ }corresponding
products{ }of{ }\begin{math}\mathnormal{L}/ML\end{math}{ }normalized{ }by{ }the{ }vacuum{ }eigenvalues.
Distinct{ }summands{ }have{ }distinct{ }characters.{ }Thus
\begin{math}\Pi \mathnormal{U}_{\mathnormal{t}}^{-1}\mathnormal{F} = \mathnormal{a}_{\mathnormal{t}} \mathnormal{v}\end{math},{ }and
\begin{displaymath}
             \sum_{\mathnormal{t}} (\mathnormal{U}_{\mathnormal{t}} \mathnormal{v})(0)\,\Pi \mathnormal{U}_{\mathnormal{t}}^{-1}\mathnormal{F} = \mathnormal{F}(0)\mathnormal{v} = \mathnormal{v}.
\end{displaymath}
The{ }coefficients{ }\begin{math}(\mathnormal{U}_{\mathnormal{t}} \mathnormal{v})(0)\end{math}{ }are{ }integral{ }by{ }the{ }original{ }scaled
vacuum{ }estimate.{ }The{ }average{ }uses{ }only{ }powers{ }of{ }\begin{math}\mathnormal{M}\end{math}{ }as{ }denominators,
and{ }all{ }finite{ }phases{ }are{ }roots{ }of{ }unity.{ }This{ }expresses{ }the
\emph{same} scaled{ }vacuum{ }integrally{ }without{ }dividing{ }by{ }its{ }scale.
The{ }shifts{ }become{ }integral{ }after{ }multiplication{ }by{ }\begin{math}\mathnormal{M}\end{math}.

Now{ }allow{ }a{ }finite{ }translate{ }becoming{ }integral{ }above{ }\begin{math}\mathnormal{p}\end{math}{ }after
multiplication{ }by{ }\begin{math}\delta\end{math}.{ }For{ }each{ }term{ }in{ }this{ }expansion{ }choose
a{ }rational{ }shift{ }\begin{math}\alpha^{-1}\gamma\end{math}{ }with{ }the{ }same{ }finite{ }action
on{ }\begin{math}\mathnormal{F}\end{math},{ }by{ }local{ }constancy{ }and{ }approximation.{ }Preserve{ }the{ }open
condition{ }that{ }\begin{math}\mathnormal{M}\delta\gamma\end{math}{ }is{ }in{ }\begin{math}\mathfrak{a}_{0}\end{math}{ }locally{ }above
\begin{math}\mathnormal{p}\end{math}.{ }Clearing{ }the{ }remaining{ }denominators{ }gives
\begin{math}\mathnormal{n}'\mathnormal{M}\delta\gamma \in \mathfrak{a}_{0}\end{math}{ }with{ }\begin{math}\mathnormal{p} \nmid \mathnormal{n}'\end{math}.
The{ }rational{ }Heisenberg{ }formula{ }translates{ }the{ }elliptic{ }factors{ }by
\begin{math}\mathnormal{y} = -\Omega_{0}\mathrm{Tr}_{\mathnormal{E}/\mathnormal{K}}(\gamma\bar{\mathnormal{w}}_{\mathnormal{i}})/\mathnormal{M}\end{math}.{ }Hence
\begin{math}\mathnormal{n}\delta \mathnormal{y} \in \Lambda\end{math}{ }for{ }\begin{math}\mathnormal{n} = \mathnormal{n}'\mathnormal{M}^{2}\end{math}{ }by{ }the{ }inverse{ }different.
The{ }scale{ }\begin{math}\mathrm{per} = \mathnormal{s}_{1}\eta/\Omega_{0}\end{math}{ }gives{ }exactly{ }(D.12)
at{ }kernel{ }scale{ }\begin{math}\mathnormal{c}_{0}\,\mathrm{per}\end{math},
\[
 \NumberedFormula{\mathnormal{z}_{\tau \mathnormal{i}} = \mathnormal{j}_{\mathnormal{p}}\left(\frac{\mathnormal{c}_{0}\mathnormal{s}_{1}}{\mathnormal{M}}
                                \overline{\Phi_{\tau}(\mathnormal{w}_{\mathnormal{i}})}\right).}\tag{D.12}
\]
Here{ }\begin{math}\mathnormal{c}_{0} = \bar{\pi}_{\mathnormal{G}}\end{math}{ }in{ }the{ }short{ }lift,{ }independent{ }of{ }the{ }earlier
cycle{ }precision.{ }The{ }conjugation{ }in{ }this{ }display{ }matters{ }for
the{ }valuations{ }as{ }well{ }as{ }for{ }Frobenius.

Indeed{ }let{ }\begin{math}\alpha^{\mathnormal{t}}\end{math}{ }generate{ }the{ }ideal{ }\begin{math}(\mathnormal{a})\end{math}{ }and{ }use
\begin{math}\chi_{\mathrm{fin}}(\alpha)^{\mathnormal{t}} = \prod_{\tau \in \Phi}\Phi_{\tau}(\bar{\mathnormal{a}})\end{math}.
This{ }follows{ }from{ }the{ }principal{ }idele{ }relation{ }including{ }the
absolute-value{ }factor{ }of{ }the{ }finite{ }character.{ }With
\begin{math}\mathnormal{s}_{0}^{\mathnormal{f}} = \chi_{\mathrm{fin}}(\alpha)^{-1}\end{math}{ }and{ }\begin{math}\mathnormal{u}_{0}\end{math}{ }a{ }unit,{ }the{ }valuation
of{ }\begin{math}\mathnormal{s}_{1}\end{math}{ }is{ }the{ }negative{ }mean{ }of{ }the{ }readings{ }of{ }the{ }local{ }ideal
of{ }\begin{math}\alpha\end{math}{ }under{ }\begin{math}\mathnormal{j}_{\mathnormal{p}}\Phi_{\tau}\circ\mathrm{conj}\end{math}.{ }These{ }readings
coincide{ }because{ }they{ }all{ }lie{ }on{ }one{ }quadratic{ }side{ }and{ }the{ }local
different{ }exponent{ }is{ }constant{ }there.{ }Consequently
\begin{math}\mathnormal{j}_{\mathnormal{p}}(\mathnormal{s}_{1}\overline{\Phi_{\tau}(\mathnormal{w}_{\mathnormal{i}})})\end{math}{ }is{ }integral.{ }At{ }a{ }small
nonsplit{ }prime{ }all{ }of{ }\begin{math}\mathnormal{s}_{1},\mathnormal{c}_{0},\mathnormal{M}\end{math}{ }are{ }units{ }and{ }we{ }can{ }take
\begin{math}\delta = 1\end{math}.{ }Use{ }the{ }common{ }\begin{math}\mathnormal{n}\end{math}{ }above,{ }absorbing{ }\begin{math}1/\mathnormal{n}\end{math}{ }into{ }the
unit{ }\begin{math}\beta = \mathnormal{j}_{\mathnormal{p}}(\mathnormal{c}_{0}\mathnormal{s}_{1}/\mathnormal{M})/\mathnormal{n}\end{math}{ }in{ }the{ }frame{ }calculation.
For{ }a{ }live{ }\begin{math}\mathnormal{e}\end{math}{ }the{ }\begin{math}\mathnormal{p}^{\mathnormal{e}}\end{math}-th{ }power{ }of{ }the{ }conjugate{ }reading{ }of{ }\begin{math}\mathnormal{w}_{\mathnormal{i}}\end{math}
modulo{ }\begin{math}\xi\end{math}{ }is{ }the{ }ordinary{ }reading{ }at{ }\begin{math}[-\mathnormal{p}^{\mathnormal{e}}]\sigma\end{math}.
On{ }the{ }roots{ }of{ }unity{ }this{ }is{ }Frobenius,{ }and{ }on{ }\begin{math}\mathnormal{K}\end{math}{ }it{ }follows
from{ }odd{ }parity{ }at{ }inert{ }primes{ }or{ }\begin{math}\sqrt{-\mathnormal{d}}\equiv0 \bmod \xi\end{math}
at{ }\begin{math}\mathnormal{d}\end{math}.{ }Since{ }the{ }two{ }integer{ }rings{ }generate{ }the{ }local{ }integers,
this{ }proves{ }the{ }trace-frame{ }Frobenius{ }congruence{ }of{ }Calculation~D.6.7{ }by{ }the{ }frame{ }sum.

For{ }the{ }general{ }derivative{ }estimate{ }the{ }operator{ }\begin{math}\mathnormal{d}\,\partial_{\mathnormal{z}}\end{math}
preserves{ }\begin{math}\mathcal{O}[[\mathnormal{Y}_{0}]][\mathnormal{L}',\theta]\end{math}{ }since
\begin{math}\mathnormal{d} \mathnormal{L}_{2}\end{math}{ }is{ }integral{ }and{ }\begin{math}\theta' = -\mathnormal{L}'\theta\end{math}.{ }All{ }members{ }of{ }this
ring{ }have{ }integral{ }constant{ }term.{ }Applying{ }(D.10){ }with{ }\begin{math}\mathnormal{n}\delta\end{math}
thus{ }gives{ }integral{ }derivatives{ }at{ }zero{ }after{ }rescaling{ }by
\begin{math}\mathnormal{n}\bar{\delta} \mathnormal{d}\end{math}.{ }The{ }chain{ }rule{ }for{ }a{ }degree-\begin{math}\mathnormal{B}\end{math}{ }differential
test{ }with{ }integral{ }coefficients{ }and{ }the{ }preceding{ }integrality{ }of
the{ }linear{ }arguments{ }yield{ }the{ }norm{ }bound
\begin{math}|\mathnormal{j}_{\mathnormal{p}}(\mathnormal{c}_{0}/(\bar{\delta} \mathnormal{d}))|_{\mathnormal{p}}^{\mathnormal{B}}\end{math}.{ }This{ }gives{ }\begin{math}|1/\mathnormal{d}|_{\mathnormal{p}}^{\mathnormal{B}}\end{math}
when{ }\begin{math}\delta = \pi_{\mathnormal{G}}\end{math}.{ }The{ }special{ }choice{ }over{ }\begin{math}\mathnormal{N}\end{math}{ }was{ }given{ }above.

\arithmeticsubsection{Transport through the marked spherical operators}

Here{ }we{ }use{ }the{ }split{ }oscillator{ }action{ }and{ }the{ }integral{ }tableau
realization{ }fixed{ }in{ }the{ }earlier{ }sections.{ }Let{ }\begin{math}\mathnormal{L}_{\mathnormal{j}}\end{math}{ }now{ }denote
the{ }stage{ }lift{ }off{ }the{ }level{ }prime{ }and{ }let{ }\begin{math}\mathnormal{C}_{\mathnormal{j}}\end{math}{ }denote{ }the{ }first
\begin{math}\mathnormal{j}\end{math}{ }lifts{ }in{ }order,{ }with{ }\begin{math}\mathnormal{C}_{0} = 1\end{math}.{ }At{ }the{ }marked{ }places{ }we{ }have
computed{ }the{ }coefficients{ }on{ }each{ }spherical{ }tensor{ }separately.{ }They
are{ }the{ }same{ }for{ }all{ }the{ }tensors{ }in{ }the{ }jointly{ }invariant{ }datum.

\paragraph{Transporting the evaluations.}
Use{ }the{ }representation{ }\begin{math}\rho_{\mathnormal{p}}\end{math}{ }at{ }the{ }conjugate{ }coefficient
readings,{ }including{ }the{ }determinant{ }exponents.{ }A{ }value{ }\begin{math}\mathnormal{v}\end{math}{ }at{ }a
frame{ }\begin{math}\mathnormal{g}\end{math}{ }is{ }measured{ }by{ }the{ }ordinary{ }coordinate{ }norm{ }of
\begin{math}\rho_{\mathnormal{p}}(\mathnormal{g})^{-1}\mathnormal{v}\end{math}.{ }Rational{ }left{ }equivariance{ }cancels{ }against
the{ }left{ }frame{ }change.{ }Thus{ }for{ }an{ }unmodified{ }lift{ }the{ }Cayley
argument{ }places{ }the{ }two{ }arguments{ }simultaneously{ }in{ }the{ }local
integral{ }groups{ }above{ }\begin{math}\mathnormal{p}\end{math}.{ }For{ }a{ }finite{ }move{ }preserving{ }the{ }local
Hom{ }lattice{ }there,{ }the{ }index{ }in{ }the{ }vacuum{ }projection
in{ }D.4{ }on{ }p.~\pageref{local:vac} is{ }prime
to{ }\begin{math}\mathnormal{p}\end{math},{ }its{ }representing{ }cosets{ }are{ }integral{ }there,{ }and{ }its
intersection{ }basis{ }has{ }unit{ }determinant{ }at{ }all{ }places{ }above{ }\begin{math}\mathnormal{p}\end{math}.
The{ }principal-ideal{ }computation{ }for{ }the{ }finite{ }Weil{ }multiplier
therefore{ }gives{ }valuation{ }zero,{ }also{ }for{ }the{ }two{ }extra{ }determinant
characters.{ }Heisenberg{ }covariance{ }takes{ }\begin{math}\delta\end{math}-integral{ }shifts{ }to
\begin{math}\delta\end{math}-integral{ }shifts{ }above{ }\begin{math}\mathnormal{p}\end{math},{ }since{ }the{ }two{ }local{ }matrices
and{ }inverses{ }are{ }integral.{ }This{ }proves{ }that{ }the{ }moved{ }vacuum{ }average
belongs{ }to{ }the{ }same{ }integral{ }span{ }used{ }in{ }the{ }derivative{ }estimate.

For{ }a{ }modified{ }target{ }argument{ }\begin{math}\mathnormal{g} \mathnormal{t}\end{math},{ }write{ }the{ }product{ }of{ }the{ }local
modifications{ }as{ }\begin{math}\mathnormal{t} = \mathnormal{k}_{1}Dk_{2}\end{math}{ }with{ }integral{ }compact{ }\begin{math}\mathnormal{k}_{1},\mathnormal{k}_{2}\end{math}{ }and
the{ }marked{ }diagonal{ }\begin{math}\mathnormal{D}\end{math}.{ }There{ }is{ }a{ }way{ }to{ }keep{ }the{ }charged{ }row
indices{ }fixed{ }during{ }transport.{ }Choose{ }the{ }rational{ }left{ }change
\begin{math}\gamma\end{math}{ }so{ }\begin{math}\mathnormal{l} = \gamma gt\end{math}{ }lies{ }in{ }the{ }compact{ }and
\begin{math}Dk_{2}\mathnormal{l}^{-1}\mathnormal{D}^{-1}\end{math}{ }also{ }lies{ }in{ }it.{ }These{ }simultaneous{ }conditions
are{ }open{ }and{ }contain{ }\begin{math}\mathnormal{l} = \mathnormal{k}_{2}\end{math}.{ }Use{ }weak{ }approximation{ }at{ }all{ }places
above{ }\begin{math}\mathnormal{p}\end{math},{ }with{ }identity{ }modification{ }at{ }the{ }remaining{ }places.
The{ }target{ }value{ }computed{ }at{ }\begin{math}\mathnormal{l}\end{math}{ }is{ }given{ }by{ }a{ }standard{ }datum
as{ }just{ }proved.{ }To{ }read{ }it{ }in{ }the{ }gauge{ }at{ }the{ }original{ }\begin{math}\mathnormal{g}\end{math}{ }we
apply{ }the{ }matrix
\begin{displaymath}
 \rho_{\mathnormal{p}}((\gamma \mathnormal{g})^{-1})
   = \rho_{\mathnormal{p}}(\mathnormal{t} \mathnormal{l}^{-1})
   = \rho_{\mathnormal{p}}(\mathnormal{k}_{1})\rho_{\mathnormal{p}}(Dk_{2}\mathnormal{l}^{-1}\mathnormal{D}^{-1})\rho_{\mathnormal{p}}(\mathnormal{D}).
\end{displaymath}
The{ }first{ }two{ }factors{ }are{ }integral{ }automorphisms.{ }Thus{ }the{ }diagonal
acts{ }on{ }the{ }very{ }tableau{ }coordinates{ }on{ }which{ }the{ }jet{ }was{ }tested.
This{ }avoids{ }commuting{ }a{ }general{ }compact{ }matrix{ }through{ }a{ }diagonal
without{ }checking{ }the{ }changed{ }lattice.

To{ }recover{ }the{ }individual{ }coordinates{ }integrally{ }from{ }the{ }flag{ }tests,
expand{ }in{ }the{ }source{ }flag{ }basis.{ }The{ }diagonal{ }leading{ }monomial{ }records
the{ }sorted{ }entries{ }of{ }each{ }row.{ }These{ }determine{ }the{ }filling{ }of{ }a
standard{ }tableau,{ }so{ }distinct{ }tableaux{ }have{ }distinct{ }leading
monomials.{ }A{ }common{ }determinant{ }power{ }preserves{ }independence.
If{ }a{ }coefficient{ }failed{ }the{ }claimed{ }bound,{ }division{ }by{ }one{ }of
least{ }valuation{ }would{ }give{ }a{ }nonzero{ }residue{ }polynomial,{ }detected
at{ }an{ }integral{ }flag{ }matrix{ }since{ }the{ }coefficient{ }residue{ }field
is{ }infinite.{ }This{ }contradicts{ }the{ }flag{ }tests.{ }In{ }those{ }tests{ }the
changes{ }of{ }directions{ }at{ }different{ }heights{ }can{ }be{ }imposed{ }in{ }a
single{ }sequence,{ }since{ }integral{ }row{ }operations{ }preserve{ }every
previous{ }congruence.{ }Independent{ }variables{ }for{ }each{ }height{ }and
target{ }row{ }give{ }by{ }multilinearity{ }a{ }factor{ }of{ }the{ }determinant{ }of
the{ }change{ }once{ }per{ }column{ }of{ }that{ }height.{ }Multiplication{ }of{ }those
variables{ }by{ }the{ }row{ }charges{ }gives{ }exactly{ }the{ }sum{ }of{ }charges{ }on
the{ }target{ }tableau.{ }Thus{ }the{ }estimate{ }proved{ }for{ }the{ }charged{ }jets
applies{ }on{ }the{ }fixed{ }evaluation{ }basis.

Write{ }\begin{math}\mathnormal{J}_{\lambda}\end{math}{ }for{ }the{ }at{ }most{ }\begin{math}\mathnormal{c}_{\mathnormal{p}}\end{math}{ }rows{ }where{ }\begin{math}\mathnormal{D}\end{math}{ }has{ }\begin{math}\mathnormal{p}\end{math}
at{ }\begin{math}\lambda\end{math}.{ }For{ }\begin{math}\sigma \in \mathnormal{I}\end{math}{ }charge{ }one{ }on{ }each{ }height-one
entry{ }outside{ }\begin{math}\mathnormal{J}_{\lambda(\sigma)}\end{math}.{ }At{ }its{ }partner{ }charge{ }one
on{ }every{ }entry{ }inside{ }that{ }set.{ }Every{ }exempted{ }coupling{ }shares{ }a
matrix{ }row,{ }and{ }the{ }live{ }partners{ }read{ }conjugate{ }places,{ }so{ }at
least{ }one{ }of{ }these{ }charges{ }occurs.{ }On{ }the{ }marked{ }side{ }the{ }conjugate
reading{ }of{ }\begin{math}\mathnormal{D}\end{math}{ }has{ }\begin{math}\mathnormal{p}^{-1}\end{math}{ }on{ }the{ }indicated{ }rows.{ }For{ }height{ }one
its{ }loss{ }together{ }with{ }the{ }charge{ }counts{ }exactly{ }the{ }\begin{math}\mathnormal{A}_{\lambda}\end{math}
boxes{ }there.{ }On{ }other{ }columns{ }it{ }costs{ }at{ }most{ }\begin{math}\mathnormal{c}_{\mathnormal{p}}\end{math}{ }per{ }column{ }by
strict{ }increase.{ }On{ }the{ }opposite{ }side{ }the{ }factor{ }\begin{math}\mathnormal{p}\end{math}{ }cancels{ }the
charge.{ }Determinant{ }weights{ }cancel{ }in{ }pairs,{ }since{ }the{ }step
\begin{math}[-\mathnormal{p}]\end{math}{ }exchanges{ }the{ }two{ }readings{ }and{ }preserves{ }the{ }stage{ }weights
on{ }the{ }marked{ }orbit.{ }Thus{ }the{ }modified{ }single{ }lift{ }has{ }norm{ }cost
at{ }most
\begin{displaymath}
        \mathnormal{p}^{\sum_{\lambda} \mathnormal{A}_{\lambda}+
                      \mathnormal{c}_{\mathnormal{p}}\sum_{\sigma \in \mathnormal{I}}\mathnormal{r}_{\mathnormal{j},\sigma}-\mathnormal{J}_{\mathnormal{p},\mathnormal{j}}(\mathnormal{I})} .
\end{displaymath}

\paragraph{Transferring the coefficient from the source.}
For{ }clarity,{ }the{ }integral{ }double{ }coset{ }of{ }index{ }\begin{math}\mathnormal{q}^{\mathnormal{i}}\end{math}{ }at{ }rank{ }\begin{math}\mathnormal{n}\end{math}
has{ }left{ }representatives{ }\begin{math}\mathnormal{g}_{\mathnormal{U}}\end{math}{ }for{ }which
\begin{math}\mathnormal{g}_{\mathnormal{U}}^{-1}\mathnormal{W}^{\mathnormal{n}}/\mathnormal{W}^{\mathnormal{n}}\end{math}{ }is{ }the{ }residue{ }\begin{math}\mathnormal{i}\end{math}-plane{ }\begin{math}\mathnormal{U}\end{math}{ }in
\begin{math}\mathnormal{p}^{-1}\mathnormal{W}^{\mathnormal{n}}/\mathnormal{W}^{\mathnormal{n}}\end{math}.{ }Indeed{ }one{ }may{ }lift{ }an{ }adapted{ }basis{ }and{ }multiply
the{ }\begin{math}\mathnormal{U}\end{math}{ }coordinates{ }by{ }\begin{math}\mathnormal{p}\end{math}.{ }Equality{ }of{ }the{ }inverse{ }lattices
is{ }precisely{ }left{ }compact{ }equivalence.{ }Right{ }representatives
are{ }\begin{math}\mathnormal{g}_{\mathnormal{U}}^{\mathnormal{t}}\end{math}.{ }The{ }translated{ }indicator{ }of{ }the{ }integral{ }matrix
box{ }tests{ }a{ }linear{ }map{ }on{ }\begin{math}\mathnormal{g}_{\mathnormal{U}}^{-1}\mathnormal{W}^{\mathnormal{n}}\end{math},{ }hence{ }tests{ }the{ }integral
box{ }and{ }\begin{math}\mathnormal{U} \subset \ker\bar{\mathnormal{A}}\end{math}.{ }The{ }target{ }uses{ }\begin{math}\bar{\mathnormal{A}}^{\mathnormal{t}}\end{math}.
The{ }two{ }finite{ }subspace{ }products{ }for{ }the{ }source{ }and{ }target{ }kernels{ }therefore{ }compare{ }the
two{ }Hecke{ }polynomials{ }pointwise.{ }In{ }the{ }theta{ }pairing{ }the{ }inverse
source{ }action{ }is{ }moved{ }by{ }change{ }of{ }variable.{ }The{ }conjugate
place{ }action{ }is{ }inverse{ }transpose,{ }so{ }the{ }resulting{ }representatives
on{ }the{ }source{ }are{ }the{ }transposed{ }right{ }representatives{ }just
described.{ }The{ }compact{ }invariances{ }of{ }the{ }vacuum{ }and{ }source{ }allow
the{ }change{ }of{ }representatives.{ }With{ }the{ }common{ }rank-twisted
character{ }this{ }gives{ }the{ }variable{ }change{ }\begin{math}\mathnormal{q}^{(\mathnormal{n}_{\mathnormal{e}+1}-\mathnormal{n}_{\mathnormal{e}})/2}\end{math}
on{ }crossing{ }arrow{ }\begin{math}\mathnormal{e}\end{math}.

Fix{ }a{ }prefix{ }ending{ }at{ }\begin{math}\mathnormal{j}+1\end{math}{ }and{ }one{ }marked{ }\begin{math}\lambda\end{math}.{ }Put
\begin{math}\mathnormal{P}_{\mathnormal{n}}(\mathnormal{X}) = \sum_{\mathnormal{i}}(-\mathnormal{X})^{\mathnormal{i}} \mathnormal{q}^{\binom{\mathnormal{i}}{2}}\mathnormal{T}_{\lambda,\mathnormal{i}}^{(\mathnormal{n})}\end{math}.
Iteration{ }gives
\begin{displaymath}
 \begin{aligned}
 \mathnormal{P}_{\mathnormal{n}_{\mathnormal{j}+1}}(-\mathnormal{U})\mathnormal{C}_{\mathnormal{j}+1}
    &= \mathnormal{G}(\mathnormal{U}) \mathnormal{C}_{\mathnormal{j}+1}\mathnormal{P}_{\mathnormal{n}_{0}}(-Uq^{(\mathnormal{n}_{\mathnormal{j}+1}-\mathnormal{n}_{0})/2}),\\
 \mathnormal{G}(\mathnormal{U})&= \prod_{\mathnormal{e} = 0}^{\mathnormal{j}}\prod_{\mathnormal{i} = 0}^{\mathnormal{n}_{\mathnormal{e}+1}-\mathnormal{n}_{\mathnormal{e}}-1}
  \left(1+\mathnormal{U} \mathnormal{q}^{\mathnormal{i}+(\mathnormal{n}_{\mathnormal{e}}+\mathnormal{n}_{\mathnormal{j}+1}-\mathnormal{n}_{\mathnormal{e}+1})/2}
                          \chi_{\mathnormal{e}+1}(\pi_{\lambda})\right).
 \end{aligned}
\end{displaymath}
The{ }ray{ }class{ }computation{ }used{ }at{ }\begin{math}\mathnormal{N}\end{math}{ }now{ }gives{ }zero{ }valuation
for{ }the{ }common{ }character,{ }since{ }the{ }two{ }signed{ }sums{ }agree{ }under
the{ }same{ }exchange{ }of{ }readings.{ }Thus{ }both{ }\begin{math}\mathnormal{G}\end{math}{ }and{ }its{ }formal{ }inverse
are{ }integral.{ }Put{ }\begin{math}\mathnormal{r} = \mathnormal{c}_{\mathnormal{p}}\end{math}{ }and
\begin{math}\mathnormal{y} = \mathnormal{q}^{(\mathnormal{n}_{\mathnormal{j}+1}-\mathnormal{n}_{0})\mathnormal{r}/2+\binom{\mathnormal{r}}{2}}\end{math}.{ }Then{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{y}) \leq \Delta_{\mathnormal{p}}\end{math}
as{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{q})\leq2\mathnormal{f}\end{math}.{ }Define{ }the{ }operator{ }on{ }the{ }target{ }of{ }this{ }prefix
by
\begin{displaymath}
  \mathnormal{M}_{\mathnormal{j},\lambda} = \mathnormal{p}^{\mathnormal{A}_{\lambda}-\Delta_{\mathnormal{p}}}
       \frac{\mathnormal{p}^{\Delta_{\mathnormal{p}}}}{\mathnormal{y}} [\mathnormal{U}^{\mathnormal{r}}]\big(\mathnormal{G}(\mathnormal{U})^{-1}\mathnormal{P}_{\mathnormal{n}_{\mathnormal{j}+1}}(-\mathnormal{U})\big).
\end{displaymath}
Coefficient{ }comparison{ }gives
\begin{math}\mathnormal{M}_{\mathnormal{j},\lambda}\mathnormal{C}_{\mathnormal{j}+1} = \mathnormal{C}_{\mathnormal{j}+1}\mathnormal{Y}_{\lambda}\end{math}.
Apart{ }from{ }the{ }displayed{ }first{ }power{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }the{ }coefficients
are{ }integral{ }and{ }all{ }indices{ }are{ }\begin{math}\leq \mathnormal{c}_{\mathnormal{p}}\end{math}.{ }This{ }changes{ }the
charge{ }\begin{math}\mathnormal{A}_{\lambda}\end{math}{ }to{ }\begin{math}\Delta_{\mathnormal{p}}\end{math}{ }in{ }the{ }one-arrow{ }bound.

Different{ }places{ }commute.{ }With{ }\begin{math}\mathnormal{M}_{\mathnormal{j}} = \prod_{\lambda} \mathnormal{M}_{\mathnormal{j},\lambda}\end{math}
and{ }\begin{math}\mathnormal{Y} = \prod_{\lambda} \mathnormal{Y}_{\lambda}\end{math},{ }suppose{ }the{ }modified{ }chain{ }of
length{ }\begin{math}\mathnormal{j}\end{math}{ }is{ }\begin{math}\mathnormal{C}_{\mathnormal{j}}\mathnormal{Y}^{\mathnormal{j}}\end{math}.{ }Appending{ }\begin{math}\mathnormal{M}_{\mathnormal{j}}\mathnormal{L}_{\mathnormal{j}}\end{math}{ }gives
\begin{math}\mathnormal{M}_{\mathnormal{j}} \mathnormal{C}_{\mathnormal{j}+1}\mathnormal{Y}^{\mathnormal{j}} = \mathnormal{C}_{\mathnormal{j}+1}\mathnormal{Y}^{\mathnormal{j}+1}\end{math}.{ }This{ }argument{ }is{ }on{ }spherical
inputs,{ }a{ }space{ }preserved{ }by{ }the{ }source{ }Hecke{ }operators.{ }It
holds{ }termwise{ }before{ }summing{ }the{ }common{ }tensor.{ }The{ }modifications
are{ }compact{ }bi-invariant{ }at{ }the{ }marked{ }places{ }and{ }commute{ }with
the{ }other{ }levels.{ }Thus{ }the{ }joint{ }level{ }invariance{ }survives,
the{ }class{ }sums{ }still{ }have{ }unit{ }weights{ }by{ }freeness,{ }and{ }the
ultrametric{ }inequality{ }gives{ }a{ }bound{ }by{ }the{ }largest{ }summand.
The{ }exponent{ }is{ }at{ }most
\begin{displaymath}
 \sum_{\mathnormal{j} < \mathnormal{m}}\left(|\Lambda_{\mathrm{mark}}|\Delta_{\mathnormal{p}}+
       \mathnormal{c}_{\mathnormal{p}}\sum_{\sigma \in \mathnormal{I}} \mathnormal{r}_{\mathnormal{j},\sigma}-\mathnormal{J}_{\mathnormal{p},\mathnormal{j}}(\mathnormal{I})\right)
 \leq -\gamma_{\mathnormal{p}}+2\mathnormal{l}_{\mathnormal{p}}
\end{displaymath}
by{ }(D.8){ }and{ }the{ }thin-orbit{ }estimates.{ }Together{ }with{ }the{ }proved
edge{ }cost{ }this{ }supplies{ }the{ }served-prime{ }assertion.{ }The{ }unserved
case{ }uses{ }the{ }same{ }jets{ }with{ }no{ }charges,{ }and{ }the{ }level-prime
calculation{ }above{ }supplies{ }the{ }remaining{ }exceptional{ }lattice.
The{ }common{ }rational{ }scaling{ }and{ }the{ }two{ }independent{ }determinant
recombinations{ }in{ }(D.9){ }now{ }follow{ }on{ }the{ }stated{ }column
and{ }oscillator{ }models.{ }This{ }local{ }calculation{ }uses{ }the{ }common
seesaw{ }and{ }good{ }data{ }of{ }(D.7){ }when{ }identifying{ }those{ }chains{ }with
the{ }assigned{ }rows.{ }It{ }does{ }not{ }itself{ }establish{ }that{ }global{ }identity.
\arithmeticsection{The relative trace and the common short rows}

We{ }seek{ }one{ }family{ }of{ }translates{ }that{ }supplies{ }almost{ }all{ }of{ }the{ }row{ }dimension{ }and{ }controls{ }the{ }local{ }changes{ }of{ }basis.{ }Calculations{ }D.8-D.9{ }give{ }the{ }open{ }and{ }complementary{ }orbital{ }estimates{ }used{ }to{ }obtain{ }the{ }two{ }trace{ }moments.{ }Formula{ }numbers{ }of{ }the{ }form{ }\begin{math}(8.\mathnormal{j})\end{math}{ }retain{ }the{ }convention{ }fixed{ }at{ }the{ }beginning{ }of{ }the{ }appendix.

\arithmeticsubsection{Normalization of a single column map}

Use{ }\begin{math}\mathnormal{k} = \kappa\end{math},{ }\begin{math}\mathnormal{a} = \mathnormal{m}/2-1\end{math},{ }\begin{math}\mathnormal{h} = \mathnormal{a}+1\end{math}{ }and{ }\begin{math}\mathnormal{r} = \mathnormal{k}+2\mathnormal{a}+1\end{math}.{ }Here{ }\begin{math}\mathnormal{h}\end{math}{ }is{ }the{ }augmented{ }frame{ }length,{ }denoted{ }by{ }\begin{math}\mathnormal{n}\end{math}{ }in{ }the{ }local{ }orbital{ }calculation.{ }Reserve{ }\begin{math}\mathnormal{n}\end{math}{ }for{ }the{ }final{ }number{ }of{ }selected{ }rows.{ }Let{ }\begin{math}\mathnormal{G} = \mathnormal{G}_{0} \times \mathnormal{G}_{1}\end{math}{ }be{ }the{ }finite{ }reduction{ }group.{ }Each{ }\begin{math}\mathnormal{G}_{\mathnormal{i}}\end{math}{ }has{ }\begin{math}\mathnormal{f}\end{math}{ }split{ }factors{ }\begin{math}\mathrm{GL}_{\mathnormal{r}}(\mathbb{F}_{\mathnormal{g}_{\mathnormal{i}}})\end{math}.{ }Write{ }\begin{math}\rho\end{math}{ }for{ }the{ }row{ }action,{ }\begin{math}\mathnormal{P}_{\mathnormal{W}} = \rho(\mathnormal{e}_{0})\end{math}{ }for{ }the{ }orthogonal{ }projection{ }attached{ }to{ }the{ }central{ }good{ }idempotent,{ }\begin{math}\mathnormal{W} =\operatorname{im}\mathnormal{P}_{\mathnormal{W}}\end{math}{ }and{ }\begin{math}\mathnormal{R} = \dim W\end{math}.{ }There{ }are{ }\begin{math}\mathnormal{C} = |\mathrm{Cl}|\mathnormal{d}_{\mathnormal{B}} > 0\end{math}{ }column{ }coordinates,{ }with{ }\begin{math}\mathnormal{d}_{\mathnormal{B}}\end{math}{ }Bessel{ }coordinates{ }in{ }each{ }class.{ }Write{ }\begin{math}\mathnormal{S} = \mathnormal{U}\rtimes \mathnormal{H}_{0}\end{math}{ }for{ }the{ }Bessel{ }subgroup{ }and{ }\begin{math}\mathnormal{J}\end{math}{ }for{ }the{ }image{ }of{ }its{ }integral{ }points{ }in{ }\begin{math}\mathnormal{G}\end{math}.

Let{ }\begin{math}\mathcal{Q}\end{math}{ }be{ }the{ }unscaled{ }periodization{ }in{ }these{ }coordinates.{ }For{ }the{ }common{ }finite{ }Haar{ }measure{ }\begin{math}\mu_{\mathnormal{f}}\end{math}{ }put
\begin{displaymath}
 \mathnormal{P} = (\mu_{\mathnormal{f}}(\mathnormal{K}(\mathnormal{g}))\nu)^{-1/2}\mathcal{Q},\qquad
 \mathnormal{K}(\mathnormal{s}) = \mathnormal{P}^{*}\rho(\mathnormal{s})\mathnormal{P},\qquad \Theta(\mathnormal{s}) = \|\mathnormal{K}(\mathnormal{s})\|_{\mathrm{HS}}^{2} ,
\end{displaymath}
where{ }\begin{math}\nu\end{math}{ }is{ }the{ }covolume{ }of{ }one{ }class{ }unipotent{ }lattice.{ }To{ }see{ }the{ }factors,{ }unfold{ }the{ }first{ }sum{ }over{ }\begin{math}\Delta_{1}\backslash\Gamma\end{math}{ }in{ }a{ }pairing{ }of{ }two{ }periodizations.{ }In{ }the{ }second{ }sum{ }the{ }terms{ }of{ }the{ }double{ }coset{ }of{ }\begin{math}\gamma^{-1}\end{math}{ }have{ }representatives{ }\begin{math}\gamma^{-1}\alpha\end{math},{ }with{ }\begin{math}\alpha\end{math}{ }ranging{ }over{ }\begin{math}(\Delta_{1} \cap \gamma\Delta_{2}\gamma^{-1})\backslash\Delta_{1}\end{math}.{ }The{ }translated{ }integration{ }regions{ }therefore{ }give{ }the{ }quotient{ }by{ }the{ }intersection,{ }as{ }in{ }the unfolded relative-trace kernel.{ }Absolute{ }integrability{ }of{ }the{ }product{ }of{ }the{ }periodized{ }absolute{ }seeds{ }is{ }required{ }here.{ }On{ }the{ }first{ }finite{ }coset{ }the{ }condition{ }for{ }the{ }translated{ }second{ }seed{ }reduces{ }to
\begin{displaymath}
 \mathnormal{h}_{\mathnormal{c}}^{-1}\gamma_{\mathnormal{f}} \mathnormal{h}_{\mathnormal{c}'} \in \mathnormal{k}_{\mathnormal{s}}\mathnormal{K}(\mathnormal{g})
\end{displaymath}
for{ }a{ }lift{ }\begin{math}\mathnormal{k}_{\mathnormal{s}}\end{math}{ }of{ }\begin{math}\mathnormal{s}\end{math}.{ }Normality{ }of{ }\begin{math}\mathnormal{K}(\mathnormal{g})\end{math}{ }leaves{ }the{ }whole{ }coset{ }or{ }the{ }empty{ }set.{ }Its{ }nonzero{ }measure{ }cancels{ }\begin{math}\mu_{\mathnormal{f}}(\mathnormal{K}(\mathnormal{g}))\end{math}.{ }With{ }the{ }inner{ }product{ }linear{ }in{ }the{ }second{ }entry,{ }the{ }resulting{ }block{ }of{ }\begin{math}\mathnormal{K}(\mathnormal{s})\end{math}{ }is{ }\begin{math}\overline{\mathnormal{A}_{\mathrm{all}}(\mathnormal{c},\mathnormal{s},\mathnormal{c}')}/\nu\end{math}.

Here{ }is{ }the{ }absolute{ }bound{ }used{ }in{ }this{ }unfolding.{ }Put
\begin{math}\Delta = \Gamma \cap \mathnormal{U}\end{math}{ }in{ }one{ }class.{ }The{ }quotient{ }\begin{math}\Delta\backslash \mathnormal{U}\end{math}
has{ }a{ }compact{ }set{ }of{ }representatives:{ }successively{ }choose{ }bounded
parallelepipeds{ }in{ }a{ }rational{ }central{ }series{ }of{ }\begin{math}\mathnormal{U}\end{math}.{ }The{ }fixed
quotient{ }tube{ }in{ }the{ }Bessel{ }majorant,{ }with{ }the{ }fixed{ }finite{ }support,
therefore{ }lifts{ }to{ }a{ }compact{ }set{ }\begin{math}\mathnormal{C}\end{math}{ }modulo{ }\begin{math}\Delta\end{math}.{ }For{ }every{ }\begin{math}\mathnormal{x}\end{math},
each{ }coset{ }counted{ }by
\begin{displaymath}
 \mathnormal{N}_{\mathnormal{C}}(\mathnormal{x}) = \#\{\Delta\gamma:\gamma \mathnormal{x} \in \Delta \mathnormal{C}\}
\end{displaymath}
has{ }a{ }representative{ }\begin{math}\widetilde{\gamma}\end{math}{ }with
\begin{math}\widetilde{\gamma} \mathnormal{x} \in \mathnormal{C}\end{math}.{ }If{ }one{ }such{ }representative{ }is
\begin{math}\widetilde{\gamma}_{0}\end{math},{ }then
\begin{math}\widetilde{\gamma}\widetilde{\gamma}_{0}^{-1} \in \Gamma \cap CC^{-1}\end{math}.
Distinct{ }left{ }cosets{ }give{ }distinct{ }representatives,{ }and{ }hence
\begin{displaymath}
 \mathnormal{N}_{\mathnormal{C}}(\mathnormal{x}) \leq \#(\Gamma \cap CC^{-1}) < \infty
\end{displaymath}
uniformly{ }in{ }\begin{math}\mathnormal{x}\end{math}.{ }If{ }\begin{math}\mathnormal{A}(\mathnormal{y}) \leq \int\mathbf1_{\mathrm{tube}}(yt)\,\mathnormal{d}\mu(\mathnormal{t})\end{math}
is{ }the{ }nonnegative{ }majorant{ }from{ }Calculation~D.4.3,{ }Tonelli{ }now{ }bounds{ }its
periodization{ }by{ }\begin{math}\#(\Gamma \cap CC^{-1})\mu(\mathnormal{G}_{\infty})\end{math}.
This{ }applies{ }in{ }every{ }class.{ }The{ }absolute{ }periodizations{ }are
bounded,{ }so{ }their{ }products{ }are{ }integrable{ }on{ }the{ }finite-volume
automorphic{ }quotient.{ }It{ }also{ }gives{ }convergence{ }uniform{ }on{ }compact
sets:{ }first{ }restrict{ }the{ }finite{ }measure{ }\begin{math}\mu\end{math}{ }to{ }a{ }compact{ }set,
where{ }only{ }finitely{ }many{ }rational{ }representatives{ }occur,{ }and{ }then
use{ }the{ }same{ }uniform{ }bound{ }for{ }its{ }remaining{ }mass.{ }Thus{ }both{ }the
unfolding{ }above{ }and{ }convolution{ }with{ }the{ }integrable{ }real
reproducer{ }apply{ }to{ }the{ }full{ }original{ }seed.

For{ }clarity,{ }let{ }\begin{math}\mathnormal{D}_{\mathnormal{E}} = |\operatorname{disc} \mathnormal{E}|\end{math},{ }\begin{math}\mathnormal{V}_{\mathnormal{f}} = 2^{\mathnormal{f}} \mathnormal{D}_{\mathnormal{E}}^{-1/2}\end{math}{ }and{ }\begin{math}\mathnormal{d}_{\mathnormal{U}} = \mathnormal{a}(\mathnormal{k}+\mathnormal{a})\end{math}.{ }In{ }the{ }frame{ }coordinates{ }defined{ }in{ }D.8.1{ }set{ }\begin{math}\mathnormal{D}_{\mathnormal{U}} = \prod_{\mathnormal{v}}\prod_{\mathnormal{j} = 0}^{\mathnormal{a}}(\mathnormal{s}_{vj}^{2})^{\mathnormal{k}+2(\mathnormal{a}-\mathnormal{j})}\end{math}.{ }In{ }peeling{ }off{ }hyperbolic{ }planes{ }the{ }free{ }row{ }lengths{ }are{ }\begin{math}\mathnormal{k}+1+2(\mathnormal{a}-1-\mathnormal{j})\end{math}{ }for{ }\begin{math}0 \leq \mathnormal{j} < \mathnormal{a}\end{math},{ }summing{ }to{ }\begin{math}\mathnormal{d}_{\mathnormal{U}}\end{math}.{ }The{ }central{ }skew{ }coordinate{ }contributes{ }\begin{math}\mathnormal{D}_{\mathnormal{E}}^{1/4}\end{math}{ }per{ }row,{ }using{ }finite{ }unramifiedness{ }of{ }\begin{math}\mathnormal{E}/\mathnormal{E}^{+}\end{math}.{ }The{ }free{ }complex{ }rows{ }give{ }\begin{math}\mathnormal{V}_{\mathnormal{f}}^{-\mathnormal{d}_{\mathnormal{U}}}\end{math}.{ }In{ }each{ }row{ }the{ }finite{ }determinant{ }\begin{math}\mathnormal{N}^{\mathnormal{f}}\end{math}{ }cancels{ }the{ }terminal{ }real{ }rescaling{ }\begin{math}\mathnormal{N}^{-\mathnormal{f}}\end{math}.{ }The{ }last{ }factor{ }of{ }\begin{math}\mathnormal{D}_{\mathnormal{U}}\end{math}{ }is{ }\begin{math}\mathnormal{N}^{-kf}\end{math},{ }so{ }with{ }the{ }indicated{ }self-dual{ }lattice{ }and{ }Haar{ }coordinates{ }the{ }resulting{ }volume{ }is
\begin{displaymath}
 \nu = \frac{(\mathnormal{g}^{2\mathnormal{d}_{\mathnormal{U}}+\mathnormal{a}}/\mathnormal{N}^{\mathnormal{k}})^{\mathnormal{f}} \mathnormal{D}_{\mathnormal{E}}^{\mathnormal{a}/4}}{\mathnormal{V}_{\mathnormal{f}}^{\mathnormal{d}_{\mathnormal{U}}}\mathnormal{D}_{\mathnormal{U}}}.
\end{displaymath}
A{ }change{ }in{ }this{ }volume{ }would{ }enter{ }quadratically{ }in{ }the{ }energy{ }estimates.

Denote{ }the{ }block{ }from{ }\begin{math}\mathnormal{S}(\mathnormal{E}^{+})\end{math}{ }by{ }\begin{math}\mathnormal{T}(\mathnormal{s})\end{math}{ }in{ }this{ }same{ }normalization.{ }The{ }required{ }transport{ }identities{ }are
\begin{displaymath}\begin{gathered}
 \mathnormal{T}(1) = \mathnormal{I}_{\mathnormal{C}},\quad \mathnormal{T}|_{\mathnormal{J}}\ \text{unitary},\quad \mathnormal{T}|_{\mathnormal{G}\setminus \mathnormal{J}} = 0,\\
 \mathnormal{K}(ts) = \mathnormal{T}(\mathnormal{t})\mathnormal{K}(\mathnormal{s}),\quad \mathnormal{T}(ts) = \mathnormal{T}(\mathnormal{t})\mathnormal{T}(\mathnormal{s})\quad(\mathnormal{t} \in \mathnormal{J}).
\end{gathered}\end{displaymath}
At{ }the{ }identity{ }the{ }class{ }freeness{ }test{ }forces{ }equal{ }classes{ }and{ }leaves{ }the{ }class{ }unipotents.{ }Their{ }phase{ }is{ }trivial,{ }their{ }translated{ }cutoff{ }sums{ }to{ }one,{ }and{ }integration{ }of{ }the{ }other{ }cutoff{ }gives{ }\begin{math}\nu\end{math}.{ }For{ }\begin{math}\mathnormal{t} \in \mathnormal{J}\end{math},{ }rational{ }unipotent{ }approximation{ }and{ }the{ }middle{ }class{ }decomposition{ }must{ }give{ }a{ }unique{ }target{ }class{ }modulo{ }these{ }translations.{ }Summing{ }the{ }two{ }cutoffs{ }on{ }a{ }double{ }orbit{ }removes{ }them{ }by{ }the{ }same{ }unfolding,{ }leaving{ }unitary{ }Bessel{ }transport.{ }On{ }\begin{math}\mathnormal{G}_{\mathnormal{i}}\end{math}{ }the{ }other{ }level{ }forces{ }the{ }middle{ }component{ }of{ }a{ }fixed{ }class{ }to{ }be{ }trivial.{ }Thus{ }the{ }trace{ }used{ }below{ }is{ }\begin{math}\mathnormal{C}\chi_{\mathnormal{U}}(\mathnormal{s})\end{math},{ }with{ }\begin{math}\chi_{\mathnormal{U}}\end{math}{ }the{ }finite{ }unipotent{ }character{ }extended{ }by{ }zero.{ }This{ }uses{ }the{ }single-level{ }freeness{ }assertion,{ }stronger{ }than{ }freeness{ }at{ }their{ }product.

\arithmeticsubsection{Finite type density and the dimension input}

At one factor of cardinality parameter \begin{math}\mathnormal{q} = \mathnormal{g}_{\mathnormal{i}}\end{math}, Green's degree formula [\bref{40}], specialized in (D.3), gives regular share at least \begin{math}\mathnormal{q}^{-\mathnormal{r}}(1-\mathnormal{r}/\mathnormal{q})\end{math} to each squarefree label of degree \begin{math}\mathnormal{r}\end{math}. For
this{ }lower{ }bound{ }we{ }may{ }drop{ }all{ }the{ }factors{ }\begin{math}(1-\mathnormal{q}^{-\mathnormal{d}_{\mathnormal{j}}})^{-2}\geq1\end{math}.
In{ }the{ }numerator{ }\begin{math}\prod_{\mathnormal{j} = 1}^{\mathnormal{r}}(1-\mathnormal{q}^{-\mathnormal{j}})\end{math}{ }each{ }factor{ }is{ }at{ }least{ }one
minus{ }the{ }reciprocal{ }of{ }the{ }field{ }size.{ }Among{ }all{ }\begin{math}\mathnormal{q}^{\mathnormal{r}}\end{math}{ }monic{ }polynomials{ }the{ }forbidden{ }linear{ }factors{ }exclude{ }at{ }most{ }\begin{math}(1+\mathnormal{M}_{\omega})\mathnormal{q}^{\mathnormal{r}-1}\end{math},{ }and{ }the{ }union{ }over{ }monic{ }square{ }divisors{ }costs{ }at{ }most{ }\begin{math}\sum_{\mathnormal{j}\geq1}\mathnormal{q}^{\mathnormal{r}-\mathnormal{j}}\leq2\mathnormal{q}^{\mathnormal{r}-1}\end{math}.{ }Primitive{ }irreducible{ }labels{ }number{ }\begin{math}\varphi(\mathnormal{q}^{\mathnormal{r}}-1)/\mathnormal{r}\end{math}.{ }For
an{ }integer{ }with{ }\begin{math}\mathnormal{u}\end{math}{ }distinct{ }prime{ }factors{ }we{ }have
\begin{math}\varphi(\mathnormal{t})/\mathnormal{t}\geq1/(\mathnormal{u}+1)\end{math}.{ }Indeed,{ }in{ }increasing{ }order{ }the{ }primes{ }are
at{ }least{ }two,{ }three,{ }four,{ }and{ }so{ }on.{ }The{ }corresponding{ }lower{ }bounds
\begin{math}\mathnormal{j}/(\mathnormal{j}+1)\end{math}{ }telescope.{ }Hence{ }the{ }primitive{ }share{ }exceeds{ }\begin{math}\mathnormal{c}_{1}/(\mathnormal{r}^{2}\log \mathnormal{q})\end{math}{ }for{ }an{ }absolute{ }\begin{math}\mathnormal{c}_{1} > 0\end{math}{ }here.{ }For{ }\begin{math}\mathnormal{a}_{\mathnormal{i}} = 1-\mathnormal{e}^{(\mathnormal{i})}\end{math}{ }the{ }excluded{ }central{ }idempotent,{ }independence{ }in{ }the{ }regular{ }representation{ }gives
\[
 \NumberedFormula{ \beta_{\mathnormal{i}} = \mathnormal{a}_{\mathnormal{i}}(1) \leq
 \frac{\mathnormal{f}(\mathnormal{M}_{\omega}+3+\mathnormal{r})}{\mathnormal{q}}+\exp\!\left(-\frac{\mathnormal{c}_{1} \mathnormal{f}}{\mathnormal{r}^{2}\log \mathnormal{q}}\right)
 \leq \tfrac{1}{2} \mathnormal{b}^{-8}.}\tag{D.13}
\]
Indeed{ }\begin{math}\mathnormal{q} \in[\mathnormal{b}^{10},\mathnormal{b}^{11}]\end{math},{ }\begin{math}\mathnormal{f} \asymp \mathnormal{x}^{12}\log \mathnormal{x}\end{math},{ }\begin{math}\mathnormal{r} \asymp \mathnormal{x}^{5}\end{math},{ }\begin{math}\mathnormal{M}_{\omega}\end{math}{ }is{ }polynomially{ }bounded{ }and{ }\begin{math}\log \mathnormal{b} = \mathnormal{x}^{\varepsilon}\end{math}{ }with{ }\begin{math}\varepsilon < 1/100\end{math}.

The{ }dimension{ }comparison{ }needed{ }here{ }is
\[
 \NumberedFormula{ \mathnormal{R} \leq |\mathnormal{G}|\deg_{\mathrm{Bes}}\operatorname{mass}_{\mathnormal{r}},\qquad
 \deg_{\mathrm{Bes}} = \prod_{\mathnormal{v}}
       \frac{\prod_{\mathnormal{i} < \mathnormal{j}}(\lambda_{\mathnormal{v},\mathnormal{i}}-\lambda_{\mathnormal{v},\mathnormal{j}})}
            {\prod_{\ell = 0}^{\mathnormal{r}-1}\ell!}.}\tag{D.14}
\]
\arithmeticsubsection{Transfer to the compact group with the same finite tests}

We{ }derive{ }the{ }transfer{ }for{ }(D.14){ }directly{ }from{ }the{ }local{ }and{ }global
statements in Harris and Labesse [\bref{44}]. It is important to compute
the{ }traces{ }of{ }a{ }transferred{ }test.{ }Existence{ }of{ }an{ }automorphic
representation{ }with{ }the{ }same{ }eigenvalues{ }almost{ }everywhere{ }would
give{ }no{ }control{ }of{ }the{ }multiplicity{ }or{ }of{ }the{ }level{ }subspace{ }here.

\paragraph{The two split places.}
Work{ }one{ }approved{ }tuple{ }at{ }a{ }time{ }and{ }take{ }\begin{math}\mathnormal{S}_{0} = \{\mathnormal{v}_{0},\mathnormal{v}_{1}\}\end{math},
choosing{ }a{ }primitive{ }factor{ }over{ }each{ }of{ }\begin{math}\mathnormal{g}_{0},\mathnormal{g}_{1}\end{math}.{ }These{ }are{ }distinct
places{ }of{ }\begin{math}\mathnormal{F} = \mathnormal{E}^{+}\end{math}{ }split{ }in{ }\begin{math}\mathnormal{E}\end{math}.{ }At{ }either{ }place,{ }normalize{ }Haar{ }measure{ }so{ }that
\begin{math}\mathnormal{K}_{\mathnormal{v}} = \mathrm{GL}_{\mathnormal{r}}(\mathcal{O}_{\mathnormal{v}})\end{math}{ }has{ }volume{ }one.{ }Inflate{ }the
cuspidal{ }finite{ }type{ }\begin{math}\tau\end{math}{ }and{ }extend{ }its{ }central{ }character{ }unitarily
to{ }\begin{math}\mathnormal{F}_{\mathnormal{v}}^{\times}\end{math}.{ }Compact{ }induction{ }from{ }\begin{math}\mathnormal{F}_{\mathnormal{v}}^{\times} \mathnormal{K}_{\mathnormal{v}}\end{math}{ }gives{ }a
supercuspidal by [\bref{74}, Proposition 6.6]. For an orthonormal basis of
vectors{ }supported{ }on{ }that{ }inducing{ }subgroup,{ }the{ }diagonal{ }coefficients
\begin{math}\mathnormal{c}_{\mathnormal{i}}\end{math}{ }are{ }supported{ }there{ }and{ }restrict{ }to{ }those{ }of{ }\begin{math}\tau\end{math}.
As{ }\begin{math}\operatorname{ord}_{\mathnormal{v}}\det(zk) = \mathnormal{r}\operatorname{ord}_{\mathnormal{v}} \mathnormal{z}\end{math},
\begin{displaymath}
 \dim\tau\,{\bf1}_{\mathnormal{K}_{\mathnormal{v}}}(\mathnormal{u})\chi_{\tau}(\mathnormal{u}^{-1}) =
 \dim\tau\sum_{\mathnormal{i}}{\bf1}_{\mathcal{O}_{\mathnormal{v}}^{\times}}(\det \mathnormal{u})
                       \overline{\mathnormal{c}_{\mathnormal{i}}(\mathnormal{u})} .
\end{displaymath}
This{ }convolution{ }is{ }the{ }finite{ }type{ }projector{ }for{ }the{ }probability
normalization.{ }Each{ }summand{ }is{ }a{ }truncated{ }coefficient{ }of{ }the{ }dual.
By [\bref{44}, Lemma 1.9.1] it is strongly cuspidal and a nonzero trace
forces{ }a{ }supercuspidal{ }up{ }to{ }determinant{ }twist.{ }Local
Jacquet-Langlands{ }is{ }the{ }identity{ }here.{ }Thus{ }both{ }the{ }strong{ }test
at{ }\begin{math}\mathnormal{v}_{0}\end{math}{ }and{ }a{ }distinct{ }cuspidal{ }test{ }at{ }\begin{math}\mathnormal{v}_{1}\end{math}{ }are{ }available.
In{ }particular{ }its{ }trace{ }on{ }the{ }finite{ }type{ }itself{ }is{ }\begin{math}\dim\tau\end{math},
as{ }required{ }for{ }a{ }projector{ }onto{ }the{ }whole{ }type.{ }The{ }coefficient
description{ }is{ }used{ }to{ }establish{ }cuspidality;{ }it{ }introduces{ }no
division{ }by{ }that{ }dimension.

\paragraph{The contributing real spectrum.}
At{ }each{ }real{ }place{ }take{ }the{ }compactly{ }supported{ }pseudo-coefficient
\begin{math}\mathnormal{f}_{\mathnormal{v}}\end{math}{ }of [\bref{26}, { }Section{ }5.2, { }p.~213],{ }normalized{ }to{ }have{ }trace{ }one
on{ }the{ }specified{ }discrete{ }series{ }and{ }zero{ }on{ }the{ }other{ }basic
representations.{ }Expansion{ }in{ }basic{ }characters{ }respects{ }infinitesimal
character.{ }Hence{ }every{ }contributing{ }irreducible{ }unitary{ }factor{ }has
the{ }infinitesimal{ }character{ }of{ }the{ }finite-dimensional{ }highest{ }weight
\begin{math}\lambda_{\mathnormal{v}}-\rho_{\mathrm{roots}}\end{math}.{ }It{ }is{ }dominant{ }integral{ }by{ }the{ }spacing
and{ }parity{ }of{ }the{ }parameters.{ }This{ }is{ }the{ }cohomological{ }case{ }of
[\bref{44}, { }proof{ }of{ }Theorem{ }2.1.1, { }pp.~672-673].{ }Equivalently,{ }for
noncompact signatures apply [\bref{82}] on the special unitary group and
[\bref{92}, Theorem 5.5] with the dual coefficient system. The central
circle{ }characters{ }cancel,{ }so{ }the{ }nonzero{ }relative{ }cohomology{ }descends
through{ }the{ }finite{ }central{ }cover.{ }For{ }compact{ }groups{ }degree{ }zero
suffices.

For a cuspidal global constituent, [\bref{44}, Proposition 1.8.1] supplies
a{ }cuspidal{ }lift{ }to{ }the{ }rational{ }similitude{ }group{ }containing{ }the
constituent{ }upon{ }restriction.{ }The{ }extension{ }\begin{math}\mathnormal{E}/\mathnormal{F}\end{math}{ }is{ }CM,{ }and
condition (B) preceding [\bref{44}, Theorem 3.1.4] holds since \begin{math}|\mathnormal{S}_{0}| = 2\end{math}.
Theorem 3.1.5 of [\bref{44}] now gives discrete series at every real place.
This{ }is{ }the{ }step{ }that{ }excludes{ }extra{ }nontempered{ }traces.{ }Consequently
the{ }pseudo-coefficient{ }and{ }the{ }formal-degree{ }line{ }projector{ }have
equal{ }trace{ }on{ }the{ }contributing{ }spectrum.

\paragraph{Which test appears on the definite side.}
By [\bref{44}, { }Section{ }1.9] the{ }real{ }test{ }is{ }cuspidal.{ }Take{ }its{ }quasi-split
transfer{ }and{ }then{ }a{ }compact{ }test{ }\begin{math}\mathnormal{f}_{\mathnormal{v}}^{\mathnormal{c}}\end{math}{ }transferring{ }to{ }the{ }same
stable class by [\bref{85}, \S4] and [\bref{44}, Propositions 1.6.1 and 1.6.2, p.~662]. This
uses{ }the{ }existence{ }theorems{ }in{ }both{ }directions.{ }To{ }determine{ }all
compact{ }traces{ }it{ }suffices{ }to{ }compute{ }on{ }the{ }regular{ }diagonal{ }torus
\begin{math}\mathnormal{T}_{\mathnormal{c}}\end{math},{ }with{ }probability{ }Haar{ }on{ }corresponding{ }centralizers.
Write{ }\begin{math}\mathnormal{W}_{\mathnormal{c}} = \mathnormal{S}_{\mathnormal{r}}\end{math}{ }and{ }\begin{math}\mathnormal{W}_{\mathnormal{K}} = \mathnormal{S}_{\mathnormal{p}} \times \mathnormal{S}_{\mathnormal{q}}\end{math}{ }for{ }signature{ }\begin{math}(\mathnormal{p},\mathnormal{q})\end{math}.
A{ }regular{ }diagonal{ }element{ }has{ }distinct{ }unit{ }eigenvalues.{ }Its
indefinite{ }classes{ }in{ }the{ }stable{ }class{ }assign{ }\begin{math}\mathnormal{p}\end{math}{ }eigenlines{ }to{ }the
positive{ }subspace,{ }and{ }each{ }such{ }assignment{ }is{ }one{ }conjugacy{ }class.
The{ }centralizers{ }are{ }tori{ }with{ }Kottwitz{ }sign{ }one.{ }On{ }the{ }compact
side{ }there{ }is{ }one{ }class.{ }Hence{ }the{ }ordinary{ }orbital{ }integrals{ }satisfy
\begin{displaymath}
 \mathnormal{O}_{\mathnormal{t}}(\mathnormal{f}_{\mathnormal{v}}^{\mathnormal{c}}) = \sum_{\mathnormal{w} \in \mathnormal{W}_{\mathnormal{K}}\backslash \mathnormal{W}_{\mathnormal{c}}}\mathnormal{O}_{wt}(\mathnormal{f}_{\mathnormal{v}}).
\end{displaymath}
For{ }a{ }compact{ }representation{ }of{ }highest{ }weight{ }\begin{math}\nu\end{math},{ }denote{ }its
character{ }by{ }\begin{math}\chi_{\nu}\end{math}{ }and{ }put{ }\begin{math}\xi = \nu+\rho_{\mathrm{roots}}\end{math}.{ }On
this torus Harish-Chandra's discrete-series character formula [\bref{43}]
and{ }the{ }Weyl{ }formula{ }give
\begin{displaymath}
 \sum_{\mathnormal{w} \in \mathnormal{W}_{\mathnormal{K}}\backslash \mathnormal{W}_{\mathnormal{c}}}\Theta_{\mathnormal{w}\xi}(\mathnormal{t})
              = (-1)^{pq}\chi_{\nu}(\mathnormal{t}).
\end{displaymath}
Indeed{ }the{ }denominator{ }in{ }the{ }chamber{ }of{ }\begin{math}\mathnormal{w}\xi\end{math}{ }changes{ }by
\begin{math}\operatorname{sgn}\mathnormal{w}\end{math},{ }so{ }the{ }alternating{ }numerators{ }over{ }\begin{math}\mathnormal{W}_{\mathnormal{K}}\end{math}
combine{ }into{ }the{ }full{ }alternating{ }numerator.{ }The{ }exponent{ }\begin{math}pq\end{math}
is{ }half{ }the{ }real{ }symmetric-space{ }dimension.{ }By{ }Weyl{ }integration,
with{ }Weyl{ }denominator{ }\begin{math}\Delta\end{math},
\begin{displaymath}\begin{aligned}
 \operatorname{tr}\tau_{\nu}(\mathnormal{f}_{\mathnormal{v}}^{\mathnormal{c}})
 &= \frac{1}{|\mathnormal{W}_{\mathnormal{K}}|}\int_{\mathnormal{T}_{\mathnormal{c}}}
      \chi_{\nu}(\mathnormal{t})|\Delta(\mathnormal{t})|^{2} \mathnormal{O}_{\mathnormal{t}}(\mathnormal{f}_{\mathnormal{v}})\,dt\\
 &= (-1)^{pq}\sum_{\mathnormal{w} \in \mathnormal{W}_{\mathnormal{K}}\backslash \mathnormal{W}_{\mathnormal{c}}}
                    \operatorname{tr}\pi_{\mathnormal{w}\xi}(\mathnormal{f}_{\mathnormal{v}}).
\end{aligned}\end{displaymath}
The{ }first{ }equality{ }changes{ }variables{ }in{ }each{ }coset{ }term.{ }In{ }the
second,{ }all{ }nonelliptic{ }regular{ }orbital{ }integrals{ }vanish.{ }Since{ }\begin{math}\mathnormal{r}\end{math}
is{ }odd{ }the{ }sign{ }is{ }positive.{ }Exactly{ }the{ }compact{ }type{ }corresponding
to{ }\begin{math}\lambda_{\mathnormal{v}}\end{math}{ }has{ }trace{ }one{ }and{ }every{ }other{ }compact{ }trace{ }is{ }zero.
This{ }argument{ }computes{ }traces{ }after{ }transfer{ }and{ }needs{ }no{ }inference
about{ }singular{ }orbital{ }integrals{ }from{ }a{ }pointwise{ }regular{ }formula.

The{ }transfer{ }assertions{ }here{ }use{ }the{ }main{ }endoscopic{ }group{ }of{ }an
inner{ }form,{ }namely{ }its{ }quasi-split{ }inner{ }form.{ }In{ }the{ }proofs{ }of
[\bref{44}, { }Propositions{ }1.6.1{ }and{ }1.6.2] the{ }fundamental{ }lemma{ }needed
for{ }this{ }case{ }is{ }the{ }identity{ }at{ }the{ }places{ }where{ }the{ }two{ }groups
are{ }isomorphic.{ }The{ }general{ }endoscopic{ }premise{ }mentioned{ }there
does{ }not{ }enter{ }this{ }application.{ }The{ }split{ }cuspidal{ }test{ }eliminates
the{ }other{ }endoscopic{ }terms{ }by [\bref{44}, { }Section{ }1.5],{ }and{ }the{ }two-place
cuspidality{ }assumptions{ }give{ }the{ }simple{ }invariant{ }trace{ }identity
of [\bref{44}, { }Propositions{ }1.10.5{ }and{ }1.10.6].{ }At{ }all{ }finite{ }places{ }of
the{ }present{ }comparison{ }the{ }groups{ }and{ }tests{ }have{ }already{ }been
identified.{ }Thus{ }these{ }are{ }precisely{ }the{ }inner-form{ }and
cuspidal-trace{ }cases{ }established{ }in{ }that{ }source.

Keep{ }the{ }finite{ }factors{ }identical{ }in{ }the{ }given{ }local{ }isomorphisms.
The{ }only{ }differing{ }local{ }groups{ }are{ }real,{ }where{ }cuspidality{ }supplies
condition (c) of [\bref{44}, Proposition 1.10.6]. Conditions (a.1) and
(b.1){ }were{ }verified{ }above.{ }More{ }explicitly,{ }Proposition{ }1.10.5(i)
applied{ }on{ }both{ }sides{ }gives{ }the{ }same{ }quasi-split{ }cuspidal{ }trace.
Linearity{ }permits{ }summing{ }the{ }truncated{ }coefficients{ }and{ }tuples.
Using{ }the{ }cuspidal{ }realization{ }of{ }the{ }good{ }bounded{ }space{ }from
D.3.1,{ }the{ }trace{ }is{ }therefore{ }its{ }dimension{ }for{ }the{ }identity
test{ }away{ }from{ }the{ }chosen{ }places.{ }The{ }same{ }calculation{ }applies{ }to{ }any
power{ }of{ }a{ }common{ }level-preserving{ }Hecke{ }operator{ }away{ }from{ }these
places{ }by{ }averaging{ }its{ }translates{ }on{ }both{ }sides{ }by{ }the{ }level.
Newton's{ }identities{ }then{ }give{ }equality{ }of{ }characteristic{ }polynomials.

On{ }the{ }definite{ }side{ }the{ }transferred{ }real{ }test{ }has{ }trace{ }one{ }on
the{ }selected{ }compact{ }type,{ }not{ }its{ }dimension.{ }For{ }each{ }free
finite-level{ }class,{ }the{ }right{ }compact{ }regular{ }representation
contains{ }that{ }type{ }with{ }multiplicity{ }equal{ }to{ }its{ }dimension.
The{ }trace{ }contributed{ }by{ }the{ }class{ }is{ }therefore{ }exactly
\begin{math}\deg_{\mathrm{Bes}}\end{math}.{ }Omitting{ }the{ }finite{ }good{ }projectors{ }can{ }only
increase{ }this{ }trace,{ }because{ }their{ }action{ }on{ }the{ }multiplicity
space{ }is{ }orthogonal{ }projection.{ }Refining{ }the{ }definite{ }level
multiplies{ }the{ }mass{ }by{ }\begin{math}|\mathnormal{G}|\end{math},{ }and{ }freeness{ }turns{ }this{ }mass{ }into
the{ }number{ }of{ }classes.{ }This{ }proves{ }(D.14){ }with{ }its{ }stated
normalization. The Weyl formula [\bref{17}] gives the displayed
dimension{ }since{ }the{ }highest-weight{ }shift{ }cancels{ }\begin{math}\mathnormal{j}-\mathnormal{i}\end{math}{ }in{ }each
numerator.{ }The{ }sphere{ }of{ }first{ }columns{ }gives
\[
 \NumberedFormula{\operatorname{vol}\mathnormal{U}(\mathnormal{j})/\operatorname{vol}\mathnormal{U}(\mathnormal{j}-1) = 2\pi^{\mathnormal{j}}/(\mathnormal{j}-1)!.}\tag{D.15}
\] With compact dual of probability mass one, the formal degree comparison uses [\bref{76}, Corollary 5.2]. In the product, differences within the first \begin{math}\mathnormal{k}-1\end{math} consecutive parameters cancel their denominators. Each of the \begin{math}\mathnormal{m}(\mathnormal{k}-1)\end{math} mixed differences is at least \begin{math}\mathnormal{w}(\mathnormal{v})\end{math}, and all remaining factors are positive integers. Bounding at most \begin{math}mr\end{math} differences by \begin{math}\mathnormal{w}(\mathnormal{v})\mathnormal{e}^{1/\mathnormal{x}}\end{math} yields the two sides of (D.15), both with denominator \begin{math}\prod_{\ell = \mathnormal{k}-1}^{\mathnormal{r}-1}\ell!\end{math}.

\arithmeticsubsection{The two geometric estimates and their scale}

Set
\begin{displaymath}
 \mathnormal{M} = \frac{\mathnormal{C}^{2}}{\deg_{\mathrm{Bes}}\operatorname{mass}_{\mathnormal{r}}},\qquad
 \mathnormal{D} = |\mathnormal{J}|\mathnormal{C},\qquad \tau = \mathnormal{b}^{kf/4},\qquad \mathnormal{M}_{\mathnormal{A}} = \mathnormal{b}^{-6\mathnormal{k}|\mathnormal{A}|}\mathnormal{M}.
\end{displaymath}
At{ }each{ }place{ }in{ }a{ }subset{ }\begin{math}\mathnormal{A}\end{math}{ }of{ }the{ }\begin{math}\mathnormal{g}_{0}\end{math}{ }places{ }prescribe{ }one{ }nonzero{ }frame{ }vector{ }in{ }the{ }standard{ }or{ }dual{ }module.{ }Let{ }\begin{math}\mathnormal{F}_{\mathnormal{A}}\end{math}{ }be{ }their{ }common{ }stabilizer.{ }Let{ }\begin{math}\Omega_{\mathnormal{A}}\end{math}{ }consist{ }of{ }those{ }elements{ }of{ }\begin{math}\mathnormal{F}_{\mathnormal{A}}\end{math}{ }where{ }all{ }leading{ }augmented{ }frame{ }minors{ }are{ }nonzero{ }at{ }some{ }one{ }\begin{math}\mathnormal{g}_{0}\end{math}{ }place.{ }For{ }the{ }full{ }set{ }use{ }\begin{math}\Omega_{\mathnormal{A}} = \mathnormal{F}_{\mathnormal{A}}\end{math}.{ }The{ }two{ }required{ }conclusions{ }of{ }the{ }orbital{ }calculation{ }are
\begin{align*}
 \sum_{\mathnormal{s} \in \Omega_{\mathnormal{A}}}\Theta(\mathnormal{s})&\leq (1+4\mathnormal{b}^{-4})\mathnormal{M}_{\mathnormal{A}}, \tag{D.16}\\
 \sum_{\mathnormal{s} \in JG_{\mathnormal{i}}}\|\mathnormal{K}(\mathnormal{s})-\mathnormal{T}(\mathnormal{s})\|_{\mathrm{HS}}^{2}&\leq \mathnormal{b}^{-12}\mathnormal{D}. \tag{D.17}
\end{align*}
Here{ }is{ }how{ }the{ }different{ }scales{ }arise.{ }The{ }class{ }and{ }group{ }orders{ }give
\begin{displaymath}
 \frac{\mathnormal{M}}{\mathnormal{D}} = \frac{(\mathnormal{N}^{\mathnormal{k}}-1)^{\mathnormal{f}}\operatorname{mass}_{\mathnormal{k}}\,\mathnormal{d}_{\mathnormal{B}}}
 {\mathnormal{U}_{0}\deg_{\mathrm{Bes}}\operatorname{mass}_{\mathnormal{r}}},
 \qquad \mathnormal{U}_{0} = \mathnormal{g}^{fa(2\mathnormal{k}+2\mathnormal{a}+1)} .
\end{displaymath}
In{ }the{ }Shimura{ }mass{ }formula{ }[\bref{36}]{ }the{ }consecutive{ }mass{ }ratio{ }differs{ }from
\begin{math}(\operatorname{rd}_{\mathnormal{E}}^{\mathnormal{j}+1/2}\mathnormal{j}!/(2\pi)^{\mathnormal{j}+1})^{\mathnormal{f}}\end{math}
by{ }a{ }factor{ }with{ }absolute{ }logarithm{ }at{ }most{ }\begin{math}\mathnormal{f}\log\zeta(\mathnormal{j}+1) \ll \mathnormal{f}2^{-\mathnormal{j}}\end{math},{ }using{ }the{ }Euler{ }product{ }and{ }the{ }integral{ }test.{ }This{ }is{ }(D.18).{ }Thus{ }the{ }factor{ }in{ }the{ }open{ }packet{ }normalization
\[
 \NumberedFormula{(1-\mathnormal{N}^{-\mathnormal{k}})^{-\mathnormal{f}}\frac{\operatorname{mass}_{\mathnormal{r}}}{\operatorname{mass}_{\mathnormal{k}}}
 \prod_{\mathnormal{j} = \mathnormal{k}}^{\mathnormal{r}-1}
 \left(\frac{(2\pi)^{\mathnormal{j}+1}}{\operatorname{rd}_{\mathnormal{E}}^{\mathnormal{j}+1/2}\mathnormal{j}!}\right)^{\mathnormal{f}}}\tag{D.18}
\]
has{ }logarithm{ }\begin{math}\mathnormal{O}(\mathnormal{f}(2^{-\mathnormal{k}}+\mathnormal{N}^{-\mathnormal{k}})) = \mathnormal{o}(\mathnormal{b}^{-9})\end{math}.{ }In{ }\begin{math}\mathnormal{M}/\mathnormal{D}\end{math},{ }the{ }factorials{ }from{ }(D.15){ }and{ }(D.18){ }instead{ }leave{ }\begin{math}\log((\mathnormal{k}-1)!)\end{math}{ }per{ }place.{ }With{ }\begin{math}\bar{\mathnormal{w}} = \mathnormal{f}^{-1}\sum_{\mathnormal{v}}\log \mathnormal{w}(\mathnormal{v})\end{math},{ }the{ }principal{ }terms{ }in{ }\begin{math}\mathnormal{f}^{-1}\log(\mathnormal{M}/\mathnormal{D})\end{math}{ }besides{ }this{ }factorial{ }and{ }\begin{math}\mathnormal{f}^{-1}\log \mathnormal{d}_{\mathnormal{B}}\end{math}{ }are
\begin{displaymath}
 \mathnormal{k}\{\log \mathnormal{N}-\mathnormal{m}\bar{\mathnormal{w}}-(\mathnormal{m}-1)\log(\operatorname{rd}_{\mathnormal{E}}/(2\pi))-(\mathnormal{m}-2)\log \mathnormal{g}\}.
\end{displaymath}
The{ }prime{ }window{ }reduces{ }these{ }to{ }\begin{math}\mathnormal{k}(\log \mathnormal{g}-\tfrac{15}{2}\log \mathnormal{b})+\mathnormal{O}(\mathnormal{k})\end{math}.{ }The{ }errors{ }\begin{math}\mathnormal{O}(\mathnormal{m}^{2}\log \mathnormal{b}+mr/\mathnormal{x})\end{math}{ }are{ }\begin{math}\mathnormal{o}(\mathnormal{k})\end{math}.{ }The{ }symmetric-power{ }dimensions{ }put{ }\begin{math}\mathnormal{f}^{-1}\log \mathnormal{d}_{\mathnormal{B}}+\log((\mathnormal{k}-1)!)\end{math}{ }between{ }\begin{math}0\end{math}{ }and{ }\begin{math}\tfrac{5}{4} \mathnormal{k}\log \mathnormal{b}\end{math}.{ }Allowing{ }\begin{math}\tfrac{1}{8} \mathnormal{k}\log \mathnormal{b}\end{math}{ }for{ }errors{ }gives
\begin{displaymath}
 \tau^{44}\mathnormal{D} \leq \mathnormal{M},\qquad 2(\mathnormal{b}^{6}/\mathnormal{g})^{kf}\mathnormal{M} \leq \mathnormal{D}.
\end{displaymath}

\arithmeticsubsection{The determinant and the order of summation}

Write{ }\begin{math}\mathnormal{Z}\end{math}{ }for{ }the{ }pairing{ }of{ }the{ }augmented{ }frames,{ }\begin{math}\mathnormal{Z}_{\mathnormal{a}}\end{math}{ }for{ }its{ }leading{ }\begin{math}\mathnormal{a}\end{math}-block{ }and{ }\begin{math}\mathnormal{e}\end{math}{ }for{ }the{ }last{ }coordinate.{ }Interchange{ }the{ }two{ }block{ }columns{ }of{ }the{ }joint{ }Gram{ }matrix{ }with{ }diagonal{ }blocks{ }\begin{math}-Nee^{*}\end{math}{ }and{ }off-diagonal{ }blocks{ }\begin{math}\mathnormal{Z},\mathnormal{Z}^{*}\end{math}.{ }The{ }Schur{ }complement{ }for{ }invertible{ }\begin{math}\mathnormal{Z}\end{math}{ }contains{ }a{ }rank-one{ }correction.{ }Since{ }\begin{math}\mathnormal{e}^{*}\mathnormal{Z}^{-1}\mathnormal{e} = \det \mathnormal{Z}_{\mathnormal{a}}/\det \mathnormal{Z}\end{math},{ }the{ }signed{ }determinant{ }equals
\begin{math}|\det \mathnormal{Z}|^{2}-\mathnormal{N}^{2}|\det \mathnormal{Z}_{\mathnormal{a}}|^{2}\end{math},{ }also{ }at{ }singular{ }\begin{math}\mathnormal{Z}\end{math}{ }by{ }continuity.{ }This{ }is{ }the bordered-Gram determinant difference.{ }At{ }a{ }fixed{ }residue{ }and{ }pair{ }of{ }classes,{ }a{ }link{ }is{ }the{ }image{ }of{ }\begin{math}\mathnormal{X}^{\perp} \cap (\gamma \mathnormal{X})^{\perp}\end{math}{ }under{ }\begin{math}\mathnormal{v} \mapsto ([\mathnormal{v}],[\gamma^{-1}\mathnormal{v}])\end{math}{ }in{ }the{ }two{ }middle{ }quotients,{ }with{ }\begin{math}\mathnormal{X}\end{math}{ }the{ }isotropic{ }span.{ }The{ }required{ }open{ }estimate{ }first{ }sums{ }the{ }cut{ }amplitudes{ }\emph{within} each{ }link{ }and{ }only{ }then{ }squares.

\arithmeticsection{Orbital estimates for the open links in the relative trace}

We{ }prove{ }the{ }geometric{ }part{ }of{ }the{ }first{ }energy{ }estimate,{ }using{ }the{ }lattice{ }datum,{ }the{ }cut{ }Bessel{ }vectors{ }with{ }their{ }norm,{ }tail{ }and{ }Schur{ }estimates,{ }and{ }the{ }Shimura{ }mass{ }formula{ }[\bref{36}].{ }Here{ }\begin{math}\mathnormal{n} = \rho+1 = \mathnormal{m}/2\end{math}{ }is{ }the{ }length{ }of{ }the{ }augmented{ }frame,{ }distinct{ }from{ }the{ }eventual{ }number{ }of{ }selected{ }rows.{ }Put
\begin{displaymath}
 \mathnormal{r} = \mathnormal{k}+2\rho+1,\quad \mathnormal{k} = \kappa,\quad \mathnormal{d}_{\mathnormal{a}} = \mathnormal{k}-1+2(\rho-\mathnormal{a}),
 \quad \mathnormal{s}_{\mathnormal{U}} = \sum_{\mathnormal{a} < \rho}\mathnormal{d}_{\mathnormal{a}} = \rho(\mathnormal{k}+\rho),\quad \mathnormal{F} = \mathnormal{E}^{+}.
\end{displaymath}
Write{ }\begin{math}\mathnormal{V} = 2^{\mathnormal{f}}|\mathnormal{D}_{\mathnormal{E}}|^{-1/2}\end{math},{ }where{ }\begin{math}\mathnormal{D}_{\mathnormal{E}}\end{math}{ }is{ }the{ }field{ }discriminant,{ }and{ }\begin{math}\mathnormal{g} = \mathnormal{g}_{0}\mathnormal{g}_{1}\end{math}.{ }Denote{ }the{ }different{ }generator{ }by{ }\begin{math}\pi_{\mathnormal{E}}\end{math}{ }and{ }the{ }marked{ }element{ }of{ }norm{ }\begin{math}\mathnormal{N}\end{math}{ }by{ }\begin{math}\varpi\end{math}.{ }They{ }play{ }different{ }roles{ }in{ }the{ }calculation.

\arithmeticsubsection{Coordinates, stabilizers and Haar measures}

Let{ }\begin{math}\mathnormal{e}_{\mathnormal{a}},\mathnormal{e}_{\mathnormal{a}}^{*}\end{math}{ }be{ }the{ }hyperbolic{ }pairs,{ }numbered{ }from{ }zero,{ }and{ }\begin{math}\mathnormal{z}\end{math}{ }the{ }marked{ }vector{ }of{ }norm{ }\begin{math}-\mathnormal{N}\end{math},{ }scaled{ }to{ }norm{ }\begin{math}-1\end{math}{ }in{ }real{ }coordinates.{ }Write{ }\begin{math}\mathnormal{h}(\mathnormal{v},\mathnormal{w}) = \mathnormal{v}^{*}Jw\end{math}.{ }On{ }removing{ }one{ }pair,{ }with{ }remaining{ }Gram{ }matrix{ }\begin{math}\mathnormal{J}'\end{math},{ }put
\begin{displaymath}
 \mathnormal{n}(\mathnormal{v},\beta) =
 \begin{pmatrix}1&-\mathnormal{v}^{*}\mathnormal{J}'&\beta-\tau \mathnormal{h}(\mathnormal{v},\mathnormal{v})\\0&1&\mathnormal{v}\\0&0&1\end{pmatrix},
 \qquad \beta+\bar{\beta} = 0,\qquad \tau+\bar{\tau} = 1 .
\end{displaymath}
These{ }transformations{ }preserve{ }\begin{math}\mathnormal{J}\end{math}.{ }Their{ }product{ }adds{ }the{ }horizontal{ }vectors{ }and{ }translates{ }the{ }new{ }skew{ }coordinate{ }by{ }a{ }bilinear{ }expression.{ }Thus{ }\begin{math}\eta_{\mathnormal{a}} = dv\,\mathnormal{d}\beta\end{math}{ }is{ }two-sided{ }Haar{ }on{ }this{ }group{ }\begin{math}\mathnormal{N}_{\mathnormal{a}}\end{math}.{ }The{ }next{ }isometry{ }group{ }acts{ }on{ }\begin{math}\mathnormal{v}\end{math}{ }with{ }additive{ }modulus{ }one{ }and{ }fixes{ }\begin{math}\beta\end{math}.{ }Consequently{ }\begin{math}\omega_{\mathnormal{l}} = \eta_{0}*\cdots *\eta_{\mathnormal{l}-1}\end{math}{ }is{ }Haar{ }on{ }\begin{math}\mathnormal{N}_{< \mathnormal{l}}\end{math},{ }normalized{ }under{ }conjugation{ }by{ }the{ }isometries{ }\begin{math}\mathnormal{H}_{\mathnormal{l}}\end{math}{ }fixing{ }the{ }first{ }\begin{math}\mathnormal{l}\end{math}{ }pairs.{ }The{ }group{ }preserving{ }the{ }first{ }\begin{math}\mathnormal{l}\end{math}{ }frame{ }vectors{ }up{ }to{ }earlier{ }vectors{ }with{ }diagonal{ }one{ }is{ }\begin{math}\mathnormal{Q}_{\mathnormal{l}} = \mathnormal{H}_{\mathnormal{l}}\mathnormal{N}_{< \mathnormal{l}}\end{math}{ }for{ }\begin{math}\mathnormal{l} \leq \rho\end{math}.{ }At{ }the{ }next{ }stage{ }\begin{math}\mathnormal{H}_{\mathnormal{n}} = \mathnormal{H}\end{math}{ }fixes{ }\begin{math}\mathnormal{z}\end{math}{ }as{ }well,{ }\begin{math}\mathnormal{Q}_{\mathnormal{n}} = HU\end{math},{ }\begin{math}\mathnormal{U} = \mathnormal{N}_{< \rho}\end{math}.{ }Set{ }\begin{math}\mathnormal{Q}_{\mathnormal{n}+1} = \mathnormal{U}\end{math},{ }\begin{math}\mathnormal{H}_{\mathnormal{n}+1} = 1\end{math},{ }\begin{math}\eta_{\rho} = \eta_{\mathnormal{n}} = \delta_{1}\end{math}.

For{ }a{ }class{ }lattice{ }the{ }marked{ }basis{ }change{ }replaces{ }the{ }relevant{ }norm-one{ }coordinate{ }\begin{math}\mathnormal{o}\end{math}{ }by{ }\begin{math}\mathnormal{e}_{\mathnormal{o}}/\bar\varpi+\mathnormal{z}/\mathnormal{N}\end{math}{ }in{ }the{ }middle{ }block.{ }Its{ }Gram{ }block{ }with{ }\begin{math}\mathnormal{z}\end{math}{ }is
\begin{math}\left(\begin{smallmatrix}0&-1\\-1&-\mathnormal{N}\end{smallmatrix}\right)\end{math}.
Thus{ }the{ }free{ }row{ }at{ }each{ }removal{ }is{ }a{ }dual{ }lattice{ }row,{ }with{ }determinant{ }contribution{ }\begin{math}\mathnormal{N}^{\mathnormal{f}}\end{math}{ }in{ }the{ }real{ }covolume.{ }Once{ }this{ }row{ }is{ }chosen{ }at{ }level{ }\begin{math}\mathnormal{g}\end{math},{ }the{ }last{ }entry{ }is{ }particular{ }solution{ }\begin{math}-\tau \mathnormal{h}(\mathnormal{v},\mathnormal{v})\end{math}{ }plus{ }the{ }level{ }skew{ }lattice.{ }This{ }is{ }valid{ }also{ }at{ }2{ }by{ }the{ }integral{ }trace-one{ }choice{ }\begin{math}\tau = -\zeta_{3}\end{math}.{ }The{ }real{ }choice{ }is{ }\begin{math}1/2\end{math},{ }which{ }merely{ }shears{ }the{ }skew{ }coordinate.{ }One{ }complex{ }entry{ }has{ }covolume{ }\begin{math}\mathnormal{V}^{-1}\end{math}{ }and{ }the{ }skew{ }lattice{ }has{ }covolume{ }\begin{math}|\mathnormal{D}_{\mathnormal{F}}|^{1/2} = |\mathnormal{D}_{\mathnormal{E}}|^{1/4}\end{math}{ }by{ }finite{ }unramifiedness{ }and{ }the{ }skew{ }unit.{ }In{ }scaled{ }coordinates{ }write{ }\begin{math}\mathnormal{l}_{va} = \mathnormal{s}_{va}^{2}\end{math}{ }and
\begin{displaymath}
 \mathnormal{F}_{\mathrm{sc}} = \prod_{\mathnormal{v},\mathnormal{a} \leq \rho}\mathnormal{l}_{va}^{\mathnormal{d}_{\mathnormal{a}}+1},\qquad \mathnormal{l}_{\mathnormal{v}\rho} = \mathnormal{N}^{-1}.
\end{displaymath}
At{ }a{ }removal{ }the{ }\begin{math}\mathnormal{d}_{\mathnormal{a}}\end{math}{ }complex{ }entries{ }and{ }one{ }skew{ }entry{ }contribute{ }\begin{math}\mathnormal{g}^{2\mathnormal{d}_{\mathnormal{a}}+1} \mathnormal{l}_{va}^{-\mathnormal{d}_{\mathnormal{a}}-1}\mathnormal{l}_{\mathnormal{v}\rho}\end{math}{ }at{ }\begin{math}\mathnormal{v}\end{math}{ }(the{ }marked{ }column{ }supplies{ }\begin{math}\mathnormal{l}_{\mathnormal{v}\rho}\end{math}).{ }Multiplying{ }cancels{ }the{ }marked{ }determinant{ }at{ }each{ }removal.{ }Including{ }the{ }last{ }index{ }in{ }\begin{math}\mathnormal{F}_{\mathrm{sc}}\end{math}{ }gives
\begin{displaymath}
 \mathnormal{U}_{0} = \mathnormal{g}^{\mathnormal{f}\rho(2\mathnormal{k}+2\rho+1)},\qquad
 \nu \mathnormal{F}_{\mathrm{sc}} = \mathnormal{U}_{0}\mathnormal{N}^{-kf}\mathnormal{V}^{-\mathnormal{s}_{\mathnormal{U}}}|\mathnormal{D}_{\mathnormal{E}}|^{\rho/4}.
\end{displaymath}
The{ }free{ }rows{ }may{ }be{ }counted{ }successively{ }since{ }changing{ }a{ }representative{ }in{ }the{ }quotient{ }by{ }a{ }later{ }floor{ }acts{ }by{ }a{ }measure-preserving{ }shear{ }on{ }earlier{ }ones.

\paragraph{Transport of the actual class cutoffs.}
For{ }clarity,{ }consider{ }an{ }integral{ }Bessel{ }element{ }at{ }principal{ }position{ }between{ }two{ }classes.{ }Passing{ }to{ }the{ }middle{ }quotient{ }gives{ }a{ }principal-level{ }isometry{ }between{ }the{ }two{ }column{ }lattices{ }with{ }their{ }marked{ }gluing.{ }By{ }the{ }class{ }decomposition{ }and{ }freeness{ }this{ }identifies{ }the{ }classes{ }and{ }makes{ }the{ }middle{ }element{ }one.{ }Thus{ }the{ }rational{ }element{ }belongs{ }to{ }the{ }class{ }unipotent{ }lattice{ }\begin{math}\mathnormal{U}_{\mathnormal{c}}\end{math}.{ }Conversely{ }such{ }a{ }unipotent{ }has{ }trivial{ }real{ }phase{ }by{ }the{ }finite{ }congruence{ }and{ }the{ }product{ }formula.{ }At{ }residue{ }one,{ }summing{ }the{ }second{ }cutoff{ }over{ }\begin{math}\mathnormal{U}_{\mathnormal{c}}\end{math}{ }gives{ }one,{ }and{ }the{ }first{ }integrates{ }to{ }\begin{math}\nu\end{math}{ }on{ }unipotent{ }fibres.{ }The{ }remaining{ }Bessel{ }pairing{ }is{ }the{ }identity{ }in{ }the{ }class{ }basis.

Now{ }fix{ }an{ }integral{ }Bessel{ }lift{ }of{ }\begin{math}\mathnormal{t} \in \mathnormal{J}\end{math}.{ }For{ }each{ }source{ }class{ }decompose{ }the{ }translated{ }finite{ }middle{ }component{ }using{ }the{ }column{ }representatives.{ }This{ }determines{ }the{ }target{ }class{ }and{ }a{ }rational{ }middle{ }element.{ }In{ }these{ }coordinates{ }the{ }remaining{ }required{ }lift{ }is{ }a{ }unipotent{ }in{ }a{ }prescribed{ }open{ }finite{ }adelic{ }coset.{ }The{ }horizontal{ }and{ }central{ }coordinates{ }above{ }give{ }affine{ }coordinates{ }for{ }rational{ }approximation,{ }so{ }a{ }rational{ }lift{ }exists.{ }The{ }ratio{ }of{ }any{ }two{ }choices{ }has{ }principal{ }position{ }and{ }the{ }preceding{ }argument{ }gives{ }uniqueness{ }modulo{ }the{ }class{ }actions.{ }To{ }compare{ }cutoffs{ }after{ }left{ }translation,{ }on{ }a{ }double{ }orbit{ }of{ }\begin{math}\gamma\end{math}{ }first{ }sum{ }the{ }target{ }cutoff{ }over{ }the{ }right{ }lattice.{ }Next{ }integrate{ }the{ }other{ }cutoff{ }over{ }the{ }translates{ }by
\begin{math}(\mathnormal{U}_{\mathnormal{c}} \cap \gamma \mathnormal{U}_{\mathnormal{c}'}\gamma^{-1})\backslash \mathnormal{U}_{\mathnormal{c}}\end{math}.
The{ }resulting{ }integral{ }is{ }exactly{ }over{ }the{ }quotient{ }by{ }the{ }intersection{ }and{ }is{ }independent{ }of{ }both{ }partitions.{ }The{ }Bessel{ }action{ }is{ }unitary{ }on{ }the{ }class{ }fibre,{ }so{ }translation{ }gives
\begin{displaymath}
 \mathnormal{K}(ts) = \mathnormal{T}_{\mathnormal{S}}(\mathnormal{t})\mathnormal{K}(\mathnormal{s}),\qquad \mathnormal{T}_{\mathnormal{S}}(ts) = \mathnormal{T}_{\mathnormal{S}}(\mathnormal{t})\mathnormal{T}_{\mathnormal{S}}(\mathnormal{s}),\qquad \mathnormal{T}_{\mathnormal{S}}(1) = 1 .
\end{displaymath}
If{ }\begin{math}\mathnormal{s} \in \mathnormal{G}_{\mathnormal{i}}\end{math},{ }a{ }fixed{ }class{ }requires{ }a{ }middle{ }element{ }integral{ }and{ }principal{ }at{ }the{ }other{ }prime.{ }Single-level{ }freeness{ }forces{ }it{ }to{ }be{ }the{ }identity.{ }Conversely{ }a{ }unipotent{ }residue{ }acts{ }on{ }every{ }class{ }by{ }the{ }same{ }phase{ }by{ }rational{ }approximation.{ }With{ }the{ }pairing{ }linear{ }in{ }its{ }second{ }variable{ }the{ }unfolded{ }amplitude{ }has{ }phase{ }\begin{math}\chi_{\infty}(\mathnormal{u})\end{math},{ }and{ }taking{ }its{ }conjugate{ }for{ }the{ }matrix{ }gives{ }\begin{math}\chi_{\mathnormal{f}}(\mathnormal{u})\end{math}.{ }This{ }proves{ }\begin{math}\operatorname{tr}\mathnormal{T}_{\mathnormal{S}}(\mathnormal{s}) = \mathnormal{C}\chi_{\mathnormal{U}}(\mathnormal{s})\end{math}{ }with{ }extension{ }by{ }zero{ }on{ }the{ }other{ }residues.

At{ }a{ }real{ }place{ }use{ }\begin{math}\mathnormal{A} = \mathbb{C}\end{math},{ }\begin{math}\operatorname{md}(\mathnormal{a}) = |\mathnormal{a}|^{2}\end{math},{ }ordinary{ }Lebesgue{ }measure{ }and{ }\begin{math}\psi_{\mathnormal{A}}(\mathnormal{a}) = \exp(2\mathnormal{i}\operatorname{Im}\mathnormal{a})\end{math}.{ }Here{ }the{ }local{ }level{ }is{ }one.{ }In{ }the{ }finite{ }calculation{ }use{ }a{ }finite{ }conjugation-stable{ }product{ }\begin{math}\mathnormal{A} = \prod_{\mathnormal{w} \in \mathnormal{T}}\mathnormal{E}_{\mathnormal{w}}\end{math},{ }\begin{math}\mathnormal{R} = \prod_{\mathnormal{w} \in \mathnormal{T}}\mathcal{O}_{\mathnormal{w}}\end{math},{ }product{ }modulus,{ }and{ }\begin{math}\psi_{\mathnormal{A}}(\mathnormal{a}) = \psi_{\mathnormal{T}}(-\mathnormal{a}/\pi_{\mathnormal{E}})\end{math}{ }with{ }the{ }usual{ }adelic{ }character{ }on{ }the{ }right.{ }The{ }ring{ }\begin{math}\mathnormal{R}\end{math}{ }is{ }self-dual{ }for{ }this{ }character{ }by{ }the{ }definition{ }of{ }the{ }different.{ }Its{ }volume{ }and{ }that{ }of{ }its{ }integral{ }skew{ }module{ }are{ }one.{ }Write{ }\begin{math}\mathnormal{g}\end{math}{ }also{ }for{ }the{ }local{ }level,{ }and
\begin{displaymath}
 {\mathrm{fl}}_{\mathnormal{a}}(\mathnormal{u}) =\operatorname{md}(\mathnormal{u})^{\mathnormal{d}_{\mathnormal{a}}+1/2},\qquad
 \mathnormal{v}_{\mathnormal{U}} = \prod_{\mathnormal{a} < \rho}{\mathrm{fl}}_{\mathnormal{a}}(\mathnormal{g}).
\end{displaymath}
At{ }finite{ }level{ }the{ }principal{ }unipotent{ }subgroup{ }has{ }volume{ }\begin{math}\mathnormal{v}_{\mathnormal{U}} = \mathnormal{U}_{0}^{-1}\end{math}{ }if{ }\begin{math}\mathnormal{T}\end{math}{ }includes{ }all{ }level{ }places.{ }The{ }factor{ }\begin{math}1/2\end{math}{ }in{ }the{ }exponent{ }is{ }the{ }restriction{ }of{ }a{ }fixed-field{ }dilation{ }to{ }the{ }skew{ }line.

\paragraph{Disintegration in the prescribed order.}
Let{ }\begin{math}\mathnormal{f}_{\mathnormal{a}+1} = \mathnormal{e}_{\mathnormal{a}}\end{math}{ }for{ }\begin{math}\mathnormal{a} < \rho\end{math}{ }and{ }\begin{math}\mathnormal{f}_{\mathnormal{n}} = \mathnormal{z}\end{math}.{ }Let{ }\begin{math}\mathnormal{w}_{\mathnormal{a}}(\mathnormal{c})\end{math}{ }interchange{ }\begin{math}\mathnormal{e}_{\mathnormal{a}},\mathnormal{e}_{\mathnormal{a}}^{*}\end{math}{ }with{ }respective{ }factors{ }\begin{math}\mathnormal{c},\bar{\mathnormal{c}}^{-1}\end{math},{ }fixing{ }the{ }other{ }coordinates.{ }On{ }\begin{math}\mathnormal{H}_{\mathnormal{a}}\end{math}{ }take{ }\begin{math}\theta_{\mathnormal{a}}\end{math}{ }carried{ }by{ }\begin{math}\mathnormal{w}_{\mathnormal{a}}(\mathnormal{c})^{-1}\mathnormal{u}\end{math},{ }\begin{math}\mathnormal{u} \in \mathnormal{N}_{\mathnormal{a}}\end{math},{ }with{ }density
\begin{math}\operatorname{md}(\mathnormal{c})^{\mathnormal{d}_{\mathnormal{a}}}\,dc\,\mathnormal{d}\eta_{\mathnormal{a}}(\mathnormal{u})\end{math}.{ }Under{ }\begin{math}\sigma \mapsto \sigma^{-1}\mathnormal{e}_{\mathnormal{a}}\end{math}{ }this{ }is{ }the{ }measure{ }on{ }the{ }norm-zero{ }quadric.{ }Indeed{ }the{ }opposite{ }coefficient{ }is{ }\begin{math}\mathnormal{c}\end{math},{ }and{ }the{ }horizontal{ }coordinates{ }scale{ }by{ }\begin{math}\mathnormal{c}\end{math}.{ }Solving{ }the{ }norm{ }equation{ }for{ }the{ }remaining{ }scalar{ }removes{ }precisely{ }the{ }extra{ }Jacobian{ }on{ }its{ }skew{ }parameter.{ }In{ }real{ }coordinates{ }the{ }norm{ }variable{ }here{ }is{ }\begin{math}\mathnormal{h}/2\end{math},{ }giving{ }the{ }same{ }rule.{ }The{ }zero{ }opposite-coordinate{ }locus{ }has{ }measure{ }zero{ }by{ }local{ }regular{ }charts.{ }Use{ }the{ }corresponding{ }measure{ }on{ }the{ }marked{ }quadric{ }for{ }\begin{math}\theta_{\rho}\end{math}{ }and{ }Haar{ }on{ }\begin{math}\mathnormal{H}\end{math}{ }for{ }\begin{math}\theta_{\mathnormal{n}}\end{math},{ }of{ }mass{ }one{ }on{ }\begin{math}\mathnormal{H}\end{math}{ }at{ }infinity{ }and{ }on{ }\begin{math}\mathnormal{H} \cap \mathnormal{K}\end{math}{ }at{ }finite{ }level.{ }Disintegrating
additive{ }Haar{ }measure{ }in{ }the{ }ambient{ }space{ }gives{ }invariance{ }of{ }the
measures{ }on{ }the{ }quadrics{ }for{ }almost{ }every{ }level.{ }In{ }a{ }regular{ }chart
the{ }integral{ }of{ }a{ }compactly{ }supported{ }test{ }function{ }varies
continuously{ }with{ }the{ }level,{ }so{ }invariance{ }holds{ }at{ }each{ }fixed{ }level.
On{ }the{ }zero{ }cone{ }we{ }may{ }omit{ }the{ }origin{ }by{ }the{ }integrability{ }estimates
below.

Put
\begin{displaymath}
 \lambda_{\mathnormal{l}} = \theta_{\mathnormal{l}}*\cdots *\theta_{0},\quad \Theta = \lambda_{\mathnormal{n}},\quad
 \mathnormal{M}_{\mathnormal{j}} = (\eta_{\mathnormal{j}-1}*\theta_{\mathnormal{j}-1})*\cdots*(\eta_{0}*\theta_{0}),\quad
 \mathnormal{M} = \mathnormal{M}_{\mathnormal{n}+1} = du*\Theta .
\end{displaymath}
We{ }interpret{ }an{ }empty{ }product{ }as{ }a{ }point{ }mass.{ }To{ }check{ }local
finiteness{ }at{ }each{ }stage,{ }take{ }a{ }compact{ }set{ }and{ }project{ }it{ }to{ }the
orbit.{ }The{ }image{ }is{ }compact.{ }On{ }every{ }fibre{ }meeting{ }the{ }set,{ }the
stabilizer{ }measure{ }of{ }the{ }compact{ }difference{ }set{ }bounds{ }the{ }measure{ }of
the{ }intersection.{ }The{ }stabilizer{ }of{ }the{ }current{ }vector{ }in{ }\begin{math}\mathnormal{H}_{\mathnormal{a}}\end{math}{ }is{ }\begin{math}\mathnormal{N}_{\mathnormal{a}}\mathnormal{H}_{\mathnormal{a}+1}\end{math},{ }with{ }just{ }\begin{math}\mathnormal{H}\end{math}{ }at{ }the{ }marked{ }stage.{ }Thus{ }induction{ }from{ }the{ }top{ }gives{ }right{ }Haar{ }at{ }each{ }stage.{ }These{ }groups{ }are{ }unimodular{ }by{ }the{ }nondegenerate{ }invariant{ }trace{ }pairing{ }on{ }the{ }isometry{ }Lie{ }algebra.{ }In{ }the{ }real{ }Haar{ }coordinates{ }\begin{math}\mathnormal{Y} = JX\end{math}{ }for{ }tangent{ }matrices{ }\begin{math}\mathnormal{X}\end{math},{ }deletion{ }of{ }a{ }pair{ }selects{ }one{ }skew{ }entry,{ }the{ }complementary{ }complex{ }entries{ }and{ }their{ }stabilizer{ }coordinates{ }with{ }determinant{ }of{ }absolute{ }value{ }one.{ }In{ }fact{ }the{ }orbit{ }differential{ }is{ }\begin{math}-JY \mathnormal{e}_{\mathnormal{a}}\end{math},{ }and{ }the{ }dependent{ }coordinate{ }is{ }the{ }real{ }norm{ }coordinate.{ }At{ }the{ }marked{ }vector{ }the{ }parametrization{ }of{ }the{ }negative{ }coefficient{ }by{ }\begin{math}\mathnormal{e}^{\mathnormal{i}\phi}(1+\|\mathnormal{v}\|^{2})^{1/2}\end{math}{ }gives{ }density{ }\begin{math}\mathnormal{d}\phi\,dv\end{math}{ }after{ }division{ }by{ }the{ }norm{ }differential.{ }Equivalently,{ }projecting{ }onto{ }\begin{math}\mathnormal{c} = \mathnormal{h}(\mathnormal{z},\sigma^{-1}\mathnormal{z})\end{math}{ }gives
\begin{displaymath}
 \mathnormal{s}_{\mathnormal{k}}(|\mathnormal{c}|^{2}-1)_{+}^{\mathnormal{k}-1}\,dc,\qquad \mathnormal{s}_{\mathnormal{k}} = 2\pi^{\mathnormal{k}}/(\mathnormal{k}-1)! ,
\end{displaymath}
with{ }probability{ }angular{ }measure.{ }Accounting{ }for{ }probability{ }Haar{ }on{ }the{ }last{ }compact{ }factor{ }gives,{ }in{ }the{ }real{ }normalization{ }of{ }the{ }Schur{ }estimate,
\begin{displaymath}
 \mathnormal{M} = \lambda_{*}\,dy,\qquad \Theta = \lambda_{*}\,\mathnormal{d}\dot{\mathnormal{y}}\ \text{on } \mathnormal{U}\backslash \mathnormal{G},\qquad
 \lambda_{*} =\operatorname{vol}\mathnormal{U}(\mathnormal{r})/\operatorname{vol}\mathnormal{U}(\mathnormal{k}) = 1/\mathnormal{a}_{\mathnormal{H}} .
\end{displaymath}
For{ }later{ }changes{ }on{ }quotients,{ }if{ }\begin{math}\mathnormal{M} = \lambda*\mu\end{math}{ }with{ }right{ }Haar{ }\begin{math}\lambda\end{math}{ }on{ }\begin{math}\mathnormal{L}\end{math},{ }take{ }any{ }strictly{ }positive{ }\begin{math}\mathnormal{a} \in \mathnormal{L}^{1}(\mathnormal{M})\end{math}{ }and{ }put{ }\begin{math}\mathnormal{A}(\mathnormal{z}) = \int_{\mathnormal{L}} \mathnormal{a}(hz)\mathnormal{d}\lambda(\mathnormal{h})\end{math}.{ }This{ }is{ }positive,{ }left{ }\begin{math}\mathnormal{L}\end{math}-invariant{ }and{ }finite{ }\begin{math}\mu\end{math}-almost{ }everywhere.{ }Integration{ }first{ }in{ }\begin{math}\mathnormal{h}\end{math}{ }proves{ }for{ }invariant{ }\begin{math}\Phi\geq0\end{math}
\[
 \NumberedFormula{ \int\Phi\,\mathnormal{d}\mu = \int\Phi\,\mathnormal{a}/\mathnormal{A}\,dM.}\tag{D.19}
\]
In{ }particular{ }a{ }left{ }translate{ }of{ }\begin{math}\mu\end{math}{ }by{ }a{ }normalizer{ }preserving{ }\begin{math}\lambda\end{math}{ }has{ }the{ }same{ }integrals{ }on{ }this{ }class.{ }This{ }argument{ }avoids{ }dependence{ }on{ }the{ }orbit{ }sections.

\paragraph{The real open orbit and its residual stabilizer.}
Choose{ }the{ }two{ }ordered{ }frames
\begin{displaymath}
 \mathcal{F} = (\mathnormal{e}_{0},\ldots,\mathnormal{e}_{\rho-1},\mathnormal{z}),\qquad
 \mathcal{F}' = (\mathnormal{e}_{0}^{*},\ldots,\mathnormal{e}_{\rho-1}^{*},\mathnormal{x}_{0})
\end{displaymath}
with{ }\begin{math}\mathnormal{x}_{0}\end{math}{ }a{ }positive{ }unit{ }in{ }the{ }middle{ }\begin{math}\mathnormal{k}\end{math}-space.{ }Let{ }\begin{math}\mathnormal{p}\end{math}{ }project{ }on{ }the{ }last{ }frame{ }coordinate{ }and{ }\begin{math}\mathnormal{p}_{0} = 1-\mathnormal{p}\end{math}.{ }For{ }\begin{math}\mathnormal{X} = \mathnormal{y}\mathcal{F}\end{math},{ }define
\begin{displaymath}
 \mathnormal{Z} = \mathcal{F}^{*}JX,\quad \mathnormal{K}_{\mathnormal{Z}} = \mathnormal{Z}^{-*}pZ^{-1},\quad
 \Delta = 1-|(\mathnormal{Z}^{-1})_{nn}|^{2},\quad \mathnormal{D}(\mathnormal{Z}) = |\det \mathnormal{Z}|^{2}\Delta .
\end{displaymath}
On{ }\begin{math}\det \mathnormal{Z}\neq0\end{math},{ }\begin{math}\Delta > 0\end{math},{ }a{ }section{ }sends{ }the{ }two{ }frames{ }to
\begin{displaymath}
 \begin{aligned}
 \mathnormal{T}(\mathnormal{Z})&= -\mathnormal{p}-\tfrac{1}{2} \mathnormal{p}_{0} \mathnormal{K}_{\mathnormal{Z}}(1+\mathnormal{p}),\qquad \mathnormal{L} = \mathnormal{p}_{0}+\sqrt\Delta\,\mathnormal{p},\\
 \mathnormal{X}&= (\mathcal{F} \mathnormal{T}(\mathnormal{Z})+\mathcal{F}' \mathnormal{L})\mathnormal{Z},\\
 \mathnormal{X}'&= (\mathcal{F} \mathnormal{Z}^{-*}-XT(\mathnormal{Z}^{*}))\mathnormal{L}^{-1}.
 \end{aligned}
\end{displaymath}
and{ }fixes{ }the{ }positive{ }orthogonal{ }complement{ }of{ }\begin{math}\mathnormal{x}_{0}\end{math}{ }in{ }the{ }middle.
The{ }distinction{ }between{ }\begin{math}\mathnormal{T}(\mathnormal{Z}^{*})\end{math}{ }and{ }\begin{math}\mathnormal{T}(\mathnormal{Z})^{*}\end{math}{ }is{ }essential.
To{ }check{ }all{ }the{ }Gram{ }relations,{ }set{ }\begin{math}\mathnormal{Q} = \mathnormal{Z}^{-1}\end{math},{ }\begin{math}\mathnormal{T} = \mathnormal{T}(\mathnormal{Z})\end{math},
\begin{math}\widehat{\mathnormal{T}} = \mathnormal{T}(\mathnormal{Z}^{*})\end{math}{ }and{ }\begin{math}\widehat{\mathnormal{K}} = QpQ^{*}\end{math}.{ }The{ }original{ }frame
blocks{ }are{ }\begin{math}-\mathnormal{p},\mathnormal{p}_{0},\mathnormal{p}\end{math},{ }respectively.{ }Since{ }\begin{math}pT = \mathnormal{p}\widehat{\mathnormal{T}} = -\mathnormal{p}\end{math},
\begin{displaymath}
 \mathnormal{T}^{*}\mathnormal{p}_{0}+\mathnormal{p}_{0}\mathnormal{T} = -\mathnormal{K}_{\mathnormal{Z}}+(\mathnormal{K}_{\mathnormal{Z}})_{nn}\mathnormal{p},\qquad
 \widehat{\mathnormal{T}}+\widehat{\mathnormal{T}}^{*} = -2\mathnormal{p}-\widehat{\mathnormal{K}}+\widehat{\mathnormal{K}}_{nn}\mathnormal{p} .
\end{displaymath}
Both{ }terminal{ }entries{ }equal{ }\begin{math}|\mathnormal{Q}_{nn}|^{2} = 1-\Delta\end{math}.
It{ }follows{ }first{ }that{ }\begin{math}\mathcal{F}^{*}JX = \mathnormal{Z}\end{math}{ }and{ }\begin{math}\mathnormal{X}^{*}JX = -\mathnormal{p}\end{math}.
Writing{ }\begin{math}\mathnormal{X}' = (\mathcal{F}\mathnormal{Q}^{*}-\mathnormal{X}\widehat{\mathnormal{T}})\mathnormal{L}^{-1}\end{math}{ }then{ }gives
\begin{displaymath}
 \begin{aligned}
 \mathnormal{X}^{*}JX'&= (\mathnormal{I}+\mathnormal{p}\widehat{\mathnormal{T}})\mathnormal{L}^{-1} = \mathnormal{p}_{0},\\
 \mathnormal{X}'^{*}JX'&= \mathnormal{L}^{-1}
 (-\widehat{\mathnormal{K}}-\widehat{\mathnormal{T}}-\widehat{\mathnormal{T}}^{*}
                 -\widehat{\mathnormal{T}}^{*}\mathnormal{p}\widehat{\mathnormal{T}})\mathnormal{L}^{-1}
 = \mathnormal{L}^{-1}(\Delta \mathnormal{p})\mathnormal{L}^{-1} = \mathnormal{p} .
 \end{aligned}
\end{displaymath}
Thus{ }the{ }two{ }image{ }frames{ }have{ }exactly{ }the{ }original{ }Gram{ }blocks.
The{ }formula{ }later{ }written{ }with{ }\begin{math}\mathnormal{A}(\mathnormal{Z}^{*})\end{math}{ }is{ }the{ }same{ }section.

Here{ }is{ }the{ }Jacobian{ }independently{ }of{ }the{ }section.{ }Divide{ }ambient{ }column{ }measure{ }by{ }Hermitian{ }Gram{ }measure{ }with{ }complex{ }off-diagonal{ }coordinates{ }and{ }half{ }diagonal{ }coordinates.{ }The{ }tangent{ }map{ }at{ }the{ }frame{ }selects{ }these{ }coordinates{ }with{ }determinant{ }one{ }after{ }choosing{ }one{ }free{ }entry{ }from{ }each{ }conjugate{ }pair.{ }At{ }fixed{ }\begin{math}\mathnormal{Z}\end{math},{ }the{ }free{ }rows{ }in{ }\begin{math}XZ^{-1}\end{math}{ }are{ }\begin{math}(\mathnormal{L}_{1},\mathnormal{a})\end{math}{ }on{ }the{ }first{ }isotropic{ }space{ }and{ }\begin{math}(\mathnormal{B},\mathnormal{x})\end{math}{ }on{ }the{ }positive{ }middle{ }space.{ }They{ }satisfy
\begin{displaymath}
 \mathnormal{L}_{1}+\mathnormal{L}_{1}^{*}+\mathnormal{B}^{*}\mathnormal{B} = -(\mathnormal{K}_{\mathnormal{Z}})_{11},\quad
 \mathnormal{a}+\mathnormal{B}^{*}\mathnormal{x} = -(\mathnormal{K}_{\mathnormal{Z}})_{1\mathnormal{n}},\quad \|\mathnormal{x}\|^{2} = \Delta.
\end{displaymath}
The{ }first{ }two{ }constraints{ }leave{ }the{ }skew{ }part{ }and{ }\begin{math}\mathnormal{B}\end{math}{ }freely,{ }with{ }Jacobian{ }one.{ }The{ }ambient{ }column{ }change{ }contributes{ }\begin{math}|\det \mathnormal{Z}|^{2(\rho+\mathnormal{k})}\end{math},{ }Hermitian{ }congruence{ }divides{ }by{ }\begin{math}|\det \mathnormal{Z}|^{2\mathnormal{n}}\end{math}{ }(diagonalize{ }its{ }singular{ }values),{ }and{ }polar{ }integration{ }gives{ }\begin{math}\mathnormal{s}_{\mathnormal{k}}\Delta^{\mathnormal{k}-1}\end{math}.{ }The{ }free{ }unipotent{ }coordinates{ }are{ }exactly{ }the{ }radical{ }\begin{math}\mathnormal{U}^{0}\end{math}{ }fixing{ }the{ }frame{ }pointwise,{ }with{ }blocks{ }\begin{math}-\mathnormal{B}^{*},\mathnormal{B},\mathnormal{A}-\mathnormal{B}^{*}\mathnormal{B}/2\end{math}{ }and{ }\begin{math}\mathnormal{A}^{*} = -\mathnormal{A}\end{math}.{ }The{ }sphere{ }is{ }the{ }orbit{ }of{ }\begin{math}\mathnormal{H} = \mathnormal{U}(\mathnormal{k})\end{math}{ }with{ }stabilizer{ }\begin{math}\mathnormal{U}(\mathnormal{k}-1)\end{math}.{ }Thus{ }in{ }\begin{math}\mathnormal{u} \mathnormal{h}_{1}\gamma_{\mathnormal{Z}}(\mathnormal{v} \mathnormal{h}_{2})^{-1}\end{math}{ }the{ }measure,{ }understood{ }by{ }integration,{ }is
\begin{displaymath}
 \mathnormal{c}_{\mathnormal{G}} \mathnormal{D}(\mathnormal{Z})^{\mathnormal{k}-1}dZ\,du\,dv\,dh_{1}\,dh_{2},\qquad \mathnormal{c}_{\mathnormal{G}} = \mathnormal{a}_{\mathnormal{H}}\mathnormal{s}_{\mathnormal{k}} .
\end{displaymath}
Here{ }\begin{math}\mathnormal{u},\mathnormal{v} \in \mathnormal{U}^{0}\end{math},{ }the{ }compact{ }measures{ }are{ }probabilities{ }and{ }the{ }simultaneous{ }residual{ }stabilizer{ }has{ }probability{ }one{ }in{ }the{ }disintegration.{ }For{ }a{ }nonnegative{ }test,{ }first{ }integrate{ }in{ }\begin{math}\mathnormal{Z},\mathnormal{u},\mathnormal{v},\mathnormal{h}_{2}\end{math}{ }with{ }\begin{math}\mathnormal{h}_{1}\end{math}{ }fixed.{ }The{ }infimum{ }over{ }this{ }single{ }compact{ }parameter{ }of{ }the{ }resulting{ }integrals{ }is{ }bounded{ }by{ }the{ }full{ }integral,{ }since{ }the{ }last{ }average{ }has{ }mass{ }one.{ }The{ }exceptional{ }determinant{ }and{ }boundary{ }equations{ }are{ }null{ }by{ }the{ }regular{ }frame{ }charts{ }and{ }the{ }sphere{ }density.

\arithmeticsubsection{The finite test and two local analytic estimates}

Write{ }\begin{math}\mathnormal{K}_{0} = \mathnormal{K}(\mathnormal{g}) \subset \mathnormal{Z} \subset \mathnormal{K}\end{math}{ }for{ }compact{ }groups{ }in{ }the{ }finite{ }product,{ }\begin{math}\mu_{0} = \mathnormal{M}(\mathnormal{K}_{0})\end{math},{ }\begin{math}\mathcal{Q} = \mathnormal{K}_{0}\backslash \mathnormal{Z}\end{math}.{ }Define{ }\begin{math}\chi_{\mathnormal{g}}(uk) = \psi_{\mathnormal{A}}(\sigma_{\mathnormal{U}}(\mathnormal{u})/\mathnormal{g})\end{math}{ }on{ }\begin{math}UK_{0}\end{math},{ }with{ }\begin{math}\sigma_{\mathnormal{U}}\end{math}{ }the{ }sum{ }of{ }the{ }chosen{ }simple-root{ }entries,{ }extending{ }by{ }zero.{ }The{ }character{ }is{ }well{ }defined{ }by{ }triviality{ }on{ }\begin{math}\mathnormal{U} \cap \mathnormal{K}_{0}\end{math}.{ }Set{ }\begin{math}\mathnormal{W}_{\mathnormal{Z}}(\mathnormal{y})_{\mathnormal{a}} = \chi_{\mathnormal{g}}(ya^{-1})\end{math}.{ }Counting{ }each{ }right{ }\begin{math}\mathnormal{K}_{0}\end{math}{ }condition{ }with{ }unipotent{ }measure{ }\begin{math}\mathnormal{v}_{\mathnormal{U}}\end{math}{ }gives
\begin{displaymath}
 \mathnormal{v}_{\mathnormal{U}}\langle \mathnormal{W}_{\mathnormal{Z}}(\mathnormal{y}),\mathnormal{W}_{\mathnormal{Z}}(yx)\rangle
   = \int_{\mathnormal{U}} {\bf1}_{\mathnormal{Z}}(uy)\chi_{\mathnormal{g}}((uy)\mathnormal{x}(uy)^{-1})\,du .
\end{displaymath}
Indeed{ }the{ }first{ }condition{ }selects{ }one{ }translate{ }of{ }\begin{math}\mathnormal{U} \cap \mathnormal{K}_{0}\end{math}{ }for{ }each{ }contributing{ }coset.{ }Conjugation{ }by{ }\begin{math}\mathnormal{K}_{0}\end{math}{ }leaves{ }the{ }extended{ }function{ }unchanged.{ }If{ }\begin{math}\mathnormal{B}(\mathnormal{y}) = \int_{\mathnormal{U}}{\bf1}_{\mathnormal{Z}}(uy)du\end{math},{ }it{ }is{ }at{ }most{ }one{ }and{ }integrates{ }to{ }\begin{math}\mathnormal{M}(\mathnormal{Z})\end{math}{ }against{ }\begin{math}\Theta\end{math}.{ }A{ }given{ }active{ }coordinate{ }of{ }\begin{math}\mathnormal{y}\end{math}{ }restricts{ }the{ }other{ }point{ }to{ }a{ }set{ }of{ }quotient{ }mass{ }\begin{math}\mu_{0}/\mathnormal{v}_{\mathnormal{U}}\end{math}.{ }More{ }precisely{ }the{ }number{ }of{ }active{ }coordinates{ }common{ }to{ }\begin{math}\mathnormal{y},\mathnormal{y}'\end{math}{ }is{ }bounded{ }by{ }\begin{math}\mathnormal{B}(\mathnormal{y})/\mathnormal{v}_{\mathnormal{U}} \leq 1/\mathnormal{v}_{\mathnormal{U}}\end{math}.{ }Bound{ }the{ }square{ }of{ }this{ }number{ }by{ }\begin{math}1/\mathnormal{v}_{\mathnormal{U}}\end{math}{ }times{ }the{ }number{ }itself{ }and{ }integrate{ }first{ }in{ }\begin{math}\mathnormal{y}'\end{math}.{ }This{ }proves,{ }with
\begin{math}\mathcal{N}(\mathnormal{W},\mathnormal{W}') = \iint|\langle \mathnormal{W}(\mathnormal{y}),\mathnormal{W}'(\mathnormal{y}')\rangle|^{2}\mathnormal{d}\Theta(\mathnormal{y})\mathnormal{d}\Theta(\mathnormal{y}')\end{math},
\begin{displaymath}
 \mathnormal{v}_{\mathnormal{U}}\mathcal{N}(\mathnormal{W}_{\mathnormal{Z}},\mathnormal{W}_{\mathnormal{Z}}) \leq \mathnormal{m}_{\mathnormal{Z}} = \mathnormal{M}(\mathnormal{Z})\mu_{0}/\mathnormal{v}_{\mathnormal{U}}^{2} .
\end{displaymath}
A{ }common{ }coordinate{ }also{ }gives{ }\begin{math}\mathnormal{K}_{1} = uy,\mathnormal{K}_{2} = vyx \in \mathnormal{K}\end{math},{ }\begin{math}(\mathnormal{K}_{2}-\mathnormal{K}_{1})/\mathnormal{g}\end{math}{ }integral{ }and
\begin{math}\mathnormal{x} \in \mathnormal{X}_{\mathnormal{f}} = \bigcup_{\mathnormal{z}} \mathnormal{z}^{-1}UzK_{0}\end{math}.{ }This{ }last{ }open{ }set{ }is{ }the{ }finite{ }position{ }domain.

Use{ }a{ }real{ }box{ }\begin{math}\mathnormal{K}\end{math}{ }of{ }operator{ }norm{ }at{ }most{ }\begin{math}\mathnormal{R}_{0} = \mathnormal{b}^{6\mathnormal{n}+2}\end{math}{ }and{ }vector{ }ball{ }\begin{math}\mathcal{B}\end{math}{ }of{ }radius{ }\begin{math}1/4\end{math}.{ }At{ }finite{ }places{ }use{ }the{ }integral{ }group{ }and{ }\begin{math}\mathcal{B} = \mathnormal{R}^{\mathnormal{r}}\end{math}.{ }A{ }pair{ }is{ }close{ }when{ }its{ }first{ }member{ }and{ }the{ }difference{ }divided{ }by{ }\begin{math}\mathnormal{g}\end{math}{ }belong{ }to{ }\begin{math}\mathcal{B}\end{math}.{ }A{ }scalar{ }has{ }size{ }\begin{math}\mathnormal{i}\end{math}{ }if{ }\begin{math}|\mathnormal{a}|\leq \mathnormal{L}^{\mathnormal{i}}\end{math}{ }with{ }\begin{math}\mathnormal{L} \geq \mathnormal{R}_{0}\end{math}{ }at{ }infinity,{ }or{ }\begin{math}\alpha^{\mathnormal{i}}\mathnormal{a} \in \mathnormal{R}\end{math}{ }for{ }integral{ }self-conjugate{ }\begin{math}\alpha \in \mathnormal{A}^{\times}\end{math}{ }at{ }finite{ }places.{ }Put{ }\begin{math}\Lambda = \mathnormal{L}^{2}\end{math}{ }or{ }\begin{math}2/\operatorname{md}(\alpha)\end{math}{ }respectively.{ }Matrix{ }products{ }cost{ }the{ }sum{ }of{ }sizes{ }plus{ }one,{ }inversion{ }of{ }an{ }isometry{ }costs{ }four{ }by{ }\begin{math}\mathnormal{J}^{-1}\mathnormal{y}^{*}\mathnormal{J}\end{math}.

At{ }infinity{ }separate{ }\begin{math}\mathnormal{d} = \mathnormal{k}-1\end{math}{ }positive{ }orthonormal{ }coordinates,{ }leaving{ }a{ }split{ }pair{ }in{ }the{ }middle.{ }At{ }the{ }finite{ }product{ }the{ }marked{ }pair{ }can{ }be{ }taken{ }as{ }\begin{math}-\mathnormal{e}_{\mathnormal{o}},\mathnormal{z}-\mathnormal{N}\tau \mathnormal{e}_{\mathnormal{o}}\end{math}{ }in{ }the{ }integral{ }marked{ }block.{ }For{ }each{ }two{ }positive{ }slots{ }\begin{math}\mathnormal{a},\mathnormal{b}\end{math},{ }a{ }unit{ }\begin{math}\mathnormal{c}\end{math}{ }with{ }\begin{math}\mathnormal{c}\bar{\mathnormal{c}} = -1\end{math}{ }exists{ }by{ }the{ }unramified{ }or{ }split{ }norm.{ }The{ }vectors{ }\begin{math}\mathnormal{a}+cb,\tau \mathnormal{a}-\bar{\tau} cb\end{math}{ }are{ }a{ }split{ }pair{ }of{ }determinant{ }\begin{math}-\mathnormal{c}\end{math}.{ }Using{ }\begin{math}3\rho+6\end{math}{ }such{ }pairs{ }gives{ }\begin{math}\mathnormal{d} = \mathnormal{k}-6\rho-13\end{math}.{ }Use{ }the{ }respective{ }exponents
\begin{displaymath}
 \mathnormal{s} = \mathnormal{k}-3\mathnormal{n}-2\quad\text{or}\quad \mathnormal{s} = \mathnormal{k}-12\rho-23 .
\end{displaymath}
Denote{ }the{ }orthonormal{ }embedding{ }by{ }\begin{math}\mathnormal{E}_{0}\end{math}.{ }The{ }inequality{ }\begin{math}\mathnormal{d}-\mathnormal{s}\leq10\mathnormal{n}\end{math}{ }keeps{ }the{ }losses{ }below{ }independent{ }of{ }large{ }powers{ }of{ }\begin{math}\mathnormal{k}\end{math}.

\paragraph{Scalar projection moment.}
Fix{ }\begin{math}\mathnormal{g}_{*} \in \mathnormal{K}\end{math}{ }and{ }a{ }position{ }\begin{math}\mathnormal{x}\end{math},{ }and{ }let{ }\begin{math}\mathnormal{D}\end{math}{ }consist{ }of{ }\begin{math}\mathnormal{w}\end{math}{ }satisfying{ }at{ }most{ }\begin{math}\rho\end{math}{ }additional{ }homogeneous{ }rows{ }for{ }which{ }\begin{math}\mathnormal{g}_{*}^{-1}\mathnormal{E}_{0}\mathnormal{w},(\mathnormal{g}_{*}\mathnormal{x})^{-1}\mathnormal{E}_{0}\mathnormal{w}\end{math}{ }are{ }close.{ }We{ }need{ }a{ }single{ }measurable{ }\begin{math}\phi\end{math}{ }with
\begin{displaymath}
 \operatorname{vol}(\mathnormal{z}^{*}\mathnormal{D})^{-1} \leq \phi(\mathnormal{z}),\qquad
 \int_{\text{size }\mathnormal{t}}\phi(\mathnormal{z})^{\mathnormal{s}} dz \leq \Lambda^{99\mathnormal{n}(\mathnormal{t}+1)}.
\end{displaymath}
Over{ }\begin{math}\mathbb{C}\end{math}{ }force{ }the{ }negative{ }projections{ }of{ }both{ }pullbacks{ }to{ }vanish.{ }The{ }total{ }codimension{ }is{ }at{ }most{ }\begin{math}3\mathnormal{n}\end{math}.{ }Choose{ }an{ }orthonormal{ }matrix{ }\begin{math}\mathnormal{O}\end{math}{ }of{ }\begin{math}\mathnormal{s}+1 = \mathnormal{d}-3\mathnormal{n}\end{math}{ }columns{ }in{ }this{ }kernel.{ }The{ }pullbacks{ }now{ }preserve{ }Euclidean{ }norm{ }on{ }its{ }image.{ }The{ }ball{ }of{ }radius{ }\begin{math}1/9\end{math}{ }there{ }meets{ }the{ }closeness{ }condition,{ }giving{ }\begin{math}\phi = 36/\|\mathnormal{O}^{*}\mathnormal{z}\|^{2}\end{math}.{ }Enclosing{ }the{ }box{ }in{ }a{ }ball{ }of{ }radius{ }\begin{math}\mathnormal{S} = \sqrt{\mathnormal{d}} \mathnormal{L}^{\mathnormal{t}}\end{math},{ }polar{ }integration{ }bounds{ }the{ }moment{ }by
\begin{math}36^{\mathnormal{s}}\pi^{\mathnormal{s}+1}\mathnormal{S}^{2}(\pi \mathnormal{S}^{2})^{3\mathnormal{n}}/\mathnormal{s}!\end{math}.
The{ }bound{ }follows{ }from{ }\begin{math}\mathnormal{d} \leq \mathnormal{L}\end{math}{ }and{ }\begin{math}(36\pi)^{\mathnormal{s}}/\mathnormal{s}!\leq \mathnormal{e}^{36\pi}\end{math}{ }in{ }the{ }stated{ }large{ }range.

In{ }the{ }finite{ }case{ }write{ }\begin{math}\mathnormal{x} = \mathnormal{z}_{*}^{-1}\mathnormal{u}_{*}\mathnormal{z}_{*} \mathnormal{k}_{0}\end{math}{ }in{ }\begin{math}\mathnormal{X}_{\mathnormal{f}}\end{math}.{ }Impose
\begin{math}(\mathnormal{u}_{*}^{-1}-1)\mathnormal{z}_{*}\mathnormal{g}_{*}^{-1}\mathnormal{E}_{0}\mathnormal{w} = 0\end{math}.
The{ }extra{ }rank{ }is{ }at{ }most{ }\begin{math}2\rho\end{math}{ }since{ }on{ }the{ }first{ }and{ }middle{ }blocks{ }the{ }image{ }lies{ }in{ }the{ }first,{ }and{ }the{ }last{ }has{ }rank{ }\begin{math}\rho\end{math}.{ }Over{ }each{ }integer{ }ring{ }the{ }kernel{ }is{ }saturated{ }and{ }hence{ }a{ }direct{ }summand.{ }Combine{ }\begin{math}\mathnormal{h}_{\mathnormal{f}} = \mathnormal{d}-3\rho\end{math}{ }columns{ }\begin{math}\mathnormal{Y}\end{math}{ }of{ }integral{ }bases{ }in{ }these{ }kernels.{ }On{ }\begin{math}YR^{\mathnormal{h}_{\mathnormal{f}}}\end{math}{ }the{ }second{ }pullback{ }is{ }\begin{math}\mathnormal{k}_{0}^{-1}\end{math}{ }times{ }the{ }first,{ }so{ }these{ }vectors{ }belong{ }to{ }\begin{math}\mathnormal{D}\end{math}.{ }Take{ }\begin{math}\phi(\mathnormal{z}) =\operatorname{vol}\{\mathnormal{c}:cY^{*}\mathnormal{z} \in \mathnormal{R}^{\mathnormal{h}_{\mathnormal{f}}}\}\end{math}.{ }If{ }the{ }content{ }of{ }\begin{math}\mathnormal{Y}^{*}\mathnormal{z}\end{math}{ }is{ }\begin{math}tR\end{math}{ }then{ }this{ }equals{ }\begin{math}\operatorname{md}(\mathnormal{t})^{-1}\end{math}.{ }The{ }moment{ }in{ }the{ }unit{ }box{ }is{ }bounded{ }by
\begin{math}\sum_{\mathnormal{I} \subset \mathnormal{R}} [\mathnormal{R}:\mathnormal{I}]^{\mathnormal{s}-\mathnormal{h}_{\mathnormal{f}}} = \zeta_{\mathnormal{R}}(\mathnormal{h}_{\mathnormal{f}}-\mathnormal{s})\leq2\end{math}
over{ }open{ }integral{ }ideals.{ }Indeed{ }\begin{math}\zeta_{\mathnormal{R}}(3\rho+5)^{\mathnormal{n}} \leq \zeta(3\rho+5)^{2fn}\leq1+2^{-\mathnormal{n}}\end{math}{ }on{ }these{ }data.{ }Dilation{ }to{ }size{ }\begin{math}\mathnormal{t}\end{math}{ }costs{ }\begin{math}\operatorname{md}(\alpha)^{-\mathnormal{t}(\mathnormal{d}-\mathnormal{s})}\end{math},{ }proving{ }the{ }claim.

The{ }same{ }\begin{math}\phi\end{math}{ }bounds{ }the{ }volume{ }of{ }the{ }scalars{ }\begin{math}\mathnormal{c}\end{math}{ }for{ }which{ }\begin{math}(cz)^{*}\mathnormal{w}\end{math}{ }is,{ }for{ }every{ }\begin{math}\mathnormal{w} \in \mathnormal{D}\end{math},{ }a{ }difference
\begin{displaymath}
 \mathnormal{g}^{-1}\{\mathnormal{h}(\mathnormal{a},\mathnormal{b})-\mathnormal{h}(\mathnormal{a}-ge,\mathnormal{b}-gf)\}
 = \mathnormal{h}(\mathnormal{e},\mathnormal{b})+\mathnormal{h}(\mathnormal{a},\mathnormal{f})-gh(\mathnormal{e},\mathnormal{f})
\end{displaymath}
of{ }two{ }close-pair{ }evaluations.{ }This{ }expression{ }is{ }integral{ }in{ }the{ }finite{ }case,{ }so{ }test{ }the{ }columns{ }of{ }\begin{math}\mathnormal{Y}\end{math}.{ }At{ }infinity{ }its{ }modulus{ }is{ }at{ }most{ }\begin{math}3/16\end{math}{ }and{ }the{ }projected{ }disk{ }has{ }radius{ }\begin{math}\|\mathnormal{O}^{*}\mathnormal{z}\|/9\end{math},{ }giving{ }the{ }stated{ }volume{ }bound.{ }This{ }second{ }use{ }of{ }the{ }moment{ }will{ }control{ }positive{ }weights.

\paragraph{Fourier estimates on a quadric and on a Heisenberg group.}
For{ }the{ }remaining{ }space{ }with{ }\begin{math}\mathnormal{e}\end{math}{ }split{ }pairs{ }use{ }coordinates{ }\begin{math}(\mathnormal{p},\mathnormal{w},\mathnormal{q})\end{math}{ }with{ }norm{ }\begin{math}\operatorname{Tr}(\mathnormal{p}^{*}\mathnormal{q})+\|\mathnormal{w}\|^{2}\end{math}{ }and{ }\begin{math}\dim w = \mathnormal{d}\end{math}.{ }For{ }either{ }additive{ }measure{ }or{ }the{ }prescribed{ }quadric{ }measure,{ }the{ }mass{ }in{ }the{ }residual{ }\begin{math}\mathnormal{q}\end{math}{ }coordinates{ }at{ }fixed{ }\begin{math}\mathnormal{p},\mathnormal{w}\end{math}{ }in{ }a{ }box{ }of{ }size{ }\begin{math}\mathnormal{i}\end{math}{ }has{ }a{ }majorant{ }\begin{math}\mu_{\mathnormal{i}}(\mathnormal{p})\end{math}{ }with
\begin{math}\int\mu_{\mathnormal{i}}\,dp \leq \mathnormal{M}_{\mathnormal{i}} = \Lambda^{99\mathnormal{n}(\mathnormal{i}+6)}\end{math}.
For{ }the{ }additive{ }measure{ }use{ }box{ }volumes.{ }For{ }a{ }quadric,{ }subtract{ }one{ }solution{ }in{ }a{ }nonempty{ }fibre{ }and{ }enlarge{ }the{ }box{ }to{ }size{ }\begin{math}\mathnormal{i}+5\end{math}{ }in{ }split{ }coordinates.{ }Over{ }\begin{math}\mathbb{C}\end{math}{ }take{ }a{ }nonzero{ }component{ }\begin{math}\mathnormal{t}\end{math}{ }of{ }\begin{math}\mathnormal{p}\end{math},{ }for{ }example{ }the{ }first{ }outside{ }a{ }null{ }set.{ }Solving{ }the{ }real{ }equation{ }against{ }the{ }corresponding{ }\begin{math}\mathnormal{q}\end{math}{ }coordinate{ }costs{ }a{ }length{ }at{ }most{ }\begin{math}2\mathnormal{L}^{\mathnormal{i}+5}/|\mathnormal{t}|\end{math}{ }in{ }the{ }induced{ }density.{ }Integrate{ }\begin{math}|\mathnormal{t}|^{-1}\end{math}{ }on{ }the{ }disk{ }and{ }use{ }disk{ }areas{ }for{ }the{ }other{ }pairs.{ }At{ }finite{ }level{ }in{ }the{ }unit{ }box,{ }if{ }the{ }content{ }of{ }\begin{math}\mathnormal{p}^{*}\end{math}{ }is{ }\begin{math}tR\end{math},{ }the{ }trace{ }image{ }of{ }\begin{math}tR\end{math}{ }contains{ }\begin{math}\mathnormal{t}\bar{\mathnormal{t}}\end{math}{ }times{ }the{ }fixed{ }integer{ }ring{ }by{ }the{ }integral{ }trace-one{ }element.{ }Its{ }density{ }is{ }at{ }most{ }\begin{math}\operatorname{md}(\mathnormal{t})^{-1}\end{math}.{ }Integration{ }in{ }\begin{math}\mathnormal{p}\end{math}{ }costs{ }at{ }most{ }\begin{math}\zeta_{\mathnormal{R}}(\mathnormal{e}-1)\end{math}{ }by{ }the{ }preceding{ }ideal{ }sum.{ }This{ }argument{ }works{ }by{ }first{ }averaging{ }the{ }level{ }over{ }a{ }shrinking{ }ball.{ }It{ }is{ }uniform{ }in{ }the{ }norm{ }prescribed{ }after{ }fixing{ }\begin{math}\mathnormal{w}\end{math}.{ }Dilation{ }costs{ }\begin{math}\operatorname{md}(\alpha)^{-(\mathnormal{i}+5)(2e-1)}\end{math}{ }because{ }the{ }norm{ }has{ }degree{ }two.{ }Here{ }\begin{math}\mathnormal{e} \leq 1+9\mathnormal{n}+\rho\end{math}{ }and{ }at{ }finite{ }level{ }\begin{math}\mathnormal{e}-1\geq3\rho+5\end{math},{ }giving{ }the{ }claimed{ }bound.

Take{ }two{ }such{ }measures{ }\begin{math}dq_{1},dq_{2}\end{math}.{ }Support{ }the{ }input{ }at{ }size{ }\begin{math}\mathnormal{i}\end{math}{ }and
restrict{ }the{ }output{ }to{ }size{ }\begin{math}\mathnormal{j}\end{math}.{ }For{ }any{ }fixed{ }shift{ }\begin{math}\mathnormal{y}_{0}\end{math}{ }we{ }obtain
\[
 \NumberedFormula{ \int_{\text{size }\mathnormal{j}}\left|\int\psi_{\mathnormal{A}}(\lambda \mathnormal{h}(\mathnormal{v}'+\mathnormal{y}_{0},\mathnormal{v}))\mathnormal{f}(\mathnormal{v})dq_{1}(\mathnormal{v})\right|^{2}dq_{2}(\mathnormal{v}')
 \leq \mathnormal{M}_{\mathnormal{i}} \mathnormal{M}_{\mathnormal{j}}\left(\frac{\mathnormal{c}}{\operatorname{md}(\lambda)}\right)^{\mathnormal{d}}\|\mathnormal{f}\|_{2}^{2} .}\tag{D.20}
\]
Fix{ }both{ }\begin{math}\mathnormal{p},\mathnormal{p}'\end{math}{ }and{ }integrate{ }the{ }input{ }residual{ }variables{ }first.{ }Cauchy-Schwarz{ }costs{ }\begin{math}\mu_{\mathnormal{i}}(\mathnormal{p})\end{math}{ }in{ }squared{ }norm.{ }The{ }output{ }residual{ }phase{ }has{ }modulus{ }one.{ }Apply{ }Minkowski{ }in{ }\begin{math}\mathnormal{p}\end{math},{ }ordinary{ }Plancherel{ }in{ }\begin{math}\mathnormal{w}\end{math},{ }then{ }Cauchy-Schwarz{ }in{ }\begin{math}\mathnormal{p}\end{math}{ }to{ }integrate{ }the{ }costs.{ }Finally{ }integrate{ }the{ }output{ }bound{ }\begin{math}\mu_{\mathnormal{j}}(\mathnormal{p}')\end{math}.{ }Here{ }\begin{math}\mathnormal{c} = \pi^{2}\end{math}{ }for{ }the{ }real{ }plane,{ }since{ }the{ }dual{ }substitution{ }has{ }Jacobian{ }\begin{math}|\lambda|^{2}/\pi^{2}\end{math},{ }and{ }\begin{math}\mathnormal{c} = 1\end{math}{ }for{ }the{ }finite{ }self-dual{ }measure.{ }No{ }curvature{ }assertion{ }is{ }needed.

In{ }particular{ }the{ }solved{ }coordinate{ }on{ }a{ }quadric{ }causes{ }no{ }further
oscillatory{ }estimate.{ }Write{ }it{ }as{ }\begin{math}\mathnormal{q} = \mathnormal{q}(\mathnormal{p},\mathnormal{w},\widetilde{\mathnormal{q}})\end{math},{ }where
\begin{math}\widetilde{\mathnormal{q}}\end{math}{ }denotes{ }the{ }residual{ }variables.{ }At{ }fixed{ }\begin{math}\mathnormal{p},\mathnormal{p}'\end{math}{ }the
pairing{ }has{ }the{ }form
\begin{displaymath}
 \mathnormal{h}(\mathnormal{v}',\mathnormal{v}) = \mathnormal{p}'^{*}\mathnormal{q}(\mathnormal{p},\mathnormal{w},\widetilde{\mathnormal{q}})+\mathnormal{w}'^{*}\mathnormal{w}+
                   \mathnormal{q}(\mathnormal{p}',\mathnormal{w}',\widetilde{\mathnormal{q}}')^{*}\mathnormal{p} .
\end{displaymath}
The{ }first{ }term{ }is{ }included{ }in{ }the{ }input{ }function{ }before{ }its{ }Fourier
transform;{ }the{ }last{ }is{ }an{ }output{ }factor{ }of{ }absolute{ }value{ }one.
If{ }\begin{math}\mathnormal{H}_{\mathnormal{p},\mathnormal{p}'}(\mathnormal{w})\end{math}{ }is{ }the{ }input{ }residual{ }integral,{ }then
\begin{displaymath}
 \int|\mathnormal{H}_{\mathnormal{p},\mathnormal{p}'}(\mathnormal{w})|^{2}\,dw
 \leq \mu_{\mathnormal{i}}(\mathnormal{p})\int|\mathnormal{f}(\mathnormal{p},\mathnormal{w},\mathnormal{q})|^{2}\,dw\,\mathnormal{d}\widetilde{\mathnormal{q}} .
\end{displaymath}
This{ }bound{ }is{ }independent{ }of{ }\begin{math}\mathnormal{p}'\end{math}.{ }The{ }final{ }two{ }Cauchy-Schwarz
integrations{ }therefore{ }cost{ }exactly{ }\begin{math}\mathnormal{M}_{\mathnormal{i}}\mathnormal{M}_{\mathnormal{j}}\end{math},{ }also{ }when{ }either
measure{ }is{ }a{ }quadric{ }measure.

Suppose{ }a{ }Heisenberg{ }slice{ }has{ }\begin{math}\mathnormal{v}/\mathnormal{u}\end{math}{ }of{ }size{ }\begin{math}\mathnormal{h}_{0}\end{math}{ }and{ }differences{ }of{ }its{ }skew{ }coordinates{ }at{ }fixed{ }\begin{math}\mathnormal{v}\end{math},{ }divided{ }by{ }\begin{math}\mathnormal{u}\end{math},{ }of{ }size{ }\begin{math}\mathnormal{h}_{0}+1\end{math}.{ }The{ }linear{ }map
\begin{math}(\beta,\beta') \mapsto \tau\delta^{-1}\beta+\beta'\end{math}
takes{ }two{ }skew{ }Haar{ }factors{ }to{ }additive{ }Haar.{ }Use{ }\begin{math}(\tau,\delta) = (1/2,\mathnormal{i}/2)\end{math}{ }or{ }\begin{math}(-\zeta_{3},\mathnormal{i})\end{math},{ }the{ }inverse{ }being{ }given{ }by{ }trace{ }and{ }subtraction.{ }Subtract{ }a{ }fixed{ }pair{ }in{ }the{ }slice.{ }Its{ }image{ }lies{ }in{ }\begin{math}\mathnormal{u}\end{math}{ }times{ }size{ }\begin{math}\mathnormal{h}_{0}+3\end{math},{ }so{ }the{ }square{ }of{ }its{ }skew{ }mass{ }is{ }at{ }most{ }\begin{math}\operatorname{md}(\mathnormal{u})\Lambda^{\mathnormal{h}_{0}+4}\end{math}.{ }On{ }substituting{ }\begin{math}\mathnormal{v} = uv'\end{math}{ }a{ }nonnegative{ }integrand{ }bounded{ }by{ }\begin{math}\mathnormal{B}(\mathnormal{v}')\end{math}{ }therefore{ }costs{ }at{ }most
\[
 \NumberedFormula{ {\mathrm{fl}}_{\mathnormal{a}}(\mathnormal{u})\Lambda^{\mathnormal{h}_{0}+2}\int_{\text{size }\mathnormal{h}_{0}}\mathnormal{B}(\mathnormal{v}')dv'.}\tag{D.21}
\]

\arithmeticsubsection{Dual-coordinate volumes and oscillation}

Call{ }\begin{math}\mathnormal{y}\end{math}{ }near{ }at{ }\begin{math}\mathnormal{l}\end{math}{ }when{ }\begin{math}\mathnormal{Q}_{\mathnormal{l}} \mathnormal{y}\end{math}{ }meets{ }\begin{math}\mathnormal{K}\end{math}.{ }For{ }\begin{math}\mathnormal{a} < \rho\end{math}{ }let{ }\begin{math}\mathnormal{L}_{\mathnormal{a}}(\mathnormal{y},\mathnormal{x})\end{math}{ }be{ }the{ }values{ }of{ }\begin{math}\mathnormal{h}(\mathnormal{e}_{\mathnormal{a}},\mathnormal{w})\end{math}{ }when{ }earlier{ }such{ }values{ }vanish{ }and{ }\begin{math}\mathnormal{y}^{-1}\mathnormal{w},(yx)^{-1}\mathnormal{w}\end{math}{ }are{ }close.{ }Write
\begin{math}\mathnormal{r}_{\mathnormal{a}} =\operatorname{vol}\mathnormal{L}_{\mathnormal{a}}\end{math}{ }and{ }\begin{math}\mathnormal{P}_{\mathnormal{l}} = \prod_{\mathnormal{a} < \mathnormal{l}}\mathnormal{r}_{\mathnormal{a}}^{\mathnormal{s}}\end{math}{ }for{ }\begin{math}\mathnormal{l} \leq \rho\end{math}.
Each{ }volume{ }is{ }finite{ }and{ }positive{ }by{ }boundedness{ }and{ }the{ }neighborhood{ }of{ }zero{ }in{ }the{ }projection.{ }Projection{ }in{ }these{ }fixed{ }linear{ }coordinates{ }is{ }open,{ }so{ }the{ }volumes{ }are{ }measurable.{ }The{ }triangular{ }frame{ }action{ }gives{ }invariance{ }of{ }\begin{math}\mathnormal{r}_{\mathnormal{a}}\end{math}{ }under{ }simultaneous{ }left{ }\begin{math}\mathnormal{Q}_{\mathnormal{a}+1}\end{math},{ }hence{ }of{ }\begin{math}\mathnormal{P}_{\mathnormal{l}}\end{math}{ }under{ }\begin{math}\mathnormal{Q}_{\mathnormal{l}}\end{math}.

For{ }a{ }length{ }\begin{math}\mathnormal{j}\end{math}{ }head{ }\begin{math}\mathnormal{p}\end{math}{ }put{ }\begin{math}\mathnormal{w}_{\mathnormal{p}} = \prod_{\mathnormal{a} < \mathnormal{j}}\mathnormal{w}_{\mathnormal{a}}(\mathnormal{p}_{\mathnormal{a}})\end{math}{ }and{ }assume{ }the{ }inverses{ }of{ }its{ }initial{ }products{ }have{ }size{ }one.{ }Write
\begin{displaymath}
 \kappa_{\mathnormal{j}} = \prod_{\mathnormal{a} < \mathnormal{j}}\operatorname{md}(\mathnormal{p}_{\mathnormal{a}} \mathnormal{q}_{\mathnormal{a}})^{\mathnormal{d}_{\mathnormal{a}}/2},
 \quad \mathnormal{J}_{\mathnormal{j}}^{*} = \prod_{\mathnormal{a} < \mathnormal{j}}{\mathrm{fl}}_{\mathnormal{a}}(\mathnormal{p}_{\mathnormal{a}}^{-1}),\quad \mathnormal{C}_{\Gamma} = \Lambda^{10^{6}\mathnormal{n}^{3}}.
\end{displaymath}
Let{ }\begin{math}\mathnormal{W}\end{math}{ }be{ }the{ }cut{ }vector,{ }\begin{math}\mathnormal{W}'\end{math}{ }a{ }vector{ }of{ }the{ }same{ }unipotent{ }character{ }supported{ }near{ }\begin{math}\mathnormal{j}\end{math}.{ }Use
\begin{displaymath}
 \mathnormal{k}_{1}(\mathnormal{y},\mathnormal{z}) = \langle \mathnormal{W}(\mathnormal{y}),\mathnormal{W}(\mathnormal{z})\rangle,\qquad
 \mathnormal{k}_{2}(\mathnormal{y},\mathnormal{z}) = \langle \mathnormal{W}(\mathnormal{y}),\mathnormal{W}'(\mathnormal{w}_{\mathnormal{q}}^{-1}\mathnormal{w}_{\mathnormal{p}}\mathnormal{z})\rangle .
\end{displaymath}
For{ }either{ }kernel{ }\begin{math}\mathnormal{b}\end{math}{ }write{ }\begin{math}\mathnormal{b}_{\mathnormal{l}}\end{math}{ }for{ }its{ }simultaneous{ }left{ }average{ }against{ }\begin{math}\theta_{\mathnormal{n}}*\cdots*\theta_{\mathnormal{l}}\end{math}{ }and{ }\begin{math}\mathnormal{b}_{\mathnormal{n}+1} = \mathnormal{b}\end{math}.{ }On{ }each{ }upper{ }stage{ }the{ }integrand{ }descends{ }to{ }the{ }orbit{ }because{ }its{ }stabilizer{ }acts{ }by{ }simultaneous{ }equal{ }phases.{ }For{ }\begin{math}\mathnormal{k}_{2}\end{math}{ }this{ }uses{ }only{ }the{ }subgroups{ }inside{ }\begin{math}\mathnormal{H}_{\mathnormal{j}}\end{math},{ }where{ }the{ }head{ }ratio{ }commutes{ }with{ }the{ }action.{ }Earlier{ }unipotents{ }move{ }to{ }the{ }left{ }under{ }conjugation.{ }Their{ }two{ }character{ }factors{ }cancel{ }for{ }\begin{math}\mathnormal{k}_{1}\end{math},{ }while{ }a{ }separate{ }translation{ }of{ }either{ }variable{ }has{ }modulus{ }one.{ }Induction{ }by{ }the{ }invariant{ }orbit{ }measures{ }gives{ }\begin{math}\mathnormal{Q}_{\mathnormal{l}}\end{math}{ }invariance{ }for{ }the{ }first{ }averages{ }and{ }\begin{math}\mathnormal{Q}_{\mathnormal{l}} \cap \mathnormal{H}_{\mathnormal{j}}\end{math}{ }invariance{ }for{ }the{ }second.{ }Support{ }requires{ }the{ }first{ }argument{ }near{ }at{ }\begin{math}\mathnormal{l}\end{math}.{ }The{ }same{ }holds{ }for{ }the{ }second,{ }after{ }twisting,{ }when{ }\begin{math}\mathnormal{W}' = \mathnormal{W}\end{math}.{ }For{ }the{ }general{ }\begin{math}\mathnormal{W}'\end{math}{ }we{ }use{ }only{ }nearness{ }of{ }that{ }second{ }point{ }at{ }\begin{math}\mathnormal{j}\end{math}.{ }In{ }particular{ }a{ }nonzero{ }average{ }gives{ }a{ }raw{ }witness{ }in{ }the{ }upper{ }group.{ }These{ }assertions{ }use{ }finite{ }absolute{ }integrals,{ }as{ }follows{ }directly{ }from{ }the{ }next{ }bounds{ }and{ }boundedness{ }of{ }the{ }seeds.

For{ }\begin{math}\mathnormal{l} < \rho\end{math}{ }we{ }have
\[
 \NumberedFormula{ \int_{\sigma \mathnormal{y}\ {\mathrm{near\ at}}\ \mathnormal{l}+1} \mathnormal{r}_{\mathnormal{l}}(\sigma \mathnormal{y},\mathnormal{x})^{-\mathnormal{s}}\,\mathnormal{d}\theta_{\mathnormal{l}}(\sigma)
 \leq \Lambda^{10^{4} \mathnormal{n}}.}\tag{D.22}
\]
By{ }invariance{ }center{ }\begin{math}\mathnormal{y}\end{math}{ }at{ }\begin{math}\mathnormal{y}_{0} \in \mathnormal{K}\end{math}.{ }When{ }\begin{math}\xi\sigma \mathnormal{y}_{0} \in \mathnormal{K}\end{math}{ }with{ }\begin{math}\xi \in \mathnormal{Q}_{\mathnormal{l}+1}\end{math},{ }project{ }\begin{math}\mathnormal{y}_{0}(\xi\sigma \mathnormal{y}_{0})^{-1}\mathnormal{e}_{\mathnormal{l}}\end{math}{ }off{ }the{ }earlier{ }frame.{ }The{ }result{ }\begin{math}\sigma^{-1}\mathnormal{e}_{\mathnormal{l}}\end{math}{ }has{ }size{ }seven.{ }The{ }vectors{ }\begin{math}\sigma \mathnormal{E}_{0}\mathnormal{w}\end{math}{ }for{ }\begin{math}\mathnormal{w} \in \mathnormal{D}\end{math}{ }give{ }\begin{math}\mathnormal{z}^{*}\mathnormal{D} \subset \mathnormal{L}_{\mathnormal{l}}\end{math}{ }with{ }\begin{math}\mathnormal{z} = \mathnormal{E}_{0}^{*}\mathnormal{J}\sigma^{-1}\mathnormal{e}_{\mathnormal{l}}\end{math}.{ }The{ }residual{ }bound{ }with{ }\begin{math}\mathnormal{i} = 7\end{math}{ }and{ }the{ }scalar{ }moment{ }with{ }\begin{math}\mathnormal{t} = 11\end{math}{ }cost{ }\begin{math}\Lambda^{1287\mathnormal{n}+1188\mathnormal{n}}\end{math}.{ }With{ }integrand{ }one{ }the{ }same{ }argument,{ }also{ }at{ }the{ }marked{ }stage,{ }gives{ }a{ }mass{ }bound{ }\begin{math}\mathnormal{V}_{*}\end{math}{ }of{ }\begin{math}2^{1287\mathnormal{n}}\end{math}{ }in{ }the{ }finite{ }integral{ }gauge{ }or{ }\begin{math}\mathnormal{R}_{0}^{2574\mathnormal{n}+24(\mathnormal{k}-1)}\end{math}{ }in{ }the{ }real{ }cut{ }gauge.{ }On{ }the{ }final{ }core{ }the{ }active{ }mass{ }is{ }at{ }most{ }one.{ }In{ }the{ }finite{ }case{ }two{ }active{ }translates{ }have{ }quotient{ }in{ }the{ }integral{ }core{ }after{ }passing{ }to{ }the{ }middle{ }block.

Define,{ }at{ }fixed{ }\begin{math}\mathnormal{x}\end{math},
\[
 \begin{split}
 \mathnormal{m}_{\mathnormal{l}}^{\mathnormal{b}}(\mathnormal{y})&= \int |\mathnormal{b}_{\mathnormal{l}+1}(\sigma \mathnormal{y},\sigma yx)|\,\mathnormal{d}\theta_{\mathnormal{l}}(\sigma),\quad
 \mathnormal{A}_{\mathnormal{l}}^{\mathnormal{b}}(\mathnormal{y}) = \mathnormal{P}_{\mathnormal{l}}(\mathnormal{y})|\mathnormal{b}_{\mathnormal{l}+1}(\mathnormal{y},yx)|^{2},\\
 \mathnormal{B}_{\mathnormal{n}}^{\mathnormal{b}}&= 0,\qquad \mathnormal{B}_{\mathnormal{l}}^{\mathnormal{b}}(\mathnormal{y}) = \int(\mathnormal{A}_{\mathnormal{l}}^{\mathnormal{b}}+\mathnormal{B}_{\mathnormal{l}+1}^{\mathnormal{b}})(\sigma \mathnormal{y})\mathnormal{d}\theta_{\mathnormal{l}}(\sigma),\quad
 \mathnormal{Z}_{\mathnormal{l}}^{\mathnormal{b}} = \int \mathnormal{B}_{\mathnormal{l}}^{\mathnormal{b}}\,\mathnormal{d}\lambda_{\mathnormal{l}-1},\\
 \mathcal{D}_{\mathnormal{j}}(\mathnormal{x})&= \mathnormal{C}_{\Gamma}^{3}(\mathnormal{J}_{\mathnormal{j}}^{*})^{2} \mathnormal{Z}_{0}^{\mathnormal{k}_{1}}\mathnormal{Z}_{\mathnormal{j}}^{\mathnormal{k}_{2}},\qquad
 \mathcal{F}_{\mathnormal{j}}^{+}(\mathnormal{x}) = \int \mathnormal{m}_{\mathnormal{j}}^{\mathnormal{k}_{1}}(\mathnormal{y})\mathnormal{m}_{\mathnormal{j}}^{\mathnormal{k}_{2}}(\mathnormal{w}_{\mathnormal{p}}^{-1}\mathnormal{y})dM_{\mathnormal{j}}(\mathnormal{y}).
 \end{split}
\]
The{ }weighted{ }form{ }\begin{math}\mathcal{I}_{\mathnormal{j}}\end{math}{ }integrates{ }the{ }product
\begin{displaymath}
 \mathnormal{b}_{\mathnormal{j}+1}^{(1)}(\sigma \mathnormal{y},\sigma yx)\,
 \overline{\mathnormal{b}_{\mathnormal{j}+1}^{(2)}(\tau \mathnormal{w}_{\mathnormal{p}}^{-1}\mathnormal{y},\tau \mathnormal{w}_{\mathnormal{p}}^{-1}yx)}
 \,\omega(\sigma\tau^{-1})
\end{displaymath}
against{ }\begin{math}\kappa_{\mathnormal{j}}\,\mathnormal{d}\theta_{\mathnormal{j}}(\sigma)\mathnormal{d}\theta_{\mathnormal{j}}(\tau)dM_{\mathnormal{j}}(\mathnormal{y})dM(\mathnormal{x})\end{math}{ }with{ }the{ }two{ }kernels{ }above.{ }Thus{ }for{ }\begin{math}|\omega|\leq1\end{math}{ }the{ }exterior{ }majorant{ }is{ }\begin{math}\kappa_{\mathnormal{j}}\mathcal{F}_{\mathnormal{j}}^{+}\end{math}.{ }The{ }active{ }set{ }consists{ }of{ }\begin{math}\mathnormal{k}_{1}(\mathnormal{y},yx)\neq0\end{math}{ }with{ }\begin{math}\mathnormal{w}_{\mathnormal{p}}^{-1}\mathnormal{y},\mathnormal{w}_{\mathnormal{q}}^{-1}yx\end{math}{ }near{ }\begin{math}\mathnormal{j}\end{math}.{ }If{ }it{ }is{ }empty{ }the{ }majorant{ }vanishes,{ }since{ }the{ }first{ }raw{ }witness{ }is{ }obtained{ }by{ }\begin{math}\mathnormal{H}_{\mathnormal{j}}\end{math},{ }commuting{ }with{ }both{ }heads.

\paragraph{A cap on an unspecified coordinate.}
Suppose{ }every{ }active{ }pair{ }has{ }some{ }\begin{math}\mathnormal{r}_{\mathnormal{a}} \leq \sigma_{0} < 1\end{math}{ }for{ }\begin{math}\mathnormal{j} \leq \mathnormal{a} < \rho\end{math}.{ }For{ }the{ }first{ }kernel{ }propagate{ }this{ }condition{ }through{ }the{ }upper{ }averages.{ }Without{ }it,{ }Cauchy-Schwarz{ }gives{ }\begin{math}(\mathnormal{m}_{\mathnormal{l}}^{\mathnormal{b}})^{2} \leq \mathnormal{V}_{*} \mathnormal{B}_{\mathnormal{l}}^{\mathnormal{b}}/\mathnormal{P}_{\mathnormal{l}}\end{math}.{ }At{ }a{ }stage{ }subject{ }to{ }the{ }condition,{ }split{ }according{ }to{ }\begin{math}\mathnormal{r}_{\mathnormal{l}} \leq \sigma_{0}\end{math}{ }or{ }\begin{math}\mathnormal{r}_{\mathnormal{l}} > \sigma_{0}\end{math}.{ }On{ }the{ }first{ }set{ }use{ }\begin{math}\mathnormal{A}_{\mathnormal{l}}^{\mathnormal{b}}\end{math}.{ }On{ }the{ }second,{ }all{ }deeper{ }raw{ }witnesses{ }retain{ }\begin{math}\mathnormal{r}_{\mathnormal{l}}\end{math}{ }and{ }therefore{ }have{ }a{ }later{ }small{ }value.{ }Use{ }the{ }induction{ }bound{ }on{ }\begin{math}\mathnormal{m}_{\mathnormal{l}+1}^{\mathnormal{b}}\end{math}{ }there,{ }with{ }\begin{math}\mathnormal{P}_{\mathnormal{l}+1} = \mathnormal{P}_{\mathnormal{l}} \mathnormal{r}_{\mathnormal{l}}^{\mathnormal{s}}\end{math}.{ }More{ }precisely{ }on{ }the{ }first{ }set{ }the{ }bound{ }by{ }\begin{math}\mathnormal{A}_{\mathnormal{l}}^{\mathnormal{b}}/\mathnormal{P}_{\mathnormal{l}}\end{math}{ }can{ }be{ }enlarged{ }by{ }\begin{math}\sigma_{0}^{\mathnormal{s}} \mathnormal{r}_{\mathnormal{l}}^{-\mathnormal{s}}\end{math},{ }and{ }on{ }the{ }second{ }the{ }induction{ }supplies{ }the{ }same{ }factor{ }against{ }\begin{math}\mathnormal{B}_{\mathnormal{l}+1}^{\mathnormal{b}}/\mathnormal{P}_{\mathnormal{l}}\end{math}.{ }A{ }single{ }weighted{ }Cauchy-Schwarz{ }followed{ }by{ }(D.22){ }gives
\begin{displaymath}
 (\mathnormal{m}_{\mathnormal{l}}^{\mathnormal{k}_{1}})^{2} \leq \sigma_{0}^{\mathnormal{s}}\Lambda^{10^{4} \mathnormal{n}(\rho-\mathnormal{l})}\mathnormal{B}_{\mathnormal{l}}^{\mathnormal{k}_{1}}/\mathnormal{P}_{\mathnormal{l}} .
\end{displaymath}
The{ }starting{ }case{ }at{ }\begin{math}\rho\end{math}{ }has{ }empty{ }support.{ }In{ }this{ }argument{ }the{ }condition{ }is{ }on{ }all{ }witnesses{ }above{ }the{ }given{ }point,{ }which{ }follows{ }at{ }\begin{math}\mathnormal{j}\end{math}{ }wherever{ }the{ }second{ }factor{ }is{ }active.

\paragraph{Two elementary matrix bounds.}
If{ }\begin{math}\mathnormal{y},\mathnormal{w}_{\mathnormal{p}}^{-1}\mathnormal{y}\end{math}{ }are{ }near{ }\begin{math}\mathnormal{j}\end{math},{ }choose{ }\begin{math}\mathnormal{s},\mathnormal{t} \in \mathnormal{Q}_{\mathnormal{j}}\end{math}{ }taking{ }these{ }points{ }into{ }\begin{math}\mathnormal{K}\end{math}.{ }Then{ }\begin{math}\mathnormal{s} \mathnormal{w}_{\mathnormal{p}} \mathnormal{t}^{-1}\end{math}{ }has{ }size{ }seven.{ }In{ }its{ }first{ }\begin{math}\mathnormal{a}+1\end{math}{ }columns{ }the{ }minor{ }on{ }the{ }first{ }\begin{math}\mathnormal{a}\end{math}{ }dual{ }rows{ }and{ }a{ }further{ }row{ }\begin{math}\mathnormal{i}\end{math}{ }is
\begin{math}\pm(\mathnormal{p}_{0}\cdots \mathnormal{p}_{\mathnormal{a}})(\mathnormal{s} \mathnormal{e}_{\mathnormal{a}}^{*})_{\mathnormal{i}}\end{math},
by{ }the{ }triangular{ }restrictions{ }of{ }the{ }two{ }transporters.{ }Expanding{ }along{ }one{ }row{ }adds{ }seven{ }for{ }the{ }entries{ }and{ }one{ }for{ }the{ }sum.{ }Thus{ }an{ }order-\begin{math}\mathnormal{t}\end{math}{ }minor{ }costs{ }at{ }most{ }\begin{math}8\mathnormal{t} \leq 8\mathnormal{n}\end{math}.{ }Taking{ }the{ }next{ }dual{ }row{ }and{ }using{ }inverse{ }prefixes{ }gives{ }size{ }\begin{math}10\mathnormal{n}\end{math}{ }for{ }\begin{math}\mathnormal{p}_{\mathnormal{a}}^{\pm1}\end{math}{ }and{ }for{ }the{ }columns{ }\begin{math}\mathnormal{s} \mathnormal{e}_{\mathnormal{a}}^{*}\end{math}.{ }At{ }finite{ }integral{ }centers{ }all{ }the{ }direct{ }prefix{ }products{ }are{ }integral.

For{ }an{ }upper{ }unipotent{ }\begin{math}\nu\end{math},{ }suppose{ }test{ }columns{ }\begin{math}\mathnormal{f}_{\mathnormal{a}}\end{math}{ }have{ }initial{ }dual{ }coordinates{ }zero{ }and{ }next{ }coordinate{ }one,{ }and{ }\begin{math}\mathnormal{f}_{\mathnormal{a}},(1-\nu)\mathnormal{f}_{\mathnormal{a}}/\mathnormal{g}\end{math}{ }have{ }size{ }\begin{math}\mathnormal{c}_{0}\end{math}.{ }Write{ }\begin{math}\mathnormal{D} = (1-\nu)/\mathnormal{g}\end{math}{ }and{ }\begin{math}\widetilde{\mathnormal{D}} = (1-\nu^{-1})/\mathnormal{g}\end{math}.{ }To{ }recover{ }a{ }row{ }with{ }given{ }nondual{ }entries{ }and{ }evaluations{ }on{ }\begin{math}\mathnormal{f}_{\mathnormal{a}}\end{math},{ }solve{ }for{ }dual{ }columns{ }in{ }decreasing{ }\begin{math}\mathnormal{a}\end{math}{ }by{ }subtracting{ }the{ }row{ }evaluated{ }on{ }\begin{math}\mathnormal{f}_{\mathnormal{a}}-\mathnormal{e}_{\mathnormal{a}}^{*}\end{math}.{ }This{ }costs{ }at{ }most{ }\begin{math}\mathnormal{c}_{0}+3\end{math}{ }per{ }step.{ }For{ }the{ }middle{ }and{ }dual{ }rows{ }of{ }\begin{math}\mathnormal{D}\end{math}{ }all{ }nondual{ }entries{ }vanish.{ }These{ }rows{ }thus{ }have{ }size{ }\begin{math}\mathnormal{c}_{0}+(\mathnormal{c}_{0}+3)\mathnormal{l}\end{math}.{ }From{ }\begin{math}\mathnormal{J}\widetilde{\mathnormal{D}} = \mathnormal{D}^{*}\mathnormal{J}\end{math}{ }the{ }nondual{ }columns{ }of{ }\begin{math}\widetilde{\mathnormal{D}}\end{math}{ }cost{ }four{ }more.{ }The{ }columns{ }\begin{math}\nu \mathnormal{f}_{\mathnormal{a}} = \mathnormal{f}_{\mathnormal{a}}-gDf_{\mathnormal{a}}\end{math}{ }have{ }size{ }\begin{math}\mathnormal{c}_{0}+2\end{math}{ }and{ }unchanged{ }initial{ }dual{ }coordinates,{ }with{ }\begin{math}\widetilde{\mathnormal{D}}\nu \mathnormal{f}_{\mathnormal{a}} = -Df_{\mathnormal{a}}\end{math}.{ }A{ }second{ }triangular{ }solve{ }proves{ }the{ }bound{ }\begin{math}\mathnormal{c}_{0}+4+(2\mathnormal{c}_{0}+8)\mathnormal{l}\end{math}{ }for{ }\begin{math}\widetilde{\mathnormal{D}}\end{math}.{ }We{ }detail{ }the{ }use{ }with{ }\begin{math}\mathnormal{l} = \rho\end{math}.{ }Take{ }\begin{math}\mathnormal{K}_{1} = uy,\mathnormal{K}_{2} = vyx\end{math}{ }in{ }the{ }box{ }with{ }\begin{math}\Delta = (\mathnormal{K}_{2}-\mathnormal{K}_{1})/\mathnormal{g}\end{math}{ }of{ }size{ }two,{ }\begin{math}\nu = vu^{-1}\end{math}.{ }For{ }\begin{math}\mathnormal{a} < \mathnormal{j}\end{math}{ }use{ }\begin{math}\mathnormal{u} \mathnormal{e}_{\mathnormal{a}}^{*}\end{math}{ }and{ }the{ }head{ }bound{ }for{ }both{ }\begin{math}\mathnormal{u},\mathnormal{v}\end{math},{ }assuming{ }the{ }estimating{ }gauge{ }makes{ }these{ }columns{ }divided{ }by{ }\begin{math}\mathnormal{g}\end{math}{ }of{ }size{ }one.{ }For{ }\begin{math}\mathnormal{a} \geq \mathnormal{j}\end{math}{ }take{ }\begin{math}uw/\mathnormal{c}_{\mathnormal{a}}\end{math}{ }with{ }\begin{math}\mathnormal{c}_{\mathnormal{a}} \in \mathnormal{L}_{\mathnormal{a}}\end{math}{ }of{ }inverse{ }size{ }one.{ }The{ }two{ }pullbacks{ }are{ }close,{ }so{ }multiplying{ }them{ }by{ }\begin{math}\mathnormal{K}_{1},\mathnormal{K}_{2}\end{math}{ }and{ }subtracting{ }gives{ }size{ }at{ }most{ }six{ }for{ }both{ }required{ }tests.{ }Hence
\begin{displaymath}
 (\mathnormal{x}-1)/\mathnormal{g} = \mathnormal{K}_{1}^{-1}\big((\mathnormal{K}_{2}-\mathnormal{K}_{1})/\mathnormal{g}-(1-\nu^{-1})\mathnormal{K}_{2}/\mathnormal{g}\big)
 \quad\text{has size at most }99\mathnormal{n} .
\end{displaymath}
This{ }recovers{ }the{ }position{ }when{ }every{ }remaining{ }volume{ }is{ }large.

\paragraph{Integrating reciprocal weights.}
Let{ }\begin{math}\mathnormal{I}_{\mathnormal{l}}\end{math}{ }be{ }\begin{math}1/\mathnormal{P}_{\mathnormal{l}}\end{math}{ }on{ }the{ }near{ }set{ }and{ }zero{ }elsewhere.{ }For{ }nonnegative{ }\begin{math}\Phi\end{math}{ }invariant{ }under{ }\begin{math}\mathnormal{Q}_{\mathnormal{b}}\end{math},{ }supported{ }near{ }\begin{math}\mathnormal{b} \geq \mathnormal{l}\end{math},{ }and{ }any{ }\begin{math}\sigma\end{math}-finite{ }measure{ }\begin{math}\mu\end{math},{ }we{ }have
\begin{displaymath}
 \int \Phi(\mathnormal{h}) \mathnormal{I}_{\mathnormal{l}}(\mathnormal{w}_{\mathnormal{p},\mathnormal{l}}\mathnormal{h})\mathnormal{d}(\omega_{\mathnormal{l}}*\mu)(\mathnormal{h})
 \leq \mathnormal{C}_{\Gamma} \mathnormal{J}_{\mathnormal{l}}^{*}\int\Phi\,\mathnormal{d}\mu ,
\end{displaymath}
where{ }\begin{math}\mathnormal{w}_{\mathnormal{p},\mathnormal{l}}\end{math}{ }uses{ }the{ }first{ }\begin{math}\mathnormal{l}\end{math}{ }pivots.{ }Move{ }the{ }center{ }into{ }\begin{math}\mathnormal{K}\end{math}{ }using{ }\begin{math}\mathnormal{Q}_{\mathnormal{b}} \subset \mathnormal{Q}_{\mathnormal{l}}\end{math}.{ }Translations{ }within{ }\begin{math}\mathnormal{N}_{< \mathnormal{l}}\end{math}{ }and{ }conjugation{ }by{ }\begin{math}\mathnormal{H}_{\mathnormal{l}}\end{math}{ }preserve{ }\begin{math}\omega_{\mathnormal{l}}\end{math},{ }and{ }\begin{math}\mathnormal{H}_{\mathnormal{l}}\end{math}{ }commutes{ }with{ }the{ }head.{ }At{ }a{ }center{ }\begin{math}\mathnormal{g}_{*}\end{math}{ }write{ }the{ }last{ }integration{ }as{ }\begin{math}\mathnormal{n}(\mathnormal{v},\beta)\nu\end{math}{ }with{ }\begin{math}\nu \in \mathnormal{N}_{< \mathnormal{a}}\end{math},{ }\begin{math}\mathnormal{a} = \mathnormal{l}-1\end{math}.{ }Earlier{ }weights{ }coincide{ }with{ }those{ }at{ }\begin{math}\mathnormal{w}_{\mathnormal{p},\mathnormal{a}}\nu \mathnormal{g}_{*}\end{math}.{ }Apply{ }the{ }head{ }minor{ }bound{ }with{ }the{ }conjugate{ }head,{ }using{ }\begin{math}(\mathnormal{n}\nu)^{-1}\end{math}{ }as{ }transporter.{ }The{ }dual{ }column{ }of{ }\begin{math}\nu^{-1}\mathnormal{n}^{-1}-1\end{math}{ }after{ }division{ }by{ }\begin{math}\mathnormal{u} = -1/\bar{\mathnormal{p}}_{\mathnormal{a}}\end{math}{ }has{ }size{ }\begin{math}\mathnormal{j}_{0} = 20\mathnormal{n}+1\end{math}.{ }Its{ }horizontal{ }and{ }central{ }entries{ }give{ }precisely{ }the{ }slice{ }hypotheses{ }of{ }(D.21).{ }Impose{ }on{ }\begin{math}\mathnormal{D}\end{math}{ }the{ }rows{ }requiring{ }the{ }primal{ }components{ }of{ }\begin{math}\nu \mathnormal{E}_{0}\mathnormal{w}\end{math}{ }to{ }vanish.{ }Then{ }\begin{math}\nu \mathnormal{E}_{0}\mathnormal{w} = \mathnormal{E}_{0}\mathnormal{w}\end{math}{ }and
\begin{displaymath}
 \mathnormal{w}_{\mathnormal{p},\mathnormal{a}+1}\mathnormal{n}\nu \mathnormal{E}_{0}\mathnormal{w} = \mathnormal{E}_{0}\mathnormal{w}-\mathnormal{p}_{\mathnormal{a}} \mathnormal{h}(\mathnormal{v},\mathnormal{E}_{0}\mathnormal{w})\mathnormal{e}_{\mathnormal{a}}^{*} .
\end{displaymath}
The{ }last{ }coefficient{ }is{ }\begin{math}\mathnormal{h}(\mathnormal{v}/\mathnormal{u},\mathnormal{E}_{0}\mathnormal{w})\end{math}.{ }The{ }inverse{ }volume{ }thus{ }costs{ }the{ }moment{ }of{ }\begin{math}\phi(\mathnormal{E}_{0}^{*}\mathnormal{J}(\mathnormal{v}/\mathnormal{u}))\end{math}.{ }The{ }paired{ }boxes,{ }moment{ }and{ }(D.21){ }cost
\begin{math}\mathrm{fl}_{\mathnormal{a}}(\mathnormal{p}_{\mathnormal{a}}^{-1})\Lambda^{\mathnormal{j}_{0}+2+99\mathnormal{n}(2\mathnormal{j}_{0}+11)} \leq {\mathrm{fl}}_{\mathnormal{a}}(\mathnormal{p}_{\mathnormal{a}}^{-1})\Lambda^{10^{4} \mathnormal{n}^{2}}\end{math}.
Iteration{ }proves{ }the{ }claim.

The{ }separate{ }phase{ }laws{ }give{ }\begin{math}\mathnormal{Q}_{\mathnormal{l}+1}\end{math}{ }invariance{ }of{ }\begin{math}\mathnormal{A}_{\mathnormal{l}}^{\mathnormal{b}}\end{math}{ }and{ }hence{ }\begin{math}\mathnormal{Q}_{\mathnormal{l}}\end{math}{ }invariance{ }of{ }\begin{math}\mathnormal{B}_{\mathnormal{l}}^{\mathnormal{b}}\end{math}{ }even{ }for{ }the{ }twist.{ }Indeed{ }conjugating{ }earlier{ }radicals{ }by{ }\begin{math}\mathnormal{H}_{\mathnormal{l}+1}\end{math}{ }preserves{ }their{ }simple-root{ }entries{ }and{ }the{ }diagonal{ }twist{ }merely{ }rescales{ }these{ }entries.{ }In{ }Cauchy-Schwarz{ }on{ }\begin{math}\mathnormal{M}_{\mathnormal{j}}\end{math}{ }cross{ }the{ }two{ }reciprocal{ }weights.{ }The{ }resulting{ }integrals{ }are
\begin{displaymath}
 \int \mathnormal{B}_{\mathnormal{j}}^{\mathnormal{k}_{1}}(\mathnormal{y})\mathnormal{I}_{\mathnormal{j}}(\mathnormal{w}_{\mathnormal{p}}^{-1}\mathnormal{y})dM_{\mathnormal{j}},\qquad
 \int \mathnormal{B}_{\mathnormal{j}}^{\mathnormal{k}_{2}}(\mathnormal{w}_{\mathnormal{p}}^{-1}\mathnormal{y})\mathnormal{I}_{\mathnormal{j}}(\mathnormal{y})dM_{\mathnormal{j}}.
\end{displaymath}
Use{ }\begin{math}\mathnormal{M}_{\mathnormal{j}} = \omega_{\mathnormal{j}}*\lambda_{\mathnormal{j}-1}\end{math}{ }in{ }the{ }first.{ }In{ }the{ }second{ }change{ }\begin{math}\mathnormal{y} = \mathnormal{w}_{\mathnormal{p}} \mathnormal{h}\end{math},{ }justified{ }by{ }(D.19){ }with{ }\begin{math}\mathnormal{L} = \mathnormal{H}_{\mathnormal{j}}\end{math}{ }since{ }the{ }product{ }is{ }invariant{ }and{ }the{ }Weyl{ }element{ }commutes{ }with{ }\begin{math}\mathnormal{L}\end{math}.{ }The{ }two{ }bounds{ }are{ }\begin{math}\mathnormal{C}_{\Gamma} \mathnormal{J}_{\mathnormal{j}}^{*} \mathnormal{Z}_{\mathnormal{j}}^{\mathnormal{b}}\end{math}.{ }The{ }recursion{ }gives{ }\begin{math}\mathnormal{Z}_{\mathnormal{j}}^{\mathnormal{k}_{1}} \leq \mathnormal{Z}_{0}^{\mathnormal{k}_{1}}\end{math}.{ }Consequently
\[
 \NumberedFormula{ (\mathcal{F}_{\mathnormal{j}}^{+})^{2} \leq \sigma_{0}^{\mathnormal{s}} \mathnormal{V}_{*}^{2}\mathcal{D}_{\mathnormal{j}},\qquad
 (\mathcal{F}_{0}^{+})^{2} \leq \sigma_{0}^{2\mathnormal{s}}\mathcal{D}_{0}\quad(\mathnormal{W}' = \mathnormal{W}).}\tag{D.23}
\]
In{ }the{ }first{ }bound{ }take{ }\begin{math}\sigma_{0} = 1\end{math}{ }without{ }a{ }cap.{ }In{ }the{ }second,{ }both{ }pivots{ }are{ }the{ }same{ }at{ }the{ }identity{ }and{ }the{ }bound{ }with{ }the{ }cap{ }can{ }be{ }squared{ }directly.

\paragraph{The two frequency gains.}
Let{ }\begin{math}\mathnormal{f}(\mathnormal{x})\end{math}{ }denote{ }the{ }absolute{ }inner{ }integral{ }of{ }\begin{math}\mathcal{I}_{\mathnormal{j}}\end{math}{ }before{ }\begin{math}\kappa_{\mathnormal{j}}\,dM(\mathnormal{x})\end{math}.{ }For{ }\begin{math}\omega(\mathnormal{v}) = \psi_{\mathnormal{A}}(\xi \mathnormal{h}(\mathnormal{f}_{\mathnormal{j}+1},vf_{\mathnormal{j}+1}))\end{math},{ }\begin{math}\xi \in \mathnormal{A}^{\times}\end{math},{ }we{ }obtain
\begin{displaymath}
 \mathnormal{f}(\mathnormal{x})^{2} \leq (\mathnormal{c}/\operatorname{md}(\xi))^{\mathnormal{d}}\mathcal{D}_{\mathnormal{j}}(\mathnormal{x}).
\end{displaymath}
To{ }verify{ }the{ }required{ }support{ }for{ }(D.20),{ }center{ }\begin{math}\mathnormal{y}\end{math}{ }by{ }\begin{math}\mathnormal{t} \mathnormal{u}\end{math}{ }with{ }\begin{math}\mathnormal{t} \in \mathnormal{H}_{\mathnormal{j}}\end{math},{ }\begin{math}\mathnormal{u} \in \mathnormal{N}_{< \mathnormal{j}}\end{math}.{ }Set{ }\begin{math}\mathnormal{y}_{0} = ty\end{math},{ }\begin{math}\nu = tut^{-1}\end{math}.{ }Apply{ }the{ }minor{ }estimate{ }to{ }\begin{math}\nu \mathnormal{y}_{0}\end{math}{ }as{ }the{ }box{ }representative{ }of{ }\begin{math}\mathnormal{y}_{0}\end{math}{ }and{ }the{ }other{ }near{ }position.{ }Applying{ }the reciprocal-weight integral,{ }the{ }triangular{ }estimate{ }just{ }proved,{ }at{ }level{ }one{ }with{ }\begin{math}\mathnormal{c}_{0} = 10\mathnormal{n}+1\end{math}{ }bounds{ }\begin{math}\mathnormal{y}_{0},\mathnormal{w}_{\mathnormal{p}}^{-1}\mathnormal{y}_{0}\end{math}{ }by{ }sizes{ }\begin{math}60\mathnormal{n}^{2},99\mathnormal{n}^{2}\end{math}.{ }Projecting{ }off{ }the{ }earlier{ }frame{ }as{ }in{ }(D.22){ }adds{ }six{ }to{ }each.{ }The{ }phase{ }argument{ }is{ }the{ }pairing{ }of{ }these{ }two{ }orbit{ }points,{ }of{ }size{ }at{ }most{ }\begin{math}200\mathnormal{n}^{2}\end{math}.{ }Thus{ }(D.20){ }on{ }one{ }orbit{ }and{ }Cauchy-Schwarz{ }on{ }the{ }other{ }cost{ }at{ }most{ }\begin{math}\mathnormal{C}_{\Gamma}\end{math}{ }times{ }the{ }displayed{ }Fourier{ }factor{ }against{ }the{ }two{ }squared{ }orbit{ }norms.{ }Bound{ }these{ }by{ }\begin{math}\mathnormal{B}_{\mathnormal{j}}^{\mathnormal{b}}/\mathnormal{P}_{\mathnormal{j}}\end{math}{ }and{ }repeat{ }the{ }crossed{ }integration.{ }Frequencies{ }agreeing{ }on{ }the{ }size-\begin{math}200\mathnormal{n}^{2}\end{math}{ }box{ }give{ }identical{ }integrals.

For{ }\begin{math}\mathnormal{j} = \mathnormal{a}+1\end{math},{ }\begin{math}\omega = 1\end{math},{ }the{ }same{ }bound{ }holds{ }with{ }\begin{math}\xi = (\mathnormal{p}_{\mathnormal{a}}^{-1}-\mathnormal{q}_{\mathnormal{a}}^{-1})/\mathnormal{g} \in \mathnormal{A}^{\times}\end{math}.{ }Indeed{ }commuting{ }\begin{math}\mathnormal{n}(\mathnormal{v},\beta)\end{math}{ }past{ }\begin{math}\sigma \in \mathnormal{H}_{\mathnormal{j}}\end{math}{ }contributes{ }the{ }simple-root{ }entry{ }\begin{math}-\mathnormal{h}(\mathnormal{v},\sigma^{-1}\mathnormal{f}_{\mathnormal{a}+2})\end{math}.{ }The{ }diagonal{ }ratio{ }scales{ }it{ }by{ }\begin{math}\mathnormal{p}_{\mathnormal{a}}/\mathnormal{q}_{\mathnormal{a}}\end{math},{ }giving{ }frequency{ }\begin{math}\xi' = (\mathnormal{p}_{\mathnormal{a}}/\mathnormal{q}_{\mathnormal{a}}-1)/\mathnormal{g} = -\mathnormal{p}_{\mathnormal{a}}\xi\end{math}.{ }Center{ }the{ }last{ }Heisenberg{ }variable{ }at{ }any{ }active{ }translate.{ }The{ }two{ }centered{ }input{ }matrices{ }have{ }size{ }\begin{math}\mathnormal{h}_{0} = 99\mathnormal{n}^{2}\end{math}{ }by{ }the{ }previous{ }argument{ }with{ }the{ }inverse{ }head.{ }Their{ }quotient{ }has{ }size{ }\begin{math}198\mathnormal{n}^{2}+5\end{math},{ }and{ }the{ }centering{ }elements{ }fix{ }\begin{math}\mathnormal{e}_{\mathnormal{a}}^{*}\end{math}.{ }Its{ }dual{ }column{ }after{ }subtraction{ }of{ }the{ }identity{ }and{ }division{ }by{ }\begin{math}\mathnormal{u} = \mathnormal{p}_{\mathnormal{a}}^{-1}\end{math}{ }thus{ }costs{ }\begin{math}\mathnormal{h}_{1} = 198\mathnormal{n}^{2}+10\mathnormal{n}+6\end{math}.{ }As{ }before{ }this{ }controls{ }the{ }horizontal{ }and{ }skew{ }differences.{ }Equation{ }(D.21){ }and{ }(D.20){ }with{ }additive{ }output{ }now{ }cost
\begin{displaymath}
 {\mathrm{fl}}_{\mathnormal{a}}(\mathnormal{p}_{\mathnormal{a}}^{-1})\Lambda^{100\mathnormal{n}(\mathnormal{h}_{0}+\mathnormal{h}_{1}+31)}
       (\mathnormal{c}/\operatorname{md}(\xi))^{\mathnormal{d}}
\end{displaymath}
against{ }the{ }next{ }squared{ }orbit{ }norm,{ }since{ }the{ }shifted{ }horizontal{ }frequency{ }has{ }modulus{ }\begin{math}\operatorname{md}(\xi'\bar{\mathnormal{u}}) =\operatorname{md}(\xi)\end{math}.{ }To{ }track{ }the{ }weights{ }put{ }\begin{math}\mathnormal{h} = \mathnormal{w}_{\mathnormal{p}}^{-1}\mathnormal{y}\end{math}.{ }The{ }square{ }before{ }Cauchy-Schwarz{ }factors{ }as
\begin{displaymath}
 \frac{\mathnormal{A}_{\mathnormal{a}}^{\mathnormal{k}_{1}}(\mathnormal{y})}{\mathnormal{P}_{\mathnormal{j}}(\mathnormal{h})}
 \ \frac{\mathnormal{P}_{\mathnormal{j}}(\mathnormal{h})}{\mathnormal{P}_{\mathnormal{a}}(\mathnormal{w}_{\mathnormal{p},\mathnormal{a}}\mathnormal{h})}\,|(\mathnormal{k}_{2})_{\mathnormal{j}}(\mathnormal{h},hx)|^{2} .
\end{displaymath}
The{ }first{ }integral{ }with{ }the{ }near{ }indicators{ }costs{ }\begin{math}\mathnormal{C}_{\Gamma} \mathnormal{J}_{\mathnormal{j}}^{*} \mathnormal{Z}_{0}^{\mathnormal{k}_{1}}\end{math}.{ }Change{ }to{ }\begin{math}\mathnormal{h}\end{math}{ }in{ }the{ }second{ }by{ }(D.19).{ }The{ }weight{ }quotient{ }is{ }constant{ }on{ }the{ }last{ }Heisenberg{ }integration.{ }The{ }orbit{ }norm{ }cancels{ }\begin{math}\mathnormal{P}_{\mathnormal{j}}(\mathnormal{h})\end{math},{ }and{ }the{ }earlier{ }inverse-weight{ }bound{ }costs{ }\begin{math}\mathnormal{C}_{\Gamma} \mathnormal{J}_{\mathnormal{a}}^{*} \mathnormal{Z}_{\mathnormal{j}}^{\mathnormal{k}_{2}}\end{math}.{ }Since{ }\begin{math}\mathnormal{J}_{\mathnormal{a}}^{*}{\mathrm{fl}}_{\mathnormal{a}}(\mathnormal{p}_{\mathnormal{a}}^{-1}) = \mathnormal{J}_{\mathnormal{j}}^{*}\end{math},{ }this{ }proves{ }the{ }second{ }gain.

\arithmeticsubsection{Position integration and summation of shells}

Use{ }a{ }second{ }gauge{ }\begin{math}\Lambda'\end{math}{ }for{ }a{ }set{ }\begin{math}\mathcal{P}\end{math}{ }of{ }allowed{ }\begin{math}\mathnormal{x}\end{math}{ }on{ }which{ }\begin{math}(\mathnormal{x}-1)/\mathnormal{g}\end{math}{ }has{ }size{ }one.{ }Put{ }\begin{math}\mathnormal{C}_{\mathnormal{a}} = {\mathrm{fl}}_{\mathnormal{a}}(\mathnormal{g})\mathnormal{c}^{\mathnormal{d}}(\Lambda')^{4600\mathnormal{n}}\end{math}{ }for{ }\begin{math}\mathnormal{a} < \rho\end{math}{ }and{ }\begin{math}\mathnormal{C}_{\rho} = 1\end{math}.{ }Temporarily{ }denote{ }the{ }two-point{ }weight{ }by{ }\begin{math}\mathnormal{P}_{\mathnormal{l}}(\mathnormal{h},\mathnormal{y})\end{math},{ }with{ }position{ }\begin{math}\mathnormal{h}^{-1}\mathnormal{y}\end{math}.{ }For{ }\begin{math}\mathnormal{h}\end{math}{ }near{ }\begin{math}\mathnormal{l}\end{math},
\begin{displaymath}
 \int {\bf1}_{\mathcal{P}}(\mathnormal{h}^{-1}\nu \mathnormal{y})\mathnormal{P}_{\mathnormal{l}}(\mathnormal{h},\nu \mathnormal{y})\mathnormal{d}\omega_{\mathnormal{l}}(\nu)
 \leq \prod_{\mathnormal{a} < \mathnormal{l}}\mathnormal{C}_{\mathnormal{a}} .
\end{displaymath}
Move{ }\begin{math}\mathnormal{h}\end{math}{ }into{ }the{ }box{ }and{ }translate{ }the{ }integration{ }origin{ }so{ }\begin{math}\mathnormal{x}_{0} = \mathnormal{h}^{-1}\mathnormal{y} \in \mathcal{P}\end{math}.{ }At{ }\begin{math}\mathnormal{l} = \mathnormal{a}+1\end{math}{ }write{ }\begin{math}\mathnormal{x}_{1} = \mathnormal{h}^{-1}\nu \mathnormal{n}(\mathnormal{v},\beta)\mathnormal{y}\end{math},{ }\begin{math}\nu \in \mathnormal{N}_{< \mathnormal{a}}\end{math}.{ }Then
\begin{displaymath}
 \frac{(hx_{0})(hx_{1})^{-1}-1}{\mathnormal{g}}
 = \mathnormal{h}\left(\frac{\mathnormal{x}_{0}-1}{\mathnormal{g}}-\frac{\mathnormal{x}_{1}-1}{\mathnormal{g}}\right)(hx_{1})^{-1}
\end{displaymath}
has{ }size{ }fourteen.{ }Its{ }dual{ }column{ }gives{ }\begin{math}\mathnormal{v}/\mathnormal{g}\end{math}{ }of{ }size{ }fourteen{ }and{ }skew{ }differences{ }divided{ }by{ }\begin{math}\mathnormal{g}\end{math}{ }of{ }size{ }fifteen.{ }For{ }a{ }new{ }coordinate{ }\begin{math}\mathnormal{b} = \mathnormal{h}(\mathnormal{e}_{\mathnormal{a}},\zeta)\end{math}{ }and{ }\begin{math}\mathnormal{w} \in \mathnormal{D}\end{math}{ }at{ }center{ }\begin{math}\mathnormal{h}\end{math}{ }with{ }position{ }\begin{math}\mathnormal{x}_{0}\end{math},{ }unitarity{ }gives
\begin{displaymath}
 \frac{\mathnormal{h}(\mathnormal{h}^{-1}\zeta,\mathnormal{h}^{-1}\mathnormal{E}_{0}\mathnormal{w})-\mathnormal{h}((\nu \mathnormal{n} \mathnormal{y})^{-1}\zeta,\mathnormal{y}^{-1}\mathnormal{E}_{0}\mathnormal{w})}{\mathnormal{g}}
   = (\mathnormal{b} \mathnormal{E}_{0}^{*}\mathnormal{J}(\mathnormal{v}/\mathnormal{g}))^{*}\mathnormal{w} .
\end{displaymath}
Here{ }the{ }letter{ }\begin{math}\mathnormal{h}\end{math}{ }in{ }two{ }arguments{ }denotes{ }the{ }Hermitian{ }pairing.{ }Thus{ }the{ }new{ }scalar{ }volume{ }is{ }bounded{ }by{ }\begin{math}\phi\end{math}{ }independently{ }of{ }\begin{math}\nu\end{math}.{ }Use{ }induction{ }on{ }the{ }earlier{ }weights{ }and{ }(D.21){ }at{ }size{ }fourteen.{ }The{ }remaining{ }costs{ }have{ }exponent{ }at{ }most{ }\begin{math}16+99\mathnormal{n}(20+19)\leq4600\mathnormal{n}\end{math}{ }in{ }\begin{math}\Lambda'\end{math}{ }by{ }the{ }paired{ }box{ }and{ }the{ }scalar{ }moment.

For{ }the{ }second{ }estimate{ }put{ }\begin{math}\mathnormal{K}_{\mathnormal{l}} = \mathnormal{b}_{\mathnormal{l}}\end{math}{ }for{ }either{ }kernel{ }and{ }define
\begin{displaymath}
 \mathnormal{m}_{\mathnormal{l}}(\mathnormal{h},\mathnormal{y}) = \int{\bf1}_{\mathcal{P}}(\mathnormal{h}^{-1}\nu \mathnormal{y})\mathnormal{d}\omega_{\mathnormal{l}}(\nu),\qquad
 \mathnormal{A}_{\mathnormal{l}}'(\mathnormal{h},\mathnormal{y}) = {\bf1}_{\mathnormal{m}_{\mathnormal{l}}(\mathnormal{h},\mathnormal{y}) > 0}|\mathnormal{K}_{\mathnormal{l}+1}(\mathnormal{h},\mathnormal{y})|^{2} .
\end{displaymath}
Extend{ }\begin{math}\omega_{\mathnormal{n}} = \omega_{\rho}\end{math}.{ }We{ }claim,{ }starting{ }at{ }the{ }kernel's{ }initial{ }index,
\begin{displaymath}
 \int \mathnormal{A}'_{\mathnormal{a}}(\mathnormal{h},\mathnormal{n}'\mathnormal{y})\mathnormal{d}\eta_{\mathnormal{a}}(\mathnormal{n}') \leq
 \mathnormal{C}_{\mathnormal{a}}\int \mathnormal{A}'_{\mathnormal{a}+1}(\sigma \mathnormal{h},\sigma \mathnormal{y})\mathnormal{d}\theta_{\mathnormal{a}+1}(\sigma).
\end{displaymath}
A{ }null{ }next{ }mass{ }forces{ }a{ }zero{ }left{ }side{ }by{ }Tonelli.{ }Otherwise{ }the{ }next{ }indicator{ }is{ }one{ }by{ }conjugation.{ }At{ }\begin{math}\mathnormal{a} = \rho\end{math}{ }use{ }Cauchy-Schwarz{ }on{ }the{ }active{ }core{ }of{ }mass{ }at{ }most{ }one.{ }Below{ }it,{ }fix{ }an{ }active{ }\begin{math}\mathnormal{n}_{0}\end{math}{ }and{ }take{ }\begin{math}\xi = \mathnormal{R} \mathnormal{u}_{*}\end{math}{ }transporting{ }\begin{math}\mathnormal{h}\end{math}{ }into{ }\begin{math}\mathnormal{K}\end{math},{ }\begin{math}\mathnormal{u}_{*} \in \mathnormal{N}_{< \mathnormal{a}}\end{math},{ }\begin{math}\mathnormal{R} = tr\end{math}{ }with{ }\begin{math}\mathnormal{t} \in \mathnormal{H}_{\mathnormal{a}+1},\mathnormal{r} \in \mathnormal{N}_{\mathnormal{a}}\end{math}.{ }This{ }is{ }possible{ }by{ }the{ }near{ }support{ }of{ }\begin{math}\mathnormal{K}_{\mathnormal{a}+1}\end{math}.{ }The{ }quotient{ }of{ }the{ }two{ }transported{ }positions{ }is{ }an{ }earlier{ }unipotent{ }times{ }\begin{math}(\mathnormal{R} \mathnormal{n}'\mathnormal{n}_{0}^{-1}\mathnormal{R}^{-1})^{-1}\end{math}.{ }The{ }same{ }size-fourteen{ }bound{ }thus{ }applies{ }to{ }\begin{math}\mathnormal{m} = \mathnormal{R} \mathnormal{n}'\mathnormal{n}_{0}^{-1}\mathnormal{R}^{-1}\end{math}.{ }If{ }\begin{math}\mathnormal{v}\end{math}{ }is{ }its{ }horizontal{ }variable,{ }that{ }of{ }\begin{math}\mathnormal{n}'\end{math}{ }is{ }\begin{math}\mathnormal{t}^{-1}\mathnormal{v}+\mathnormal{v}_{0}\end{math}.{ }Expand{ }\begin{math}\mathnormal{K}_{\mathnormal{a}+1}\end{math}{ }in{ }\begin{math}\sigma\end{math}.{ }Moving{ }\begin{math}\mathnormal{n}'\end{math}{ }to{ }the{ }left{ }inserts{ }the{ }simple-root{ }phase{ }at{ }frequency{ }\begin{math}-1\end{math}{ }in{ }\begin{math}\mathnormal{v}/\mathnormal{g}\end{math},{ }with{ }shift{ }\begin{math}tv_{0}/\mathnormal{g}\end{math}{ }and{ }input{ }\begin{math}\mathnormal{t}\sigma^{-1}\mathnormal{f}_{\mathnormal{a}+2}\end{math}.{ }The{ }twist{ }fixes{ }this{ }root.{ }The{ }input{ }has{ }size{ }seven{ }by{ }projecting{ }from{ }the{ }two{ }box{ }representatives,{ }using{ }\begin{math}\mathnormal{t}^{-1}\xi \in \mathnormal{N}_{< \mathnormal{a}+1}\end{math}.{ }Therefore{ }(D.21){ }and{ }(D.20){ }give{ }the{ }exponent{ }\begin{math}16+99\mathnormal{n}(7+6+14+6)\leq4600\mathnormal{n}\end{math}.

Set{ }\begin{math}\mu_{\mathnormal{n}} = \Theta,\ \mu_{\mathnormal{l}} = \eta_{\mathnormal{l}}*\mu_{\mathnormal{l}+1}\end{math}.{ }Then{ }\begin{math}\mathnormal{M} = \omega_{\mathnormal{l}}*\mu_{\mathnormal{l}}\end{math}.{ }Put{ }\begin{math}\mathnormal{T}_{\mathnormal{l}} = \iint \mathnormal{A}_{\mathnormal{l}}'(\mathnormal{h},\mathnormal{y})\mathnormal{d}\lambda_{\mathnormal{l}}(\mathnormal{h})\mathnormal{d}\mu_{\mathnormal{l}}(\mathnormal{y})\end{math}.{ }The{ }preceding{ }inequality{ }gives{ }\begin{math}\mathnormal{T}_{\mathnormal{a}} \leq \mathnormal{C}_{\mathnormal{a}} \mathnormal{T}_{\mathnormal{a}+1}\end{math}{ }by{ }(D.19),{ }since{ }the{ }second{ }variable{ }of{ }\begin{math}\mathnormal{A}_{\mathnormal{a}+1}'\end{math}{ }is{ }invariant{ }under{ }the{ }earlier{ }radical.{ }Expand{ }\begin{math}\mathnormal{Z}_{\mathnormal{j}}^{\mathnormal{b}}\end{math}{ }into{ }its{ }\begin{math}\mathnormal{l} = \mathnormal{j},\ldots,\rho\end{math}{ }terms.{ }Substituting{ }\begin{math}hx = \nu \mathnormal{y}\end{math}{ }with{ }this{ }disintegration,{ }the{ }absolute{ }square{ }is{ }independent{ }of{ }\begin{math}\nu\end{math},{ }so{ }the{ }first{ }estimate{ }bounds{ }a{ }term{ }by{ }\begin{math}(\prod_{\mathnormal{a} < \mathnormal{l}}\mathnormal{C}_{\mathnormal{a}})\mathnormal{T}_{\mathnormal{l}}\end{math}.{ }We{ }have{ }proved
\begin{displaymath}
 \int_{\mathcal{P}} \mathnormal{Z}_{\mathnormal{j}}^{\mathnormal{b}}\,dM \leq
 \mathnormal{n}\prod_{\mathnormal{a} < \rho}\mathnormal{C}_{\mathnormal{a}}\iint|\mathnormal{b}(\mathnormal{h},\mathnormal{y})|^{2}\mathnormal{d}\Theta(\mathnormal{y})\mathnormal{d}\Theta(\mathnormal{h}).
\end{displaymath}
The{ }double{ }integral{ }for{ }\begin{math}\mathnormal{k}_{2}\end{math}{ }equals{ }\begin{math}\mathcal{N}(\mathnormal{W},\mathnormal{W}')\prod_{\mathnormal{a} < \mathnormal{j}}\operatorname{md}(\mathnormal{p}_{\mathnormal{a}}/\mathnormal{q}_{\mathnormal{a}})^{\mathnormal{d}_{\mathnormal{a}}+1}\end{math}{ }by{ }successively{ }changing{ }the{ }Weyl{ }parameter{ }\begin{math}\mathnormal{b}\end{math}{ }to{ }\begin{math}(\mathnormal{p}_{\mathnormal{a}}/\mathnormal{q}_{\mathnormal{a}})\mathnormal{b}\end{math}{ }in{ }\begin{math}\Theta\end{math}.{ }The{ }two-by-two{ }blocks{ }show{ }that{ }this{ }removes{ }one{ }diagonal{ }factor{ }at{ }each{ }step.{ }With{ }\begin{math}\mathnormal{N}_{0}^{2} = \mathcal{N}(\mathnormal{W},\mathnormal{W})\mathcal{N}(\mathnormal{W},\mathnormal{W}')\end{math},{ }Cauchy-Schwarz{ }therefore{ }gives,{ }whenever{ }\begin{math}\mathnormal{f}^{2} \leq \mathnormal{E}_{1}^{2}\mathcal{D}_{\mathnormal{j}}\end{math}{ }on{ }\begin{math}\mathnormal{S} \subset \mathcal{P}\end{math},
\begin{displaymath}
 \kappa_{\mathnormal{j}}\int_{\mathnormal{S}} \mathnormal{f}\,dM
 \leq \mathnormal{E}_{1} \mathnormal{N}_{0} \mathnormal{c}^{\mathnormal{d}\rho}\prod_{\mathnormal{a} < \rho}{\mathrm{fl}}_{\mathnormal{a}}(\mathnormal{g})
       \Lambda^{1500000\mathnormal{n}^{3}+1}(\Lambda')^{50000\mathnormal{n}^{2}}.
\end{displaymath}
After{ }we{ }multiply{ }the{ }square{ }root{ }of{ }the{ }head{ }change{ }by
\begin{math}\kappa_{\mathnormal{j}} \mathnormal{J}_{\mathnormal{j}}^{*}\end{math},{ }the{ }only{ }factor{ }left{ }is{ }\begin{math}\operatorname{md}((\prod \mathnormal{q}_{\mathnormal{a}})^{-1})^{1/2} \leq \Lambda\end{math}.
For{ }each{ }head{ }entry{ }this{ }cancellation{ }reads
\begin{displaymath}
 \frac{\mathnormal{d}_{\mathnormal{a}}}{2}-\left(\mathnormal{d}_{\mathnormal{a}}+\frac{1}{2}\right)
                    +\frac{\mathnormal{d}_{\mathnormal{a}}+1}{2} = 0,\qquad
 \frac{\mathnormal{d}_{\mathnormal{a}}}{2}-\frac{\mathnormal{d}_{\mathnormal{a}}+1}{2} = -\frac{1}{2}
\end{displaymath}
for{ }the{ }\begin{math}\mathnormal{p}_{\mathnormal{a}}\end{math}{ }and{ }\begin{math}\mathnormal{q}_{\mathnormal{a}}\end{math}{ }exponents{ }respectively.{ }Thus{ }the{ }position
bound{ }has{ }no{ }remaining{ }head{ }exponent{ }proportional{ }to{ }\begin{math}\mathnormal{k}\end{math}.

\paragraph{Finite denominators.}
For{ }\begin{math}\mathnormal{x}\end{math}{ }write{ }\begin{math}\mathnormal{I}_{\mathnormal{x}} = \{\mathnormal{u} \in \mathnormal{R}:\mathnormal{u}(\mathnormal{x}-1)/\mathnormal{g}\text{ integral}\}\end{math}{ }and{ }\begin{math}\mathnormal{h}_{\mathnormal{x}} = [\mathnormal{R}:\mathnormal{I}_{\mathnormal{x}}]\end{math}.{ }Each{ }\begin{math}\mathnormal{L}_{\mathnormal{a}}\end{math}{ }at{ }an{ }active{ }pair{ }is{ }an{ }integral{ }ideal{ }\begin{math}\mathnormal{d}_{\mathnormal{a}}'\mathnormal{R}\end{math}{ }with{ }nonzero{ }components.{ }Indeed{ }translate{ }\begin{math}\mathnormal{y}\end{math}{ }into{ }\begin{math}\mathnormal{K}\end{math}{ }by{ }\begin{math}\mathnormal{U}\end{math}{ }and{ }use{ }the{ }resulting{ }integral{ }submodule{ }defined{ }by{ }the{ }second{ }closeness{ }condition.{ }Sufficiently{ }divisible{ }dual{ }vectors{ }belong{ }to{ }it.{ }Put{ }\begin{math}\mathnormal{D} = \prod_{\mathnormal{j} \leq \mathnormal{a} < \rho}\mathnormal{d}_{\mathnormal{a}}'\end{math}.{ }The{ }gauge{ }of{ }depth{ }\begin{math}\alpha^{10\mathnormal{n}+1}\mathnormal{D}\bar{\mathnormal{D}}\end{math}{ }meets{ }the{ }reconstruction{ }hypotheses{ }when{ }\begin{math}\alpha/\mathnormal{g} \in \mathnormal{R}\end{math}{ }for{ }nonempty{ }heads.{ }Thus
\begin{displaymath}
 \operatorname{md}(\mathnormal{D})^{198\mathnormal{n}} \leq \mathnormal{h}_{\mathnormal{x}}^{-1}\Lambda^{\mathnormal{B}} = \sigma^{400\mathnormal{n}^{2}},
 \qquad \mathnormal{B} = 99\mathnormal{n}(10\mathnormal{n}+1).
\end{displaymath}
If{ }\begin{math}\sigma < 1\end{math}{ }some{ }remaining{ }volume{ }is{ }at{ }most{ }\begin{math}\sigma^{2}\end{math},{ }or{ }the{ }support{ }is{ }empty.{ }For{ }\begin{math}\mathnormal{I}_{\mathnormal{x}} = uR\end{math}{ }the{ }second{ }gauge{ }has{ }depth{ }\begin{math}\mathnormal{u}\bar{\mathnormal{u}}\end{math}{ }and{ }\begin{math}\Lambda' = 2\mathnormal{h}_{\mathnormal{x}}^{2}\end{math}.{ }For{ }\begin{math}0 \leq \mathnormal{f} \leq \mathcal{F}_{\mathnormal{j}}^{+}\end{math}{ }with{ }extra{ }bound{ }\begin{math}\mathnormal{f}^{2} \leq \mathnormal{e}^{2\mathnormal{s}}\mathcal{D}_{\mathnormal{j}}\end{math}{ }when{ }\begin{math}\mathnormal{e} < 1\end{math},{ }the{ }pointwise{ }cost{ }is{ }at{ }most{ }\begin{math}\Lambda^{9999\mathnormal{n}}\min(1,\mathnormal{e},\sigma)^{\mathnormal{s}}\end{math}.{ }For{ }\begin{math}\mathnormal{t}+10^{8} \mathnormal{n}^{4} \leq \mathnormal{k}\end{math}{ }reserve{ }\begin{math}\mathnormal{t}\end{math}{ }powers{ }for{ }\begin{math}\min(1,\mathnormal{e})\end{math}{ }and{ }\begin{math}400\mathnormal{n}^{2}\cdot200000\mathnormal{n}^{2}\end{math}{ }for{ }the{ }shell.{ }The{ }latter{ }contribute{ }\begin{math}\mathnormal{h}_{\mathnormal{x}}^{-200000\mathnormal{n}^{2}}\Lambda^{200000\mathnormal{n}^{2}\mathnormal{B}}\end{math},{ }allowing{ }the{ }second{ }gauge{ }and{ }summation{ }over{ }ideals.{ }Since{ }\begin{math}\mathnormal{v}_{\mathnormal{U}} \mathnormal{N}_{0} \leq \mathnormal{m}_{\mathnormal{Z}}\end{math},{ }the{ }result{ }is
\begin{displaymath}
 \kappa_{\mathnormal{j}}\int \mathnormal{f}\,dM \leq \mathnormal{m}_{\mathnormal{Z}}\Lambda^{10^{9} \mathnormal{n}^{4}}\min(1,\mathnormal{e})^{\mathnormal{t}} .
\end{displaymath}
Here{ }are{ }the{ }details{ }of{ }the{ }summation{ }over{ }the{ }denominator{ }ideals.
For{ }the{ }finite{ }exponent{ }\begin{math}\mathnormal{s} = \mathnormal{k}-12\rho-23\end{math}{ }and{ }\begin{math}\rho = \mathnormal{n}-1\end{math},{ }the
remaining{ }\begin{math}2\cdot10^{7}\mathnormal{n}^{4}\end{math}{ }powers{ }more{ }than{ }cover{ }\begin{math}\mathnormal{k}-\mathnormal{s}\end{math}{ }for{ }large
\begin{math}\mathnormal{n}\end{math}.{ }Thus{ }\begin{math}\mathnormal{t}+400\mathnormal{n}^{2}\cdot200000\mathnormal{n}^{2} \leq \mathnormal{s}\end{math}.{ }Since
\begin{math}\Lambda' = 2\mathnormal{h}_{\mathnormal{x}}^{2}\end{math},{ }the{ }factor{ }depending{ }on{ }\begin{math}\mathnormal{h}_{\mathnormal{x}}\end{math}{ }after{ }the
position{ }estimate{ }is{ }bounded{ }by
\begin{displaymath}
 \mathnormal{h}_{\mathnormal{x}}^{-200000\mathnormal{n}^{2}}(\Lambda')^{50000\mathnormal{n}^{2}}
           = 2^{50000\mathnormal{n}^{2}}\mathnormal{h}_{\mathnormal{x}}^{-100000\mathnormal{n}^{2}}.
\end{displaymath}
Each{ }local{ }component{ }of{ }an{ }open{ }ideal{ }has{ }a{ }unique{ }nonnegative
exponent.{ }With{ }\begin{math}\mathnormal{v} = 100000\mathnormal{n}^{2}\end{math}{ }the{ }sum{ }of{ }these{ }last{ }inverse{ }powers
of{ }the{ }indices{ }is{ }therefore{ }at{ }most
\begin{displaymath}
 \prod_{\mathnormal{p}}(1-\mathnormal{p}^{-\mathnormal{v}})^{-2\mathnormal{f}} = \zeta(\mathnormal{v})^{2\mathnormal{f}}
 \leq \big(1+2^{-\mathnormal{v}}+2^{1-\mathnormal{v}}/(\mathnormal{v}-1)\big)^{2\mathnormal{f}}\leq2
\end{displaymath}
eventually,{ }using{ }at{ }most{ }\begin{math}2\mathnormal{f}\end{math}{ }places{ }over{ }each{ }\begin{math}\mathnormal{p}\end{math}.{ }The{ }integral
test{ }gives{ }the{ }middle{ }inequality,{ }and{ }\begin{math}\mathnormal{f}\end{math}{ }is{ }polynomially{ }bounded
in{ }\begin{math}\mathnormal{n}\end{math}{ }by{ }D.2.{ }Since{ }\begin{math}\Lambda\geq2\end{math},{ }the{ }exponent{ }to{ }absorb{ }is{ }at{ }most
\begin{displaymath}
 200000\mathnormal{n}^{2}\mathnormal{B}+1500000\mathnormal{n}^{3}+9999\mathnormal{n}+50000\mathnormal{n}^{2}+2
                  < 10^{9}\mathnormal{n}^{4} .
\end{displaymath}
This{ }proves{ }absolute{ }convergence{ }of{ }the{ }shell{ }sum{ }from{ }the
position{ }estimate,{ }uniformly{ }in{ }the{ }finite{ }set{ }of{ }places.

For{ }\begin{math}\mathnormal{D}_{\mathnormal{l}}(\mathnormal{p}) = \prod_{\mathnormal{a} < \mathnormal{l}}\mathnormal{p}_{\mathnormal{a}}\end{math}{ }set{ }\begin{math}\mathnormal{u} = \prod_{1 \leq \mathnormal{l} \leq \mathnormal{j}}\mathnormal{D}_{\mathnormal{l}}(\mathnormal{p})\end{math}{ }and{ }form{ }\begin{math}\mathnormal{v}\end{math}{ }likewise{ }from{ }\begin{math}\mathnormal{q}\end{math}.{ }All{ }prefixes{ }are{ }integral{ }on{ }active{ }support.{ }Take{ }\begin{math}\alpha = guv\overline{uv}\end{math}{ }and{ }\begin{math}\beta = \alpha^{200\mathnormal{n}^{2}}\end{math}.{ }For{ }the{ }inserted{ }frequency{ }choose{ }\begin{math}\eta\end{math}{ }componentwise{ }from{ }\begin{math}\xi,\beta\end{math}{ }with{ }smaller{ }valuation.{ }This{ }preserves{ }the{ }character{ }on{ }the{ }indicated{ }support.{ }Put{ }\begin{math}\mathnormal{w} = \beta/\eta\end{math}.{ }For{ }the{ }unequal{ }last{ }pivot{ }use{ }\begin{math}\eta = \xi,\mathnormal{w} = \beta\end{math}.{ }In{ }both{ }cases{ }\begin{math}\mathnormal{w},\xi \mathnormal{w},\xi/\eta\end{math}{ }are{ }integral,{ }since{ }\begin{math}\mathnormal{u}/\mathnormal{p}_{\mathnormal{a}},\mathnormal{v}/\mathnormal{q}_{\mathnormal{a}}\end{math}{ }are{ }integral.{ }Thus{ }\begin{math}\mathnormal{e} = \min(1,\operatorname{md}(\eta)^{-1/2})\end{math}{ }satisfies
\begin{displaymath}
 \mathnormal{e} \leq\operatorname{md}(\xi)^{-1/2},\qquad
 \mathnormal{e}^{2} \leq\operatorname{md}(\mathnormal{w})/\operatorname{md}(\beta)
 \leq [\mathnormal{R}:\mathnormal{R} \cap \xi^{-1}\mathnormal{R}]^{-1}/\operatorname{md}(\beta).
\end{displaymath}
Use{ }the{ }frequency{ }gain{ }and{ }the{ }last{ }shell{ }bound{ }with{ }\begin{math}\mathnormal{t}+12\end{math},{ }\begin{math}\mathnormal{t} = \mathnormal{k}-\mathnormal{n}^{7}\end{math}.{ }With{ }\begin{math}\mathnormal{K}_{1} = \mathnormal{n}^{6}\end{math},{ }define{ }\begin{math}\Phi(\mathnormal{p}) =\operatorname{md}(\mathnormal{u})^{-\mathnormal{K}_{1}/2}\end{math}{ }on{ }integral{ }prefixes{ }and{ }zero{ }elsewhere.{ }Since{ }\begin{math}4(10^{9}\mathnormal{n}^{4}+1200\mathnormal{n}^{2}) \leq \mathnormal{K}_{1}\end{math}{ }eventually,{ }both{ }tests{ }give
\begin{displaymath}
 \frac{|\mathcal{I}_{\mathnormal{j}}|}{\mathnormal{m}_{\mathnormal{Z}}} \leq
 \frac{\operatorname{md}(\xi)^{-\mathnormal{t}/2}}{[\mathnormal{R}:\mathnormal{R} \cap \xi^{-1}\mathnormal{R}]^{6}}
 (2/\operatorname{md}(\mathnormal{g}))^{\mathnormal{K}_{1}}\Phi(\mathnormal{p})\Phi(\mathnormal{q}).
\end{displaymath}

\paragraph{Principal contribution and complementary factors.}
Write
\begin{displaymath}
 \mathcal{B}(\mathnormal{Z}) = \int\left|\int_{\mathnormal{Z}}\chi_{\mathnormal{g}}(yxy^{-1})dM(\mathnormal{y})\right|^{2}dM(\mathnormal{x}),
 \qquad \mathnormal{J}_{0}^{\mathnormal{T}} = \mathcal{B}(\mathnormal{Z})/(\mathnormal{M}(\mathnormal{Z})\mu_{0}).
\end{displaymath}
The{ }unfolded{ }finite{ }pairing{ }gives{ }this{ }as{ }the{ }empty-head{ }form{ }divided{ }by{ }\begin{math}\mathnormal{m}_{\mathnormal{Z}}\end{math}.{ }Normality{ }gives{ }exactly{ }\begin{math}\mathnormal{M}(\mathnormal{Z})^{2}\mu_{0}\end{math}{ }on{ }\begin{math}\mathnormal{K}_{0}\end{math}.{ }Off{ }\begin{math}\mathnormal{K}_{0}\end{math},{ }if{ }every{ }\begin{math}\mathnormal{L}_{\mathnormal{a}}\end{math}{ }at{ }an{ }active{ }pair{ }contained{ }a{ }ring{ }unit,{ }reconstruction{ }in{ }the{ }integral{ }gauge{ }would{ }put{ }\begin{math}\mathnormal{x}\end{math}{ }in{ }\begin{math}\mathnormal{K}_{0}\end{math}.{ }Hence{ }one{ }volume{ }is{ }at{ }most{ }\begin{math}\mathnormal{e} = \min(1/2,\delta_{\mathnormal{R}})\end{math}{ }with{ }\begin{math}\delta_{\mathnormal{R}} =\operatorname{vol}(\mathnormal{R}\setminus \mathnormal{R}^{\times})\end{math}.{ }The{ }coincident{ }estimate{ }and{ }the{ }shell{ }bound{ }with{ }exponent{ }\begin{math}\mathnormal{t}+1+\mathnormal{n}+10^{9} \mathnormal{n}^{4}\end{math}{ }absorb{ }\begin{math}2^{10^{9} \mathnormal{n}^{4}}\end{math},{ }yielding
\begin{displaymath}
 \mathnormal{M}(\mathnormal{Z}) \leq \mathnormal{J}_{0}^{\mathnormal{T}} \leq \mathnormal{M}(\mathnormal{Z})+2^{-\mathnormal{n}}\delta_{\mathnormal{R}}^{\mathnormal{t}+1}
 \qquad (\mathnormal{t}+10^{10}\mathnormal{n}^{4} \leq \mathnormal{k}).
\end{displaymath}
At{ }each{ }prescribed{ }pair{ }over{ }\begin{math}\mathnormal{q} = \mathnormal{g}_{0}\end{math}{ }take{ }the{ }inverse{ }image{ }\begin{math}\mathnormal{Z}_{\mathnormal{w}}\end{math}{ }of{ }the{ }vector{ }or{ }dual-vector{ }stabilizer.{ }Lifting{ }invertible{ }matrices{ }and{ }transitivity{ }give{ }index{ }\begin{math}\mathnormal{q}^{\mathnormal{r}}-1\end{math}.{ }The{ }integral{ }unit-pivot{ }subsets{ }have{ }measure{ }at{ }least{ }\begin{math}(1-\mathnormal{q}^{-1})^{2}\end{math}{ }per{ }stage.{ }This{ }includes{ }the{ }marked{ }stage{ }by{ }using{ }the{ }split{ }pair{ }in{ }the{ }marked{ }block,{ }dividing{ }by{ }its{ }unit{ }opposite{ }coordinate{ }and{ }solving{ }the{ }norm{ }equation{ }for{ }the{ }scalar,{ }leaving{ }an{ }integral{ }skew{ }parameter.{ }Consequently{ }\begin{math}\mathnormal{M}(\mathnormal{K}_{\mathnormal{w}}) \geq (1-\mathnormal{q}^{-1})^{2\mathnormal{n}}\geq2^{-\mathnormal{n}}\end{math}{ }and{ }\begin{math}\delta_{\mathnormal{w}} \leq 2/\mathnormal{q} \leq \mathnormal{b}^{-9}\end{math}.{ }Taking{ }\begin{math}\mathnormal{t} = \mathnormal{k}-10^{10}\mathnormal{n}^{4}\end{math}{ }gives
\begin{displaymath}
 \frac{\mathcal{B}(\mathnormal{Z}_{\mathnormal{w}})/\mathnormal{M}(\mathnormal{Z}_{\mathnormal{w}})}{\mathcal{B}(\mathnormal{K}_{\mathnormal{w}})/\mathnormal{M}(\mathnormal{K}_{\mathnormal{w}})}
 \leq (\mathnormal{q}^{\mathnormal{r}}-1)^{-1}+2^{-\mathnormal{n}}\delta_{\mathnormal{w}}^{\mathnormal{t}+1}/\mathnormal{M}(\mathnormal{K}_{\mathnormal{w}}) \leq \mathnormal{b}^{-6\mathnormal{k}}.
\end{displaymath}
On{ }the{ }remaining{ }places{ }take{ }the{ }whole{ }integral{ }group.{ }The{ }displayed{ }ratio{ }is{ }unchanged{ }by{ }any{ }constant{ }rescaling{ }of{ }Haar{ }and{ }factors{ }on{ }products.{ }For{ }the{ }full{ }product{ }\begin{math}\mathnormal{K}\end{math},{ }each{ }successive{ }orbit{ }of{ }an{ }integral{ }representative{ }has{ }integral{ }projected{ }column{ }by{ }division{ }of{ }the{ }two{ }box{ }representatives.{ }The{ }preceding{ }integral{ }radicals{ }have{ }volume{ }one,{ }and{ }the{ }unit-box{ }trace-density{ }estimate{ }bounds{ }each{ }quadric{ }mass{ }by{ }\begin{math}\zeta_{\mathnormal{R}}(3\rho+5)\end{math}.{ }Thus{ }\begin{math}\mathnormal{M}(\mathnormal{K})\leq1+2^{-\mathnormal{n}}\end{math}.{ }Apply{ }the{ }full-product{ }bound{ }at{ }\begin{math}\mathnormal{t} = 0\end{math}{ }and{ }multiply{ }the{ }prescribed{ }ratios{ }to{ }obtain{ }uniformly{ }for{ }fixing{ }set{ }\begin{math}\mathnormal{A}\end{math}
\begin{displaymath}
 0 \leq \mathnormal{J}_{0}^{\mathnormal{T}} \leq (1+\mathnormal{b}^{-6})\mathnormal{b}^{-6\mathnormal{k}|\mathnormal{A}|}.
\end{displaymath}

\paragraph{Real annuli and the bottom norm.}
Use{ }the{ }normalized{ }form{ }\begin{math}\mathnormal{a}_{\mathnormal{H}}\mathcal{I}_{\mathnormal{j}}/(\lambda_{*} \mathnormal{d}_{\mathnormal{v}})^{2}\end{math},{ }where{ }\begin{math}\mathnormal{d}_{\mathnormal{v}}\end{math}{ }is{ }the{ }local{ }Bessel{ }dimension.{ }For{ }\begin{math}\mathnormal{W} = \mathnormal{F}^{\flat}\end{math}{ }and{ }\begin{math}\|\mathnormal{W}'\|^{2}_{\mathnormal{U}\backslash \mathnormal{G}} \leq \epsilon_{1}^{2}\mathnormal{d}_{\mathnormal{v}}\end{math},{ }the{ }normalization{ }turns{ }\begin{math}\mathnormal{N}_{0}\end{math}{ }into{ }at{ }most{ }\begin{math}\mathnormal{a}_{\mathnormal{H}}\epsilon_{1}\end{math}{ }by{ }pointwise{ }Cauchy-Schwarz.{ }Set{ }\begin{math}\Theta_{\infty} = \mathnormal{a}_{\mathnormal{H}}\pi^{(2\rho+1)\mathnormal{k}}\end{math}.{ }Take{ }\begin{math}\mathnormal{T}_{\mathnormal{i}} = \mathnormal{t}_{1} \mathnormal{L}^{11ni}\end{math},{ }\begin{math}\mathnormal{t}_{1}\geq1\end{math},{ }and{ }partition{ }according{ }to{ }the{ }first{ }\begin{math}\mathnormal{i}\geq0\end{math}{ }for{ }which{ }\begin{math}\mathnormal{x}-1\end{math}{ }is{ }bounded{ }entrywise{ }by{ }\begin{math}\mathnormal{T}_{\mathnormal{i}+1}^{99\mathnormal{n}}\end{math}.{ }For{ }\begin{math}\mathnormal{i} > 0\end{math}{ }reconstruction{ }at{ }base{ }\begin{math}\mathnormal{T}_{\mathnormal{i}}\end{math}{ }forces{ }one{ }area{ }\begin{math}\leq \pi/\mathnormal{T}_{\mathnormal{i}}^{2}\end{math}{ }since{ }larger{ }areas{ }supply{ }scalar{ }inverses{ }bounded{ }by{ }\begin{math}\mathnormal{T}_{\mathnormal{i}}\end{math}.{ }At{ }\begin{math}\mathnormal{i} = 0\end{math}{ }use{ }the{ }ordinary{ }cap{ }if{ }\begin{math}\mathnormal{t}_{1} = 1\end{math},{ }otherwise{ }assume{ }the{ }extra{ }bound{ }\begin{math}\mathnormal{f}^{2} \leq ((\pi \mathnormal{R}_{0}^{24})^{\mathnormal{k}} \mathnormal{t}_{1}^{-\mathnormal{s}})^{2}\mathcal{D}_{\mathnormal{j}}\end{math}.{ }Thus{ }take{ }\begin{math}\mathnormal{E}_{1} = (\pi \mathnormal{R}_{0}^{24})^{\mathnormal{k}} \mathnormal{R}_{0}^{9999\mathnormal{n}}\mathnormal{T}_{\mathnormal{i}}^{-\mathnormal{s}}\end{math}{ }in{ }the{ }position{ }estimate.{ }The{ }second{ }gauge{ }contributes{ }\begin{math}\mathnormal{T}_{\mathnormal{i}}^{9900000\mathnormal{n}^{3}} \mathnormal{L}^{108900000\mathnormal{n}^{4}}\end{math}.{ }Since{ }\begin{math}\mathnormal{s} > 10^{9} \mathnormal{n}^{3}\end{math},{ }geometric{ }summation{ }gives
\[
 \NumberedFormula{ \frac{\mathnormal{a}_{\mathnormal{H}}\kappa_{\mathnormal{j}}}{(\lambda_{*}\mathnormal{d}_{\mathnormal{v}})^{2}}\int \mathnormal{f}\,dM
 \leq \Theta_{\infty} \mathnormal{L}^{10^{9} \mathnormal{n}^{4}}\mathnormal{R}_{0}^{24\mathnormal{k}} \mathnormal{t}_{1}^{9900000\mathnormal{n}^{3}-\mathnormal{s}}\epsilon_{1} .}\tag{D.24}
\]
This{ }establishes{ }absolute{ }convergence{ }for{ }\begin{math}\mathnormal{t}_{1} = 1\end{math}.{ }To{ }estimate{ }either
frequency{ }we{ }now{ }put{ }\begin{math}\mathnormal{t}_{1} = \max(1,\mathnormal{R}_{0}^{24}|\xi|)\end{math}{ }and{ }retain{ }the{ }factor
\begin{math}(\pi/|\xi|)^{\mathnormal{k}-1}\end{math}{ }in{ }(D.20).{ }Let{ }\begin{math}\ell_{\mathnormal{h}}(\mathnormal{u}) = \mathnormal{u}^{\mathnormal{h}}\min(1,\mathnormal{u})^{6}\end{math},
\begin{math}\mathnormal{H}(\mathnormal{p}) = \prod_{\mathnormal{l}}\ell_{\mathnormal{n}^{6}}(|\mathnormal{D}_{\mathnormal{l}}(\mathnormal{p})|^{-1})\end{math}{ }over{ }positive{ }prefix{ }lengths.{ }Choose{ }\begin{math}\mathnormal{L}\end{math}{ }the{ }maximum{ }of{ }\begin{math}\mathnormal{R}_{0}\end{math}{ }and{ }the{ }inverse{ }prefix{ }moduli{ }of{ }the{ }two{ }heads.{ }The{ }direct{ }prefixes{ }on{ }active{ }support{ }are{ }\begin{math}\leq \mathnormal{R}_{*} = \mathnormal{R}_{0}^{9\mathnormal{n}}\end{math}.{ }For{ }\begin{math}0 < \mathnormal{a} \leq \mathnormal{R}_{*}\end{math},
\begin{math}\mathnormal{R}_{*}^{\mathnormal{n}^{6}+6}\ell_{\mathnormal{n}^{6}}(1/\mathnormal{a}) \geq \max(1,\mathnormal{a}^{-\mathnormal{n}^{6}})\end{math}.
Since{ }\begin{math}\mathnormal{s}-9900000\mathnormal{n}^{3} \geq \mathnormal{k}-\mathnormal{n}^{7}+6\end{math},{ }the{ }normalized{ }estimate{ }at{ }\begin{math}\epsilon_{1} = 1\end{math}{ }becomes
\begin{displaymath}
 \Theta_{\infty} \mathnormal{b}^{2000\mathnormal{n}^{9}}\mathnormal{H}(\mathnormal{p})\mathnormal{H}(\mathnormal{q})\ell_{\mathnormal{k}-\mathnormal{n}^{7}}(|\xi|^{-1}).
\end{displaymath}
Indeed{ }the{ }remaining{ }powers{ }are{ }at{ }most{ }\begin{math}\mathnormal{R}_{*}^{(\mathnormal{n}^{6}+6)(2\mathnormal{j}+1)}\mathnormal{R}_{0}^{24\mathnormal{n}^{7}}\end{math}.

Write{ }\begin{math}\mathnormal{Q}_{\mathnormal{A},\mathnormal{B}}(\mathnormal{x}) = \int_{\mathnormal{U}\backslash \mathnormal{G}}\langle \mathnormal{A}(\mathnormal{y}),\mathnormal{B}(yx)\rangle \mathnormal{d}\dot{\mathnormal{y}}\end{math}.{ }The{ }bottom{ }equals{ }\begin{math}\mathnormal{a}_{\mathnormal{H}}\lambda_{*}\mathnormal{d}_{\mathnormal{v}}^{-2}\int|\mathnormal{Q}_{\mathnormal{F}^{\flat},\mathnormal{F}^{\flat}}|^{2}dx\end{math}.{ }For{ }the{ }full{ }vector{ }\begin{math}\mathnormal{W}_{\mathrm{full}}\end{math},{ }the{ }Schur{ }estimate{ }against{ }a{ }compactly{ }supported{ }\begin{math}\mathnormal{L}^{2}\end{math}{ }test{ }gives{ }\begin{math}\|\mathnormal{Q}_{\mathnormal{F}^{\flat},\mathnormal{W}_{\mathrm{full}}}\|_{2} \leq \mathnormal{d}_{\mathnormal{v}}/\sqrt{\deg_{\mathnormal{v}}}\end{math}.{ }Expanding{ }the{ }square{ }with{ }the{ }error{ }vector{ }\begin{math}\mathnormal{F}^{\flat}-\mathnormal{W}_{\mathrm{full}}\end{math},{ }drop{ }the{ }negative{ }error{ }square{ }and{ }bound{ }the{ }mixed{ }term{ }by{ }(D.24){ }with{ }\begin{math}\mathnormal{L} = \mathnormal{R}_{0},\mathnormal{t}_{1} = 1,\epsilon_{1} = \mathnormal{b}^{-5\mathnormal{r}^{2}}\end{math}.{ }The{ }error{ }is{ }at{ }most{ }\begin{math}2\Theta_{\infty} \mathnormal{R}_{0}^{10^{9} \mathnormal{n}^{4}+24\mathnormal{k}}\mathnormal{b}^{-5\mathnormal{r}^{2}}\end{math}.{ }The{ }sphere{ }products{ }give{ }\begin{math}\Theta_{\infty} \leq \prod_{\mathnormal{l} = \mathnormal{k}}^{\mathnormal{r}-1}\mathnormal{l}!\end{math}{ }and{ }(D.15){ }gives{ }\begin{math}\deg_{\mathnormal{v}}\Theta_{\infty} \leq \mathnormal{b}^{4\mathnormal{r}^{2}}\end{math}.{ }Since{ }\begin{math}(6\mathnormal{n}+2)(10^{9}\mathnormal{n}^{4}+24\mathnormal{k})+11 \leq \mathnormal{r}^{2}\end{math}{ }eventually,{ }the{ }bottom{ }is{ }at{ }most{ }\begin{math}(1+\mathnormal{b}^{-10})/\deg_{\mathnormal{v}}\end{math}.

\arithmeticsubsection{Common-entry integration and the labelled finite fibres}

Use{ }\begin{math}\mathnormal{J}_{\mathnormal{i}}\end{math}{ }for{ }the{ }corresponding{ }normalized{ }form{ }at{ }weight{ }one.{ }Write{ }\begin{math}\mathnormal{Z}_{\mathnormal{i}}(\mathnormal{v}) = \mathnormal{h}(\mathnormal{f}_{\mathnormal{i}+1},vf_{\mathnormal{i}+1})\end{math}.{ }At{ }\begin{math}\mathnormal{i} < \rho\end{math}{ }the{ }\begin{math}\tau\end{math}{ }integrand{ }is{ }invariant{ }on{ }the{ }left{ }by{ }the{ }stabilizer{ }of{ }\begin{math}\mathnormal{f}_{\mathnormal{i}+1}\end{math}.{ }Replace{ }\begin{math}\tau\end{math}{ }by{ }\begin{math}\tau_{0}\sigma\end{math}{ }in{ }the{ }orbit{ }integral,{ }then{ }put{ }\begin{math}\tau_{0} = \mathnormal{w}_{\mathnormal{i}}(\mathnormal{c})^{-1}\mathnormal{u}\end{math}{ }and{ }\begin{math}\mathnormal{y}' = \mathnormal{u}\sigma \mathnormal{y}\end{math}.{ }The{ }entry{ }is{ }\begin{math}\mathnormal{c}\end{math},{ }the{ }new{ }measure{ }on{ }\begin{math}\mathnormal{y}'\end{math}{ }is{ }\begin{math}\mathnormal{M}_{\mathnormal{i}+1}\end{math}{ }and{ }the{ }head{ }density{ }gains{ }\begin{math}\operatorname{md}(\mathnormal{c})^{\mathnormal{d}_{\mathnormal{i}}}\end{math}.{ }Hence
\[
 \NumberedFormula{ \int \psi_{\mathnormal{A}}(\xi \mathnormal{c})\mathnormal{J}_{\mathnormal{i}+1}(\mathnormal{p} \oplus \mathnormal{c},\mathnormal{q} \oplus \mathnormal{c})dc
 =\operatorname{norm}\big(\mathcal{I}_{\mathnormal{i}}(\mathnormal{p},\mathnormal{q};\psi_{\mathnormal{A}}(\xi \mathnormal{Z}_{\mathnormal{i}}))\big)}\tag{D.25}
\]
where{ }\begin{math}\operatorname{norm}\end{math}{ }means{ }multiplication{ }by{ }the{ }indicated{ }local{ }normalization.{ }Absolute{ }convergence{ }above{ }permits{ }this{ }change{ }first{ }for{ }positive{ }majorants{ }and{ }then{ }with{ }phases.

At{ }the{ }last{ }stage{ }set{ }\begin{math}\kappa_{\mathnormal{p}} = \prod_{\mathnormal{a} < \rho}\operatorname{md}(\mathnormal{p}_{\mathnormal{a}})^{\mathnormal{d}_{\mathnormal{a}}/2}\end{math},
\begin{math}\mathnormal{C}_{\mathnormal{p}}(\mathnormal{l}) = \kappa_{\mathnormal{p}}\int \mathnormal{W}(\mathnormal{y})\mathnormal{W}(lw_{\mathnormal{p}}^{-1}\mathnormal{y})^{*}dM(\mathnormal{y})\end{math}{ }and{ }\begin{math}\mathnormal{t}(\mathnormal{l}) = \mathnormal{h}(\mathnormal{z},\mathnormal{l}^{-1}\mathnormal{z})\end{math}.{ }With{ }\begin{math}\nu_{\mathnormal{T}} = dh*\theta_{\rho}\end{math}{ }on{ }the{ }terminal{ }group,{ }expansion{ }gives
\[
 \NumberedFormula{ \int\omega(\mathnormal{t}(\mathnormal{l}))\langle \mathnormal{C}_{\mathnormal{p}}(\mathnormal{l}),\mathnormal{C}_{\mathnormal{q}}(\mathnormal{l})\rangle_{\mathrm{HS}}\mathnormal{d}\nu_{\mathnormal{T}}(\mathnormal{l})
  = \mathcal{I}_{\rho}(\mathnormal{p},\mathnormal{q};\omega\circ \mathnormal{Z}_{\rho}).}\tag{D.26}
\]
Indeed{ }put{ }\begin{math}\mathnormal{y}_{2} = \mathnormal{y}_{1}\mathnormal{x}\end{math},{ }\begin{math}\mathnormal{y}_{1} = \mathnormal{h}_{1}\sigma \mathnormal{y}\end{math},{ }\begin{math}\mathnormal{l} = \mathnormal{h}_{2}\tau(\mathnormal{h}_{1}\sigma)^{-1}\end{math},{ }so{ }\begin{math}\mathnormal{t}(\mathnormal{l}) = \mathnormal{Z}_{\rho}(\sigma\tau^{-1})\end{math}.{ }The{ }two{ }\begin{math}\mathnormal{H}\end{math}{ }integrations{ }give{ }the{ }upper{ }averages.{ }The{ }cut{ }correlations{ }have{ }locally{ }uniform{ }compact{ }support{ }in{ }\begin{math}\mathnormal{l},\mathnormal{y}_{1},\mathnormal{y}_{2}\end{math}.{ }To{ }see{ }this{ }for{ }each{ }contributing{ }\begin{math}\mathnormal{y}\end{math}{ }choose{ }\begin{math}\mathnormal{u},\mathnormal{v}\end{math}{ }bringing{ }\begin{math}\mathnormal{y},lw_{\mathnormal{p}}^{-1}\mathnormal{y}\end{math}{ }into{ }the{ }box.{ }The{ }quotient{ }of{ }these{ }box{ }points{ }is{ }\begin{math}\mathnormal{u} \mathnormal{w}_{\mathnormal{p}} \mathnormal{l}^{-1} \mathnormal{v}^{-1}\end{math}.{ }Its{ }leading{ }opposite{ }minors{ }are{ }fixed{ }nonzero{ }prefixes.{ }The{ }two{ }successive{ }eliminations{ }by{ }these{ }minors{ }recover{ }\begin{math}\mathnormal{u},\mathnormal{v},\mathnormal{l}\end{math}{ }continuously{ }from{ }the{ }quotient{ }and{ }the{ }head,{ }as{ }in{ }the{ }elimination{ }below.{ }Thus{ }they{ }remain{ }bounded{ }in{ }compact{ }sets{ }for{ }heads{ }in{ }a{ }sufficiently{ }small{ }compact{ }neighborhood.

At{ }infinity{ }the{ }sphere{ }action{ }and{ }covariance{ }of{ }the{ }Bessel{ }vector{ }make{ }the{ }tensor{ }Gram{ }constant{ }on{ }the{ }double{ }orbit{ }with{ }fixed{ }\begin{math}\mathnormal{c} = \mathnormal{t}(\mathnormal{l})\end{math}.{ }At{ }the{ }representative{ }\begin{math}\sigma_{\mathnormal{c}}^{-1}\end{math}{ }the{ }tensor{ }is{ }\begin{math}\lambda_{*}\kappa_{\mathnormal{p}} \mathnormal{J}_{\mathnormal{F}}(\mathnormal{w}_{\mathnormal{p}}\sigma_{\mathnormal{c}})\end{math},{ }where{ }\begin{math}\mathnormal{J}_{\mathnormal{F}}\end{math}{ }denotes{ }the{ }correlation{ }against{ }\begin{math}dy\end{math}.{ }The{ }Gram{ }vectors{ }for{ }the{ }normalized{ }\begin{math}\mathnormal{J}_{\mathnormal{n}}\end{math}{ }are{ }therefore
\begin{displaymath}
 \frac{\sqrt{\mathnormal{c}_{\mathnormal{G}}}}{\mathnormal{d}_{\mathnormal{v}}}(|\mathnormal{c}|^{2}-1)_{+}^{(\mathnormal{k}-1)/2}
      \prod_{\mathnormal{a} < \rho}|\mathnormal{p}_{\mathnormal{a}}|^{\mathnormal{d}_{\mathnormal{a}}} \mathnormal{J}_{\mathnormal{F}}(\mathnormal{w}_{\mathnormal{p}}\sigma_{\mathnormal{c}}).
\end{displaymath}
This{ }extends{ }continuously{ }by{ }zero{ }at{ }the{ }boundary{ }by{ }boundedness{ }of{ }the{ }cut{ }correlations.{ }On{ }the{ }interior,{ }translation{ }continuity{ }on{ }compact{ }sets{ }in{ }\begin{math}\mathnormal{L}^{2}\end{math}{ }gives{ }continuity{ }of{ }their{ }integrals.{ }In{ }the{ }finite{ }product{ }take{ }an{ }additive{ }compact{ }open{ }subgroup{ }\begin{math}\mathnormal{L}\end{math}{ }and{ }integrate{ }the{ }tensor{ }Gram{ }over{ }\begin{math}\mathnormal{t}(\mathnormal{l})-\mathnormal{p}_{\rho} \in \mathnormal{L}\end{math}{ }to{ }get{ }\begin{math}\mathcal{K}_{\mathnormal{L}}(\mathnormal{p},\mathnormal{q})\end{math}.{ }Define{ }\begin{math}\mathnormal{J}_{\mathnormal{n}} = \mathcal{K}_{\mathnormal{L}}/(|\mathnormal{L}|\mathnormal{m}_{\mathnormal{Z}})\end{math}.{ }At{ }a{ }common{ }last{ }coordinate{ }this{ }is{ }a{ }Gram{ }matrix.{ }Integration{ }of{ }that{ }coordinate{ }against{ }the{ }character{ }gives{ }the{ }same{ }common-entry{ }identity{ }multiplied{ }by{ }\begin{math}\mathbf1_{\mathnormal{L}^{\perp}}(\xi)\end{math},{ }by{ }translation{ }in{ }\begin{math}\mathnormal{L}\end{math}{ }and{ }character{ }orthogonality.{ }This{ }is{ }the{ }continuity{ }identities.

For{ }a{ }positive{ }semidefinite{ }matrix{ }\begin{math}\mathcal{R}\end{math}{ }indexed{ }by{ }the{ }preceding{ }heads,{ }put{ }\begin{math}\mathnormal{v}_{\mathnormal{d}}(\mathnormal{l})_{\mathnormal{p}} = \mathnormal{C}_{\mathnormal{p}}(\mathnormal{l})_{ab}\end{math}{ }for{ }\begin{math}\mathnormal{d} = (\mathnormal{a},\mathnormal{b}) \in \mathcal{Q}^{2}\end{math}.{ }At{ }\begin{math}\mathnormal{e} = \mathnormal{l}^{-1}\mathnormal{z}\end{math}{ }write
\begin{displaymath}
 \mathnormal{E}_{\mathcal{R}}(\mathnormal{e}) = \int_{\mathnormal{H}}\sum_{\mathnormal{d}} \mathnormal{v}_{\mathnormal{d}}(hl)^{*}\mathcal{R} \mathnormal{v}_{\mathnormal{d}}(hl)\,dh .
\end{displaymath}
Right{ }invariance{ }removes{ }the{ }choice{ }of{ }\begin{math}\mathnormal{l}\end{math}.{ }The{ }correlations{ }are{ }uniformly{ }locally{ }constant{ }for{ }nearby{ }heads{ }and{ }small{ }right{ }translates,{ }by{ }their{ }compact{ }support{ }and{ }right{ }\begin{math}\mathnormal{K}_{0}\end{math}{ }invariance.{ }They{ }are{ }also{ }bi-invariant{ }in{ }\begin{math}\mathnormal{l}\end{math}{ }under{ }\begin{math}\mathnormal{H} \cap \mathnormal{K}_{0}\end{math}{ }by{ }the{ }character{ }law{ }and{ }change{ }of{ }\begin{math}\mathnormal{y}\end{math}.{ }For{ }a{ }finite{ }list{ }over{ }\begin{math}\mathnormal{e}_{0}\end{math}{ }with{ }distinct{ }\begin{math}(\mathnormal{K}_{0} \mathnormal{l}_{\mathnormal{i}},\mathnormal{d}_{\mathnormal{i}})\end{math},{ }there{ }is{ }a{ }lower{ }bound{ }on{ }an{ }\begin{math}\mathnormal{H} \cap \mathnormal{K}_{0}\end{math}-saturated{ }neighborhood{ }of{ }\begin{math}\mathnormal{e}_{0}\end{math},
\begin{displaymath}
 \mathnormal{E}_{\mathcal{R}}(\mathnormal{e}) \geq\operatorname{vol}_{\mathnormal{H}}(\mathnormal{H} \cap \mathnormal{K}_{0})
                \sum_{\mathnormal{i}} \mathnormal{v}_{\mathnormal{d}_{\mathnormal{i}}}(\mathnormal{l}_{\mathnormal{i}})^{*}\mathcal{R} \mathnormal{v}_{\mathnormal{d}_{\mathnormal{i}}}(\mathnormal{l}_{\mathnormal{i}}).
\end{displaymath}
Indeed{ }for{ }\begin{math}\mathnormal{e}\end{math}{ }near{ }\begin{math}\mathnormal{e}_{0}\end{math}{ }set{ }\begin{math}\mathnormal{a} = \mathnormal{e}_{0}+\mathnormal{e}\end{math},{ }\begin{math}\mathnormal{D} = \mathnormal{h}(\mathnormal{a},\mathnormal{e}_{0})\end{math},{ }\begin{math}\mathnormal{r}_{\mathnormal{e}} \mathnormal{x} = \mathnormal{x}-\mathnormal{a} \mathnormal{h}(\mathnormal{a},\mathnormal{x})/\mathnormal{D}\end{math}.{ }Since{ }\begin{math}\mathnormal{D}+\bar{\mathnormal{D}} = \mathnormal{h}(\mathnormal{a},\mathnormal{a})\end{math},{ }\begin{math}\mathnormal{r}_{\mathnormal{e}}\end{math}{ }is{ }an{ }isometry{ }and{ }\begin{math}\mathnormal{r}_{\mathnormal{e}} \mathnormal{e}_{0} = -\mathnormal{e}\end{math}.{ }Thus{ }\begin{math}\mathnormal{r}_{\mathnormal{e}} \mathnormal{r}_{\mathnormal{e}_{0}}^{-1}\end{math}{ }gives{ }a{ }section{ }near{ }the{ }identity.{ }Right{ }translate{ }all{ }representatives{ }by{ }its{ }inverse{ }and{ }then{ }by{ }the{ }compact{ }stabilizer{ }as{ }required.{ }For{ }each{ }fixed{ }coordinate{ }the{ }corresponding{ }left{ }cosets{ }in{ }\begin{math}\mathnormal{H}\end{math}{ }are{ }disjoint.{ }Retaining{ }just{ }these{ }nonnegative{ }terms{ }proves{ }the{ }bound.

\arithmeticsubsection{From the rational orbit to a marked norm count}

Work{ }with{ }a{ }proper{ }fixing{ }set{ }\begin{math}\mathnormal{A}\end{math}{ }and{ }a{ }finite{ }list{ }of{ }blocks{ }in{ }\begin{math}\Omega_{\mathnormal{A}}\end{math}{ }with{ }nonzero{ }discriminant.{ }Their{ }leading{ }frame{ }minors{ }are{ }nonzero{ }over{ }\begin{math}\mathnormal{E}\end{math}{ }by{ }the{ }residue{ }condition.{ }On{ }removing{ }the{ }first{ }plane,{ }if{ }the{ }first{ }image{ }column{ }is{ }\begin{math}(\mathnormal{b},\mathnormal{v},\mathnormal{c})\end{math}{ }with{ }\begin{math}\mathnormal{c}\neq0\end{math},{ }then{ }\begin{math}\mathnormal{v}/\mathnormal{c}\end{math}{ }and{ }\begin{math}\mathnormal{b}/\mathnormal{c}+\tau \mathnormal{h}(\mathnormal{v}/\mathnormal{c},\mathnormal{v}/\mathnormal{c})\end{math}{ }are{ }precisely{ }the{ }two{ }parameters{ }of{ }the{ }left{ }translation{ }carrying{ }\begin{math}ce_{0}^{*}\end{math}{ }to{ }that{ }column.{ }The{ }second{ }is{ }skew{ }by{ }isotropy.{ }After{ }this{ }elimination{ }and{ }the{ }Weyl{ }interchange{ }the{ }element{ }fixes{ }\begin{math}\mathnormal{e}_{0}\end{math},{ }hence{ }belongs{ }to{ }\begin{math}\mathnormal{H}_{1}\mathnormal{N}_{0}\end{math}.{ }Its{ }opposite{ }column{ }gives{ }the{ }unique{ }right{ }translation.{ }The{ }next{ }leading{ }minors{ }are{ }the{ }old{ }ones{ }divided{ }by{ }\begin{math}\mathnormal{c}\end{math}{ }by{ }elimination{ }of{ }the{ }first{ }column.{ }Iteration{ }gives{ }unique{ }unipotents{ }and{ }pivots{ }for{ }each{ }term{ }\begin{math}\mathnormal{u}\gamma_{\mathnormal{p}} \mathnormal{u}'^{-1}\end{math}{ }with{ }\begin{math}\gamma_{\mathnormal{p}} = \mathnormal{w}_{\mathnormal{p}}\sigma\end{math},{ }\begin{math}\sigma \in \mathnormal{H}_{\rho}(\mathnormal{F})\end{math}.{ }On{ }the{ }common{ }middle{ }quotient{ }the{ }link{ }is{ }the{ }graph{ }of{ }\begin{math}\sigma^{-1}\end{math},{ }so{ }\begin{math}\sigma\end{math}{ }is{ }fixed{ }within{ }a{ }block.{ }Writing{ }\begin{math}\mathnormal{t} = \mathnormal{h}(\mathnormal{z},\sigma \mathnormal{z})\end{math},
\begin{displaymath}
 \sigma \mathnormal{z} = \mathnormal{y}-(\mathnormal{t}/\mathnormal{N})\mathnormal{z},\qquad Ny^{*}\mathnormal{y} = \mathnormal{t}\bar{\mathnormal{t}}-\mathnormal{N}^{2},\qquad
 \operatorname{disc}(\gamma_{\mathnormal{p}}) = |\textstyle\prod \mathnormal{p}_{\mathnormal{a}}|^{2}(\mathnormal{t}\bar{\mathnormal{t}}-\mathnormal{N}^{2}).
\end{displaymath}
Thus{ }\begin{math}|\mathnormal{t}_{\mathnormal{v}}| > \mathnormal{N}\end{math}{ }at{ }each{ }real{ }place.{ }Enlarge{ }\begin{math}\mathnormal{T}\end{math}{ }to{ }include{ }the{ }level,{ }the{ }marked{ }places,{ }the{ }denominators{ }of{ }the{ }lattice{ }data{ }and{ }selected{ }representatives,{ }and{ }all{ }nonunit{ }places{ }of{ }the{ }finite{ }list{ }of{ }pivots{ }and{ }terminal{ }values.

Write{ }\begin{math}\mathnormal{D}_{\gamma} = \mathnormal{h}_{\mathnormal{c}}^{-1}\gamma_{\mathnormal{f}} \mathnormal{h}_{\mathnormal{c}'}\end{math},{ }\begin{math}\mathnormal{l} = (\mathnormal{D}_{\sigma}|_{\mathnormal{T}})^{-1}\end{math}{ }for{ }a{ }class{ }pair{ }and{ }lift{ }\begin{math}\mathnormal{s}\end{math}{ }to{ }\begin{math}\tilde{\mathnormal{s}} \in \mathnormal{K}_{\mathnormal{r}}\end{math}.{ }Then{ }\begin{math}\mathnormal{D}_{\gamma_{\mathnormal{p}}}|_{\mathnormal{T}} = \mathnormal{w}_{\mathnormal{p}} \mathnormal{l}^{-1}\end{math}.{ }For{ }each{ }\begin{math}\mathnormal{b} \in \mathcal{Q}\end{math}{ }take{ }\begin{math}\mathnormal{a} = \mathnormal{K}_{0}\tilde{\mathnormal{s}}_{\mathnormal{T}} \mathnormal{b}\end{math}.{ }Right{ }translation{ }in{ }\begin{math}\mathnormal{C}_{\mathnormal{p}}(\mathnormal{l})_{ab}\end{math}{ }gives{ }the{ }integrand{ }\begin{math}\chi_{\mathnormal{g}}(\mathnormal{x}_{\mathnormal{T}})\overline{\chi_{\mathnormal{g}}((\mathnormal{D}_{\gamma_{\mathnormal{p}}}^{-1}\mathnormal{x}\tilde{\mathnormal{s}})_{\mathnormal{T}})}\end{math},{ }where{ }\begin{math}\mathnormal{x} = 1\end{math}{ }off{ }\begin{math}\mathnormal{T}\end{math}.{ }Its{ }support{ }is{ }equivalent{ }to{ }solvability{ }of
\begin{displaymath}
 (\mathnormal{h}_{\mathnormal{c}}^{-1}\mathnormal{u}_{\mathnormal{f}}\mathnormal{h}_{\mathnormal{c}})\mathnormal{x} \in \mathnormal{K}(\mathnormal{g}),\qquad
 (\mathnormal{h}_{\mathnormal{c}'}^{-1}\mathnormal{u}_{\mathnormal{f}}'\mathnormal{h}_{\mathnormal{c}'})\mathnormal{D}_{\gamma_{\mathnormal{p}}}^{-1}\mathnormal{x}\tilde{\mathnormal{s}} \in \mathnormal{K}(\mathnormal{g})
\end{displaymath}
by{ }rational{ }unipotents.{ }Indeed{ }the{ }local{ }conditions{ }are{ }open{ }and{ }the{ }free{ }affine{ }coordinates{ }give{ }density{ }of{ }rational{ }unipotents{ }in{ }the{ }finite{ }adeles.{ }Solutions{ }form{ }left{ }cosets{ }of{ }the{ }respective{ }class{ }unipotent{ }lattices.{ }The{ }product{ }formula{ }changes{ }the{ }finite{ }phases{ }to{ }\begin{math}\chi_{\infty}(\mathnormal{u})\overline{\chi_{\infty}(\mathnormal{u}')}\end{math}.{ }In{ }the{ }real{ }correlation{ }\begin{math}\mathnormal{B}_{\infty}(\gamma_{\mathnormal{p}})\end{math}{ }insert{ }the{ }two{ }cutoff{ }partitions{ }on{ }these{ }solution{ }cosets{ }and{ }change{ }the{ }variable{ }\begin{math}\mathnormal{Y}\end{math}{ }to{ }\begin{math}uY\end{math}.{ }The{ }resulting{ }summand{ }is{ }the{ }rational{ }cut{ }amplitude{ }at{ }\begin{math}\delta = \mathnormal{u}\gamma_{\mathnormal{p}}\mathnormal{u}'^{-1}\end{math}.{ }The{ }two{ }conditions{ }now{ }say{ }\begin{math}\mathnormal{D}_{\delta}\end{math}{ }is{ }integral{ }with{ }residue{ }\begin{math}\mathnormal{s}\end{math},{ }the{ }first{ }unipotent{ }is{ }integral{ }in{ }its{ }class{ }off{ }\begin{math}\mathnormal{T}\end{math},{ }and{ }\begin{math}\mathnormal{x}_{\mathnormal{T}}\end{math}{ }lies{ }in{ }one{ }prescribed{ }\begin{math}\mathnormal{K}_{0}\end{math}{ }coset.{ }Conversely{ }the{ }first{ }condition{ }specifies{ }\begin{math}\mathnormal{k}_{1} \in \mathnormal{K}(\mathnormal{g})\end{math}{ }and{ }the{ }second{ }takes{ }\begin{math}\mathnormal{k}_{2} = \mathnormal{D}_{\delta}^{-1}\mathnormal{k}_{1}\tilde{\mathnormal{s}} \in \mathnormal{K}(\mathnormal{g})\end{math}.{ }Integration{ }therefore{ }gives
\begin{displaymath}
 \mathnormal{C}_{\mathnormal{p}}(\mathnormal{l})_{ab}\mathnormal{B}_{\infty}(\gamma_{\mathnormal{p}}) = \kappa_{\mathnormal{p}}\mu_{0}\mathcal{A}_{\mathnormal{p},\mathnormal{T}}(\mathnormal{c},\mathnormal{s},\mathnormal{c}',\sigma).
\end{displaymath}
Here{ }\begin{math}\mathcal{A}_{\mathnormal{p},\mathnormal{T}}\end{math}{ }denotes{ }this{ }restricted{ }sum.{ }The{ }absolute{ }amplitude{ }majorant{ }in{ }the{ }unfolding{ }and{ }uniqueness{ }of{ }elimination{ }justify{ }each{ }interchange.

For{ }given{ }\begin{math}(\mathnormal{c},\mathnormal{y},\mathnormal{t})\end{math}{ }the{ }point{ }\begin{math}\mathnormal{e} = \mathnormal{l}^{-1}\mathnormal{z}\end{math}{ }is{ }common.{ }If{ }two{ }labels{ }have{ }the{ }same{ }left{ }coset{ }of{ }\begin{math}\mathnormal{l}\end{math},{ }then{ }\begin{math}\mathnormal{h}_{\mathnormal{c}_{\mathnormal{i}}'}^{-1}\sigma_{\mathnormal{i}}^{-1}\sigma_{\mathnormal{j}} \mathnormal{h}_{\mathnormal{c}_{\mathnormal{j}}'}\end{math}{ }belongs{ }to{ }\begin{math}\mathnormal{K}_{0}\end{math}{ }at{ }\begin{math}\mathnormal{T}\end{math}{ }and{ }is{ }integral{ }off{ }\begin{math}\mathnormal{T}\end{math}.{ }The{ }rational{ }middle{ }element{ }fixes{ }\begin{math}\mathnormal{z}\end{math}{ }as{ }well{ }as{ }the{ }hyperbolic{ }pairs.{ }Class{ }freeness{ }forces{ }equal{ }target{ }classes{ }and{ }equal{ }\begin{math}\sigma\end{math}.{ }Equal{ }coordinates{ }\begin{math}(\mathnormal{a},\mathnormal{b})\end{math}{ }then{ }force{ }the{ }same{ }residue{ }\begin{math}ab^{-1}\end{math}.{ }Thus{ }each{ }block{ }supplies{ }\begin{math}|\mathcal{Q}|\end{math}{ }distinct{ }labelled{ }coordinates{ }for{ }the{ }preceding{ }lower{ }bound.

Put{ }\begin{math}\mathnormal{l}_{va} = |\kappa_{\mathnormal{v}}|^{2(\rho-\mathnormal{a})}/\mathnormal{N}\end{math},{ }where{ }\begin{math}|\kappa_{\mathnormal{v}}| = \mathnormal{g}|\Phi_{\mathnormal{v}}(\pi_{\mathnormal{E}})|/(2\pi)\end{math},{ }and{ }set
\begin{displaymath}
 \mathnormal{G}_{\mathnormal{t}} = \prod_{\mathnormal{v}}(|\mathnormal{t}_{\mathnormal{v}}|^{2}-\mathnormal{N}^{2})^{\mathnormal{k}-1},\quad
 \mathnormal{L}_{*}' = \frac{\mathnormal{c}_{\mathnormal{G}}^{\mathnormal{f}/2}}{\mathnormal{d}_{\mathnormal{B}}}\prod_{\mathnormal{v},\mathnormal{a} \leq \rho}\mathnormal{l}_{va}^{\mathnormal{d}_{\mathnormal{a}}},\quad
 \eta_{\mathnormal{p}} = \mathnormal{L}_{*}'\sqrt{\mathnormal{G}_{\mathnormal{t}}}\prod_{\mathnormal{v},\mathnormal{a} < \rho}|\Phi_{\mathnormal{v}}(\mathnormal{p}_{\mathnormal{a}})|^{\mathnormal{d}_{\mathnormal{a}}}.
\end{displaymath}
The{ }real{ }Gram{ }vectors{ }are{ }\begin{math}\eta_{\mathnormal{p}} \mathnormal{B}_{\infty}(\gamma_{\mathnormal{p}})\end{math}{ }by{ }the{ }scaled{ }terminal{ }coordinate{ }\begin{math}\mathnormal{t}_{\mathnormal{v}}/\mathnormal{N}\end{math}.{ }The{ }product{ }formula{ }on{ }\begin{math}\mathnormal{T}\end{math}-units{ }gives{ }\begin{math}\kappa_{\mathnormal{p}}\eta_{\mathnormal{p}} = \mathnormal{L}_{*}'\sqrt{\mathnormal{G}_{\mathnormal{t}}}\end{math}.{ }Taking{ }this{ }Gram{ }as{ }\begin{math}\mathcal{R}\end{math},{ }each{ }retained{ }quadratic{ }form{ }is{ }exactly
\begin{math}\mu_{0}^{2} (\mathnormal{L}_{*}')^{2} \mathnormal{G}_{\mathnormal{t}}\|\sum_{\mathnormal{p}}\mathcal{A}_{\mathnormal{p},\mathnormal{T}}\|_{\mathrm{HS}}^{2}\end{math}.

\paragraph{One-vector formula with all measure factors.}
Apply{ }Weil [\bref{97}, { }\S\S 44, { }52-53, { }Theorem{ }5{ }and{ }(41)] to{ }the{ }positive{ }definite{ }middle{ }space{ }of{ }dimension{ }\begin{math}\mathnormal{k}\end{math},{ }with{ }one{ }input{ }vector.{ }For{ }type{ }\begin{math}(\mathrm{I}_{2})\end{math}{ }the{ }range{ }is{ }\begin{math}\mathnormal{k} > 2\end{math}{ }since{ }\begin{math}\epsilon = 1/2\end{math}.{ }At{ }a{ }split{ }place{ }a{ }full-rank{ }point{ }is{ }a{ }nonzero{ }vector{ }and{ }nonzero{ }covector.{ }At{ }zero{ }contraction{ }complete{ }the{ }vector{ }to{ }a{ }basis{ }of{ }the{ }kernel{ }and{ }adjoin{ }a{ }vector{ }of{ }value{ }one.{ }At{ }nonzero{ }contraction{ }take{ }the{ }vector{ }and{ }a{ }basis{ }of{ }the{ }kernel.{ }This{ }gives{ }transitivity{ }in{ }both{ }cases{ }and{ }existence{ }on{ }the{ }null{ }fibre.{ }The{ }definite{ }quotient{ }is{ }compact{ }and{ }the{ }integrated{ }absolute{ }Schwartz{ }sum{ }is{ }bounded{ }via{ }finitely{ }many{ }lattice{ }theta{ }sums.{ }With{ }probability{ }quotient{ }Haar{ }and{ }covolume-one{ }additive{ }measures{ }the{ }formula{ }at{ }nonzero{ }\begin{math}\alpha\end{math}{ }reads
\begin{displaymath}
 \int_{\mathnormal{H}(\mathnormal{F})\backslash \mathnormal{H}(\mathbb{A}_{\mathnormal{F}})}
       \sum_{\mathnormal{y}^{*}\mathnormal{y} = \alpha} \mathnormal{f}_{0}(\mathnormal{h}^{-1}\mathnormal{y})\,dh
       = \int_{\mathnormal{q}_{\mathnormal{X}} = \alpha}\mathnormal{f}_{0}\,\mathnormal{d}\mu_{\alpha} .
\end{displaymath}
Use{ }\begin{math}\alpha = (\mathnormal{t}\bar{\mathnormal{t}}-\mathnormal{N}^{2})/\mathnormal{N}\end{math},{ }a{ }real{ }test{ }equal{ }to{ }one{ }on{ }its{ }compact{ }spheres,{ }the{ }integral{ }boxes{ }off{ }\begin{math}\mathnormal{T}\end{math},{ }and{ }a{ }locally{ }constant{ }compact{ }minorant{ }of{ }\begin{math}\mathnormal{E}_{\mathcal{R}}\end{math}{ }at{ }\begin{math}\mathnormal{T}\end{math}{ }in{ }the{ }marked{ }coordinates.{ }Take{ }the{ }maximum{ }of{ }the{ }finitely{ }many{ }local{ }lower{ }bounds{ }on{ }sufficiently{ }small{ }saturated{ }compact{ }open{ }neighborhoods.{ }Class{ }freeness{ }gives{ }mass{ }\begin{math}1/\mathnormal{h}\end{math}{ }per{ }class,{ }\begin{math}\mathnormal{h} = |\mathrm{Cl}|\end{math}.{ }The{ }finite{ }additive{ }ratio{ }is{ }\begin{math}\mathnormal{V}^{\mathnormal{k}}|\mathnormal{D}_{\mathnormal{F}}|^{1/2} = \mathnormal{V}^{\mathnormal{k}}|\mathnormal{D}_{\mathnormal{E}}|^{1/4}\end{math}{ }and{ }the{ }real{ }fibre{ }mass{ }is{ }\begin{math}\pi^{\mathnormal{k}}\alpha_{\mathnormal{v}}^{\mathnormal{k}-1}/(\mathnormal{k}-1)!\end{math}{ }at{ }\begin{math}\mathnormal{v}\end{math}.

For{ }completeness{ }the{ }integral{ }norm{ }density{ }off{ }\begin{math}\mathnormal{T}\end{math}{ }is{ }at{ }most{ }\begin{math}(1-\mathnormal{Q}^{1-\mathnormal{k}})^{-1}\end{math}{ }at{ }residue{ }size{ }\begin{math}\mathnormal{Q}\end{math}.{ }Approximate{ }the{ }level{ }by{ }congruence{ }slabs.{ }For{ }a{ }character{ }of{ }conductor{ }exponent{ }\begin{math}\mathnormal{a} > 0\end{math}{ }square{ }the{ }absolute{ }integral{ }on{ }the{ }integer{ }box{ }and{ }difference{ }the{ }inputs.{ }Integration{ }of{ }the{ }linear{ }cross{ }term{ }vanishes{ }unless{ }the{ }difference{ }lies{ }in{ }the{ }\begin{math}\mathnormal{a}\end{math}th{ }power{ }lattice{ }by{ }the{ }perfect{ }trace{ }pairing.{ }This{ }costs{ }\begin{math}\mathnormal{Q}^{-2ak}\end{math}{ }in{ }the{ }square,{ }including{ }at{ }2.{ }At{ }most{ }\begin{math}\mathnormal{Q}^{\mathnormal{a}}\end{math}{ }classes{ }have{ }this{ }exponent.{ }Summing{ }the{ }resulting{ }geometric{ }series{ }proves{ }the{ }bound.{ }Its{ }product{ }is{ }\begin{math}\leq \zeta_{\mathnormal{F}}(\mathnormal{k}-1) = 1+\mathnormal{o}(\mathnormal{b}^{-6})\end{math}.

The{ }chart{ }\begin{math}(\mathnormal{y},\tau) \mapsto \mathnormal{B}_{\mathrm{lat}}^{-1}(\mathnormal{y}-\tau \mathnormal{z}/\mathnormal{N})\end{math}{ }for{ }the{ }marked{ }lattice{ }basis{ }has{ }determinant{ }up{ }to{ }sign{ }\begin{math}\bar\varpi/\mathnormal{N} = 1/\varpi\end{math}.{ }Its{ }finite{ }modulus{ }is{ }\begin{math}\mathnormal{N}^{\mathnormal{f}}\end{math}.{ }Dividing{ }the{ }ambient{ }measure{ }by{ }the{ }same{ }norm{ }differential{ }shows{ }that{ }\begin{math}\mathnormal{d}\tau\end{math}{ }times{ }the{ }positive{ }norm-fibre{ }measure{ }equals{ }\begin{math}\mathnormal{N}^{-\mathnormal{f}}\mathnormal{d}\delta_{-\mathnormal{N}}\end{math},{ }where{ }\begin{math}\delta_{-\mathnormal{N}}\end{math}{ }is{ }the{ }marked{ }quadric{ }measure.{ }The{ }real{ }radii{ }contribute{ }a{ }further{ }\begin{math}\mathnormal{N}^{-(\mathnormal{k}-1)\mathnormal{f}}\end{math}.{ }The{ }finite{ }minorant{ }has{ }locally{ }constant{ }fibre{ }integral{ }near{ }\begin{math}\mathnormal{t}_{\mathnormal{T}}\end{math}{ }by{ }a{ }finite{ }covering{ }of{ }its{ }support{ }by{ }regular{ }norm{ }charts.{ }Thus{ }multiplying{ }by{ }\begin{math}|\mathnormal{L}|\end{math}{ }for{ }small{ }enough{ }\begin{math}\mathnormal{L}\end{math}{ }and{ }retaining{ }just{ }the{ }specified{ }class{ }vectors{ }yields
\begin{displaymath}
 |\mathnormal{L}|\sum_{\mathnormal{c},\mathnormal{y}} \mathnormal{a}_{\mathnormal{c},\mathnormal{y}} \leq
 (1+\mathnormal{b}^{-6})\mathnormal{h} \mathnormal{c}_{\mathrm{quad}}\mathnormal{G}_{\mathnormal{t}}
 \int_{\mathnormal{h}(\mathnormal{z},\mathnormal{e})-\mathnormal{t}_{\mathnormal{T}} \in \mathnormal{L}}\mathnormal{E}_{\mathcal{R}}(\mathnormal{e})\mathnormal{d}\delta_{-\mathnormal{N}}(\mathnormal{e}),
\end{displaymath}
where
\begin{displaymath}
 \mathnormal{c}_{\mathrm{quad}} = |\mathnormal{D}_{\mathnormal{E}}|^{1/4}\mathnormal{V}^{\mathnormal{k}}
   \left(\frac{\pi^{\mathnormal{k}}}{(\mathnormal{k}-1)! \mathnormal{N}^{\mathnormal{k}}}\right)^{\mathnormal{f}} .
\end{displaymath}
Here{ }\begin{math}\mathnormal{a}_{\mathnormal{c},\mathnormal{y}}\end{math}{ }is{ }the{ }labelled{ }lower{ }bound{ }just{ }obtained.{ }The{ }integral{ }is{ }\begin{math}\sum_{\mathnormal{p},\mathnormal{q}}\mathcal{R}_{pq}\mathcal{K}_{\mathnormal{L}}(\mathnormal{p},\mathnormal{q})\end{math}{ }by{ }disintegration.{ }Also{ }\begin{math}\operatorname{vol}_{\mathnormal{H}}(\mathnormal{H} \cap \mathnormal{K}_{0}) = |\bar{\mathnormal{H}}|^{-1}\end{math}{ }and{ }\begin{math}|\mathnormal{J}| = |\bar{\mathnormal{H}}|\mathnormal{U}_{0}\end{math}{ }since{ }the{ }unipotent{ }and{ }middle{ }reductions{ }intersect{ }trivially.{ }As{ }\begin{math}\mathnormal{M}(\mathnormal{Z}) = \mu_{0}|\mathcal{Q}|\end{math},
\begin{displaymath}
 \mathnormal{m}_{\mathnormal{Z}} = |\mathnormal{J}|\mathnormal{U}_{0}\,\operatorname{vol}_{\mathnormal{H}}(\mathnormal{H} \cap \mathnormal{K}_{0})\mu_{0}^{2}|\mathcal{Q}|.
\end{displaymath}
Cancel{ }\begin{math}\mathnormal{G}_{\mathnormal{t}}\end{math}{ }and{ }divide{ }by{ }\begin{math}|\mathnormal{L}|\end{math}{ }to{ }get,{ }at{ }common{ }\begin{math}\mathnormal{t}\end{math},
\begin{displaymath}
 (\mathnormal{L}_{*}')^{2}\sum_{\mathrm{labels}}\left\|\sum_{\mathnormal{p}}\mathcal{A}_{\mathnormal{p},\mathnormal{T}}\right\|_{\mathrm{HS}}^{2}
 \leq (1+\mathnormal{b}^{-6})\Pi
 \sum_{\mathnormal{p},\mathnormal{q}}\mathcal{R}_{pq}\frac{\mathcal{K}_{\mathnormal{L}}(\mathnormal{p},\mathnormal{q})}{|\mathnormal{L}|\mathnormal{m}_{\mathnormal{Z}}},
 \qquad \Pi = |\mathnormal{J}|\mathnormal{U}_{0} \mathnormal{h} \mathnormal{c}_{\mathrm{quad}}.
\end{displaymath}
One{ }\begin{math}\mathnormal{L}\end{math}{ }works{ }for{ }any{ }fixed{ }finite{ }list.{ }The{ }estimates{ }of{ }the{ }right{ }side{ }are{ }uniform{ }in{ }both{ }\begin{math}\mathnormal{L}\end{math}{ }and{ }\begin{math}\mathnormal{T}\end{math}.

\arithmeticsubsection{Frequency summation on the heads and passage to the columns}

In{ }this{ }subsection{ }\begin{math}\mathnormal{J}_{\mathnormal{i}}\end{math}{ }denotes{ }the{ }product{ }of{ }the{ }finite{ }and{ }all{ }real{ }normalized{ }forms,{ }with{ }real{ }arguments{ }scaled{ }by{ }\begin{math}\mathnormal{l}_{vi}\end{math}.{ }For{ }\begin{math}\mathnormal{y} \in \mathcal{O}_{\mathnormal{E},\mathnormal{T}}\end{math}{ }put{ }\begin{math}[\mathnormal{y}]_{\mathnormal{T}} =\operatorname{md}_{\mathnormal{T}}(\mathnormal{y})^{-1}\end{math}{ }and{ }\begin{math}\mathnormal{D}_{\mathnormal{T}}(\mathnormal{y}) = [\mathnormal{R}:\mathnormal{R} \cap \mathnormal{y}^{-1}\mathnormal{R}]\end{math}.{ }If{ }\begin{math}|\mathnormal{c}_{\mathnormal{v}}|^{-1} \leq \mathnormal{X}_{\mathnormal{v}} \leq \mathnormal{B}\end{math},{ }\begin{math}\mathnormal{B}\geq1\end{math},{ }then
\begin{displaymath}
 \sum_{0 \neq \mathnormal{y} \in \mathcal{O}_{\mathnormal{E},\mathnormal{T}}}
    \frac{[\mathnormal{y}]_{\mathnormal{T}}^{\mathnormal{h}_{0}/2}}{\mathnormal{D}_{\mathnormal{T}}(\mathnormal{y})^{6}}\prod_{\mathnormal{v}}\ell_{\mathnormal{h}_{0}}(|\mathnormal{c}_{\mathnormal{v}}\mathnormal{y}_{\mathnormal{v}}|^{-1})
 \leq \mathnormal{C}_{1}^{\mathnormal{f}} \mathnormal{B}^{6\mathnormal{f}}\prod_{\mathnormal{v}} \mathnormal{X}_{\mathnormal{v}}^{\mathnormal{h}_{0}}.
\end{displaymath}
The{ }product{ }formula{ }gives{ }\begin{math}[\mathnormal{y}]_{\mathnormal{T}}^{1/2} \leq \prod_{\mathnormal{v}}|\mathnormal{y}_{\mathnormal{v}}|\end{math}.{ }After{ }cancelling{ }powers,{ }the{ }real{ }weight{ }is{ }at{ }most
\begin{displaymath}
 \mathnormal{B}^{6\mathnormal{f}}\prod_{\mathnormal{v}}\max(1,|\mathnormal{y}_{\mathnormal{v}}|)^{-6}.
\end{displaymath}{ }For{ }a{ }denominator{ }ideal{ }\begin{math}\mathfrak{d}\end{math}{ }there{ }are{ }at{ }most{ }\begin{math}\mathrm{N}\mathfrak{d}\end{math}{ }cosets{ }of{ }\begin{math}\mathcal{O}_{\mathnormal{E}}\end{math}{ }in{ }its{ }inverse.{ }In{ }each{ }coset{ }a{ }product{ }of{ }complex{ }squares{ }of{ }side{ }\begin{math}1/2\end{math}{ }holds{ }at{ }most{ }one{ }point{ }by{ }the{ }norm{ }of{ }a{ }nonzero{ }integral{ }difference.{ }The{ }grid{ }sum{ }costs{ }an{ }absolute{ }constant{ }per{ }place.{ }The{ }remaining{ }sum{ }is{ }bounded{ }by{ }\begin{math}\zeta_{\mathnormal{E}}(5) \leq \zeta(5)^{2\mathnormal{f}}\end{math}.{ }For{ }head{ }prefixes{ }which{ }are{ }units{ }outside{ }\begin{math}\mathnormal{T}\end{math}{ }and{ }integral{ }at{ }\begin{math}\mathnormal{T}\end{math},{ }the{ }denominator{ }is{ }one.
Indeed{ }two{ }points{ }in{ }one{ }such{ }product{ }of{ }squares{ }have{ }difference
\begin{math}\mathnormal{a} \in \mathcal{O}_{\mathnormal{E}}\end{math}{ }with{ }\begin{math}|\Phi_{\mathnormal{v}}(\mathnormal{a})| < 1\end{math}{ }for{ }every{ }\begin{math}\mathnormal{v}\end{math}.
If{ }\begin{math}\mathnormal{a}\neq0\end{math},{ }the{ }positive{ }integer{ }\begin{math}|\mathrm{N}_{\mathnormal{E}/\mathbb{Q}}\mathnormal{a}|
= \prod_{\mathnormal{v}}|\Phi_{\mathnormal{v}}(\mathnormal{a})|^{2}\end{math}{ }would{ }be{ }less{ }than{ }one.{ }The{ }denominator
count{ }is{ }consequently{ }uniform{ }in{ }\begin{math}\mathnormal{T}\end{math};{ }enlarging{ }\begin{math}\mathnormal{T}\end{math}{ }does{ }not
alter{ }the{ }constant{ }in{ }the{ }Fourier{ }majorant.

Use{ }adelic{ }Fourier{ }duality [\bref{90}] with{ }characters{ }indexed{ }by{ }\begin{math}\mathnormal{y}/\pi_{\mathnormal{E}}\end{math}.{ }Pull{ }a{ }common{ }coordinate{ }back{ }by{ }\begin{math}\mathnormal{l}_{vi}\end{math}{ }at{ }infinity,{ }the{ }identity{ }at{ }\begin{math}\mathnormal{T}\end{math},{ }and{ }the{ }integer{ }box{ }elsewhere.{ }Its{ }integral{ }is{ }multiplied{ }by{ }\begin{math}\mathnormal{c}_{\mathnormal{i}} = \mathnormal{V}/\prod_{\mathnormal{v}} \mathnormal{l}_{vi}^{2}\end{math}{ }in{ }covolume-one{ }measure.{ }The{ }off-\begin{math}\mathnormal{T}\end{math}{ }box{ }forces{ }\begin{math}\mathnormal{y} \in \mathcal{O}_{\mathnormal{E},\mathnormal{T}}\end{math}.{ }With{ }the{ }negative{ }Fourier{ }sign{ }the{ }frequencies{ }are{ }\begin{math}\mathnormal{y}_{\mathnormal{T}}\end{math}{ }and{ }\begin{math}2\pi \mathnormal{i}\Phi_{\mathnormal{v}}(\mathnormal{y})/(\Phi_{\mathnormal{v}}(\pi_{\mathnormal{E}})\mathnormal{l}_{vi})\end{math},{ }since{ }\begin{math}2\operatorname{Im}(\mathnormal{i} \mathnormal{z}) = 2\operatorname{Re}\mathnormal{z}\end{math}.{ }The{ }other{ }test{ }at{ }distinct{ }rational{ }last{ }pivots{ }uses{ }\begin{math}\mathnormal{y} = (\mathnormal{p}_{\mathnormal{i}}^{-1}-\mathnormal{q}_{\mathnormal{i}}^{-1})/\mathnormal{g}\end{math}{ }and{ }\begin{math}\mathnormal{g}\Phi_{\mathnormal{v}}(\mathnormal{y})/\mathnormal{l}_{vi}\end{math}.{ }In{ }both{ }tests{ }the{ }real{ }inverse{ }scales{ }are{ }bounded{ }by
\begin{math}\mathnormal{X}_{\mathnormal{v}} = |\kappa_{\mathnormal{v}}|^{2\rho+1}/(gN)\end{math},{ }with{ }\begin{math}\max(1,\mathnormal{X}_{\mathnormal{v}}) \leq \mathnormal{b}^{\mathnormal{O}(\mathnormal{n})}\end{math}.{ }The{ }finite{ }cost{ }outside{ }the{ }weight{ }is{ }\begin{math}(2\mathnormal{g}^{2\mathnormal{f}})^{\mathnormal{n}^{6}} \leq \mathnormal{b}^{fn^{9}}\end{math}.{ }Thus{ }after{ }the{ }head{ }weights{ }the{ }sum{ }of{ }nonzero{ }frequency{ }bounds{ }and{ }each{ }distinct-pivot{ }bound{ }are{ }at{ }most
\begin{displaymath}
 \epsilon_{*} = \Theta_{\infty}^{\mathnormal{f}} \prod_{\mathnormal{v}} \mathnormal{X}_{\mathnormal{v}}^{\mathnormal{k}-\mathnormal{n}^{7}} \mathnormal{b}^{\mathnormal{O}(fn^{9})} .
\end{displaymath}
For{ }a{ }finite{ }set{ }of{ }rational{ }\begin{math}\mathnormal{T}\end{math}-units,{ }let{ }\begin{math}\mathnormal{H}_{\mathnormal{i}}\end{math}{ }sum{ }the{ }products{ }of{ }the{ }head{ }weights{ }over{ }its{ }length-\begin{math}\mathnormal{i}\end{math}{ }heads.{ }Sum{ }independently{ }over{ }the{ }successive{ }prefixes,{ }which{ }determine{ }a{ }head.{ }Their{ }real{ }scales{ }are{ }products{ }of{ }the{ }\begin{math}\mathnormal{l}_{va}\end{math}{ }and{ }their{ }inverses{ }are{ }bounded{ }by{ }\begin{math}\mathnormal{N}^{\mathnormal{i}}\end{math}.{ }Taking{ }\begin{math}\mathnormal{h}_{0} = \mathnormal{n}^{6}\end{math},{ }\begin{math}\mathnormal{B} = \mathnormal{N}^{\mathnormal{i}}\end{math}{ }in{ }the{ }grid{ }estimate{ }costs{ }\begin{math}\mathnormal{b}^{\mathnormal{O}(fn^{9})}\end{math}{ }since{ }\begin{math}\mathnormal{N} \leq \mathnormal{b}^{60\mathnormal{n}}\end{math}.{ }Including{ }\begin{math}\mathnormal{l}_{va} \leq \mathnormal{b}^{46\mathnormal{n}}\end{math}{ }gives{ }\begin{math}\mathnormal{H}_{\mathnormal{i}}^{2} \leq \Gamma\prod_{\mathnormal{a} < \mathnormal{i}}\mathnormal{c}_{\mathnormal{a}}\end{math}{ }with{ }\begin{math}\Gamma = \mathnormal{b}^{\mathnormal{O}(fn^{9})}\end{math}.

If{ }\begin{math}\bar{\mathnormal{w}} = \mathnormal{f}^{-1}\sum_{\mathnormal{v}}\log \mathnormal{w}(\mathnormal{v})\end{math},{ }the{ }different{ }norm{ }and{ }the{ }given{ }\begin{math}\mathnormal{N}\end{math}{ }window{ }give
\begin{displaymath}
 \mathnormal{f}^{-1}\sum_{\mathnormal{v}}\log \mathnormal{X}_{\mathnormal{v}}
 = (\mathnormal{m}-1)\log(\mathnormal{g}\,\mathrm{rd}_{\mathnormal{E}}/(2\pi))-\log(gN)
 \leq -\mathnormal{m}\bar{\mathnormal{w}}-\tfrac{25}{2}\log \mathnormal{b} .
\end{displaymath}
The{ }absolute{ }value{ }of{ }the{ }average{ }is{ }\begin{math}\mathnormal{O}(\mathnormal{m}\log \mathnormal{b})\end{math}.{ }Use{ }(D.15){ }and{ }\begin{math}\Theta_{\infty} \leq \prod_{\mathnormal{l} = \mathnormal{k}}^{\mathnormal{r}-1}\mathnormal{l}!\end{math}.{ }The{ }logarithm{ }per{ }place{ }of{ }\begin{math}\deg_{\mathrm{Bes}}\Theta_{\infty}^{\mathnormal{f}}\prod_{\mathnormal{v}}\mathnormal{X}_{\mathnormal{v}}^{\mathnormal{k}-\mathnormal{n}^{7}}\end{math}{ }is{ }at{ }most
\begin{math}-\tfrac{25}{2}\mathnormal{k}\log \mathnormal{b}+\mathnormal{O}(\mathnormal{m}^{2}\log \mathnormal{b}+mr/\mathnormal{x}+\mathnormal{n}^{7}\mathnormal{m}\log \mathnormal{b}) \leq -10\mathnormal{k}\log \mathnormal{b}\end{math}.
Hence{ }\begin{math}(2\rho+1)\Gamma\epsilon_{*} \leq \mathnormal{b}^{-6kf-10}/\deg_{\mathrm{Bes}}\end{math},{ }since{ }\begin{math}\mathnormal{n}^{9} = \mathnormal{o}(\mathnormal{k})\end{math}.

To{ }justify{ }sampling,{ }sum{ }\begin{math}\mathnormal{J}_{\mathnormal{i}+1}(\mathnormal{p} \oplus \mathnormal{z},\mathnormal{q} \oplus \mathnormal{z})\end{math}{ }over{ }the{ }two{ }finite{ }length-\begin{math}\mathnormal{i}\end{math}{ }lists{ }to{ }form{ }\begin{math}\mathnormal{F}_{\mathnormal{i}}(\mathnormal{z})\end{math}.{ }The{ }top{ }is{ }nonnegative{ }by{ }the{ }Gram{ }product.{ }Integrating{ }later{ }common{ }coordinates{ }at{ }zero{ }frequency{ }preserves{ }this{ }property,{ }and{ }gives{ }the{ }lower{ }forms{ }by{ }the{ }proved{ }descent.{ }The{ }positive{ }sums{ }are{ }integrable,{ }and{ }lower{ }semicontinuity{ }at{ }unit{ }samples{ }follows{ }from{ }top{ }continuity{ }and{ }Fatou's{ }lemma,{ }ignoring{ }zero-component{ }hyperplanes{ }of{ }measure{ }zero.{ }Periodize{ }the{ }adelic{ }pullback.{ }Tonelli{ }gives{ }an{ }\begin{math}\mathnormal{L}^{1}\end{math}{ }function{ }and{ }the{ }nonzero{ }Fourier{ }coefficients{ }have{ }absolute{ }sum{ }at{ }most{ }\begin{math}\mathnormal{c}_{\mathnormal{i}}\epsilon_{*}\mathnormal{H}_{\mathnormal{i}}^{2}\end{math}{ }by{ }the{ }preceding{ }bounds.{ }The{ }absolutely{ }convergent{ }Fourier{ }series{ }is{ }continuous{ }and{ }agrees{ }almost{ }everywhere{ }by{ }uniqueness.{ }Each{ }finite{ }partial{ }sum{ }of{ }the{ }nonnegative{ }translates{ }is{ }bounded{ }by{ }this{ }function{ }on{ }a{ }full-measure{ }set.{ }Lower{ }semicontinuity{ }at{ }the{ }sample{ }and{ }density{ }of{ }that{ }set{ }transfer{ }the{ }upper{ }bound{ }to{ }zero.{ }Consequently{ }for{ }any{ }finite{ }subset{ }of{ }the{ }allowed{ }common{ }entries,
\begin{displaymath}
 \sum_{\mathnormal{z}} \mathnormal{F}_{\mathnormal{i}}(\mathnormal{z}) \leq
 \mathnormal{c}_{\mathnormal{i}}\left(\operatorname{Re}\sum_{\mathnormal{p},\mathnormal{q}}\mathnormal{J}_{\mathnormal{i}}(\mathnormal{p},\mathnormal{q})+\epsilon_{*} \mathnormal{H}_{\mathnormal{i}}^{2}\right).
\end{displaymath}
At{ }\begin{math}\mathnormal{i} > 0\end{math}{ }distinct{ }last{ }pivots{ }in{ }the{ }right-hand{ }sum{ }cost{ }one{ }more{ }\begin{math}\epsilon_{*}\mathnormal{H}_{\mathnormal{i}}^{2}\end{math},{ }and{ }the{ }equal{ }pivots{ }give{ }the{ }preceding{ }stage.{ }At{ }\begin{math}\mathnormal{i} = 0\end{math}{ }the{ }bound{ }is{ }the{ }product{ }of{ }the{ }two{ }bottom{ }estimates.{ }Iteration{ }up{ }to{ }\begin{math}\rho\end{math}{ }bounds{ }the{ }total{ }Gram{ }sum{ }by
\begin{displaymath}
 \left(\prod_{\mathnormal{a} \leq \rho}\mathnormal{c}_{\mathnormal{a}}\right)
 \left(\frac{(1+\mathnormal{b}^{-6})\mathnormal{b}^{-6\mathnormal{k}|\mathnormal{A}|}(1+\mathnormal{b}^{-10})^{\mathnormal{f}}}{\deg_{\mathrm{Bes}}}
       +(2\rho+1)\Gamma\epsilon_{*}\right).
\end{displaymath}

Finally{ }the{ }marked{ }stabilizer{ }inside{ }the{ }standard{ }rank-\begin{math}\mathnormal{k}\end{math}{ }integral{ }group{ }fixes{ }the{ }indicated{ }nonzero{ }dual{ }vector{ }modulo{ }\begin{math}\varpi\end{math}{ }at{ }the{ }\begin{math}\mathnormal{f}\end{math}{ }split{ }pairs{ }over{ }\begin{math}\mathnormal{N}\end{math}.{ }Reduction{ }is{ }onto,{ }so{ }its{ }index{ }is{ }\begin{math}(\mathnormal{N}^{\mathnormal{k}}-1)^{\mathnormal{f}}\end{math}.{ }The{ }principal{ }refinement{ }has{ }index{ }\begin{math}|\bar{\mathnormal{H}}|\end{math}.{ }Freeness{ }and{ }the marked-stabilizer index formula{ }give{ }\begin{math}\mathnormal{h} = |\bar{\mathnormal{H}}|(\mathnormal{N}^{\mathnormal{k}}-1)^{\mathnormal{f}}\operatorname{mass}_{\mathnormal{k}}\end{math}.{ }Put{ }\begin{math}\mathnormal{C} = hd_{\mathnormal{B}}\end{math}{ }and{ }\begin{math}\mathnormal{M}_{\mathrm{row}} = \mathnormal{C}^{2}/(\deg_{\mathrm{Bes}}\operatorname{mass}_{\mathnormal{r}})\end{math}.{ }Substitution{ }gives
\[
 \begin{split}
 (\mathnormal{L}_{*}')^{-2}\prod_{\mathnormal{a} \leq \rho} \mathnormal{c}_{\mathnormal{a}}&= \frac{\mathnormal{V}^{\mathnormal{n}} \mathnormal{d}_{\mathnormal{B}}^{2}}{\mathnormal{c}_{\mathnormal{G}}^{\mathnormal{f}} \mathnormal{F}_{\mathrm{sc}}^{2}},\\
 \frac{\Pi \mathnormal{V}^{\mathnormal{n}}}{\mathnormal{M}_{\mathrm{row}}\deg_{\mathrm{Bes}} \mathnormal{c}_{\mathnormal{G}}^{\mathnormal{f}}(\nu \mathnormal{F}_{\mathrm{sc}}/\mathnormal{d}_{\mathnormal{B}})^{2}}
 &= (1-\mathnormal{N}^{-\mathnormal{k}})^{-\mathnormal{f}}\frac{\operatorname{mass}_{\mathnormal{r}}}{\operatorname{mass}_{\mathnormal{k}}}
 \left(\prod_{\mathnormal{j} = \mathnormal{k}}^{\mathnormal{r}-1}\frac{(2\pi)^{\mathnormal{j}+1}}{\mathrm{rd}_{\mathnormal{E}}^{\mathnormal{j}+1/2} \mathnormal{j}!}\right)^{\mathnormal{f}} .
 \end{split}
\]
Here{ }the{ }factors{ }being{ }substituted{ }can{ }be{ }kept{ }separate{ }as
\begin{displaymath}
 \nu \mathnormal{F}_{\mathrm{sc}} = \mathnormal{U}_{0}\mathnormal{N}^{-kf}\mathnormal{V}^{-\mathnormal{s}_{\mathnormal{U}}}|\mathnormal{D}_{\mathnormal{E}}|^{\rho/4},
 \qquad |\mathnormal{J}| = |\bar{\mathnormal{H}}|\mathnormal{U}_{0},\qquad
 \Pi = |\mathnormal{J}|\mathnormal{U}_{0}\mathnormal{h}\,\mathnormal{c}_{\mathrm{quad}}.
\end{displaymath}
They{ }show{ }directly{ }that{ }the{ }powers{ }of{ }\begin{math}\mathnormal{U}_{0}\end{math}{ }cancel.{ }The{ }marked
index{ }supplies{ }\begin{math}(1-\mathnormal{N}^{-\mathnormal{k}})^{-\mathnormal{f}}\end{math},{ }while{ }the{ }additive{ }and
discriminant{ }powers{ }are
\begin{math}\mathnormal{V}^{2\mathnormal{s}_{\mathnormal{U}}+\mathnormal{n}+\mathnormal{k}}|\mathnormal{D}_{\mathnormal{E}}|^{1/4-\rho/2}\end{math}.{ }In{ }the{ }real{ }factor
\begin{displaymath}
 \mathnormal{c}_{\mathnormal{G}} = \mathnormal{a}_{\mathnormal{H}}\,\frac{2\pi^{\mathnormal{k}}}{(\mathnormal{k}-1)!},\qquad
 \mathnormal{a}_{\mathnormal{H}}^{-1} = \prod_{\mathnormal{j} = \mathnormal{k}}^{\mathnormal{r}-1}\frac{2\pi^{\mathnormal{j}+1}}{\mathnormal{j}!}.
\end{displaymath}
Together{ }with{ }\begin{math}2\mathnormal{s}_{\mathnormal{U}}+\mathnormal{n}+\mathnormal{k}-1 = \sum_{\mathnormal{j} = \mathnormal{k}}^{\mathnormal{r}-1}\mathnormal{j}\end{math},{ }these{ }identities
give{ }the{ }displayed{ }ratio{ }without{ }changing{ }the{ }normalization{ }of
any{ }class{ }column.
Iterate{ }the{ }Shimura{ }mass{ }formula{ }[\bref{36}].{ }For{ }each{ }residual{ }\begin{math}\mathnormal{L}\end{math}-factor{ }the{ }Euler{ }product{ }bounds
the{ }absolute{ }value{ }of{ }the{ }logarithm{ }by{ }\begin{math}\mathnormal{f}\log\zeta(\mathnormal{j}+1) \ll \mathnormal{f}2^{-\mathnormal{j}}\end{math}.
Summing{ }these{ }bounds{ }proves{ }(D.18).{ }In{ }particular,{ }the{ }last{ }ratio{ }is
at{ }most{ }\begin{math}1+\mathnormal{b}^{-9}\end{math}.{ }The{ }packet{ }bound{ }divided{ }by{ }\begin{math}\nu^{2} \mathnormal{M}_{\mathrm{row}} \mathnormal{b}^{-6\mathnormal{k}|\mathnormal{A}|}\end{math}{ }is{ }therefore{ }at{ }most
\begin{displaymath}
 (1+\mathnormal{b}^{-6})(1+\mathnormal{b}^{-9})
 \left((1+\mathnormal{b}^{-6})(1+\mathnormal{b}^{-10})^{\mathnormal{f}}+\mathnormal{b}^{-6\mathnormal{k}(\mathnormal{f}-|\mathnormal{A}|)-10}\right)
 \leq1+\mathnormal{b}^{-4}.
\end{displaymath}
For{ }each{ }fixed{ }finite{ }list{ }let{ }\begin{math}\mathnormal{T}\end{math}{ }increase{ }first.{ }Every{ }off-\begin{math}\mathnormal{T}\end{math}{ }restriction{ }eventually{ }disappears{ }termwise{ }and{ }absolute{ }summability{ }permits{ }passage{ }inside{ }the{ }amplitudes.{ }Next{ }exhaust{ }the{ }pivot{ }values{ }inside{ }each{ }link,{ }then{ }take{ }the{ }supremum{ }over{ }finite{ }lists{ }of{ }links.{ }For{ }proper{ }\begin{math}\mathnormal{A}\end{math}{ }this{ }proves{ }precisely
\begin{displaymath}
 \sum_{\mathnormal{s} \in \Omega_{\mathnormal{A}},\,\mathnormal{c},\mathnormal{c}',\,\Lambda}
 \left\|\mathnormal{A}^{\mathrm{cut}}_{\{\operatorname{disc}\neq0,\ \operatorname{link}= \Lambda\}}
                   (\mathnormal{c},\mathnormal{s},\mathnormal{c}')\right\|_{\mathrm{HS}}^{2}
 \leq (1+\mathnormal{b}^{-4})\nu^{2} \mathnormal{b}^{-6\mathnormal{k}|\mathnormal{A}|} \mathnormal{M}_{\mathrm{row}}.
\end{displaymath}
For{ }full{ }\begin{math}\mathnormal{A}\end{math}{ }and{ }the{ }complementary{ }residue{ }comparisons{ }the{ }retained{ }family{ }is{ }empty.{ }The{ }separate{ }estimate{ }of{ }the{ }remaining{ }terms{ }is{ }necessary{ }there.

\arithmeticsection{From the frame cutoff to the two orbital bounds}
\noindent We{ }now{ }pass{ }from{ }the{ }sum{ }of{ }squared{ }amplitudes{ }on{ }the{ }open{ }links{ }to{ }the{ }two{ }finite{ }trace{ }moments.{ }Return{ }to{ }\begin{math}\mathnormal{M} = \mathnormal{M}_{\mathrm{row}}\end{math}{ }of{ }the{ }preceding{ }calculation.{ }Each{ }cut{ }or{ }uncut{ }amplitude{ }is{ }divided{ }by{ }the{ }same{ }column{ }normalization{ }\begin{math}\nu\end{math},{ }cancelling{ }\begin{math}\nu^{2}\end{math}{ }in{ }the{ }bound{ }for{ }the{ }sum{ }over{ }links.{ }Write{ }\begin{math}\mathnormal{a} = \mathnormal{m}/2-1\end{math},{ }\begin{math}\mathnormal{n} = \mathnormal{a}+1\end{math},{ }\begin{math}\mathnormal{k} = \kappa\end{math},{ }\begin{math}\mathnormal{r} = \mathnormal{k}+2\mathnormal{a}+1\end{math}{ }here{ }only.{ }Distinguish{ }the{ }row{ }subgroup{ }\begin{math}\mathnormal{J}\end{math}{ }from{ }the{ }matrix{ }of{ }the{ }Hermitian{ }form,{ }written{ }\begin{math}\mathsf{J}\end{math}.{ }Write{ }\begin{math}\mathcal{F} = (\mathnormal{e}_{0},\ldots,\mathnormal{e}_{\mathnormal{a}-1},\mathnormal{z})\end{math}{ }for{ }the{ }augmented{ }frame,{ }\begin{math}\mathnormal{X} = \langle \mathnormal{e}_{\mathnormal{i}}\rangle\end{math},{ }\begin{math}\mathnormal{X}_{0} = \mathnormal{E}^{\mathnormal{k}}\end{math}{ }for{ }the{ }positive{ }middle{ }space{ }and{ }\begin{math}\mathnormal{H} = \mathnormal{U}(\mathnormal{X}_{0})\end{math}.{ }In{ }the{ }rational{ }model{ }\begin{math}\mathnormal{h}(\mathnormal{z},\mathnormal{z}) = -\mathnormal{N}\end{math},{ }in{ }the{ }real{ }normalized{ }model{ }\begin{math}\mathnormal{h}(\mathnormal{z},\mathnormal{z}) = -1\end{math}.{ }Put{ }\begin{math}\mathnormal{s}_{vi} = \kappa_{\mathnormal{v}}^{\mathnormal{a}-\mathnormal{i}}/\sqrt{\mathnormal{N}}\end{math}{ }with{ }\begin{math}1 \leq|\kappa_{\mathnormal{v}}|\leq \mathnormal{b}^{23}\end{math},{ }\begin{math}\mathnormal{B} = \mathnormal{b}^{2\mathnormal{n}^{2}}\end{math},{ }\begin{math}\theta = \mathnormal{b}^{6\mathnormal{n}+2}\end{math},{ }\begin{math}\tau = \mathnormal{b}^{kf/4}\end{math}.{ }The{ }inequalities{ }below{ }use{ }\begin{math}\mathnormal{N} \leq \mathnormal{b}^{60\mathnormal{n}}\end{math},{ }\begin{math}\mathnormal{b}^{20} \leq \mathnormal{g} = \mathnormal{g}_{0}\mathnormal{g}_{1} \leq \mathnormal{b}^{22}\end{math},{ }\begin{math}\mathnormal{k}\geq1000(2\mathnormal{n})^{9}\end{math}{ }and{ }\begin{math}(200fk\operatorname{rd}_{\mathnormal{E}})^{1000} \leq \mathnormal{b}\end{math},{ }all{ }eventual{ }on{ }the{ }datum.{ }In{ }particular{ }\begin{math}\mathnormal{n}\end{math}{ }grows{ }and{ }\begin{math}\mathnormal{k} \asymp \mathnormal{x}^{5}\end{math}.

\arithmeticsubsection{The orbits that can contribute}
Write{ }\begin{math}\mathnormal{U}\end{math}{ }for{ }the{ }flag{ }unipotent,{ }\begin{math}\mathnormal{U}^{0}\end{math}{ }for{ }its{ }pointwise{ }frame{ }stabilizer{ }and{ }\begin{math}\Gamma_{\mathnormal{c}}\end{math}{ }for{ }the{ }rational{ }class{ }subgroup.{ }For{ }a{ }rational{ }\begin{math}\gamma\end{math}{ }set{ }\begin{math}\mathnormal{B}_{\gamma} = \mathnormal{U} \cap \gamma \mathnormal{U}\gamma^{-1}\end{math}{ }and{ }\begin{math}\Lambda = \Gamma_{\mathnormal{c}} \cap \gamma\Gamma_{\mathnormal{c}'}\gamma^{-1}\end{math}.{ }Unfolding{ }a{ }double{ }orbit{ }leaves{ }\begin{math}\Lambda\backslash \mathnormal{G}_{\infty}\end{math}.{ }The{ }fibre{ }\begin{math}\Lambda\backslash \mathnormal{B}_{\gamma,\infty}\end{math}{ }is{ }compact{ }by{ }cocompactness{ }for{ }an{ }arithmetic{ }subgroup{ }of{ }a{ }unipotent{ }group [\bref{66}, { }before{ }(2.19)].{ }Equivalently{ }use{ }a{ }rational{ }central{ }series,{ }take{ }a{ }bounded{ }translation{ }parallelepiped{ }in{ }each{ }additive{ }quotient{ }and{ }successively{ }lift.{ }The{ }two{ }Bessel{ }factors{ }give{ }a{ }character{ }quotient{ }trivial{ }on{ }\begin{math}\Lambda\end{math}.{ }Right{ }translating{ }its{ }integral{ }on{ }the{ }compact{ }fibre{ }multiplies{ }it{ }by{ }any{ }of{ }its{ }values.{ }Consequently{ }the{ }integral{ }vanishes{ }unless{ }the{ }characters{ }agree,{ }including{ }on{ }rational{ }finite{ }components{ }by{ }their{ }global{ }product{ }law.{ }This{ }uses{ }absolute{ }unfolding{ }for{ }the{ }full{ }amplitudes{ }and{ }the{ }invariant{ }radial{ }cut{ }for{ }the{ }cut{ }amplitudes.

For{ }the{ }flag{ }computation{ }take{ }\begin{math}\mathnormal{h}\end{math}{ }linear{ }in{ }the{ }first{ }argument.{ }Let{ }\begin{math}\mathnormal{f}_{\mathnormal{i}},\mathnormal{f}'_{\mathnormal{i}} = \gamma \mathnormal{f}_{\mathnormal{i}}\end{math}{ }be{ }corresponding{ }columns{ }and{ }\begin{math}\mathnormal{X}_{\mathnormal{i}},\mathnormal{X}'_{\mathnormal{i}}\end{math}{ }the{ }spans{ }of{ }the{ }first{ }\begin{math}\mathnormal{i}\end{math}{ }columns.{ }Suppose{ }\begin{math}\mathnormal{u}\end{math}{ }is{ }common{ }with{ }last{ }coefficients{ }\begin{math}\mathnormal{c},\mathnormal{c}'\end{math}{ }at{ }indices{ }\begin{math}\mathnormal{i},\mathnormal{i}' < \mathnormal{a}\end{math}.{ }Given{ }\begin{math}\mathnormal{y}\perp \mathnormal{X}_{\mathnormal{i}+1}+\mathnormal{X}'_{\mathnormal{i}'+1}\end{math},{ }the{ }map
\begin{displaymath}
 \mathnormal{v}\longmapsto \mathnormal{v}+\mathnormal{h}(\mathnormal{v},\mathnormal{y})\mathnormal{u}-\mathnormal{h}(\mathnormal{v},\mathnormal{u})\mathnormal{y}+\lambda \mathnormal{h}(\mathnormal{v},\mathnormal{u})\mathnormal{u},\qquad
 \lambda+\bar{\lambda} = -\mathnormal{h}(\mathnormal{y},\mathnormal{y})
\end{displaymath}
preserves{ }\begin{math}\mathnormal{h}\end{math}{ }by{ }expansion,{ }since{ }\begin{math}\mathnormal{h}(\mathnormal{u},\mathnormal{u}) = \mathnormal{h}(\mathnormal{u},\mathnormal{y}) = 0\end{math}.{ }It{ }preserves{ }the{ }two{ }flags{ }with{ }trivial{ }graded{ }action.{ }In{ }the{ }simple{ }entry{ }sums{ }the{ }only{ }terms{ }left{ }are{ }\begin{math}\mathnormal{c} \mathnormal{h}(\mathnormal{f}_{\mathnormal{i}+1},\mathnormal{y})\end{math}{ }and{ }\begin{math}\mathnormal{c}'\mathnormal{h}(\mathnormal{f}'_{\mathnormal{i}'+1},\mathnormal{y})\end{math}.{ }Applying{ }the{ }character{ }equality{ }to{ }all{ }scalar{ }multiples{ }of{ }\begin{math}\mathnormal{y}\end{math}{ }and{ }using{ }density{ }of{ }\begin{math}\mathnormal{E}\end{math}{ }in{ }the{ }finite{ }adeles{ }forces{ }their{ }equality.{ }Taking{ }the{ }double{ }perpendicular{ }gives
\begin{math}\mathnormal{c} \mathnormal{f}_{\mathnormal{i}+1}-\mathnormal{c}'\mathnormal{f}'_{\mathnormal{i}'+1} \in \mathnormal{X}_{\mathnormal{i}+1}+\mathnormal{X}'_{\mathnormal{i}'+1}\end{math}.
Thus{ }the{ }next{ }common{ }vector{ }has{ }the{ }same{ }two{ }leading{ }coefficients.{ }The{ }terminal{ }index{ }must{ }be{ }reached{ }on{ }both{ }sides{ }at{ }the{ }same{ }time,{ }since{ }a{ }negative{ }vector{ }cannot{ }be{ }isotropic.{ }Its{ }norms{ }give{ }\begin{math}\mathnormal{c}\bar{\mathnormal{c}} = \mathnormal{c}'\bar{\mathnormal{c}}'\end{math}.

Let{ }\begin{math}\mathnormal{j}\end{math}{ }be{ }the{ }first{ }common{ }index,{ }allowing{ }the{ }terminal{ }index.{ }The{ }common{ }vectors{ }at{ }\begin{math}\mathnormal{j},\ldots,\mathnormal{a}-1\end{math}{ }span{ }\begin{math}\mathnormal{I} = \mathnormal{X} \cap \gamma \mathnormal{X}\end{math}{ }by{ }triangularity{ }and{ }minimality.{ }Hence{ }\begin{math}\mathnormal{X} = \mathnormal{X}_{\mathnormal{j}} \oplus \mathnormal{I}\end{math},{ }\begin{math}\gamma \mathnormal{X} = \mathnormal{X}'_{\mathnormal{j}} \oplus \mathnormal{I}\end{math}{ }and{ }\begin{math}\gamma \mathnormal{z}-\zeta \mathnormal{z} \in \mathnormal{X}+\gamma \mathnormal{X}\end{math},{ }\begin{math}|\zeta|_{\mathnormal{v}} = 1\end{math}.{ }A{ }vector{ }in{ }\begin{math}\mathnormal{X}_{\mathnormal{j}}\end{math}{ }perpendicular{ }to{ }\begin{math}\mathnormal{X}'_{\mathnormal{j}}\end{math}{ }is{ }perpendicular{ }also{ }to{ }\begin{math}\mathnormal{I}\end{math}{ }and{ }to{ }\begin{math}\gamma \mathnormal{z}\end{math}.{ }The{ }perpendicular{ }of{ }\begin{math}\gamma(\mathnormal{X}+Ez)\end{math}{ }is{ }positive{ }semidefinite{ }with{ }radical{ }\begin{math}\gamma \mathnormal{X}\end{math}.{ }Hence{ }the{ }vector{ }is{ }in{ }\begin{math}\mathnormal{I}\end{math},{ }and{ }is{ }zero.{ }The{ }leading{ }minor{ }of{ }order{ }\begin{math}\mathnormal{j}\end{math}{ }of{ }\begin{math}\mathnormal{Z} = \mathcal{F}^{*}\mathnormal{h}\gamma\mathcal{F}\end{math}{ }is{ }nonzero,{ }with{ }the{ }empty{ }minor{ }equal{ }to{ }one.

If{ }there{ }is{ }no{ }common{ }vector{ }in{ }the{ }augmented{ }spans{ }then{ }\begin{math}\mathnormal{Z}\end{math}{ }is{ }invertible{ }by{ }the{ }same{ }positive{ }semidefinite{ }test.{ }If{ }\begin{math}\delta = |\det \mathnormal{Z}|^{2}-\mathnormal{N}^{2}|\det \mathnormal{Z}_{\mathnormal{a}}|^{2}\end{math}{ }vanishes,{ }\begin{math}\mathnormal{Z}_{\mathnormal{a}}\end{math}{ }is{ }then{ }invertible.{ }Project{ }\begin{math}\mathnormal{z},\gamma \mathnormal{z}\end{math}{ }away{ }from{ }the{ }hyperbolic{ }space{ }\begin{math}\mathnormal{X}+\gamma \mathnormal{X}\end{math}.{ }Only{ }components{ }of{ }\begin{math}\mathnormal{X},\gamma \mathnormal{X}\end{math}{ }respectively{ }are{ }subtracted.{ }The{ }two{ }projected{ }norms{ }are{ }\begin{math}-\mathnormal{N}\end{math}{ }and{ }their{ }Gram{ }determinant{ }is{ }zero{ }by{ }the{ }Schur{ }complement.{ }The{ }orthogonal{ }complement{ }has{ }negative{ }index{ }one.{ }Subtracting{ }the{ }projection{ }of{ }the{ }second{ }onto{ }the{ }first{ }leaves{ }a{ }zero-norm{ }vector{ }in{ }a{ }positive{ }space.{ }Their{ }proportionality{ }gives{ }a{ }common{ }vector,{ }a{ }contradiction.{ }Thus{ }all{ }compatible{ }degenerate{ }terms{ }have{ }a{ }level{ }\begin{math}0 \leq \mathnormal{j} \leq \mathnormal{a}\end{math}.{ }For{ }the{ }others{ }put{ }\begin{math}\mathnormal{j} = \mathnormal{n}\end{math}.

At{ }\begin{math}\mathnormal{j} = 0\end{math}{ }the{ }entire{ }frame{ }is{ }triangular{ }with{ }common{ }diagonal{ }\begin{math}\zeta\end{math}.{ }The{ }class{ }chart{ }fixes{ }its{ }first{ }and{ }dual{ }coordinates,{ }making{ }\begin{math}\zeta\end{math}{ }integral.{ }All{ }conjugates{ }have{ }modulus{ }one,{ }so{ }the{ }monic{ }polynomials{ }of{ }its{ }positive{ }powers{ }have{ }bounded{ }integral{ }coefficients{ }and{ }bounded{ }degree.{ }Two{ }powers{ }coincide.{ }On{ }\begin{math}JG_{\mathnormal{i}}\end{math}{ }the{ }other{ }split{ }prime{ }forces{ }\begin{math}\zeta\equiv1\end{math}.{ }Its{ }principal{ }units{ }are{ }torsion-free{ }by{ }the{ }binomial{ }expansion{ }at{ }the{ }odd{ }unramified{ }degree-one{ }prime.{ }Hence{ }\begin{math}\zeta = 1\end{math}{ }and{ }the{ }term{ }belongs{ }to{ }\begin{math}\mathnormal{S}(\mathnormal{F})\end{math},{ }the{ }subgroup{ }deleted{ }in{ }the{ }complementary{ }estimate.

\arithmeticsubsection{A partition with controlled frame multiplicity}
In{ }the{ }following{ }argument{ }\begin{math}\operatorname{size}(\mathnormal{y}) = 1+\inf_{\mathnormal{s} \in UH}\|sy\|_{\mathrm{op}}\end{math}{ }at{ }each{ }real{ }place.{ }Use{ }the{ }box{ }with{ }\begin{math}\operatorname{size}(\mathnormal{y}) \leq \theta\end{math}{ }and{ }\begin{math}\|\mathnormal{y}^{-1}\mathnormal{f}_{\mathnormal{i}}\|\leq \mathnormal{B}\end{math}.{ }The{ }group{ }\begin{math}\Gamma_{\mathnormal{c}}\end{math}{ }realizes{ }the{ }shears{ }\begin{math}1+gN\xi \mathnormal{E}_{ih}\end{math}{ }on{ }the{ }frame{ }for{ }\begin{math}\mathnormal{i} < \mathnormal{h}\end{math},{ }\begin{math}\xi \in \mathcal{O}_{\mathnormal{E}}\end{math}.{ }In{ }the{ }isotropic{ }block{ }use{ }the{ }dual{ }inverse{ }on{ }the{ }opposite{ }block.{ }For{ }a{ }last{ }column{ }shear{ }add{ }the{ }adjoint{ }row{ }and{ }correct{ }the{ }diagonal{ }by{ }a{ }trace-one{ }element{ }times{ }the{ }squared{ }row.{ }The{ }glued{ }column{ }has{ }denominator{ }dividing{ }\begin{math}\mathnormal{N}\end{math}{ }and{ }the{ }entries{ }added{ }in{ }the{ }class{ }chart{ }are{ }divisible{ }by{ }\begin{math}\mathnormal{g}\end{math}.{ }The{ }real{ }shear{ }entry{ }acquires{ }the{ }factor{ }\begin{math}\mathnormal{s}_{vh}/\mathnormal{s}_{vi}\end{math}{ }of{ }modulus{ }at{ }most{ }one.{ }The{ }Euclidean{ }dual{ }of{ }\begin{math}\mathcal{O}_{\mathnormal{E}}\end{math}{ }is{ }\begin{math}2\mathfrak{D}_{\mathnormal{E}}^{-1}\end{math}{ }up{ }to{ }conjugation.{ }The{ }generator{ }of{ }the{ }different{ }has{ }conjugate{ }magnitudes{ }at{ }most{ }\begin{math}\mathnormal{b}\end{math},{ }so{ }the{ }dual{ }minimum{ }is{ }at{ }least{ }\begin{math}2/\mathnormal{b}\end{math}.{ }Transference [\bref{7}] in{ }\begin{math}2\mathnormal{f}\end{math}{ }real{ }dimensions{ }gives{ }covering{ }radius{ }at{ }most{ }\begin{math}fb/2 \leq \mathnormal{b}^{3}\end{math}.

Choose{ }\begin{math}\mathnormal{u}_{\mathnormal{v}}\end{math}{ }with{ }\begin{math}\|\mathnormal{u}_{\mathnormal{v}}\mathnormal{y}_{\mathnormal{v}}\|\leq\operatorname{size}(\mathnormal{y}_{\mathnormal{v}})\end{math},{ }discarding{ }the{ }compact{ }factor.{ }Right{ }multiply{ }the{ }frame{ }action{ }by{ }rational{ }shears{ }from{ }the{ }bottom{ }row{ }upwards.{ }The{ }change{ }at{ }\begin{math}(\mathnormal{i},\mathnormal{h})\end{math}{ }is{ }\begin{math}gN(\mathnormal{s}_{vh}/\mathnormal{s}_{vi})\Phi_{\mathnormal{v}}(\xi)\end{math}{ }and{ }rows{ }below{ }it{ }stay{ }fixed.{ }Applying{ }the{ }covering{ }bound{ }to{ }the{ }desired{ }entries{ }after{ }division{ }by{ }their{ }individual{ }scales{ }leaves{ }each{ }entry{ }\begin{math}\leq gNb^{3}\end{math}.{ }Hence{ }some{ }\begin{math}\mathnormal{q} \in \Gamma_{\mathnormal{c}}\end{math}{ }gives{ }inverse{ }frame{ }lengths{ }for{ }\begin{math}\mathnormal{q}^{-1}\mathnormal{y}\end{math}{ }at{ }most{ }\begin{math}\mathnormal{b}^{60\mathnormal{n}+27}\operatorname{size}(\mathnormal{y}_{\mathnormal{v}})\end{math},{ }using{ }\begin{math}\|(\mathnormal{u}_{\mathnormal{v}}\mathnormal{y}_{\mathnormal{v}})^{-1}\| = \|\mathnormal{u}_{\mathnormal{v}}\mathnormal{y}_{\mathnormal{v}}\|\end{math}.
Let{ }\begin{math}\mathcal{T}_{\mathnormal{c}}(\mathnormal{y})\end{math}{ }consist{ }of{ }the{ }left{ }\begin{math}\Gamma_{\mathnormal{c}}^{0}\end{math}-cosets{ }of{ }\begin{math}\mathnormal{t} \in \Gamma_{\mathnormal{c}}\end{math}{ }satisfying{ }these{ }bounds{ }at{ }\begin{math}ty\end{math},{ }with{ }\begin{math}\Gamma_{\mathnormal{c}}^{0} = \Gamma_{\mathnormal{c}} \cap \mathnormal{U}^{0}\end{math}.{ }This{ }set{ }is{ }nonempty{ }and{ }finite.{ }Indeed{ }multiplication{ }back{ }by{ }each{ }\begin{math}\mathnormal{y}_{\mathnormal{v}}\end{math}{ }bounds{ }the{ }integral{ }frame{ }coefficients{ }at{ }every{ }embedding,{ }and{ }equal{ }frames{ }give{ }the{ }same{ }coset.{ }Set
\begin{displaymath}
 \omega_{\mathnormal{c}}(\mathnormal{y}) = \mathbf1_{[1] \in \mathcal{T}_{\mathnormal{c}}(\mathnormal{y})}/|\mathcal{T}_{\mathnormal{c}}(\mathnormal{y})|,\qquad
 \beta_{\mathnormal{c}} = \mathnormal{p}_{\mathnormal{c}}\omega_{\mathnormal{c}} ,
\end{displaymath}
where{ }\begin{math}\mathnormal{p}_{\mathnormal{c}}\end{math}{ }is{ }a{ }fundamental-section{ }indicator{ }for{ }the{ }discrete{ }left{ }\begin{math}\Gamma_{\mathnormal{c}}^{0}\end{math}-action.{ }Right{ }translation{ }of{ }the{ }coset{ }list{ }shows{ }the{ }sum{ }of{ }\begin{math}\omega_{\mathnormal{c}}(ty)\end{math}{ }over{ }the{ }cosets{ }is{ }one.{ }It{ }is{ }invariant{ }under{ }\begin{math}\mathnormal{U}^{0}\mathnormal{H}\end{math}{ }on{ }the{ }left{ }because{ }the{ }frame{ }is{ }fixed.{ }Summing{ }within{ }each{ }coset{ }proves{ }\begin{math}\sum_{\Gamma_{\mathnormal{c}}}\beta_{\mathnormal{c}}(ty) = 1\end{math}.{ }On{ }the{ }radial{ }cut,{ }a{ }nonzero{ }weight{ }forces{ }frame{ }length{ }at{ }most{ }\begin{math}\mathnormal{b}^{66\mathnormal{n}+29} \leq \mathnormal{B}\end{math}.

Two{ }boxed{ }rational{ }frames{ }in{ }the{ }same{ }count{ }are{ }separated{ }in{ }the{ }product{ }supremum{ }norm{ }by{ }\begin{math}(NB)^{-1}\end{math}.{ }To{ }prove{ }this,{ }compare{ }\begin{math}\mathcal{F}\end{math}{ }and{ }\begin{math}\gamma\mathcal{F}\end{math}{ }after{ }applying{ }the{ }same{ }\begin{math}\mathnormal{y}^{-1}\end{math}.{ }If{ }the{ }distance{ }is{ }smaller,{ }the{ }differences{ }of{ }all{ }pairings{ }with{ }\begin{math}\mathcal{F}\end{math}{ }have{ }conjugates{ }of{ }modulus{ }\begin{math}< 1\end{math}{ }after{ }undoing{ }the{ }scales,{ }since{ }\begin{math}1/|\mathnormal{s}_{vi}\mathnormal{s}_{vh}|\leq \mathnormal{N}\end{math}.{ }These{ }differences{ }are{ }integral{ }by{ }the{ }integral{ }chart.{ }They{ }vanish{ }by{ }the{ }algebraic{ }norm.{ }Thus{ }dual{ }and{ }marked{ }coordinates{ }agree.{ }The{ }positive{ }middle{ }differences{ }vanish{ }by{ }the{ }preserved{ }internal{ }norms,{ }so{ }only{ }isotropic{ }coordinates{ }remain.{ }Read{ }these{ }from{ }the{ }last{ }upwards{ }using{ }a{ }translate{ }\begin{math}\|uy\|\leq \theta\end{math}.{ }Each{ }rational{ }difference{ }has{ }conjugate{ }magnitudes{ }at{ }most{ }\begin{math}\mathnormal{b}^{23\mathnormal{a}+6\mathnormal{n}+2}\end{math}{ }times{ }the{ }distance,{ }strictly{ }less{ }than{ }one.{ }Integrality{ }again{ }gives{ }zero.

For{ }centres{ }of{ }differences{ }in{ }a{ }real{ }subspace{ }of{ }dimension{ }\begin{math}\mathnormal{D}'\end{math}{ }the{ }disjoint{ }radius{ }\begin{math}(2NB)^{-1}\end{math}{ }balls{ }lie{ }in{ }a{ }ball{ }of{ }radius{ }\begin{math}2\mathnormal{B}+(2NB)^{-1}\end{math}.{ }This{ }gives{ }\begin{math}(1+4NB^{2})^{\mathnormal{D}'} \leq \mathnormal{b}^{6\mathnormal{n}^{2}\mathnormal{D}'}\end{math}.{ }Equal{ }frames{ }in{ }the{ }same{ }residue{ }give{ }one{ }class{ }by{ }freeness.{ }Indeed{ }the{ }relative{ }isometry{ }fixes{ }the{ }frame,{ }its{ }definite{ }component{ }identifies{ }the{ }two{ }class{ }representatives{ }and{ }belongs{ }to{ }a{ }finite{ }group{ }in{ }a{ }torsion-free{ }principal{ }subgroup,{ }hence{ }is{ }trivial.{ }The{ }rest{ }lies{ }in{ }the{ }frame-fixing{ }class{ }unipotent.{ }For{ }a{ }right{ }shift{ }\begin{math}\mathnormal{x}_{0}\end{math},{ }group{ }by{ }right{ }\begin{math}\Gamma_{\mathnormal{c}'}\end{math}-orbits,{ }sum{ }the{ }unshifted{ }weights{ }to{ }at{ }most{ }one{ }per{ }orbit{ }and{ }choose{ }the{ }boxed{ }representative{ }at{ }the{ }shifted{ }argument.{ }Taking{ }\begin{math}\mathnormal{D}'\leq2rnf\end{math}{ }gives{ }a{ }total{ }weight{ }\begin{math}\leq \mathnormal{b}^{12rn^{3}\mathnormal{f}}\end{math}{ }for{ }each{ }source,{ }residue,{ }real{ }argument{ }and{ }shift.

Let{ }\begin{math}\mathnormal{M}_{\mathnormal{v}},\mu_{\mathnormal{v}}\end{math}{ }be{ }the{ }majorant{ }and{ }its{ }measure{ }in{ }the{ }radial{ }majorant{ }of{ }Calculation~D.4.3.{ }Where{ }all
components{ }agree{ }the{ }two{ }tensors{ }cancel{ }in{ }the{ }difference.{ }On{ }the
remaining{ }set,{ }the discarded-tail majorant bound{ }bounds{ }the{ }error{ }by
\begin{math}2\mathnormal{b}^{-3\mathnormal{r}^{3}\mathnormal{f}}\mathnormal{M}(\mathnormal{y})\mathnormal{M}(\gamma^{-1}\mathnormal{y})\end{math},{ }\begin{math}\mathnormal{M} = \prod \mathnormal{M}_{\mathnormal{v}}\end{math}.{ }Integrate{ }the{ }shifted{ }count{ }against{ }\begin{math}\prod\mu_{\mathnormal{v}}\end{math},{ }then{ }unfold{ }\begin{math}\beta_{\mathnormal{c}} \mathnormal{M}\end{math}{ }on{ }the{ }first{ }argument.{ }Since{ }\begin{math}\mu_{\mathnormal{v}}(\mathnormal{G})\int \mathnormal{M}_{\mathnormal{v}} \leq \mathnormal{b}^{2\mathnormal{r}^{3}}\mathnormal{d}_{\mathnormal{v}}\end{math},{ }\begin{math}\mathnormal{d}_{\mathnormal{B}} = \prod \mathnormal{d}_{\mathnormal{v}}\end{math},{ }this{ }gives
\[
 \NumberedFormula{\sum_{\mathnormal{c}'}\|\mathcal{A}(\mathnormal{c},\mathnormal{s},\mathnormal{c}')-\mathcal{A}^{\flat}(\mathnormal{c},\mathnormal{s},\mathnormal{c}')\|_{\mathrm{HS}}
 \leq2\nu \mathnormal{d}_{\mathnormal{B}} \mathnormal{b}^{(12rn^{3}-\mathnormal{r}^{3})\mathnormal{f}} \leq \tfrac{1}{2}\nu \mathnormal{b}^{-\mathnormal{k}^{3} \mathnormal{f}}.}\tag{D.27}
\]
This{ }also{ }bounds{ }the{ }sum{ }of{ }the{ }integrated{ }absolute{ }errors,{ }before{ }taking{ }block{ }norms.{ }Here{ }\begin{math}\mathnormal{d}_{\mathnormal{B}} \leq \mathnormal{b}^{2kf}\end{math}{ }and{ }\begin{math}12rn^{3}+2\mathnormal{k}+2 = \mathnormal{o}(\mathnormal{r}^{2}) \leq \mathnormal{r}^{3}-\mathnormal{k}^{3}\end{math}{ }eventually.{ }Square,{ }sum{ }over{ }at{ }most{ }\begin{math}\mathnormal{b}^{23\mathnormal{r}^{2} \mathnormal{f}}\end{math}{ }residues{ }and{ }\begin{math}|\mathrm{Cl}|\leq \mathnormal{D}\end{math}{ }source{ }classes,{ }and{ }divide{ }by{ }\begin{math}\nu^{2}\end{math}.{ }As{ }\begin{math}2\mathnormal{k}^{3}-23\mathnormal{r}^{2}\geq40\end{math},{ }the{ }result{ }is{ }(D.27),{ }with{ }the{ }same{ }bound{ }for{ }any{ }restriction{ }of{ }the{ }terms.

\arithmeticsubsection{Tube volume, a section and a pointwise convolution bound}
Use{ }normalized{ }real{ }blocks{ }\begin{math}(\mathnormal{e},\mathnormal{X}_{0},\mathnormal{z},\mathnormal{e}^{*})\end{math}.{ }The{ }frame{ }stabilizer{ }is{ }\begin{math}\mathnormal{U}^{0} \mathnormal{H}\end{math}.{ }Coordinates{ }\begin{math}(\mathnormal{A},\mathnormal{S})\end{math}{ }of{ }\begin{math}\mathnormal{U}^{0}\end{math}{ }are{ }a{ }complex{ }\begin{math}\mathnormal{a} \times \mathnormal{k}\end{math}{ }matrix{ }and{ }a{ }skew{ }Hermitian{ }\begin{math}\mathnormal{a} \times \mathnormal{a}\end{math}{ }matrix.{ }The{ }top{ }right{ }block{ }is{ }\begin{math}\mathnormal{S}-AA^{*}/2\end{math}{ }and{ }the{ }product{ }has{ }central{ }correction{ }\begin{math}(BA^{*}-AB^{*})/2\end{math}.{ }The{ }translation{ }Jacobian{ }is{ }one.{ }Passing{ }from{ }two{ }off-diagonal{ }real{ }skew{ }coordinates{ }to{ }real{ }and{ }imaginary{ }entries{ }uses{ }the{ }orthogonal{ }matrix{ }with{ }rows{ }\begin{math}(1,-1)/\sqrt2,(1,1)/\sqrt2\end{math}.{ }The{ }diagonal{ }uses{ }imaginary{ }entries.{ }The{ }unitriangular{ }frame{ }action{ }\begin{math}\mathnormal{Q} = \left(\begin{smallmatrix}\mathnormal{q}&\mathnormal{v}\\0&1\end{smallmatrix}\right)\end{math}{ }acts{ }on{ }these{ }coordinates{ }by{ }\begin{math}(qA,qSq^{*})\end{math}.{ }Its{ }Jacobian{ }is{ }one.{ }The{ }free{ }top{ }right{ }entries{ }change{ }by{ }translation{ }and{ }multiplication{ }by{ }\begin{math}\mathnormal{q}^{-*}\end{math},{ }triangular{ }with{ }diagonal{ }one{ }in{ }descending{ }column{ }order.{ }Thus{ }\begin{math}du = dA\,dS\,dQ\end{math}{ }is{ }the{ }same{ }Haar{ }normalization{ }as{ }in{ }the{ }frame{ }integration.

Let{ }\begin{math}\ell(\mathnormal{u}) = \max(\|\mathnormal{A}\|,\|\mathnormal{S}\|^{1/2})\end{math}.{ }The{ }group{ }law{ }makes{ }\begin{math}\ell\end{math}{ }subadditive{ }and{ }invariant{ }under{ }inversion.{ }Dilations{ }\begin{math}(\mathnormal{A},\mathnormal{S}) \mapsto (tA,\mathnormal{t}^{2}\mathnormal{S})\end{math}{ }have{ }Jacobian{ }\begin{math}\mathnormal{t}^{\mathnormal{D}_{0}}\end{math}{ }with{ }\begin{math}\mathnormal{D}_{0} = 2\mathnormal{a}(\mathnormal{k}+\mathnormal{a}) \leq \mathnormal{r}^{2}\end{math}.{ }For{ }\begin{math}\mathnormal{T}\geq8\mathnormal{r}\end{math}{ }put{ }\begin{math}\Omega_{\mathnormal{T}} = \{\ell \leq \mathnormal{r}^{2}\mathnormal{T}^{2}\}\end{math}{ }and{ }\begin{math}\mathcal{A}_{\mathnormal{T}} = \Omega_{\mathnormal{T}}\{\|\mathnormal{y}\|\leq \mathnormal{T}\}\end{math}.{ }The{ }latter{ }lies{ }in{ }\begin{math}\{\|\mathnormal{y}\|\leq \mathnormal{T}^{9}\}\end{math}{ }by{ }the{ }displayed{ }top{ }right{ }block.{ }In{ }one{ }nonempty{ }\begin{math}\mathnormal{U}^{0}\end{math}-fibre,{ }two{ }factorizations{ }\begin{math}\mathnormal{u} \mathnormal{y} = \omega \mathnormal{z}\end{math}{ }and{ }\begin{math}\mathnormal{u}_{0} \mathnormal{y} = \omega_{0} \mathnormal{z}_{0}\end{math}{ }give{ }\begin{math}\mathnormal{u} \mathnormal{u}_{0}^{-1}\omega_{0} = \omega \mathnormal{z} \mathnormal{z}_{0}^{-1}\end{math}.{ }The{ }last{ }quotient{ }belongs{ }to{ }\begin{math}\mathnormal{U}^{0}\end{math}{ }and{ }has{ }norm{ }at{ }most{ }\begin{math}\mathnormal{T}^{2}\end{math},{ }thus{ }length{ }at{ }most{ }\begin{math}\mathnormal{T}^{2}\end{math}.{ }The{ }fibre{ }has{ }mass{ }at{ }most
\begin{displaymath}
 (1+1/\mathnormal{r}^{2})^{\mathnormal{D}_{0}}\operatorname{vol}\Omega_{\mathnormal{T}} \leq \mathnormal{T}\operatorname{vol}\Omega_{\mathnormal{T}} .
\end{displaymath}
A{ }useful{ }extension{ }follows{ }by{ }disintegrating{ }along{ }\begin{math}\mathnormal{U}^{0}\end{math}{ }and{ }then{ }along{ }the{ }upper{ }entries{ }of{ }\begin{math}\mathnormal{Q}\end{math}.{ }If{ }\begin{math}\Phi\geq0\end{math}{ }has{ }fibre{ }integral{ }at{ }most{ }\begin{math}\mathnormal{K}\end{math}{ }and{ }frame{ }changes{ }between{ }points{ }of{ }its{ }support{ }have{ }entries{ }\begin{math}\leq \mathnormal{R}_{*}\end{math},{ }\begin{math}\mathnormal{R}_{*}\geq1\end{math},{ }then{ }for{ }nonnegative{ }left{ }\begin{math}\mathnormal{U}\end{math}-invariant{ }\begin{math}\mathnormal{w}\end{math}
\begin{displaymath}
 \int \Phi \mathnormal{w} \leq \mathnormal{K}(2\mathnormal{R}_{*})^{2\mathnormal{n}^{2}}\int_{\mathnormal{U}\backslash \mathnormal{G}}\mathnormal{w} .
\end{displaymath}
Indeed{ }the{ }\begin{math}\mathnormal{n}(\mathnormal{n}-1)/2\end{math}{ }complex{ }entries{ }vary{ }over{ }discs{ }of{ }that{ }radius{ }after{ }choosing{ }one{ }origin{ }on{ }each{ }contributing{ }orbit.

Write{ }\begin{math}\mathnormal{Z} = \mathcal{F}^{*}\mathsf{J}\gamma\mathcal{F}\end{math}{ }in{ }the{ }normalized{ }frame{ }and{ }\begin{math}\mathnormal{G}_{\mathnormal{Z}} = |\det \mathnormal{Z}|^{2}-|\det \mathnormal{Z}_{\mathnormal{a}}|^{2}\end{math}.{ }A{ }nonsingular{ }paired{ }Gram{ }has{ }negative{ }index{ }\begin{math}\mathnormal{n}\end{math},{ }since{ }the{ }isotropic{ }subspace{ }in{ }the{ }perpendicular{ }of{ }the{ }negative{ }terminal{ }vector{ }has{ }dimension{ }\begin{math}\mathnormal{a}\end{math}{ }and{ }ambient{ }negative{ }index{ }is{ }\begin{math}\mathnormal{n}\end{math}.{ }Its{ }determinant{ }is{ }\begin{math}(-1)^{\mathnormal{n}}\mathnormal{G}_{\mathnormal{Z}}\end{math},{ }so{ }\begin{math}\mathnormal{G}_{\mathnormal{Z}} > 0\end{math}.{ }The{ }frame{ }box{ }of{ }radius{ }\begin{math}\rho = \mathnormal{B}\end{math}{ }gives{ }entries{ }\begin{math}\leq \rho^{2}\end{math}.{ }Put
\begin{displaymath}
 \mathnormal{M}_{2} = \rho^{9\mathnormal{n}}/\mathnormal{G}_{\mathnormal{Z}},\quad \mathnormal{P}_{2} = \mathnormal{M}_{2}^{9\mathnormal{n}},\quad \mathnormal{T} = \mathnormal{P}_{2}^{5},\quad
 \mathnormal{P} = \mathnormal{T}^{\mathnormal{n}},\quad \mathnormal{c}_{2} = \mathnormal{c}_{\mathnormal{G}}(\mathnormal{G}_{\mathnormal{Z}}/2)^{\mathnormal{k}-1}.
\end{displaymath}
Expansion{ }of{ }the{ }determinant{ }gives{ }\begin{math}\mathnormal{M}_{2} \geq \rho\end{math}{ }and{ }\begin{math}\mathnormal{G}_{\mathnormal{Z}} \geq \mathnormal{M}_{2}^{-1}\end{math}.{ }For{ }\begin{math}\|\mathnormal{Z}'-\mathnormal{Z}\| < \mathnormal{P}^{-6}\end{math}{ }the{ }change{ }of{ }a{ }minor{ }of{ }order{ }\begin{math}\mathnormal{j}\end{math}{ }is{ }at{ }most{ }\begin{math}\mathnormal{j} \mathnormal{M}_{2}^{3(\mathnormal{j}-1)}\mathnormal{P}^{-6}\end{math}{ }by{ }multilinearity,{ }so{ }\begin{math}\mathnormal{G}_{\mathnormal{Z}'} \geq \mathnormal{G}_{\mathnormal{Z}}/2\end{math}.{ }Cramer's{ }rule{ }or{ }singular{ }values{ }bound{ }\begin{math}\|\mathnormal{Z}'\|,\|\mathnormal{Z}'^{-1}\|,(1-|(\mathnormal{Z}'^{-1})_{nn}|^{2})^{-1/2}\end{math}{ }by{ }\begin{math}\mathnormal{P}_{2}\end{math}.{ }The{ }last{ }expression{ }is{ }\begin{math}|\det \mathnormal{Z}'|/\sqrt{\mathnormal{G}_{\mathnormal{Z}'}}\end{math}.

Here{ }is{ }the{ }section{ }used{ }for{ }differentiation.{ }With{ }\begin{math}\mathnormal{p}\end{math}{ }the{ }last-coordinate{ }projection{ }and{ }\begin{math}\mathnormal{p}_{0} = 1-\mathnormal{p}\end{math},{ }set
\begin{displaymath}
 \mathnormal{Q} = \mathnormal{Z}^{-1},\quad \mathnormal{A}(\mathnormal{Z}) = -\mathnormal{p}-\tfrac{1}{2}\mathnormal{p}_{0} \mathnormal{Q}^{*}pQ(1+\mathnormal{p}),\quad
 \Delta = \mathnormal{p}_{0}+\sqrt{1-|\mathnormal{Q}_{nn}|^{2}}\,\mathnormal{p} .
\end{displaymath}
Let{ }\begin{math}\mathcal{F}'\end{math}{ }consist{ }of{ }the{ }opposite{ }isotropic{ }vectors{ }and{ }one{ }positive{ }unit{ }vector.{ }The{ }isometry{ }\begin{math}\gamma_{\mathnormal{Z}}\end{math}{ }takes{ }the{ }two{ }frames{ }to
\begin{displaymath}
 \mathnormal{S} = (\mathcal{F} \mathnormal{A}(\mathnormal{Z})+\mathcal{F}'\Delta)\mathnormal{Z},\qquad
 \mathnormal{S}' = (\mathcal{F} \mathnormal{Q}^{*}-\mathnormal{S} \mathnormal{A}(\mathnormal{Z}^{*}))\Delta^{-1}.
\end{displaymath}
Using{ }the{ }three{ }original{ }Gram{ }blocks{ }\begin{math}-\mathnormal{p},\mathnormal{p}_{0},\mathnormal{p}\end{math}{ }yields{ }\begin{math}\mathnormal{S}^{*}\mathsf{J}\mathnormal{S} = -\mathnormal{p}\end{math},{ }\begin{math}\mathnormal{S}^{*}\mathsf{J}\mathnormal{S}' = \mathnormal{p}_{0}\end{math},{ }\begin{math}\mathnormal{S}'^{*}\mathsf{J}\mathnormal{S}' = \mathnormal{p}\end{math},{ }and{ }\begin{math}\mathcal{F}^{*}\mathsf{J}\mathnormal{S} = \mathnormal{Z}\end{math}.{ }Extend{ }by{ }the{ }identity{ }on{ }the{ }remaining{ }positive{ }space.{ }For{ }\begin{math}\mathnormal{Z}'\end{math}{ }in{ }the{ }ball,{ }bounding{ }each{ }of{ }the{ }three{ }norms{ }above{ }by{ }\begin{math}\mathnormal{P}\end{math}{ }gives{ }\begin{math}\|\mathnormal{A}\|\leq2\mathnormal{P}^{2},\|\mathnormal{S}\|\leq3\mathnormal{P}^{3},\|\gamma_{\mathnormal{Z}'}\|\leq \mathnormal{P}^{12}\end{math}.{ }Differentiating{ }\begin{math}\mathnormal{Q}\end{math}{ }gives{ }\begin{math}-\mathnormal{Q}(dZ)\mathnormal{Q}\end{math},{ }and{ }the{ }square{ }root{ }and{ }its{ }inverse{ }have{ }coordinate{ }derivatives{ }bounded{ }by{ }\begin{math}\mathnormal{P}^{3}\end{math}{ }and{ }\begin{math}\mathnormal{P}^{5}\end{math}.{ }Thus{ }\begin{math}\|dA\|\leq2\mathnormal{P}^{3},\|dS\|\leq6\mathnormal{P}^{4}\end{math}{ }and{ }\begin{math}\|\mathnormal{d}\gamma_{\mathnormal{Z}'}\|\leq4\mathnormal{P}^{18}\end{math}{ }by{ }the{ }product{ }rule.

The{ }two{ }pairs{ }with{ }the{ }same{ }Gram{ }extend{ }by{ }a{ }unitary{ }map{ }on{ }their{ }positive{ }complements,{ }giving{ }\begin{math}\gamma = \mathnormal{s}_{1}\gamma_{\mathnormal{Z}}\mathnormal{s}_{2}^{-1}\end{math},{ }\begin{math}\mathnormal{s}_{\mathnormal{i}} \in \mathnormal{U}^{0}\mathnormal{H}\end{math}.{ }Take{ }\begin{math}\mathnormal{t} = \mathnormal{s}_{2}(vh)^{-1}\end{math}{ }with{ }\begin{math}\mathnormal{v},\mathnormal{h}\end{math}{ }independently{ }uniform{ }on{ }\begin{math}\Omega_{\mathnormal{T}},\mathnormal{H}\end{math}.{ }If{ }\begin{math}\mathnormal{y}\end{math}{ }has{ }bounded{ }inverse{ }frame{ }\begin{math}\leq \rho\end{math}{ }and{ }\begin{math}\operatorname{size}(\gamma ty) \leq \rho\end{math},{ }set{ }\begin{math}\mathnormal{y}_{0} = (vh)^{-1}\mathnormal{y}\end{math}{ }and{ }choose{ }\begin{math}\mathnormal{u}\end{math}{ }with{ }\begin{math}\|\mathnormal{u}\gamma_{\mathnormal{Z}} \mathnormal{y}_{0}\|\leq \rho\end{math}.{ }For{ }\begin{math}\mathnormal{u}^{-1}\mathcal{F} = \mathcal{F} \mathnormal{C}'\end{math}{ }the{ }new{ }pairing{ }is{ }\begin{math}\mathnormal{Z}' = (\mathnormal{C}')^{*} \mathnormal{Z}\end{math},{ }which{ }preserves{ }all{ }leading{ }determinants.{ }Its{ }entries{ }have{ }modulus{ }\begin{math}\leq \rho^{2}\end{math}{ }by{ }pairing{ }the{ }frames{ }at{ }\begin{math}\mathnormal{y}_{0}\end{math}{ }and{ }\begin{math}\mathnormal{u}\gamma_{\mathnormal{Z}} \mathnormal{y}_{0}\end{math}.{ }The{ }original{ }inverse{ }bound{ }\begin{math}\mathnormal{P}_{2}\end{math}{ }therefore{ }holds{ }also{ }here.{ }In
\begin{displaymath}
 \mathnormal{y}_{0}^{-1}\gamma_{\mathnormal{Z}}^{-1}\mathcal{F}(\mathnormal{Z}^{*})^{-1}
 = (\mathnormal{u}\gamma_{\mathnormal{Z}} \mathnormal{y}_{0})^{-1}\mathcal{F}((\mathnormal{Z}')^{*})^{-1}
 = \mathnormal{y}_{0}^{-1}(\mathcal{F} \mathnormal{A}(\mathnormal{Z}^{*})+\mathcal{F}'\Delta)
\end{displaymath}
the{ }first{ }\begin{math}\mathnormal{a}\end{math}{ }columns{ }of{ }\begin{math}\Delta\end{math}{ }are{ }unscaled.{ }The{ }dual{ }isotropic{ }columns{ }have{ }length{ }at{ }most{ }\begin{math}\mathnormal{M}_{2}\mathnormal{P}_{2}+2\sqrt{\mathnormal{n}} \mathnormal{M}_{2}\mathnormal{P}_{2}^{2} \leq \mathnormal{P}_{2}^{3}\end{math}.{ }On{ }the{ }negative{ }orthonormal{ }basis{ }\begin{math}(\mathnormal{e}_{\mathnormal{i}}-\mathnormal{e}_{\mathnormal{i}}^{*})/\sqrt2,\mathnormal{z}\end{math}{ }this{ }bounds{ }the{ }restricted{ }norm{ }by{ }\begin{math}2\sqrt{\mathnormal{n}} \mathnormal{P}_{2}^{3}\end{math}.{ }For{ }a{ }\begin{math}\mathsf{J}\end{math}-unitary{ }\begin{math}\mathnormal{Y}\end{math},{ }\begin{math}YY^{*} = \mathsf{J}+2YP_{-}\mathnormal{Y}^{*}\end{math},{ }so{ }\begin{math}\|\mathnormal{Y}\|^{2}\leq1+2\|\mathnormal{Y}|_{-}\|^{2}\end{math}.{ }Hence{ }\begin{math}\|\mathnormal{v}^{-1}\mathnormal{y}\| = \|\mathnormal{y}_{0}^{-1}\|\leq \mathnormal{T}\end{math},{ }proving{ }\begin{math}\mathnormal{y} \in \mathcal{A}_{\mathnormal{T}}\end{math}.

For{ }\begin{math}\psi\end{math}{ }supported{ }in{ }\begin{math}\{\|\mathnormal{y}\|\leq \mathnormal{P}^{20}\}\end{math}{ }consider{ }\begin{math}\mathnormal{F}(\mathnormal{g}) = \int\psi(\mathnormal{y})\mathnormal{W}(gy)\,dy\end{math}.{ }Evaluate{ }at{ }\begin{math}\mathnormal{g} = \gamma_{\mathnormal{Z}}(vh)^{-1}\end{math}{ }with{ }\begin{math}\mathnormal{v} \in \mathnormal{V}_{\mathnormal{P}} = \mathnormal{U}^{0} \cap \{\|\mathnormal{v}\|\leq \mathnormal{P}^{20}\}\end{math}.{ }Use{ }a{ }cube{ }of{ }side{ }\begin{math}\mathnormal{P}^{-8}\end{math}{ }in{ }the{ }\begin{math}2\mathnormal{n}^{2}\end{math}{ }coordinates{ }of{ }\begin{math}\mathnormal{Z}\end{math},{ }within{ }the{ }above{ }ball.{ }For{ }a{ }derivative,{ }\begin{math}\|\mathnormal{g}^{-1}\partial g\|\leq4\mathnormal{P}^{70}\end{math}.{ }In{ }each{ }entry{ }of{ }\begin{math}\mathnormal{y}^{-1}(\mathnormal{g}^{-1}\partial g)\mathnormal{y}\end{math}{ }absorb{ }\begin{math}(\mathnormal{y}^{-1})_{ij}\mathnormal{y}_{hl}/\mathnormal{P}^{40}\end{math}{ }into{ }the{ }test,{ }preserving{ }the{ }\begin{math}\mathnormal{L}^{2}\end{math}{ }bound.{ }Each{ }derivative{ }is{ }a{ }sum{ }of{ }at{ }most{ }\begin{math}\mathnormal{r}^{4}\end{math}{ }convolutions{ }with{ }a{ }word{ }one{ }longer,{ }coefficients{ }bounded{ }by{ }\begin{math}\mathnormal{P}^{112}\end{math}.{ }Reapply{ }this{ }at{ }each{ }point{ }to{ }each{ }member,{ }without{ }differentiating{ }the{ }coefficients{ }of{ }the{ }previous{ }inequality.{ }The{ }interval{ }estimate
\begin{displaymath}
 \|\mathnormal{F}(0)\|^{2} \leq 2\epsilon^{-1}\int_{0}^{\epsilon}\|\mathnormal{F}\|^{2}+
  2\epsilon\int_{0}^{\epsilon}\|\mathnormal{F}'\|^{2},\qquad \epsilon = \mathnormal{P}^{-8}
\end{displaymath}
follows{ }by{ }integrating{ }the{ }fundamental{ }theorem{ }and{ }Cauchy-Schwarz.{ }It{ }costs{ }at{ }most{ }\begin{math}2\mathnormal{P}^{8}(1+\mathnormal{r}^{8}\mathnormal{P}^{224}) \leq \mathnormal{P}^{241}\end{math}{ }per{ }direction.

One{ }can{ }organize{ }this{ }iteration{ }using{ }a{ }fixed{ }finite{ }family{ }of
convolutions.{ }Its{ }members{ }have{ }a{ }right{ }word{ }of{ }length{ }\begin{math}\mathnormal{j}\end{math}{ }applied
to{ }\begin{math}\mathnormal{W}\end{math},{ }and{ }a{ }test{ }obtained{ }from{ }\begin{math}\psi\end{math}{ }by{ }multiplying{ }\begin{math}\mathnormal{j}\end{math}{ }factors
of{ }the{ }form{ }\begin{math}(\mathnormal{y}^{-1})_{ab}\mathnormal{y}_{cd}/\mathnormal{P}^{40}\end{math}.{ }Each{ }factor{ }has{ }modulus
at{ }most{ }one{ }on{ }the{ }support{ }of{ }\begin{math}\psi\end{math},{ }since{ }inversion{ }preserves
the{ }operator{ }norm{ }in{ }this{ }unitary{ }group.{ }Differentiating{ }any
member{ }once{ }appends{ }one{ }such{ }factor{ }and{ }one{ }right{ }derivative.
At{ }each{ }point{ }its{ }squared{ }derivative{ }is{ }bounded{ }by{ }the{ }sum{ }of
the{ }squared{ }absolute{ }values{ }of{ }the{ }new{ }members{ }with{ }the{ }displayed
coefficient{ }bound.{ }Apply{ }the{ }one-dimensional{ }interval{ }inequality
to{ }these{ }members{ }in{ }the{ }next{ }coordinate.{ }The{ }coefficients{ }from
an{ }earlier{ }pointwise{ }inequality{ }have{ }already{ }been{ }replaced{ }by
their{ }constant{ }bounds{ }and{ }are{ }never{ }differentiated.{ }After{ }the
\begin{math}2\mathnormal{n}^{2}\end{math}{ }coordinates,{ }all{ }tests{ }still{ }have{ }norm{ }at{ }most
\begin{math}\|\psi\|_{2}\end{math}{ }and{ }all{ }right{ }words{ }have{ }length{ }at{ }most{ }\begin{math}2\mathnormal{n}^{2}\end{math}.
The{ }real{ }derivative{ }cost{ }\begin{math}\mathnormal{b}^{5}\end{math}{ }per{ }letter{ }is{ }absorbed{ }by{ }the
factor{ }\begin{math}\mathnormal{P}^{4\mathnormal{n}^{2}}\end{math}{ }below{ }because{ }\begin{math}\mathnormal{P} \geq \mathnormal{B}^{45\mathnormal{n}^{2}}\end{math}.

Use{ }the{ }Gram{ }density{ }\begin{math}\mathnormal{c}_{\mathnormal{G}} \mathnormal{G}_{\mathnormal{Z}'}^{\mathnormal{k}-1}\end{math}{ }with{ }unit-mass{ }left{ }fibre{ }weight{ }\begin{math}\mathnormal{e}^{-\|\mathnormal{g}\|}/\int_{\mathnormal{U}^{0}}\mathnormal{e}^{-\|ug\|}\,du\end{math},{ }finite{ }by{ }the{ }polynomial{ }growth{ }just{ }proved.{ }The{ }convolution{ }norm{ }is{ }invariant{ }under{ }\begin{math}\mathnormal{U}^{0}\mathnormal{H}\end{math}.{ }The{ }left{ }compact{ }variable{ }therefore{ }drops{ }out{ }even{ }in{ }the{ }lower{ }bound{ }by{ }the{ }infimum{ }over{ }that{ }variable.{ }Restricting{ }the{ }Gram{ }to{ }the{ }small{ }ball{ }gives{ }\begin{math}\mathnormal{K} = 1,\mathnormal{R}_{*} = \mathnormal{P}^{2}\end{math}{ }in{ }the{ }unfolding{ }inequality,{ }by{ }taking{ }the{ }quotient{ }of{ }the{ }two{ }Gram{ }matrices.{ }The{ }right-word{ }Schur{ }estimate{ }from{ }the{ }real{ }Bessel{ }calculation{ }gives{ }cost{ }\begin{math}\mathnormal{P}^{4\mathnormal{n}^{2}}\mathnormal{d}_{\mathnormal{v}}/\deg_{\mathnormal{v}}\end{math}{ }for{ }words{ }of{ }length{ }\begin{math}\leq2\mathnormal{n}^{2}\end{math}.{ }Combining{ }gives
\begin{displaymath}
 \mathnormal{c}_{2}\int_{\mathnormal{H}}\int_{\mathnormal{V}_{\mathnormal{P}}}\|\mathnormal{F}(\gamma_{\mathnormal{Z}}(vh)^{-1})\|^{2}\,dv\,dh
 \leq \mathnormal{P}^{2000\mathnormal{n}^{2}}(\mathnormal{d}_{\mathnormal{v}}/\deg_{\mathnormal{v}})\|\psi\|_{2}^{2} .
\end{displaymath}
Apply{ }this{ }to{ }each{ }conjugated{ }column{ }times{ }\begin{math}\mathbf1_{\mathcal{A}_{\mathnormal{T}}}\phi\end{math}{ }and{ }average{ }in{ }\begin{math}\Omega_{\mathnormal{T}},\mathnormal{H}\end{math}.{ }The{ }outer{ }unitary{ }factors{ }preserve{ }the{ }Hilbert-Schmidt{ }norm.{ }The{ }squared{ }norm{ }of{ }\begin{math}\int_{\mathcal{A}_{\mathnormal{T}}}\phi(\mathnormal{y})\mathnormal{W}(\gamma ty)\mathnormal{W}(ty)^{*}dy\end{math}{ }in{ }expectation{ }is{ }bounded{ }by{ }\begin{math}\int|\phi|^{2}\,\mathnormal{d}\nu_{2}\end{math},{ }where
\begin{displaymath}
 \mathnormal{d}\nu_{2} = \frac{\mathnormal{P}^{2000\mathnormal{n}^{2}}\mathnormal{d}_{\mathnormal{v}}}{\deg_{\mathnormal{v}} \mathnormal{c}_{2}\operatorname{vol}\Omega_{\mathnormal{T}}}
 \mathbf1_{\mathcal{A}_{\mathnormal{T}}}\|\mathnormal{W}(\mathnormal{y})\|^{2}dy .
\end{displaymath}
The{ }tube{ }estimate{ }and{ }unfolding{ }with{ }\begin{math}\mathnormal{K} = \mathnormal{T}\operatorname{vol}\Omega_{\mathnormal{T}}\end{math},{ }\begin{math}\mathnormal{R}_{*} = \mathnormal{P}^{40}\end{math}{ }cancel{ }the{ }volume.{ }Since{ }\begin{math}\mathnormal{P} = \mathnormal{M}_{2}^{45\mathnormal{n}^{2}}\end{math},{ }the{ }resulting{ }mass{ }is{ }at{ }most
\begin{displaymath}
 \mathnormal{M}_{\mathnormal{v}} = \left(\frac{\mathnormal{B}^{9\mathnormal{n}}}{\mathnormal{G}_{\mathnormal{Z}}}\right)^{10^{5} \mathnormal{n}^{4}}
 \frac{\mathnormal{d}_{\mathnormal{v}}^{2}}{\deg_{\mathnormal{v}} \mathnormal{c}_{\mathnormal{G}}(\mathnormal{G}_{\mathnormal{Z}}/2)^{\mathnormal{k}-1}} .
\end{displaymath}
Indeed{ }the{ }exponent{ }before{ }rounding{ }is{ }at{ }most{ }\begin{math}93600\mathnormal{n}^{4}+2\mathnormal{n}^{2}+45\mathnormal{n}\end{math}.{ }The{ }input{ }from{ }the{ }open{ }integration{ }here{ }is{ }its{ }real{ }Gram{ }density{ }in{ }precisely{ }these{ }Haar{ }measures.

\arithmeticsubsection{Integral frame translations and the small-discriminant bound}
Now{ }\begin{math}\mathnormal{Z}\end{math}{ }is{ }rational{ }again.{ }For{ }fixed{ }level{ }\begin{math}\mathnormal{j}\end{math}{ }put{ }\begin{math}\mathnormal{d} = \min(\mathnormal{j},\mathnormal{a})\end{math},{ }\begin{math}\varepsilon' = \mathnormal{j}-\mathnormal{d}\end{math},{ }\begin{math}\mathnormal{X}_{\gamma} = \prod_{\mathnormal{v}}|\Phi_{\mathnormal{v}}(\delta)|\end{math},
\begin{displaymath}
 \mathnormal{D}_{\mathnormal{j}} = |\mathrm{N}_{\mathnormal{E}/\mathbb{Q}}\det \mathnormal{Z}_{\mathnormal{j}}|/\mathnormal{N}^{2\mathnormal{f}\varepsilon'},\qquad
 \mathnormal{B}_{\mathnormal{j}} = \frac{\max(\mathnormal{X}_{\gamma},\mathnormal{N}^{\mathnormal{f}}\mathnormal{D}_{\mathnormal{j}})}{\mathnormal{I}_{\mathnormal{j}}(\gamma)\mathnormal{I}_{\mathnormal{j}}(\gamma^{-1})}.
\end{displaymath}
Here{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}\end{math}{ }is{ }the{ }index{ }of{ }the{ }integral{ }finite{ }span{ }\begin{math}\mathnormal{R}_{\mathnormal{j}}\end{math}{ }of{ }the{ }first{ }\begin{math}\mathnormal{d}\end{math}{ }adjoint{ }rows{ }of{ }\begin{math}\mathnormal{Z}\end{math}{ }in{ }the{ }span{ }\begin{math}\mathnormal{R}_{\mathnormal{a}}\end{math}{ }for{ }all{ }isotropic{ }rows.{ }The{ }notation{ }suppresses{ }the{ }two{ }class{ }representatives.{ }The{ }matrices{ }use{ }the{ }convention{ }\begin{math}\mathcal{F}^{*} \mathnormal{h}\gamma\mathcal{F}\end{math}.{ }For{ }a{ }nonzero{ }residue{ }amplitude{ }there{ }is{ }one{ }more{ }compatibility{ }test.{ }If{ }\begin{math}\bar{\mathnormal{u}} \mathnormal{s} = \mathnormal{s}\bar{\mathnormal{u}}'\end{math}{ }in{ }the{ }residue{ }group,{ }covariance{ }multiplies{ }that{ }very{ }block{ }by{ }the{ }quotient{ }of{ }the{ }two{ }phases.{ }Thus{ }unequal{ }phases{ }force{ }the{ }block{ }to{ }vanish.

Let{ }\begin{math}\mathnormal{Y}\end{math}{ }have{ }the{ }first{ }\begin{math}\mathnormal{j}\end{math}{ }rows{ }of{ }\begin{math}\mathnormal{Z}\end{math}{ }followed{ }by{ }the{ }remaining{ }identity{ }rows.{ }It{ }has{ }determinant{ }\begin{math}\det \mathnormal{Z}_{\mathnormal{j}}\end{math}.{ }For{ }\begin{math}\mathnormal{h} \geq \mathnormal{j}\end{math},{ }\begin{math}\gamma\mathcal{F} \mathnormal{Y}^{-1}\mathnormal{e}_{\mathnormal{h}}\end{math}{ }lies{ }in{ }the{ }first{ }augmented{ }span.{ }Indeed{ }the{ }shared{ }columns{ }have{ }invertible{ }triangular{ }trailing{ }coordinates,{ }which{ }can{ }be{ }reduced{ }to{ }the{ }trailing{ }unit{ }vectors.{ }Orthogonality{ }to{ }the{ }first{ }\begin{math}\mathnormal{j}\end{math}{ }isotropic{ }vectors{ }gives{ }the{ }other{ }\begin{math}\mathnormal{j}\end{math}{ }equations.{ }This{ }proves{ }also{ }that{ }the{ }isotropic{ }rows{ }have{ }rank{ }\begin{math}\mathnormal{d}\end{math}.{ }At{ }\begin{math}\mathnormal{j} = \mathnormal{n}\end{math}{ }use{ }the{ }last{ }column{ }separately.{ }The{ }vector{ }\begin{math}\gamma\mathcal{F} \mathnormal{Z}^{-1}\mathnormal{e}_{\mathnormal{a}}\end{math}{ }has{ }zero{ }dual-isotropic{ }block{ }and{ }\begin{math}\mathnormal{z}\end{math}-coordinate{ }\begin{math}-1/\mathnormal{N}\end{math}.{ }Its{ }positive{ }middle{ }squared{ }length{ }is{ }\begin{math}1/\mathnormal{N}-\mathnormal{N}|(\mathnormal{Z}^{-1})_{aa}|^{2}\leq1/\mathnormal{N}\end{math}.

For{ }two{ }terms{ }\begin{math}\mathnormal{p},\mathnormal{p}_{0}\end{math}{ }of{ }this{ }class{ }with{ }the{ }same{ }\begin{math}\mathnormal{Z}\end{math}{ }let{ }\begin{math}\mathnormal{D}_{\mathrm{mid}}\end{math}{ }be{ }the{ }positive{ }middle{ }difference.{ }Let{ }\begin{math}\xi\end{math}{ }consist{ }of{ }any{ }isotropic{ }rows{ }including{ }the{ }first{ }\begin{math}\mathnormal{d}\end{math}.{ }Suppose{ }in{ }the{ }class{ }chart{ }\begin{math}\mathnormal{C}\end{math}{ }one{ }has{ }\begin{math}\mathnormal{C} \mathnormal{D}_{\mathrm{mid}} = \mathnormal{g}(\mathnormal{A}_{0}\xi+\mathnormal{B}_{0}\mathnormal{Y})\end{math}{ }with{ }integral{ }adelic{ }matrices.{ }The{ }integral{ }intersection{ }of{ }the{ }image{ }of{ }\begin{math}\mathnormal{C}\end{math}{ }with{ }the{ }ambient{ }module{ }is{ }primitive{ }at{ }every{ }finite{ }place,{ }hence{ }admits{ }an{ }integral{ }retraction{ }by{ }elementary{ }divisors.{ }Apply{ }it{ }columnwise{ }to{ }\begin{math}\mathnormal{A}_{0},\mathnormal{B}_{0}\end{math}.{ }In{ }the{ }preimage{ }take{ }a{ }sufficiently{ }close{ }rational{ }matrix{ }\begin{math}\mathnormal{L}_{0}\end{math}{ }by{ }additive{ }approximation,{ }so{ }both{ }\begin{math}\mathnormal{L}_{0}\end{math}{ }and
\begin{math}\mathnormal{Q} = (\mathnormal{D}_{\mathrm{mid}}/\mathnormal{g}-\mathnormal{L}_{0}\xi)\mathnormal{Y}^{-1}\end{math}{ }have{ }columns{ }in{ }the{ }definite{ }class{ }lattice.{ }These{ }are{ }open{ }conditions{ }at{ }the{ }finite{ }adeles.{ }The{ }columns{ }of{ }\begin{math}\mathnormal{Q}\end{math}{ }for{ }\begin{math}\mathnormal{h} \geq \mathnormal{j}\end{math}{ }vanish{ }by{ }the{ }shared-column{ }identity.{ }When{ }\begin{math}\mathnormal{j} = \mathnormal{n}\end{math},{ }the{ }last{ }column{ }has{ }squared{ }length{ }at{ }most{ }\begin{math}4/(\mathnormal{g}^{2}\mathnormal{N}) < 1\end{math}{ }everywhere{ }because{ }\begin{math}\xi \mathnormal{Y}^{-1}\mathnormal{e}_{\mathnormal{a}} = 0\end{math}.{ }Since{ }its{ }Hermitian{ }square{ }is{ }an{ }algebraic{ }integer,{ }it{ }too{ }vanishes.{ }The{ }other{ }rows{ }of{ }\begin{math}\mathnormal{Y}\end{math}{ }used{ }by{ }\begin{math}\mathnormal{Q}\end{math}{ }are{ }in{ }\begin{math}\xi\end{math}.{ }Thus
\begin{displaymath}
 \mathnormal{D}_{\mathrm{mid}} = gL\xi
\end{displaymath}
with{ }all{ }columns{ }of{ }\begin{math}\mathnormal{L}\end{math}{ }in{ }the{ }definite{ }lattice.{ }The{ }marked{ }and{ }dual{ }rows{ }were{ }already{ }fixed{ }by{ }\begin{math}\mathnormal{Z}\end{math}.

Within{ }\begin{math}\Gamma_{\mathnormal{c}}^{0}\gamma\Gamma_{\mathnormal{c}'}^{0}\end{math}{ }the{ }first{ }unipotent{ }changes{ }each{ }adjoint{ }middle{ }row{ }by{ }an{ }element{ }of{ }\begin{math}gR_{\mathnormal{a}}\end{math},{ }while{ }the{ }second{ }fixes{ }the{ }frame.{ }Sorting{ }the{ }\begin{math}\mathnormal{k}+1\end{math}{ }rows{ }modulo{ }\begin{math}gR_{\mathnormal{j}}\end{math}{ }gives{ }at{ }most{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}^{\mathnormal{k}+1}\end{math}{ }classes.{ }For{ }each{ }such{ }class{ }take{ }a{ }base{ }term{ }and{ }apply{ }the{ }translation{ }result{ }with{ }just{ }the{ }first{ }\begin{math}\mathnormal{d}\end{math}{ }rows{ }and{ }\begin{math}\mathnormal{B}_{0} = 0\end{math}.{ }Terms{ }with{ }equal{ }\begin{math}\mathnormal{L}\end{math}{ }now{ }differ{ }only{ }in{ }the{ }isotropic{ }rows.

For{ }the{ }archimedean{ }estimate{ }use{ }normalized{ }frames{ }and{ }let{ }\begin{math}\mathnormal{F}_{-} = (1-\mathsf{J})\mathcal{F}\end{math},
\begin{math}\Delta(\mathnormal{y}) = |\det(\mathnormal{F}_{-}^{*}\mathnormal{y}^{-1}\mathcal{F})|\end{math}.{ }The{ }determinant{ }is{ }nonzero{ }since{ }a{ }nonpositive{ }frame{ }subspace{ }meets{ }the{ }positive{ }eigenspace{ }trivially.{ }Write{ }\begin{math}\iota\end{math}{ }for{ }the{ }first{ }\begin{math}\mathnormal{j}\end{math}{ }coordinates,{ }\begin{math}\mathnormal{F}_{\mathnormal{j}} = \mathcal{F}\iota\end{math},{ }\begin{math}\mathnormal{z}_{\mathnormal{j}} = \iota^{*} \mathnormal{Z}_{\mathnormal{v}}\iota\end{math},{ }and{ }use{ }a{ }moved{ }frame{ }\begin{math}\zeta\mathcal{F}\end{math}{ }with{ }the{ }given{ }pairing{ }\begin{math}\mathnormal{Z}_{\mathnormal{v}}\end{math}.{ }Define
\begin{displaymath}
 \mathnormal{B}_{0} = (\mathnormal{F}_{-}^{*}\mathnormal{y}^{-1}\mathcal{F})^{-1}\mathnormal{F}_{-}^{*}\mathnormal{y}^{-1},\qquad
 \mathnormal{t} = \zeta \mathnormal{F}_{\mathnormal{j}} \mathnormal{z}_{\mathnormal{j}}^{-1},\qquad \mathnormal{p} = \mathnormal{Z}_{\mathnormal{v}}\iota \mathnormal{z}_{\mathnormal{j}}^{-1}.
\end{displaymath}
The{ }first{ }\begin{math}\mathnormal{j}\end{math}{ }columns{ }of{ }\begin{math}\mathnormal{B}_{0}\zeta\mathcal{F}\end{math}{ }agree{ }with{ }those{ }of{ }\begin{math}\mathnormal{I}+(\mathnormal{B}_{0}tz_{\mathnormal{j}}-\iota)\mathnormal{p}^{*}\end{math},{ }since{ }\begin{math}\iota^{*}\mathnormal{p} = \mathnormal{I}\end{math}.{ }The{ }shared{ }columns{ }have{ }the{ }form{ }\begin{math}\mathcal{F} \mathnormal{x} = \zeta\mathcal{F} \mathnormal{x}'\end{math}{ }with{ }\begin{math}\mathnormal{p}^{*}\mathnormal{x} = 0\end{math}{ }by{ }orthogonality{ }to{ }the{ }first{ }\begin{math}\mathnormal{j}\end{math}{ }moved{ }isotropic{ }columns.{ }They{ }supply{ }the{ }other{ }columns{ }in{ }two{ }triangular{ }changes{ }of{ }basis{ }with{ }determinant{ }modulus{ }one.{ }Sylvester's{ }determinant{ }identity{ }therefore{ }gives
\begin{displaymath}
 \frac{\Delta(\zeta^{-1}\mathnormal{y})}{\Delta(\mathnormal{y})}
 = |\det \mathnormal{z}_{\mathnormal{j}}|\,|\det(\mathnormal{p}^{*}\mathnormal{B}_{0}\mathnormal{t})|.
\end{displaymath}
If{ }\begin{math}\mathnormal{j} = 0\end{math}{ }all{ }the{ }minors{ }here{ }are{ }empty.

Choose{ }\begin{math}\mathnormal{u}\end{math}{ }with{ }\begin{math}\|uy\|\leq \theta\end{math},{ }and{ }write{ }\begin{math}\mathnormal{T}\end{math}{ }for{ }\begin{math}\theta\end{math}{ }times{ }the{ }first{ }\begin{math}\mathnormal{j}\end{math}{ }frame{ }block{ }of{ }\begin{math}\mathnormal{u}\end{math}.{ }Set{ }\begin{math}\mathnormal{C} = \mathnormal{T} \mathnormal{p}^{*}\mathnormal{B}_{0}\end{math},{ }\begin{math}\mathnormal{D}' = Cy\end{math},{ }\begin{math}\mathnormal{Y}_{1} = \mathsf{J}tT^{*}-\mathnormal{C}^{*}\end{math},{ }\begin{math}\mathnormal{W}_{1} =\operatorname{pr}_{\mathnormal{X}_{0}}\mathnormal{Y}_{1}\end{math}{ }and{ }\begin{math}\Theta = -CtT^{*}\end{math}.{ }The{ }equality{ }\begin{math}\mathcal{F}^{*}\mathnormal{Y}_{1} = 0\end{math}{ }gives{ }\begin{math}\mathnormal{Y}_{1}^{*}\mathsf{J}\mathnormal{Y}_{1} = \mathnormal{W}_{1}^{*}\mathnormal{W}_{1}\end{math}.{ }The{ }rows{ }of{ }\begin{math}\mathnormal{D}'\end{math}{ }are{ }negative{ }eigencovectors{ }and{ }\begin{math}\mathnormal{D}'\end{math}{ }has{ }the{ }contractive{ }right{ }inverse{ }\begin{math}\theta^{-1}(uy)^{-1}\mathnormal{F}_{\mathnormal{j}}\end{math}.{ }Hence{ }\begin{math}\mathnormal{C}\mathsf{J}\mathnormal{C}^{*} = -\mathnormal{D}'\mathnormal{D}'^{*}\end{math}{ }and{ }\begin{math}\mathnormal{D}'\mathnormal{D}'^{*}\succeq \mathnormal{I}\end{math}.{ }Expansion{ }gives
\begin{displaymath}
 \Theta+\Theta^{*} = \mathnormal{W}_{1}^{*}\mathnormal{W}_{1}+\mathnormal{D}'\mathnormal{D}'^{*}-Tt^{*}\mathsf{J}tT^{*}\succeq \mathnormal{I}+\mathnormal{W}_{1}^{*}\mathnormal{W}_{1} .
\end{displaymath}
Conjugating{ }\begin{math}\Theta\end{math}{ }by{ }the{ }inverse{ }square{ }root{ }of{ }its{ }Hermitian{ }part{ }yields{ }\begin{math}\mathnormal{I}+iH'\end{math}{ }with{ }\begin{math}\mathnormal{H}'\end{math}{ }Hermitian,{ }of{ }determinant{ }modulus{ }at{ }least{ }one.{ }For{ }the{ }first{ }\begin{math}\mathnormal{d}\end{math}{ }coordinate{ }inclusion{ }\begin{math}\mathnormal{e}\end{math},{ }dropping{ }the{ }other{ }columns{ }can{ }only{ }decrease{ }the{ }positive{ }determinant.{ }Since{ }\begin{math}|\det \mathnormal{T}| = \theta^{\mathnormal{j}}\end{math},
\begin{displaymath}
 \frac{\Delta(\mathnormal{y})}{\Delta(\zeta^{-1}\mathnormal{y})}
 \leq \frac{(2\theta^{2})^{\mathnormal{j}}}{|\det \mathnormal{z}_{\mathnormal{j}}|\det(\mathnormal{I}+(\mathnormal{W}_{1}\mathnormal{e})^{*}(\mathnormal{W}_{1}\mathnormal{e}))}.
\end{displaymath}
If{ }the{ }positive{ }block{ }of{ }\begin{math}\zeta \mathnormal{F}_{\mathnormal{j}}\end{math}{ }is{ }\begin{math}\mathnormal{V}_{0}+AR \mathnormal{e}^{*}\mathnormal{z}_{\mathnormal{j}}\end{math},{ }then{ }\begin{math}\mathnormal{W}_{1}\mathnormal{e} = AR(\mathnormal{e}^{*}\mathnormal{T}^{*}\mathnormal{e})+\mathnormal{C}_{0}\end{math},{ }with{ }real{ }Jacobian{ }\begin{math}|\det \mathnormal{R}|^{2}\theta^{2\mathnormal{d}}\end{math}{ }per{ }row.{ }For{ }\begin{math}\mathnormal{H} > 0\end{math},{ }\begin{math}\mathnormal{q} > \mathnormal{d}\end{math},{ }a{ }change{ }\begin{math}\mathnormal{w} = \mathnormal{w}'\mathnormal{H}^{1/2}\end{math},{ }the{ }rank-one{ }determinant{ }lemma{ }and{ }radial{ }integration{ }give
\begin{displaymath}
 \int_{\mathbb{C}^{1 \times \mathnormal{d}}}\det(\mathnormal{H}+\mathnormal{w}^{*}\mathnormal{w})^{-\mathnormal{q}}\,dw
 = \pi^{\mathnormal{d}}\frac{\Gamma(\mathnormal{q}-\mathnormal{d})}{\Gamma(\mathnormal{q})}(\det \mathnormal{H})^{1-\mathnormal{q}}.
\end{displaymath}
In{ }fact{ }the{ }radial{ }integral{ }reduces{ }to{ }\begin{math}\pi^{\mathnormal{d}}\int_{0}^{\infty} \mathnormal{t}^{\mathnormal{d}-1}(1+\mathnormal{t})^{-\mathnormal{q}}dt/(\mathnormal{d}-1)!\end{math},{ }the{ }beta{ }integral.{ }This{ }also{ }proves{ }the{ }form{ }of [\bref{22}, { }Prop.~C.1] used{ }here.{ }Iterating{ }\begin{math}\mathnormal{q} = \mathnormal{k}+\mathnormal{n},\ldots,\mathnormal{n}+1\end{math}{ }bounds{ }each{ }row{ }factor{ }by{ }\begin{math}\pi^{\mathnormal{d}}/\mathnormal{d}!\end{math}.{ }The{ }\begin{math}(\mathnormal{k}+\mathnormal{n})\end{math}th{ }power{ }ratio{ }has{ }a{ }common{ }positive{ }majorant{ }\begin{math}\mathnormal{K}_{\mathnormal{v}}(\mathnormal{A})\end{math}{ }with
\[
 \NumberedFormula{\int \mathnormal{K}_{\mathnormal{v}}(\mathnormal{A})\,dA \leq
 \left(\frac{(2\theta^{2})^{\mathnormal{j}}}{|\det \mathnormal{z}_{\mathnormal{j}}|}\right)^{\mathnormal{k}+\mathnormal{n}}
 \left(\frac{\pi^{\mathnormal{d}}}{\mathnormal{d}!\,\theta^{2\mathnormal{d}}|\det \mathnormal{R}|^{2}}\right)^{\mathnormal{k}} .}\tag{D.28}
\]
For{ }\begin{math}\mathnormal{d} = 0\end{math}{ }the{ }matrix{ }parameter{ }has{ }measure{ }one.

Insert{ }\begin{math}\mathnormal{V}(\mathnormal{y},\mathnormal{z}) = \prod_{\mathnormal{v}}(\Delta(\mathnormal{y}_{\mathnormal{v}})/\Delta(\mathnormal{z}_{\mathnormal{v}}))^{\mathnormal{k}+\mathnormal{n}}\end{math}{ }into{ }the{ }first{ }squared{ }vector{ }integral{ }in{ }Cauchy-Schwarz{ }and{ }its{ }reciprocal{ }into{ }the{ }second.{ }Write{ }\begin{math}\mathnormal{S}(\mathnormal{p})\end{math}{ }for
\begin{displaymath}
 \int\beta_{\mathnormal{c}}^{0}(\mathnormal{y})\|\mathnormal{W}^{\flat}(\mathnormal{y})\|^{2}\beta_{\mathnormal{c}'}^{0}(\mathnormal{p}^{-1}\mathnormal{y})\mathnormal{V}(\mathnormal{y},\mathnormal{p}^{-1}\mathnormal{y})\,dy ,
 \qquad \beta_{\mathnormal{c}}^{0} = \mathbf1_{\mathrm{Box}}\beta_{\mathnormal{c}} .
\end{displaymath}
The{ }coefficient{ }multiplying{ }the{ }first{ }weight{ }and{ }norm{ }after{ }summing{ }over{ }\begin{math}\mathnormal{p}\end{math}{ }is{ }left{ }\begin{math}\Gamma_{\mathnormal{c}}^{0}\end{math}-invariant.{ }Disintegrate{ }along{ }\begin{math}\mathnormal{U}^{0}\end{math}.{ }The{ }section{ }\begin{math}\mathnormal{p}_{\mathnormal{c}}\end{math}{ }unfolds{ }to{ }\begin{math}\Gamma_{\mathnormal{c}}^{0}\backslash \mathnormal{U}^{0}_{\infty}\end{math},{ }whose{ }Haar{ }measure{ }is{ }right{ }invariant.{ }Thus{ }we{ }may{ }insert{ }right{ }shifts{ }in{ }this{ }fibre,{ }averaging{ }over{ }complex{ }entry{ }unit{ }discs{ }for{ }\begin{math}\mathnormal{x}_{\mathnormal{v}} \in \mathbb{C}^{\mathnormal{k} \times \mathnormal{d}}\end{math}.{ }The{ }volume{ }is{ }\begin{math}\pi^{kdf}\geq1\end{math}.{ }In{ }the{ }blocks{ }\begin{math}\mathnormal{X},\mathnormal{X}_{0},\mathnormal{X}^{*}\end{math}{ }take{ }the{ }shift
\begin{displaymath}
 \begin{pmatrix}\mathnormal{I}&\mathnormal{Q}&-QQ^{*}/2\\0&\mathnormal{I}&-\mathnormal{Q}^{*}\\0&0&\mathnormal{I}\end{pmatrix},
 \quad \mathnormal{Q} = \iota_{\mathnormal{a},\mathnormal{d}}(\mathnormal{x}_{\mathnormal{v}}\mathnormal{R}_{\mathnormal{v}})^{*},\qquad
 \mathnormal{R}_{\mathnormal{v}} =\operatorname{diag}_{\mathnormal{h} < \mathnormal{d}}(\pi \mathnormal{g}/(\mathnormal{b} \mathnormal{s}_{vh})).
\end{displaymath}
Here{ }\begin{math}\pi\end{math}{ }denotes{ }the{ }circular{ }constant.{ }Its{ }inverse{ }adds{ }\begin{math}\mathnormal{Q}^{*}\end{math}{ }times{ }the{ }dual{ }rows{ }to{ }the{ }positive{ }middle{ }block.{ }Since{ }the{ }rational{ }difference{ }there{ }is{ }\begin{math}gL\xi\end{math},{ }the{ }affine{ }variable{ }in{ }(D.28){ }becomes{ }\begin{math}\mathnormal{x}_{\mathnormal{v}}+(\mathnormal{b}/\pi)\Phi_{\mathnormal{v}}(\mathnormal{L})\end{math}.{ }Two{ }translated{ }boxes{ }at{ }the{ }same{ }variable{ }force{ }each{ }entry{ }of{ }the{ }difference{ }of{ }two{ }\begin{math}\mathnormal{L}\end{math}'s{ }to{ }have{ }modulus{ }less{ }than{ }\begin{math}2\pi/\mathnormal{b}\end{math}{ }at{ }every{ }place.{ }Its{ }column{ }squared{ }lengths{ }are{ }\begin{math}< 64\mathnormal{k}/\mathnormal{b}^{2} < 1\end{math},{ }so{ }the{ }integral{ }norm{ }test{ }gives{ }equality.{ }For{ }this{ }single{ }\begin{math}\mathnormal{L}\end{math}{ }the{ }other{ }differences{ }lie{ }in{ }dimension{ }\begin{math}\leq2anf\end{math},{ }and{ }the{ }preceding{ }frame{ }bound{ }gives{ }total{ }weight{ }\begin{math}\leq \mathnormal{b}^{12an^{3} \mathnormal{f}} \leq \tau\end{math}.

To{ }multiply{ }(D.28),{ }put{ }\begin{math}\mathnormal{w}_{\mathnormal{v}}' = \prod_{\mathnormal{i} < \mathnormal{d}}|\kappa_{\mathnormal{v}}|^{\mathnormal{a}-\mathnormal{i}}\end{math},{ }\begin{math}\mathnormal{D}_{\mathnormal{v}} = |\Phi_{\mathnormal{v}}(\det \mathnormal{Z}_{\mathnormal{j}})|\end{math}.{ }Then{ }\begin{math}|\det \mathnormal{z}_{\mathnormal{j}}| = (\mathnormal{w}_{\mathnormal{v}}')^{2}\mathnormal{N}^{-\mathnormal{j}}\mathnormal{D}_{\mathnormal{v}}\end{math}{ }and{ }\begin{math}|\det \mathnormal{R}_{\mathnormal{v}}| = (\pi \mathnormal{g}/\mathnormal{b})^{\mathnormal{d}} \mathnormal{N}^{\mathnormal{d}/2}/\mathnormal{w}_{\mathnormal{v}}'\end{math}.{ }The{ }base{ }of{ }the{ }\begin{math}\mathnormal{k}\end{math}th{ }power{ }reduces{ }to
\begin{displaymath}
 \frac{2^{\mathnormal{j}}\theta^{2\varepsilon'}\mathnormal{b}^{2\mathnormal{d}}\mathnormal{N}^{\varepsilon'}}{\pi^{\mathnormal{d}} \mathnormal{d}!\,\mathnormal{g}^{2\mathnormal{d}}\mathnormal{D}_{\mathnormal{v}}}
 \leq \frac{\mathnormal{N}^{\varepsilon'}}{(\mathnormal{b}^{4}\mathnormal{g})^{\mathnormal{d}} \mathnormal{D}_{\mathnormal{v}}}.
\end{displaymath}
For{ }\begin{math}\varepsilon' = 0\end{math}{ }use{ }\begin{math}2 \leq \pi\end{math},{ }\begin{math}\mathnormal{g} \geq \mathnormal{b}^{20}\end{math}.{ }For{ }\begin{math}\varepsilon' = 1\end{math}{ }one{ }has{ }\begin{math}\mathnormal{d} = \mathnormal{a}\end{math}{ }and{ }\begin{math}2\theta^{2} \leq \mathnormal{b}^{13\mathnormal{a}}\end{math}.{ }The{ }remaining{ }\begin{math}\mathnormal{n}\end{math}th{ }powers{ }multiply{ }to{ }at{ }most{ }\begin{math}\tau/\sqrt{\mathnormal{D}_{\mathnormal{j}}}\end{math},{ }since{ }\begin{math}\prod \mathnormal{D}_{\mathnormal{v}}\geq1\end{math}{ }and{ }the{ }excess{ }exponent{ }of{ }\begin{math}\mathnormal{b}\end{math}{ }is{ }at{ }most{ }\begin{math}(72\mathnormal{n}+5)\mathnormal{n}^{2} \mathnormal{f}\end{math}.{ }With{ }the{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}^{\mathnormal{k}+1}\end{math}{ }choices{ }and{ }\begin{math}\int\beta_{\mathnormal{c}}\|\mathnormal{W}^{\flat}\|^{2} \leq \nu \mathnormal{d}_{\mathnormal{B}}\end{math}{ }this{ }gives
\[
 \NumberedFormula{\sum_{\mathnormal{p}} \mathnormal{S}(\mathnormal{p}) \leq \nu \mathnormal{d}_{\mathnormal{B}}\tau^{2}(\mathnormal{b}^{4}\mathnormal{g})^{-dkf}
 \left(\frac{\mathnormal{I}_{\mathnormal{j}}(\gamma)}{\sqrt{\mathnormal{D}_{\mathnormal{j}}}}\right)^{\mathnormal{k}+1} .}\tag{D.29}
\]
Cauchy-Schwarz{ }over{ }\begin{math}\mathnormal{p}\end{math}{ }now{ }multiplies{ }this{ }by{ }the{ }reciprocal-orientation{ }estimate{ }for{ }the{ }squared{ }amplitude.{ }With{ }\begin{math}\mathnormal{M}_{0} = |\mathnormal{J}||\mathrm{Cl}|\mathnormal{N}^{-kf}\end{math},{ }put
\[
 \NumberedFormula{\mathcal{D}_{\mathnormal{j}} =\begin{cases}\tau^{13-32\mathnormal{j}}\mathnormal{D}&\mathnormal{j} \leq \mathnormal{a},\\ \mathnormal{M}&\mathnormal{j} = \mathnormal{n},\end{cases}
 \qquad
 \mathnormal{u}_{\mathnormal{j}}^{2} = \frac{\tau^{4}\mathcal{D}_{\mathnormal{j}}}{\mathnormal{M}_{0}\mathnormal{g}^{2fdk} \mathnormal{B}_{\mathnormal{j}}^{\mathnormal{k}+1}}.}\tag{D.30}
\]
For{ }\begin{math}\mathnormal{X}_{\gamma} \leq \mathnormal{N}^{\mathnormal{f}}\mathnormal{D}_{\mathnormal{j}}\end{math}{ }the{ }ratio{ }of{ }the{ }squared{ }bound{ }to{ }\begin{math}\nu^{2} \mathnormal{u}_{\mathnormal{j}}^{2}\end{math}{ }is{ }at{ }most{ }\begin{math}\mathnormal{d}_{\mathnormal{B}} \mathnormal{D} \mathnormal{N}^{\mathnormal{f}} \mathnormal{b}^{-8dkf}/\mathcal{D}_{\mathnormal{j}}\leq1\end{math},{ }since{ }\begin{math}\mathnormal{d}_{\mathnormal{B}} \leq \tau^{8}\end{math},{ }\begin{math}\mathnormal{N}^{\mathnormal{f}} \leq \tau\end{math},{ }\begin{math}\mathnormal{b}^{-8dkf} = \tau^{-32\mathnormal{d}}\end{math}{ }and{ }\begin{math}\mathnormal{M} \geq \tau^{44}\mathnormal{D}\end{math}.{ }This{ }proves{ }the{ }small-discriminant{ }part{ }of{ }(D.30).

\arithmeticsubsection{Large discriminant and change of integration weights}
Here{ }\begin{math}\mathnormal{j} = \mathnormal{n}\end{math},{ }\begin{math}\mathnormal{I}_{\mathnormal{n}} = 1\end{math}{ }in{ }both{ }orientations{ }and{ }\begin{math}\mathnormal{B}_{\mathnormal{n}} = \mathnormal{X}_{\gamma}\end{math}.{ }Take{ }\begin{math}\mathnormal{y} =\operatorname{adj}(\mathnormal{Z})\mathnormal{e}_{\mathnormal{a}}\end{math}.{ }The{ }dual{ }isotropic{ }part{ }of{ }\begin{math}\gamma\mathcal{F} \mathnormal{y}\end{math}{ }is{ }zero{ }and{ }its{ }terminal{ }coefficient{ }is{ }\begin{math}-\det \mathnormal{Z}/\mathnormal{N}\end{math}.{ }Equality{ }of{ }the{ }internal{ }Hermitian{ }lengths{ }gives{ }\begin{math}\Phi_{\mathnormal{v}}(\delta) = \mathnormal{N}\|(\gamma\mathcal{F} \mathnormal{y})_{\mathnormal{X}_{0},\mathnormal{v}}\|^{2}\end{math}.{ }In{ }particular{ }\begin{math}\mathnormal{X}_{\gamma}\geq1\end{math}{ }by{ }the{ }norm{ }of{ }the{ }nonzero{ }integral{ }discriminant.{ }Put{ }\begin{math}\mathnormal{l}_{vi} = |\mathnormal{s}_{vi}|^{2}\end{math},{ }\begin{math}\mathnormal{L} = \prod \mathnormal{l}_{vi}\end{math},{ }\begin{math}\mathnormal{F}_{\mathrm{sc}} = \prod \mathnormal{l}_{vi}^{\mathnormal{k}+2(\mathnormal{a}-\mathnormal{i})}\end{math},{ }with{ }products{ }over{ }\begin{math}\mathnormal{v},\mathnormal{i}\end{math}.{ }The{ }normalized{ }discriminants{ }have{ }product{ }\begin{math}\mathnormal{L}^{2} \mathnormal{X}_{\gamma}\end{math},{ }including{ }the{ }terminal{ }\begin{math}1/\mathnormal{N}\end{math}{ }factor.

Set{ }\begin{math}\mathnormal{s}_{0} = 10^{5} \mathnormal{n}^{4}\end{math},{ }\begin{math}\mathnormal{V} = (2/\operatorname{rd}_{\mathnormal{E}})^{\mathnormal{f}}\end{math}{ }and{ }\begin{math}\Pi = |\mathnormal{J}|\mathnormal{g}^{fa(2\mathnormal{k}+2\mathnormal{a}+1)}|\mathrm{Cl}|\mathnormal{c}_{\mathrm{quad}}\end{math},{ }where{ }\begin{math}\mathnormal{c}_{\mathrm{quad}} = |\mathnormal{D}_{\mathnormal{E}}|^{1/4}\mathnormal{V}^{\mathnormal{k}}(\pi^{\mathnormal{k}}/((\mathnormal{k}-1)!\mathnormal{N}^{\mathnormal{k}}))^{\mathnormal{f}}\end{math}.{ }From{ }the{ }mass{ }comparison{ }in{ }D.7.4{ }with{ }the{ }measure{ }factors{ }of{ }D.8,
\begin{displaymath}
 \frac{\Pi \mathnormal{V}^{\mathnormal{n}}}{\mathnormal{M}\deg_{\mathrm{Bes}} \mathnormal{c}_{\mathnormal{G}}^{\mathnormal{f}}(\nu \mathnormal{F}_{\mathrm{sc}}/\mathnormal{d}_{\mathnormal{B}})^{2}}\leq1+\mathnormal{b}^{-9}.
\end{displaymath}
Substitute{ }this{ }into{ }the{ }product{ }of{ }the{ }local{ }mass{ }bounds.{ }The{ }ratio{ }is
\begin{displaymath}
 \frac{4\prod \mathnormal{M}_{\mathnormal{v}}}{\nu^{2} \mathnormal{u}_{\mathnormal{n}}^{2}}
 \leq \frac{4(1+\mathnormal{b}^{-9})}{\tau^{4}}
 \mathnormal{X}_{\gamma}^{2-\mathnormal{s}_{0}} \mathnormal{B}^{9nfs_{0}}
 \frac{\mathnormal{F}_{\mathrm{sc}}^{2}}{\mathnormal{L}^{2(\mathnormal{k}-1+\mathnormal{s}_{0})}}
 \frac{2^{(\mathnormal{k}-1)\mathnormal{f}}\mathnormal{M}_{0}\mathnormal{g}^{2fak}}{\Pi \mathnormal{V}^{\mathnormal{n}}}.
\end{displaymath}
The{ }last{ }quotient{ }is{ }\begin{math}\mathnormal{g}^{-fa(2\mathnormal{a}+1)}((\mathnormal{k}-1)!\operatorname{rd}_{\mathnormal{E}}^{\mathnormal{k}+\mathnormal{n}-1/2}/(2^{\mathnormal{n}+1}\pi^{\mathnormal{k}}))^{\mathnormal{f}} \leq \mathnormal{b}^{(\mathnormal{k}+\mathnormal{n})\mathnormal{f}/1000}\end{math}.{ }In{ }the{ }preceding{ }quotient{ }every{ }exponent{ }of{ }\begin{math}\mathnormal{l}_{vi}\end{math}{ }is{ }\begin{math}2(2(\mathnormal{a}-\mathnormal{i})+1-\mathnormal{s}_{0}) < 0\end{math},{ }so{ }it{ }is{ }at{ }most{ }\begin{math}\mathnormal{N}^{2nfs_{0}}\end{math}.{ }The{ }two{ }remaining{ }positive{ }powers{ }cost{ }at{ }most{ }\begin{math}(120\mathnormal{n}^{2}+18\mathnormal{n}^{3})\mathnormal{s}_{0} \mathnormal{f} \leq kf/2\end{math}{ }in{ }base{ }\begin{math}\mathnormal{b}\end{math}.{ }As{ }\begin{math}\tau^{4} = \mathnormal{b}^{kf}\end{math},{ }this{ }proves{ }\begin{math}\prod \mathnormal{M}_{\mathnormal{v}} \leq \nu^{2}\mathnormal{u}_{\mathnormal{n}}^{2}/4\end{math}.{ }Nearness{ }bounds{ }the{ }entries{ }of{ }the{ }rational{ }pairing{ }by{ }\begin{math}NB^{2} \leq \mathnormal{b}^{5\mathnormal{n}^{2}}\end{math},{ }whence{ }\begin{math}\mathnormal{X}_{\gamma} \leq \mathnormal{b}^{11\mathnormal{n}^{3}\mathnormal{f}}\end{math}.{ }The{ }bound{ }\begin{math}\mathnormal{M} \geq \tau^{44}\mathnormal{D}\end{math}{ }gives{ }\begin{math}\mathnormal{u}_{\mathnormal{n}}^{2} \geq \mathnormal{b}^{-2\mathnormal{k}^{3} \mathnormal{f}}\end{math},{ }since{ }\begin{math}44ak+11\mathnormal{n}^{3}(\mathnormal{k}+1)\leq2\mathnormal{k}^{3}\end{math}.
For{ }the{ }quotient{ }calculation,{ }cancel{ }\begin{math}|\mathnormal{J}||\mathrm{Cl}|\end{math}{ }from
\begin{math}\mathnormal{M}_{0}/\Pi\end{math},{ }substitute{ }\begin{math}\mathnormal{V} = (2/\operatorname{rd}_{\mathnormal{E}})^{\mathnormal{f}}\end{math},{ }and{ }use
\begin{math}|\mathnormal{D}_{\mathnormal{E}}|^{1/4} =\operatorname{rd}_{\mathnormal{E}}^{\mathnormal{f}/2}\end{math}.{ }The{ }remaining{ }level
exponent{ }is
\begin{math}2ak-\mathnormal{a}(2\mathnormal{k}+2\mathnormal{a}+1) = -\mathnormal{a}(2\mathnormal{a}+1)\end{math},{ }while{ }the{ }power{ }of{ }\begin{math}2\end{math}{ }is
\begin{math}(\mathnormal{k}-1)-(\mathnormal{k}+\mathnormal{n}) = -\mathnormal{n}-1\end{math}.{ }This{ }gives{ }exactly{ }the{ }quotient{ }just
displayed.{ }Also{ }\begin{math}\mathnormal{l}_{vi} \geq \mathnormal{N}^{-1}\end{math},{ }and
\begin{math}\mathnormal{X}_{\gamma}^{2-\mathnormal{s}_{0}}\leq1\end{math}{ }because{ }\begin{math}\mathnormal{X}_{\gamma}\geq1\end{math}.{ }Hence{ }the
negative{ }discriminant{ }exponent{ }and{ }every{ }negative{ }scale{ }exponent
have{ }the{ }required{ }direction{ }in{ }this{ }comparison.

For{ }this{ }top{ }stratum{ }the{ }action{ }on{ }the{ }right{ }frame{ }cosets{ }by{ }the{ }whole{ }left{ }class{ }unipotent{ }is{ }free.{ }Indeed{ }the{ }first{ }\begin{math}\mathnormal{a}\end{math}{ }columns{ }of{ }\begin{math}\gamma\mathcal{F} \mathnormal{Z}^{-1}\end{math}{ }project{ }onto{ }the{ }dual{ }isotropic{ }basis.{ }A{ }unipotent{ }fixing{ }them{ }has{ }identity{ }contragredient{ }block{ }and{ }zero{ }dual-to-middle{ }block.{ }Unitarity{ }annihilates{ }the{ }middle-to-isotropic{ }block,{ }and{ }the{ }fixed{ }columns{ }annihilate{ }the{ }final{ }central{ }block.{ }Choose{ }one{ }representative{ }for{ }each{ }\begin{math}\Gamma_{\mathnormal{c}},\Gamma_{\mathnormal{c}'}^{0}\end{math}{ }double{ }class{ }among{ }the{ }previous{ }representatives,{ }preferring{ }near{ }terms.{ }Replace{ }\begin{math}\beta_{\mathnormal{c}}(\mathnormal{y})\beta_{\mathnormal{c}'}(\gamma^{-1}\mathnormal{y})\end{math}{ }by{ }\begin{math}\mathbf1_{\gamma\ {\mathrm{chosen}}}\omega_{\mathnormal{c}'}(\gamma^{-1}\mathnormal{y})\end{math}.{ }Both{ }weights{ }sum{ }to{ }one{ }along{ }\begin{math}(\gamma,\mathnormal{y}) \mapsto (\mathnormal{u}\gamma \mathnormal{v}^{-1},uy)\end{math}{ }by{ }freeness{ }and{ }the{ }coset{ }partition.{ }Inserting{ }each{ }sum{ }into{ }the{ }other{ }integral{ }and{ }changing{ }variables{ }proves{ }equality{ }for{ }the{ }full{ }kernel,{ }cut{ }kernel{ }and{ }absolute{ }error.{ }A{ }nonzero{ }cut{ }integral{ }has{ }a{ }boxed{ }right{ }frame.{ }A{ }left{ }translate{ }boxes{ }the{ }other{ }frame,{ }so{ }the{ }chosen{ }representative{ }must{ }be{ }near.

Change{ }variables{ }to{ }\begin{math}\gamma ty\end{math}{ }using{ }the{ }probability{ }laws{ }above.{ }The{ }weight{ }becomes{ }\begin{math}\omega_{\mathnormal{c}'}(\mathnormal{y})\end{math}{ }by{ }frame{ }invariance.{ }Nonzero{ }cut{ }terms{ }then{ }lie{ }in{ }\begin{math}\prod_{\mathnormal{v}}\mathcal{A}_{\mathnormal{T}_{\mathnormal{v}}}\end{math}.{ }On{ }this{ }compact{ }set{ }the{ }tensor{ }of{ }the{ }full-vector{ }contractions{ }has{ }squared{ }operator{ }bound{ }one{ }from{ }\begin{math}\mathnormal{L}^{2}(\prod\nu_{2,\mathnormal{v}})\end{math}{ }to{ }the{ }mean{ }square{ }Hilbert-Schmidt{ }norm,{ }by{ }the{ }individual{ }inequalities.{ }Approximate{ }the{ }bounded{ }weight{ }by{ }sums{ }of{ }product{ }functions{ }in{ }the{ }product{ }of{ }the{ }sums{ }of{ }cell{ }measure{ }and{ }restricted{ }Haar,{ }which{ }dominates{ }each{ }product{ }measure.{ }This{ }identifies{ }the{ }continuous{ }full{ }integrals{ }and{ }the{ }contraction{ }extension.{ }Hence{ }some{ }translate{ }bounds{ }the{ }full{ }integral{ }on{ }that{ }set{ }by{ }\begin{math}\sqrt{\prod \mathnormal{M}_{\mathnormal{v}}} \leq \nu \mathnormal{u}_{\mathnormal{n}}/2\end{math}.{ }The{ }absolute{ }cutoff{ }error{ }there{ }is{ }bounded{ }by{ }the{ }whole{ }representative{ }error,{ }at{ }most{ }\begin{math}\nu \mathnormal{b}^{-\mathnormal{k}^{3}\mathnormal{f}}/2 \leq \nu \mathnormal{u}_{\mathnormal{n}}/2\end{math}.{ }This{ }proves{ }(D.30){ }in{ }the{ }second{ }range,{ }summing{ }over{ }the{ }selected{ }subset{ }of{ }near{ }representatives.

\arithmeticsubsection{Finite module counting and the marked discriminant}
Write{ }\begin{math}\widehat{\mathnormal{O}} = \widehat{\mathcal{O}}_{\mathnormal{E}}\end{math},{ }\begin{math}[\mathnormal{d}] = |\widehat{\mathnormal{O}}/\mathnormal{d}\widehat{\mathnormal{O}}|\end{math}{ }for{ }integral{ }finite{ }ideles,{ }extended{ }multiplicatively,{ }and{ }\begin{math}\mathnormal{I}_{\mathnormal{K}}(\mathnormal{A}) = [\mathnormal{A}:\mathnormal{A} \cap \mathnormal{K}]\end{math}.{ }If{ }\begin{math}\mathcal{M}\end{math}{ }is{ }a{ }primitive{ }rank-\begin{math}\mathnormal{r}_{0}\end{math}{ }summand{ }of{ }\begin{math}\widehat{\mathnormal{O}}^{\mathnormal{r}_{0}+\mathnormal{s}}\end{math}{ }and{ }\begin{math}\mathnormal{Y}_{\alpha}\end{math}{ }have{ }\begin{math}\sigma\end{math}{ }rows,{ }let{ }\begin{math}\mathnormal{u}_{\alpha}\end{math}{ }be{ }multiples{ }of{ }\begin{math}\mathnormal{I}_{\mathnormal{K}}(\mathnormal{Y}_{\alpha}\mathcal{M})\end{math},{ }with{ }zero{ }assigned{ }weight{ }zero.{ }Suppose{ }\begin{math}\mathnormal{d}\widehat{\mathnormal{O}}^{\sigma} \subset \mathnormal{K}\end{math}{ }and{ }at{ }most{ }\begin{math}\mathnormal{x}_{0}\end{math}{ }matrices{ }occur{ }for{ }one{ }ordered{ }list{ }of{ }column{ }classes{ }modulo{ }\begin{math}\mathnormal{K}\end{math}.{ }Complete{ }\begin{math}\mathcal{M}\end{math}{ }to{ }a{ }basis.{ }In{ }the{ }finite{ }quotient{ }of{ }\begin{math}\widehat{\mathnormal{O}}^{\sigma}\end{math}{ }by{ }\begin{math}\mathnormal{K} \cap \widehat{\mathnormal{O}}^{\sigma}\end{math},{ }every{ }submodule{ }is{ }generated{ }by{ }\begin{math}\sigma\end{math}{ }elements,{ }by{ }lifting{ }over{ }each{ }local{ }discrete{ }valuation{ }ring{ }and{ }combining{ }the{ }resulting{ }bases.{ }Classify{ }by{ }the{ }image{ }\begin{math}\mathnormal{A}\end{math}{ }of{ }the{ }first{ }\begin{math}\mathnormal{r}_{0}\end{math}{ }columns{ }and{ }the{ }other{ }\begin{math}\mathnormal{s}\end{math}{ }column{ }classes.{ }There{ }are{ }at{ }most{ }\begin{math}[\mathnormal{d}]^{\sigma(\sigma+\mathnormal{s})}\end{math}{ }choices.{ }At{ }most{ }\begin{math}|\mathnormal{A}|^{\mathnormal{r}_{0}}\end{math}{ }ordered{ }first{ }columns{ }are{ }possible{ }with{ }weight{ }at{ }most{ }\begin{math}|\mathnormal{A}|^{-\mathnormal{p}_{0}}\end{math}.{ }Thus{ }for{ }\begin{math}\mathnormal{p}_{0} \geq \mathnormal{r}_{0}\end{math}
\[
 \NumberedFormula{\sum_{\alpha} \mathnormal{u}_{\alpha}^{-\mathnormal{p}_{0}} \leq \mathnormal{x}_{0}[\mathnormal{d}]^{\sigma(\sigma+\mathnormal{s})}.}\tag{D.31}
\]

For{ }a{ }finite{ }lattice{ }\begin{math}\Lambda\end{math}{ }and{ }subspace{ }\begin{math}\mathnormal{V}\end{math}{ }of{ }dimension{ }\begin{math}\mathnormal{r}_{0}\end{math}{ }put
\begin{math}\mathnormal{d}_{\Lambda}(\mathnormal{V}) = [\det(\mathnormal{m}_{\mathnormal{V}}^{*}\mathnormal{m}_{\mathnormal{V}})]^{1/2}\end{math},{ }with{ }\begin{math}\mathnormal{m}_{\mathnormal{V}}\end{math}{ }an{ }adelic{ }basis{ }of{ }\begin{math}\Lambda \cap \mathnormal{V}_{\mathbb{A}_{\mathnormal{f}}}\end{math}.{ }Writing{ }\begin{math}\mathnormal{m}_{\mathnormal{V}} = xA\end{math}{ }for{ }a{ }rational{ }basis{ }\begin{math}\mathnormal{x}\end{math},{ }the{ }covolume{ }of{ }the{ }rational{ }lattice{ }is
\begin{displaymath}
 (2^{-\mathnormal{f}}\sqrt{|\mathnormal{D}_{\mathnormal{E}}|})^{\mathnormal{r}_{0}}[\det \mathnormal{A}]\prod_{\mathnormal{v}}\det(\mathnormal{x}_{\mathnormal{v}}^{*}\mathnormal{x}_{\mathnormal{v}})
 = (2^{-\mathnormal{f}}\sqrt{|\mathnormal{D}_{\mathnormal{E}}|})^{\mathnormal{r}_{0}}\mathnormal{d}_{\Lambda}(\mathnormal{V}).
\end{displaymath}
The{ }equality{ }uses{ }the{ }product{ }formula,{ }with{ }one{ }conjugate{ }from{ }each{ }pair.{ }Passing{ }to{ }an{ }index-\begin{math}\mathnormal{I}\end{math}{ }sublattice{ }multiplies{ }\begin{math}\mathnormal{d}\end{math}{ }by{ }\begin{math}\mathnormal{I}\end{math}.{ }For{ }self-dual{ }\begin{math}\Lambda = \mathnormal{u}\widehat{\mathnormal{O}}^{\mathnormal{k}}\end{math},{ }the{ }projection{ }on{ }\begin{math}\mathnormal{V}\end{math}{ }of{ }\begin{math}\Lambda\end{math}{ }is{ }the{ }dual{ }of{ }\begin{math}\Lambda \cap \mathnormal{V}_{\mathbb{A}_{\mathnormal{f}}}\end{math},{ }since{ }a{ }functional{ }on{ }the{ }primitive{ }submodule{ }extends{ }over{ }a{ }complement{ }and{ }is{ }realized{ }by{ }self-duality.{ }Its{ }kernel{ }is{ }the{ }perpendicular{ }intersection.{ }Thus{ }the{ }index{ }of{ }the{ }sum{ }of{ }the{ }two{ }intersections{ }is{ }\begin{math}\mathnormal{d}_{\Lambda}(\mathnormal{V})^{2} = \mathnormal{d}_{\Lambda}(\mathnormal{V}^{\perp})^{2}\end{math}.

Let{ }\begin{math}\mathnormal{s} =\operatorname{codim} \mathnormal{V}\end{math}.{ }Take{ }\begin{math}\mathnormal{s}\end{math}{ }independent{ }\begin{math}\mathnormal{E}\end{math}-vectors{ }\begin{math}\mathnormal{x}_{\mathnormal{i}}\end{math}{ }in{ }the{ }perpendicular{ }lattice{ }at{ }real{ }successive{ }minima{ }\begin{math}\lambda_{2\mathnormal{f}(\mathnormal{i}-1)+1}\end{math}{ }or{ }below.{ }The{ }earlier{ }\begin{math}\mathnormal{E}\end{math}-span{ }has{ }real{ }dimension{ }\begin{math}2\mathnormal{f}(\mathnormal{i}-1)\end{math},{ }which{ }proves{ }this{ }choice.{ }By{ }Minkowski's{ }second{ }theorem [\bref{47}, { }Th.~1.3],{ }using{ }the{ }inscribed{ }cube{ }of{ }side{ }\begin{math}2/\sqrt{2fs}\end{math}{ }in{ }the{ }real{ }unit{ }ball,
\begin{displaymath}
 \left(\prod_{\mathnormal{i}}\|\mathnormal{x}_{\mathnormal{i}}\|\right)^{2\mathnormal{f}} \leq \prod_{\mathnormal{h} = 1}^{2fs}\lambda_{\mathnormal{h}}
 \leq (fs\operatorname{rd}_{\mathnormal{E}})^{fs}\mathnormal{d}_{\Lambda}(\mathnormal{V}).
\end{displaymath}
Nonzero{ }vectors{ }have{ }norm{ }at{ }least{ }one{ }by{ }their{ }totally{ }positive{ }integral{ }square.{ }Packing{ }radius-\begin{math}1/2\end{math}{ }balls{ }gives{ }count{ }\begin{math}\leq (1+2\mathnormal{R})^{2fk}\end{math}{ }up{ }to{ }\begin{math}\mathnormal{R}\end{math}.{ }Integrating{ }against{ }\begin{math}2\mathnormal{f}(\mathnormal{k}+1)\mathnormal{R}^{-2\mathnormal{f}(\mathnormal{k}+1)-1}dR\end{math}{ }from{ }one{ }gives{ }a{ }sum{ }of{ }inverse{ }\begin{math}2\mathnormal{f}(\mathnormal{k}+1)\end{math}{ }powers{ }at{ }most{ }\begin{math}3^{2fk}(\mathnormal{k}+1)\leq5^{2\mathnormal{f}(\mathnormal{k}+1)}\end{math}.{ }The{ }chosen{ }tuple{ }determines{ }\begin{math}\mathnormal{V}\end{math}.{ }Summing{ }over{ }all{ }tuples{ }bounds
\[
 \NumberedFormula{\sum_{\operatorname{codim}\mathnormal{V} = \mathnormal{s}}\mathnormal{d}_{\Lambda}(\mathnormal{V})^{-\mathnormal{k}-1}
 \leq (200fk\operatorname{rd}_{\mathnormal{E}})^{\mathnormal{f}(\mathnormal{k}+1)\mathnormal{s}} .}\tag{D.32}
\]
For{ }\begin{math}\mathnormal{s} = 0\end{math}{ }the{ }bound{ }is{ }one.{ }The{ }class{ }condition{ }now{ }selects{ }one{ }row{ }modulo{ }the{ }marked{ }\begin{math}\pi\end{math}{ }with{ }\begin{math}[\pi] = \mathnormal{N}^{\mathnormal{f}}\end{math}.{ }Its{ }kernel{ }is{ }\begin{math}\Lambda_{\mathnormal{c}}^{+}\end{math},{ }the{ }lattice{ }with{ }designated{ }coordinate{ }in{ }\begin{math}\pi\widehat{\mathnormal{O}}\end{math}{ }in{ }the{ }class{ }basis.{ }Over{ }a{ }fixed{ }maximal{ }class{ }the{ }rows{ }for{ }\begin{math}\mathnormal{K}^{0}/\mathnormal{K}_{\pi}\end{math}{ }are{ }all{ }distinct,{ }since{ }equal{ }rows{ }differ{ }by{ }the{ }row{ }stabilizer.{ }Apply{ }(D.31){ }to{ }one{ }output{ }row{ }on{ }a{ }primitive{ }rank{ }\begin{math}\mathnormal{k}-\mathnormal{s}\end{math}{ }submodule.{ }The{ }sum{ }of{ }inverse{ }\begin{math}(\mathnormal{k}+1)\end{math}st{ }powers{ }of{ }the{ }restriction{ }indices{ }is{ }\begin{math}\leq \mathnormal{N}^{\mathnormal{f}(\mathnormal{s}+1)}\end{math}.{ }Divide{ }by{ }\begin{math}(\mathnormal{N}^{\mathnormal{k}}-1)^{\mathnormal{f}} \geq (\mathnormal{N}^{\mathnormal{k}}/\mathnormal{b})^{\mathnormal{f}}\end{math}.{ }The{ }refinement{ }to{ }the{ }principal{ }level{ }has{ }constant{ }fibre{ }and{ }the{ }class{ }group{ }action{ }at{ }the{ }refined{ }level{ }has{ }trivial{ }stabilizers.{ }The{ }sum{ }over{ }subspaces{ }is{ }invariant{ }under{ }rational{ }transport.{ }Hence{ }with{ }\begin{math}\mathnormal{d}_{\mathnormal{c}} = \mathnormal{d}_{\Lambda_{\mathnormal{c}}^{+}}\end{math}
\[
 \NumberedFormula{\sum_{\mathnormal{c}}\sum_{\operatorname{codim}\mathnormal{V} = \mathnormal{s}}\mathnormal{d}_{\mathnormal{c}}(\mathnormal{V})^{-\mathnormal{k}-1}
 \leq|\mathrm{Cl}|\mathnormal{N}^{-kf}\tau^{\mathnormal{s}+1} .}\tag{D.33}
\]
Indeed{ }\begin{math}1+60\mathnormal{n}(\mathnormal{s}+1)+(\mathnormal{k}+1)\mathnormal{s}/1000 \leq \mathnormal{k}(\mathnormal{s}+1)/4\end{math}{ }on{ }the{ }chosen{ }scales.

\arithmeticsubsection{The fixed-label frame bound}
Fix{ }\begin{math}\mathnormal{c},\mathnormal{j}\end{math}{ }and{ }the{ }right{ }\begin{math}\mathnormal{J}\end{math}{ }coordinate{ }of{ }a{ }residue{ }using{ }a{ }section{ }of{ }\begin{math}\mathnormal{G}/\mathnormal{J}\end{math}.{ }For{ }a{ }near{ }representative{ }define
\begin{displaymath}
 \mathcal{M}_{\gamma}(\mathnormal{V}) = (\gamma\mathcal{F})^{*}\mathnormal{h}(\Lambda_{\mathnormal{c}}^{+} \cap \mathnormal{V}_{\mathbb{A}_{\mathnormal{f}}}),\quad
 \mathnormal{R}_{\gamma} = \mathnormal{R}_{\mathnormal{a}},\quad \mathnormal{P} = \mathnormal{Z}_{\{0,\dots,\mathnormal{a}-1\},:}.
\end{displaymath}
Take{ }\begin{math}\mathnormal{u}_{\gamma}\end{math}{ }a{ }multiple{ }of{ }\begin{math}\mathnormal{I}_{gR_{\gamma}}(\mathcal{M}_{\gamma}(\mathnormal{V}))\end{math},{ }using{ }zero{ }for{ }infinite{ }index.{ }For{ }each{ }\begin{math}\mathnormal{V}\end{math}{ }of{ }codimension{ }at{ }most{ }\begin{math}\mathnormal{s}\end{math}{ }the{ }required{ }sum{ }is{ }over{ }target{ }classes{ }and{ }the{ }previously{ }chosen{ }double{ }cosets{ }with{ }this{ }label.{ }There{ }are{ }\begin{math}\leq \mathnormal{b}^{12fn^{4}}\end{math}{ }possible{ }\begin{math}\mathnormal{Z}\end{math}:{ }the{ }entries{ }are{ }integral{ }and{ }bounded{ }by{ }\begin{math}\mathnormal{b}^{5\mathnormal{n}^{2}}\end{math}{ }at{ }each{ }embedding,{ }and{ }distinct{ }arrays{ }have{ }separation{ }at{ }least{ }one{ }in{ }some{ }coordinate.

Fix{ }\begin{math}\mathnormal{Z}\end{math},{ }use{ }the{ }preceding{ }\begin{math}\mathnormal{Y}\end{math},{ }and{ }put{ }\begin{math}\delta_{0} = \det \mathnormal{Y}\end{math},{ }\begin{math}\mathnormal{M}' = \mathnormal{g}_{0}^{\mathnormal{n}^{4}}\end{math},
\begin{math}\mathnormal{d}' = \mathnormal{M}'\mathnormal{g}\delta_{0}\bar{\delta}_{0}\end{math},{ }\begin{math}\mathnormal{K} = gR_{\gamma}+gY^{*}\widehat{\mathnormal{O}}^{\mathnormal{n}}\end{math}.{ }By{ }the{ }adjugate{ }\begin{math}\mathnormal{d}'\widehat{\mathnormal{O}}^{\mathnormal{n}} \subset \mathnormal{K}\end{math},{ }and
\[
 \NumberedFormula{[\mathnormal{d}'] \leq \mathnormal{b}^{24fn^{4}}} \tag{D.34}
\]
by{ }the{ }determinant{ }expansion{ }\begin{math}|\Phi_{\mathnormal{v}}(\delta_{0})|^{2} \leq \mathnormal{b}^{11\mathnormal{n}^{3}}\end{math}{ }and{ }\begin{math}\mathnormal{g}_{0} \leq \mathnormal{b}^{11}\end{math}.{ }In{ }(D.31){ }take{ }as{ }\begin{math}\mathnormal{Y}_{\gamma}\end{math}{ }the{ }adjoint{ }middle{ }coordinates{ }of{ }the{ }moved{ }frame.{ }The{ }primitive{ }summand{ }is{ }the{ }image{ }under{ }the{ }unimodular{ }middle{ }Gram{ }matrix{ }of{ }the{ }integral{ }intersection{ }of{ }\begin{math}\mathnormal{V}\end{math}{ }with{ }the{ }middle{ }lattice.{ }Its{ }rank{ }is{ }at{ }most{ }\begin{math}\mathnormal{k}\end{math}{ }and{ }codimension{ }at{ }most{ }\begin{math}\mathnormal{s}+1\end{math}{ }there.{ }The{ }resulting{ }image{ }is{ }\begin{math}\mathcal{M}_{\gamma}(\mathnormal{V})\end{math}{ }and{ }the{ }index{ }modulo{ }\begin{math}\mathnormal{K}\end{math}{ }divides{ }\begin{math}\mathnormal{u}_{\gamma}\end{math}{ }whenever{ }the{ }latter{ }is{ }nonzero.

For{ }matrices{ }congruent{ }modulo{ }\begin{math}\mathnormal{K}\end{math}{ }use{ }the{ }translation{ }calculation{ }above{ }with{ }\begin{math}\xi = \mathnormal{P}\end{math}.{ }The{ }positive{ }difference{ }is{ }\begin{math}gLP\end{math}.{ }Extend{ }the{ }columns{ }of{ }\begin{math}\mathnormal{L}\end{math}{ }by{ }zero{ }in{ }the{ }terminal{ }direction.{ }With{ }middle{ }Gram{ }\begin{math}\mathnormal{h}_{\mathnormal{M}}\end{math}{ }and{ }\begin{math}\omega = -\zeta_{3}\end{math}{ }of{ }trace{ }one,{ }the{ }matrix
\begin{displaymath}
 \begin{pmatrix}
 \mathnormal{I}&-gL^{*}\mathnormal{h}_{\mathnormal{M}}&-\omega \mathnormal{g}^{2}\mathnormal{L}^{*}\mathnormal{h}_{\mathnormal{M}}\mathnormal{L}\\
 0&\mathnormal{I}&gL\\0&0&\mathnormal{I}
 \end{pmatrix}
\end{displaymath}
preserves{ }the{ }form{ }by{ }\begin{math}\omega+\bar{\omega} = 1\end{math}{ }and{ }fixes{ }the{ }frame{ }by{ }\begin{math}\mathnormal{L}^{*}\mathnormal{h}_{\mathnormal{M}}\mathnormal{z} = 0\end{math}.{ }The{ }integrality{ }of{ }\begin{math}\mathnormal{L}\end{math}{ }in{ }the{ }class{ }lattice{ }and{ }its{ }self-duality{ }put{ }this{ }matrix{ }in{ }\begin{math}\Gamma_{\mathnormal{c}}^{0}\end{math}.{ }It{ }aligns{ }the{ }middle{ }rows{ }and{ }leaves{ }the{ }shared{ }columns{ }\begin{math}\gamma\mathcal{F}\operatorname{adj}(\mathnormal{Y})\mathnormal{e}_{\mathnormal{h}} = \mathcal{F} \mathnormal{w}_{\mathnormal{h}}\end{math},{ }\begin{math}\mathnormal{h} \geq \mathnormal{j}\end{math},{ }unchanged.{ }All{ }rows{ }below{ }the{ }first{ }\begin{math}\mathnormal{a}\end{math}{ }now{ }agree.

Count{ }the{ }remaining{ }rows{ }modulo{ }\begin{math}\mathnormal{d}'\end{math}.{ }At{ }a{ }near{ }witness{ }the{ }columns{ }of{ }\begin{math}\mathnormal{y}^{-1}\mathcal{F}\end{math}{ }and{ }\begin{math}\mathnormal{y}^{-1}\gamma\mathcal{F}\end{math}{ }in{ }normalized{ }coordinates{ }have{ }length{ }\begin{math}\leq \mathnormal{B}\end{math}.{ }After{ }division{ }of{ }each{ }coordinate{ }by{ }its{ }scale{ }the{ }shared{ }column{ }has{ }norm{ }at{ }most{ }\begin{math}nB\sqrt{\mathnormal{N}} \mathnormal{b}^{5\mathnormal{n}^{3}}\end{math}{ }by{ }the{ }adjugate.{ }Multiply{ }by{ }a{ }translate{ }of{ }norm{ }\begin{math}\leq \mathnormal{b}^{7\mathnormal{n}}\end{math}{ }taking{ }the{ }left{ }frame{ }to{ }an{ }upper{ }unitriangular{ }matrix{ }of{ }entries{ }at{ }most{ }\begin{math}\mathnormal{b}^{7\mathnormal{n}}\mathnormal{B}\end{math}.{ }Its{ }inverse{ }entries{ }are{ }at{ }most{ }\begin{math}(\mathnormal{n}-1)!(\mathnormal{b}^{7\mathnormal{n}}\mathnormal{B})^{\mathnormal{n}-1} \leq \mathnormal{b}^{3\mathnormal{n}^{3}}\end{math}.{ }Restoring{ }scales{ }\begin{math}\leq \mathnormal{b}^{23\mathnormal{n}}\end{math}{ }gives{ }\begin{math}\|\Phi_{\mathnormal{v}}(\mathnormal{w}_{\mathnormal{h}})\|_{\infty} \leq \mathnormal{b}^{10\mathnormal{n}^{3}}\end{math}.{ }This{ }bound{ }is{ }for{ }the{ }unchanged{ }shared{ }vectors,{ }so{ }the{ }aligning{ }shear{ }need{ }not{ }be{ }bounded.{ }In{ }particular{ }twice{ }the{ }bound{ }is{ }\begin{math}< \mathnormal{M}'\end{math}.

If{ }two{ }aligned{ }frames{ }agree{ }modulo{ }\begin{math}\mathnormal{d}'\end{math}{ }on{ }the{ }top{ }rows,{ }their{ }difference{ }there{ }is{ }\begin{math}\mathnormal{d}'\mathnormal{X}_{1}\end{math}.{ }The{ }shared{ }column{ }differences{ }divided{ }by{ }\begin{math}\mathnormal{M}'\end{math}{ }are{ }integral{ }and{ }have{ }all{ }conjugates{ }smaller{ }than{ }one.{ }Hence{ }\begin{math}\mathnormal{X}_{1}\operatorname{adj}(\mathnormal{Y})\mathnormal{e}_{\mathnormal{h}} = 0\end{math}{ }for{ }\begin{math}\mathnormal{h} \geq \mathnormal{j}\end{math}.{ }Equality{ }of{ }internal{ }Grams{ }gives{ }\begin{math}\mathnormal{X}_{1}^{*}\mathnormal{P} = -\mathnormal{P}^{*}\mathnormal{X}_{1}\end{math}.{ }For{ }\begin{math}\alpha\end{math}{ }the{ }first{ }\begin{math}\mathnormal{a}\end{math}{ }columns{ }of{ }\begin{math}\operatorname{adj}(\mathnormal{Y})\end{math}{ }put{ }\begin{math}\mathnormal{A} = \mathnormal{X}_{1}\alpha\end{math}.{ }Then{ }\begin{math}AP = \delta_{0}\mathnormal{X}_{1}\end{math}.{ }At{ }\begin{math}\mathnormal{j} = \mathnormal{n}\end{math}{ }this{ }also{ }holds{ }because{ }for{ }the{ }last{ }adjugate{ }column{ }\begin{math}\beta\end{math},{ }\begin{math}\mathnormal{P}\beta = 0\end{math}{ }implies{ }\begin{math}\mathnormal{P}^{*}\mathnormal{X}_{1}\beta = 0\end{math}{ }and{ }\begin{math}\mathnormal{P}^{*}\end{math}{ }is{ }injective.{ }Now
\begin{displaymath}
 \mathnormal{S}_{1} = \bar{\delta}_{0} \mathnormal{A}-\delta_{0} \mathnormal{A}^{*}-(\mathnormal{P}\alpha)^{*} \mathnormal{A},\qquad
 \mathnormal{S}_{1}^{*} = -\mathnormal{S}_{1},\qquad \mathnormal{S}_{1}\mathnormal{P} = \delta_{0}\bar{\delta}_{0} \mathnormal{X}_{1} .
\end{displaymath}
The{ }last{ }term{ }is{ }skew{ }by{ }the{ }Gram{ }relation{ }and{ }\begin{math}\mathnormal{A}^{*}\mathnormal{P} = -(\mathnormal{P}\alpha)^{*}\mathnormal{X}_{1}\end{math}{ }gives{ }the{ }product.{ }The{ }central{ }shear{ }\begin{math}\mathnormal{M}'gS_{1}\end{math}{ }therefore{ }aligns{ }the{ }top{ }rows{ }exactly.{ }Equal{ }frames{ }imply{ }relative{ }residue{ }in{ }\begin{math}\mathnormal{J}\end{math}.{ }Since{ }the{ }right{ }\begin{math}\mathnormal{J}\end{math}{ }coordinate{ }was{ }fixed{ }this{ }means{ }equality{ }of{ }the{ }whole{ }residue.{ }Class{ }freeness{ }identifies{ }the{ }target{ }and{ }the{ }right{ }\begin{math}\Gamma_{\mathnormal{c}'}^{0}\end{math}{ }orbit.

The{ }two{ }identities{ }used{ }here{ }can{ }also{ }be{ }checked{ }before{ }multiplying
by{ }the{ }integral{ }level.{ }Namely
\begin{displaymath}
 (\mathnormal{P}\alpha)^{*}\mathnormal{A}+\mathnormal{A}^{*}(\mathnormal{P}\alpha)
   = \alpha^{*}(\mathnormal{P}^{*}\mathnormal{X}_{1}+\mathnormal{X}_{1}^{*}\mathnormal{P})\alpha = 0.
\end{displaymath}
Furthermore{ }\begin{math}AP = \delta_{0}\mathnormal{X}_{1}\end{math},{ }so
\[
 \begin{split}
 \mathnormal{S}_{1}\mathnormal{P}
 &= |\delta_{0}|^{2}\mathnormal{X}_{1}-\delta_{0}\mathnormal{A}^{*}\mathnormal{P}-(\mathnormal{P}\alpha)^{*}AP\\
 &= |\delta_{0}|^{2}\mathnormal{X}_{1}+
      \delta_{0}(\mathnormal{P}\alpha)^{*}\mathnormal{X}_{1}-
      \delta_{0}(\mathnormal{P}\alpha)^{*}\mathnormal{X}_{1}
 = |\delta_{0}|^{2}\mathnormal{X}_{1} .
 \end{split}
\]
Thus{ }this{ }alignment{ }preserves{ }the{ }fixed{ }finite{ }label.{ }Counting
unlabelled{ }frames{ }and{ }restoring{ }labels{ }afterwards{ }is{ }unnecessary.

Thus{ }in{ }(D.31){ }one{ }can{ }use{ }multiplicity{ }\begin{math}[\mathnormal{d}']^{an}\end{math},{ }\begin{math}\sigma = \mathnormal{n}\end{math}{ }and{ }\begin{math}\mathnormal{p}_{0} = \mathnormal{k}\end{math}.{ }Summing{ }over{ }\begin{math}\mathnormal{Z}\end{math}{ }gives{ }exponent{ }in{ }base{ }\begin{math}\mathnormal{b}\end{math}{ }at{ }most{ }\begin{math}\mathnormal{f}\{12\mathnormal{n}^{4}+24\mathnormal{n}^{4}[\mathnormal{n}(\mathnormal{n}+\mathnormal{s}+1)+an]\}\end{math},{ }and{ }hence
\[
 \NumberedFormula{\sum_{\mathnormal{c}',\gamma}\mathnormal{u}_{\gamma}^{-\mathnormal{k}} \leq \mathnormal{b}^{2000\mathnormal{n}^{6}(\mathnormal{s}+1)\mathnormal{f}}.}\tag{D.35}
\]

\arithmeticsubsection{Pair weights and the bordered determinant}
The{ }link{ }\begin{math}\mathnormal{L}_{\gamma}\end{math}{ }is{ }the{ }image{ }of{ }\begin{math}\mathnormal{A}^{\perp}\end{math},{ }\begin{math}\mathnormal{A} = \mathnormal{X}+\gamma \mathnormal{X}\end{math},{ }by{ }\begin{math}\mathnormal{l}_{\gamma}(\mathnormal{v}) = ([\mathnormal{v}],[\gamma^{-1}\mathnormal{v}])\end{math}{ }in{ }\begin{math}\mathnormal{M}_{\mathrm{mid}}^{2}\end{math}{ }with{ }\begin{math}\mathnormal{M}_{\mathrm{mid}} = \mathnormal{X}_{0} \oplus Ez\end{math}.{ }Its{ }kernel{ }is{ }\begin{math}\mathnormal{I} = \mathnormal{X} \cap \gamma \mathnormal{X}\end{math}.{ }Since{ }\begin{math}\dim I = \mathnormal{a}-\mathnormal{d}\end{math}{ }the{ }image{ }has{ }dimension{ }\begin{math}\mathnormal{k}+1\end{math}{ }and{ }is{ }its{ }own{ }perpendicular{ }for{ }\begin{math}\mathnormal{h}_{\mathnormal{M}} \oplus (-\mathnormal{h}_{\mathnormal{M}})\end{math}.{ }For{ }two{ }terms{ }in{ }the{ }same{ }block{ }set{ }\begin{math}\mathnormal{L} = \mathnormal{L}_{\gamma} \cap \mathnormal{L}_{\gamma'}\end{math},{ }\begin{math}\mathnormal{i} = \mathnormal{k}+1-\dim L\end{math},{ }\begin{math}\mathnormal{L}_{0} = \mathnormal{L} \cap \mathnormal{X}_{0}^{2}\end{math}.{ }Its{ }first{ }projection{ }\begin{math}\mathnormal{V}\end{math}{ }is{ }injective{ }on{ }\begin{math}\mathnormal{L}_{0}\end{math}{ }by{ }positivity,{ }and{ }write{ }\begin{math}\ell = \mathnormal{k}-\dim V\end{math}.{ }Let{ }\begin{math}\mathnormal{F}_{\gamma} = \mathnormal{I}_{\mathnormal{R}_{\gamma}}(\mathcal{M}_{\gamma}(\mathnormal{V}))\end{math},{ }\begin{math}\mathnormal{d}_{\gamma}\end{math}{ }the{ }saturation{ }index{ }of{ }the{ }span{ }of{ }both{ }isotropic{ }frames.{ }Use
\begin{displaymath}
 \omega(\gamma,\gamma') =
 \frac{\mathnormal{d}_{\mathnormal{c}}(\mathnormal{V})^{-\mathnormal{k}-1}(\mathnormal{g}^{2fd}\mathnormal{F}_{\gamma})^{-\mathnormal{k}}\mathnormal{d}_{\gamma'}^{-\mathnormal{k}}}{\mathnormal{M}_{0}(2\tau^{2})^{\ell}}.
\end{displaymath}
For{ }\begin{math}\mathnormal{y} \in \mathnormal{V}\end{math}{ }a{ }lift{ }\begin{math}\mathnormal{y}+\mathnormal{x}\end{math}{ }with{ }\begin{math}\mathnormal{x} \in \mathnormal{X}\end{math}{ }pulls{ }back{ }to{ }\begin{math}\mathnormal{y}'+\mathnormal{X}\end{math}{ }with{ }\begin{math}\mathnormal{y}'\in \mathnormal{X}_{0}\end{math},{ }so{ }it{ }is{ }orthogonal{ }to{ }the{ }whole{ }moved{ }frame.{ }This{ }puts{ }the{ }frame{ }values{ }of{ }\begin{math}\mathnormal{V}\end{math}{ }in{ }the{ }adelic{ }span{ }of{ }\begin{math}\mathnormal{R}_{\gamma}\end{math}.{ }Since{ }\begin{math}[\mathnormal{R}_{\gamma}:gR_{\gamma}] = \mathnormal{g}^{2fd}\end{math}{ }the{ }first{ }index{ }in{ }(D.35){ }divides{ }\begin{math}\mathnormal{g}^{2fd}\mathnormal{F}_{\gamma}\end{math}.

For{ }fixed{ }\begin{math}\gamma\end{math}{ }restrict{ }to{ }\begin{math}\mathnormal{V}_{0} = \mathnormal{V} \cap (\gamma\operatorname{span}\mathcal{F})^{\perp}\end{math}{ }of{ }codimension{ }\begin{math}\leq \ell+\mathnormal{n}\end{math}.{ }In{ }the{ }preceding{ }lift,{ }\begin{math}\gamma^{-1}\mathnormal{x}\end{math}{ }is{ }now{ }isotropic{ }and{ }perpendicular{ }to{ }the{ }augmented{ }frame,{ }hence{ }lies{ }in{ }\begin{math}\mathnormal{X}\end{math}.{ }The{ }other{ }link{ }lifts{ }the{ }same{ }\begin{math}(\mathnormal{y},\mathnormal{y}')\end{math},{ }giving{ }\begin{math}(\gamma'\gamma^{-1}-1)\mathnormal{y} \in \mathnormal{X}+\gamma'\mathnormal{X}\end{math}.{ }Equal{ }residues{ }imply{ }that{ }this{ }difference{ }divided{ }by{ }\begin{math}\mathnormal{g}\end{math}{ }is{ }integral{ }for{ }integral{ }\begin{math}\mathnormal{y}\end{math}{ }in{ }the{ }chart.{ }Pair{ }with{ }\begin{math}\gamma'\mathcal{F}\end{math}{ }to{ }obtain{ }\begin{math}-\mathnormal{g}^{-1}(\gamma'\mathcal{F})^{*}hy\end{math}.{ }The{ }image{ }of{ }the{ }unsaturated{ }two-frame{ }lattice{ }is{ }exactly{ }\begin{math}\mathnormal{R}_{\gamma'}\end{math},{ }so{ }the{ }second{ }index{ }in{ }(D.35){ }divides{ }\begin{math}\mathnormal{d}_{\gamma'}\end{math}.{ }Applying{ }(D.35){ }first{ }at{ }\begin{math}\mathnormal{V}_{0}\end{math},{ }then{ }at{ }\begin{math}\mathnormal{V}\end{math},{ }costs{ }at{ }most{ }\begin{math}\mathnormal{b}^{2000 \mathnormal{n}^{6}(2\ell+\mathnormal{n}+2)\mathnormal{f}} \leq \tau^{\ell+1}\end{math}.{ }Sum{ }the{ }\begin{math}|\mathnormal{J}|\end{math}{ }labels{ }and{ }use{ }(D.33).{ }At{ }codimension{ }\begin{math}\ell\end{math}{ }the{ }bound{ }is{ }\begin{math}2^{-\ell}\tau^{2}\end{math}{ }and{ }consequently
\[
 \NumberedFormula{\sum_{\mathnormal{c},\mathnormal{c}',\gamma,\gamma'}\omega(\gamma,\gamma') \leq 2\tau^{2}.}\tag{D.36}
\]
Explicitly,{ }the{ }factors{ }left{ }at{ }that{ }codimension{ }are{ }bounded{ }by
\begin{displaymath}
 \frac{|\mathnormal{J}|\,|\mathrm{Cl}|\mathnormal{N}^{-kf}
               \tau^{\ell+1}\tau^{\ell+1}}
      {\mathnormal{M}_{0}(2\tau^{2})^{\ell}}
       = 2^{-\ell}\tau^{2}.
\end{displaymath}
Both{ }applications{ }of{ }(D.35){ }use{ }the{ }same{ }prescribed{ }right{ }\begin{math}\mathnormal{J}\end{math}
coordinate.{ }The{ }second{ }one{ }is{ }a{ }count{ }on{ }\begin{math}\mathnormal{V}_{0}\end{math},{ }whose{ }larger
codimension{ }has{ }already{ }been{ }included{ }in{ }its{ }exponent.{ }Thus
there{ }is{ }no{ }additional{ }residue{ }multiplicity{ }in{ }the{ }pair{ }sum.

To{ }evaluate{ }the{ }discriminant{ }of{ }the{ }link{ }lattice{ }let{ }\begin{math}\mathnormal{t} = \mathnormal{a}-\mathnormal{d}\end{math},{ }\begin{math}\mathcal{B} = (\mathnormal{e}_{< \mathnormal{a}},\gamma \mathnormal{e}_{< \mathnormal{d}})\end{math}{ }and{ }\begin{math}\mathnormal{P}_{0} = (\mathnormal{e}_{\mathnormal{d}}^{*},\ldots,\mathnormal{e}_{\mathnormal{a}-1}^{*},\mathnormal{z},\gamma \mathnormal{z})\end{math}.{ }The{ }first{ }columns{ }span{ }\begin{math}\mathnormal{A}\end{math}{ }by{ }the{ }common{ }flags.{ }Form
\begin{displaymath}
 \mathnormal{B}' = (\mathcal{B},\mathnormal{P}_{0})^{*}\mathnormal{h}(\mathcal{B},\mathnormal{P}_{0})+\operatorname{diag}(0,\mathnormal{N} \mathnormal{I}_{\mathnormal{t}+2}).
\end{displaymath}
Group{ }the{ }last{ }\begin{math}\mathnormal{n}\end{math}{ }columns{ }as{ }\begin{math}(\mathnormal{e}_{< \mathnormal{a}},\mathnormal{z})\end{math}.{ }Their{ }diagonal{ }block{ }vanishes.{ }The{ }cross{ }block{ }consists{ }of{ }the{ }first{ }\begin{math}\mathnormal{d}\end{math}{ }rows{ }of{ }\begin{math}\mathnormal{Z}(\gamma^{-1})\end{math},{ }the{ }\begin{math}\mathnormal{t}\end{math}{ }remaining{ }isotropic{ }coordinate{ }rows{ }and{ }the{ }terminal{ }row{ }of{ }\begin{math}\mathnormal{Z}(\gamma^{-1})\end{math}.{ }At{ }the{ }top{ }this{ }is{ }the{ }full{ }matrix.{ }Below{ }the{ }top{ }the{ }determinant{ }with{ }last{ }row{ }replaced{ }by{ }the{ }terminal{ }coordinate{ }row{ }is{ }\begin{math}\det \mathnormal{Z}_{\mathnormal{j}}(\gamma^{-1})\end{math}.{ }The{ }shared{ }terminal{ }vector{ }with{ }trailing{ }isotropic{ }coordinates{ }cleared{ }by{ }common{ }columns{ }solves{ }this{ }replaced{ }system{ }against{ }\begin{math}\mathnormal{e}_{\mathnormal{a}}\end{math}.{ }Restoring{ }the{ }last{ }row{ }multiplies{ }the{ }determinant{ }by{ }\begin{math}-\mathnormal{N}\end{math}{ }times{ }a{ }scalar{ }of{ }modulus{ }one{ }at{ }every{ }embedding.{ }Thus
\[
 \NumberedFormula{[\det \mathnormal{B}'] = (\mathnormal{N}^{2\mathnormal{f}}\mathnormal{D}_{\mathnormal{j}})^{2} .}\tag{D.37}
\]

Use{ }the{ }positive{ }metric{ }\begin{math}\mathnormal{Q} = \tfrac{1}{2}\operatorname{diag}(\mathnormal{I}_{\mathnormal{k}},\mathnormal{N},\mathnormal{I}_{\mathnormal{k}},\mathnormal{N})\end{math},{ }and{ }write{ }\begin{math}\mathcal{L}_{\gamma} = \mathnormal{l}_{\gamma}(\Lambda_{\mathnormal{c}} \cap \mathnormal{A}^{\perp})\end{math}{ }for{ }the{ }link{ }lattice{ }in{ }the{ }self-dual{ }ambient{ }class{ }lattice.{ }Put{ }\begin{math}\iota = [\Lambda_{\mathnormal{c}} \cap \mathnormal{A}:\langle\mathcal{B}\rangle]\end{math}{ }and{ }choose{ }an{ }integral{ }basis{ }\begin{math}\mathcal{U}\end{math}{ }of{ }the{ }perpendicular{ }intersection.{ }Replacing{ }\begin{math}\mathcal{B}\end{math}{ }by{ }its{ }saturation{ }extracts{ }\begin{math}\iota^{2}\end{math}.{ }The{ }pairing{ }to{ }the{ }dual{ }of{ }this{ }saturated{ }summand{ }is{ }onto{ }by{ }self-duality.{ }Use{ }a{ }section{ }followed{ }by{ }\begin{math}\mathcal{U}\end{math}{ }for{ }an{ }ambient{ }basis{ }of{ }Gram{ }\begin{math}\mathnormal{J}_{0}\end{math},{ }writing{ }\begin{math}\mathnormal{P}_{0}\end{math}{ }in{ }it{ }as{ }\begin{math}\mathnormal{B}_{0}\end{math}.{ }In{ }the{ }bordered{ }matrix
\begin{displaymath}
 \begin{pmatrix}\mathnormal{J}_{0}^{-1}&\mathnormal{B}_{0}\\ \mathnormal{B}_{0}^{*}&\mathnormal{B}_{0}^{*}\mathnormal{J}_{0}\mathnormal{B}_{0}+NI\end{pmatrix}
\end{displaymath}
deleting{ }the{ }perpendicular{ }indices{ }gives{ }the{ }saturated{ }minor,{ }since{ }the{ }first{ }dual{ }columns{ }are{ }exactly{ }the{ }saturated{ }basis.{ }The{ }Schur{ }complement{ }is{ }\begin{math}NI\end{math}{ }and{ }the{ }first{ }inverse{ }block{ }is{ }\begin{math}\mathnormal{J}_{0}+\mathnormal{N}^{-1}\mathnormal{J}_{0}\mathnormal{B}_{0}\mathnormal{B}_{0}^{*}\mathnormal{J}_{0}\end{math}.{ }Jacobi's{ }identity{ }therefore{ }gives
\begin{displaymath}
 [\det \mathnormal{B}'] = [\mathnormal{N}]^{\mathnormal{t}+2}\iota^{2}
 [\det(\mathcal{U}^{*}(\mathnormal{h}+\mathnormal{N}^{-1}hP_{0}\mathnormal{P}_{0}^{*}\mathnormal{h})\mathcal{U})] .
\end{displaymath}
Use{ }a{ }rational{ }basis{ }of{ }\begin{math}\mathnormal{I}\end{math}{ }and{ }complement{ }in{ }\begin{math}\mathnormal{A}^{\perp}\end{math}{ }adapted{ }to{ }the{ }last{ }\begin{math}\mathnormal{t}\end{math}{ }isotropic{ }coordinates,{ }with{ }the{ }coordinate{ }map{ }\begin{math}(\mathnormal{I}_{\mathnormal{t}},0)\end{math}.{ }The{ }updated{ }Gram{ }in{ }this{ }basis{ }is{ }\begin{math}\operatorname{diag}(\mathnormal{N}^{-1} \mathnormal{I}_{\mathnormal{t}},\mathnormal{v}^{*}Qv)\end{math}{ }where{ }\begin{math}\mathnormal{v}\end{math}{ }is{ }the{ }link{ }image{ }of{ }the{ }complement.{ }Indeed{ }the{ }two{ }terminal{ }rank-one{ }additions{ }change{ }the{ }average{ }of{ }the{ }two{ }negative{ }terminal{ }forms{ }into{ }the{ }average{ }of{ }the{ }positive{ }ones.{ }The{ }integral{ }change{ }of{ }basis{ }is{ }block{ }upper{ }triangular{ }with{ }first{ }block{ }\begin{math}\mathnormal{A}_{0}\end{math}{ }and{ }second{ }block{ }giving{ }a{ }basis{ }of{ }\begin{math}\mathcal{L}_{\gamma}\end{math}{ }on{ }\begin{math}\mathnormal{v}\end{math}.{ }Cancelling{ }\begin{math}[\mathnormal{N}]^{2} = \mathnormal{N}^{4\mathnormal{f}}\end{math}{ }in{ }(D.37){ }gives
\begin{math}\operatorname{disc}_{\mathnormal{Q}}(\mathcal{L}_{\gamma})[\det \mathnormal{A}_{0}]\iota = \mathnormal{D}_{\mathnormal{j}}\end{math},{ }with{ }\begin{math}\operatorname{disc}_{\mathnormal{Q}}\end{math}{ }the{ }square{ }root{ }of{ }the{ }Gram{ }index.

The{ }pairing{ }of{ }\begin{math}\mathnormal{X}\end{math}{ }with{ }the{ }moved{ }augmented{ }frame{ }has{ }kernel{ }\begin{math}\mathnormal{I}\end{math},{ }since{ }an{ }isotropic{ }vector{ }in{ }the{ }perpendicular{ }of{ }the{ }augmented{ }frame{ }is{ }in{ }its{ }isotropic{ }span.{ }Modulo{ }the{ }first{ }\begin{math}\mathnormal{d}\end{math}{ }coordinate{ }columns{ }the{ }index{ }is{ }\begin{math}[\det \mathnormal{A}_{0}] = \mathnormal{I}_{\mathnormal{j}}(\gamma)\end{math}.{ }Insert{ }the{ }full{ }two-frame{ }lattice{ }between{ }\begin{math}\langle\mathcal{B}\rangle\end{math}{ }and{ }its{ }saturation.{ }Its{ }remaining{ }column{ }quotient{ }maps{ }onto{ }the{ }corresponding{ }quotient{ }for{ }\begin{math}\gamma^{-1}\end{math}{ }by{ }pairing{ }with{ }the{ }unmoved{ }augmented{ }frame.{ }Therefore{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}(\gamma^{-1})\mathnormal{d}_{\gamma} \mid \iota\end{math}{ }and
\[
 \NumberedFormula{\operatorname{disc}_{\mathnormal{Q}}(\mathcal{L}_{\gamma}) \mathnormal{I}_{\mathnormal{j}}(\gamma) \mathnormal{I}_{\mathnormal{j}}(\gamma^{-1})\mathnormal{d}_{\gamma}
 \leq \mathnormal{D}_{\mathnormal{j}} .}\tag{D.38}
\]
To{ }identify{ }the{ }first{ }index{ }independently{ }of{ }a{ }choice{ }of{ }basis,
the{ }row{ }map{ }\begin{math}\mathnormal{P}^{*}: \widehat{\mathnormal{O}}^{\mathnormal{a}} \longrightarrow \mathnormal{R}_{\mathnormal{a}}\end{math}{ }has{ }kernel
\begin{math}\mathnormal{I}_{\mathrm{int}} = \mathnormal{I} \cap \widehat{\mathnormal{O}}^{\mathnormal{a}}\end{math}.{ }It{ }induces
\begin{displaymath}
 \widehat{\mathnormal{O}}^{\mathnormal{a}}/
   (\widehat{\mathnormal{O}}^{\mathnormal{d}}+\mathnormal{I}_{\mathrm{int}})\ \simeq \ \mathnormal{R}_{\mathnormal{a}}/\mathnormal{R}_{\mathnormal{j}} .
\end{displaymath}
The{ }matrix{ }\begin{math}\mathnormal{A}_{0}\end{math}{ }is{ }precisely{ }the{ }coordinate{ }lattice{ }of
\begin{math}\mathnormal{I}_{\mathrm{int}}\end{math}{ }in{ }the{ }last{ }\begin{math}\mathnormal{a}-\mathnormal{d}\end{math}{ }coordinates,{ }so{ }the{ }order{ }of{ }this
quotient{ }is{ }\begin{math}[\det \mathnormal{A}_{0}]\end{math}.{ }If
\begin{math}\mathnormal{T} = \langle \mathnormal{X}_{\mathrm{int}},(\gamma \mathnormal{X})_{\mathrm{int}}\rangle\end{math},{ }then
\begin{displaymath}
 \iota = [\mathnormal{A}_{\mathrm{int}}:\mathnormal{T}]\,[\mathnormal{T}:\langle\mathcal{B}\rangle],
 \qquad [\mathnormal{A}_{\mathrm{int}}:\mathnormal{T}] = \mathnormal{d}_{\gamma} .
\end{displaymath}
Pairing{ }the{ }omitted{ }columns{ }of{ }\begin{math}\gamma \mathnormal{X}\end{math}{ }with{ }the{ }first{ }frame
maps{ }the{ }second{ }quotient{ }onto{ }\begin{math}\mathnormal{R}_{\mathnormal{a}}(\gamma^{-1})/
\mathnormal{R}_{\mathnormal{j}}(\gamma^{-1})\end{math}.{ }This{ }proves{ }the{ }stated{ }divisibility{ }as{ }an
integral{ }quotient{ }calculation,{ }including{ }nonprincipal{ }local
lattices.

\arithmeticsubsection{The fixed-vector factor and the cost of the omitted pairs}
Use{ }\begin{math}\mathnormal{Q}\end{math}-orthogonal{ }splittings{ }of{ }the{ }rational{ }flag{ }\begin{math}\mathnormal{L}_{0} \subset \mathnormal{L} \subset \mathnormal{L}_{\gamma}\end{math}{ }and{ }triangular{ }integral{ }bases{ }adapted{ }to{ }its{ }saturated{ }intersections.{ }The{ }determinants{ }multiply{ }over{ }the{ }three{ }diagonal{ }projected{ }lattices.{ }On{ }the{ }first{ }part{ }the{ }projection{ }to{ }\begin{math}\mathnormal{V}\end{math}{ }is{ }isometric.{ }An{ }integral{ }lift{ }is{ }\begin{math}\mathnormal{y}+\mathnormal{x}\end{math}{ }with{ }\begin{math}\mathnormal{x}\end{math}{ }integral{ }isotropic,{ }so{ }\begin{math}(\gamma\mathcal{F})^{*}hy\end{math}{ }belongs{ }to{ }\begin{math}\mathnormal{R}_{\gamma}\end{math}.{ }This{ }costs{ }index{ }\begin{math}\mathnormal{F}_{\gamma}\end{math}{ }on{ }\begin{math}\Lambda_{\mathnormal{c}}^{+} \cap \mathnormal{V}\end{math},{ }giving{ }first{ }factor{ }\begin{math}\geq \mathnormal{d}_{\mathnormal{c}}(\mathnormal{V}) \mathnormal{F}_{\gamma}\end{math}.

To{ }calculate{ }the{ }second{ }factor{ }represent{ }the{ }two{ }terminal{ }functionals{ }on{ }\begin{math}\mathnormal{L}_{\gamma}\end{math}{ }by{ }\begin{math}\epsilon_{1} = (\mathnormal{u}-\mathnormal{z},yz)\end{math},{ }\begin{math}\epsilon_{2} = (\bar{\mathnormal{y}} \mathnormal{z},\mathnormal{u}'-\mathnormal{z})\end{math}.{ }At{ }the{ }top{ }take{ }the{ }image{ }of{ }\begin{math}\gamma\mathcal{F} \mathnormal{N} \mathnormal{Z}^{-1}\mathnormal{e}_{\mathnormal{a}}\end{math},{ }which{ }has{ }terminal{ }coefficient{ }\begin{math}-1\end{math}{ }on{ }the{ }first{ }side,{ }and{ }\begin{math}\mathnormal{y} = \mathnormal{N}\det \mathnormal{Z}_{\mathnormal{a}}/\det \mathnormal{Z}\end{math}{ }on{ }the{ }second.{ }Interchange{ }the{ }frames{ }for{ }the{ }other{ }vector.{ }At{ }a{ }lower{ }level{ }the{ }shared{ }terminal{ }vector,{ }rescaled{ }to{ }first{ }coefficient{ }\begin{math}-1\end{math},{ }gives{ }\begin{math}|\mathnormal{y}| = 1\end{math}.{ }Isotropy{ }for{ }the{ }difference{ }form{ }shows{ }that{ }pairing{ }with{ }these{ }vectors{ }in{ }\begin{math}\mathnormal{Q}\end{math}{ }gives{ }the{ }respective{ }\begin{math}\mathnormal{h}_{\mathnormal{M}}\end{math}-pairings{ }with{ }\begin{math}\mathnormal{z}\end{math}.{ }More{ }explicitly,{ }for{ }the{ }first{ }vector{ }the{ }pairing{ }of{ }\begin{math}\mathnormal{u}-\mathnormal{z}\end{math}{ }with{ }a{ }first{ }component{ }equals{ }that{ }of{ }\begin{math}yz\end{math}{ }with{ }the{ }second.{ }In{ }the{ }positive{ }average{ }these{ }equal{ }terms{ }cancel{ }except{ }for{ }the{ }sign{ }change{ }at{ }the{ }first{ }terminal{ }coordinate.{ }Their{ }Gram{ }is
\begin{displaymath}
 \mathnormal{N}\begin{pmatrix}1&-\bar{\mathnormal{y}}\\-\mathnormal{y}&1\end{pmatrix}.
\end{displaymath}
Thus{ }the{ }terminal{ }rank{ }is{ }one{ }at{ }a{ }lower{ }level{ }and{ }two{ }at{ }the{ }top.{ }On{ }the{ }shared{ }projection{ }put{ }\begin{math}\mathnormal{r}_{0} = \dim L-\dim L_{0}\end{math}.{ }Then{ }\begin{math}\ell = \mathnormal{i}-1+\mathnormal{r}_{0} \leq \mathnormal{i}+(\mathnormal{j}-\mathnormal{a})_{+}\end{math}.{ }The{ }nonzero{ }terminal{ }minor{ }of{ }size{ }\begin{math}\mathnormal{r}_{0}\end{math}{ }has{ }integral{ }values{ }on{ }the{ }lifted{ }lattice.{ }Its{ }dual{ }Gram{ }index,{ }in{ }the{ }square{ }root{ }convention,{ }is{ }\begin{math}1,\mathnormal{N}^{\mathnormal{f}},\mathnormal{X}_{\gamma}/\mathnormal{D}_{\mathnormal{j}}\end{math}{ }for{ }ranks{ }\begin{math}0,1,2\end{math}{ }respectively.{ }The{ }last{ }value{ }follows{ }by{ }multiplying{ }\begin{math}\mathnormal{N}^{2}(1-|\mathnormal{y}|^{2})\end{math}{ }over{ }embeddings.

If{ }the{ }links{ }coincide{ }at{ }the{ }top,{ }let{ }\begin{math}\mathnormal{L}_{*}\end{math}{ }be{ }the{ }product{ }of{ }norms{ }of{ }split{ }places{ }at{ }which{ }the{ }residue{ }fixes{ }a{ }nonzero{ }frame{ }vector,{ }counting{ }the{ }conjugate{ }places{ }individually.{ }The{ }terminal{ }minor{ }index{ }is{ }at{ }least{ }\begin{math}\mathnormal{L}_{*}\end{math}.{ }Indeed{ }a{ }unit{ }determinant{ }at{ }any{ }such{ }place{ }would{ }make{ }the{ }two{ }integral{ }linear{ }forms{ }independent{ }on{ }the{ }terminal{ }quotient.{ }Both{ }vanish{ }on{ }\begin{math}\mathnormal{X}\end{math}{ }and{ }the{ }moved{ }isotropic{ }span.{ }Every{ }common{ }augmented-frame{ }vector{ }would{ }therefore{ }have{ }zero{ }terminal{ }components.{ }Start{ }with{ }the{ }nonzero{ }fixed{ }vector{ }and{ }take{ }its{ }last{ }isotropic{ }coefficients{ }\begin{math}\mathnormal{x}_{\mathnormal{b}},\mathnormal{y}_{\mathnormal{b}'}\end{math}.{ }For{ }a{ }linear{ }form{ }\begin{math}\lambda\end{math}{ }annihilating{ }both{ }prefixes{ }up{ }to{ }these{ }indices,{ }the{ }maps{ }\begin{math}1+\mathnormal{u} \mathnormal{v}\lambda\end{math}{ }with{ }that{ }common{ }vector{ }\begin{math}\mathnormal{v}\end{math}{ }lie{ }in{ }both{ }flag{ }unipotents.{ }Their{ }inverse{ }adjoints{ }at{ }the{ }conjugate{ }half{ }fix{ }the{ }frames{ }since{ }\begin{math}\mathnormal{v}\end{math}{ }pairs{ }trivially{ }with{ }them.{ }In{ }each{ }flag{ }lift{ }the{ }vector{ }and{ }form{ }in{ }the{ }corresponding{ }prefix{ }and{ }annihilator{ }coordinates.{ }The{ }two{ }reductions{ }intertwine{ }and{ }the{ }inverse-adjoint{ }reductions{ }do{ }also.{ }The{ }simple{ }phase{ }is{ }nontrivial{ }on{ }the{ }working{ }residue{ }field{ }because{ }the{ }conductor{ }is{ }integral{ }there{ }and{ }\begin{math}\mathnormal{g}\end{math}{ }has{ }valuation{ }one.{ }The{ }residue{ }compatibility{ }test{ }for{ }all{ }\begin{math}\mathnormal{u}\end{math}{ }gives
\begin{displaymath}
 \mathnormal{x}_{\mathnormal{b}}\lambda(\mathnormal{f}_{\mathnormal{b}+1}) = \mathnormal{y}_{\mathnormal{b}'}\lambda(\gamma \mathnormal{f}_{\mathnormal{b}'+1}) .
\end{displaymath}
The{ }annihilator{ }argument{ }produces{ }a{ }common{ }vector{ }with{ }these{ }coefficients{ }at{ }the{ }next{ }indices,{ }eventually{ }forcing{ }a{ }nonzero{ }terminal{ }component.{ }This{ }contradiction{ }applies{ }in{ }either{ }split{ }half{ }and{ }proves{ }the{ }index{ }bound{ }by{ }multiplication{ }of{ }coprime{ }local{ }factors.

More{ }explicitly,{ }this{ }last{ }argument{ }takes{ }place{ }over{ }one{ }residue
field.{ }If{ }the{ }terminal{ }image{ }had{ }unit{ }index,{ }reduction{ }of{ }its{ }two
forms{ }would{ }be{ }independent.{ }A{ }common{ }augmented-frame{ }vector
pairs{ }to{ }zero{ }with{ }the{ }integral{ }perpendicular,{ }so{ }independence
forces{ }both{ }of{ }its{ }terminal{ }coefficients{ }to{ }vanish.{ }It{ }is
therefore{ }a{ }common{ }isotropic{ }vector.{ }Write{ }its{ }two{ }last{ }nonzero
coefficients{ }as{ }\begin{math}\mathnormal{x}_{\mathnormal{b}},\mathnormal{y}_{\mathnormal{b}'}\end{math}.{ }Since{ }\begin{math}\lambda(\mathnormal{v}) = 0\end{math},{ }the
transvection{ }\begin{math}1+uv\lambda\end{math}{ }is{ }invertible{ }with{ }inverse
\begin{math}1-uv\lambda\end{math}.{ }It{ }preserves{ }both{ }flag{ }filtrations{ }and{ }acts
trivially{ }on{ }their{ }graded{ }pieces.{ }Its{ }conjugate{ }inverse{ }adjoint
fixes{ }both{ }augmented{ }frames{ }because{ }\begin{math}\mathnormal{v}\end{math}{ }is{ }perpendicular{ }to
them.{ }These{ }matrices{ }lift{ }in{ }the{ }integral{ }triangular{ }coordinates
of{ }the{ }two{ }flag{ }groups,{ }and{ }so{ }the{ }residue{ }compatibility
condition{ }applies{ }for{ }every{ }\begin{math}\mathnormal{u}\end{math}.

The{ }displayed{ }equality{ }of{ }phase{ }coefficients{ }says{ }that
\begin{math}\mathnormal{x}_{\mathnormal{b}} \mathnormal{f}_{\mathnormal{b}+1}-\mathnormal{y}_{\mathnormal{b}'}\gamma \mathnormal{f}_{\mathnormal{b}'+1}\end{math}{ }is{ }in
\begin{math}\mathnormal{X}_{\mathnormal{b}+1}+(\gamma \mathnormal{X})_{\mathnormal{b}'+1}\end{math},{ }by{ }the{ }double-annihilator{ }identity
over{ }the{ }residue{ }field.{ }Moving{ }the{ }two{ }summands{ }to{ }opposite
sides{ }gives{ }another{ }common{ }vector{ }with{ }last{ }coefficients
\begin{math}\mathnormal{x}_{\mathnormal{b}},\mathnormal{y}_{\mathnormal{b}'}\end{math}{ }at{ }indices{ }\begin{math}\mathnormal{b}+1,\mathnormal{b}'+1\end{math}.{ }Both{ }remain{ }nonzero.
Iteration{ }reaches{ }the{ }terminal{ }index{ }on{ }at{ }least{ }one{ }side,
contradicting{ }the{ }zero-terminal{ }conclusion.{ }This{ }proof{ }uses
linear{ }duality{ }and{ }the{ }nontrivial{ }residue{ }character;{ }it{ }uses{ }no
positivity{ }of{ }a{ }finite-field{ }Hermitian{ }form.

Put{ }\begin{math}\mathnormal{L}' = \mathnormal{L}_{*}\end{math}{ }in{ }this{ }case{ }and{ }\begin{math}1\end{math}{ }otherwise.{ }Apply{ }Gram{ }Cauchy-Schwarz{ }to{ }the{ }nonzero{ }terminal{ }minor.{ }Since{ }the{ }dual{ }factor{ }is{ }at{ }most{ }\begin{math}\max(\mathnormal{N}^{\mathnormal{f}},\mathnormal{X}_{\gamma}/\mathnormal{D}_{\mathnormal{j}})\end{math},{ }(D.38){ }gives,{ }for{ }the{ }third{ }diagonal{ }lattice{ }\begin{math}\mathnormal{Y}_{\gamma}\end{math},
\begin{displaymath}
 \mathnormal{L}' \mathnormal{d}_{\mathnormal{c}}(\mathnormal{V})\mathnormal{F}_{\gamma} \mathnormal{d}_{\gamma} \operatorname{disc}_{\mathnormal{Q}}(\mathnormal{Y}_{\gamma}) \leq \mathnormal{B}_{\mathnormal{j}} .
\end{displaymath}
The{ }difference{ }pairing{ }between{ }the{ }complements{ }modulo{ }\begin{math}\mathnormal{L}\end{math}{ }is{ }nondegenerate,{ }as{ }both{ }links{ }are{ }maximal{ }isotropic.{ }On{ }integral{ }lifts{ }\begin{math}\mathnormal{v},\mathnormal{w}\end{math}{ }its{ }value{ }is{ }\begin{math}\mathnormal{v}^{*}\mathnormal{h}(1-\gamma\gamma'^{-1})\mathnormal{w}\end{math}.{ }This{ }is{ }divisible{ }by{ }\begin{math}\mathnormal{g}\end{math}{ }by{ }equality{ }of{ }residues.{ }The{ }determinant{ }therefore{ }has{ }index{ }at{ }least{ }\begin{math}\mathnormal{g}^{2if}\end{math}.{ }On{ }the{ }other{ }hand{ }the{ }difference{ }form{ }is{ }twice{ }a{ }\begin{math}\mathnormal{Q}\end{math}-unitary{ }change,{ }so{ }the{ }same{ }index{ }is{ }at{ }most{ }\begin{math}2^{2if}\operatorname{disc}_{\mathnormal{Q}}(\mathnormal{Y}_{\gamma})\operatorname{disc}_{\mathnormal{Q}}(\mathnormal{Y}_{\gamma'})\end{math}.{ }Combining{ }gives
\[
 \NumberedFormula{\sqrt{\mathnormal{B}_{\mathnormal{j}} \mathnormal{B}_{\mathnormal{j}}'} \geq
 (\mathnormal{g}/2)^{if}\mathnormal{L}'\mathnormal{d}_{\mathnormal{c}}(\mathnormal{V})\sqrt{\mathnormal{F}_{\gamma} \mathnormal{F}_{\gamma'}\mathnormal{d}_{\gamma} \mathnormal{d}_{\gamma'}} .}\tag{D.39}
\]

In{ }the{ }expansion{ }by{ }links{ }keep{ }only{ }the{ }selected{ }diagonal{ }top{ }squares.{ }In{ }a{ }discarded{ }pair,{ }(D.30){ }and{ }(D.39){ }now{ }give
\begin{displaymath}
 \mathnormal{u}_{\mathnormal{j}}(\gamma)\mathnormal{u}_{\mathnormal{j}}(\gamma') \leq
 \frac{\tau^{4}\mathcal{D}_{\mathnormal{j}} (2\tau^{2})^{\ell}(2/\mathnormal{g})^{ikf}}{(\mathnormal{L}')^{\mathnormal{k}}}
 \sqrt{\omega(\gamma,\gamma')\omega(\gamma',\gamma)} .
\end{displaymath}
Here{ }the{ }full{ }power{ }\begin{math}\mathnormal{d}_{\mathnormal{c}}(\mathnormal{V})^{-\mathnormal{k}-1}\end{math}{ }was{ }kept{ }and{ }only{ }factors{ }of{ }size{ }at{ }most{ }one{ }were{ }dropped.{ }Write{ }\begin{math}\eta = 2\tau^{2}(\mathnormal{b}/\mathnormal{g})^{kf}\end{math}.{ }Indeed{ }\begin{math}\eta = 2(\mathnormal{b}^{3/2}/\mathnormal{g})^{kf}\leq1\end{math}{ }and{ }\begin{math}\tau^{18}\eta \mathnormal{M} = 2(\mathnormal{b}^{6}/\mathnormal{g})^{kf}\mathnormal{M} \leq \mathnormal{D}\end{math}{ }by{ }the{ }ratio{ }estimate{ }of{ }calculation{ }D.7.{ }For{ }\begin{math}\mathnormal{C}_{*} \geq \mathnormal{D}\end{math},{ }require{ }also{ }\begin{math}\mathnormal{C}_{*} \geq \tau^{20}\mathnormal{D}\end{math}{ }if{ }level{ }zero{ }occurs{ }and{ }\begin{math}\mathnormal{C}_{*} \geq \tau^{12}\mathnormal{M}/\mathnormal{L}_{*}^{\mathnormal{k}}\end{math}{ }for{ }omitted{ }common{ }top{ }links.{ }Then{ }the{ }coefficient{ }is{ }\begin{math}\leq \mathnormal{C}_{*}/\tau^{3}\end{math}.{ }Indeed{ }for{ }\begin{math}\mathnormal{j} \leq \mathnormal{a}\end{math}{ }it{ }is{ }at{ }most{ }\begin{math}\tau^{17-32\mathnormal{j}}\mathnormal{D}\eta^{\mathnormal{i}}\end{math}.{ }For{ }\begin{math}\mathnormal{j} = \mathnormal{n}\end{math}{ }with{ }\begin{math}\mathnormal{i} > 0\end{math}{ }it{ }is{ }at{ }most{ }\begin{math}2\tau^{6}\eta \mathnormal{M}\end{math},{ }and{ }with{ }\begin{math}\mathnormal{i} = 0\end{math}{ }it{ }is{ }at{ }most{ }\begin{math}2\tau^{6}\mathnormal{M}/\mathnormal{L}_{*}^{\mathnormal{k}}\end{math}.{ }Each{ }claim{ }follows{ }by{ }\begin{math}\ell \leq \mathnormal{i}+(\mathnormal{j}-\mathnormal{a})_{+}\end{math}.
For{ }the{ }extra{ }first{ }discriminant{ }power{ }in{ }(D.30),{ }(D.39){ }also
gives{ }\begin{math}\sqrt{\mathnormal{B}_{\mathnormal{j}}\mathnormal{B}_{\mathnormal{j}}'} \geq \mathnormal{d}_{\mathnormal{c}}(\mathnormal{V})\end{math}:{ }every{ }other{ }factor{ }on{ }its
right{ }is{ }at{ }least{ }one,{ }since{ }\begin{math}\mathnormal{g} > 2\end{math}.{ }Use{ }(D.39){ }for{ }the{ }\begin{math}\mathnormal{k}\end{math}th
power{ }and{ }this{ }weaker{ }inequality{ }for{ }the{ }remaining{ }first{ }power.
This{ }explains{ }why{ }the{ }exponent{ }in{ }\begin{math}\omega\end{math}{ }is{ }\begin{math}-\mathnormal{k}-1\end{math}.

Use{ }\begin{math}2\sqrt{uv} \leq \mathnormal{u}+\mathnormal{v}\end{math}{ }and{ }(D.36){ }on{ }each{ }level.{ }A{ }pair{ }determines{ }its{ }residue{ }and{ }thus{ }occurs{ }once.{ }The{ }squared{ }cost{ }on{ }a{ }discarded{ }level{ }is{ }at{ }most{ }\begin{math}2\mathnormal{C}_{*}/\tau \leq \mathnormal{b}^{-30}4^{-(\mathnormal{n}-\mathnormal{j})}\mathnormal{C}_{*}\end{math}{ }since{ }\begin{math}\tau \geq \mathnormal{b}^{\mathnormal{n}+31}\end{math}.{ }The{ }sum{ }of{ }square{ }roots{ }over{ }\begin{math}\mathnormal{j} < \mathnormal{n}\end{math}{ }is{ }at{ }most{ }\begin{math}\mathnormal{b}^{-15}\sqrt{\mathnormal{C}_{*}}\end{math}.{ }If{ }\begin{math}\mathnormal{w}_{*}\end{math}{ }bounds{ }the{ }retained{ }normalized{ }diagonal{ }sum,{ }adding{ }the{ }top{ }error{ }and{ }(D.27){ }gives
\[
 \NumberedFormula{\|\mathcal{A}\|_{\Omega} \leq \sqrt{\mathnormal{w}_{*}}+3\mathnormal{b}^{-15}\sqrt{\mathnormal{C}_{*}}.}\tag{D.40}
\]
On{ }\begin{math}\Omega_{\mathnormal{A}}\end{math}{ }take{ }\begin{math}\mathnormal{C}_{*} = \mathnormal{M}_{\mathnormal{A}} = \mathnormal{b}^{-6\mathnormal{k}|\mathnormal{A}|}\mathnormal{M} \geq \tau^{20}\mathnormal{D}\end{math}.{ }For{ }proper{ }\begin{math}\mathnormal{A}\end{math}{ }the{ }open-link{ }calculation{ }supplies{ }\begin{math}\mathnormal{w}_{*} = (1+\mathnormal{b}^{-4})\mathnormal{M}_{\mathnormal{A}}\end{math}.{ }For{ }full{ }\begin{math}\mathnormal{A}\end{math}{ }discard{ }all{ }links,{ }since{ }\begin{math}\mathnormal{L}_{*} \geq \mathnormal{g}_{0}^{\mathnormal{f}}\end{math}{ }implies{ }\begin{math}\tau^{12}\mathnormal{M}/\mathnormal{L}_{*}^{\mathnormal{k}} \leq \mathnormal{M}_{\mathnormal{A}}\end{math}.{ }For{ }the{ }proper{ }subset,{ }division{ }of{ }(D.40){ }by{ }\begin{math}\sqrt{\mathnormal{M}_{\mathnormal{A}}}\end{math}
and{ }squaring{ }give
\begin{displaymath}
  1+\mathnormal{b}^{-4}+6\mathnormal{b}^{-15}\sqrt{1+\mathnormal{b}^{-4}}+9\mathnormal{b}^{-30}\leq1+4\mathnormal{b}^{-4}.
\end{displaymath}
Indeed{ }for{ }\begin{math}\mathnormal{b}\geq2\end{math}{ }the{ }last{ }two{ }terms{ }divided{ }by{ }\begin{math}\mathnormal{b}^{-4}\end{math}{ }are
at{ }most{ }\begin{math}12/2^{11}+9/2^{26} < 3\end{math}.{ }For{ }the{ }full{ }subset{ }only
\begin{math}9\mathnormal{b}^{-30}\end{math}{ }remains.{ }This{ }gives{ }(D.16).{ }On{ }\begin{math}JG_{\mathnormal{i}}\end{math}{ }delete{ }\begin{math}\mathnormal{S}(\mathnormal{F})\end{math},{ }so{ }level{ }zero{ }is{ }absent.{ }Here{ }both{ }split{ }halves{ }fix{ }the{ }first{ }isotropic{ }vector{ }away{ }from{ }\begin{math}\mathnormal{G}_{\mathnormal{i}}\end{math}{ }and{ }\begin{math}\mathnormal{L}_{*} = \mathnormal{g}_{1-\mathnormal{i}}^{2\mathnormal{f}}\end{math}.{ }As{ }\begin{math}\mathnormal{g}_{\mathnormal{i}}/\mathnormal{g}_{1-\mathnormal{i}} \leq \mathnormal{b}\end{math},
\begin{displaymath}
 \tau^{12}\mathnormal{M}/\mathnormal{L}_{*}^{\mathnormal{k}} \leq (\mathnormal{b}^{4}/\mathnormal{g})^{kf}\mathnormal{M} \leq \tfrac{1}{2} \mathnormal{b}^{-2kf}\mathnormal{D} .
\end{displaymath}
Taking{ }\begin{math}\mathnormal{w}_{*} = 0,\mathnormal{C}_{*} = \mathnormal{D}\end{math}{ }gives{ }the{ }complementary{ }energy{ }\begin{math}\leq9\mathnormal{b}^{-30}\mathnormal{D} \leq \mathnormal{b}^{-12}\mathnormal{D}\end{math},{ }which{ }is{ }(D.17).{ }All{ }bounds{ }refer{ }to{ }the{ }original{ }class{ }coordinates.{ }No{ }estimate{ }on{ }individual{ }uncut{ }open{ }orbits{ }follows{ }from{ }the{ }summed{ }bound.
Indeed{ }\begin{math}\mathnormal{M}_{\mathnormal{A}} \geq \mathnormal{b}^{-6kf}\tau^{44}\mathnormal{D} = \tau^{20}\mathnormal{D}\end{math}{ }in{ }the{ }first
application.{ }For{ }full{ }\begin{math}\mathnormal{A}\end{math}{ }the{ }omitted{ }common{ }top{ }links{ }satisfy
\begin{displaymath}
 \frac{\tau^{12}\mathnormal{M}}{\mathnormal{L}_{*}^{\mathnormal{k}}}
 \leq \mathnormal{b}^{-7kf}\mathnormal{M} \leq \mathnormal{M}_{\mathnormal{A}},
\end{displaymath}
because{ }\begin{math}\mathnormal{L}_{*} \geq \mathnormal{g}_{0}^{\mathnormal{f}} \geq \mathnormal{b}^{10\mathnormal{f}}\end{math}.{ }For{ }\begin{math}JG_{\mathnormal{i}}\end{math}{ }the{ }level-zero
terms{ }have{ }already{ }been{ }identified{ }with{ }\begin{math}\mathnormal{S}(\mathnormal{F})\end{math}{ }and{ }deleted,{ }so
the{ }extra{ }requirement{ }\begin{math}\tau^{20}\mathnormal{D}\end{math}{ }is{ }absent.{ }Finally{ }the{ }block
of{ }the{ }original{ }matrix{ }is{ }\begin{math}\overline{\mathnormal{A}_{\mathrm{all}}}/\nu\end{math},{ }and{ }its
subtracted{ }block{ }is{ }the{ }similarly{ }normalized{ }\begin{math}\mathnormal{S}(\mathnormal{F})\end{math}{ }amplitude.
The{ }division{ }by{ }\begin{math}\nu^{2}\end{math}{ }is{ }therefore{ }exactly{ }the{ }one{ }used{ }in
the{ }two{ }energy{ }sums,{ }with{ }no{ }further{ }scaling{ }of{ }the{ }column{ }map.
\par\medskip
We{ }return{ }to{ }the{ }row{ }selection{ }notation{ }of{ }calculation{ }D.7,{ }in{ }which{ }\begin{math}\mathnormal{h} = \mathnormal{m}/2\end{math}{ }and{ }\begin{math}\mathnormal{n}\end{math}{ }is{ }the{ }number{ }of{ }selected{ }rows.{ }The{ }quantities{ }\begin{math}\mathnormal{D},\mathnormal{M}_{\mathnormal{A}},\Theta\end{math}{ }refer{ }to{ }the{ }two{ }estimates{ }just{ }proved.
\arithmeticsubsection{A finite Fourier calculation and the second moment}

On{ }one{ }split{ }factor{ }let{ }\begin{math}\mathfrak{u}\end{math}{ }be{ }the{ }strict{ }block{ }upper{ }algebra{ }for{ }block{ }sizes{ }\begin{math}(1^{\mathnormal{a}},\mathnormal{k}+1,1^{\mathnormal{a}})\end{math}.{ }The{ }finite{ }phase{ }on{ }\begin{math}1+\mathnormal{X}\end{math}{ }is{ }\begin{math}\psi(\operatorname{tr}(\mathnormal{J}_{0}\mathnormal{X}))\end{math}{ }for{ }a{ }lower{ }shift{ }\begin{math}\mathnormal{J}_{0}\end{math}{ }along{ }the{ }frame,{ }terminal{ }vector{ }and{ }reversed{ }dual{ }frame.{ }This{ }uses{ }the{ }nonzero{ }coefficients{ }at{ }both{ }split{ }halves,{ }made{ }one{ }by{ }a{ }diagonal{ }basis{ }change.{ }Extend{ }by{ }zero.{ }In{ }the{ }counting{ }Fourier{ }transform{ }on{ }matrices,{ }the{ }transform{ }of{ }the{ }corresponding{ }function{ }of{ }\begin{math}\mathnormal{X}\end{math}{ }is
\begin{math}|\mathfrak{u}|\,1_{\mathnormal{J}_{0}+\mathfrak{u}^{\perp}}\end{math}{ }by{ }orthogonality.{ }Averaging{ }over{ }conjugation{ }commutes{ }with{ }this{ }transform.{ }Since{ }\begin{math}\mathnormal{X}\mapsto1+\mathnormal{X}\end{math}{ }takes{ }the{ }nilpotent{ }support{ }into{ }the{ }group,{ }Plancherel{ }gives
\begin{displaymath}
 \|\chi^{\natural}\|_{2}^{2} = |\mathfrak{u}|^{2}\mathbb{E}_{\mathnormal{A}} \mathnormal{p}(\mathnormal{A})^{2},
 \qquad \mathnormal{p}(\mathnormal{A}) = \Pr_{\mathnormal{g}}(\mathnormal{g}^{-1}Ag \in \mathnormal{J}_{0}+\mathfrak{u}^{\perp})
\end{displaymath}
with{ }\begin{math}\mathnormal{A}\end{math}{ }uniform{ }on{ }all{ }matrices{ }and{ }\begin{math}\mathnormal{g}\end{math}{ }uniform{ }on{ }invertible{ }matrices.

The{ }lower-block{ }prescriptions{ }generate{ }successive{ }vectors{ }and{ }covectors{ }by{ }applying{ }\begin{math}\mathnormal{A}\end{math}{ }and{ }adding{ }earlier{ }ones.{ }If{ }their{ }initial{ }pair{ }is{ }\begin{math}\mathnormal{v},\lambda\end{math},{ }the{ }duality{ }relations{ }are{ }\begin{math}\lambda \mathnormal{A}^{\mathnormal{j}}\mathnormal{v} = 0\end{math}{ }for{ }\begin{math}0 \leq \mathnormal{j} < 2\mathnormal{a}\end{math}{ }and{ }\begin{math}\lambda \mathnormal{A}^{2\mathnormal{a}}\mathnormal{v} = 1\end{math}.{ }A{ }dependence{ }through{ }degree{ }\begin{math}\mathnormal{j}\leq2\mathnormal{a}\end{math}{ }contradicts{ }these{ }relations{ }after{ }multiplying{ }by{ }\begin{math}\mathnormal{A}^{2\mathnormal{a}-\mathnormal{j}}\end{math}.{ }For{ }any{ }independent{ }sequence{ }there{ }are{ }\begin{math}\mathnormal{q}^{\mathnormal{k}}\end{math}{ }covectors,{ }\begin{math}\mathnormal{q}^{\mathnormal{a}(\mathnormal{a}+1)}\end{math}{ }triangular{ }changes,{ }and{ }a{ }constant{ }number{ }of{ }completions.{ }Indeed{ }the{ }remaining{ }\begin{math}\mathnormal{k}\end{math}{ }middle{ }vectors{ }lift{ }a{ }basis{ }of{ }the{ }common{ }kernel{ }modulo{ }the{ }\begin{math}\mathnormal{a}\end{math}{ }frame{ }vectors,{ }and{ }the{ }\begin{math}\mathnormal{a}\end{math}{ }final{ }vectors{ }lie{ }in{ }prescribed{ }evaluation{ }fibres{ }of{ }dimension{ }\begin{math}\mathnormal{r}-\mathnormal{a}-1\end{math}.{ }Thus{ }\begin{math}\mathnormal{p}\end{math}{ }is{ }proportional{ }to{ }the{ }fraction{ }\begin{math}\mathnormal{d}(\mathnormal{A})\end{math}{ }of{ }independent{ }starts.{ }Since{ }\begin{math}\mathbb{E} \mathnormal{p} = |\mathfrak{u}|^{-1}\end{math}{ }and{ }a{ }random{ }linear{ }map{ }sends{ }each{ }new{ }independent{ }input{ }to{ }a{ }uniform{ }vector,
\begin{displaymath}
 \|\chi^{\natural}\|_{2}^{2} = \frac{\mathbb{E} \mathnormal{d}^{2}}{(\mathbb{E} \mathnormal{d})^{2}}
 \leq \frac{1}{\mathbb{E} \mathnormal{d}} = \prod_{\mathnormal{j} = 0}^{2\mathnormal{a}}(1-\mathnormal{q}^{\mathnormal{j}-\mathnormal{r}})^{-1}.
\end{displaymath}
Across{ }\begin{math}2\mathnormal{f}\end{math}{ }factors{ }the{ }denominator{ }is{ }at{ }least{ }\begin{math}1-2\mathnormal{f}/(\mathnormal{q}_{\min}^{\mathnormal{k}}(\mathnormal{q}_{\min}-1)) > 1/2\end{math}.{ }Each{ }one-factor-group{ }average{ }thus{ }has{ }squared{ }counting{ }norm{ }at{ }most{ }two.

To{ }pass{ }from{ }(D.16){ }to{ }the{ }whole{ }group,{ }maximize{ }\begin{math}\mathnormal{b}^{6\mathnormal{k}|\mathnormal{A}|}\mathnormal{m}_{\mathnormal{A}}\end{math}{ }over{ }the{ }prescribed{ }data,{ }where{ }\begin{math}\mathnormal{m}_{\mathnormal{A}} = \sum_{\mathnormal{s} \in \mathnormal{F}_{\mathnormal{A}}}\Theta(\mathnormal{s})\end{math}.{ }At{ }a{ }missing{ }place{ }every{ }further{ }allowed{ }stabilizer{ }has{ }mass{ }at{ }most{ }\begin{math}\mathnormal{Y} = \mathnormal{b}^{-6\mathnormal{k}}\mathnormal{m}_{\mathnormal{A}}\end{math}.{ }Write{ }a{ }leading{ }block{ }of{ }size{ }\begin{math}\mathnormal{l}\end{math}{ }as{ }\begin{math}\mathnormal{A}_{1}^{\mathnormal{t}}\pi(\mathnormal{s})\mathnormal{A}_{0}\end{math}.{ }For{ }nonzero{ }\begin{math}\mathnormal{y},\mathnormal{z}\end{math}{ }the{ }phase{ }sum{ }weighted{ }by{ }\begin{math}\Theta(\mathnormal{s})\end{math}{ }has{ }modulus{ }at{ }most{ }\begin{math}\mathnormal{q}^{\mathnormal{r}/2}\mathnormal{Y}\end{math}.{ }Indeed{ }\begin{math}\Theta(\mathnormal{s})\end{math}{ }is{ }the{ }matrix{ }coefficient{ }of{ }\begin{math}PP^{*}\end{math}{ }under{ }unitary{ }conjugation.{ }Take{ }vectors{ }\begin{math}\mathnormal{u}_{\mathnormal{s}}\end{math}{ }with{ }Gram{ }entries{ }\begin{math}\Theta(\mathnormal{s}^{-1}\mathnormal{t})\end{math}{ }and{ }tensor{ }them{ }separately{ }with{ }the{ }delta{ }vector{ }at{ }\begin{math}\pi(\mathnormal{s})\mathnormal{A}_{0}\mathnormal{z}\end{math}{ }and{ }the{ }normalized{ }Fourier{ }vector{ }indexed{ }by{ }\begin{math}\pi(\mathnormal{s})^{-\mathnormal{t}}\mathnormal{A}_{1}\mathnormal{y}\end{math}.{ }Each{ }summed{ }tensor{ }has{ }squared{ }norm{ }at{ }most{ }\begin{math}|\mathnormal{F}_{\mathnormal{A}}|\mathnormal{Y}\end{math}{ }by{ }the{ }stabilizer{ }test.{ }Their{ }mixed{ }pairing{ }gives{ }the{ }phase{ }sum{ }times{ }\begin{math}|\mathnormal{F}_{\mathnormal{A}}|\mathnormal{q}^{-\mathnormal{r}/2}\end{math}{ }by{ }grouping{ }the{ }relative{ }translates.

The{ }left{ }kernel{ }count{ }is{ }the{ }sum{ }over{ }\begin{math}\mathnormal{y}\end{math}{ }and{ }average{ }over{ }\begin{math}\mathnormal{z}\end{math}{ }of{ }the{ }phase.{ }A{ }singular{ }block{ }contributes{ }at{ }least{ }\begin{math}\mathnormal{q}\end{math}{ }and{ }the{ }axes{ }cost{ }at{ }most{ }\begin{math}2\mathnormal{m}_{\mathnormal{A}}\end{math}.{ }Hence{ }the{ }singular{ }mass{ }is{ }at{ }most
\begin{math}(2\mathnormal{m}_{\mathnormal{A}}+\mathnormal{q}^{\mathnormal{l}+\mathnormal{r}/2}\mathnormal{Y})/\mathnormal{q}\leq3\mathnormal{m}_{\mathnormal{A}}/\mathnormal{q}\end{math}
since{ }\begin{math}11(\mathnormal{l}+\mathnormal{r}/2)\leq6\mathnormal{k}\end{math}.{ }Summing{ }over{ }\begin{math}\mathnormal{l} \leq \mathnormal{h}\end{math}{ }loses{ }at{ }most{ }\begin{math}\mathnormal{b}^{-4}\mathnormal{m}_{\mathnormal{A}}\end{math}.{ }For{ }the{ }full{ }set{ }there{ }is{ }no{ }loss.{ }Comparing{ }the{ }maximizing{ }choice{ }with{ }the{ }empty{ }choice{ }gives
\begin{math}\sum_{\mathnormal{G}}\Theta \leq (1+4\mathnormal{b}^{-4})\mathnormal{M}/(1-\mathnormal{b}^{-4}) \leq (1+9\mathnormal{b}^{-4})\mathnormal{M}\end{math}.

For{ }\begin{math}\mathnormal{T}_{\mathnormal{s}} = \mathnormal{P}_{\mathnormal{W}}\rho(\mathnormal{s})\mathnormal{P}\end{math}{ }put{ }\begin{math}\mathnormal{H} = |\mathnormal{G}|^{-1}\sum_{\mathnormal{s}} \mathnormal{T}_{\mathnormal{s}}\mathnormal{T}_{\mathnormal{s}}^{*}\end{math}.{ }Without{ }the{ }projections{ }the{ }squared{ }Hilbert-Schmidt{ }norm{ }of{ }this{ }average{ }is{ }\begin{math}|\mathnormal{G}|^{-2}\sum_{\mathnormal{s},\mathnormal{t}}\|\mathnormal{K}(\mathnormal{s}^{-1}\mathnormal{t})\|_{\mathrm{HS}}^{2}\end{math}.{ }Compression{ }decreases{ }it,{ }so{ }(D.14){ }gives
\[
 \NumberedFormula{ \mathnormal{R}\operatorname{tr}(\mathnormal{H}^{2})/\mathnormal{C}^{2}\leq1+9\mathnormal{b}^{-4}.}\tag{D.41}
\]

\arithmeticsubsection{The diagonal deficit and the selection}

Put{ }\begin{math}\mathnormal{E}(\mathnormal{s}) = \mathnormal{K}(\mathnormal{s})-\mathnormal{T}(\mathnormal{s})\end{math},{ }\begin{math}\mathnormal{D}_{\mathnormal{i}} = \mathnormal{J} \cap \mathnormal{G}_{\mathnormal{i}}\end{math},{ }\begin{math}\tau_{\mathnormal{i}} = \mathnormal{T}|_{\mathnormal{D}_{\mathnormal{i}}}\end{math}{ }and
\begin{math}\Delta_{\mathnormal{i}} = \mathnormal{D}^{-1}\sum_{\mathnormal{s} \in JG_{\mathnormal{i}}}\|\mathnormal{E}(\mathnormal{s})\|_{\mathrm{HS}}^{2} \leq \mathnormal{b}^{-12}\end{math}.
Left{ }covariance{ }and{ }adjunction{ }give{ }\begin{math}\mathnormal{E}(ud) = \mathnormal{E}(\mathnormal{u})\tau_{\mathnormal{i}}(\mathnormal{d})\end{math}{ }for{ }\begin{math}\mathnormal{u} \in \mathnormal{G}_{\mathnormal{i}}\end{math},{ }\begin{math}\mathnormal{d} \in \mathnormal{D}_{\mathnormal{i}}\end{math}.{ }Each{ }element{ }of{ }\begin{math}JG_{\mathnormal{i}}\end{math}{ }has{ }\begin{math}|\mathnormal{D}_{\mathnormal{i}}|\end{math}{ }presentations{ }in{ }\begin{math}\mathnormal{J} \times \mathnormal{G}_{\mathnormal{i}}\end{math}.{ }Consequently{ }the{ }block{ }row{ }\begin{math}\mathnormal{B} = (\mathnormal{E}(\mathnormal{u}))_{uD_{\mathnormal{i}}}\end{math},{ }with{ }one{ }representative{ }per{ }coset,{ }has{ }squared{ }Hilbert-Schmidt{ }norm{ }\begin{math}\mathnormal{C}\Delta_{\mathnormal{i}}\end{math}.

In{ }the{ }induced{ }space{ }of{ }functions{ }\begin{math}\mathnormal{f}(ud) = \tau_{\mathnormal{i}}(\mathnormal{d})^{-1}\mathnormal{f}(\mathnormal{u})\end{math}{ }with{ }norm{ }summed{ }over{ }cosets,{ }embed{ }\begin{math}\mathnormal{v}\end{math}{ }as{ }\begin{math}\iota \mathnormal{v}\end{math}{ }supported{ }on{ }\begin{math}\mathnormal{D}_{\mathnormal{i}}\end{math}{ }with{ }value{ }\begin{math}\mathnormal{v}\end{math}{ }at{ }one.{ }A{ }central{ }orthogonal{ }idempotent{ }\begin{math}\mathnormal{a}'\end{math}{ }acts{ }by{ }a{ }projection{ }\begin{math}\Pi\end{math}.{ }Evaluating{ }the{ }convolution{ }on{ }\begin{math}\iota \mathnormal{v}\end{math}{ }gives
\begin{displaymath}
 \mathnormal{U} = \iota^{*}\Pi\iota = \sum_{\mathnormal{d} \in \mathnormal{D}_{\mathnormal{i}}}\mathnormal{a}'(\mathnormal{d})\tau_{\mathnormal{i}}(\mathnormal{d}),\qquad
 \mathnormal{X} = \mathnormal{B}\Pi\iota = \sum_{\mathnormal{s} \in \mathnormal{G}_{\mathnormal{i}}}\mathnormal{a}'(\mathnormal{s})\mathnormal{E}(\mathnormal{s}).
\end{displaymath}
Thus{ }\begin{math}\|\mathnormal{X}\|_{\mathrm{HS}}^{2} \leq \mathnormal{C}\Delta_{\mathnormal{i}}\end{math}{ }and{ }\begin{math}|\operatorname{tr}\mathnormal{X}|\leq \sqrt{\mathnormal{C}\Delta_{\mathnormal{i}}\operatorname{tr}\mathnormal{U}}\end{math}.{ }For{ }\begin{math}\mathnormal{a}' = \mathnormal{a}_{\mathnormal{i}}\end{math},{ }centrality,{ }the{ }phase{ }calculation{ }and{ }\begin{math}\|\mathnormal{a}_{\mathnormal{i}}\|_{2}^{2} = \mathnormal{a}_{\mathnormal{i}}(1)\end{math}{ }imply
\begin{math}\mathnormal{p}_{\mathnormal{i}} = \mathnormal{C}^{-1}\operatorname{tr}\mathnormal{U} \leq \sqrt{2\beta_{\mathnormal{i}}} \leq \mathnormal{b}^{-4}\end{math}.
Taking{ }instead{ }the{ }identity{ }gives{ }\begin{math}\|\mathnormal{P}^{*}\mathnormal{P}-\mathnormal{I}\|_{\mathrm{HS}}^{2} \leq \mathnormal{C}\Delta_{\mathnormal{i}}\end{math}.{ }Since{ }\begin{math}\mathnormal{I}-\mathnormal{P}_{\mathnormal{W}} \leq \rho(\mathnormal{a}_{0})+\rho(\mathnormal{a}_{1})\end{math}{ }and{ }the{ }trace{ }of{ }the{ }positive{ }part{ }is{ }the{ }supremum{ }against{ }positive{ }contractions,{ }we{ }obtain
\[
 \NumberedFormula{ \mathnormal{d}_{+} = \mathnormal{C}^{-1}\operatorname{tr}(\mathnormal{I}-\mathnormal{P}^{*}\mathnormal{P}_{\mathnormal{W}}\mathnormal{P})_{+}
 \leq \min_{\mathnormal{i}}\sqrt{\Delta_{\mathnormal{i}}}+\sum_{\mathnormal{i}}(\mathnormal{p}_{\mathnormal{i}}+\sqrt{\mathnormal{p}_{\mathnormal{i}}\Delta_{\mathnormal{i}}})
 \leq5\mathnormal{b}^{-4}.}\tag{D.42}
\]
In{ }particular{ }\begin{math}\operatorname{tr}(\mathnormal{P}^{*}\mathnormal{P}_{\mathnormal{W}}\mathnormal{P}) > 0\end{math}{ }and{ }\begin{math}\mathnormal{R} > 0\end{math}.

\paragraph{Selecting translates by the centered second moment.}
Write{ }\begin{math}\mathnormal{I}_{\mathnormal{W}}\end{math}{ }for{ }the{ }identity{ }of{ }\begin{math}\mathnormal{W}\end{math}{ }and{ }set{ }\begin{math}\mathnormal{A} = \mathnormal{P}^{*}\mathnormal{P}_{\mathnormal{W}}\mathnormal{P}\end{math}.
The{ }operator{ }\begin{math}\mathnormal{T}_{\mathnormal{s}}^{*}\mathnormal{T}_{\mathnormal{s}}\end{math}{ }is{ }\begin{math}\mathnormal{A}\end{math}{ }for{ }every{ }\begin{math}\mathnormal{s}\end{math}{ }by{ }centrality.
Consequently{ }\begin{math}\operatorname{tr}\mathnormal{H} =\operatorname{tr}\mathnormal{A} \geq \mathnormal{C}(1-\mathnormal{d}_{+})\end{math}.
The{ }zero{ }eigenvalues{ }of{ }\begin{math}\mathnormal{A}\end{math}{ }contribute{ }their{ }multiplicities{ }to
\begin{math}\operatorname{tr}(\mathnormal{I}-\mathnormal{A})_{+}\end{math}.{ }In{ }particular{ }\begin{math}\mathnormal{R} \geq \mathnormal{C}(1-\mathnormal{d}_{+})\end{math},{ }so
\begin{math}\mathnormal{C}\leq2\mathnormal{R}\end{math}{ }for{ }all{ }sufficiently{ }large{ }scales.{ }Expanding{ }the{ }square
and{ }using{ }(D.41){ }and{ }(D.42){ }gives
\begin{displaymath}
 \mathnormal{R}\left\|\mathnormal{H}/\mathnormal{C}-\mathnormal{I}_{\mathnormal{W}}/\mathnormal{R}\right\|_{\mathrm{HS}}^{2}
 = \mathnormal{R}\operatorname{tr}(\mathnormal{H}^{2})/\mathnormal{C}^{2}-2\operatorname{tr}(\mathnormal{H})/\mathnormal{C}+1
 \leq19\mathnormal{b}^{-4}.
\end{displaymath}
For{ }\begin{math}\mathnormal{F} \subset \mathnormal{W}\end{math}{ }put{ }\begin{math}\mathnormal{d} = (\mathnormal{R}-\dim F)/\mathnormal{R}\end{math}{ }within{ }this{ }paragraph{ }and
let{ }\begin{math}\mathnormal{Q}_{\mathnormal{s}}\end{math}{ }project{ }onto{ }\begin{math}\mathnormal{T}_{\mathnormal{s}}^{-1}\mathnormal{F}\end{math}.{ }Since{ }\begin{math}\mathnormal{T}_{\mathnormal{s}}\mathnormal{Q}_{\mathnormal{s}}\end{math}{ }takes{ }values
in{ }\begin{math}\mathnormal{F}\end{math},{ }positivity{ }and{ }\begin{math}\mathnormal{Q}_{\mathnormal{s}} \leq \mathnormal{I}\end{math}{ }give
\begin{displaymath}
 \operatorname{rank}\mathnormal{Q}_{\mathnormal{s}}-Cd_{+}
 \leq\operatorname{tr}(\mathnormal{Q}_{\mathnormal{s}} \mathnormal{A})
 =\operatorname{tr}(\mathnormal{P}_{\mathnormal{F}} \mathnormal{T}_{\mathnormal{s}} \mathnormal{Q}_{\mathnormal{s}} \mathnormal{T}_{\mathnormal{s}}^{*})
 \leq\operatorname{tr}(\mathnormal{P}_{\mathnormal{F}} \mathnormal{T}_{\mathnormal{s}} \mathnormal{T}_{\mathnormal{s}}^{*}).
\end{displaymath}
The{ }first{ }inequality{ }follows{ }by{ }testing{ }\begin{math}(\mathnormal{I}-\mathnormal{A})_{+}\end{math}{ }on{ }\begin{math}\mathnormal{Q}_{\mathnormal{s}}\end{math}.
Average{ }and{ }apply{ }Cauchy-Schwarz{ }against{ }\begin{math}\mathnormal{P}_{\mathnormal{F}}\end{math},{ }whose{ }squared
Hilbert-Schmidt{ }norm{ }is{ }\begin{math}\dim F\end{math}.{ }The{ }average{ }preimage{ }dimension
divided{ }by{ }\begin{math}\mathnormal{C}\end{math}{ }is{ }at{ }most
\begin{math}1-\mathnormal{d}+\sqrt{19(1-\mathnormal{d})}\,\mathnormal{b}^{-2}+\mathnormal{d}_{+}\end{math}.{ }Restricting{ }the{ }source{ }can
decrease{ }the{ }rank{ }modulo{ }\begin{math}\mathnormal{F}\end{math}{ }by{ }at{ }most{ }its{ }codimension,{ }here
at{ }most{ }\begin{math}Cf/(\mathnormal{N}-1)\end{math}{ }by{ }the{ }ramified{ }restriction{ }bound.
The{ }coordinate{ }identifications{ }and{ }nonzero{ }scalars{ }preserve{ }ranks.
Hence{ }some{ }translate{ }has{ }gain
\begin{displaymath}
 \Delta \geq \mathnormal{C}\{\mathnormal{d}-\sqrt{19}\,\mathnormal{b}^{-2}-5\mathnormal{b}^{-4}-\mathnormal{f}/(\mathnormal{N}-1)\}.
\end{displaymath}
Here{ }\begin{math}\mathnormal{f}\end{math}{ }grows{ }polynomially{ }in{ }\begin{math}\mathnormal{x}\end{math}{ }and{ }\begin{math}\mathnormal{N} \geq \mathnormal{b}^{\mathnormal{m}}\end{math}.{ }The{ }total
subtraction{ }in{ }braces{ }is{ }\begin{math}\mathnormal{o}(\mathnormal{b}^{-3/2})\end{math},{ }uniformly{ }in{ }\begin{math}\mathnormal{F}\end{math}.
Thus{ }while{ }\begin{math}\mathnormal{d} > 4\mathnormal{b}^{-3/2}\end{math}{ }we{ }may{ }require{ }\begin{math}\Delta\geq9Cd/10\end{math}.

Start{ }from{ }zero{ }and{ }adjoin{ }this{ }image{ }at{ }each{ }step.{ }Each{ }gain{ }is
positive{ }and{ }integral.{ }The{ }new{ }deficit{ }fraction{ }is{ }at{ }most
\begin{math}\mathnormal{d}(1-9\mathnormal{C}/(10\mathnormal{R})) \leq \mathnormal{d}\exp(-9\mathnormal{C}/(10\mathnormal{R}))\end{math}.{ }The{ }first{ }factor{ }is
nonnegative{ }for{ }large{ }\begin{math}\mathnormal{b}\end{math}{ }by{ }\begin{math}\mathnormal{C}/\mathnormal{R} \leq (1-\mathnormal{d}_{+})^{-1}\end{math}.{ }If{ }there{ }are
\begin{math}\mathnormal{q}\end{math}{ }steps,{ }the{ }deficit{ }just{ }before{ }the{ }last{ }one{ }still{ }exceeds
\begin{math}4\mathnormal{b}^{-3/2}\end{math}.{ }It{ }follows{ }for{ }\begin{math}\mathnormal{q}\geq1\end{math}{ }that
\begin{displaymath}
 (\mathnormal{q}-1)\mathnormal{C} < \tfrac{10}{9}\mathnormal{R}\log(\mathnormal{b}^{3/2}/4),\qquad
 qC \leq \mathnormal{R}(\tfrac{5}{3}\log \mathnormal{b}+2) \leq \tfrac{7}{4}\mathnormal{R}\log \mathnormal{b}
 \quad(\log \mathnormal{b}\geq24).
\end{displaymath}
The{ }last{ }upper{ }bound{ }also{ }holds{ }if{ }\begin{math}\mathnormal{q} = 0\end{math}.{ }Only{ }the{ }two{ }moments{ }and
the{ }restriction{ }bound{ }have{ }entered{ }this{ }selection.{ }In{ }particular
none{ }of{ }the{ }choices{ }uses{ }a{ }coefficient{ }prime.

\paragraph{A selection argument using only one averaged operator.}
One{ }can{ }also{ }perform{ }the{ }selection{ }after{ }the{ }ramification
restriction.{ }This{ }gives{ }a{ }weaker{ }sufficient{ }moment{ }condition.
Let{ }\begin{math}\mathnormal{E}_{\mathnormal{s}}\end{math}{ }be{ }the{ }allowed{ }subspace{ }of{ }the{ }\begin{math}\mathnormal{C}\end{math}{ }source{ }coordinates,
of{ }codimension{ }at{ }most{ }\begin{math}Cf/(\mathnormal{N}-1)\end{math},{ }and{ }put
\begin{displaymath}
 \mathnormal{B}_{\mathnormal{s}} = \mathnormal{T}_{\mathnormal{s}}\mathnormal{P}_{\mathnormal{E}_{\mathnormal{s}}}\mathnormal{T}_{\mathnormal{s}}^{*},\qquad
 \mathnormal{U}_{\mathnormal{s}} = \min(\mathnormal{B}_{\mathnormal{s}},\mathnormal{I}_{\mathnormal{W}}),\qquad \mathnormal{U} = |\mathnormal{G}|^{-1}\sum_{\mathnormal{s}} \mathnormal{U}_{\mathnormal{s}}.
\end{displaymath}
Here{ }the{ }minimum{ }truncates{ }the{ }eigenvalues{ }individually{ }at{ }one.
Write{ }\begin{math}\mathnormal{c} =\operatorname{tr}\mathnormal{U}\end{math}.{ }It{ }suffices{ }to{ }have
\begin{displaymath}
 \mathnormal{c} \geq 99\mathnormal{C}/100,\qquad
 \eta = \mathnormal{R}\operatorname{tr}(\mathnormal{U}^{2})/\mathnormal{c}^{2}-1 \leq \mathnormal{b}^{-3/2}/100.
\end{displaymath}
In{ }fact,{ }if{ }\begin{math}\mathnormal{P}\end{math}{ }is{ }the{ }projection{ }onto{ }the{ }orthogonal{ }complement
of{ }the{ }rows{ }already{ }selected{ }and{ }\begin{math}\operatorname{tr}\mathnormal{P} = dR\end{math},{ }the
gain{ }at{ }\begin{math}\mathnormal{s}\end{math}{ }is{ }at{ }least{ }\begin{math}\operatorname{tr}(PU_{\mathnormal{s}})\end{math}.{ }The{ }compressed
operator{ }\begin{math}PU_{\mathnormal{s}}\mathnormal{P}\end{math}{ }is{ }a{ }positive{ }contraction{ }whose{ }range{ }is{ }contained
in{ }\begin{math}PT_{\mathnormal{s}} \mathnormal{E}_{\mathnormal{s}}\end{math}.{ }Averaging{ }and{ }using{ }the{ }centred{ }projection{ }gives
\begin{displaymath}
 \frac{\operatorname{tr}(PU)}{\mathnormal{c}}
 = \mathnormal{d}+\operatorname{tr}((\mathnormal{P}-dI_{\mathnormal{W}})(\mathnormal{U}/\mathnormal{c}-\mathnormal{I}_{\mathnormal{W}}/\mathnormal{R}))
 \geq \mathnormal{d}-\sqrt{\mathnormal{d}(1-\mathnormal{d})\eta}.
\end{displaymath}
For{ }\begin{math}\mathnormal{d} > 4\mathnormal{b}^{-3/2}\end{math}{ }this{ }is{ }at{ }least{ }\begin{math}19\mathnormal{d}/20\end{math}.{ }Some{ }translate{ }gains
at{ }least{ }\begin{math}(99/100)(19/20)Cd > 9Cd/10\end{math}.{ }Also{ }\begin{math}\mathnormal{c} \leq \mathnormal{R}\end{math}.
This{ }proves{ }the{ }same{ }stopping{ }and{ }cost{ }bounds{ }as{ }above.

For{ }comparison{ }with{ }(D.41)-(D.42),{ }the{ }nonzero{ }eigenvalues{ }of
\begin{math}\mathnormal{B}_{\mathnormal{s}}\end{math}{ }are{ }those{ }of{ }the{ }compression{ }of{ }\begin{math}\mathnormal{A}\end{math}{ }to{ }\begin{math}\mathnormal{E}_{\mathnormal{s}}\end{math},{ }with
multiplicities.{ }The{ }trace{ }of{ }the{ }positive{ }deficit{ }in{ }this
compression{ }is{ }at{ }most{ }\begin{math}Cd_{+}\end{math},{ }by{ }testing{ }against{ }positive
contractions{ }extended{ }by{ }zero.{ }Hence{ }\begin{math}\mathnormal{c} \geq \mathnormal{C}(1-6\mathnormal{b}^{-4})\end{math}
eventually.{ }Moreover{ }\begin{math}0 \leq \mathnormal{U} \leq \mathnormal{H}\end{math}{ }and
\begin{math}\operatorname{tr}(\mathnormal{H}^{2})-\operatorname{tr}(\mathnormal{U}^{2})
=\operatorname{tr}((\mathnormal{H}-\mathnormal{U})(\mathnormal{H}+\mathnormal{U}))\geq0\end{math},{ }since{ }the{ }trace{ }of{ }a
product{ }of{ }positive{ }operators{ }is{ }nonnegative.{ }Therefore
\begin{displaymath}
 \eta \leq \frac{1+9\mathnormal{b}^{-4}}{(1-6\mathnormal{b}^{-4})^{2}}-1\leq32\mathnormal{b}^{-4}
\end{displaymath}
for{ }\begin{math}\mathnormal{b}^{-4}\leq1/100\end{math}.{ }This{ }implies{ }both{ }sufficient{ }inequalities
for{ }all{ }sufficiently{ }large{ }scales.{ }The{ }selection{ }itself{ }can{ }be
used{ }whenever{ }the{ }two{ }bounds{ }on{ }\begin{math}\mathnormal{U}\end{math}{ }are{ }available{ }directly.

Extract{ }a{ }basis{ }from{ }the{ }chosen{ }images{ }of{ }the{ }fixed{ }short{ }spanning{ }set,{ }retaining{ }one{ }presentation{ }for{ }each{ }row.{ }Applying{ }(D.9){ }to{ }these{ }presentations{ }and{ }Hadamard's{ }inequality{ }to{ }their{ }lifted{ }Gram{ }matrix{ }gives
\begin{displaymath}
 \begin{gathered}
 \mathnormal{n} \geq (1-4\mathnormal{b}^{-3/2})\mathnormal{R},\qquad
 \operatorname{covol}_{\sigma}^{2}(\Theta_{1} \mathnormal{y}) \leq \mathnormal{e}^{nh_{\mathrm{sh}}},\\
 \sum_{\mathnormal{p}} \mathnormal{F}_{\mathnormal{p}}\leq2\delta,\qquad
 \delta = |\mathcal{S}|\mathnormal{C}\mathcal{B} \leq \tfrac{7}{4}RL\leq5\mathnormal{R}\log(1+\mathnormal{b}^{2})\mathcal{B} .
 \end{gathered}
\end{displaymath}
The{ }paired{ }cost{ }is{ }\begin{math}\mathnormal{F}_{\mathnormal{p}} = 2|\mathcal{S}|Ce_{\mathnormal{p}}\log \mathnormal{p}\end{math}.{ }This{ }is{ }the{ }conclusion{ }of{ }the{ }selected-row{ }bounds{ }for{ }every{ }embedding{ }and{ }allowed{ }twist,{ }with{ }the{ }rows{ }chosen{ }before{ }either.{ }The{ }transfer{ }in{ }calculation{ }D.7{ }and{ }the{ }geometric{ }estimates{ }of{ }calculations{ }D.8-D.9{ }use{ }the{ }same{ }\begin{math}\mathnormal{D}\end{math}{ }and{ }the{ }same{ }residue{ }tests.
\arithmeticsection{Two theta grids and the arithmetic of their determinants}

The{ }letter{ }\begin{math}\mathnormal{n}\end{math}{ }in{ }a{ }grid{ }denotes{ }a{ }path{ }length.{ }We{ }use{ }Hermitian
forms{ }linear{ }in{ }the{ }second{ }argument{ }and{ }write{ }\begin{math}\sigma^{\#} = \mathnormal{c}\sigma \mathnormal{c}\end{math}
for{ }complex{ }conjugation{ }\begin{math}\mathnormal{c}\end{math}.{ }We{ }establish{ }the{ }period{ }identities
for{ }the{ }prescribed{ }sections{ }before{ }deriving{ }their{ }arithmetic
consequences.{ }Their{ }normalizations{ }are{ }kept{ }fixed{ }throughout,
since{ }dependence{ }on{ }the{ }trial{ }character{ }enters{ }the{ }final{ }prime{ }sum.

\arithmeticsubsection{The first arrow and its local mass}

Take{ }\begin{math}\mathnormal{z} = 0,1\end{math}{ }for{ }the{ }grids{ }\begin{math}\mathnormal{V},\mathnormal{Z}\end{math}.{ }At{ }\begin{math}(\mathnormal{a}',\mathnormal{b}')\end{math}{ }the{ }rank{ }is
\begin{math}\mathnormal{r}+\mathnormal{z}+\mathnormal{a}'(\mathnormal{t}+\mathnormal{z})+\mathnormal{b}'(\mathnormal{t}-\mathnormal{z})\end{math}.{ }Along{ }the{ }first{ }column{ }put
\begin{math}\mathnormal{N}_{\mathnormal{n}} = \mathnormal{r}+\mathnormal{z}+\mathnormal{n}(\mathnormal{t}-\mathnormal{z})\end{math}.{ }The{ }residue{ }ring{ }\begin{math}\mathnormal{D}\end{math}{ }is
\begin{math}\mathcal{O}_{\mathnormal{E}}/(\mathfrak{M}\mathfrak{Q}_{\vartheta})\end{math}{ }in{ }\begin{math}\mathnormal{V}\end{math}{ }and
\begin{math}\mathcal{O}_{\mathnormal{E}}/\mathfrak{M}^{\mathnormal{b}_{1}}\end{math}{ }in{ }\begin{math}\mathnormal{Z}\end{math},{ }where
\begin{math}\mathfrak{M} = (\bar{\pi}_{\mathnormal{G}})\end{math}.{ }The{ }new{ }conductor{ }is{ }squarefree{ }and{ }split,{ }and
\begin{math}\vartheta^{\mathnormal{j}}\end{math}{ }has{ }that{ }conductor{ }for{ }\begin{math}1 \leq \mathnormal{j} \leq \mathnormal{m}\end{math}.{ }Write
\begin{math}\mathnormal{q}_{\mathnormal{n}} = |\mathrm{GL}_{\mathnormal{N}_{\mathnormal{n}}}(\mathnormal{D})|\end{math}.{ }The{ }first{ }edge{ }has{ }ranks{ }\begin{math}\mathnormal{s} = \mathnormal{r}+\mathnormal{z}\end{math}{ }and
\begin{math}\mathnormal{M}' = \mathnormal{r}+\mathnormal{t} = 6\mathnormal{r}\end{math}.{ }In{ }particular{ }\begin{math}\mathnormal{M}' > 2\mathnormal{s}\end{math}{ }and
\begin{math}\mathnormal{M}'-\operatorname{Witt}(\mathnormal{B}) \geq \mathnormal{M}'/2 > \mathnormal{s}\end{math}{ }for{ }the{ }target{ }\begin{math}\mathnormal{B}\end{math}.

Theorem 2 of Yamana [\bref{99}, p.~237] gives the Siegel-Weil identity with
multiplier one in this range. Theorem 2.1(1) of Y.~Liu [\bref{63}, p.~859]
gives{ }absolute{ }convergence{ }at{ }\begin{math}(\mathnormal{M}'-\mathnormal{s})/2\end{math}.{ }In{ }the{ }diagonal{ }polarization
of [\bref{37}, \S11.3], the value at zero is the original oscillator pairing.
To{ }see{ }which{ }term{ }remains,{ }let{ }\begin{math}\mathnormal{L}\end{math}{ }be{ }maximal{ }isotropic{ }in
\begin{math}\mathnormal{A} \oplus (-\mathnormal{A})\end{math}{ }and{ }intersect{ }it{ }with{ }the{ }two{ }summands{ }in{ }\begin{math}\mathnormal{X},\mathnormal{X}'\end{math}.
The{ }first{ }projection{ }has{ }dimension{ }\begin{math}\mathnormal{s}-\dim X'\end{math}{ }and{ }lies{ }in{ }\begin{math}\mathnormal{X}^{\perp}\end{math}.
Reversing{ }the{ }two{ }factors{ }proves{ }\begin{math}\dim X = \dim X'\end{math}.{ }If{ }this{ }dimension
is{ }positive{ }the{ }radical{ }of{ }the{ }parabolic{ }fixing{ }\begin{math}\mathnormal{X}\end{math}{ }acts{ }trivially{ }on
\begin{math}\mathnormal{X}^{\perp}/\mathnormal{X}\end{math},{ }stabilizes{ }\begin{math}\mathnormal{L}\end{math}{ }and{ }has{ }determinant{ }one{ }there.{ }Integration
over{ }this{ }radical{ }extracts{ }a{ }zero{ }constant{ }term{ }from{ }a{ }cusp{ }form.
For{ }an{ }injective{ }marked{ }section{ }the{ }same{ }orbit{ }vanishes{ }by{ }averaging
the{ }nontrivial{ }modulations{ }of{ }\begin{math}Yv\end{math}{ }for{ }\begin{math}0 \neq \mathnormal{v} \in \mathnormal{X}\end{math}.{ }Otherwise{ }\begin{math}\mathnormal{L}\end{math}
is{ }the{ }graph{ }of{ }an{ }isometry.{ }The{ }remaining{ }diagonal{ }quotient{ }gives
\begin{displaymath}
 \operatorname{vol}[\mathnormal{U}(\mathnormal{B})]\int_{\mathnormal{U}(\mathnormal{A})(\mathbb{A})}
 \mathnormal{b}_{\mathrm{sp}}(\det \mathnormal{g})^{-1}
 \langle\phi_{1},\omega_{1,1}(\mathnormal{g},1)\phi_{2}\rangle
 \langle \mathnormal{f}_{1},\mathnormal{R}(\mathnormal{g})\mathnormal{f}_{2}\rangle\,dg .
\end{displaymath}
Here{ }\begin{math}\mathnormal{b}_{\mathrm{sp}}\end{math}{ }is{ }the{ }source{ }determinant{ }character{ }appearing{ }inversely
in{ }the{ }kernel.{ }The{ }target{ }determinant{ }characters{ }cancel.{ }The{ }second
doubling character cancels on the diagonal, as in [\bref{63}, (2-1)-(2-3)].

At{ }a{ }marked{ }split{ }place{ }let{ }\begin{math}LX\end{math}{ }be{ }the{ }projected{ }square{ }block.{ }If{ }both
\begin{math}\mathnormal{X}\end{math}{ }and{ }\begin{math}Xg\end{math}{ }satisfy{ }the{ }identity{ }congruence{ }then
\begin{math}\mathnormal{g} = (LX)^{-1}\mathnormal{L}(Xg)\end{math}{ }is{ }in{ }the{ }principal{ }subgroup.{ }Hence{ }the{ }integral{ }of
the{ }point{ }coefficient{ }is{ }the{ }coset{ }mass{ }times{ }the{ }squared{ }indicator{ }norm,
globally{ }\begin{math}\mathnormal{q}_{0}^{-1}|\mathnormal{D}|^{-sM'}\end{math}.{ }At{ }an{ }unmarked{ }place{ }the{ }mixed{ }test{ }on
a{ }hyperbolic{ }position{ }block{ }uses{ }the{ }indicator{ }of{ }integral{ }invertible
matrices{ }divided{ }by{ }its{ }mass.{ }For{ }invertible{ }integral{ }\begin{math}\mathnormal{X}\end{math},{ }integrality{ }of
\begin{math}Xg^{-1}\end{math}{ }forces{ }integrality{ }of{ }\begin{math}\mathnormal{g}^{-1}\end{math},{ }and{ }the{ }unitary{ }relation{ }forces
that{ }of{ }\begin{math}\mathnormal{g}\end{math}.{ }This{ }inserts{ }the{ }compact{ }indicator{ }into{ }the{ }graph{ }integral.
Exhaustion{ }and{ }absolute{ }convergence{ }isolate{ }the{ }real{ }integral{ }if{ }the{ }lift
vanishes,{ }since{ }its{ }pairing{ }against{ }every{ }modified{ }test{ }is{ }zero.

For{ }the{ }joint{ }harmonic{ }\begin{math}\mathnormal{P}\end{math},{ }the{ }real{ }calculation{ }needed{ }here{ }is{ }the
compact{ }projection{ }of{ }the{ }two{ }matrix{ }coefficients{ }in{ }D.12.2.
Here{ }\begin{math}\mathnormal{H} = \mathnormal{I}_{\mathnormal{M}'} \otimes \mathnormal{h}^{-\mathnormal{t}} > 0\end{math}{ }on{ }the{ }positive
Cartan{ }part.{ }Put{ }\begin{math}\mathnormal{C} = \mathnormal{P}_{+}HP_{+}+\mathnormal{P}_{-}HP_{-}\end{math}.{ }Once{ }the{ }indicated{ }mixed
Laplacians{ }annihilate{ }\begin{math}\mathnormal{P}\end{math},{ }the{ }surviving{ }Gaussian{ }contraction{ }has{ }the{ }sign{ }of
\begin{displaymath}
 \det(\mathnormal{H}_{--})^{-1}\langle \mathnormal{P}(\mathnormal{C}^{-1} \cdot),\mathnormal{P}\rangle
 = \det(\mathnormal{H}_{--})^{-1}\|\mathnormal{P}(\mathnormal{C}^{-1/2} \cdot)\|^{2} > 0 .
\end{displaymath}
The{ }equality{ }follows{ }by{ }taking{ }the{ }adjoint{ }of{ }linear{ }substitution{ }in
the{ }Fischer{ }pairing.{ }With{ }the{ }specified{ }highest-line{ }projection{ }and
integrability{ }this{ }implies{ }injectivity,{ }including{ }on{ }the{ }deep{ }core.
The{ }projection{ }uses{ }the{ }real{ }modules{ }and{ }Haar{ }normalizations{ }of{ }the
earlier{ }construction.{ }Absolute{ }convergence{ }of{ }the{ }Eisenstein{ }series
alone{ }does{ }not{ }prove{ }the{ }projection{ }formula.

For{ }a{ }new{ }split{ }place{ }of{ }residue{ }size{ }\begin{math}\mathnormal{q}\end{math},{ }put{ }\begin{math}\mathnormal{G}_{\mathnormal{i}} = |\mathrm{GL}_{\mathnormal{i}}(\mathbb{F}_{\mathnormal{q}})|\end{math}
and{ }write{ }\begin{math}\mathnormal{s}+\mathnormal{d}' = \mathnormal{M}'\end{math}.{ }Summing{ }the{ }marked{ }determinant{ }character{ }over{ }the
\begin{math}\mathnormal{G}_{\mathnormal{s}}\end{math}{ }translates{ }of{ }a{ }prescribed{ }invertible{ }block{ }multiplies{ }the{ }lift{ }on
a{ }compact-fixed{ }vector{ }by{ }\begin{math}\mathnormal{G}_{\mathnormal{s}}\end{math}.{ }There{ }are{ }\begin{math}\mathnormal{q}^{sd'}\end{math}{ }free{ }entries{ }counted
as{ }residue{ }choices.{ }Including{ }the{ }target{ }flag{ }index{ }gives{ }the{ }exact{ }local{ }mass
\begin{displaymath}
 \mathnormal{G}_{\mathnormal{s}}^{2}\,\frac{\mathnormal{q}^{sd'}}{\mathnormal{q}^{\mathnormal{s}(\mathnormal{s}+\mathnormal{d}')}}\,\frac{1}{\mathnormal{G}_{\mathnormal{s}}}\,
 \frac{\mathnormal{G}_{\mathnormal{s}+\mathnormal{d}'}}{\mathnormal{G}_{\mathnormal{s}}\mathnormal{G}_{\mathnormal{d}'}\mathnormal{q}^{sd'}}
 = \frac{\mathnormal{G}_{\mathnormal{s}+\mathnormal{d}'}}{\mathnormal{G}_{\mathnormal{d}'}\mathnormal{q}^{\mathnormal{s}(\mathnormal{s}+\mathnormal{d}')}}
 = \mathnormal{q}^{sd'}\prod_{\mathnormal{h} = \mathnormal{d}'+1}^{\mathnormal{s}+\mathnormal{d}'}(1-\mathnormal{q}^{-\mathnormal{h}}).
\end{displaymath}
At{ }\begin{math}\mathnormal{s} = \mathnormal{r}\end{math}{ }let{ }\begin{math}\Delta_{\vartheta}\end{math}{ }denote{ }the{ }product{ }of{ }the{ }numerators
\begin{math}\mathnormal{G}_{\mathnormal{r}+\mathnormal{t}}/\mathnormal{G}_{\mathnormal{t}}\end{math}{ }times{ }its{ }fixed{ }old-level{ }normalization.{ }The{ }two{ }Gram
operators{ }on{ }the{ }good{ }spaces{ }are{ }then{ }\begin{math}\mathnormal{C}_{\mathnormal{i}} \mathnormal{P}_{\mathnormal{j},\psi}\end{math}{ }and
\begin{math}\mathnormal{A}_{\mathnormal{j}}\Delta_{\vartheta} \mathnormal{P}_{\mathnormal{j},\psi}\end{math}{ }in{ }their{ }respective{ }Hecke{ }actions,
where{ }\begin{math}\mathnormal{j} = \mathnormal{i}+1\end{math},{ }\begin{math}\psi = \vartheta^{\mathnormal{j}}\end{math}.{ }Indeed{ }the{ }common{ }denominator{ }is
\begin{math}|\mathnormal{D}|^{\mathnormal{r}(\mathnormal{r}+\mathnormal{t})}\end{math}{ }and{ }away{ }from{ }the{ }marked{ }pairs{ }the{ }same{ }determinant
character{ }and{ }the{ }same{ }vacuum{ }coefficient{ }occur.{ }Compressing{ }translations
to{ }fixed{ }vectors{ }averages{ }the{ }double{ }coset.{ }In{ }finite{ }dimension{ }the
absolutely{ }convergent{ }sum{ }belongs{ }to{ }the{ }closed{ }image{ }of{ }that{ }algebra.
Using{ }the{ }good-space{ }trace{ }transfer{ }for{ }its{ }powers{ }and{ }Newton's{ }identities{ }gives
\begin{displaymath}
 \det \mathnormal{S}_{\mathnormal{i}} = \left(\frac{\mathnormal{C}_{\mathnormal{i}}}{\mathnormal{A}_{\mathnormal{j}}\Delta_{\vartheta}}\right)^{\mathnormal{R}}
 \lambda_{\mathnormal{j}}(\psi),\qquad
 \mathnormal{S}_{\mathnormal{i}} = \mathnormal{q}_{0} \mathnormal{B}_{\mathnormal{i}},\qquad \lambda_{\mathnormal{j}}(\psi) = \det(\mathnormal{u}_{\psi}^{*}\mathnormal{u}_{\psi}).
\end{displaymath}
Here{ }\begin{math}\mathnormal{u}_{\psi}\end{math}{ }is{ }the{ }adjoint{ }of{ }the{ }definite{ }descent{ }restricted{ }on{ }its
source{ }to{ }the{ }good{ }space{ }\begin{math}\mathnormal{U}_{\mathnormal{j}}\end{math}{ }of{ }dimension{ }\begin{math}\mathnormal{R}\end{math}.

For{ }\begin{math}\mathnormal{s} = 1\end{math}{ }and{ }\begin{math}\mathnormal{M}' = 2\mathnormal{z}_{\mathnormal{p}}\end{math},{ }the{ }mass{ }at{ }a{ }new{ }place{ }is
\begin{math}\mathnormal{q}^{2\mathnormal{z}_{\mathnormal{p}}-1}(1-\mathnormal{q}^{-2\mathnormal{z}_{\mathnormal{p}}})\end{math}.{ }At{ }an{ }old{ }unramified{ }split{ }place{ }the{ }two
valuation{ }tails{ }sum,{ }for{ }\begin{math}|\mathnormal{u}| = 1\end{math},{ }to
\begin{displaymath}
 \sum_{\mathnormal{a} \in \mathbb{Z}}\mathnormal{u}^{\mathnormal{a}} \mathnormal{q}^{-\mathnormal{z}_{\mathnormal{p}}|\mathnormal{a}|}
 = \frac{1-\mathnormal{q}^{-2\mathnormal{z}_{\mathnormal{p}}}}{(1-uq^{-\mathnormal{z}_{\mathnormal{p}}})(1-\mathnormal{u}^{-1}\mathnormal{q}^{-\mathnormal{z}_{\mathnormal{p}}})}.
\end{displaymath}
The{ }nonsplit{ }compact{ }contributes{ }one.{ }Removing{ }the{ }common{ }numerator
and{ }the{ }fixed{ }place{ }factors{ }gives,{ }for{ }the{ }ratio{ }\begin{math}\rho_{\mathnormal{p}}\end{math}{ }of{ }the{ }two
incomplete{ }Hecke{ }values{ }in{ }the{ }rank-one{ }comparison,
\begin{displaymath}
 \rho_{\mathnormal{p}}(\psi)^{-1} =
 \frac{\|\mathnormal{F}_{1}\|^{2}}{\|\mathnormal{F}_{\psi}\|^{2}}\,
 {\mathrm{N}}(\mathfrak{Q}_{\psi})^{2\mathnormal{z}_{\mathnormal{p}}-1}.
\end{displaymath}
Absolute{ }convergence{ }at{ }\begin{math}\mathnormal{z}_{\mathnormal{p}} > 1\end{math}{ }gives{ }nonvanishing.

\arithmeticsubsection{One rectangular vacuum identity for the two tests}
We{ }use{ }the{ }following{ }elementary{ }calculation{ }for{ }the{ }first
arrow,{ }for{ }the{ }marked{ }descent{ }in{ }D.10.5{ }and{ }for{ }the{ }local{ }parameters
in{ }D.16.2.{ }Write{ }\begin{math}\mathnormal{n} = \mathnormal{r}'+\mathnormal{e}\end{math},{ }\begin{math}\mathnormal{e} > 0\end{math}{ }at{ }this{ }place.{ }Let
\begin{math}\mathnormal{R}\end{math}{ }be{ }the{ }local{ }integer{ }ring{ }at{ }the{ }split{ }half{ }with{ }residue{ }size
\begin{math}\mathnormal{q}\end{math}{ }and{ }uniformizer{ }\begin{math}\varpi\end{math}.{ }Use{ }\begin{math}\Phi_{0}(\mathnormal{Z}) = \mathbf1_{\mathnormal{M}_{\mathnormal{n},\mathnormal{r}'}(\mathnormal{R})}(\mathnormal{Z})\end{math}.
The{ }double{ }coset{ }of{ }\begin{math}\operatorname{diag}(\varpi \mathnormal{I}_{\mathnormal{i}},\mathnormal{I}_{\mathnormal{a}-\mathnormal{i}})\end{math}
for{ }\begin{math}\mathrm{GL}_{\mathnormal{a}}\end{math}{ }is{ }a{ }union{ }of{ }right{ }compact{ }cosets{ }indexed{ }by
\begin{displaymath}
 \varpi \mathnormal{R}^{\mathnormal{a}} \subseteq \mathnormal{L} \subseteq \mathnormal{R}^{\mathnormal{a}},\qquad [\mathnormal{R}^{\mathnormal{a}}:\mathnormal{L}] = \mathnormal{q}^{\mathnormal{i}} .
\end{displaymath}
Indeed{ }the{ }matrix{ }of{ }a{ }basis{ }for{ }\begin{math}\mathnormal{L}\end{math}{ }is{ }unique{ }up{ }to{ }right
\begin{math}\mathrm{GL}_{\mathnormal{a}}(\mathnormal{R})\end{math},{ }and{ }elementary{ }divisors{ }have{ }exponents{ }\begin{math}0,1\end{math}.
Each{ }coset{ }has{ }mass{ }one.{ }For{ }the{ }two{ }matrix{ }substitutions{ }use
the{ }tests{ }\begin{math}\mathnormal{g}^{-1}\mathnormal{Z}\end{math}{ }and{ }\begin{math}\mathnormal{Z} \mathnormal{h}^{-\mathnormal{T}}\end{math},{ }so{ }the{ }first{ }tests{ }the{ }columns
and{ }the{ }second{ }tests{ }the{ }rows.{ }The{ }second{ }is{ }the{ }inverse{ }source
action{ }after{ }moving{ }the{ }source{ }translation{ }across{ }the{ }bilinear
integral{ }and{ }using{ }the{ }dual{ }split{ }half.{ }A{ }change{ }from{ }\begin{math}\mathnormal{Z}\end{math}{ }to
\begin{math}\mathnormal{Z}^{\mathnormal{T}}\end{math}{ }just{ }exchanges{ }the{ }two{ }descriptions.

Off{ }the{ }integral{ }box{ }every{ }such{ }test{ }is{ }zero.{ }Inside,{ }put
\begin{math}\mathnormal{j} =\operatorname{rank}(\bar{\mathnormal{Z}})\end{math}{ }with{ }reduction{ }taken{ }modulo
\begin{math}\varpi\end{math}{ }here.{ }To{ }contain{ }all{ }columns{ }the{ }reduction{ }of{ }\begin{math}\mathnormal{L}\end{math}{ }must
contain{ }a{ }fixed{ }\begin{math}\mathnormal{j}\end{math}-plane.{ }To{ }contain{ }all{ }rows{ }the{ }same{ }condition
holds{ }in{ }dimension{ }\begin{math}\mathnormal{r}'\end{math}.{ }The{ }two{ }counts{ }are{ }therefore
\begin{math}\mathnormal{G}(\mathnormal{n}-\mathnormal{j},\mathnormal{i})\end{math}{ }and{ }\begin{math}\mathnormal{G}(\mathnormal{r}'-\mathnormal{j},\mathnormal{i})\end{math},{ }where{ }\begin{math}\mathnormal{G}(\mathnormal{d},\mathnormal{i})\end{math}{ }counts{ }codimension
\begin{math}\mathnormal{i}\end{math}{ }subspaces{ }in{ }dimension{ }\begin{math}\mathnormal{d}\end{math}{ }over{ }the{ }residue{ }field.
By{ }duality{ }these{ }count{ }\begin{math}\mathnormal{i}\end{math}-planes.{ }Splitting{ }the{ }latter
according{ }to{ }containment{ }in{ }a{ }hyperplane{ }gives
\begin{math}\mathnormal{G}(\mathnormal{d},\mathnormal{i}) = \mathnormal{G}(\mathnormal{d}-1,\mathnormal{i})+\mathnormal{q}^{\mathnormal{d}-\mathnormal{i}}\mathnormal{G}(\mathnormal{d}-1,\mathnormal{i}-1)\end{math}.
The{ }second{ }term{ }counts{ }the{ }lifts{ }of{ }a{ }fixed{ }intersection{ }by{ }a
vector{ }with{ }final{ }coordinate{ }one{ }modulo{ }that{ }intersection.
For{ }an{ }alternative{ }count,{ }choose{ }an{ }ordered{ }independent
\begin{math}\mathnormal{i}\end{math}-tuple{ }and{ }divide{ }by{ }the{ }number{ }of{ }bases{ }of{ }its{ }span.{ }This{ }gives
\begin{math}\mathnormal{G}(\mathnormal{d},\mathnormal{i}) = \prod_{\mathnormal{h} = 0}^{\mathnormal{i}-1}(\mathnormal{q}^{\mathnormal{d}}-\mathnormal{q}^{\mathnormal{h}})/(\mathnormal{q}^{\mathnormal{i}}-\mathnormal{q}^{\mathnormal{h}})\end{math},{ }also{ }valid
with{ }the{ }empty{ }product{ }for{ }\begin{math}\mathnormal{i} = 0\end{math}.{ }In{ }the{ }recurrence{ }above{ }the
second{ }term{ }has{ }exponent{ }\begin{math}\mathnormal{i}(\mathnormal{i}-1)/2+\mathnormal{d}-\mathnormal{i} = (\mathnormal{i}-1)(\mathnormal{i}-2)/2+\mathnormal{d}-1\end{math}.
Thus{ }at{ }each{ }step{ }the{ }generating{ }polynomial{ }is{ }multiplied{ }by
\begin{math}1-\mathnormal{q}^{\mathnormal{d}-1}\mathnormal{z}\end{math}.{ }Starting{ }with{ }\begin{math}1\end{math}{ }in{ }dimension{ }zero{ }gives
\begin{displaymath}
 \sum_{\mathnormal{i}}(-\mathnormal{z})^{\mathnormal{i}} \mathnormal{q}^{\mathnormal{i}(\mathnormal{i}-1)/2}\mathnormal{G}(\mathnormal{d},\mathnormal{i})
       = \prod_{\mathnormal{l} = 0}^{\mathnormal{d}-1}(1-\mathnormal{q}^{\mathnormal{l}} \mathnormal{z}).
\end{displaymath}
Use{ }the{ }splitting{ }constants
\begin{displaymath}
 \mathnormal{A}_{\mathnormal{w}} = \mathnormal{q}^{\mathnormal{r}'/2}\upsilon_{\mathnormal{E}}(\varpi)^{2\mathnormal{r}_{-} -\mathnormal{r}'},\qquad
 \mathnormal{B}_{\mathnormal{w}} = \mathnormal{q}^{\mathnormal{n}/2}\mu^{\mathrm{bc}}(\varpi),\qquad \mathnormal{C}_{\mathnormal{w}} = \mathnormal{q}^{\mathnormal{e}} \mathnormal{A}_{\mathnormal{w}}/\mathnormal{B}_{\mathnormal{w}}.
\end{displaymath}
The{ }square{ }roots{ }of{ }the{ }inverse{ }Jacobians{ }on{ }the{ }matrix{ }box{ }are
\begin{math}\mathnormal{q}^{ir'/2}\end{math}{ }and{ }\begin{math}\mathnormal{q}^{in/2}\end{math}.{ }The{ }remaining{ }characters{ }on{ }the
uniformizer{ }are{ }the{ }\begin{math}\mathnormal{i}\end{math}th{ }powers{ }of{ }\begin{math}\mathnormal{a}^{\mathrm{bc}}\upsilon_{\mathnormal{E}}^{-\mathnormal{r}'}\end{math}
and{ }\begin{math}\mathnormal{b}^{\mathrm{bc}}\upsilon_{\mathnormal{E}}^{-\mathnormal{n}}\end{math}{ }for
\begin{math}\mathnormal{a} = \upsilon_{\mathnormal{U}(1)}^{\mathnormal{r}_{-}}\end{math}{ }and{ }\begin{math}\mathnormal{b} = \mu\upsilon_{\mathnormal{U}(1)}^{\mathnormal{n}/2}\end{math}.
Since{ }\begin{math}\upsilon_{\mathnormal{U}(1)}^{\mathrm{bc}} = \upsilon_{\mathnormal{E}}^{2}\end{math},{ }these{ }give
\begin{math}\mathnormal{A}_{\mathnormal{w}}^{\mathnormal{i}},\mathnormal{B}_{\mathnormal{w}}^{\mathnormal{i}}\end{math},{ }including{ }the{ }Jacobians.{ }Thus{ }the{ }two{ }reciprocal
Hecke{ }sums{ }on{ }\begin{math}\Phi_{0}\end{math}{ }agree{ }up{ }to{ }the{ }indicated{ }scalar{ }polynomial,
pointwise{ }on{ }the{ }rank-\begin{math}\mathnormal{j}\end{math}{ }stratum,{ }by
\begin{displaymath}
 \prod_{\mathnormal{l} < \mathnormal{n}-\mathnormal{j}}(1-\mathnormal{q}^{\mathnormal{l}} \mathnormal{A}_{\mathnormal{w}} \mathnormal{T})
 = \prod_{\mathnormal{l} < \mathnormal{e}}(1-\mathnormal{q}^{\mathnormal{l}} \mathnormal{A}_{\mathnormal{w}} \mathnormal{T})
  \prod_{\mathnormal{l} < \mathnormal{r}'-\mathnormal{j}}(1-\mathnormal{q}^{\mathnormal{l}} \mathnormal{B}_{\mathnormal{w}} \mathnormal{C}_{\mathnormal{w}} \mathnormal{T}).
\end{displaymath}
All{ }three{ }products{ }start{ }at{ }zero.{ }This{ }is{ }an{ }operator{ }identity{ }on
the{ }test{ }before{ }any{ }eigenvector{ }is{ }chosen.{ }The{ }other{ }places{ }and
the{ }normalized{ }class{ }measure{ }are{ }unchanged.{ }It{ }annihilates{ }the
image{ }at{ }\begin{math}\mathnormal{T} = (\mathnormal{A}_{\mathnormal{w}} \mathnormal{q}^{\mathnormal{e}-1})^{-1}\end{math}.{ }On{ }a{ }source{ }eigenvector,{ }let{ }\begin{math}\mathnormal{P}_{\mathnormal{w}}\end{math}
and{ }\begin{math}\mathnormal{Q}_{\mathnormal{w}}\end{math}{ }be{ }the{ }monic{ }polynomials{ }and{ }write
\begin{math}\check{\mathnormal{P}}_{\mathnormal{w}}(\mathnormal{T}) = \mathnormal{T}^{\mathnormal{r}'}\mathnormal{P}_{\mathnormal{w}}(1/\mathnormal{T})\end{math},{ }\begin{math}\check{\mathnormal{Q}}_{\mathnormal{w}}(\mathnormal{T}) = \mathnormal{T}^{\mathnormal{n}} \mathnormal{Q}_{\mathnormal{w}}(1/\mathnormal{T})\end{math}.
It{ }gives
\begin{displaymath}
 \check{\mathnormal{Q}}_{\mathnormal{w}}(\mathnormal{T}) = \prod_{\mathnormal{l} < \mathnormal{e}}(1-\mathnormal{q}^{\mathnormal{l}} \mathnormal{A}_{\mathnormal{w}} \mathnormal{T})\check{\mathnormal{P}}_{\mathnormal{w}}(\mathnormal{C}_{\mathnormal{w}} \mathnormal{T}).
\end{displaymath}
Dividing{ }all{ }target{ }roots{ }by{ }\begin{math}\mathnormal{A}_{\mathnormal{w}}\end{math}{ }leaves{ }\begin{math}1,\mathnormal{q},\ldots,\mathnormal{q}^{\mathnormal{e}-1}\end{math}
and{ }the{ }source{ }roots{ }multiplied{ }by{ }\begin{math}\mathnormal{q}^{\mathnormal{e}}/\mathnormal{B}_{\mathnormal{w}}\end{math}.{ }This{ }explains
the{ }complementary{ }Tate{ }string{ }in{ }(D.61){ }as{ }well{ }as{ }the{ }annihilating
root{ }used{ }in{ }the{ }descent.{ }In{ }the{ }sharp{ }case{ }\begin{math}\check{\mathnormal{P}}_{\mathnormal{w}} = 1-\mathnormal{T}\end{math}.

\arithmeticsubsection{Complementary periods and the change of rank}

Use{ }the{ }local{ }notation{ }\begin{math}\mathnormal{a}+\mathnormal{b}' = \mathnormal{N}\end{math},{ }\begin{math}\mathnormal{e} = \mathnormal{a}-\mathnormal{N}/2\end{math},{ }with{ }\begin{math}\mathnormal{N}\end{math}{ }even.
The{ }row{ }and{ }column{ }representatives{ }for{ }\begin{math}\mathnormal{k} \in \mathrm{GL}_{\mathnormal{N}}\end{math}{ }are
\begin{math}\mathnormal{X}_{\mathnormal{k}} = (0\ \mathnormal{I}_{\mathnormal{a}})\mathnormal{k}^{-1}\end{math}{ }and{ }\begin{math}\mathnormal{Y}_{\mathnormal{k}} = \mathnormal{k}(\mathnormal{I}_{\mathnormal{b}'}\ 0)^{\mathnormal{t}}\end{math}.
The{ }two{ }determinant{ }sections{ }must{ }satisfy
\begin{math}\Phi(\mathnormal{X}_{\mathnormal{k}}) = \chi(\det \mathnormal{k})\Psi(\mathnormal{Y}_{\mathnormal{k}})\end{math}.{ }For{ }example,{ }put
\begin{math}\mathnormal{Y}_{\mathnormal{k}} = \binom{\mathnormal{A}}{\mathnormal{C}}\end{math},{ }\begin{math}\mathnormal{X}_{\mathnormal{k}} = (\mathnormal{E}'\ \mathnormal{D}')\end{math}.{ }Then
\begin{math}\det \mathnormal{D}' = \det \mathnormal{A}/\det \mathnormal{k}\end{math}{ }by{ }Jacobi{ }and
\begin{math}(\mathnormal{D}')^{-1}\mathnormal{E}' = -CA^{-1}\end{math}{ }on{ }the{ }invertible{ }locus.{ }This{ }proves{ }the
partner{ }relation{ }for{ }the{ }two{ }charts{ }using{ }determinant{ }weights
\begin{math}\chi^{-1}\end{math},{ }including{ }over{ }the{ }deeper{ }quotient{ }where{ }the{ }weight
factors{ }through{ }the{ }residue{ }fields.

Let{ }\begin{math}\nu\end{math}{ }have{ }the{ }specified{ }positive{ }archimedean{ }weight,{ }\begin{math}\mathcal{S}\end{math}
the{ }chosen{ }halves{ }of{ }the{ }split{ }conductor{ }pairs,{ }\begin{math}\mathnormal{Q}_{\mathcal{S}} = \prod_{\mathnormal{w} \in
\mathcal{S}}\mathnormal{q}_{\mathnormal{w}}\end{math},{ }and{ }let{ }\begin{math}\mathnormal{L}^{\mathcal{S}}\end{math}{ }omit{ }both{ }halves.{ }Put
\begin{displaymath}
 \Pi(\mathnormal{e}) = \mathnormal{Q}_{\mathcal{S}}^{\mathnormal{e}^{2}}\prod_{\mathnormal{l} = 1}^{\mathnormal{e}}|\mathnormal{L}^{\mathcal{S}}(\mathnormal{l},\nu)|^{2}
 \quad(\mathnormal{e}\geq0),\qquad \Pi(-\mathnormal{e}) = \Pi(\mathnormal{e})^{-1}.
\end{displaymath}
The{ }global{ }assertion{ }needed{ }in{ }D.11{ }and{ }D.12{ }is{ }the{ }equality{ }of{ }the
two{ }periods{ }for{ }these{ }partners{ }after{ }a{ }real{ }Schwartz{ }transfer{ }independent
of{ }the{ }finite{ }twist,{ }with{ }multiplier{ }\begin{math}\mathnormal{c}\end{math}{ }satisfying{ }\begin{math}|\mathnormal{c}|^{2} = \mathnormal{C}\Pi(\mathnormal{e})\end{math},
\begin{math}\mathnormal{C} > 0\end{math}{ }independent{ }of{ }that{ }twist.{ }The{ }following{ }calculation{ }recovers
the{ }change{ }of{ }this{ }multiplier{ }in{ }one{ }descent.

In{ }an{ }adapted{ }plane{ }the{ }upper{ }determinant{ }has{ }diagonal{ }blocks
\begin{math}\mathnormal{s},\mathnormal{M},\mathnormal{t}\end{math}{ }and{ }vanishing{ }lower{ }blocks.{ }Its{ }unit{ }condition{ }requires{ }all
three{ }diagonal{ }determinants{ }to{ }be{ }units.{ }The{ }integrated{ }pivot{ }at{ }a
tame{ }place{ }\begin{math}\mathnormal{w}\end{math}{ }has{ }transform
\begin{displaymath}
 \int_{\mathcal{O}_{\mathnormal{w}}^{\times}}\chi_{\mathnormal{w}}(\mathnormal{t})^{-1}\psi_{\mathnormal{w}}(bt)\,dt
 = \mathnormal{q}_{\mathnormal{w}}^{-1}\mathnormal{G}(\chi_{\mathnormal{w}}^{-1})\,{\bf1}_{\mathnormal{v}_{\mathnormal{w}}(\mathnormal{b}) = -1}\chi_{\mathnormal{w}}(\pi_{\mathnormal{w}} \mathnormal{b}).
\end{displaymath}
Indeed{ }the{ }integral{ }on{ }a{ }residue{ }coset{ }vanishes{ }below{ }valuation{ }\begin{math}-1\end{math},
and{ }at{ }nonnegative{ }valuation{ }the{ }character{ }sum{ }is{ }zero.{ }At{ }valuation
\begin{math}-1\end{math}{ }a{ }unit{ }change{ }of{ }variable{ }gives{ }the{ }displayed{ }formula.
Expanding{ }the{ }square{ }of{ }the{ }Gauss{ }sum{ }and{ }summing{ }first{ }over{ }the
nonzero{ }base{ }variable{ }gives{ }\begin{math}|\mathnormal{G}|^{2} = \mathnormal{q}_{\mathnormal{w}}\end{math}.{ }The{ }additive{ }step{ }therefore
costs{ }\begin{math}\mathnormal{Q}_{\mathcal{S}}^{-1}\end{math}{ }in{ }squared{ }modulus.{ }The{ }opposite{ }pivot
requires{ }the{ }conjugate{ }component{ }shifted{ }by{ }\begin{math}\pi_{\mathnormal{w}}\end{math}.{ }Moving{ }it{ }to
the{ }unit{ }group{ }in{ }the{ }multiplicative{ }integral{ }contributes
\begin{math}\mathnormal{Q}_{\mathcal{S}}^{2\mathnormal{x}'}\end{math}{ }in{ }squared{ }modulus{ }at{ }exponent{ }\begin{math}\mathnormal{x}'\end{math}.

The{ }line{ }radical{ }has{ }column{ }and{ }central{ }moduli
\begin{math}|\lambda|^{-\mathnormal{a}}\end{math}{ }and{ }\begin{math}|\lambda|^{-1}\end{math}.{ }Inverting{ }their{ }product{ }and
multiplying{ }by{ }the{ }Weil{ }power{ }\begin{math}|\lambda|^{-\mathnormal{N}/2}\end{math}{ }gives{ }exponent{ }\begin{math}\mathnormal{e}+1\end{math}.
When{ }\begin{math}\mathnormal{e} < 0\end{math},{ }the{ }two{ }pivot{ }coordinates{ }are{ }dual.{ }Their{ }zero{ }terms{ }vanish
by the unit condition. Self-dual Poisson summation [\bref{90}, Lemma 4.2.4]
therefore{ }replaces{ }\begin{math}\mathnormal{e}+1\end{math}{ }by{ }\begin{math}-\mathnormal{e}\end{math}{ }under{ }\begin{math}\lambda \mapsto \bar{\lambda}^{-1}\end{math},
which{ }fixes{ }\begin{math}\nu(\lambda/\bar{\lambda})\end{math}.{ }Thus{ }\begin{math}\mathnormal{x}' = \mathnormal{e}+1\end{math}{ }for{ }\begin{math}\mathnormal{e}\geq0\end{math}
and{ }\begin{math}\mathnormal{x}' = -\mathnormal{e}\end{math}{ }otherwise.{ }Off{ }the{ }selected{ }pairs{ }the{ }integral{ }over{ }valuation
\begin{math}\mathnormal{l}\geq0\end{math}{ }gives{ }the{ }ordinary{ }Euler{ }series.{ }At{ }\begin{math}\mathnormal{x}' = 1\end{math}{ }continue{ }from{ }the
right,{ }using{ }domination{ }by{ }the{ }Mellin{ }weights{ }at{ }\begin{math}\mathnormal{R}\end{math}{ }and{ }\begin{math}1-\mathnormal{R}\end{math}{ }for
\begin{math}\mathnormal{R} > 1\end{math}{ }once{ }the{ }two{ }orbit{ }integrals{ }converge{ }absolutely{ }there.
Tate [\bref{90}] gives holomorphy at one for the two characters of nonzero
angular{ }types{ }\begin{math}\nu,\nu^{2}\end{math}{ }in{ }base-change{ }notation.{ }A{ }zero{ }at{ }one
for{ }the{ }first{ }would{ }force
\begin{math}(\zeta_{\mathnormal{E}}^{\mathcal{S}})^{3} |\mathnormal{L}^{\mathcal{S}}(\cdot,\nu)|^{4}
 |\mathnormal{L}^{\mathcal{S}}(\cdot,\nu^{2})|\end{math}{ }to{ }tend{ }to{ }zero,{ }whereas{ }its{ }logarithm
is{ }nonnegative{ }on{ }the{ }real{ }axis{ }above{ }one{ }by
\begin{math}3+4\cos \mathnormal{u}+\cos(2\mathnormal{u}) = 2(1+\cos \mathnormal{u})^{2}\end{math}.
Accordingly{ }the{ }line{ }multiplier{ }obeys
\begin{displaymath}
 |\gamma|^{2} = \mathnormal{C}_{\mathnormal{x}'} \mathnormal{Q}_{\mathcal{S}}^{2\mathnormal{x}'-1}|\mathnormal{L}^{\mathcal{S}}(\mathnormal{x}',\nu)|^{2}
 = \mathnormal{C}_{\mathnormal{x}'}\,\Pi(\mathnormal{e}+1)/\Pi(\mathnormal{e}).
\end{displaymath}
On{ }the{ }column{ }side{ }the{ }zero{ }slice{ }supplies{ }a{ }fixed{ }\begin{math}\kappa_{0}\neq0\end{math}.
The{ }substitution{ }\begin{math}\mathnormal{c}_{-} = \mathnormal{c}_{+}\kappa_{0}/\gamma\end{math}{ }now{ }telescopes.

\paragraph{Preparations for descent.}
The{ }top{ }comparison{ }uses{ }a{ }self-dual{ }Gram{ }index.{ }For{ }that{ }index{ }Witt
extension [\bref{34}] gives a single embedding orbit, with stabilizer the
complementary{ }unitary{ }group{ }on{ }the{ }larger{ }side.{ }In{ }the{ }chart{ }of
D.11.2{ }the{ }determinant{ }ratio{ }is{ }exactly
\begin{math}\bar{\mathnormal{d}}^{\,2\mu} = |\mathnormal{d}|^{2(\mathnormal{j}+\mu)}/((\mathnormal{d}/|\mathnormal{d}|)^{2\mu}|\mathnormal{d}|^{2\mathnormal{j}})\end{math}.
Consequently{ }the{ }real{ }bump{ }integration{ }leaves{ }an{ }equal-rank{ }period
\begin{math}\mathnormal{I}_{\nu}(\mathnormal{w})\end{math}{ }and{ }a{ }fixed{ }mass.

\paragraph{The support argument on the extra plane.}
Let{ }\begin{math}\mathcal{D}\end{math}{ }be{ }the{ }difference{ }of{ }the{ }two{ }transferred{ }periods.
In{ }the{ }split{ }model{ }consider{ }the{ }test
\begin{math}\Psi_{0}(\mathnormal{Y}) = {\bf1}_{\mathrm{int}}(\mathnormal{Y})\chi^{-1}(\det(PY))\end{math},{ }extended{ }by{ }zero
off{ }the{ }unit{ }locus,{ }with{ }\begin{math}\mathnormal{P} = \mathnormal{L}'\end{math}{ }the{ }dual{ }row{ }block.
The{ }row{ }and{ }column{ }Haar{ }pushforwards{ }to{ }a{ }frame{ }\begin{math}\mathnormal{k}\end{math}{ }transform{ }under
\begin{math}\mathnormal{k} \mapsto kp\end{math}{ }for{ }a{ }block{ }upper{ }triangular{ }\begin{math}\mathnormal{p}\end{math}{ }with{ }diagonal{ }blocks
\begin{math}\mathnormal{u},\mathnormal{v}\end{math}{ }by{ }\begin{math}\eta(\mathnormal{v})\end{math}{ }and{ }\begin{math}\eta(\mathnormal{u})^{-1}\end{math}{ }respectively,{ }where
\begin{math}\eta(\mathnormal{g}) = \tau(\det \mathnormal{g})|\det \mathnormal{g}|_{\mathcal{S}}^{\mathnormal{N}/2}\end{math}.
These{ }follow{ }by{ }changing{ }variables{ }in{ }the{ }two{ }frame{ }integrals.
Thus{ }the{ }relation{ }\begin{math}\mathnormal{f}_{\mathnormal{X}}(\mathnormal{k}) = \eta(\mathnormal{k})\mathnormal{f}_{\mathnormal{Y}}(\mathnormal{k})\end{math}{ }on{ }compact{ }frames{ }extends
to{ }all{ }frames{ }by{ }the{ }parabolic{ }decomposition.{ }If{ }the{ }outer{ }Weil
multipliers{ }have{ }quotient{ }\begin{math}\eta\end{math},{ }pullback{ }of{ }a{ }partner{ }by{ }a{ }split
group{ }element{ }carries{ }\begin{math}\ker\mathcal{D}\end{math}{ }into{ }itself.{ }Nonzero{ }common
multipliers{ }may{ }then{ }be{ }divided{ }out{ }before{ }forming{ }linear{ }combinations.

For{ }an{ }extra{ }line{ }column{ }\begin{math}\mathnormal{u}\end{math}{ }with{ }\begin{math}Pu = 0\end{math},{ }suppose{ }the{ }partial{ }mean
functional{ }is{ }invariant{ }under{ }\begin{math}\mathnormal{Y} \mapsto \mathnormal{Y}+uzPY\end{math}{ }for{ }any{ }row{ }\begin{math}\mathnormal{z}\end{math}.
For{ }\begin{math}ru = 0\end{math},{ }compare{ }\begin{math}\Psi_{0}(\mathnormal{Y})\end{math}{ }and{ }\begin{math}\Psi_{0}(\mathnormal{Y}+urY)\end{math}{ }after{ }averaging
over{ }translations{ }\begin{math}\mathnormal{Y} \mapsto \mathnormal{Y}+urH PY\end{math}{ }with{ }\begin{math}\mathnormal{H}\end{math}{ }integral.{ }If{ }\begin{math}\mathnormal{Y}+uZ\end{math}
never{ }meets{ }the{ }support{ }both{ }averages{ }are{ }zero.{ }Otherwise{ }pick{ }an
integral{ }\begin{math}\mathnormal{Y}_{0} = \mathnormal{Y}+uZ_{0}\end{math}{ }there.{ }Then{ }\begin{math}\mathnormal{H}_{0} = \mathnormal{Y}_{0}(PY)^{-1}\end{math}{ }is{ }integral{ }and
\begin{math}rH_{0}PY = rY\end{math}.{ }The{ }two{ }averages{ }are{ }identical{ }by{ }\begin{math}\mathnormal{H} \mapsto \mathnormal{H}+\mathnormal{H}_{0}\end{math}.
This{ }proves{ }the{ }larger{ }shear{ }invariance{ }on{ }this{ }test.{ }The{ }compact
average{ }reduces{ }to{ }a{ }finite{ }sum{ }by{ }local{ }constancy.

Let{ }\begin{math}\mathnormal{F}_{\mathnormal{T}}\end{math}{ }denote{ }the{ }central{ }coefficient{ }of{ }\begin{math}\mathcal{D}(\Psi_{0})\end{math}
with{ }invertible{ }index{ }\begin{math}\Xi = \jmath_{0}\mathnormal{T}\end{math},{ }where{ }\begin{math}\jmath_{0}\end{math}{ }is{ }the
purely{ }imaginary{ }Weil{ }parameter.{ }Put
\begin{math}\delta = \jmath_{0}\alpha\bar{\alpha}\end{math}.{ }For{ }the{ }two{ }line{ }shifts{ }\begin{math}\mathnormal{n}_{\pm}\end{math}{ }define
\begin{displaymath}
 \phi_{\mathnormal{g}}^{+}(\mathnormal{a}) = \int_{\mathnormal{E}^{\mathnormal{b}'}\backslash\mathbb{A}_{\mathnormal{E}}^{\mathnormal{b}'}}
 \mathnormal{F}_{\mathnormal{T}}(\mathnormal{n}_{-}(\mathnormal{b})\mathnormal{n}_{+}(\mathnormal{a})\mathnormal{g})\,db
\end{displaymath}
and{ }interchange{ }the{ }signs{ }for{ }\begin{math}\phi_{\mathnormal{g}}^{-}\end{math}.{ }Commuting{ }a{ }rational
\begin{math}\mathnormal{n}_{+}(\mathnormal{u})\end{math}{ }through{ }\begin{math}\mathnormal{n}_{-}(\mathnormal{b})\end{math}{ }gives{ }the{ }Fourier{ }character{ }of
\begin{math}-\operatorname{tr}(\Xi \mathnormal{u}^{*} \mathnormal{b})\end{math}.{ }Since{ }\begin{math}\Xi\end{math}{ }is{ }invertible,{ }the
values{ }\begin{math}\phi_{\mathnormal{g}}^{+}(\mathnormal{a}+\mathnormal{u})\end{math}{ }for{ }rational{ }\begin{math}\mathnormal{u}\end{math}{ }recover{ }all{ }Fourier{ }coefficients
in{ }\begin{math}\mathnormal{b}\end{math}.{ }Fourier{ }uniqueness{ }recovers{ }the{ }function{ }itself,{ }then{ }the
other{ }partial{ }mean.{ }In{ }particular{ }a{ }translation{ }in{ }\begin{math}\mathnormal{a}\end{math}{ }is{ }a{ }period
of{ }\begin{math}\phi_{\mathnormal{g}}^{+}\end{math}{ }if{ }its{ }multiplier{ }equals{ }one{ }on{ }the{ }support{ }of{ }\begin{math}\phi_{\mathnormal{g}}^{-}\end{math}.

The{ }geometric{ }input{ }needed{ }here{ }is{ }that{ }a{ }nonzero{ }mean{ }can{ }be
straightened,{ }in{ }either{ }orientation,{ }with{ }the{ }original{ }frame{ }fixed
at{ }the{ }chosen{ }pairs.{ }Off{ }those{ }pairs{ }the{ }representative{ }acts{ }by
\begin{math}\gamma\end{math}{ }on{ }the{ }frame{ }and{ }by{ }\begin{math}\mathnormal{t},\mathnormal{t}' = \bar{\mathnormal{t}}^{-1}\end{math}{ }on{ }the{ }extra{ }lines.
This{ }requires{ }an{ }integral{ }Iwasawa{ }change{ }in{ }the{ }complementary{ }places
and{ }removal{ }of{ }the{ }radical{ }in{ }the{ }mean.{ }For{ }the{ }latter{ }the{ }propagation{ }argument{ }in{ }calculation{ }D.11{ }uses{ }the{ }shear{ }invariance{ }above,{ }rational{ }translation{ }and
additive{ }approximation{ }first{ }on{ }the{ }column{ }and{ }then{ }on{ }the{ }center.
The{ }rational{ }triangular{ }action{ }must{ }preserve{ }the{ }enlarged{ }index
\begin{math}0 \oplus \Xi\end{math}.{ }We{ }state{ }the{ }remaining{ }deduction{ }with{ }this{ }input{ }explicit.

Central{ }invariance{ }gives{ }integrality{ }of
\begin{math}\mathnormal{Q}_{\gamma} = \delta^{-1}\gamma^{*}\Xi\gamma\end{math}{ }off{ }the{ }chosen{ }pairs.
Minimize{ }the{ }positive{ }integer{ }norm{ }of{ }its{ }determinant{ }ideal{ }there
among{ }straightened{ }representatives{ }with{ }nonzero{ }mean{ }in{ }either
orientation.{ }For{ }\begin{math}\mathnormal{a}\end{math}{ }in{ }the{ }support{ }of{ }\begin{math}\phi_{\mathnormal{g}}^{+}\end{math}{ }a{ }second
straightening{ }gives
\begin{displaymath}
 -\mathnormal{a}^{*}\mathnormal{t} = \gamma' \mathnormal{H}_{21},\qquad \gamma = \gamma'\mathnormal{H}_{22},\qquad
 \mathnormal{Q}_{\gamma} = \mathnormal{H}_{22}^{*}\mathnormal{Q}_{\gamma'}\mathnormal{H}_{22}
\end{displaymath}
with{ }the{ }two{ }\begin{math}\mathnormal{H}\end{math}{ }blocks{ }integral.{ }If{ }\begin{math}\mathnormal{H}_{22}\end{math}{ }is{ }singular{ }modulo{ }a
prime,{ }its{ }determinant{ }and{ }conjugate{ }add{ }a{ }strictly{ }positive{ }total
valuation,{ }contradicting{ }minimality.{ }Consequently
\begin{math}\gamma^{-1}\mathnormal{a}^{*}\mathnormal{t}\end{math}{ }is{ }integral.{ }Applying{ }the{ }same{ }reasoning{ }in{ }reverse
gives{ }\begin{math}\mathnormal{y} = \gamma^{-1}\mathnormal{b}^{*}\mathnormal{t}'\end{math}{ }integral{ }on{ }the{ }support{ }of{ }\begin{math}\phi_{\mathnormal{g}}^{-}\end{math}.

For{ }a{ }column{ }\begin{math}\mathnormal{x}\end{math}{ }of{ }\begin{math}\mathnormal{Q}_{\gamma}^{-1}\end{math}{ }take{ }the{ }translation{ }supported
off{ }the{ }chosen{ }pairs{ }with{ }\begin{math}\mathnormal{a}^{*} = \gamma \mathnormal{x}\overline{\mathnormal{t}'} = \gamma xt^{-1}\end{math}.
The{ }conjugation{ }on{ }\begin{math}\mathnormal{t}'\end{math}{ }is{ }essential.{ }Indeed{ }\begin{math}\mathnormal{b} = \mathnormal{t} \mathnormal{y}^{*}\gamma^{*}\end{math},{ }so
\begin{displaymath}
 \operatorname{tr}(\Xi \mathnormal{a}^{*}\mathnormal{b}) = \mathnormal{b}\Xi \mathnormal{a}^{*} = \delta \mathnormal{y}^{*}\mathnormal{Q}_{\gamma} \mathnormal{x} .
\end{displaymath}
This{ }is{ }in{ }the{ }inverse{ }different,{ }hence{ }the{ }character{ }is{ }one.
Subtracting{ }the{ }two{ }integral{ }support{ }conditions{ }at{ }a{ }nonzero{ }value
of{ }\begin{math}\phi_{\mathnormal{g}}^{+}\end{math}{ }and{ }its{ }translate{ }gives{ }\begin{math}\gamma^{-1}\mathnormal{a}^{*}\mathnormal{t} = \mathnormal{x}\end{math}{ }integral.
Thus{ }\begin{math}\mathnormal{Q}_{\gamma}\end{math}{ }is{ }unimodular.{ }When{ }the{ }chosen{ }pairs{ }were{ }already
unimodular{ }and{ }the{ }real{ }signatures{ }agree,{ }the{ }required{ }integral
frame{ }transitivity{ }and{ }Landherr's{ }theorem{ }reduce{ }the{ }coefficient{ }to
the{ }self-dual{ }test.

Finally{ }the{ }sum{ }of{ }shear{ }translates{ }indexed{ }by{ }residue{ }matrices{ }\begin{math}\mathnormal{r}\end{math}
with{ }weights{ }\begin{math}\chi^{-1}(\det \mathnormal{r})\end{math}{ }annihilates{ }every{ }singular{ }residual
frequency{ }by{ }the{ }stabilizer{ }argument.{ }The{ }remaining{ }frequencies
are{ }covered{ }by{ }the{ }primitive{ }test.{ }After{ }scalar{ }translation{ }by
\begin{math}-\pi^{-1}\end{math}{ }each{ }nonzero{ }term{ }has{ }the{ }common{ }phase
\begin{math}\chi^{-1}(\det \mathnormal{P}_{0}\mathnormal{Y})\end{math}{ }for{ }the{ }opposite{ }row{ }\begin{math}\mathnormal{P}_{0}\end{math}.
The{ }resulting{ }function{ }\begin{math}\mathnormal{p}\end{math}{ }has{ }positive{ }multiplicity{ }at
\begin{math}\mathnormal{Y}_{0} = \mathnormal{K}-\pi \mathnormal{L}\end{math},{ }\begin{math}\mathnormal{P}_{0}\mathnormal{Y}_{0} = \mathnormal{I}\end{math}.{ }Given{ }a{ }covariant{ }column{ }function{ }\begin{math}\Psi\end{math}
of{ }depth{ }\begin{math}\mathnormal{d}'\end{math},{ }put{ }\begin{math}\mathnormal{D}' = \mathnormal{Y}_{0}\mathnormal{P}_{0}+\pi^{-\mathnormal{d}'}(1-\mathnormal{Y}_{0}\mathnormal{P}_{0})\end{math}.{ }On{ }the{ }support
of{ }\begin{math}\mathnormal{p}(\mathnormal{D}'kY)\end{math}{ }one{ }has
\begin{math}\mathnormal{Y} \equiv \mathnormal{k}^{-1}\mathnormal{Y}_{0}(\mathnormal{P}_{0}\mathnormal{D}'kY) \pmod{\pi^{\mathnormal{d}'}}\end{math}.
Consequently
\begin{displaymath}
 \int \Psi(\mathnormal{k}^{-1}\mathnormal{Y}_{0})\mathnormal{p}(\mathnormal{D}'kY)\,dk
   = \Psi(\mathnormal{Y})\int |\mathnormal{p}(\mathnormal{D}'kY)|\,dk .
\end{displaymath}
The{ }second{ }integral{ }is{ }positive{ }and{ }constant{ }on{ }primitive{ }columns{ }by
compact{ }transitivity.{ }This{ }proves{ }generation{ }by{ }translates{ }once{ }the
weighted{ }sum{ }is{ }in{ }the{ }global{ }kernel.{ }Passing{ }from{ }Fourier{ }vanishing
at{ }points{ }trivial{ }at{ }the{ }chosen{ }pairs{ }to{ }that{ }global{ }assertion{ }needs
the{ }corresponding{ }approximation{ }on{ }the{ }external{ }group{ }with{ }its
determinant{ }character.{ }Calculation{ }D.11{ }proves{ }the{ }global{ }propagation{ }step,{ }including
the{ }restrictions{ }on{ }the{ }Fourier{ }signatures{ }and{ }the{ }marked{ }finite{ }levels.

There{ }is{ }a{ }separate{ }way{ }to{ }track{ }the{ }equal-rank{ }normalization.{ }Strong
approximation [\bref{57}] applies to the simply connected special unitary group
at{ }a{ }split{ }place{ }with{ }local{ }group{ }\begin{math}\mathrm{SL}_{\mathnormal{n}}\end{math},{ }\begin{math}\mathnormal{n}\geq2\end{math}.{ }Invariance
there{ }reduces{ }the{ }equal-rank{ }period{ }to{ }the{ }determinant.{ }The{ }line{ }Levi
covers{ }that{ }determinant{ }by{ }Hilbert{ }90.{ }Under{ }the{ }constant-term{ }identity
the{ }remaining{ }variable{ }disappears{ }by{ }multiplicative{ }translation.
Let{ }\begin{math}\mathcal{R}_{\nu} = |\mathnormal{I}_{\nu}(\mathnormal{w})|^{2}/\Pi(\mathnormal{k}_{0}+1)\end{math}{ }in{ }the{ }definite{ }comparison
of{ }D.11.3.{ }With{ }the{ }same{ }real{ }vector{ }in{ }both{ }complementary{ }tests
one{ }obtains
\begin{displaymath}
 \mathnormal{B}|\mathnormal{c}_{1}|^{2} = \Pi(\mathnormal{k}_{0})\mathcal{R}_{\nu},\qquad
 \mathnormal{C}|\mathnormal{c}_{2}|^{2} = \Pi(-\mathnormal{k}_{0})\mathcal{R}_{\nu},\qquad \mathnormal{c}_{1}\mathnormal{c}_{2} = \xi .
\end{displaymath}
The{ }last{ }equality{ }integrates{ }the{ }common{ }middle{ }kernel{ }in{ }either{ }order
on{ }the{ }compact{ }quotients.{ }Hence{ }\begin{math}\mathcal{R}_{\nu}^{2} = BC|\xi|^{2}\end{math}.
One{ }nonzero{ }period{ }suffices{ }if{ }its{ }vector{ }has{ }the{ }required{ }preimages{ }for
both{ }real{ }cone{ }maps.{ }Calculation{ }D.11{ }constructs{ }the{ }preimages{ }used{ }here{ }and{ }derives
the{ }nonvanishing{ }needed{ }to{ }divide{ }by{ }the{ }common{ }period.

\arithmeticsubsection{Three exchanges, integral tables and separation}

At{ }a{ }chosen{ }place{ }let{ }\begin{math}\mathnormal{D}_{\mathnormal{i}}\end{math}{ }generate{ }the{ }row{ }lattice{ }of
\begin{math}[\mathnormal{s}_{\mathnormal{i}}\,;\,\pi \mathnormal{I}]\end{math}{ }written{ }as{ }a{ }vertical{ }stack,{ }with{ }\begin{math}\mathnormal{s}_{\mathnormal{i}}\end{math}{ }having{ }\begin{math}3\mathnormal{m}\end{math}{ }rows.
Then{ }\begin{math}\mathnormal{D}_{\mathnormal{i}},\pi \mathnormal{D}_{\mathnormal{i}}^{-1}\end{math}{ }are{ }integral.{ }For{ }marked{ }inclusions{ }\begin{math}\mathnormal{E}'',\mathnormal{J}^{\circ}\end{math}
put{ }\begin{math}\mathnormal{T} = \mathnormal{E}''(\mathnormal{J}^{\circ})^{\mathnormal{t}}\end{math}{ }and{ }let{ }\begin{math}\mathnormal{D}^{\circ}\end{math}{ }have{ }diagonal{ }\begin{math}\pi\end{math}{ }on{ }the
marked{ }positions{ }and{ }one{ }elsewhere.{ }The{ }product
\begin{displaymath}
 \begin{pmatrix}\pi \mathnormal{D}_{\mathnormal{i}}^{-1}&\mathnormal{T}\\0&\pi(\mathnormal{D}^{\circ})^{-1}\end{pmatrix}
 \begin{pmatrix}\mathnormal{D}_{\mathnormal{i}}&-\mathnormal{D}_{\mathnormal{i}}\mathnormal{T}\\0&\mathnormal{D}^{\circ}\end{pmatrix}= \pi \mathnormal{I}
\end{displaymath}
uses{ }\begin{math}TD^{\circ} = \pi \mathnormal{T}\end{math}.{ }Modulo{ }\begin{math}\pi^{2}\end{math}{ }the{ }second{ }matrix{ }sends{ }\begin{math}\mathnormal{X}\end{math}{ }to
\begin{math}\pi[0\,;\,\mathnormal{J}^{\circ}]\end{math}{ }exactly{ }when{ }\begin{math}\mathnormal{X}^{\circ} = \mathnormal{J}^{\circ} \mathnormal{U}\end{math},
\begin{math}\mathnormal{U} \equiv \mathnormal{I} \bmod \pi\end{math},{ }and{ }\begin{math}\mathnormal{D}_{\mathnormal{i}}\mathnormal{X}''\mathnormal{U}^{-1} = \mathnormal{D}_{\mathnormal{i}}\mathnormal{E}''\end{math}.
The{ }choice{ }\begin{math}\mathnormal{U}^{-1}\end{math}{ }is{ }unique,{ }so{ }the{ }sum{ }of{ }separated{ }indicators
has{ }multiplicity{ }one.{ }Repeating{ }over{ }all{ }pairs{ }gives{ }the{ }glued{ }datum.

Write{ }\begin{math}\mathnormal{D}_{\lambda},\mathnormal{B}_{\lambda},\mathnormal{h}_{\lambda}\end{math}{ }for{ }the{ }evaluation{ }metric,{ }Fischer
matrix{ }and{ }highest{ }norm{ }of{ }a{ }flag{ }diagram.{ }The{ }Fischer{ }identity{ }and{ }the{ }change{ }of{ }minors{ }are
\begin{displaymath}
 \mathnormal{D}_{\lambda} \mathnormal{B}_{\lambda} = \mathnormal{h}_{\lambda} \mathnormal{I},\qquad \mathnormal{P}(\mathnormal{X})\longmapsto\det(\mathnormal{X})^{\mathnormal{c}}\mathnormal{P}(\mathnormal{X}^{-\mathnormal{t}}\mathnormal{w}_{0}).
\end{displaymath}
Jacobi's{ }identity{ }then{ }gives{ }an{ }integral{ }unimodular{ }matrix{ }\begin{math}\mathnormal{J}\end{math}{ }with
\begin{displaymath}
 \mathnormal{J}^{\mathnormal{t}} \mathnormal{D}_{\lambda} \mathnormal{J} = \mathnormal{D}_{\lambda^{\vee}},\qquad
 \mathnormal{h}_{\lambda^{\vee}}\mathnormal{D}_{\lambda}^{-1} = \mathnormal{J} \mathnormal{B}_{\lambda^{\vee}}\mathnormal{J}^{\mathnormal{t}}.
\end{displaymath}
Unimodularity{ }follows{ }since{ }the{ }double{ }substitution{ }is{ }a{ }sign{ }and
straightening{ }is{ }integral{ }in{ }each{ }direction.{ }Thus{ }the{ }complementary
hook{ }number{ }clears{ }the{ }coefficient{ }denominators.{ }Its{ }logarithm{ }is
\begin{math}\mathnormal{O}(fmb\log \mathnormal{b})\end{math}{ }from{ }degree{ }\begin{math}\leq31mD_{\mathnormal{j}}\end{math},{ }\begin{math}\mathnormal{D}_{\mathnormal{j}}\leq2fb\end{math},{ }and{ }the
factorial{ }bound{ }of{ }D.5.1.{ }For{ }the{ }positive{ }part{ }at{ }most{ }\begin{math}3\mathnormal{m}\end{math}{ }columns
have{ }a{ }pole{ }of{ }order{ }one{ }after{ }a{ }local{ }basis{ }change.{ }For{ }the{ }negative
part{ }use{ }the{ }dual{ }block{ }of{ }dimension{ }\begin{math}\dim V^{\circ}\end{math}.{ }Multilinearity{ }of
minors{ }therefore{ }gives{ }the{ }extra{ }factor{ }\begin{math}\mathnormal{g}^{\mathnormal{L}_{\mathnormal{j}}}\end{math}{ }with
\begin{displaymath}
 \mathnormal{L}_{\mathnormal{j}} = \sum_{\tau}\left(3\mathnormal{m}\sum_{\mathnormal{a} < \mathnormal{N}''} \mathnormal{k}_{\tau}^{+}(\mathnormal{a})
       +\dim V^{\circ}\sum_{\mathnormal{a} < \dim V^{\circ}} \mathnormal{k}_{\tau}^{-}(\mathnormal{a})\right).
\end{displaymath}
Multiplication{ }of{ }the{ }two{ }polynomial{ }modules{ }is{ }onto{ }because{ }the
columns{ }of{ }a{ }tableau{ }can{ }be{ }partitioned{ }between{ }the{ }two{ }diagrams.
The{ }free{ }target{ }splits{ }over{ }the{ }integers.{ }Dually{ }the{ }evaluation{ }tensors
have{ }the{ }product{ }Gram{ }kernel,{ }giving{ }the{ }isometric{ }Cartan{ }inclusion.
With{ }the{ }definite{ }kernel{ }clearers{ }and{ }the{ }two{ }class{ }stabilizer{ }clearers
of{ }the{ }integral{ }table{ }construction,{ }the{ }resulting{ }table{ }map{ }\begin{math}\mathnormal{G}_{\psi}\end{math}{ }therefore{ }preserves
the{ }prescribed{ }integral{ }gauges{ }away{ }from{ }the{ }conductor.{ }In{ }the{ }complex
metric{ }Cauchy-Binet{ }bounds{ }each{ }complementary{ }minor{ }sum{ }by{ }a{ }product
of{ }at{ }most{ }\begin{math}12\mathnormal{m}+1\end{math}{ }squared{ }column{ }norms{ }\begin{math}\leq \mathnormal{g}^{9}\end{math}.{ }The{ }Gaussian{ }and
class-count{ }estimates{ }used{ }in{ }D.5.1{ }then{ }give
\begin{displaymath}
 \mathnormal{k}_{\mathnormal{j}}\|(\mathnormal{G}_{1}\xi)^{\sigma}\|^{2} \leq \mathnormal{e}^{2rB_{0}}\|\xi^{\sigma}\|^{2} .
\end{displaymath}
Indeed{ }the{ }remaining{ }logarithmic{ }cost{ }\begin{math}\mathnormal{O}(fmb\log \mathnormal{b})\end{math}{ }is{ }\begin{math}\mathnormal{o}(rB_{0})\end{math}
since{ }\begin{math}\mathnormal{m}^{2}\mathnormal{b}\leq4\mathnormal{a}\end{math}{ }and{ }\begin{math}\mathnormal{B}_{0} = fa(\log \mathnormal{b})^{3}/(\mathnormal{m}\kappa)\end{math}.
Here{ }\begin{math}\mathnormal{k}_{\mathnormal{j}}\end{math}{ }is{ }the{ }negative{ }hook{ }number.{ }These{ }norm{ }estimates{ }depend{ }on
the{ }earlier{ }integral{ }and{ }archimedean{ }kernel{ }bounds{ }with{ }the{ }same{ }scaling.

For{ }the{ }three{ }comparisons{ }take{ }the{ }following{ }excesses{ }and{ }characters,
with{ }\begin{math}\chi_{\psi} = \chi^{\mathnormal{j}}\psi\end{math}{ }and
\begin{math}\mathnormal{b}_{\psi} = \mu_{\mathnormal{j}}^{0}\psi\upsilon^{\mathnormal{j}+\lfloor(\mathnormal{t}+\kappa-1)/2\rfloor}\end{math}.
\begin{displaymath}
\begin{array}{c|c|c}
 (a,b')& e&\nu\\ \hline
 (m,0)&m/2&\chi_{\psi}\upsilon^{m/2}\\
 (3m,m)&m&\chi_{\psi}^{-1}\upsilon^{m}\\
 (r+9m+1,3m)&z_{*} = (r+6m+1)/2&(b_{\psi}\upsilon^{m})^{-1}\upsilon^{3m+z_{*}}
\end{array}
\end{displaymath}
The{ }last{ }equality{ }of{ }weights{ }uses{ }\begin{math}2\mathnormal{m}+\mathnormal{z}_{*} = (11\mathnormal{m}+\kappa)/2\end{math}.
Compact{ }integration{ }selects{ }the{ }indicated{ }determinant{ }powers.{ }The
equal-row{ }powers{ }span{ }all{ }stacked{ }products{ }because{ }the{ }kernels
\begin{math}\det(\mathnormal{A}^{\mathnormal{t}}\mathnormal{Y})^{\mathnormal{d}}\end{math}{ }at{ }orthonormal{ }frames{ }span{ }the{ }flag{ }space{ }by
Gram-Schmidt{ }and{ }polynomial{ }density.{ }For{ }a{ }full-rank{ }lower{ }block{ }\begin{math}\mathnormal{Z}\end{math}
choose{ }\begin{math}\mathnormal{A}\end{math}{ }spanning{ }its{ }kernel{ }and{ }complete{ }it{ }by{ }\begin{math}\mathnormal{B}\end{math}.{ }Then
\begin{math}\det\binom{\eta}{\mathnormal{Z}} = \det(ZB)\det(\eta \mathnormal{A})/\det(\mathnormal{A}\ \mathnormal{B})\end{math},
which{ }transfers{ }every{ }linear{ }relation{ }to{ }the{ }stacked{ }determinants.
Insert{ }the{ }conjugated{ }first{ }class{ }identity{ }into{ }the{ }second{ }and{ }the
resulting{ }carrier{ }into{ }the{ }third.{ }The{ }trace-character{ }sum{ }in{ }the{ }third
is{ }invariant{ }under{ }the{ }full{ }residue{ }group,{ }so{ }its{ }order{ }divides{ }out
once.{ }Thus,{ }subject{ }to{ }the{ }complementary{ }identities{ }above,{ }the{ }three
inverse{ }squared{ }factors{ }yield{ }\begin{math}|\kappa_{\psi}|^{2} = \mathnormal{C}/\Gamma_{\mathnormal{j}}(\psi)\end{math},
where{ }\begin{math}\Gamma_{\mathnormal{j}}\end{math}{ }is{ }the{ }product{ }of{ }the{ }three{ }\begin{math}\Pi\end{math}'s{ }in{ }the{ }table.

The{ }other{ }required{ }assertion{ }is{ }detection{ }of{ }all{ }nonzero{ }good{ }forms
by{ }the{ }resulting{ }products.{ }Here{ }is{ }the{ }quantitative{ }implication{ }of
the{ }separating{ }products{ }in{ }D.12.5.{ }At{ }a{ }half-supremum{ }point{ }a{ }short{ }isotropic{ }vector{ }\begin{math}\mathnormal{v}\end{math}
would{ }yield{ }a{ }periodic{ }function{ }on{ }the{ }upper{ }half-plane{ }via
\begin{math}\mathnormal{I}-(\tau \mathnormal{p})(\mathnormal{s}-\mathnormal{i})\mathnormal{v}_{\tau} \mathnormal{v}_{\tau}^{*}\mathnormal{J}\end{math}.{ }Isotropy{ }makes{ }the{ }transvection
additive{ }and{ }the{ }level{ }makes{ }it{ }periodic.{ }For
\begin{math}\mathnormal{B}\sum_{\tau}\operatorname{Im}(\tau \mathnormal{p})\|\mathnormal{v}_{\tau}\|^{2} < 1\end{math},{ }the{ }triangular
Gram{ }ratios{ }of{ }the{ }first-minimum{ }argument{ }in{ }D.12.5{ }bound{ }this{ }function{ }by{ }\begin{math}\mathnormal{e}^{2}\|\mathnormal{U}\|_{\infty}\end{math}{ }and
force{ }its{ }limit{ }at{ }the{ }cusp{ }to{ }vanish.{ }Schwarz's{ }lemma{ }in
\begin{math}\exp(2\pi \mathnormal{i} \mathnormal{s})\end{math}{ }gives{ }a{ }contradiction{ }at{ }\begin{math}\mathnormal{i}\end{math}.{ }The{ }resulting{ }product
of{ }minima{ }is{ }\begin{math}\geq \mathnormal{b}^{-13}\end{math}.{ }With{ }the{ }Hom{ }lattice{ }bound{ }of{ }D.12.5
and{ }\begin{math}\mathnormal{g} \geq \mathnormal{b}^{20}\end{math}{ }the{ }correlation{ }average{ }retains{ }a{ }zero{ }vector{ }and
other{ }vectors{ }separated{ }by{ }\begin{math}\mathnormal{b}^{6}\end{math}.{ }Put{ }\begin{math}\nu_{0} = 2ft^{3}\end{math},{ }\begin{math}\mathnormal{q}' = 2\nu_{0}\end{math}
and{ }let{ }\begin{math}\mathnormal{e}'\end{math}{ }be{ }the{ }complex{ }Fock{ }dimension.{ }Packing{ }disjoint{ }balls{ }gives
\begin{math}\sum_{\mathnormal{Y}\neq0}\|\mathnormal{Y}\|^{-2\mathnormal{q}'} \leq (5/\mathnormal{b}^{6})^{2\mathnormal{q}'}\end{math}{ }since{ }\begin{math}\mathnormal{q}' > \mathnormal{e}'\end{math}.
Combining{ }this{ }with{ }the{ }Gaussian{ }coefficient{ }estimate{ }proved{ }in{ }D.12.5
gives{ }relative{ }error{ }\begin{math}\mathnormal{b}^{-20\nu_{0}}\|\mathnormal{h}\|^{6\nu_{0}}\|\mathnormal{u}\|^{6\nu_{0}}\end{math}.

More{ }precisely{ }let{ }\begin{math}\mathnormal{H} = (5\mathnormal{b})^{7\nu_{0}}\end{math}{ }and{ }write{ }\begin{math}\mathnormal{m}_{\mathnormal{k}}\end{math}{ }for{ }the{ }normalized
leading-minor{ }function{ }of{ }weight{ }\begin{math}\mathnormal{k}\end{math}.{ }The{ }circle
\begin{math}\mathnormal{c}_{\zeta} =\operatorname{diag}(\zeta,\ldots,\zeta^{\mathnormal{s}})\end{math}{ }annihilates{ }all{ }nonconstant
lower-triangular{ }terms{ }by{ }positive{ }powers{ }of{ }\begin{math}\zeta\end{math}.{ }Thus{ }the
normalized{ }circle{ }mean{ }of{ }\begin{math}\mathnormal{U}(gc_{\zeta} \mathnormal{h})\end{math}{ }is{ }\begin{math}\mathnormal{U}(\mathnormal{g})\mathnormal{m}_{\mathnormal{k}}(\mathnormal{h})\end{math}.
Integration{ }against{ }\begin{math}\bar{\mathnormal{m}}_{\mathnormal{k}}\end{math}{ }gives{ }the{ }reproducing{ }identity.
Use{ }the{ }two{ }reproducing{ }lifts{ }in{ }calculation{ }D.12{ }to{ }obtain{ }\begin{math}\mathnormal{K}_{\mathnormal{g}}\end{math}{ }satisfying
\begin{math}|\mathnormal{K}_{\mathnormal{g}}(\mathnormal{h})-\mathnormal{K}_{0}(\mathnormal{h})|\leq \epsilon_{0}\|\mathnormal{h}\|^{6\nu_{0}}\end{math}{ }for
\begin{math}\epsilon_{0} = 2Hb^{-20\nu_{0}}|\mathnormal{K}_{0}(1)|\end{math},{ }\begin{math}\mathnormal{K}_{0}(1)\neq0\end{math},{ }and
\begin{math}\int\|\mathnormal{h}\|^{6\nu_{0}}|\mathnormal{m}_{\mathnormal{w}}(\mathnormal{h})|\,dh \leq \mathnormal{H} \mathnormal{I}_{\mathnormal{k}}\end{math}{ }with
\begin{math}\mathnormal{I}_{\mathnormal{k}} = \int|\mathnormal{m}_{\mathnormal{k}}|^{2}\end{math}.{ }In{ }the{ }vanishing{ }period{ }of{ }\begin{math}\bar{\mathnormal{U}}\end{math}{ }at
\begin{math}gc_{\zeta}\end{math}{ }replace{ }\begin{math}\mathnormal{K}_{gc_{\zeta}}\end{math}{ }by{ }\begin{math}\mathnormal{K}_{\mathnormal{g}}\end{math}.{ }The{ }integral{ }changes{ }by
at{ }most{ }\begin{math}4|\mathnormal{U}(\mathnormal{g})|\epsilon_{0} \mathnormal{H} \mathnormal{I}_{\mathnormal{k}}\end{math}.{ }Averaging{ }and{ }reproducing{ }\begin{math}\mathnormal{K}_{\mathnormal{g}} \mathnormal{m}_{\mathnormal{w}}\end{math}
leaves{ }modulus{ }\begin{math}|\mathnormal{U}(\mathnormal{g})\mathnormal{K}_{\mathnormal{g}}(1)|\mathnormal{I}_{\mathnormal{k}}\end{math}.{ }Hence
\begin{math}|\mathnormal{K}_{0}(1)|\leq (4\mathnormal{H}+1)\epsilon_{0}\end{math},{ }impossible{ }for{ }large{ }\begin{math}\mathnormal{b}\end{math}.
This{ }proves{ }the{ }last{ }separation{ }step.{ }Realizing{ }those{ }approximants{ }in
the{ }specified{ }span{ }requires{ }both{ }definite{ }reproducing{ }lifts{ }in
D.12.5{ }with{ }their{ }paired{ }holomorphic{ }types.

\arithmeticsubsection{The marked periods and the compressed operator}

Pair{ }the{ }glued{ }class{ }sum{ }with{ }a{ }good{ }form.{ }Each{ }\begin{math}\mathnormal{U}^{-1}\end{math}{ }above{ }is
principal{ }at{ }the{ }old{ }level.{ }Changing{ }the{ }integration{ }variable{ }by{ }that
lift{ }gives{ }the{ }same{ }period,{ }hence{ }a{ }fixed{ }congruence{ }multiplicity.
The{ }three{ }comparisons{ }thus{ }give{ }a{ }common{ }right{ }side{ }in
\begin{displaymath}
 \kappa_{\psi}\langle \mathnormal{F},\mathnormal{u}_{\psi}^{*}\mathnormal{G}_{\psi}\xi\rangle
 = \mathnormal{C}_{\mathnormal{j}}\sum_{\mathnormal{i}}\omega_{\mathnormal{i}}\int \mathnormal{F} \mathnormal{F}_{\mathnormal{i}}^{\natural}\mathcal{T}_{\mathnormal{i}}(\xi).
\end{displaymath}
The{ }large-block{ }matching,{ }written{ }without{ }division{ }by{ }\begin{math}\kappa_{\psi}\end{math},
would{ }make{ }every{ }\begin{math}\mathnormal{F}_{\mathnormal{i}}^{\natural}\end{math}{ }zero{ }if{ }\begin{math}\kappa_{\psi} = 0\end{math}.{ }Detection{ }and
\begin{math}\mathnormal{R} > 0\end{math}{ }exclude{ }this.{ }Testing{ }tables{ }supported{ }on{ }individual{ }rows
then{ }gives
\begin{displaymath}
 \mathnormal{A} = \mathnormal{u}_{1}^{*}\mathnormal{G}_{1}\text{ onto},\quad \mathnormal{u}_{\psi}^{*}\mathnormal{G}_{\psi} = \gamma_{\psi} \mathnormal{A},\quad
 \gamma_{\psi} = \kappa_{1}/\kappa_{\psi},\quad
 |\gamma_{\psi}|^{2} = \Gamma_{\mathnormal{j}}(\psi)/\Gamma_{\mathnormal{j}}(1).
\end{displaymath}

For{ }precision,{ }write{ }\begin{math}\mathnormal{L}_{\psi} = \mathnormal{u}_{\psi} \mathnormal{U}_{\mathnormal{j}}\end{math}.{ }At{ }a{ }split{ }place{ }\begin{math}\mathnormal{w}\end{math}
away{ }from{ }the{ }level,{ }put{ }\begin{math}\mathnormal{K}_{\mathnormal{w}} = \mathrm{GL}_{\mathnormal{n}}(\mathcal{O}_{\mathnormal{w}})\end{math},
normalize{ }its{ }Haar{ }mass{ }to{ }one,{ }and{ }let{ }\begin{math}\mathnormal{T}_{\mathnormal{w},\mathnormal{i}}\end{math}{ }act{ }by{ }the
right{ }convolution{ }associated{ }with
\begin{math}\mathbf1_{\mathnormal{K}_{\mathnormal{w}}\operatorname{diag}(\varpi \mathnormal{I}_{\mathnormal{i}},\mathnormal{I}_{\mathnormal{n}-\mathnormal{i}})\mathnormal{K}_{\mathnormal{w}}}\end{math}.
The{ }polynomial{ }and{ }its{ }evaluation{ }used{ }below{ }are
\begin{displaymath}
 \mathcal{H}_{\mathnormal{w}}(\mathnormal{X}) = \sum_{\mathnormal{i} = 0}^{\mathnormal{n}}(-\mathnormal{X})^{\mathnormal{i}} \mathnormal{q}_{\mathnormal{w}}^{\mathnormal{i}(\mathnormal{i}-1)/2}\mathnormal{T}_{\mathnormal{w},\mathnormal{i}},
 \qquad \mathnormal{H}_{\mathnormal{w}} = \mathcal{H}_{\mathnormal{w}}(\xi_{\mathnormal{w}}),\qquad
 \xi_{\mathnormal{w}} = (\mathnormal{A}_{\mathnormal{w}}\mathnormal{q}_{\mathnormal{w}}^{\mathnormal{n}-\mathnormal{r}'-1})^{-1}.
\end{displaymath}
Here{ }\begin{math}\mathnormal{r}'\end{math}{ }is{ }the{ }source{ }rank{ }and{ }\begin{math}\mathnormal{A}_{\mathnormal{w}}\end{math}{ }is{ }the{ }splitting{ }constant
in{ }the{ }rectangular{ }vacuum{ }calculation{ }above.{ }Its{ }mass-one{ }coset
count{ }proves{ }this{ }normalization{ }and{ }the{ }indicated{ }root.
The{ }two{ }subspaces{ }referred{ }to{ }in{ }the{ }marked{ }tests{ }are
\[
 \NumberedFormula{\mathcal{F}_{\mathnormal{w},\psi} =\operatorname{im}\mathnormal{e}_{0} \cap \ker \mathnormal{H}_{\mathnormal{w}}
                         \cap \mathnormal{L}_{\psi}^{\perp},}\tag{D.43}
\]
\[
 \NumberedFormula{\mathcal{F}_{\mathnormal{w},\mathrm{pt}} =\operatorname{im}\mathnormal{e}_{\mathrm{triv}}
                         \cap \ker \mathnormal{H}_{\mathnormal{w}} \cap \ker\Theta.}\tag{D.44}
\]
The{ }idempotent{ }\begin{math}\mathnormal{e}_{\mathrm{triv}}\end{math}{ }selects{ }the{ }trivial{ }finite{ }tuple,
and{ }\begin{math}\Theta\end{math}{ }in{ }(D.44){ }is{ }descent{ }to{ }\begin{math}\mathnormal{U}(1)\end{math}.{ }A{ }comparison{ }form,
respectively{ }a{ }point{ }form,{ }is{ }tested{ }when{ }it{ }is{ }orthogonal{ }in{ }the
original{ }class-sum{ }pairing{ }to{ }the{ }corresponding{ }subspace{ }for{ }every
eligible{ }\begin{math}\mathnormal{w}\end{math}.
In{ }the{ }rectangular{ }vacuum{ }formula{ }the{ }factor
\begin{math}\prod_{\mathnormal{i} = 0}^{\mathnormal{n}-\mathnormal{r}'-1}(1-\mathnormal{A}_{\mathnormal{w}} \mathnormal{q}^{\mathnormal{i}} \mathnormal{X})\end{math}{ }annihilates{ }the{ }lift{ }at
\begin{math}\mathnormal{X} = (\mathnormal{A}_{\mathnormal{w}} \mathnormal{q}^{\mathnormal{n}-\mathnormal{r}'-1})^{-1}\end{math},{ }where{ }\begin{math}\mathnormal{r}'\end{math}{ }is{ }the{ }source{ }rank.
For{ }an{ }orthogonal{ }vector{ }with{ }zero{ }descent{ }the{ }compact{ }dual-pair
decomposition [\bref{52}, (3.9)] extends the vanishing from the generating
harmonic{ }to{ }its{ }real{ }polynomial{ }module.{ }At{ }a{ }marked{ }place{ }the{ }good
chart{ }has{ }a{ }single{ }compact{ }orbit{ }after{ }right{ }multiplication{ }by{ }the
inverse{ }marked{ }block.{ }In{ }the{ }other{ }chart{ }an{ }integral{ }annihilating
row{ }\begin{math}\mathnormal{l} = (\mathnormal{l}_{0},\mathnormal{l}_{1})\end{math}{ }with{ }\begin{math}\bar{\mathnormal{l}}_{0}\neq0\end{math}{ }gives{ }stabilizers
\begin{math}\mathnormal{I}+\mathnormal{I}_{\mathrm{mk}}\mathnormal{u} \mathnormal{l}\end{math}.{ }Their{ }determinants{ }reduce{ }to{ }\begin{math}1+\mathnormal{l}_{0}\mathnormal{u}\end{math}.
The{ }reflection-sum{ }vanishing{ }at{ }old{ }places{ }and{ }nontrivial
character{ }at{ }new{ }places{ }force{ }the{ }corresponding{ }box{ }pairing{ }to{ }vanish.

To{ }see{ }the{ }role{ }of{ }the{ }rank{ }gap,{ }raise{ }the{ }source{ }by{ }\begin{math}\mathnormal{j}'\end{math}{ }hyperbolic
planes{ }and{ }put{ }\begin{math}\mathnormal{m}' = \mathnormal{r}'+2\mathnormal{j}'\end{math},{ }\begin{math}\mathnormal{e} = \mathnormal{n}-\mathnormal{m}'\end{math}.{ }The{ }lower{ }zero-slice{ }integral
vanishes{ }inductively.{ }Averaging{ }along{ }short{ }isotropic{ }shifts{ }gives{ }a
bounded{ }remainder{ }if{ }the{ }height{ }estimate{ }applies,{ }since{ }each{ }difference
gains{ }one{ }inverse{ }height.{ }The{ }vacuum{ }Hecke{ }relation{ }of{ }D.10.2
then{ }has{ }factors{ }\begin{math}1-\mathnormal{q}^{\mathnormal{i}}\alpha \mathnormal{X}\end{math}{ }for{ }\begin{math}\mathnormal{i} < \mathnormal{e}\end{math}{ }with
\begin{math}\mathnormal{q}^{\mathnormal{e}}|\alpha \mathnormal{X}| = \mathnormal{q}^{1-\mathnormal{j}'}\leq1\end{math}.{ }Its{ }remaining{ }argument{ }satisfies
\begin{math}\mathnormal{q}^{\mathnormal{m}'+1}|\mathnormal{X}'| = \mathnormal{q}^{(2\mathnormal{r}'+2\mathnormal{j}'+4-\mathnormal{n})/2}\leq1\end{math}{ }for{ }\begin{math}\mathnormal{j}'\leq \mathnormal{b}_{\mathrm{fix}}\end{math}
and{ }\begin{math}\mathnormal{n} > 2\mathnormal{r}'+2\mathnormal{b}_{\mathrm{fix}}+3\end{math}.{ }The{ }nonidentity{ }operator{ }has{ }sup{ }norm
at{ }most
\begin{displaymath}
 \prod_{\mathnormal{i} < \mathnormal{m}'}(1+\mathnormal{q}^{\mathnormal{i}}|\mathnormal{X}'|)-1 \leq \mathnormal{e}^{1/\mathnormal{q}}-1 < 1 .
\end{displaymath}
This{ }proves{ }vanishing{ }on{ }bounded{ }inputs.{ }Taking{ }the{ }central{ }Fourier
coefficient{ }of{ }Gram{ }matrix{ }\begin{math}\mathnormal{I}_{\mathnormal{b}_{\mathrm{fix}}}\end{math}{ }selects{ }one{ }rational{ }orbit
by{ }Witt{ }extension.{ }The{ }corresponding{ }period{ }on{ }integral{ }frames{ }is
continuous{ }on{ }a{ }compact{ }image.{ }If{ }all{ }the{ }modulated{ }coefficients{ }vanish,
the{ }additive{ }characters{ }separate{ }the{ }observed{ }coordinates,{ }so
Stone-Weierstrass{ }gives{ }zero{ }there{ }with{ }respect{ }to{ }the{ }positive{ }Gaussian
measure.{ }The{ }standard{ }frame{ }belongs{ }to{ }its{ }support.{ }Together{ }with{ }the{ }off-level{ }vacuum{ }and{ }reflection{ }identities{ }proved{ }in{ }Calculation~D.12,{ }this{ }establishes{ }the
last{ }extraction.{ }The{ }two{ }gaps{ }are
\begin{math}2\mathnormal{r}+2(\mathnormal{r}+9\mathnormal{m}+1)+3 < 6\mathnormal{r}\end{math}{ }and{ }\begin{math}45 < 2\mathnormal{z}_{\mathnormal{p}}\end{math}.

Put{ }\begin{math}\mathnormal{L}_{\psi} = \mathnormal{u}_{\psi} \mathnormal{U}_{\mathnormal{j}}\end{math},{ }\begin{math}\mathnormal{K}_{\psi} = \mathnormal{k}_{\mathnormal{j}}\mathnormal{P}_{\mathnormal{L}_{\psi}}\mathnormal{G}_{\psi} \mathnormal{G}_{\psi}^{*}|_{\mathnormal{L}_{\psi}}\end{math}
and{ }\begin{math}\mathnormal{d}_{\mathnormal{j}}(\psi) = \det \mathnormal{K}_{\psi}\end{math}.{ }The{ }common{ }adjoint{ }implies{ }\begin{math}\mathnormal{u}_{\psi}\end{math}{ }is
injective{ }and{ }\begin{math}\mathnormal{G}_{\psi}^{*}\end{math}{ }injective{ }on{ }\begin{math}\mathnormal{L}_{\psi}\end{math}.{ }Taking{ }the{ }determinant
of{ }\begin{math}\mathnormal{u}_{\psi}^{*}\mathnormal{K}_{\psi} \mathnormal{u}_{\psi} = \mathnormal{k}_{\mathnormal{j}}|\gamma_{\psi}|^{2} AA^{*}\end{math}{ }gives
\begin{displaymath}
 \frac{\lambda_{\mathnormal{j}}(1)}{\lambda_{\mathnormal{j}}(\psi)}
 = \frac{\mathnormal{d}_{\mathnormal{j}}(\psi)}{\mathnormal{d}_{\mathnormal{j}}(1)}
   \left(\frac{\Gamma_{\mathnormal{j}}(1)}{\Gamma_{\mathnormal{j}}(\psi)}\right)^{\mathnormal{R}} .
\end{displaymath}
We{ }give{ }the{ }coefficientwise{ }contraction{ }argument{ }explicitly.
Fix{ }one{ }eligible{ }\begin{math}\mathnormal{w}\end{math},{ }write{ }\begin{math}\mathnormal{H} = \mathnormal{H}_{\mathnormal{w}}\end{math}{ }and
\begin{math}\mathcal{P} =\operatorname{im}\mathnormal{e}_{0} \cap \ker \mathnormal{H}\end{math}.
The{ }rectangular{ }identity{ }and{ }the{ }selected{ }finite{ }type{ }give
\begin{math}\mathnormal{L}_{1} \subset \mathcal{P}\end{math}.{ }The{ }matrices{ }for{ }the{ }finite{ }right{ }action
have{ }their{ }coefficients{ }in{ }the{ }compositum{ }of{ }the{ }abelian{ }CM{ }field
\begin{math}\mathnormal{E}\end{math}{ }with{ }the{ }cyclotomic{ }field{ }of{ }the{ }finite{ }level{ }characters.
They{ }use{ }rational{ }class{ }masses{ }and{ }the{ }rational{ }Weyl{ }Gram{ }forms.
An{ }automorphism{ }\begin{math}\sigma\end{math}{ }commutes{ }with{ }conjugation{ }on{ }this
coefficient{ }field,{ }so{ }the{ }transformed{ }finite{ }action{ }is{ }still
unitary.{ }Character{ }orthogonality{ }therefore{ }makes{ }\begin{math}\sigma(\mathnormal{e}_{0})\end{math}
a{ }self-adjoint{ }idempotent.

The{ }unramified{ }split{ }spherical{ }Hecke{ }algebra{ }is{ }commutative{ }and
closed{ }under{ }adjoints:{ }the{ }adjoint{ }of{ }a{ }double{ }coset{ }is{ }its{ }inverse
with{ }conjugated{ }coefficient.{ }This{ }remains{ }true{ }after{ }applying
\begin{math}\sigma\end{math}{ }to{ }the{ }coefficient{ }matrices.{ }Hence{ }\begin{math}\sigma(\mathnormal{H})\end{math}{ }is{ }normal,
including{ }when{ }\begin{math}\sigma(\xi_{\mathnormal{w}})\end{math}{ }is{ }not{ }real,{ }and{ }it{ }commutes{ }with
\begin{math}\sigma(\mathnormal{e}_{0})\end{math}.{ }In{ }the{ }finite{ }dimensional{ }class{ }space,
\begin{displaymath}
 \sigma(\ker \mathnormal{e}_{0}+\operatorname{im}\mathnormal{H})
 = \ker\sigma(\mathnormal{e}_{0})+\operatorname{im}\sigma(\mathnormal{H})
 = (\operatorname{im}\sigma(\mathnormal{e}_{0}) \cap \ker\sigma(\mathnormal{H}))^{\perp} .
\end{displaymath}
If{ }\begin{math}\mathnormal{y}\end{math}{ }is{ }tested,{ }the{ }original{ }orthogonal{ }decomposition
\begin{math}\mathcal{P} = \mathnormal{L}_{1} \oplus (\mathcal{P} \cap \mathnormal{L}_{1}^{\perp})\end{math}{ }gives
\begin{math}\mathnormal{y} = \mathnormal{P}_{\mathnormal{L}_{1}}\mathnormal{y}+\mathnormal{r}\end{math}{ }with{ }\begin{math}\mathnormal{r} \in \ker \mathnormal{e}_{0}+\operatorname{im}\mathnormal{H}\end{math}.
After{ }\begin{math}\sigma\end{math},{ }the{ }first{ }summand{ }lies{ }in
\begin{math}\operatorname{im}\sigma(\mathnormal{e}_{0}) \cap \ker\sigma(\mathnormal{H})\end{math}{ }and{ }the{ }second
in{ }its{ }perpendicular.{ }Pythagoras{ }proves
\begin{displaymath}
 \|(\mathnormal{P}_{\mathnormal{L}_{1}}\mathnormal{y})^{\sigma}\|^{2} \leq \|\mathnormal{y}^{\sigma}\|^{2}.
\end{displaymath}
This{ }uses{ }no{ }algebraicity{ }assertion{ }about{ }\begin{math}\mathnormal{L}_{1}\end{math},{ }its{ }periods{ }or
the{ }compressed{ }determinant.{ }If{ }\begin{math}\mathnormal{K}_{1} \mathnormal{z} = \mu \mathnormal{z}\end{math},{ }set
\begin{math}\xi = \mathnormal{G}_{1}^{*} \mathnormal{z}\neq0\end{math}{ }and{ }choose
\begin{math}\xi'\end{math}{ }with{ }\begin{math}(\xi')^{\sigma^{\#}} = \xi^{\sigma}\end{math}.{ }Rational{ }Gram{ }entries{ }give
\begin{displaymath}
 \sigma(\mu)\|\xi^{\sigma}\|^{2}
 = \mathnormal{k}_{\mathnormal{j}}\langle(\mathnormal{G}_{1}\xi')^{\sigma^{\#}},(\mathnormal{P}_{\mathnormal{L}_{1}}\mathnormal{G}_{1}\xi)^{\sigma}\rangle .
\end{displaymath}
Cauchy-Schwarz{ }and{ }the{ }two{ }table{ }bounds{ }now{ }give
\begin{math}|\sigma(\mathnormal{d}_{\mathnormal{j}}(1))|\leq \mathnormal{e}^{2RrB_{0}}\end{math}.{ }Bounded{ }conjugates{ }imply{ }algebraicity,
since{ }a{ }transcendental{ }member{ }of{ }a{ }transcendence{ }basis{ }could{ }be{ }sent
to{ }arbitrary{ }positive{ }integral{ }multiples.{ }Hence
\begin{math}\mathnormal{D}_{0} = \prod_{\mathnormal{j}} \mathnormal{d}_{\mathnormal{j}}(1)\neq0\end{math}{ }has{ }\begin{math}\log|\sigma \mathnormal{D}_{0}|\leq2RrmB_{0}\end{math}.

\arithmeticsubsection{Rank-one local tests and the rank-one sign pairing}

Write{ }\begin{math}\omega_{\ell} = (1-\chi_{\mathnormal{d}}(\ell))/2\end{math}{ }and
\begin{displaymath}
 \mathnormal{P}_{\ell} = \sum_{\sigma}\omega_{\ell}
  \sum_{\substack{\mathnormal{e}\geq1\\ \mathnormal{e}\ {\mathrm{odd}}\ {\mathrm{or}}\ \ell = \mathnormal{d}}}
       (\mathnormal{w}_{\sigma}/\ell^{\mathnormal{e}}-\mathnormal{w}_{[-\ell^{\mathnormal{e}}]\sigma})_{+} .
\end{displaymath}
At{ }a{ }prime{ }power{ }put{ }\begin{math}\mathnormal{c} = \chi_{\mathnormal{d}}(\ell)\end{math}.{ }The{ }multiplier{ }in{ }the
original{ }sum{ }is{ }\begin{math}1-\mathnormal{c}^{\mathnormal{e}}\end{math}.{ }For{ }\begin{math}\mathnormal{c} = 1\end{math}{ }all{ }these{ }multipliers{ }vanish.
For{ }\begin{math}\mathnormal{c} = -1\end{math}{ }they{ }are{ }two{ }at{ }odd{ }exponents{ }and{ }zero{ }at{ }even{ }exponents.
For{ }\begin{math}\mathnormal{c} = 0\end{math},{ }precisely{ }the{ }prime{ }\begin{math}\mathnormal{d}\end{math},{ }every{ }exponent{ }contributes{ }one.
The{ }weights{ }are{ }those{ }of{ }D.2{ }before{ }rounding.{ }In{ }particular
\begin{math}1 \leq \mathnormal{w}_{\sigma} \leq \mathnormal{a}\end{math},{ }so{ }a{ }positive{ }term{ }has{ }\begin{math}\ell^{\mathnormal{e}} < \mathnormal{a}\end{math}.
There{ }are{ }only{ }finitely{ }many{ }terms,{ }including{ }the{ }contributions{ }at
primes{ }dividing{ }\begin{math}\mathnormal{M}\end{math},{ }where{ }the{ }stipulated{ }action{ }is{ }the{ }identity.
Regrouping{ }by{ }the{ }unique{ }prime{ }base{ }and{ }using
\begin{math}\Lambda(\ell^{\mathnormal{e}}) = \log\ell\end{math}{ }gives{ }the{ }exact{ }identity
\[
                  \NumberedFormula{2\sum_{\ell} \mathnormal{P}_{\ell}\log\ell
                = \sum_{\sigma} \mathcal{W}(\mathnormal{w}_{\sigma},\sigma).}\tag{D.45}
\]

For{ }a{ }sharp{ }pair{ }write{ }\begin{math}\mathnormal{n}_{\sigma} = \mathnormal{c}_{\mathnormal{p}}(\sigma)-\mathnormal{z}_{\mathnormal{p}} \in
[\mathnormal{w}_{\sigma},\mathnormal{w}_{\sigma}+\mathnormal{x}^{42}]\end{math},{ }\begin{math}\mathnormal{c}_{*} = \lceil60\mathnormal{b}/\kappa\rceil\end{math},
\begin{math}\mathnormal{n}_{\sigma}^{-} = (\mathnormal{n}_{\sigma}-\mathnormal{c}_{*})_{+}\end{math}{ }and
\begin{math}\mathnormal{D}_{\sigma} = (\prod_{\mathnormal{h} = 1}^{\mathnormal{c}_{*}}(\mathnormal{n}_{\sigma}^{-}+\mathnormal{h}))^{2}\end{math}.
For{ }inert{ }\begin{math}\ell \leq \kappa\end{math}{ }join{ }thick{ }indices{ }\begin{math}\sigma\end{math}{ }to
\begin{math}[-\ell^{\mathnormal{i}}]\sigma\end{math}{ }for{ }odd{ }\begin{math}\mathnormal{i} < \mathnormal{s}\end{math}{ }if{ }the{ }latter{ }is{ }thick.{ }Two
outgoing,{ }incoming{ }or{ }consecutive{ }edges{ }give{ }a{ }forbidden{ }triple
with{ }exponents{ }at{ }most{ }\begin{math}2\mathnormal{s}\end{math}{ }in{ }the{ }spacing{ }lemma.{ }These{ }edges{ }are
therefore{ }disjoint.{ }Set{ }\begin{math}\mathnormal{y}_{\sigma} = \lfloor \mathnormal{n}_{\sigma}/\ell^{\mathnormal{i}}\rfloor\end{math}
on{ }an{ }outgoing{ }edge{ }and{ }zero{ }elsewhere.{ }Incoming{ }costs{ }are{ }at{ }most
\begin{math}(\mathnormal{a}/\mathnormal{x}+\mathnormal{x}^{42})/\ell \leq \mathnormal{a}/\mathnormal{x}\end{math}.{ }At{ }\begin{math}\mathnormal{d}\end{math}{ }there{ }are{ }no{ }such{ }edges{ }by{ }the
congruence{ }on{ }\begin{math}\mathnormal{d}\end{math}.{ }Writing{ }\begin{math}\rho_{\ell} = 1/(\ell^{2}-1)\end{math}{ }at{ }inert{ }primes
and{ }\begin{math}1/(2(\ell-1))\end{math}{ }at{ }\begin{math}\mathnormal{d}\end{math},{ }the{ }sum{ }of{ }the{ }live{ }geometric{ }weights
is{ }\begin{math}1/(\ell-1)-\rho_{\ell}\end{math}.{ }Replacing{ }the{ }geometric{ }terms{ }by{ }the{ }ramps
costs{ }at{ }most{ }\begin{math}2sa/\mathnormal{x}_{1}+1+4\mathnormal{b}/2^{\mathnormal{s}}\end{math}{ }per{ }row{ }besides{ }\begin{math}\mathnormal{y}_{\sigma}\end{math}.
This{ }cost{ }plus{ }\begin{math}4\mathnormal{b}_{2}\end{math}{ }is{ }at{ }most{ }\begin{math}\lfloor \mathnormal{c}_{*}/\ell\rfloor\end{math}
since{ }\begin{math}2^{\mathnormal{s}} \geq \mathnormal{x}^{12}\end{math}{ }and{ }\begin{math}\mathnormal{x}_{1}\end{math}{ }exceeds{ }every{ }fixed{ }power.
The{ }consecutive{ }factors{ }contain{ }\begin{math}\mathnormal{c}_{*}!\end{math},{ }giving{ }the{ }small-prime{ }factorial{ }divisibility{ }of{ }Calculation~D.10.6.

For{ }inert{ }\begin{math}\ell > \kappa\end{math}{ }take
\begin{math}\mathnormal{q}_{\sigma} = \lfloor \mathnormal{n}_{\sigma}^{-}/\ell\rfloor\end{math}{ }and
\begin{math}\mathnormal{y}_{\sigma} = \min(\mathnormal{q}_{\sigma},\mathnormal{n}_{[-\ell]\sigma})\end{math}.{ }Since{ }\begin{math}\mathnormal{q}_{\sigma} < \mathnormal{c}_{*}\end{math}
the{ }incoming{ }and{ }outgoing{ }degrees{ }fit.{ }Also{ }\begin{math}\mathnormal{n}_{\sigma}^{-} \leq \mathnormal{w}_{\sigma}\end{math},
so{ }\begin{math}\sum(\mathnormal{q}_{\sigma}-\mathnormal{y}_{\sigma}) \leq \mathnormal{P}_{\ell}\end{math}.
The{ }two{ }copies{ }of{ }the{ }consecutive{ }product{ }absorb{ }respectively
\begin{math}\mathnormal{n}_{\sigma}!/\mathnormal{n}_{\sigma}^{-}!\end{math}{ }and{ }\begin{math}\mathnormal{q}_{\sigma}!\end{math}.{ }Legendre's{ }formula{ }proves
\begin{math}\mathnormal{v}_{\ell}(\prod \mathnormal{n}_{\sigma}!)-\sum \mathnormal{y}_{\sigma} \leq \mathnormal{P}_{\ell}+\sum \mathnormal{v}_{\ell}(\mathnormal{D}_{\sigma})\end{math}.

The{ }passage{ }to{ }the{ }twelve{ }coefficient{ }factors{ }derived{ }in{ }D.12.6{ }uses{ }the
height-one formal module [\bref{31}] and the integral Lubin-Tate character
[\bref{84}]. Its period has valuation \begin{math}1/(\ell-1)-1/(\mathnormal{e}_{\lambda}(\mathnormal{q}_{\lambda}-1))\end{math}.
Taking{ }the{ }derivative{ }of{ }order{ }\begin{math}\mathnormal{k}\end{math}{ }in{ }the{ }normalized{ }logarithmic{ }chart
forces{ }some{ }integral{ }monomial{ }to{ }attain{ }at{ }least{ }the{ }norm{ }of{ }that{ }period
to{ }power{ }\begin{math}\mathnormal{k}\end{math}.{ }In{ }several{ }variables{ }the{ }multinomial{ }factor{ }introduces
the{ }reciprocal{ }product{ }of{ }factorials.{ }Let{ }\begin{math}\mathnormal{N}(\alpha)\end{math}{ }be{ }the{ }maximal
coefficient{ }norm{ }of{ }a{ }chart{ }monomial{ }times{ }the{ }frame{ }product{ }\begin{math}\Theta\end{math}.
Writing{ }\begin{math}-2\end{math}{ }as{ }four{ }squares{ }over{ }\begin{math}\mathbb{Z}_{\ell}\end{math}{ }by{ }compactness{ }and
applying{ }the{ }marked{ }isogeny{ }identity{ }makes
\begin{math}\Theta^{2}\prod_{\mathnormal{i} = 1}^{4}\Theta(\mathnormal{t}_{\mathnormal{i}} \mathnormal{Z})\end{math}{ }an{ }integral{ }unit.
Consequently{ }\begin{math}\Theta^{-1}\end{math}{ }costs{ }five{ }maxima{ }under{ }coefficient{ }convolution,
and{ }the{ }residual{ }derivative{ }costs{ }six{ }including{ }its{ }own{ }\begin{math}\Theta\end{math}.

The{ }other{ }six{ }factors{ }require{ }the{ }inert{ }germ
\begin{math}\mathnormal{F}(\mathnormal{Z}) = \Theta(\pi \mathnormal{Z}) = \exp(\lambda\Psi(\mathnormal{Z}))\mathnormal{V}(\mathnormal{Z})\end{math}{ }of{ }D.12.6.{ }For
\begin{math}\mathnormal{A} = \sum\ell^{\mathnormal{i}_{\sigma}}\mathnormal{y}_{\sigma} \mathnormal{e}_{\sigma}\end{math}{ }and
\begin{math}\mathnormal{B} = \sum \mathnormal{y}_{\sigma} \mathnormal{e}_{[-\ell^{\mathnormal{i}_{\sigma}}]\sigma}\end{math}{ }on{ }active{ }rows,
the{ }reduction{ }of{ }\begin{math}\lambda^{-|\mathnormal{B}|}\mathnormal{F}^{-1}\partial^{\mathnormal{B}} \mathnormal{F}\end{math}{ }is{ }a{ }product{ }of
first{ }partials{ }of{ }\begin{math}\Psi\end{math}.{ }The{ }trace-frame{ }Frobenius{ }congruence{ }of{ }Calculation~D.6.7{ }and{ }the
absence{ }of{ }a{ }shorter{ }collision{ }give{ }a{ }unique{ }lowest{ }term{ }at{ }\begin{math}\mathnormal{A}\end{math},
with{ }nonzero{ }coefficient.{ }Taking{ }a{ }maximal{ }summand{ }and{ }undoing{ }the
scaling{ }yields{ }exponent
\begin{math}(1-1/(\ell-1))|\mathnormal{B}|+\rho_{\ell}|\mathnormal{A}+\mathnormal{B}|+\mathnormal{v}_{\ell}(\mathnormal{B}!)\end{math}.
For{ }small{ }primes{ }the{ }residual{ }derivative{ }and{ }the{ }two{ }factorial
digit-sum{ }losses{ }\begin{math}\leq4fb_{2}\end{math}{ }give{ }(D.50){ }by{ }the{ }small-prime{ }factorial{ }divisibility{ }of{ }Calculation~D.10.6.{ }For{ }large{ }inert
primes{ }\begin{math}\rho_{\ell}|\mathnormal{A}+\mathnormal{B}| = |\mathnormal{B}|/(\ell-1)\end{math},{ }and{ }the{ }residual{ }linear{ }frame
is{ }a{ }unit,{ }so{ }the{ }large-inert{ }linear-term{ }unit{ }bound{ }suffices.{ }At{ }split{ }primes{ }the{ }derivative{ }alone
gives{ }the{ }factorial{ }exponent.{ }These{ }deductions{ }use{ }the{ }specified{ }CM
chart, its unit frame and germ, which do not follow from [\bref{84}] alone.

For{ }the{ }resulting{ }section{ }\begin{math}\mathnormal{U}\end{math}{ }of{ }the{ }twelve-column{ }lattice{ }let
\begin{math}\mathnormal{L}_{\alpha}\end{math}{ }extract{ }the{ }Taylor{ }coefficient.{ }The{ }shift{ }quotient{ }has{ }order
\begin{math}\mathnormal{g}^{24\mathnormal{f}}\end{math}{ }and{ }acts{ }projectively{ }and{ }irreducibly{ }in{ }dimension{ }\begin{math}\mathnormal{g}^{12\mathnormal{f}}\end{math}.
Averaging{ }\begin{math}\mathnormal{v} \mapsto \mathnormal{L}_{\alpha}(\mathnormal{v})\mathnormal{U}\end{math}{ }by{ }conjugation{ }gives{ }its{ }trace
divided{ }by{ }the{ }dimension.{ }Evaluating{ }at{ }the{ }fixed{ }vacuum{ }value{ }\begin{math}\mathnormal{u}_{0}\neq0\end{math}
and{ }expanding{ }shifts{ }into{ }residue{ }indicators{ }with{ }unit{ }phases{ }yields
a{ }coefficient{ }\begin{math}\mathnormal{s}_{\alpha}(1)\end{math},{ }including{ }factorials,{ }with
\begin{displaymath}
 |\mathnormal{a}(\mathnormal{s}_{\alpha}(1)/\mathnormal{t}_{\mathnormal{p}})|_{\ell} \geq \ell^{-\mathnormal{P}_{\ell}},
 \qquad \mathnormal{t}_{\mathnormal{p}} = \mathnormal{g}^{24\mathnormal{f}}\mathnormal{u}_{0}\prod_{\sigma} \mathnormal{D}_{\sigma} .
\end{displaymath}
This{ }uses{ }integrality{ }of{ }all{ }shifted{ }values{ }of{ }\begin{math}\mathnormal{U}\end{math}{ }from{ }the{ }torsion
estimate.{ }The{ }bound{ }\begin{math}\log|\sigma \mathnormal{t}_{\mathnormal{p}}|\leq fmb/\kappa\end{math}{ }follows{ }from
\begin{math}24\mathnormal{f}\log \mathnormal{g}+2fc_{*}\log(3\mathnormal{b})+\mathnormal{O}_{\mathnormal{d}}(\mathnormal{N}_{1}^{2})\end{math}{ }and{ }\begin{math}\log \mathnormal{b} = \mathnormal{o}(\mathnormal{m})\end{math}.

On{ }the{ }source{ }class{ }group{ }of{ }order{ }\begin{math}\mathnormal{h}_{1}\end{math},{ }Fourier{ }coefficients{ }\begin{math}\mathnormal{B}_{\chi}\end{math}
with{ }factor{ }\begin{math}1/\mathnormal{h}_{1}\end{math}{ }sum{ }to{ }\begin{math}\mathnormal{s}_{\alpha}(1)\end{math},{ }so{ }one{ }retains{ }its{ }norm{ }even{ }at
\begin{math}\ell \mid \mathnormal{h}_{1}\end{math}.{ }Decompose{ }\begin{math}2\mathnormal{z}_{\mathnormal{p}} = 12+4+4+(2\mathnormal{z}_{\mathnormal{p}}-20)\end{math}.{ }The{ }one-row
polynomial{ }contributes{ }\begin{math}\prod \mathnormal{n}_{\sigma}!/\prod\alpha_{\sigma \mathnormal{i}}!\end{math}.
The{ }three{ }flat{ }class{ }sums{ }contribute{ }\begin{math}\mathnormal{h}_{1}^{-3}\end{math}{ }and{ }summing{ }over{ }the
source{ }recovers{ }one{ }\begin{math}\mathnormal{h}_{1}\end{math}.{ }With{ }the{ }flat{ }algebraic{ }parts{ }of{ }D.12.7{ }this
gives
\begin{displaymath}
 \mathnormal{h}_{1}^{2}\langle\Xi,\mathnormal{F}_{\psi}\rangle/\rho_{\mathnormal{q}_{2}}(\psi)
 = \mathnormal{A}_{\chi/\nu} \mathnormal{B}'_{\nu} \mathnormal{A}_{2}(1) \mathnormal{B}_{\chi} .
\end{displaymath}
Choose{ }\begin{math}\mathnormal{V}_{jp}\end{math}{ }as{ }a{ }fixed{ }\begin{math}|\mathcal{X}|\end{math}-th{ }root{ }of
\begin{math}\prod_{\nu \in \mathcal{X}} \mathnormal{t}_{\mathnormal{p}} \mathnormal{A}_{2}(1)\mathnormal{A}_{\nu} \mathnormal{B}'_{\nu}\end{math}.
The{ }substitution{ }\begin{math}\nu \mapsto \chi/\nu\end{math}{ }permutes{ }the{ }group,{ }so{ }the
largest{ }norm{ }dominates{ }the{ }geometric{ }mean.{ }Use{ }this{ }independently
at{ }\begin{math}\mathnormal{a} = \jmath\end{math}{ }and{ }\begin{math}\mathnormal{a} = \jmath \mathnormal{c}\end{math}{ }for{ }the{ }same{ }\begin{math}\psi\end{math}.{ }With
\begin{math}\mathnormal{J}_{jp} = \mathnormal{h}_{1}\langle\Xi_{\jmath},\mathnormal{P}_{\mathbb{C} \mathnormal{F}_{\psi}}\Xi_{\jmath \mathnormal{c}}\rangle\end{math}
the{ }two{ }inequalities{ }multiply{ }to
\begin{displaymath}
 \left|\jmath\left(\frac{\mathnormal{V}_{jp}\bar{\mathnormal{V}}_{jp}\rho_{\mathnormal{q}_{2}}(\psi)^{2}}
 {\mathnormal{h}_{1}^{3}\|\mathnormal{F}_{\psi}\|^{2}}\right)\right|_{\ell}
 \leq \ell^{2\mathnormal{P}_{\ell}}|\jmath \mathnormal{J}_{jp}|_{\ell} .
\end{displaymath}
In{ }particular{ }\begin{math}\mathnormal{J}_{jp}\neq0\end{math}.{ }Multiply{ }by{ }\begin{math}\mathnormal{h}_{1}^{3} \mathnormal{I}_{jp}\end{math}{ }integral,
the{ }conductor{ }unit,{ }and{ }\begin{math}\rho_{\mathnormal{q}_{2}}^{-2}\end{math}.{ }With
\begin{math}\mathnormal{A}_{jp} = \mathnormal{I}_{jp}\mathnormal{V}_{jp}\bar{\mathnormal{V}}_{jp}/\|\mathnormal{F}_{1}\|^{2}\end{math}{ }and{ }local{ }inverse-ratio
allowance{ }\begin{math}\mathnormal{v}_{\ell}\end{math},{ }this{ }proves{ }the{ }desired{ }sign{ }and{ }factor
\begin{displaymath}
 \log|\jmath(\mathnormal{A}_{jp}/\rho_{\mathnormal{p}}(\psi))|_{\ell}
 \leq \log|\jmath \mathnormal{J}_{jp}|_{\ell}+2\mathnormal{P}_{\ell}\log\ell+2\mathnormal{v}_{\ell} .
\end{displaymath}
At{ }infinity{ }the{ }common{ }mixed{ }normalization{ }of{ }the{ }flat{ }and{ }main
norms{ }in{ }the{ }rank-one{ }comparison{ }cancels.{ }The{ }two{ }logarithmic{ }Hecke{ }terms{ }cost
at{ }most{ }\begin{math}8\mathnormal{f}\end{math},{ }and{ }the{ }dimension{ }is{ }in{ }the{ }denominator.{ }Thus
\begin{math}\log|\sigma(\mathnormal{I}_{jp}/\|\mathnormal{F}_{1}\|^{2})|\leq \log \mathnormal{D}_{\mathrm{flat}}+8\mathnormal{f}-\sum \mathnormal{S}(\mathnormal{n}_{\tau})
\leq \mathnormal{B}_{0}-\mathnormal{S}_{0}\end{math},{ }where{ }\begin{math}\mathnormal{S}_{0} = \sum \mathnormal{S}(\mathnormal{w}_{0}(\tau))\end{math}.{ }With
\begin{math}\log|\sigma \mathnormal{V}_{jp}|\leq \mathnormal{B}_{0}\end{math}{ }this{ }gives{ }\begin{math}3\mathnormal{B}_{0}-\mathnormal{S}_{0}\end{math}{ }for{ }\begin{math}\mathnormal{A}_{jp}\end{math}.

\arithmeticsubsection{The weighted chain and the last level index}

Let{ }\begin{math}\mathnormal{a}_{\mathnormal{i},\mathnormal{n}}\end{math}{ }be{ }the{ }upward{ }arrows{ }and{ }\begin{math}\mathnormal{d}_{\mathnormal{i},\mathnormal{n}}\end{math}{ }the{ }descents{ }from
\begin{math}(\mathnormal{i},\mathnormal{n}+1)\end{math}{ }to{ }\begin{math}(\mathnormal{i}+1,\mathnormal{n})\end{math},{ }with{ }\begin{math}\mathnormal{M}_{\mathnormal{i},0} = \mathnormal{I}\end{math}{ }and
\begin{math}\mathnormal{M}_{\mathnormal{i},\mathnormal{n}+1} = \mathnormal{q}_{\mathnormal{n}} \mathnormal{a}_{\mathnormal{i},\mathnormal{n}}\mathnormal{M}_{\mathnormal{i},\mathnormal{n}}\end{math}.{ }At{ }the{ }base{ }\begin{math}\mathnormal{d}_{\mathnormal{i},0}\mathnormal{a}_{\mathnormal{i},0}\mathnormal{e}_{\mathnormal{i}} = \mathnormal{e}_{\mathnormal{i}+1}\mathnormal{B}_{\mathnormal{i}}\end{math}
for{ }the{ }identified{ }inclusions{ }\begin{math}\mathnormal{e}_{\mathnormal{i}}\end{math}.{ }With{ }the{ }forward{ }exchange
multiplier{ }denoted{ }by{ }\begin{math}1/\bar{\mathnormal{s}}_{\mathnormal{i},\mathnormal{n}}\end{math}{ }the{ }two{ }required{ }laws{ }are
\begin{displaymath}\begin{aligned}
 \mathnormal{q}_{\mathnormal{n}} \mathnormal{a}_{\mathnormal{i}+1,\mathnormal{n}}\mathnormal{d}_{\mathnormal{i},\mathnormal{n}}
 &= (\mathnormal{q}_{\mathnormal{n}+2}/\bar{\mathnormal{s}}_{\mathnormal{i},\mathnormal{n}})\mathnormal{d}_{\mathnormal{i},\mathnormal{n}+1}\mathnormal{a}_{\mathnormal{i},\mathnormal{n}+1},\\
 \langle \mathnormal{d}_{\mathnormal{i},\mathnormal{n}}\mathnormal{a}_{\mathnormal{i},\mathnormal{n}+1}^{*}\mathnormal{x},\mathnormal{y}\rangle
 &= \mathnormal{t}_{\mathnormal{i},\mathnormal{n}}\langle \mathnormal{d}_{\mathnormal{i},\mathnormal{n}+1}\mathnormal{x},\mathnormal{a}_{\mathnormal{i}+1,\mathnormal{n}}\mathnormal{y}\rangle .
\end{aligned}\end{displaymath}
Before{ }nonvanishing{ }is{ }known,{ }interpret{ }the{ }first{ }coefficient{ }as{ }the
actual{ }period{ }multiplier,{ }possibly{ }zero.{ }The{ }forward{ }excess{ }is{ }\begin{math}\mathnormal{t}-\mathnormal{z}\end{math}.
The{ }reverse{ }exchange{ }in{ }\begin{math}\mathnormal{V}\end{math}{ }has{ }zero{ }excess.{ }To{ }compute{ }its
contribution,{ }reverse{ }a{ }point{ }indicator{ }in{ }\begin{math}\mathnormal{N}_{0}\mathnormal{N}_{1}\end{math}{ }variables.{ }The
result{ }is{ }a{ }scalar{ }times{ }a{ }character,{ }and{ }the{ }coset{ }norm{ }gives
\begin{math}|\mathnormal{D}|^{-\mathnormal{N}_{0}\mathnormal{N}_{1}}\end{math}{ }for{ }the{ }squared{ }modulus{ }of{ }the{ }scalar.{ }In{ }the{ }enlarged
test,{ }orthogonality{ }restricts{ }the{ }dual{ }block{ }to{ }zero{ }when{ }we{ }average
over{ }the{ }free{ }block.{ }The{ }remaining{ }corner
sum{ }over{ }\begin{math}\mathrm{GL}_{\mathnormal{t}}\end{math}{ }has{ }squared{ }modulus{ }\begin{math}|\mathnormal{D}|^{\mathnormal{t}^{2}}\end{math}{ }by{ }finite
Parseval,{ }since{ }the{ }determinant{ }transform{ }vanishes{ }at{ }singular{ }matrices
and{ }has{ }constant{ }modulus{ }on{ }invertible{ }ones.{ }Restoring{ }the{ }free{ }block
adds{ }\begin{math}|\mathnormal{D}|^{tN_{0}}\end{math}{ }before{ }squaring.{ }The{ }two{ }reversals{ }thus{ }leave{ }exponent
\begin{math}\mathnormal{N}_{1}(\mathnormal{N}_{2}-\mathnormal{N}_{0})-\mathnormal{t}(\mathnormal{t}+2\mathnormal{N}_{0}) = \mathnormal{t}^{2}\end{math}{ }in{ }\begin{math}|\mathnormal{t}_{\mathnormal{i},\mathnormal{n}}|^{2}\end{math},
where{ }\begin{math}\mathnormal{N}_{\mathnormal{j}} = \mathnormal{N}_{0}+jt\end{math}{ }locally.{ }Together{ }with{ }preservation{ }of{ }the{ }chosen{ }nonzero{ }harmonic{ }lines{ }under{ }real{ }reversal{ }(Calculation~D.12.4),{ }this{ }accounts{ }for{ }the{ }conductor{ }power.

Write{ }\begin{math}\mathnormal{s}_{\mathnormal{i}}^{(\mathnormal{n})},\mathnormal{t}_{\mathnormal{i}}^{(\mathnormal{n})}\end{math}{ }for{ }the{ }first{ }\begin{math}\mathnormal{n}\end{math}{ }products.{ }Iterating{ }each
law,{ }with{ }first-arrow{ }adjunction{ }as{ }the{ }second{ }base{ }case,{ }gives
\begin{displaymath}\begin{aligned}
 \mathnormal{M}_{\mathnormal{i}+1,\mathnormal{n}}\mathnormal{d}_{\mathnormal{i},0}\mathnormal{a}_{\mathnormal{i},0}
 &= \frac{\mathnormal{q}_{\mathnormal{n}+1}}{\mathnormal{q}_{1}\mathnormal{q}_{0}\overline{\mathnormal{s}_{\mathnormal{i}}^{(\mathnormal{n})}}}\,
       \mathnormal{d}_{\mathnormal{i},\mathnormal{n}}\mathnormal{M}_{\mathnormal{i},\mathnormal{n}+1},\\
 \langle \mathnormal{z}',\mathnormal{a}_{\mathnormal{i},\mathnormal{n}}\mathnormal{M}_{\mathnormal{i},\mathnormal{n}}\mathnormal{e}_{\mathnormal{i}} \mathnormal{y}\rangle
 &= \mathnormal{t}_{\mathnormal{i}}^{(\mathnormal{n})}\langle \mathnormal{d}_{\mathnormal{i},\mathnormal{n}}\mathnormal{z}',\mathnormal{M}_{\mathnormal{i}+1,\mathnormal{n}}\mathnormal{e}_{\mathnormal{i}+1}\mathnormal{y}\rangle .
\end{aligned}\end{displaymath}
The{ }first{ }identity{ }follows{ }by{ }multiplication{ }by{ }\begin{math}\mathnormal{q}_{\mathnormal{n}}\mathnormal{a}_{\mathnormal{i}+1,\mathnormal{n}}\end{math}.
Its{ }left{ }side{ }on{ }\begin{math}\mathnormal{e}_{\mathnormal{i}} \mathnormal{y}\end{math}{ }is{ }nonzero{ }for{ }\begin{math}\mathnormal{y}\neq0\end{math}{ }by{ }induction{ }and
injectivity{ }of{ }\begin{math}\mathnormal{B}_{\mathnormal{i}}\end{math}.{ }Thus{ }every{ }forward{ }multiplier{ }used{ }is{ }nonzero
and{ }the{ }next{ }chain{ }injective.{ }Taking{ }\begin{math}\mathnormal{z}' = \mathnormal{a}_{\mathnormal{i},\mathnormal{n}}\mathnormal{M}_{\mathnormal{i},\mathnormal{n}}\mathnormal{e}_{\mathnormal{i}} \mathnormal{y}\end{math}{ }in{ }the
second{ }identity{ }proves{ }nonvanishing{ }of{ }the{ }reverse{ }products.
In{ }the{ }chain{ }Gram{ }pairing{ }these{ }two{ }substitutions{ }give{ }the{ }factor
\begin{math}\mathnormal{q}_{\mathnormal{n}}\mathnormal{q}_{1}\mathnormal{q}_{0} \mathnormal{t}_{\mathnormal{i}}^{(\mathnormal{n})}\mathnormal{s}_{\mathnormal{i}}^{(\mathnormal{n})}/\mathnormal{q}_{\mathnormal{n}+1}\end{math}{ }and{ }replace{ }\begin{math}\mathnormal{x}\end{math}{ }by{ }\begin{math}\mathnormal{B}_{\mathnormal{i}} \mathnormal{x}\end{math}{ }in
the{ }shorter{ }pairing.{ }The{ }conjugation{ }disappears{ }because{ }\begin{math}\mathnormal{x}\end{math}{ }is{ }in
the{ }first{ }slot.{ }Replacing{ }\begin{math}\mathnormal{B}_{\mathnormal{i}}\end{math}{ }by{ }\begin{math}\mathnormal{S}_{\mathnormal{i}}/\mathnormal{q}_{0}\end{math}{ }and{ }multiplying{ }gives
\begin{math}\mathnormal{q}_{0} \mathnormal{q}_{1}^{\mathnormal{m}}/\mathnormal{q}_{\mathnormal{m}}\end{math}{ }times{ }the{ }triangular{ }product{ }of{ }the{ }exchange{ }factors.
Only{ }determinants{ }of{ }products{ }are{ }needed.

For{ }block{ }sizes{ }\begin{math}\mathnormal{r},\mathnormal{t},\ldots,\mathnormal{t}\end{math}{ }the{ }free{ }upper{ }entries{ }number
\begin{math}\mathnormal{e}_{\mathnormal{m}} = mrt+\binom{\mathnormal{m}}{2} \mathnormal{t}^{2}\end{math}.{ }The{ }index{ }at{ }a{ }new{ }place{ }is{ }therefore
\begin{math}\mathnormal{G}_{\mathnormal{r}+mt}/(\mathnormal{G}_{\mathnormal{r}}\mathnormal{G}_{\mathnormal{t}}^{\mathnormal{m}} \mathnormal{q}^{\mathnormal{e}_{\mathnormal{m}}})\end{math}.{ }The{ }product{ }of{ }the{ }local{ }indices{ }is
\begin{displaymath}
 [\mathnormal{K}_{\mathrm{full}}:\mathnormal{J}_{\mathnormal{m}}] = \mathnormal{C}\,{\mathrm{N}}(\mathfrak{Q}_{\vartheta})^{-\mathnormal{e}_{\mathnormal{m}}}
 \Delta_{\vartheta}^{\mathnormal{m}}\frac{\mathnormal{q}_{\mathnormal{m}}}{\mathnormal{q}_{0}\mathnormal{q}_{1}^{\mathnormal{m}}}.
\end{displaymath}
The{ }level{ }and{ }first-arrow{ }factors{ }cancel,{ }leaving
\[
 \NumberedFormula{\mathnormal{Z}_{\vartheta} = |\mathnormal{c}_{\vartheta}|^{\mathnormal{R}}\prod_{\mathnormal{j} = 1}^{\mathnormal{m}}\lambda_{\mathnormal{j}}(\vartheta^{\mathnormal{j}})\neq0,
 \qquad
 \log|\jmath(|\mathnormal{c}_{1}/\mathnormal{c}_{\vartheta}|)|_{\ell} \leq \mathnormal{m}^{2}\mathnormal{t} \mathnormal{v}_{\ell} .}\tag{D.46}
\]
Indeed{ }each{ }forward{ }square{ }costs{ }at{ }most{ }\begin{math}\mathnormal{t}\end{math}{ }squared{ }inverse{ }ratios,
each{ }reverse{ }square{ }only{ }a{ }conductor{ }unit,{ }and{ }there{ }are
\begin{math}\mathnormal{m}(\mathnormal{m}-1)/2\end{math}{ }squares.{ }Dividing{ }the{ }bound{ }for{ }the{ }squared{ }product{ }by
two{ }gives{ }(D.46).{ }Finally{ }set
\begin{math}\mathnormal{K}_{\Gamma} = \prod_{\mathnormal{j},\mathnormal{p}}\mathnormal{A}_{jp}^{2}\end{math}{ }and
\begin{math}\mathnormal{Q}_{\Gamma} = \prod_{\mathnormal{j}}\Gamma_{\mathnormal{j}}(1)/\Gamma_{\mathnormal{j}}(\vartheta^{\mathnormal{j}})\end{math}.
The{ }compressed{ }determinant{ }identity{ }yields
\begin{displaymath}
 \mathnormal{D}_{0} \mathnormal{K}_{\Gamma}^{\mathnormal{R}} \mathnormal{Z}_{1}/\mathnormal{Z}_{\vartheta} =
 |\mathnormal{c}_{1}/\mathnormal{c}_{\vartheta}|^{\mathnormal{R}}
 \left(\prod_{\mathnormal{j}}\mathnormal{d}_{\mathnormal{j}}(\vartheta^{\mathnormal{j}})\right)(\mathnormal{K}_{\Gamma} \mathnormal{Q}_{\Gamma})^{\mathnormal{R}} .
\end{displaymath}
Of{ }the{ }\begin{math}\mathnormal{z}_{*} = (\kappa+7\mathnormal{m})/2\end{math}{ }factors{ }in{ }the{ }third{ }comparison,
\begin{math}\kappa/2\end{math}{ }are{ }sharp.{ }The{ }other{ }\begin{math}7\mathnormal{m}/2\end{math}{ }together{ }with{ }\begin{math}\mathnormal{m}\end{math}{ }and{ }\begin{math}\mathnormal{m}/2\end{math}
give{ }\begin{math}5\mathnormal{m}\end{math}{ }ramified{ }factors{ }per{ }stage.{ }Squaring{ }and{ }summing{ }these{ }rank-one{ }line{ }comparisons
therefore{ }costs{ }\begin{math}2\mathnormal{m}\kappa \mathnormal{P}_{\ell}\log\ell+
(2\mathnormal{m}\kappa+10\mathnormal{m}^{2})\mathnormal{v}_{\ell}\end{math}{ }in{ }addition{ }to{ }\begin{math}2\sum_{\mathnormal{j},\mathnormal{p}}\log|\jmath \mathnormal{J}_{jp}|_{\ell}\end{math}.
This{ }supplies{ }the{ }coefficients{ }in{ }(D.78).{ }The{ }following{ }calculation{ }develops{ }the{ }period{ }comparisons,{ }the{ }tests{ }in{ }the{ }product{ }span{ }and{ }the{ }local{ }coefficient{ }estimates{ }used{ }above.
\arithmeticsection{From a single Gram coefficient to the complementary periods}

We{ }prove{ }the{ }propagation{ }and{ }real-surjectivity{ }statements{ }used{ }in{ }the{ }two
grids.{ }Write{ }\begin{math}\mathnormal{F} = \mathnormal{E}^{+}\end{math}{ }and{ }let{ }\begin{math}\mathcal{S}\end{math}{ }be{ }a{ }nonempty{ }set{ }of{ }chosen{ }halves
of{ }split{ }finite{ }pairs.{ }In{ }this{ }section{ }an{ }assertion{ }away{ }from{ }\begin{math}\mathcal{S}\end{math}
excludes{ }both{ }members{ }of{ }each{ }pair.{ }Put{ }\begin{math}\mathnormal{b} = \dim U\end{math},{ }\begin{math}\mathnormal{W}_{1} = \mathnormal{H}\perp \mathnormal{W}_{*}\end{math}
of{ }dimension{ }\begin{math}2\mathnormal{j}\end{math},{ }\begin{math}\mathnormal{X} = \mathnormal{H}^{\mathnormal{b}}\perp \mathnormal{W}_{1}\end{math},{ }\begin{math}\mathnormal{N} = \dim X\end{math}.{ }Here{ }\begin{math}\mathnormal{H}\end{math}{ }is{ }a{ }split
Hermitian{ }plane.{ }The{ }upper{ }two{ }spaces{ }of{ }integration{ }are{ }\begin{math}\mathnormal{U}\perp \mathnormal{W}_{1}\end{math}{ }and
\begin{math}\mathnormal{U}\end{math}.{ }The{ }latter{ }uses{ }the{ }opposite{ }sign{ }reading{ }of{ }the{ }original{ }small{ }space.
All{ }unipotent{ }quotients{ }below{ }carry{ }normalized{ }Haar{ }volume{ }one.

\arithmeticsubsection{A propagation lemma for automorphic functions}

Let{ }\begin{math}\mathcal{D}\end{math}{ }send{ }column{ }tests{ }to{ }continuous{ }automorphic{ }functions{ }on
\begin{math}\mathnormal{U}(\mathnormal{X})\end{math}.{ }Use{ }the{ }following{ }hypotheses.
\begin{enumerate}
\item The functions are invariant on the right by the standard finite compacts
away,{ }and{ }at{ }\begin{math}\mathcal{S}\end{math}{ }the{ }right{ }action{ }is{ }the{ }pullback
\begin{math}\Psi(\mathnormal{Y}) \mapsto \Psi(\mathnormal{g}^{-1}\mathnormal{Y})\end{math}{ }up{ }to{ }a{ }nonzero{ }character{ }of{ }the{ }determinant.
\item The test \begin{math}\Psi_{0}\end{math} with the primitive designated row and inverse determinant
character{ }has{ }zero{ }coefficients{ }at{ }the{ }self-dual{ }frames{ }of{ }the{ }marked{ }section,
for{ }all{ }remaining{ }radical{ }and{ }Levi{ }variables.{ }Invertible{ }indices{ }of{ }other
real{ }signatures{ }give{ }zero{ }at{ }the{ }corresponding{ }parabolic{ }points.
\item The standard integral lattices and frames away are unimodular, in
unramified{ }or{ }split{ }algebras.{ }The{ }central{ }pairing{ }has
dual{ }integral{ }lattice{ }given{ }by{ }\begin{math}\delta^{-1}\Xi\end{math}{ }integral,{ }where
\begin{math}\Xi = \jmath \mathnormal{T}\end{math}{ }and{ }\begin{math}\delta = \jmath\alpha\bar{\alpha}\end{math}{ }as{ }in{ }the{ }central{ }character{ }below.
\end{enumerate}
Then{ }\begin{math}\mathcal{D}\end{math}{ }vanishes{ }on{ }all{ }the{ }covariant{ }primitive{ }column{ }tests{ }of
arbitrary{ }finite{ }depth{ }with{ }the{ }same{ }conductor-one{ }determinant{ }character,
provided{ }it{ }is{ }nontrivial{ }at{ }each{ }place{ }in{ }\begin{math}\mathcal{S}\end{math}.{ }When{ }\begin{math}\mathnormal{b} = 0\end{math}
only{ }the{ }coefficient{ }of{ }the{ }trivial{ }group{ }is{ }needed.

In{ }the{ }period{ }application{ }the{ }first{ }hypothesis{ }can{ }be{ }tested{ }before
computing{ }any{ }coefficients.{ }Use{ }\begin{math}\mathnormal{a} = \mathnormal{N}-\mathnormal{b}\end{math},{ }\begin{math}\tau_{\mathnormal{w}}(\mathnormal{x}) = \nu((\mathnormal{x},\mathnormal{x}^{-1}))\end{math}
and{ }\begin{math}\eta(\mathnormal{g}) = \prod_{\mathnormal{w}}\tau_{\mathnormal{w}}(\det \mathnormal{g})|\det \mathnormal{g}|_{\mathnormal{w}}^{\mathnormal{N}/2}\end{math}{ }over{ }\begin{math}\mathcal{S}\end{math}.
In{ }position{ }coordinates{ }the{ }absolute{ }Jacobians{ }for{ }the{ }two{ }pullbacks{ }on
the{ }exterior{ }group{ }are{ }\begin{math}|\det \mathnormal{g}|^{\mathnormal{a}}\end{math}{ }and{ }\begin{math}|\det \mathnormal{g}|^{-\mathnormal{b}}\end{math}.{ }With{ }the{ }inverse
split{ }vacuum{ }character{ }\begin{math}\upsilon_{\mathnormal{E},\mathnormal{w}}^{-1}\end{math}{ }per{ }copy,{ }the{ }unitary{ }quotient
of{ }the{ }Weil{ }factors{ }is
\begin{displaymath}
 \upsilon_{\mathnormal{E},\mathnormal{w}}^{\mathnormal{a}-\mathnormal{b}}(\beta_{\mathnormal{X}}\beta_{\mathnormal{Y}})^{-1}\upsilon^{\mathnormal{b}}
 = \upsilon_{\mathnormal{E},\mathnormal{w}}^{\mathnormal{N}}(\nu^{-1}\upsilon^{\mathnormal{N}/2})^{-1} = \tau_{\mathnormal{w}}
\end{displaymath}
as{ }characters{ }of{ }the{ }chosen{ }coordinate,{ }using
\begin{math}\upsilon((\mathnormal{x},\mathnormal{x}^{-1})) = \upsilon_{\mathnormal{E},\mathnormal{w}}(\mathnormal{x})^{2}\end{math}.
Thus{ }the{ }ratio{ }of{ }multipliers{ }is{ }\begin{math}\eta(\mathnormal{g})\end{math}.{ }This{ }is{ }exactly{ }what{ }is
needed{ }since{ }the{ }arguments{ }\begin{math}\mathnormal{X}_{\mathnormal{k}} \mathnormal{g},\mathnormal{g}^{-1}\mathnormal{Y}_{\mathnormal{k}}\end{math}{ }are
\begin{math}\mathnormal{X}_{\mathnormal{g}^{-1}\mathnormal{k}},\mathnormal{Y}_{\mathnormal{g}^{-1}\mathnormal{k}}\end{math}.{ }For{ }the{ }integrated{ }group,{ }postcomposition
by{ }\begin{math}\mathnormal{h}'\end{math}{ }gives{ }the{ }character{ }\begin{math}\upsilon_{\mathnormal{E},\mathnormal{w}}^{-\mathnormal{N}}\nu^{-1}\upsilon^{\mathnormal{N}/2}
= \tau_{\mathnormal{w}}^{-1}\end{math}{ }evaluated{ }at{ }\begin{math}\det \mathnormal{h}'\end{math}.{ }Take{ }\begin{math}\mathnormal{h}' = \mathnormal{h}^{-1}\end{math}{ }in{ }the{ }row
pullback.{ }The{ }column{ }calculation{ }uses{ }the{ }transpose{ }of{ }the{ }opposite
coordinate{ }\begin{math}\mathnormal{l}^{-\mathnormal{t}}\end{math}.{ }The{ }Haar{ }reductions{ }are{ }therefore{ }precisely
the{ }two{ }weighted{ }frame{ }integrals{ }with{ }\begin{math}\eta\end{math}{ }in{ }the{ }preceding{ }grid
calculation.{ }This{ }verifies{ }covariance{ }given{ }the{ }indicated{ }vacuum
action{ }and{ }product{ }of{ }the{ }two{ }exterior{ }characters.{ }Values{ }at
uniformizers{ }must{ }be{ }retained.

\paragraph{The two line averages.}
Choose{ }paired{ }isotropic{ }blocks{ }\begin{math}\mathnormal{K},\mathnormal{L}\end{math}{ }of{ }dimension{ }\begin{math}\mathnormal{b}\end{math},{ }put
\begin{math}\mathnormal{P} = \mathnormal{K}^{*}\mathnormal{J}_{\mathnormal{X}}\end{math}{ }and{ }order{ }coordinates{ }as{ }\begin{math}\mathnormal{K},\mathnormal{W}_{1},\mathnormal{L}\end{math},{ }with{ }\begin{math}\mathnormal{K}^{*}\mathnormal{J}_{\mathnormal{X}}\mathnormal{L} = \mathnormal{I}\end{math}.
For{ }a{ }column{ }matrix{ }\begin{math}\mathnormal{C}\end{math}{ }and{ }skew-Hermitian{ }\begin{math}\mathnormal{Z}\end{math}{ }the{ }radical{ }elements{ }are
\begin{displaymath}
 \mathnormal{n}(\mathnormal{C},\mathnormal{Z}) =\begin{pmatrix}
 \mathnormal{I}&-\mathnormal{C}^{*}\mathnormal{J}_{1}&\mathnormal{Z}-\mathnormal{C}^{*}\mathnormal{J}_{1}\mathnormal{C}/2\\
 0&\mathnormal{I}&\mathnormal{C}\\0&0&\mathnormal{I}
 \end{pmatrix},\qquad \mathnormal{J}_{1} = \mathnormal{J}_{\mathnormal{W}_{1}}.
\end{displaymath}
Take{ }\begin{math}\mathnormal{e},\mathnormal{f}\end{math}{ }in{ }\begin{math}\mathnormal{H}\end{math}{ }with{ }\begin{math}\langle \mathnormal{e},\mathnormal{f}\rangle = 1\end{math}.{ }Put
\begin{math}\mathnormal{n}_{+}(\mathnormal{a}) = \mathnormal{n}(ea,0)\end{math}{ }and{ }\begin{math}\mathnormal{n}_{-}(\mathnormal{d}) = \mathnormal{n}(fd,0)\end{math}{ }for{ }rows{ }\begin{math}\mathnormal{a},\mathnormal{d}\end{math}.
Their{ }commutator{ }in{ }this{ }order{ }has{ }upper{ }corner{ }\begin{math}\mathnormal{d}^{*}\mathnormal{a}-\mathnormal{a}^{*}\mathnormal{d}\end{math}.
Write{ }\begin{math}\mathnormal{A} = \mathcal{D}(\Psi_{0})\end{math},{ }and{ }\begin{math}\mathnormal{A}_{\mathnormal{T}}\end{math}{ }for{ }its{ }central{ }coefficient.
For{ }example{ }form
\begin{displaymath}
 \mathnormal{M}(\mathnormal{g}) = \int_{\mathnormal{E}^{\mathnormal{b}}\backslash\mathbb{A}_{\mathnormal{E}}^{\mathnormal{b}}} \mathnormal{A}_{\mathnormal{T}}(\mathnormal{n}_{-}(\mathnormal{d})\mathnormal{g})\,dd,
 \qquad \phi_{\mathnormal{g}}^{+}(\mathnormal{a}) = \mathnormal{M}(\mathnormal{n}_{+}(\mathnormal{a})\mathnormal{g}).
\end{displaymath}
Use{ }the{ }reversed{ }order{ }for{ }\begin{math}\phi_{\mathnormal{g}}^{-}\end{math}.{ }Moving{ }a{ }rational{ }\begin{math}\mathnormal{n}_{+}(\mathnormal{a}_{0})\end{math}
to{ }the{ }left{ }reads{ }the{ }character{ }of{ }\begin{math}-\operatorname{tr}(\Xi \mathnormal{a}_{0}^{*}\mathnormal{d})\end{math}
in{ }the{ }central{ }convention{ }of{ }the{ }displayed{ }trace{ }pairing.{ }All{ }characters{ }occur{ }for{ }an
invertible{ }\begin{math}\Xi\end{math}{ }by{ }additive{ }duality.{ }Thus{ }a{ }scalar{ }equality{ }between
the{ }two{ }functions{ }\begin{math}\phi_{\mathnormal{g}_{\mathnormal{i}}}^{+}\end{math}{ }gives{ }that{ }same{ }equality{ }pointwise
for{ }\begin{math}\mathnormal{A}_{\mathnormal{T}}(\mathnormal{n}_{-}(\mathnormal{d})\mathnormal{n}_{+}(\mathnormal{a})\mathnormal{g}_{\mathnormal{i}})\end{math}{ }by{ }Fourier{ }uniqueness.{ }Commuting{ }the{ }two
shifts{ }again{ }and{ }integrating{ }gives{ }the{ }equality{ }for{ }\begin{math}\phi_{\mathnormal{g}_{\mathnormal{i}}}^{-}\end{math}.
In{ }particular{ }a{ }nonzero{ }coefficient{ }gives{ }a{ }nonzero{ }value{ }of{ }each
partial{ }mean{ }somewhere{ }on{ }the{ }shifts.

\paragraph{Removal of the radical of the line.}
Suppose{ }\begin{math}gK = \mathnormal{K}\end{math}{ }pointwise{ }at{ }the{ }selected{ }pairs,{ }so{ }\begin{math}Pg = \mathnormal{P}\end{math}{ }there.
Conjugating{ }a{ }local{ }\begin{math}\mathnormal{n}_{-}(\mathnormal{d})\end{math}{ }through{ }\begin{math}\mathnormal{g}\end{math},{ }and{ }setting{ }the{ }opposite
component{ }of{ }\begin{math}\mathnormal{d}\end{math}{ }to{ }zero,{ }gives{ }a{ }shear{ }with{ }column{ }\begin{math}\mathnormal{u} = \mathnormal{g}^{-1}\mathnormal{f}\end{math}
and{ }arbitrary{ }row{ }\begin{math}zP\end{math}{ }on{ }the{ }chosen{ }half.{ }Indeed{ }the{ }term{ }\begin{math}-\mathnormal{C}^{*}\mathnormal{J}_{1}\end{math}
is{ }then{ }zero{ }in{ }that{ }half.{ }Invariance{ }under{ }left{ }translation{ }in
the{ }\begin{math}\mathnormal{d}\end{math}-average{ }gives{ }invariance{ }as{ }a{ }functional{ }of{ }the{ }test.
Here{ }\begin{math}Pu = 0\end{math}.{ }For{ }every{ }\begin{math}\mathnormal{r}\end{math}{ }with{ }\begin{math}ru = 0\end{math},{ }the{ }translations{ }by
\begin{math}urH'PY\end{math}{ }with{ }\begin{math}\mathnormal{H}'\end{math}{ }integral{ }commute{ }with{ }\begin{math}\mathnormal{I}+ur\end{math},{ }and{ }have{ }determinant
one.{ }On{ }an{ }affine{ }fibre{ }\begin{math}\mathnormal{Y}+uZ'\end{math}{ }meeting{ }the{ }support{ }at{ }\begin{math}\mathnormal{Y}_{0}\end{math},
\begin{math}\mathnormal{H}'_{0} = \mathnormal{Y}_{0}(PY)^{-1}\end{math}{ }is{ }integral{ }and{ }\begin{math}rH'_{0}PY = rY\end{math}.{ }Translation{ }by
\begin{math}\mathnormal{H}'_{0}\end{math}{ }in{ }the{ }compact{ }average{ }therefore{ }equates{ }the{ }two{ }tests{ }in
the{ }functional.{ }On{ }all{ }other{ }fibres{ }both{ }averages{ }vanish.{ }This{ }proves
\begin{math}\mathnormal{M}(hg) = \mathnormal{M}(\mathnormal{g})\end{math}{ }whenever{ }the{ }chosen{ }coordinate{ }of{ }\begin{math}\mathnormal{h}\end{math}{ }is
\begin{math}\mathnormal{I}+fr'\end{math}{ }with{ }\begin{math}\mathnormal{r}'\mathnormal{f} = 0\end{math}{ }and{ }its{ }mate{ }the{ }adjoint{ }inverse.
The{ }choice{ }of{ }row{ }\begin{math}\mathnormal{r}\end{math}{ }after{ }conjugation{ }can{ }absorb{ }the{ }minus{ }sign{ }in
the{ }inverse{ }pullback.

Let{ }\begin{math}\mathnormal{U}_{\mathnormal{f}}\end{math}{ }be{ }the{ }radical{ }of{ }the{ }line{ }\begin{math}Ef\end{math},{ }with{ }center{ }\begin{math}\mathnormal{Z}_{\mathnormal{f}}\end{math}.{ }Its
local{ }center{ }at{ }the{ }split{ }places{ }is{ }contained{ }in{ }these{ }shears.{ }Its
rational{ }center{ }acts{ }trivially{ }on{ }\begin{math}\mathnormal{M}\end{math}{ }at{ }every{ }argument,
since{ }it{ }commutes{ }with{ }\begin{math}\mathnormal{n}_{-}(\mathnormal{d})\end{math}{ }and{ }\begin{math}\mathnormal{n}(0,\mathnormal{Z})\end{math}.
For{ }a{ }number{ }field{ }\begin{math}\mathnormal{k}\end{math}{ }and{ }one{ }place{ }\begin{math}\mathnormal{v}\end{math},{ }the{ }sum{ }\begin{math}\mathnormal{k}+\mathnormal{k}_{\mathnormal{v}}\end{math}{ }is{ }dense
in{ }\begin{math}\mathbb{A}_{\mathnormal{k}}\end{math}.{ }Indeed{ }a{ }character{ }of{ }the{ }compact{ }quotient{ }by{ }\begin{math}\mathnormal{k}\end{math}
is{ }indexed{ }by{ }an{ }element{ }of{ }\begin{math}\mathnormal{k}\end{math},{ }and{ }triviality{ }on{ }\begin{math}\mathnormal{k}_{\mathnormal{v}}\end{math}{ }forces{ }that
element{ }to{ }vanish.{ }Apply{ }this{ }first{ }to{ }\begin{math}\mathnormal{k} = \mathnormal{F}\end{math}{ }to{ }get
\begin{math}\mathnormal{M}(zg) = \mathnormal{M}(\mathnormal{g})\end{math}{ }for{ }all{ }\begin{math}\mathnormal{z} \in \mathnormal{Z}_{\mathnormal{f}}(\mathbb{A}_{\mathnormal{F}})\end{math}.{ }The{ }same{ }equality
holds{ }with{ }\begin{math}hg\end{math}{ }in{ }place{ }of{ }\begin{math}\mathnormal{g}\end{math}{ }for{ }the{ }preceding{ }local{ }shears
because{ }the{ }product{ }of{ }two{ }of{ }them{ }is{ }again{ }such{ }a{ }shear.

Averaging{ }\begin{math}\mathnormal{M}\end{math}{ }over{ }\begin{math}\mathnormal{Z}_{\mathnormal{f}}\end{math}{ }now{ }gives{ }at{ }these{ }points{ }the{ }very{ }same
value.{ }Call{ }the{ }enlarged{ }average{ }\begin{math}\mathnormal{M}'\end{math}.{ }It{ }is{ }the{ }central{ }coefficient
on{ }the{ }isotropic{ }block{ }\begin{math}(\mathnormal{f},\mathnormal{K})\end{math}{ }with{ }index{ }\begin{math}\operatorname{diag}(0,\Xi)\end{math}.
Indeed{ }the{ }two{ }diagonal{ }skew{ }blocks{ }range{ }over{ }\begin{math}\mathnormal{Z}_{\mathnormal{f}}\end{math}{ }and{ }the{ }old
center,{ }and{ }the{ }one{ }off-diagonal{ }block{ }is{ }exactly{ }the{ }\begin{math}\mathnormal{d}\end{math}-variable.
The{ }measures{ }agree{ }by{ }uniqueness{ }of{ }probability{ }Haar.
Every{ }rational{ }element{ }of{ }\begin{math}\mathnormal{U}_{\mathnormal{f}}\end{math}{ }fixes{ }\begin{math}\mathnormal{f}\end{math}{ }and{ }adds{ }multiples{ }of{ }it
to{ }\begin{math}\mathnormal{K}\end{math}.{ }Its{ }matrix{ }\begin{math}\mathnormal{R}\end{math}{ }on{ }this{ }block{ }is{ }upper{ }unitriangular{ }with
lower{ }diagonal{ }block{ }\begin{math}\mathnormal{I}_{\mathnormal{b}}\end{math}.{ }Thus{ }\begin{math}\mathnormal{R}^{*}\operatorname{diag}(0,\Xi)\mathnormal{R}\end{math}
is{ }unchanged.{ }Rational{ }conjugation{ }on{ }the{ }compact{ }central{ }quotient
preserves{ }probability{ }Haar,{ }so{ }\begin{math}\mathnormal{M}'\end{math}{ }is{ }left{ }\begin{math}\mathnormal{U}_{\mathnormal{f}}(\mathnormal{F})\end{math}-invariant
everywhere.

Modulo{ }its{ }center{ }\begin{math}\mathnormal{U}_{\mathnormal{f}}\end{math}{ }is{ }the{ }additive{ }\begin{math}\mathnormal{E}\end{math}-space{ }\begin{math}\mathnormal{f}^{\perp}/Ef\end{math}.
In{ }a{ }split{ }pair{ }the{ }rows{ }\begin{math}\mathnormal{r}'\end{math}{ }above{ }supply{ }one{ }full{ }half{ }of{ }these
coordinates{ }and{ }the{ }entire{ }local{ }center.{ }To{ }check{ }this{ }take
\begin{math}(\mathnormal{f},\mathnormal{f}^{\perp}/Ef,\mathnormal{e})\end{math}{ }as{ }Witt{ }coordinates.{ }The{ }row{ }on{ }the{ }middle{ }block
is{ }arbitrary{ }and{ }the{ }middle{ }column{ }of{ }the{ }last{ }block{ }is{ }zero{ }in{ }the
chosen{ }half.{ }Its{ }adjoint{ }at{ }the{ }mate{ }supplies{ }the{ }independent{ }column
there.{ }Apply{ }density{ }with{ }\begin{math}\mathnormal{k} = \mathnormal{E}\end{math}{ }at{ }that{ }half{ }to{ }approximate{ }a{ }desired
column{ }by{ }a{ }rational{ }column{ }plus{ }one{ }such{ }local{ }column.{ }Lift{ }the
two{ }columns{ }to{ }unipotents{ }using{ }the{ }displayed{ }radical{ }formula.
The{ }residual{ }center,{ }including{ }the{ }bilinear{ }cross{ }term{ }of{ }the{ }lifts,
can{ }now{ }be{ }approximated{ }by{ }a{ }rational{ }and{ }a{ }split{ }local{ }center{ }by
density{ }for{ }\begin{math}\mathnormal{F}\end{math}.{ }Consequently{ }the{ }products{ }of{ }rational{ }and{ }prescribed
local{ }elements{ }are{ }dense{ }in{ }\begin{math}\mathnormal{U}_{\mathnormal{f}}(\mathbb{A}_{\mathnormal{F}})\end{math}.{ }Continuity{ }gives
\begin{math}\mathnormal{M}'(hg) = \mathnormal{M}(\mathnormal{g})\end{math}{ }throughout{ }that{ }radical.{ }For{ }\begin{math}\mathnormal{h}\end{math}{ }supported{ }away,
\begin{math}hg\end{math}{ }still{ }fixes{ }the{ }frame{ }at{ }the{ }selected{ }pairs,{ }so
\begin{math}\mathnormal{M}(hg) = \mathnormal{M}'(hg)\end{math}.{ }This{ }last{ }restriction{ }avoids{ }assuming{ }shear
invariance{ }at{ }intermediate{ }rational{ }translates{ }of{ }\begin{math}\mathnormal{g}\end{math}.

\paragraph{Straightening and detecting a unit determinant.}
At{ }each{ }finite{ }place{ }away,{ }use{ }an{ }integral{ }isometry{ }taking{ }the{ }standard
flag{ }to{ }the{ }inverse{ }image{ }by{ }\begin{math}\mathnormal{g}\end{math}{ }of{ }\begin{math}Ef \subset Ef+\mathnormal{K}\end{math}.
Intersect{ }the{ }flag{ }with{ }the{ }lattice{ }and{ }take{ }bases{ }of{ }the{ }saturated
direct{ }summands{ }adapted{ }to{ }the{ }inclusion.{ }Unimodularity{ }gives{ }integral
dual{ }vectors.{ }If{ }their{ }Gram{ }matrix{ }is{ }\begin{math}\mathnormal{D}\end{math},{ }subtract{ }multiples{ }of{ }the
isotropic{ }vectors{ }with{ }coefficient{ }matrix{ }\begin{math}\mathnormal{B}\end{math}{ }satisfying{ }\begin{math}\mathnormal{B}+\mathnormal{B}^{*} = \mathnormal{D}\end{math}.
Fill{ }one{ }strict{ }triangle{ }and{ }solve{ }the{ }diagonal{ }by{ }surjectivity{ }of{ }the
unramified{ }trace,{ }also{ }in{ }residue{ }characteristic{ }two.{ }The{ }complement
is{ }unimodular{ }and{ }has{ }an{ }orthonormal{ }integral{ }basis.{ }Over{ }an{ }unramified
field,{ }reduction{ }gives{ }a{ }vector{ }of{ }nonzero{ }norm{ }since{ }the{ }residue
trace{ }pairing{ }is{ }nondegenerate.{ }Scale{ }by{ }surjectivity{ }of{ }the{ }norm
on{ }units{ }and{ }proceed{ }inductively{ }on{ }the{ }orthogonal{ }complement.
Norm{ }surjectivity{ }follows{ }first{ }on{ }residue{ }fields{ }and{ }then{ }on{ }successive
unit{ }quotients{ }by{ }trace{ }and{ }completeness.{ }In{ }the{ }split{ }case{ }take
mutually{ }dual{ }bases{ }on{ }the{ }two{ }idempotents.{ }Almost{ }everywhere{ }the
original{ }\begin{math}\mathnormal{g}\end{math}{ }is{ }already{ }integral{ }and{ }one{ }can{ }take{ }\begin{math}\mathnormal{g}^{-1}\end{math}.

Right{ }multiplication{ }by{ }this{ }compact{ }puts{ }\begin{math}\mathnormal{g}\end{math}{ }in{ }the{ }flag{ }parabolic.
The{ }preceding{ }radical{ }calculation{ }removes{ }its{ }\begin{math}\mathnormal{U}_{\mathnormal{f}}\end{math}{ }factor{ }without
changing{ }the{ }mean.{ }The{ }remaining{ }representative{ }acts{ }by{ }\begin{math}\mathnormal{t}\end{math}{ }on{ }\begin{math}\mathnormal{f}\end{math},
by{ }\begin{math}\mathnormal{t}' = \bar{\mathnormal{t}}^{-1}\end{math}{ }on{ }\begin{math}\mathnormal{e}\end{math},{ }and{ }by{ }\begin{math}\gamma\end{math}{ }on{ }\begin{math}\mathnormal{K}\end{math},{ }away.{ }The{ }same
proof{ }with{ }\begin{math}\mathnormal{e},\mathnormal{f}\end{math}{ }exchanged{ }treats{ }the{ }other{ }mean.{ }At{ }a{ }nonzero{ }mean
some{ }shifted{ }coefficient{ }is{ }nonzero{ }and{ }the{ }shifts{ }leave{ }\begin{math}\mathnormal{K}\end{math}{ }unchanged.
Conjugating{ }integral{ }central{ }translations{ }through{ }this{ }point{ }gives
the{ }characters{ }of{ }\begin{math}\gamma^{*}\Xi\gamma\end{math}{ }on{ }the{ }integral{ }skew{ }blocks.
The{ }dual{ }lattice{ }condition{ }gives{ }\begin{math}\mathnormal{Q}_{\gamma} = \delta^{-1}\gamma^{*}\Xi\gamma\end{math}
integral.

Minimize{ }the{ }away{ }norm{ }of{ }\begin{math}(\det \mathnormal{Q}_{\gamma})\end{math}{ }among{ }the{ }two{ }orientations
with{ }nonzero{ }mean.{ }This{ }is{ }a{ }positive{ }integer.{ }At{ }a{ }support{ }point
\begin{math}\mathnormal{a}\end{math}{ }of{ }\begin{math}\phi_{\mathnormal{g}}^{+}\end{math}{ }the{ }new{ }matrix{ }on{ }\begin{math}(\mathnormal{f},\mathnormal{K})\end{math}{ }is
\begin{math}\left(\begin{smallmatrix}\mathnormal{t}&0\\-\mathnormal{a}^{*}\mathnormal{t}&\gamma\end{smallmatrix}\right)\end{math}.
The{ }inverse{ }compact{ }on{ }this{ }block{ }is{ }integral{ }since{ }it{ }stabilizes
the{ }same{ }saturated{ }summand.{ }The{ }removed{ }left{ }radical{ }has{ }bottom
row{ }\begin{math}(0,\mathnormal{I}_{\mathnormal{b}})\end{math}.{ }Hence{ }the{ }bottom{ }row{ }before{ }straightening{ }is
\begin{math}(\gamma'\mathnormal{H}_{21},\gamma'\mathnormal{H}_{22})\end{math}{ }with{ }both{ }\begin{math}\mathnormal{H}\end{math}{ }blocks{ }integral.
The{ }identity{ }\begin{math}\mathnormal{Q}_{\gamma} = \mathnormal{H}_{22}^{*}\mathnormal{Q}_{\gamma'}\mathnormal{H}_{22}\end{math}{ }forces{ }\begin{math}\mathnormal{H}_{22}\end{math}
invertible{ }over{ }the{ }integers{ }by{ }minimality.{ }Thus
\begin{math}\gamma^{-1}\mathnormal{a}^{*}\mathnormal{t}\end{math}{ }is{ }integral.{ }Interchange{ }the{ }two{ }lines{ }at{ }the
same{ }straightened{ }point{ }to{ }obtain{ }integrality{ }of
\begin{math}\mathnormal{y} = \gamma^{-1}\mathnormal{d}^{*}\mathnormal{t}'\end{math}{ }on{ }the{ }opposite{ }support.{ }For{ }any{ }column
\begin{math}\mathnormal{x}\end{math}{ }of{ }\begin{math}\mathnormal{Q}_{\gamma}^{-1}\end{math}{ }take{ }\begin{math}\mathnormal{a}^{*} = \gamma \mathnormal{x}/\mathnormal{t}\end{math}{ }away,{ }zero{ }elsewhere.
Then{ }\begin{math}\mathnormal{d}\Xi \mathnormal{a}^{*} = \delta \mathnormal{y}^{*}\mathnormal{Q}_{\gamma} \mathnormal{x}\end{math}{ }lies{ }in{ }the{ }inverse{ }different.
Translation{ }by{ }\begin{math}\mathnormal{a}\end{math}{ }leaves{ }\begin{math}\phi^{-}_{\mathnormal{g}}\end{math}{ }unchanged{ }in{ }the{ }multiplier
formula{ }and{ }so{ }is{ }a{ }period{ }of{ }\begin{math}\phi_{\mathnormal{g}}^{+}\end{math}.{ }Subtract{ }the{ }two{ }support
conditions{ }at{ }one{ }nonzero{ }value{ }and{ }its{ }translate.{ }This{ }proves
integrality{ }of{ }\begin{math}\mathnormal{x}\end{math}.{ }The{ }conclusion{ }is{ }unchanged{ }if{ }the{ }initial
nonzero{ }mean{ }had{ }the{ }reverse{ }orientation.

\paragraph{The parabolic at infinity and full propagation.}
Begin{ }with{ }a{ }point{ }trivial{ }at{ }the{ }selected{ }pairs,{ }with{ }arbitrary
other{ }finite{ }coordinates{ }and{ }real{ }part{ }in{ }the{ }parabolic{ }\begin{math}\mathnormal{P}_{\mathnormal{K}}\end{math}{ }of{ }\begin{math}\mathnormal{K}\end{math}.
All{ }shifts{ }in{ }the{ }preceding{ }argument{ }preserve{ }this{ }real{ }parabolic.
Only{ }the{ }finite{ }coordinates{ }away{ }need{ }to{ }be{ }straightened.{ }At{ }the{ }end
a{ }nonzero{ }value{ }of{ }the{ }mean{ }gives{ }a{ }nonzero{ }coefficient{ }at{ }a{ }point
in{ }\begin{math}\mathnormal{P}_{\mathnormal{K}}\end{math}{ }everywhere.{ }For{ }a{ }normalized{ }index{ }invertible{ }modulo
the{ }chosen{ }primes,{ }unimodularity{ }at{ }their{ }mates{ }follows{ }by
Hermitian{ }symmetry.{ }At{ }every{ }finite{ }place{ }the{ }lattice{ }in{ }the{ }Gram
space{ }in{ }basis{ }\begin{math}\mathnormal{q}/\alpha\end{math},{ }with{ }\begin{math}\mathnormal{q}\end{math}{ }the{ }action{ }on{ }\begin{math}\mathnormal{K}\end{math},{ }now{ }has
unit{ }Gram{ }determinant.{ }The{ }off-class{ }assumption{ }forces{ }the{ }correct
signatures{ }at{ }infinity.{ }By{ }the{ }local{ }lattice{ }argument{ }and{ }Landherr
[\bref{60}], there is a rational change \begin{math}\mathnormal{C}\end{math} with \begin{math}\mathnormal{C}^{*}TC = \mathnormal{J}_{\mathnormal{U}}\end{math}.
Conjugating{ }the{ }coefficient{ }by{ }the{ }rational{ }frame{ }change{ }replaces
\begin{math}\mathnormal{q}\end{math}{ }by{ }\begin{math}\mathnormal{C}^{-1}\mathnormal{q}\end{math}{ }since{ }the{ }central{ }argument{ }changes{ }by{ }congruence.
Write{ }\begin{math}\mathnormal{C}^{-1}\mathnormal{q} = \alpha \mathnormal{x}_{\mathnormal{U}} \mathnormal{B}\end{math},{ }\begin{math}\mathnormal{x}_{\mathnormal{U}}^{*}\mathnormal{J}_{\mathnormal{U}}\mathnormal{x}_{\mathnormal{U}} = \mathnormal{I}\end{math}{ }at{ }finite{ }places.
Then{ }\begin{math}\mathnormal{B}_{\mathnormal{f}}^{*}\mathnormal{B}_{\mathnormal{f}}\end{math}{ }is{ }integral{ }unimodular.{ }Take{ }an{ }integral{ }basis
\begin{math}\mathnormal{k}\end{math}{ }orthonormal{ }for{ }that{ }matrix.{ }It{ }gives{ }\begin{math}(\mathnormal{B}_{\mathnormal{f}}\mathnormal{k})^{*}\mathnormal{B}_{\mathnormal{f}}\mathnormal{k} = \mathnormal{I}\end{math}.
The{ }second{ }hypothesis{ }is{ }now{ }a{ }contradiction.

The{ }weighted{ }sum{ }of{ }the{ }\begin{math}\pi^{-1}\end{math}{ }shear{ }translates{ }described{ }in
the{ }propagation{ }hypothesis{ }thus{ }has{ }zero{ }central{ }coefficients{ }on{ }these{ }points.{ }To{ }see
the{ }cancellation{ }even{ }for{ }an{ }index{ }singular{ }over{ }\begin{math}\mathnormal{E}\end{math},{ }first{ }use
integral{ }central{ }invariance{ }to{ }force{ }an{ }integral{ }frequency.{ }At{ }any
singular{ }residue{ }component{ }there{ }is{ }a{ }change{ }of{ }basis{ }stabilizing
the{ }dual{ }frequency{ }with{ }arbitrary{ }nonzero{ }determinant,{ }obtained{ }by
scaling{ }a{ }complementary{ }line{ }to{ }its{ }image.{ }Substitution{ }in{ }the{ }finite
matrix{ }transform{ }multiplies{ }it{ }by{ }a{ }nontrivial{ }scalar.{ }The{ }only
remaining{ }frequencies{ }are{ }invertible{ }at{ }every{ }selected{ }place{ }and
have{ }just{ }been{ }excluded.{ }Fourier{ }uniqueness{ }gives{ }zero{ }for{ }the
weighted{ }sum{ }on{ }the{ }indicated{ }points.

There{ }is{ }a{ }way{ }to{ }pass{ }from{ }these{ }real{ }parabolic{ }points{ }to{ }all{ }real
points{ }while{ }keeping{ }\emph{every{ }finite{ }coordinate{ }fixed}.{ }Write{ }\begin{math}\mathnormal{B}_{0}\end{math}
for{ }the{ }automorphic{ }function{ }of{ }the{ }weighted{ }sum,{ }\begin{math}\mathnormal{g}_{\mathnormal{f}}\end{math}{ }for{ }such{ }a
finite{ }coordinate{ }and{ }\begin{math}\mathnormal{K}_{\mathnormal{f}}'\end{math}{ }for{ }a{ }right{ }open{ }compact{ }fixing{ }\begin{math}\mathnormal{B}_{0}\end{math}.
Set{ }\begin{math}\Gamma = \mathnormal{U}(\mathnormal{X})(\mathnormal{F}) \cap \mathnormal{g}_{\mathnormal{f}} \mathnormal{K}_{\mathnormal{f}}' \mathnormal{g}_{\mathnormal{f}}^{-1}\end{math}.{ }The{ }orbit{ }of{ }\begin{math}\mathnormal{K}\end{math}{ }under
\begin{math}\Gamma\end{math}{ }is{ }dense{ }in{ }the{ }product{ }of{ }the{ }real{ }isotropic{ }Grassmannians.
Indeed,{ }rational{ }isotropic{ }\begin{math}\mathnormal{b}\end{math}-planes{ }\begin{math}\mathnormal{D}\end{math}{ }paired{ }nonsingularly{ }with
\begin{math}\mathnormal{K}\end{math}{ }are{ }dense{ }there.{ }In{ }the{ }chart{ }of{ }graphs{ }over{ }\begin{math}\mathnormal{L}\end{math}{ }the{ }graphs{ }have
columns
\begin{displaymath}
 \mathnormal{D} = \mathnormal{L}+\mathnormal{W}_{1} \mathnormal{C}+\mathnormal{K}(\mathnormal{Z}-\mathnormal{C}^{*}\mathnormal{J}_{1}\mathnormal{C}/2),\qquad \mathnormal{Z}^{*} = -\mathnormal{Z} ,
\end{displaymath}
where{ }\begin{math}\mathnormal{W}_{1} \mathnormal{C}\end{math}{ }denotes{ }the{ }inclusion{ }of{ }the{ }middle{ }block{ }times{ }\begin{math}\mathnormal{C}\end{math}.
Approximate{ }the{ }real{ }coordinates{ }in{ }these{ }two{ }rational{ }vector{ }spaces
simultaneously.{ }The{ }chart{ }is{ }dense{ }since{ }its{ }complement{ }is{ }the{ }vanishing
set{ }of{ }a{ }nonzero{ }real{ }analytic{ }minor{ }in{ }local{ }frames,{ }and{ }the{ }real
isotropic{ }Grassmannian{ }is{ }connected{ }by{ }compact{ }unitary{ }transitivity.
For{ }such{ }a{ }rational{ }\begin{math}\mathnormal{D}\end{math}{ }take{ }an{ }invertible{ }rational{ }skew{ }matrix{ }\begin{math}\mathnormal{Z}_{0}\end{math}
and{ }put{ }\begin{math}\mathnormal{N}_{\mathnormal{D}} = DZ_{0}\mathnormal{D}^{*}\mathnormal{J}_{\mathnormal{X}}\end{math}.{ }Then{ }\begin{math}\mathnormal{N}_{\mathnormal{D}}^{2} = 0\end{math}{ }and{ }\begin{math}\mathnormal{N}_{\mathnormal{D}}\end{math}{ }is{ }skew{ }adjoint.
The{ }isometries{ }\begin{math}\mathnormal{I}+lN_{\mathnormal{D}}\end{math}{ }belong{ }to{ }\begin{math}\Gamma\end{math}{ }for{ }every{ }integer{ }multiple
\begin{math}\mathnormal{l}\end{math}{ }of{ }one{ }sufficiently{ }divisible{ }positive{ }integer,{ }by{ }the{ }open
compact{ }condition{ }at{ }finitely{ }many{ }places{ }and{ }integrality{ }elsewhere.
Their{ }images{ }of{ }\begin{math}\mathnormal{K}\end{math}{ }tend{ }to{ }\begin{math}\mathnormal{D}\end{math}{ }as{ }\begin{math}\mathnormal{l}\end{math}{ }tends{ }to{ }infinity{ }since
\begin{math}\mathnormal{D}^{*}\mathnormal{J}_{\mathnormal{X}}\mathnormal{K}\end{math}{ }is{ }invertible.{ }This{ }proves{ }the{ }density{ }claim.
It{ }follows{ }by{ }openness{ }of{ }the{ }orbit{ }map{ }that{ }\begin{math}\Gamma \mathnormal{P}_{\mathnormal{K}}(\mathnormal{F}_{\infty})\end{math}
is{ }dense.{ }Left{ }rational{ }invariance{ }and{ }right{ }\begin{math}\mathnormal{K}_{\mathnormal{f}}'\end{math}-invariance{ }now
give{ }\begin{math}\mathnormal{B}_{0} = 0\end{math}{ }with{ }no{ }real{ }restriction.

To{ }remove{ }the{ }condition{ }at{ }\begin{math}\mathcal{S}\end{math},{ }approximate{ }\begin{math}\mathnormal{g}_{\mathcal{S}}^{-1}\end{math}
by{ }a{ }rational{ }isometry{ }so{ }that{ }the{ }product{ }belongs{ }to{ }the{ }selected
right{ }stabilizer.{ }Such{ }approximation{ }follows{ }from{ }the{ }rational{ }chart
\begin{math}\mathnormal{Z} \mapsto (\mathnormal{I}-\mathnormal{Z})(\mathnormal{I}+\mathnormal{Z})^{-1}\end{math}{ }on{ }skew-adjoint{ }endomorphisms.{ }Its{ }image
is{ }dense{ }at{ }the{ }split{ }places{ }since{ }the{ }determinant{ }condition{ }there
is{ }a{ }nonempty{ }Zariski{ }open{ }condition{ }in{ }a{ }general{ }linear{ }group.
The{ }other{ }finite{ }components{ }may{ }change{ }arbitrarily.{ }This{ }gives
\begin{math}\mathnormal{B}_{0} = 0\end{math}{ }identically.{ }The{ }kernel{ }is{ }stable{ }by{ }the{ }first{ }hypothesis,
so{ }scalar{ }translation{ }and{ }the{ }compact{ }average{ }with{ }\begin{math}\mathnormal{D}_{\mathnormal{d}}\end{math}{ }from{ }this{ }shear{ }average
apply{ }globally.{ }In{ }that{ }average{ }the{ }test{ }is{ }supported{ }on{ }the{ }primitive
columns{ }since{ }\begin{math}\mathnormal{D}_{\mathnormal{d}}^{-1}\end{math}{ }is{ }integral{ }and{ }the{ }projected{ }row{ }is{ }a{ }unit.
The{ }compact{ }integral{ }is{ }a{ }finite{ }linear{ }combination{ }at{ }any{ }fixed
depth.{ }Positivity{ }at{ }\begin{math}\mathnormal{K}-\pi \mathnormal{L}\end{math}{ }and{ }compact{ }transitivity{ }conclude{ }the
proof{ }of{ }the{ }propagation{ }lemma.

\arithmeticsubsection{The top coefficient and its analytic hypotheses}

Here{ }are{ }the{ }convergence{ }checks{ }for{ }the{ }application,{ }in{ }the{ }model
where{ }the{ }normalized{ }mixed{ }slice{ }has{ }the{ }Weil{ }translation{ }and{ }vacuum
laws{ }of{ }the{ }preceding{ }sections.{ }For{ }\begin{math}\mathnormal{h}(\mathnormal{g}) = \max(1,\lambda_{1}^{-1})\end{math}
in the moved Euclidean lattice, Mahler's basis bound [\bref{65}]
and{ }constant{ }covolume{ }bound{ }each{ }basis{ }length{ }by{ }\begin{math}\mathnormal{O}(\mathnormal{h}^{\mathnormal{D}-1})\end{math}
in{ }real{ }dimension{ }\begin{math}\mathnormal{D}\end{math}.{ }For{ }\begin{math}\lambda_{1}\geq1/2\end{math}{ }the{ }basis{ }matrices
and{ }their{ }inverses{ }are{ }bounded.{ }The{ }integral{ }multiplication{ }matrices
for{ }an{ }integral{ }basis{ }of{ }\begin{math}\mathcal{O}_{\mathnormal{E}}\end{math}{ }and{ }the{ }Gram{ }entries{ }of{ }these
bases{ }take{ }finitely{ }many{ }values{ }by{ }boundedness{ }in{ }all{ }embeddings.
Identical{ }lists{ }give{ }a{ }rational{ }linear{ }isometry{ }matching{ }the{ }finite
lattices.{ }This{ }proves{ }relative{ }compactness{ }modulo{ }rational{ }translation
in{ }that{ }range.{ }At{ }smaller{ }minima{ }the{ }span{ }of{ }all{ }vectors{ }shorter
than{ }one{ }is{ }isotropic,{ }by{ }integrality{ }of{ }their{ }inner{ }products{ }and
the{ }product{ }formula.{ }In{ }sign{ }coordinates{ }dilate{ }that{ }span{ }by{ }two
and{ }its{ }image{ }by{ }the{ }sign{ }matrix{ }by{ }one{ }half.{ }These{ }spaces{ }are
orthogonal{ }for{ }the{ }Euclidean{ }metric{ }and{ }paired{ }by{ }the{ }form.{ }The
minimum{ }increases{ }to{ }at{ }least{ }\begin{math}\min(2\lambda_{1},1/2)\end{math}{ }since{ }other
vectors{ }shrink{ }by{ }at{ }most{ }two.{ }Iteration{ }gives{ }representatives{ }with
real{ }norms{ }and{ }inverse{ }norms{ }\begin{math}\mathnormal{O}(\mathnormal{h})\end{math}{ }times{ }fixed{ }compact{ }sets.

Consequently{ }a{ }fixed{ }finite{ }datum{ }has{ }a{ }theta{ }functional{ }bounded{ }by
\begin{displaymath}
 \mathnormal{C}(\mathnormal{h}(\mathnormal{g})\mathnormal{h}(\mathnormal{h}'))^{\mathnormal{B}} \mathnormal{p}_{\mathnormal{s}}(\mathnormal{v})
\end{displaymath}
for{ }a{ }real{ }Schwartz{ }seminorm{ }\begin{math}\mathnormal{p}_{\mathnormal{s}}\end{math}.
On{ }a{ }compact{ }set{ }we{ }need{ }only{ }finitely{ }many{ }translates{ }at{ }the{ }finite
places.{ }In{ }rational{ }position{ }coordinates,{ }a{ }Schwartz{ }seminorm{ }of{ }order
greater{ }than{ }the{ }lattice{ }dimension{ }bounds{ }the{ }absolute{ }lattice{ }sum.
Conjugation{ }by{ }the{ }Weil{ }action{ }makes{ }a{ }linear{ }substitution{ }in{ }the
Heisenberg{ }derivatives{ }and{ }coordinate{ }multiplications{ }and{ }preserves
the{ }\begin{math}\mathnormal{L}^{2}\end{math}{ }norm.{ }Applying{ }the{ }Sobolev{ }inequality{ }to{ }the{ }weighted
function{ }now{ }gives{ }the{ }polynomial{ }bound.{ }The{ }same{ }bound{ }works{ }for{ }finite{ }sums
of{ }rational{ }mixed{ }slices{ }with{ }arbitrary{ }coefficients{ }of{ }modulus{ }at
most{ }one,{ }in{ }the{ }integrated{ }variable:{ }its{ }rational{ }action{ }permutes
the{ }indices{ }with{ }phases,{ }and{ }one{ }can{ }take{ }the{ }same{ }absolute{ }lattice
sum{ }in{ }both{ }the{ }retained{ }and{ }the{ }sliced{ }coordinates.

To{ }improve{ }this{ }bound{ }choose{ }a{ }shortest{ }integrated{ }column{ }\begin{math}\mathnormal{d}\end{math},{ }isotropic
at{ }large{ }height,{ }and{ }external{ }integral{ }columns{ }\begin{math}\mathnormal{C}\end{math}{ }spanning{ }the{ }required
space{ }with{ }lengths{ }\begin{math}\mathnormal{O}(\mathnormal{h}(\mathnormal{g})^{\mathnormal{A}})\end{math}.{ }For{ }fixed{ }parabolic{ }slices{ }use{ }a{ }common
integral{ }multiple{ }of{ }the{ }frame{ }\begin{math}(\mathnormal{K},\mathnormal{I})\end{math},{ }where{ }\begin{math}\mathnormal{I}\end{math}{ }denotes{ }the{ }retained
block.{ }Its{ }adjoint{ }annihilates{ }\begin{math}\mathnormal{K}\end{math},{ }so{ }the{ }shifts{ }\begin{math}dzC^{*}\mathnormal{J}_{\mathnormal{X}}\end{math}{ }preserve
the{ }slice{ }index.{ }Rational{ }invariance{ }on{ }the{ }retained{ }coordinates
persists{ }even{ }after{ }including{ }the{ }arbitrary{ }phases.{ }Let{ }\begin{math}\mathnormal{P}_{\mathnormal{Z}}\end{math}{ }denote
averaging{ }on{ }the{ }compact{ }additive{ }quotient{ }of{ }these{ }isotropic{ }shifts.
The{ }dual{ }selected{ }half{ }acts{ }by{ }modulation{ }with{ }coefficient
\begin{math}\mathnormal{d}'^{*}YC'\end{math}{ }in{ }transported{ }coordinates.{ }This{ }row{ }cannot{ }vanish{ }when
\begin{math}YC'\end{math}{ }is{ }surjective.{ }We{ }record{ }why{ }the{ }average{ }vanishes{ }uniformly{ }on{ }the
support.\phantomsection\label{local:modulation} For{ }a{ }frequency{ }\begin{math}\lambda\neq0\end{math}{ }in
the{ }local{ }dual{ }space{ }choose{ }\begin{math}\mathnormal{z}\end{math}{ }with
\begin{math}\psi(\langle \mathnormal{z},\lambda\rangle)\neq1\end{math}.{ }The{ }same{ }\begin{math}\mathnormal{z}\end{math}{ }works{ }in{ }a
neighbourhood{ }of{ }\begin{math}\lambda\end{math}.{ }Compactness{ }of{ }the{ }image{ }of{ }the{ }support
gives{ }finitely{ }many{ }such{ }\begin{math}\mathnormal{z}\end{math}.{ }A{ }single{ }compact{ }open{ }additive
subgroup{ }\begin{math}\mathnormal{U}\end{math}{ }contains{ }them{ }all,{ }by{ }enlarging{ }a{ }lattice.{ }For{ }each
frequency{ }in{ }the{ }image{ }put
\begin{displaymath}
 \mathnormal{I}(\lambda) = \int_{\mathnormal{U}}\psi(\langle \mathnormal{u},\lambda\rangle)\,du
\end{displaymath}
with{ }probability{ }measure.{ }Translating{ }by{ }the{ }corresponding{ }\begin{math}\mathnormal{z}\end{math}
multiplies{ }\begin{math}\mathnormal{I}(\lambda)\end{math}{ }by{ }a{ }scalar{ }different{ }from{ }one{ }and{ }leaves
the{ }integral{ }unchanged.{ }Thus{ }it{ }is{ }zero.{ }The{ }quotient{ }average{ }is
unchanged{ }by{ }first{ }averaging{ }over{ }\begin{math}\mathnormal{U}\end{math},{ }by{ }translation{ }invariance
and{ }Fubini{ }on{ }the{ }compact{ }groups.{ }Hence{ }\begin{math}\mathnormal{P}_{\mathnormal{Z}}\end{math}{ }gives{ }zero{ }there.
Representatives{ }of{ }the{ }quotient{ }can{ }be{ }chosen{ }to{ }fix
the{ }finite{ }datum{ }with{ }real{ }shift{ }lengths
\begin{math}\delta_{0} \ll \mathnormal{h}(\mathnormal{g})^{\mathnormal{A}}/\mathnormal{h}(\mathnormal{h}')\end{math}.{ }Indeed{ }make{ }the{ }finite{ }parameters{ }divisible
by{ }a{ }fixed{ }common{ }integer{ }using{ }additive{ }approximation{ }and{ }then
reduce{ }the{ }infinite{ }parameters{ }by{ }its{ }integral{ }lattice.{ }Idempotence
gives{ }\begin{math}(1-\mathnormal{P}_{\mathnormal{Z}})^{\mathnormal{l}} = 1-\mathnormal{P}_{\mathnormal{Z}}\end{math}.{ }Integrate{ }the{ }\begin{math}\mathnormal{l}\end{math}{ }differences{ }of{ }translates
along{ }their{ }line{ }segments,{ }using{ }one{ }Heisenberg{ }derivative{ }in{ }each.
For{ }\begin{math}\delta_{0}\leq1\end{math}{ }the{ }gain{ }is{ }\begin{math}\mathnormal{O}_{\mathnormal{l}}(\delta_{0}^{\mathnormal{l}})\end{math}{ }with{ }a{ }higher{ }seminorm.
Otherwise{ }absorb{ }\begin{math}\mathnormal{h}(\mathnormal{h}')\end{math}{ }into{ }the{ }exterior{ }height.{ }This{ }proves{ }arbitrary
decay{ }in{ }the{ }integrated{ }height.{ }With{ }\begin{math}\mathnormal{g}\end{math}{ }fixed{ }in{ }the{ }slice{ }calculation
one{ }can{ }choose{ }the{ }phases{ }to{ }give{ }the{ }absolute{ }sum{ }on{ }any{ }finite{ }set.
Monotone{ }convergence{ }gives{ }an{ }integrable{ }majorant{ }on{ }the{ }finite-volume
quotient.{ }The{ }rank{ }condition{ }is{ }precisely{ }invertibility{ }of{ }the
\begin{math}(\mathnormal{K},\mathnormal{I})\end{math}{ }block{ }in{ }the{ }stacked{ }determinant,{ }or{ }of{ }the{ }first{ }square
block{ }at{ }the{ }conjugate{ }place{ }on{ }the{ }column{ }side.{ }This{ }argument{ }also
gives{ }continuity{ }in{ }the{ }real{ }Schwartz{ }space,{ }locally{ }uniformly{ }in
the{ }exterior{ }point.

\paragraph{Nonmatching signatures.}
At a matching index Witt extension [\bref{34}] identifies the rational
orbits.{ }At{ }a{ }different{ }real{ }signature{ }the{ }small{ }side{ }is{ }empty{ }for
a{ }nonsingular{ }index.{ }For{ }the{ }large{ }side{ }the{ }projection
\begin{math}\mathnormal{P}(\mathnormal{Z}) = \mathnormal{Z}(\mathnormal{Z}^{*}JZ)^{-1}\mathnormal{Z}^{*}JZ_{0}\end{math}{ }onto{ }the{ }frame{ }plane{ }is{ }smooth{ }and{ }unchanged
by{ }replacing{ }\begin{math}\mathnormal{Z}\end{math}{ }by{ }\begin{math}ZB\end{math}.{ }A{ }bump{ }near{ }\begin{math}\mathnormal{Z}_{0}\end{math}{ }on{ }this{ }projection{ }and
another{ }on{ }\begin{math}\mathnormal{k}(\mathnormal{P})^{-1}\mathnormal{Z}\end{math}{ }force{ }the{ }whole{ }frame{ }into{ }the{ }desired{ }open
signature{ }class.{ }A{ }smooth{ }local{ }section{ }\begin{math}\mathnormal{k}\end{math}{ }exists{ }by{ }the{ }orbit
submersion.{ }The{ }second{ }cutoff{ }also{ }bounds{ }the{ }inverse{ }Gram{ }norm,{ }so
extension{ }by{ }zero{ }gives{ }a{ }smooth{ }compactly{ }supported{ }family{ }of{ }slices.
Partial{ }Fourier{ }inversion{ }realizes{ }the{ }family{ }in{ }Schwartz{ }space.

For{ }the{ }auxiliary{ }comparison{ }\begin{math}\mathnormal{U}\end{math}{ }is{ }negative{ }definite{ }and{ }the{ }top
large{ }vector{ }must{ }be{ }arbitrary.{ }At{ }an{ }offending{ }place,{ }carry{ }a
positive{ }vector{ }of{ }the{ }image{ }to{ }a{ }positive{ }coordinate.{ }Its{ }negative
projection{ }vanishes,{ }so{ }the{ }negative{ }projections{ }of{ }the{ }frame{ }span
at{ }most{ }\begin{math}\mathnormal{b}-1\end{math}{ }dimensions.{ }Write{ }\begin{math}\mathnormal{q} = \mathnormal{q}(\mathnormal{W}_{1})\end{math}.{ }A{ }coherent{ }label{ }on{ }the
remaining{ }oscillator{ }adds{ }at{ }most{ }\begin{math}\mathnormal{q}\end{math}{ }negative-row{ }columns{ }paired
with{ }negative{ }signs{ }in{ }\begin{math}\mathnormal{W}_{1}\end{math}.{ }There{ }remains{ }a{ }negative{ }unit{ }vector
perpendicular{ }to{ }all{ }these{ }columns{ }in{ }dimension{ }\begin{math}\mathnormal{b}+\mathnormal{q}\end{math}.{ }Rotation
of{ }this{ }line{ }by{ }\begin{math}\bar{\zeta}\end{math}{ }fixes{ }the{ }frame.{ }Its{ }vacuum{ }contributes
\begin{math}\zeta^{2\mathnormal{j}-\mathnormal{q}-(\mathnormal{j}-\mu)}\end{math}{ }in{ }the{ }compact{ }character{ }convention.
The{ }exponent{ }\begin{math}\mathnormal{j}-\mathnormal{q}+\mu\end{math}{ }is{ }positive.{ }Indeed{ }\begin{math}\mathnormal{q} \leq \mathnormal{j}\end{math}{ }and{ }\begin{math}\mu > 0\end{math}.
In{ }the{ }exponential{ }generating{ }series{ }of{ }the{ }coherent{ }vector{ }the
potential{ }negative{ }powers{ }come{ }from{ }the{ }equal{ }negative{ }signs,{ }whose
coordinates{ }on{ }this{ }line{ }vanish.{ }Thus{ }its{ }circle{ }average{ }vanishes.
The{ }circle{ }may{ }depend{ }on{ }the{ }label.{ }Average{ }over{ }the{ }entire{ }compact
negative{ }unitary{ }subgroup{ }fixing{ }the{ }frame,{ }inserting{ }this{ }circle
average{ }on{ }the{ }right{ }for{ }each{ }label.{ }Haar{ }invariance{ }makes{ }the{ }result
zero{ }independently{ }of{ }the{ }label.{ }The{ }coherent{ }expansion{ }with{ }finite
Schwartz{ }moments{ }gives{ }zero{ }on{ }all{ }vectors.{ }In{ }the{ }unfolded{ }integral
right{ }translation{ }by{ }this{ }compact{ }subgroup{ }of{ }the{ }real{ }stabilizer
preserves{ }measure,{ }proving{ }the{ }required{ }off-class{ }assertion.

\paragraph{Normalization at the matching index.}
Write{ }\begin{math}\mathnormal{q}_{0} = \alpha \mathnormal{x}_{\mathnormal{U}} \mathnormal{B}\end{math}{ }for{ }the{ }frame{ }action,{ }with{ }\begin{math}\mathnormal{B}_{\mathnormal{f}}\mathnormal{k}\end{math}{ }unitary.
For{ }the{ }finite{ }slice{ }to{ }contribute,{ }the{ }moved{ }columns{ }multiplied{ }by
\begin{math}\mathnormal{k}\end{math}{ }must{ }be{ }integral{ }with{ }Gram{ }matrix{ }\begin{math}\mathnormal{I}_{\mathnormal{b}}\end{math}.{ }The{ }adjoint{ }is{ }then{ }an
integral{ }retraction.{ }By{ }the{ }integral{ }basis{ }argument{ }above{ }we{ }can{ }move
the{ }columns{ }into{ }the{ }standard{ }orbit{ }by{ }a{ }compact{ }adjustment.{ }The
element{ }left{ }over{ }preserves{ }both{ }the{ }block{ }and{ }its{ }orthogonal
complement.{ }Writing{ }\begin{math}\mathnormal{x} = (\mathnormal{y}^{-1}\mathnormal{B})_{\mathnormal{f}}\end{math}{ }for
the{ }moved{ }square{ }block,{ }\begin{math}xk\end{math}{ }is{ }unitary{ }and{ }integral,{ }so{ }\begin{math}\mathnormal{x}^{-1}\end{math}
is{ }integral{ }too.{ }The{ }residual{ }determinants{ }split{ }by{ }block{ }triangularity.
On{ }units{ }\begin{math}\widetilde{\nu}(\mathnormal{x}) = \chi(\mathnormal{x})\chi(\bar{\mathnormal{x}})^{-1}\end{math}{ }in{ }determinant
notation.{ }Hence{ }\begin{math}\chi(\mathnormal{x})^{-1}\widetilde{\nu}(\mathnormal{x}) = \chi(\bar{\mathnormal{x}})^{-1}\end{math}
in{ }the{ }two{ }readings.{ }On{ }norm-one{ }determinants{ }\begin{math}\widetilde{\nu}(\mathnormal{y})
= \nu(\mathnormal{y})^{2}\end{math},{ }cancelling{ }the{ }change{ }of{ }the{ }integrated{ }character.
The{ }first-block{ }translation{ }and{ }central{ }phase{ }are{ }the{ }same{ }in{ }the
two{ }slices.{ }The{ }retained{ }second-block{ }integral{ }is{ }the{ }constant
equal-rank{ }period{ }\begin{math}\mathnormal{I}_{\nu}(\mathnormal{w})\end{math}.

At{ }infinity{ }prescribe{ }the{ }small{ }slice{ }to{ }be{ }a{ }multiple{ }of
\begin{math}\sigma(\mathnormal{Z}_{0}\mathnormal{B})\prod_{\tau}|\det \mathnormal{B}_{\tau}|^{2(\mathnormal{j}+\mu_{\tau})}\mathnormal{v}\end{math}.
Its{ }opposite{ }zero{ }slice{ }is{ }the{ }integral{ }with{ }respect{ }to{ }additive
Fourier{ }measure,{ }hence{ }can{ }be{ }normalized{ }to{ }\begin{math}\mathnormal{v}\end{math}.{ }Use{ }the{ }same{ }multiple
on{ }the{ }large{ }chart{ }with{ }the{ }two{ }bumps{ }above,{ }the{ }translate{ }by{ }\begin{math}\mathnormal{k}(\mathnormal{P})\end{math}
of{ }\begin{math}\mathnormal{v} \otimes \mathnormal{w}\end{math},{ }and{ }the{ }factor
\begin{math}\prod_{\tau}\overline{\det \mathnormal{Z}'_{1,\tau}}^{\,2\mu_{\tau}}\end{math}{ }for
\begin{math}\mathnormal{Z}' = \mathnormal{k}(\mathnormal{P})^{-1}\mathnormal{Z}\end{math}.{ }On{ }a{ }moved{ }frame{ }\begin{math}\mathnormal{h}^{-1}\mathnormal{Z}_{0}\end{math}{ }one{ }has{ }\begin{math}hk(\mathnormal{P})\end{math}
block{ }diagonal.{ }Absorb{ }this{ }element{ }in{ }the{ }integrated{ }block{ }variables.
The{ }first-block{ }scalar{ }ratio{ }is
\begin{displaymath}
 \frac{\bar{\mathnormal{d}}^{\,2\mu_{\tau}}}{|\mathnormal{d}|^{2(\mathnormal{j}+\mu_{\tau})}}
 = \big((\mathnormal{d}/|\mathnormal{d}|)^{2\mu_{\tau}}|\mathnormal{d}|^{2\mathnormal{j}}\big)^{-1}.
\end{displaymath}
It{ }cancels{ }the{ }variable{ }part{ }of{ }the{ }character{ }and{ }modulus{ }of{ }\begin{math}\mathnormal{q}_{0}\end{math}.
The{ }remaining{ }block{ }quotient{ }is{ }supported{ }in{ }the{ }compact{ }images{ }of
the{ }section{ }and{ }the{ }finite{ }compact,{ }with{ }weight{ }positive{ }near{ }the
identity.{ }Thus{ }its{ }mass{ }\begin{math}\mathnormal{R}\end{math}{ }is{ }fixed{ }and{ }strictly{ }positive.{ }In{ }the
vacuum{ }normalization{ }of{ }the{ }top{ }coefficient{ }the{ }surviving{ }scalar{ }is
\begin{displaymath}
 \mathnormal{R}\,\frac{\kappa_{\mathnormal{D}}^{+}}{\kappa_{\mathnormal{D}}^{-}}
 |\det(\alpha \mathnormal{x}_{\mathnormal{U}})|_{\mathnormal{E}}^{\mathnormal{j}}\,\epsilon\,
 \widetilde{\nu}(\det(\alpha \mathnormal{x}_{\mathnormal{U}}))\,\mathnormal{I}_{\nu}(\mathnormal{w}).
\end{displaymath}
Here{ }\begin{math}\epsilon\end{math}{ }is{ }the{ }unit{ }from{ }the{ }ordered{ }frame{ }evaluated{ }by{ }the
residue{ }character.{ }No{ }choice{ }of{ }a{ }real{ }bump{ }uses{ }the{ }finite{ }twist.

\arithmeticsubsection{The two real cone operators}

Let{ }the{ }lower{ }spaces{ }be{ }\begin{math}\mathnormal{W},\mathnormal{V}\end{math}{ }of{ }dimensions{ }\begin{math}\mathnormal{N},\mathnormal{a}\end{math}{ }and{ }write
\begin{math}\mathnormal{W}^{+} = \mathnormal{H}\perp \mathnormal{W}\end{math},{ }\begin{math}\mathnormal{V}^{+} = \mathnormal{H}\perp \mathnormal{V}\end{math}.
The{ }real{ }cone{ }operator{ }is{ }integration{ }of{ }the{ }mixed{ }line{ }slice{ }of
\begin{math}\omega(1,\mathnormal{k})\mathnormal{v}^{+}\end{math}{ }over{ }the{ }compact{ }\begin{math}\mathnormal{k}\end{math}{ }and{ }\begin{math}\lambda \in \mathnormal{E}_{\infty}^{\times}\end{math}
with{ }weight
\begin{displaymath}
 |\lambda|_{\mathnormal{E}}^{\mathnormal{x}}\prod_{\tau}(\lambda_{\tau}/|\lambda_{\tau}|)^{2\mu_{\tau}},
 \qquad \mathnormal{x} > 0 .
\end{displaymath}
The{ }line{ }slice{ }is{ }in{ }the{ }appropriate{ }one{ }of{ }the{ }two{ }polarizations.
Every{ }lower{ }Schwartz{ }seminorm{ }of{ }it{ }is{ }bounded{ }by{ }a{ }rapidly{ }decreasing
function{ }of{ }the{ }real{ }line{ }coordinates,{ }uniformly{ }over{ }the{ }compact.
Near{ }zero{ }the{ }local{ }radial{ }weight{ }is{ }\begin{math}\mathnormal{r}^{2\mathnormal{x}}dr/\mathnormal{r}\end{math},{ }which{ }is{ }integrable.
Thus{ }this{ }is{ }a{ }continuous{ }operator.{ }Two{ }distinct{ }preimage{ }statements
are{ }useful.

\paragraph{A local construction for equal ranks.}
For{ }the{ }positive{ }branch{ }choose{ }an{ }isotropic{ }generator{ }\begin{math}\mathnormal{b}_{0}\end{math}{ }in{ }\begin{math}\mathnormal{V}^{+}\end{math}.
The{ }real{ }orbit{ }map{ }\begin{math}\mathnormal{h} \mapsto hb_{0}\end{math}{ }admits{ }a{ }smooth{ }section{ }\begin{math}\mathnormal{h}(\mathnormal{x})\end{math}
near{ }\begin{math}\mathnormal{b}_{0}\end{math}{ }on{ }the{ }nonzero{ }isotropic{ }cone.{ }Choose{ }a{ }hyperbolic{ }basis.
Prescribing{ }the{ }image{ }under{ }the{ }derivative{ }fixes{ }one{ }column{ }of{ }a
skew-adjoint{ }matrix{ }and{ }therefore{ }also{ }the{ }adjoint{ }row.{ }Their{ }common
entry{ }gives{ }the{ }sole{ }compatibility{ }condition
\begin{math}\operatorname{Re}\langle \mathnormal{b}_{0},\mathnormal{y}\rangle = 0\end{math}.{ }This{ }is{ }precisely{ }the
equation{ }of{ }the{ }tangent{ }space,{ }so{ }the{ }orbit{ }map{ }is{ }a{ }submersion.{ }Extend{ }the{ }section{ }locally{ }by
a{ }smooth{ }retraction{ }to{ }the{ }cone.{ }Extend{ }any{ }lower{ }vector{ }through{ }the
second{ }zero{ }projection{ }by{ }a{ }Schwartz{ }function{ }of{ }value{ }one{ }at{ }zero.
Prescribe{ }its{ }first{ }mixed{ }slices{ }to{ }be{ }its{ }translates{ }by{ }\begin{math}\mathnormal{h}(\mathnormal{x})\end{math}{ }times
a{ }nonnegative{ }smooth{ }bump{ }supported{ }in{ }the{ }chart{ }and{ }positive{ }at
\begin{math}\mathnormal{b}_{0}\end{math}.{ }This{ }gives{ }an{ }upper{ }Schwartz{ }vector{ }by{ }inversion.

At{ }\begin{math}\mathnormal{x} = \mathnormal{k}^{-1}\mathnormal{b}_{0}\lambda\end{math}{ }the{ }product{ }\begin{math}kh(\mathnormal{x})\end{math}{ }multiplies{ }\begin{math}\mathnormal{b}_{0}\end{math}{ }by
\begin{math}\lambda\end{math}.{ }The{ }line{ }unipotent{ }acts{ }trivially{ }on{ }the{ }second{ }zero
projection.{ }Its{ }Levi{ }gives{ }the{ }dilation{ }\begin{math}|\lambda|_{\mathnormal{E}}^{\mathnormal{N}/2}\end{math}{ }and
angular{ }character{ }\begin{math}\prod_{\tau}(\lambda_{\tau}/|\lambda_{\tau}|)^{-2\mu_{\tau}}\end{math}
in{ }the{ }equal-rank{ }normalization.{ }The{ }latter{ }cancels{ }in{ }the{ }cone.
The{ }remaining{ }lower{ }unitary{ }transformation{ }disappears{ }by{ }translating
the{ }variable{ }of{ }the{ }lower{ }period.{ }The{ }multiplier{ }is{ }the{ }integral{ }of
the{ }bump{ }at{ }\begin{math}\mathnormal{k}^{-1}\mathnormal{b}_{0}\lambda\end{math}{ }times{ }\begin{math}|\lambda|_{\mathnormal{E}}^{\mathnormal{x}+\mathnormal{N}/2}\end{math}.{ }It{ }is
positive{ }near{ }\begin{math}(1,1)\end{math}{ }and{ }supported{ }with{ }the{ }moduli{ }of{ }\begin{math}\lambda\end{math}
bounded{ }above{ }and{ }away{ }from{ }zero.{ }Dividing{ }by{ }it{ }realizes{ }the{ }desired
\emph{period} of{ }the{ }lower{ }vector.{ }This{ }argument{ }need{ }not{ }give{ }a{ }right
inverse{ }on{ }individual{ }vectors.

\paragraph{Determinants in the two polarizations.}
In{ }the{ }auxiliary{ }tower{ }start{ }from{ }a{ }positive{ }definite{ }\begin{math}\mathnormal{J}\end{math}{ }of{ }rank
\begin{math}2\mathnormal{k}_{0}\end{math},{ }and{ }take{ }lower{ }spaces{ }\begin{math}\mathnormal{W} = \mathnormal{J}\perp \mathnormal{H}^{\mathnormal{q}}\end{math},{ }\begin{math}\mathnormal{V} = \mathnormal{H}^{\mathnormal{q}}\end{math},
\begin{math}\mu_{\tau} = \mathnormal{k}_{0}+\mathnormal{m}_{\tau}\end{math},{ }\begin{math}\mathnormal{m}_{\tau}\geq0\end{math}.{ }At{ }one{ }real{ }place{ }abbreviate
\begin{math}\mathnormal{m} = \mathnormal{m}_{\tau}\end{math}.{ }At{ }the{ }upper{ }step{ }put{ }\begin{math}\mathnormal{q}' = \mathnormal{q}+1\end{math}.{ }Use{ }the{ }conjugate
determinants{ }on{ }the{ }equal-sign{ }blocks,{ }with{ }exponents{ }\begin{math}\mathnormal{m},\mathnormal{m}+2\mathnormal{k}_{0}\end{math}
respectively.{ }Select{ }\begin{math}\mathnormal{q}'\end{math}{ }of{ }the{ }\begin{math}2\mathnormal{k}_{0}+\mathnormal{q}'\end{math}{ }positive{ }columns{ }and{ }all
\begin{math}\mathnormal{q}'\end{math}{ }negative{ }columns,{ }compatibly{ }with{ }the{ }lower{ }choices.{ }These{ }are
square{ }minors{ }using{ }all{ }rows{ }in{ }their{ }respective{ }signs.{ }For{ }the
integrated{ }compact{ }the{ }bare{ }vacuum{ }exponents{ }after{ }splitting{ }are
\begin{displaymath}
 (\mathnormal{k}_{0}+\mathnormal{q}')-\mu_{\tau}-\mathnormal{q}' = -\mathnormal{m},\qquad
 (\mathnormal{k}_{0}+\mathnormal{q}')-\mu_{\tau}-(2\mathnormal{k}_{0}+\mathnormal{q}') = -\mathnormal{m}-2\mathnormal{k}_{0} .
\end{displaymath}
These{ }counts{ }use{ }one{ }negative{ }vacuum{ }contribution{ }per{ }opposite-sign
column.{ }In{ }the{ }inverse{ }pullback{ }the{ }conjugate{ }row{ }determinants
give{ }the{ }opposite{ }exponents.{ }Hence{ }the{ }compact{ }average{ }leaves{ }this
vector{ }unchanged.

Here{ }is{ }one{ }way{ }to{ }check{ }that{ }reading{ }these{ }determinants{ }in{ }the{ }mixed
model{ }introduces{ }no{ }lower{ }Hermite{ }terms.{ }The{ }removed{ }Hom{ }space
splits{ }into{ }the{ }common{ }isotropic{ }summand
\begin{displaymath}
 \operatorname{Hom}(\mathnormal{W} \oplus \mathnormal{L}^{*},\mathnormal{B}) \oplus
 \operatorname{Hom}(\mathnormal{L}^{*},\mathnormal{V})
\end{displaymath}
and{ }its{ }dual,{ }together{ }with{ }the{ }paired{ }pivots
\begin{math}\operatorname{Hom}(\mathnormal{L},\mathnormal{B})\end{math}{ }and{ }\begin{math}\operatorname{Hom}(\mathnormal{L}^{*},\mathnormal{B}^{*})\end{math}.
Here{ }\begin{math}\mathnormal{L},\mathnormal{L}^{*}\end{math}{ }and{ }\begin{math}\mathnormal{B},\mathnormal{B}^{*}\end{math}{ }denote{ }the{ }two{ }ordered{ }pairs{ }of{ }lines.
The{ }trace{ }form{ }pairs{ }each{ }matrix{ }unit{ }with{ }the{ }unit{ }between{ }the
dual{ }coordinates.{ }In{ }either{ }model{ }the{ }resulting{ }position{ }space{ }of
the{ }removed{ }variables{ }is{ }complex{ }isotropic{ }of{ }half{ }dimension.
Projection{ }to{ }its{ }positive{ }part{ }is{ }an{ }isomorphism{ }since{ }a{ }vector
in{ }its{ }kernel{ }would{ }be{ }simultaneously{ }null{ }and{ }negative{ }definite.
The{ }position{ }space{ }is{ }thus{ }the{ }graph{ }of{ }a{ }unitary{ }from{ }the{ }positive
to{ }the{ }negative{ }part{ }in{ }orthonormal{ }sign{ }coordinates.{ }The{ }associated
dual{ }adapted{ }space{ }is{ }the{ }graph{ }of{ }the{ }negative{ }of{ }this{ }unitary.
This{ }last{ }assertion{ }follows{ }by{ }the{ }sign{ }involution,{ }which{ }exchanges
the{ }two{ }isotropic{ }generators{ }of{ }each{ }adapted{ }plane.{ }Possible
minus{ }signs{ }on{ }retained{ }sign{ }vectors{ }do{ }not{ }change{ }the{ }dual{ }subspace.

In{ }these{ }graph{ }coordinates{ }the{ }two{ }real{ }creation{ }operators{ }on{ }a
coordinate{ }\begin{math}\mathnormal{z} = \mathnormal{x}+iy\end{math}{ }of{ }a{ }Gaussian{ }\begin{math}\mathnormal{G} = \exp(-\mathnormal{c}|\mathnormal{z}|^{2})\end{math}{ }can{ }be{ }combined
as{ }a{ }fixed{ }nonzero{ }multiple{ }of
\begin{math}\bar{\mathnormal{z}}-\mathnormal{c}^{-1}\partial_{\mathnormal{z}}\end{math}{ }and{ }\begin{math}\mathnormal{z}-\mathnormal{c}^{-1}\partial_{\bar{\mathnormal{z}}}\end{math}.
Indeed{ }the{ }real{ }creation{ }operators{ }in{ }\begin{math}\mathnormal{x},\mathnormal{y}\end{math}{ }are{ }proportional{ }to
\begin{math}\mathnormal{x}-(2\mathnormal{c})^{-1}\partial_{\mathnormal{x}}\end{math}{ }and{ }\begin{math}\mathnormal{y}-(2\mathnormal{c})^{-1}\partial_{\mathnormal{y}}\end{math}.
The{ }first{ }complex{ }combination{ }sends{ }\begin{math}\bar{\mathnormal{z}}^{\mathnormal{l}}\mathnormal{G}\end{math}{ }to
\begin{math}2\bar{\mathnormal{z}}^{\mathnormal{l}+1}\mathnormal{G}\end{math}.{ }The{ }positive{ }projection{ }supplies{ }just{ }this
combination{ }in{ }conjugate-positive{ }coordinates.{ }The{ }same{ }calculation
in{ }several{ }coordinates{ }commutes{ }with{ }unitary{ }changes{ }of{ }their{ }basis.
For{ }a{ }product{ }involving{ }only{ }conjugate-positive{ }variables,{ }evaluate
the{ }corresponding{ }homogeneous{ }polynomial{ }on{ }this{ }projection{ }and
multiply{ }by{ }the{ }Gaussian.{ }The{ }normalization{ }is{ }nonzero{ }and{ }depends
only{ }on{ }the{ }degree.{ }The{ }same{ }calculation{ }works{ }in{ }the{ }other
polarization.{ }Equivalently,{ }Fourier
transformation{ }of{ }\begin{math}\bar{\mathnormal{z}}^{\mathnormal{l}}\mathnormal{G}\end{math}{ }differentiates{ }a{ }Gaussian{ }in{ }just
one{ }Wirtinger{ }direction{ }and{ }gives{ }a{ }monomial{ }of{ }degree{ }\begin{math}\mathnormal{l}\end{math}{ }in{ }the
dual{ }coordinate{ }with{ }its{ }conjugate{ }reading.

In{ }orthonormal{ }signs{ }write{ }the{ }generators{ }as
\begin{math}(\mathnormal{w}_{+}\pm \mathnormal{w}_{-})/\sqrt2\end{math}{ }and{ }\begin{math}(\mathnormal{v}_{+}\pm \mathnormal{v}_{-})/\sqrt2\end{math}.{ }A{ }remaining{ }line
coordinate{ }sends{ }one{ }generator{ }to{ }\begin{math}\lambda\end{math}{ }times{ }its{ }counterpart
and{ }the{ }other{ }to{ }zero.{ }The{ }two{ }diagonal{ }equal-sign{ }entries{ }are
both{ }\begin{math}\lambda/2\end{math}{ }in{ }either{ }choice,{ }since{ }the{ }two{ }negative{ }signs
cancel.{ }No{ }old-to-new{ }entries{ }survive{ }the{ }common{ }zero{ }restrictions.
The{ }fixed{ }scale{ }and{ }the{ }two{ }extra{ }pivot{ }columns{ }of{ }the{ }minor{ }can
absorb{ }the{ }constants.{ }The{ }product{ }therefore{ }acquires{ }exactly
\begin{math}\bar{\lambda}^{2\mathnormal{m}+2\mathnormal{k}_{0}}\end{math}{ }up{ }to{ }a{ }fixed{ }nonzero{ }factor.{ }The{ }angular
part{ }cancels,{ }leaving{ }per{ }real{ }place{ }a{ }positive{ }radial{ }integral
\begin{displaymath}
 \int_{0}^{\infty} \mathnormal{e}^{-\mathnormal{c} \mathnormal{r}^{2}}\mathnormal{r}^{2\mathnormal{x}+2\mu_{\tau}}\frac{dr}{\mathnormal{r}}
 = \frac{\Gamma(\mathnormal{x}+\mu_{\tau})}{2\mathnormal{c}^{\mathnormal{x}+\mu_{\tau}}} .
\end{displaymath}
The{ }retained{ }polynomial{ }is{ }the{ }lower{ }determinant{ }vector.{ }This
constructs{ }preimages{ }on{ }that{ }family{ }for{ }either{ }branch,{ }down{ }to
the{ }empty{ }product{ }on{ }\begin{math}\mathnormal{V} = 0\end{math}.

\paragraph{Eliminating the unknown equal-rank norm.}
For{ }\begin{math}\mathnormal{Y} = \mathnormal{H}\perp \mathnormal{J}\end{math},{ }the{ }integrated{ }rank{ }equals{ }the{ }exterior{ }rank.
In{ }the{ }frame{ }reduction{ }\begin{math}\mathnormal{b} = 0\end{math}{ }the{ }normalized{ }finite{ }partner{ }is{ }a
scalar,{ }so{ }the{ }signed{ }period{ }is{ }right{ }invariant{ }at{ }a{ }chosen{ }split
place{ }for{ }the{ }exterior{ }character{ }\begin{math}\nu^{-1}\upsilon^{\dim Y/2}\end{math}.
Strong approximation [\bref{57}] on \begin{math}SU(\mathnormal{Y})\end{math} applies since its local
group{ }is{ }\begin{math}\mathrm{SL}_{\dim Y}\end{math}{ }and{ }\begin{math}\dim Y\geq2\end{math}.{ }If{ }\begin{math}\mathnormal{r}_{\mathnormal{i}} \mathnormal{s}_{\mathnormal{i}}\end{math}
with{ }\begin{math}\mathnormal{r}_{\mathnormal{i}}\end{math}{ }rational{ }and{ }\begin{math}\mathnormal{s}_{\mathnormal{i}}\end{math}{ }supported{ }at{ }that{ }place{ }approximate{ }an
adelic{ }special{ }unitary{ }element,{ }then
\begin{math}\mathnormal{I}_{\nu}(\mathnormal{r}_{\mathnormal{i}} \mathnormal{s}_{\mathnormal{i}} \mathnormal{g}) = \mathnormal{I}_{\nu}(\mathnormal{g})\end{math}{ }by{ }conjugating{ }\begin{math}\mathnormal{s}_{\mathnormal{i}}\end{math}{ }through{ }\begin{math}\mathnormal{g}\end{math}.
Consequently{ }only{ }the{ }determinant{ }matters.{ }Average{ }over{ }the{ }line
radical,{ }which{ }has{ }determinant{ }one.{ }The{ }equal-rank{ }modulus{ }and
character{ }in{ }the{ }line{ }integral{ }combine{ }as
\begin{math}\widetilde{\nu}(\lambda \mathnormal{u})|\lambda \mathnormal{u}|_{\mathnormal{E}}^{\mathnormal{a}+1}\end{math}{ }at{ }exterior{ }line
scalar{ }\begin{math}\mathnormal{u}\end{math}.{ }Translation{ }of{ }\begin{math}\lambda\end{math}{ }removes{ }\begin{math}\mathnormal{u}\end{math}.{ }Every{ }norm-one
idele{ }is{ }\begin{math}\mathnormal{u}/\bar{\mathnormal{u}}\end{math}{ }placewise{ }by{ }\begin{math}\mathnormal{u} = 1+\eta\end{math}{ }for{ }\begin{math}\eta \neq -1\end{math}
and{ }a{ }trace-zero{ }element{ }otherwise.{ }At{ }unramified{ }places{ }divide{ }by
a{ }base{ }uniformizer{ }power{ }to{ }choose{ }a{ }unit{ }and{ }use{ }\begin{math}(\eta_{1},1)\end{math}
at{ }split{ }places.{ }Thus{ }the{ }period{ }is{ }constant.

If{ }for{ }one{ }admissible{ }\begin{math}\nu_{0}\end{math}{ }every{ }real{ }vector{ }had{ }zero{ }equal-rank
period{ }on{ }\begin{math}\mathnormal{Y}\end{math},{ }the{ }top{ }large{ }integral{ }for{ }\begin{math}\mathnormal{U} = -\mathnormal{J}\end{math}{ }would{ }have{ }zero
matching{ }coefficients{ }even{ }for{ }arbitrary{ }real{ }input.{ }Indeed{ }after
unfolding{ }a{ }pure{ }tensor{ }on{ }the{ }two{ }retained{ }blocks{ }has{ }that{ }period
as{ }a{ }factor.{ }Finite{ }tensor{ }sums{ }are{ }dense{ }by{ }Hermite{ }expansion{ }and
the{ }slice{ }estimate{ }gives{ }continuity.{ }The{ }negative-line{ }argument
treats{ }other{ }signatures.{ }Propagation{ }then{ }annihilates{ }all{ }the{ }standard
large{ }integrals.{ }Apply{ }the{ }determinant{ }preimages{ }through{ }\begin{math}2\mathnormal{k}_{0}+1\end{math}
steps,{ }with{ }the{ }nonzero{ }Tate{ }factors{ }of{ }the{ }preceding{ }grid{ }calculation.
The{ }bottom{ }integral{ }on{ }\begin{math}(\mathnormal{J},0)\end{math}{ }is{ }the{ }positive{ }rank-zero{ }volume,
a{ }contradiction.{ }Fix{ }one{ }vector{ }\begin{math}\mathnormal{w}\end{math}{ }with{ }nonzero{ }value{ }at{ }\begin{math}\nu_{0}\end{math}.
In{ }the{ }two{ }definite{ }comparisons{ }of{ }the{ }equal-rank{ }calculation{ }use{ }this{ }same{ }\begin{math}\mathnormal{w}\end{math}{ }and
the{ }output{ }of{ }the{ }first{ }comparison{ }as{ }the{ }small{ }test{ }in{ }the{ }second.
The{ }common{ }middle{ }kernel{ }has{ }the{ }identical{ }two{ }splitting{ }characters
\begin{math}\nu^{-1}\upsilon^{\mathnormal{k}_{0}}\end{math}{ }and{ }identical{ }ordered{ }unit{ }determinant{ }test.
Integrating{ }in{ }both{ }orders{ }gives{ }\begin{math}\mathnormal{c}_{1}\mathnormal{c}_{2} = \xi\end{math}{ }after{ }cancelling{ }the
common{ }rank-zero{ }and{ }definite{ }volumes.{ }The{ }scalar{ }\begin{math}\xi\end{math}{ }is{ }fixed
by{ }the{ }real{ }construction{ }and{ }is{ }nonzero{ }at{ }\begin{math}\nu_{0}\end{math}.{ }The{ }reciprocal
\begin{math}\Pi\end{math}{ }factors{ }therefore{ }give{ }a{ }positive{ }constant
\begin{math}|\mathnormal{I}_{\nu}(\mathnormal{w})|^{2}/\Pi(\mathnormal{k}_{0}+1)\end{math}{ }for{ }all{ }admissible{ }twists.{ }The
equal-rank{ }positive{ }preimages{ }now{ }transport{ }this{ }normalization{ }up
additional{ }planes.{ }For{ }the{ }actual{ }square{ }take{ }\begin{math}\mathnormal{k}_{0} = \mathnormal{N}_{\mathrm{low}}/2-\mathnormal{q}_{*}\end{math}
with{ }\begin{math}\mathnormal{N}_{\mathrm{low}} = \dim W_{*}\end{math}{ }and{ }\begin{math}\mathnormal{q}_{*} = \mathnormal{q}(\mathnormal{W}_{*})\end{math}.{ }The{ }hypotheses{ }give
\begin{math}1 \leq \mathnormal{k}_{0} \leq \mu_{\tau}\end{math}.{ }Removing{ }\begin{math}\mathnormal{b}+1\end{math}{ }planes{ }leaves{ }\begin{math}\mathnormal{q}_{*}-\mathnormal{q}_{\mathnormal{b}}\end{math}
negative{ }signs{ }since{ }the{ }upper{ }count{ }is{ }\begin{math}\mathnormal{b}-\mathnormal{q}_{\mathnormal{b}}+\mathnormal{q}_{*}+1\end{math}.
The{ }zero{ }slice{ }admits{ }any{ }prescribed{ }small{ }real{ }vector{ }by{ }multiplying
by{ }Schwartz{ }factors{ }of{ }value{ }one.{ }At{ }each{ }step{ }the{ }ratio{ }of{ }squared
multipliers{ }is{ }\begin{math}\Pi(\mathnormal{e}+1)/\Pi(\mathnormal{e})\end{math}{ }up{ }to{ }a{ }fixed{ }positive{ }factor.
This{ }proves{ }the{ }stated{ }dependence{ }on{ }the{ }conductor{ }and{ }the{ }incomplete
values{ }under{ }the{ }mixed-model{ }laws.{ }It{ }uses{ }a{ }preimage{ }of{ }the{ }specified
period,{ }so{ }no{ }surjectivity{ }of{ }a{ }general{ }negative-branch{ }cone{ }operator
is{ }needed.

\arithmeticsection{Real signs, product tests and adjunction in the two grids}

We{ }use{ }the{ }real{ }Hom{ }action{ }with{ }target{ }compact{ }vacuum{ }weights
\begin{math}(\gamma-\mathnormal{q},\gamma-\mathnormal{p})\end{math}{ }for{ }a{ }source{ }of{ }signature{ }\begin{math}(\mathnormal{p},\mathnormal{q})\end{math}.
On{ }a{ }target{ }of{ }signature{ }\begin{math}(\mathnormal{p}',\mathnormal{q}')\end{math}{ }the{ }corresponding{ }source
weights{ }are{ }\begin{math}(\mathnormal{q}'-\gamma',\mathnormal{p}'-\gamma')\end{math}.{ }This{ }follows{ }by{ }counting
opposite-sign{ }pairs{ }in{ }the{ }inverse{ }negative-block{ }determinant.
Passing{ }to{ }the{ }tensor{ }action{ }by{ }\begin{math}\mathnormal{g} \mapsto \mathnormal{g}^{-\mathnormal{t}}\end{math}{ }reverses{ }compact
orders{ }and{ }negates{ }the{ }entries{ }on{ }the{ }source.

\arithmeticsubsection{Inserting, deleting and pairing a string}

Let{ }\begin{math}\widetilde{\lambda}\end{math}{ }denote{ }a{ }doubled{ }entry{ }before{ }the{ }odd-step
lowering{ }in{ }\begin{math}\mathnormal{V}\end{math}.{ }Write{ }\begin{math}\mathnormal{A} = (\mathnormal{s}+1-\kappa)_{+}\end{math}{ }on{ }the{ }stem.{ }At{ }offset{ }\begin{math}\mathnormal{o}\end{math}
and{ }vertical{ }length{ }\begin{math}\mathnormal{b}\end{math},{ }the{ }parity{ }exponent{ }for{ }the{ }sign{ }is
\begin{math}\mathnormal{o}+\mathnormal{A}+\min((\mathnormal{A}-\mathnormal{o})_{+},\mathnormal{b})\end{math}.{ }Increasing{ }\begin{math}\mathnormal{b}\end{math}{ }by{ }one{ }changes{ }this{ }parity
precisely{ }for{ }\begin{math}\mathnormal{A} \geq \mathnormal{o}+\mathnormal{b}+1\end{math}.{ }In{ }\begin{math}\mathnormal{V}\end{math}{ }the{ }difference
\begin{math}2\lfloor \mathnormal{N}/2\rfloor-\mathnormal{N}\end{math}{ }is{ }\begin{math}-1\end{math}{ }when{ }\begin{math}\mathnormal{N}\end{math}{ }is{ }odd{ }and{ }zero
otherwise.{ }Since{ }\begin{math}\mathnormal{r},\mathnormal{t}\end{math}{ }are{ }odd{ }this{ }exactly{ }compensates{ }the
odd-step{ }shift{ }at{ }the{ }opposite{ }end{ }in{ }the{ }vertical{ }computation.
In{ }\begin{math}\mathnormal{Z}\end{math}{ }the{ }ranks{ }are{ }even.{ }The{ }centered{ }old{ }entries{ }are{ }therefore
\begin{math}\widetilde{\lambda}+2\mathnormal{w}_{\mathnormal{l}}\end{math}{ }on{ }the{ }receiving{ }list{ }for{ }\begin{math}\mathnormal{l} = \mathnormal{o}+\mathnormal{b}+1\end{math},
opposite{ }on{ }the{ }paired{ }list.{ }They{ }are{ }negative{ }on{ }exactly{ }the
flipping{ }stem{ }positions.{ }The{ }earlier{ }negative-center{ }blocks{ }are
above{ }\begin{math}-2\mathnormal{w}_{\mathnormal{l}}\end{math}.{ }On{ }a{ }horizontal{ }edge{ }the{ }negative{ }reading{ }and
\begin{math}2\lceil \mathnormal{N}/2\rceil-\mathnormal{N}\end{math}{ }instead{ }give{ }\begin{math}2\mathnormal{w}_{\mathnormal{l}}-\widetilde{\lambda}\end{math},
positive{ }for{ }the{ }old{ }list,{ }with{ }no{ }flips.

For{ }deletion{ }compare{ }\begin{math}(\mathnormal{i}+1,\mathnormal{n})\end{math}{ }with{ }\begin{math}(\mathnormal{i},\mathnormal{n}+1)\end{math}.{ }When{ }\begin{math}\mathnormal{A} \leq \mathnormal{i}\end{math}
the{ }two{ }minima{ }are{ }zero,{ }so{ }parity{ }differs.{ }Otherwise
\begin{math}\min(\mathnormal{A}-\mathnormal{i},\mathnormal{n}+1) = 1+\min(\mathnormal{A}-\mathnormal{i}-1,\mathnormal{n})\end{math}{ }and{ }parity{ }agrees.
The{ }relevant{ }common{ }entry{ }is{ }\begin{math}-\widetilde{\lambda}-2\mathnormal{w}_{\mathnormal{i}+1}\end{math},
negative{ }in{ }the{ }former{ }case{ }and{ }positive{ }in{ }the{ }latter,{ }including
positive{ }entries{ }for{ }the{ }surviving{ }blocks.{ }On{ }the{ }new{ }string{ }of
length{ }\begin{math}\mathnormal{d} = \mathnormal{t},\mathnormal{t}-1\end{math}{ }or{ }\begin{math}\mathnormal{t}+1\end{math}{ }the{ }entries{ }are{ }\begin{math}\mathnormal{d}-1-2\mathnormal{h}'\end{math}{ }with
\begin{math}0 \leq \mathnormal{h}' < \mathnormal{d}\end{math}.{ }They{ }are{ }all{ }positive-labelled.{ }Subtracting{ }the
vacuum{ }weights{ }from{ }the{ }lowest{ }compact{ }weights{ }gives{ }zero{ }on{ }this
string{ }since{ }the{ }old{ }contributions{ }cancel{ }with{ }the{ }compact{ }column
counts{ }and{ }the{ }internal{ }root{ }count{ }is{ }\begin{math}2\mathnormal{h}'-\mathnormal{d}+1\end{math}.
For{ }the{ }other{ }entries{ }the{ }matched{ }corrections{ }are{ }opposite{ }in{ }the
two{ }lists,{ }as{ }follows{ }by{ }pairing{ }the{ }terms{ }of
\begin{displaymath}
 2\mathnormal{d}_{\mathnormal{i}} = \mathnormal{x}_{\mathnormal{i}}+\sum_{\mathnormal{u}} \mathnormal{a}_{\mathnormal{i}} \mathnormal{a}_{\mathnormal{u}}\operatorname{sgn}(\mathnormal{x}_{\mathnormal{u}}-\mathnormal{x}_{\mathnormal{i}})
                    -\sum_{\mathnormal{v}} \mathnormal{a}_{\mathnormal{i}} \mathnormal{a}_{\mathnormal{v}}'
\end{displaymath}
for{ }doubled{ }centers{ }\begin{math}\mathnormal{x}_{\mathnormal{i}}\end{math}{ }and{ }signs{ }\begin{math}\mathnormal{a}_{\mathnormal{i}},\mathnormal{a}_{\mathnormal{i}}' = \mathnormal{a}_{\mathnormal{i}}\operatorname{sgn}\mathnormal{x}_{\mathnormal{i}}\end{math}.
The{ }same-sign{ }pairs{ }cancel{ }on{ }reversing{ }the{ }centers.{ }For{ }different
signs{ }of{ }the{ }centers{ }use{ }\begin{math}\operatorname{sgn}(\mathnormal{x}_{\mathnormal{u}}-\mathnormal{x}_{\mathnormal{i}}) =\operatorname{sgn}\mathnormal{x}_{\mathnormal{u}}\end{math}.
The{ }unmatched{ }string{ }supplies{ }exactly{ }the{ }missing{ }column{ }count.
The{ }gap{ }from{ }zero{ }exceeds{ }the{ }possible{ }correction{ }\begin{math}\mathnormal{N}+\mathnormal{N}'\end{math}{ }by{ }the
choice{ }of{ }\begin{math}\mathnormal{h}\end{math}.{ }The{ }paired{ }flag{ }minors{ }of{ }multiplicities{ }\begin{math}|\mathnormal{d}_{\mathnormal{i}}|\end{math}
therefore{ }use{ }a{ }single{ }variable{ }sign{ }per{ }row{ }and{ }per{ }column.
Each{ }mixed{ }contraction{ }vanishes.{ }Evaluation{ }on{ }the{ }matching{ }matrix
gives{ }a{ }product{ }of{ }units.

For{ }clarity,{ }the{ }first-occurrence{ }test{ }of{ }the{ }earlier{ }signed{ }calculation
uses{ }the{ }actual{ }\begin{math}\mathnormal{d}\end{math}{ }on{ }each{ }edge.{ }Count{ }the{ }matches{ }of{ }sign{ }and{ }label
on{ }the{ }smaller{ }genuine{ }parameter{ }as{ }\begin{math}\mathnormal{r}_{0}\end{math},{ }and{ }the{ }mismatches{ }as
\begin{math}\mathnormal{s}_{0}\end{math}.{ }All{ }old{ }entries{ }in{ }ordinary{ }units{ }are{ }outside
\begin{math}[-(\mathnormal{d}+1)/2,(\mathnormal{d}+1)/2]\end{math}. Paul [\bref{77}, Theorem 2.7(b)] gives
\begin{math}(\mathnormal{r}_{0}+\mathnormal{d},\mathnormal{s}_{0})\end{math}{ }with{ }the{ }inserted{ }string.{ }The{ }string{ }cannot{ }extend{ }at
either{ }end,{ }so{ }Proposition{ }3.4(ii){ }gives{ }the{ }deletion.{ }If{ }\begin{math}\mathnormal{s}_{0} > 0\end{math}
the{ }preceding{ }forward{ }signature{ }has{ }second{ }index{ }\begin{math}\mathnormal{s}_{0}-1\end{math}{ }and{ }rank
at least the smaller rank, excluded by [\bref{54}, Corollary 6.4].
Otherwise{ }one{ }is{ }already{ }at{ }the{ }bottom.{ }Persistence{ }excludes{ }all
earlier{ }signatures.{ }With{ }the{ }cuspidal{ }constant-term{ }argument{ }this
allows{ }the{ }intermediate{ }lift{ }to{ }be{ }paired{ }in{ }cuspidal{ }\begin{math}\mathnormal{L}^{2}\end{math}{ }even
when{ }a{ }joint{ }polynomial{ }is{ }replaced{ }by{ }a{ }general{ }polynomial.

The{ }first-arrow{ }positivity{ }uses{ }the{ }real{ }coefficient{ }formula{ }(D.5)
from [\bref{87}] in the normalization of the signed real projector.
If{ }\begin{math}\mathnormal{m}_{\mathnormal{K}}\end{math}{ }is{ }the{ }unit{ }lowest-type{ }coefficient{ }and
\begin{math}\mathnormal{c}_{\mathnormal{K}} = \int_{\mathnormal{K}}|\mathnormal{m}_{\mathnormal{K}}|^{2}\end{math},{ }projecting{ }both{ }compact{ }variables{ }in{ }polar
coordinates{ }contracts{ }each{ }with{ }the{ }highest{ }line{ }by{ }Schur
orthogonality.{ }This{ }gives{ }\begin{math}\mathnormal{c}_{\mathnormal{K}}^{2}\end{math}{ }against{ }the{ }\begin{math}1/\mathnormal{c}_{\mathnormal{K}}\end{math}{ }normalization.
The{ }remaining{ }compact{ }integral{ }is
\begin{displaymath}
 \mathnormal{c}_{\mathnormal{K}}\int_{\mathnormal{K}} \mathnormal{M}_{-\mu}(\mathnormal{u}^{*}zu)^{-1}
                 \langle \mathnormal{P},\omega(\mathnormal{u}^{-1}zu)\mathnormal{P}\rangle\,du .
\end{displaymath}
All{ }principal{ }minors{ }of{ }\begin{math}\mathnormal{u}^{*}zu\end{math}{ }are{ }positive.{ }Pure{ }quadratic
contractions{ }in{ }the{ }normal{ }Gaussian{ }pair{ }opposite{ }source{ }signs
in{ }the{ }same{ }row{ }and{ }vanish{ }on{ }\begin{math}\mathnormal{P}\end{math}.{ }The{ }remaining{ }positive{ }substitution
has{ }the{ }strictly{ }positive{ }norm{ }computed{ }in{ }the{ }first-arrow{ }calculation.
The{ }gap{ }gives{ }integrability{ }of{ }the{ }discrete-series{ }coefficient{ }and
unitarity{ }bounds{ }the{ }polynomial{ }coefficient.{ }Thus{ }the{ }real{ }graph
pairing{ }is{ }strictly{ }positive{ }times{ }the{ }squared{ }input{ }norm.

On{ }any{ }intermediate{ }path,{ }project{ }against{ }a{ }fixed{ }exterior{ }vector
and{ }then{ }each{ }intermediate{ }multiplicity{ }coordinate.{ }Howe
[\bref{52}, Theorem 2.1] makes every resulting equivariant functional
a{ }multiple{ }of{ }one{ }real{ }quotient{ }map.{ }The{ }minimal{ }joint{ }harmonic{ }maps
nontrivially by [\bref{52}, Lemma 4.1(c), (D.7)] since it generates
the{ }minimal{ }isotypic{ }part{ }on{ }passage{ }to{ }the{ }quotient.{ }In{ }the{ }compact
lists of [\bref{77}, (3.6)-(3.8)] the larger list after vacuum
subtraction{ }is{ }\begin{math}(\mathnormal{A},0,\mathnormal{B}\,;\,\mathnormal{C},\mathnormal{D})\end{math}{ }and{ }the{ }smaller
\begin{math}(\mathnormal{A},\mathnormal{D}\,;\,\mathnormal{C},\mathnormal{B})\end{math}.{ }The{ }paired{ }minors{ }above{ }realize{ }exactly{ }those
lists.{ }The{ }two{ }lifts{ }on{ }the{ }path{ }consequently{ }have{ }the{ }form
\begin{math}\mathnormal{m}_{\mathnormal{i}} \otimes \mathnormal{u}_{\mathnormal{i}}(\mathnormal{Q}_{\mathnormal{i}})\end{math}{ }with{ }\begin{math}\mathnormal{m}_{\mathnormal{i}}\end{math}{ }independent{ }of{ }\begin{math}\mathnormal{Q}_{\mathnormal{i}}\end{math}.{ }Pairing
them{ }separates{ }the{ }bilinear{ }multiplicity{ }pairing{ }from{ }the{ }real
invariant{ }pairing{ }of{ }\begin{math}\mathnormal{u}_{1}(\mathnormal{Q}_{1}),\mathnormal{u}_{2}(\mathnormal{Q}_{2})\end{math}.{ }On{ }the{ }chosen{ }harmonics
the{ }latter{ }pairs{ }dual{ }lines{ }and{ }is{ }nonzero.{ }The{ }ratio{ }to{ }this{ }real
value{ }is{ }common{ }to{ }all{ }finite{ }boxes,{ }since{ }none{ }of{ }this{ }computation
uses{ }the{ }finite{ }translates.{ }If{ }one{ }period{ }at{ }the{ }chosen{ }tensor{ }is
nonzero,{ }divide{ }its{ }continuous{ }Schwartz{ }functional{ }by{ }that{ }value
to{ }extend{ }the{ }ratio.{ }If{ }all{ }are{ }zero,{ }polynomial{ }density{ }gives{ }zero
on{ }all{ }Schwartz{ }tensors.{ }Thus{ }the{ }factor{ }\begin{math}\kappa_{*}/\mathnormal{c}\end{math}{ }in{ }the
square{ }follows{ }without{ }selecting{ }a{ }twist-dependent{ }real{ }normalization.

The{ }product{ }character{ }on{ }a{ }vertical{ }square{ }has{ }rank{ }exponent
\begin{math}\lfloor \mathnormal{a}/2\rfloor+\lceil \mathnormal{b}/2\rceil = \mathnormal{N}/2\end{math},{ }since{ }\begin{math}\mathnormal{a},\mathnormal{b}\end{math}{ }have{ }like
parity.{ }The{ }remaining{ }inverse{ }character{ }is
\begin{math}(\upsilon^{-\mathnormal{h}}\chi_{0}\theta)^{\mathnormal{n}+1}\end{math}{ }on{ }\begin{math}\mathnormal{V}\end{math},{ }with{ }\begin{math}\theta = 1\end{math}{ }on
the{ }core{ }triangle.{ }The{ }new{ }intermediate{ }ranks{ }differ{ }by{ }\begin{math}2(\mathnormal{t}-\mathnormal{z})\end{math}.
The{ }stem{ }sign{ }changes{ }in{ }passing{ }from{ }the{ }two{ }exteriors{ }to{ }the
intermediates{ }occur{ }together{ }for{ }\begin{math}\mathnormal{A} \geq \mathnormal{i}+\mathnormal{n}+2\end{math},{ }where{ }the{ }two{ }old
signs{ }differ.{ }Their{ }total{ }negative{ }count{ }is{ }unchanged.{ }As
\begin{math}\mathnormal{q}_{*} \leq 2(\mathnormal{r}+\mathnormal{z})\end{math},{ }\begin{math}\mathnormal{N}/2 = \mathnormal{r}+\mathnormal{z}+(\mathnormal{n}+1)(\mathnormal{t}-\mathnormal{z})\end{math}{ }and
\begin{math}\mathnormal{h} = 2\mathnormal{r}^{8}\end{math},{ }one{ }has{ }\begin{math}\mathnormal{N}\geq2\mathnormal{q}_{*}+2\end{math}{ }and{ }\begin{math}(\mathnormal{n}+1)\mathnormal{h} \geq \mathnormal{N}/2-\mathnormal{q}_{*}\end{math}.
For{ }the{ }reverse{ }comparison{ }the{ }intermediate{ }ranks{ }agree,{ }hence
\begin{math}\mathnormal{e} = 0\end{math}.{ }Over{ }either{ }finite{ }ring{ }the{ }frame{ }sums{ }on{ }the{ }graph{ }of
\begin{math}(-\mathnormal{W},\mathnormal{I})^{\mathnormal{t}}\end{math}{ }and{ }the{ }annihilating{ }row{ }\begin{math}(\mathnormal{I},\mathnormal{W})\end{math}{ }have{ }respectively
the{ }smaller{ }and{ }larger{ }general{ }linear{ }orders{ }as{ }multiplicities,
because{ }the{ }determinant{ }factors{ }cancel.{ }Averaging{ }the{ }free{ }upper
corner{ }of{ }the{ }latter{ }by{ }determinant-one{ }shears{ }divides{ }by{ }its
cardinality.{ }This{ }gives{ }exactly{ }\begin{math}\mathnormal{q}_{\mathnormal{n}},\mathnormal{q}_{\mathnormal{n}+2}\end{math}{ }and{ }the{ }normalized
\begin{math}\mathnormal{p}^{+}\end{math}{ }of{ }the{ }projected{ }pair.{ }Any{ }zero{ }scalar{ }is{ }handled{ }before{ }division{ }by
using{ }the{ }injectivity{ }induction{ }in{ }D.10.7.

\arithmeticsubsection{Real projection for the determinant matching}

For{ }the{ }determinant{ }matching{ }with
\begin{math}\mathnormal{W}\end{math}{ }of{ }signature{ }\begin{math}(\mathnormal{p}+\mathnormal{a},\mathnormal{q})\end{math},{ }\begin{math}\mathnormal{S}\end{math}{ }of{ }signature{ }\begin{math}(\mathnormal{p},\mathnormal{q})\end{math}{ }and
\begin{math}\gamma_{\tau} = \mathnormal{q}-\mathnormal{d}_{\tau}\end{math},{ }divide{ }the{ }positive{ }columns{ }into{ }\begin{math}\mathnormal{I},\mathnormal{J}\end{math}
of{ }sizes{ }\begin{math}\mathnormal{p},\mathnormal{a}\end{math}.{ }Apply{ }\begin{math}\mathnormal{t}(\mathnormal{z}) =\operatorname{diag}(\mathnormal{z}^{-2}\mathnormal{I}_{\mathnormal{p}},\mathnormal{z}^{-1}\mathnormal{I}_{\mathnormal{a}},\mathnormal{I}_{\mathnormal{q}})\end{math}
on{ }the{ }source{ }and{ }\begin{math}\mathnormal{u}(\mathnormal{z}) = \mathnormal{z}^{-1}\mathnormal{I}_{\mathnormal{a}}\end{math}{ }on{ }the{ }target,{ }with
\begin{math}\prod_{\tau}\det(\mathnormal{u}(\mathnormal{z}))^{\mathnormal{d}_{\tau}}\end{math}{ }outside.{ }The{ }target{ }vacuum{ }exponent
is{ }\begin{math}-\mathnormal{d}_{\tau}\end{math}.{ }The{ }substitutions{ }\begin{math}\mathnormal{u}^{\mathnormal{t}} \mathnormal{Z} \mathnormal{t}^{-\mathnormal{t}}\end{math}{ }on{ }equal{ }signs{ }and
\begin{math}\mathnormal{u}^{-1}Zt\end{math}{ }on{ }opposite{ }signs{ }multiply{ }all{ }variables{ }outside{ }\begin{math}\mathnormal{Z}_{\mathnormal{J}}\end{math}
by{ }\begin{math}\mathnormal{z}\end{math}{ }and{ }leave{ }\begin{math}\mathnormal{Z}_{\mathnormal{J}}\end{math}{ }unchanged.{ }Circle{ }averaging{ }sets{ }those{ }other
variables{ }to{ }zero.{ }Compact{ }averaging{ }on{ }the{ }rows{ }of{ }\begin{math}\mathnormal{Z}_{\mathnormal{J}}\end{math}{ }selects
the{ }determinant{ }character{ }of{ }weight{ }\begin{math}\mathnormal{d}_{\tau}\end{math}.{ }On{ }invertible{ }square
matrices{ }it{ }is{ }determined{ }by{ }its{ }value{ }at{ }\begin{math}\mathnormal{I}\end{math}{ }since{ }the{ }polynomial
identity{ }extends{ }from{ }unitary{ }to{ }general{ }linear{ }matrices.{ }This{ }is
the{ }projection{ }onto{ }the{ }product{ }of{ }determinant{ }powers.{ }For{ }the
second{ }oscillator{ }the{ }repeated{ }row{ }\begin{math}\eta_{0} = (\mathnormal{I}_{\mathnormal{p}},0)\end{math}{ }acquires
\begin{math}\mathnormal{z}^{-2}\end{math}{ }on{ }each{ }of{ }its{ }\begin{math}\mathnormal{p}\end{math}{ }entries{ }of{ }a{ }determinant{ }while
\begin{math}\det \mathnormal{t}(\mathnormal{z})^{-\mathnormal{d}_{\tau}} = \mathnormal{z}^{(2\mathnormal{p}+\mathnormal{a})\mathnormal{d}_{\tau}}\end{math}.{ }The{ }remaining
\begin{math}\mathnormal{z}^{ad_{\tau}}\end{math}{ }cancels{ }the{ }prescribed{ }outside{ }weight.{ }Translation
by{ }a{ }positive{ }unitary{ }\begin{math}\mathnormal{k}\end{math}{ }replaces{ }\begin{math}\eta_{0}\end{math}{ }by{ }\begin{math}\eta_{0} \mathnormal{k}^{\mathnormal{t}}\end{math}{ }on
both{ }sides{ }up{ }to{ }the{ }same{ }determinant{ }scalar.{ }The{ }flag{ }span{ }and
stacking{ }identities{ }of{ }the{ }preceding{ }grid{ }calculation{ }extend{ }this
to{ }all{ }products.{ }The{ }projection{ }is{ }bounded{ }on{ }Fock{ }space{ }and{ }maps
Schwartz{ }vectors{ }continuously{ }into{ }the{ }same{ }line{ }by{ }compact{ }averaging.

\arithmeticsubsection{The marked descent and its adjoint tests}

Write{ }\begin{math}\mathnormal{V} = \mathnormal{I}_{\mathnormal{n}}\end{math},{ }with{ }lower{ }space{ }\begin{math}\mathnormal{W}\end{math}{ }of{ }rank{ }\begin{math}\mathnormal{r}\end{math},{ }\begin{math}\mathnormal{A}\end{math}{ }the{ }union
of{ }old{ }and{ }new{ }selected{ }places{ }and{ }\begin{math}\mathnormal{b}\end{math}{ }the{ }number{ }of{ }fixed{ }columns
in{ }the{ }final{ }period.{ }Assume{ }\begin{math}\mathnormal{n} > 2\mathnormal{r}+2\mathnormal{b}+3\end{math}.{ }At{ }a{ }chosen{ }unmarked
split{ }prime{ }use{ }the{ }root{ }of{ }the{ }positive{ }Hecke{ }polynomial{ }on{ }the
definite{ }space{ }given{ }by{ }the{ }rectangular{ }vacuum{ }calculation.{ }We
work{ }in{ }the{ }Petersson{ }convention{ }linear{ }in{ }the{ }second{ }argument.

\paragraph{From one harmonic to all real vectors.}
For{ }a{ }class{ }form{ }\begin{math}\mathnormal{y}\end{math}{ }of{ }type{ }\begin{math}\mathnormal{L}\end{math}{ }and{ }\begin{math}\zeta \in \mathnormal{L}\end{math}{ }use{ }the{ }scalar
coefficient
\begin{math}\mathnormal{Y}_{\zeta}(\mathnormal{h}) = \overline{\langle\zeta,\rho(\mathnormal{h}_{\infty}^{-1})\mathnormal{y}(\mathnormal{h}_{\mathnormal{f}})\rangle}\end{math}.
It{ }is{ }linear{ }in{ }\begin{math}\zeta\end{math}{ }and{ }conjugate-linear{ }in{ }\begin{math}\mathnormal{y}\end{math}.{ }The{ }integral
\begin{math}\mathnormal{D}(\Phi,\mathnormal{y})\end{math}{ }of{ }this{ }coefficient{ }against{ }the{ }theta{ }kernel{ }obeys
\begin{displaymath}
 \mathnormal{D}(\Phi(\mathnormal{k}^{-1} \cdot),\mathnormal{R}(\mathnormal{k})\mathnormal{y}) = \mathnormal{D}(\Phi,\mathnormal{y})
\end{displaymath}
at{ }integral{ }selected{ }elements{ }by{ }right{ }invariance{ }and{ }the{ }unramified
target{ }splitting{ }character{ }in{ }this{ }reading.{ }At{ }infinity{ }the{ }simultaneous
compact{ }average{ }contracts{ }\begin{math}\mathnormal{L}^{\vee} \otimes \mathnormal{L}\end{math},{ }giving{ }the{ }factor
\begin{math}1/\dim L\end{math}{ }for{ }unit{ }paired{ }highest{ }vectors.{ }Finite{ }class{ }integration
contributes{ }\begin{math}[\mathnormal{K}_{0}:\mathnormal{K}_{\mathnormal{A}}]^{-1}\end{math}{ }with{ }the{ }reciprocal{ }phases{ }cancelled.
Consequently,{ }vanishing{ }of{ }the{ }marked{ }class{ }descent{ }implies{ }vanishing{ }of{ }the{ }harmonic{ }integral
at{ }every{ }source{ }point.{ }The{ }homogeneous{ }polynomial{ }used{ }here{ }indeed
gives{ }the{ }\begin{math}\mathnormal{L}^{\vee}\end{math}{ }inclusion.{ }The{ }positive{ }sign{ }variables{ }substitute
the{ }transpose{ }of{ }the{ }compact{ }target{ }and{ }the{ }negative{ }sign{ }variables
its{ }inverse.{ }The{ }twist{ }\begin{math}\upsilon^{\mathnormal{r}_{-}}\end{math}{ }cancels{ }the{ }target{ }vacuum,
and{ }complementary{ }minors{ }supply{ }determinant{ }exponent
\begin{math}-\sum_{\mathnormal{i} < \mathnormal{n}}\mathnormal{c}^{-}_{\tau,\mathnormal{i}}\end{math}{ }from{ }the{ }negative{ }diagram.{ }These{ }are
the{ }dual{ }flag{ }action{ }and{ }its{ }determinant{ }adjustment.{ }Evaluation
on{ }the{ }matching{ }coordinate{ }frame{ }gives{ }a{ }nonzero{ }highest{ }line.

By [\bref{52}, (3.9)(a),(d)] the multiplicity of this compact
type{ }in{ }polynomials{ }is{ }an{ }irreducible{ }module{ }for{ }the{ }commuting
member.{ }The{ }contracted{ }highest{ }vector{ }generates{ }it.{ }Move{ }the{ }real
source{ }action{ }to{ }the{ }evaluation{ }point{ }in{ }the{ }identity{ }valid{ }at
every{ }\begin{math}\mathnormal{g}\end{math}{ }and{ }differentiate.{ }This{ }annihilates{ }the{ }whole{ }polynomial
module.{ }Other{ }compact{ }types{ }pair{ }to{ }zero{ }by{ }Schur{ }orthogonality.
Finite{ }Hermite{ }sums{ }are{ }dense{ }in{ }real{ }Schwartz{ }space{ }and{ }the
definite{ }quotient{ }is{ }compact,{ }so{ }the{ }integral{ }vanishes{ }for{ }all
real{ }Schwartz{ }data{ }and{ }all{ }coefficients.{ }The{ }selected{ }source{ }action
also{ }permits{ }every{ }pullback{ }\begin{math}\mathnormal{Z} \mapsto ZB\end{math}{ }with{ }invertible{ }\begin{math}\mathnormal{B}\end{math},
since{ }its{ }Jacobian{ }and{ }character{ }are{ }nonzero{ }scalars.

\paragraph{The character and the boxes.}
On{ }new{ }places{ }in{ }this{ }\emph{conjugate} descent{ }the{ }marked{ }function
has{ }character{ }\begin{math}\chi(\det\bar{\mathnormal{Z}}_{0})\end{math},{ }and{ }the{ }form{ }has{ }level{ }character
\begin{math}\lambda(\mathnormal{k}) = \chi(\det\bar{\mathnormal{k}}_{00})^{-1}\end{math}.{ }A{ }bar{ }on{ }a{ }matrix{ }here
denotes{ }residue{ }reduction.{ }The{ }correct{ }projection{ }on{ }functions{ }is
\begin{displaymath}
 \Phi(\mathnormal{Z})\longmapsto\int_{\mathnormal{K}_{\mathnormal{A}}}\overline{\lambda(\mathnormal{k})}
                                  \Phi(\mathnormal{k}^{-1}\mathnormal{Z})\,dk .
\end{displaymath}
In{ }fact{ }conjugate-linearity{ }in{ }\begin{math}\mathnormal{y}\end{math}{ }gives{ }precisely{ }that{ }factor{ }in{ }the{ }conjugate-linear{ }intertwiner.{ }Its{ }image{ }transforms{ }at{ }\begin{math}kZ\end{math}{ }by{ }\begin{math}\overline{\lambda(\mathnormal{k})}\end{math}.
This{ }explains{ }the{ }inverse{ }character{ }in{ }the{ }lift{ }of{ }D.10.1{ }and{ }the
direct{ }character{ }of{ }the{ }conjugate{ }descent{ }in{ }the{ }marked{ }adjoint{ }calculation{ }below.

Suppose{ }the{ }upper{ }block{ }\begin{math}\mathnormal{Z}_{0}\end{math}{ }is{ }invertible{ }and{ }\begin{math}\mathnormal{Z}_{1}\mathnormal{Z}_{0}^{-1}\end{math}
is{ }integral,{ }with{ }zero{ }reduction{ }at{ }old{ }places.{ }Take{ }\begin{math}\mathnormal{B} = \mathnormal{Z}_{0}^{-1}\end{math}
placewise.{ }The{ }support{ }of{ }\begin{math}\Psi_{0}(\cdot \mathnormal{B})\end{math}{ }is{ }a{ }single{ }compact
open{ }orbit,{ }since{ }a{ }normalized{ }column{ }\begin{math}(\mathnormal{X}_{0},\mathnormal{X}_{1})^{\mathnormal{t}}\end{math}{ }in{ }that{ }support
is{ }completed{ }by{ }the{ }lower{ }triangular{ }block{ }matrix{ }with{ }columns
\begin{math}(\mathnormal{X}_{0},\mathnormal{X}_{1})^{\mathnormal{t}},(0,\mathnormal{I})^{\mathnormal{t}}\end{math}.{ }A{ }box{ }in{ }the{ }orbit{ }projects{ }to{ }a{ }multiple
of{ }this{ }marked{ }function.{ }Hence{ }its{ }integral{ }is{ }zero.

Otherwise{ }find{ }one{ }offending{ }place{ }and{ }a{ }row{ }\begin{math}\mathnormal{l} = (\mathnormal{l}_{0},\mathnormal{l}_{1})\end{math}
annihilating{ }\begin{math}\mathnormal{Z}\end{math},{ }integral{ }with{ }\begin{math}\bar{\mathnormal{l}}_{0}\neq0\end{math},{ }and
\begin{math}\bar{\mathnormal{l}}_{1} = 0\end{math}{ }at{ }a{ }new{ }place.{ }If{ }\begin{math}\mathnormal{Z}_{0}\end{math}{ }is{ }singular,{ }choose{ }a{ }primitive
row{ }in{ }its{ }left{ }kernel{ }and{ }pad{ }the{ }row{ }with{ }zeros.{ }Otherwise{ }choose{ }a
row{ }of{ }\begin{math}\mathnormal{Z}_{1}\mathnormal{Z}_{0}^{-1}\end{math}{ }containing{ }an{ }offending{ }entry{ }of{ }largest{ }absolute
value.{ }Append{ }the{ }negative{ }coordinate{ }row{ }before{ }dividing{ }through{ }by
this{ }entry.{ }For{ }residue
columns{ }\begin{math}\mathnormal{t}\end{math}{ }with{ }\begin{math}1+\bar{\mathnormal{l}}_{0} \mathnormal{t}\neq0\end{math}{ }the{ }integral{ }isometries{ }in
the{ }split{ }description{ }with{ }chosen{ }coordinate
\begin{math}\mathnormal{I}+\mathnormal{I}_{\mathrm{mk}}\widetilde{\mathnormal{t}} \mathnormal{l}\end{math}{ }fix{ }\begin{math}\mathnormal{Z}\end{math}{ }and{ }each{ }sufficiently{ }small
centered{ }box.{ }At{ }a{ }new{ }place{ }the{ }determinants{ }on{ }the{ }marked{ }block{ }run
through{ }all{ }nonzero{ }residues.{ }Summing{ }the{ }nontrivial{ }character{ }over
these{ }residues{ }gives{ }zero.{ }At{ }old{ }places{ }their{ }actions{ }on{ }\begin{math}\mathnormal{y}\end{math}{ }are{ }the{ }ordinary
actions{ }\begin{math}\mathnormal{R}(\mathnormal{s})\mathnormal{y}\end{math}{ }of{ }\begin{math}\mathnormal{s} = 1+\mathnormal{t}\bar{\mathnormal{l}}_{0}\end{math}{ }in{ }the{ }marked{ }general{ }linear
group.{ }Indeed{ }the{ }difference{ }from{ }the{ }diagonal{ }lift{ }fixes{ }the{ }marked
columns{ }and{ }has{ }trivial{ }level{ }character.{ }Thus{ }every{ }term{ }pairs{ }to
the{ }original{ }integral.

To{ }verify{ }that{ }the{ }sum{ }of{ }these{ }actions{ }annihilates{ }the{ }good{ }subspace,
note{ }that{ }the{ }\begin{math}\mathnormal{s}\end{math}{ }constitute{ }the{ }subgroup{ }fixing{ }the{ }hyperplane
\begin{math}\ker\bar{\mathnormal{l}}_{0}\end{math}{ }pointwise.{ }It{ }is{ }the{ }semidirect{ }product{ }of{ }the
parabolic{ }radical{ }with{ }the{ }multiplicative{ }group{ }on{ }the{ }line
quotient.{ }Its{ }normalized{ }sum{ }projects{ }onto{ }invariants.{ }In{ }the
twisted{ }action{ }\begin{math}\pi_{\mathnormal{v}}(\mathnormal{s}) = \chi_{\mathnormal{v}}(\det \mathnormal{s})\mathnormal{R}(\mathnormal{s})\end{math}{ }these{ }require{ }the
quotient{ }character{ }\begin{math}\chi_{\mathnormal{v}}\end{math}.{ }Decompose{ }the{ }squarefree{ }Green{ }type
by{ }its{ }distinct{ }cuspidal{ }inducing{ }blocks{ }as{ }in{ }(D.3).{ }In{ }each
parabolic{ }double{ }coset{ }the{ }intersection{ }with{ }the{ }radical{ }projects
onto{ }a{ }proper{ }parabolic{ }radical{ }in{ }any{ }inducing{ }block{ }split{ }across
the{ }hyperplane{ }and{ }line.{ }Cuspidality{ }gives{ }zero{ }invariants{ }there.
An{ }unsplit{ }coset{ }must{ }supply{ }a{ }degree-one{ }block{ }on{ }that{ }line.
Its{ }character{ }would{ }have{ }to{ }be{ }\begin{math}\chi_{\mathnormal{v}}\end{math},{ }excluded{ }by{ }the{ }good
label.{ }For{ }the{ }trivial{ }rank-one{ }label{ }the{ }corresponding{ }sum{ }is
just{ }the{ }sum{ }of{ }a{ }nontrivial{ }power{ }of{ }the{ }old{ }character,{ }also{ }zero.
It{ }follows{ }that{ }the{ }number{ }of{ }summands{ }times{ }the{ }box{ }integral
is{ }zero.{ }Compactness{ }and{ }disjoint{ }refinement{ }of{ }boxes{ }extend{ }the
result{ }to{ }arbitrary{ }selected{ }data{ }with{ }the{ }same{ }off-level{ }vacuum.

\paragraph{Raising the rank without losing boundedness.}
At{ }step{ }\begin{math}\mathnormal{j}'\end{math}{ }use{ }\begin{math}\mathnormal{W}\perp \mathnormal{H}^{\mathnormal{j}'}\end{math},{ }character
\begin{math}\mathnormal{a}_{\mathnormal{j}'} = \mathnormal{a}\upsilon^{\mathnormal{j}'}\end{math}{ }and{ }\begin{math}\mathnormal{m}' = \mathnormal{r}+2\mathnormal{j}'\end{math}.{ }Average{ }the{ }theta
functional{ }over{ }the{ }shifts{ }\begin{math}\mathnormal{d} \mathnormal{k}^{*}\mathnormal{J}\end{math}{ }with{ }\begin{math}\mathnormal{k}\end{math}{ }the{ }last{ }isotropic
generator{ }and{ }\begin{math}\mathnormal{d} \in \mathnormal{V}\end{math}.{ }These{ }are{ }modulations{ }of{ }the{ }mixed{ }position,
so{ }the{ }mean{ }extracts{ }zero.{ }In{ }the{ }adapted{ }Iwasawa{ }decomposition
the{ }radical{ }disappears{ }on{ }this{ }slice.{ }The{ }determinant{ }on{ }this
map{ }space{ }is{ }\begin{math}\det(\mathnormal{h})\mathnormal{m}_{1}^{\mathnormal{n}}\end{math}{ }for{ }a{ }line{ }coordinate{ }\begin{math}\mathnormal{m}_{1}\end{math}{ }and{ }target
\begin{math}\mathnormal{h}\end{math}.{ }Its{ }inverse{ }splitting{ }character{ }times{ }square{ }root{ }modulus
lowers{ }\begin{math}\mathnormal{a}_{\mathnormal{j}'}\end{math}{ }to{ }\begin{math}\mathnormal{a}_{\mathnormal{j}'-1}\end{math}{ }and{ }leaves{ }a{ }scalar{ }on{ }the{ }line.
The{ }integral{ }compact{ }away{ }preserves{ }the{ }vacuum{ }and{ }its{ }mixed{ }zero
slice{ }is{ }a{ }nonzero{ }multiple{ }of{ }the{ }lower{ }vacuum.{ }Thus{ }the{ }mean
integrated{ }against{ }\begin{math}\mathnormal{Y}_{\zeta}\end{math}{ }is{ }zero{ }by{ }the{ }preceding{ }step.
At{ }large{ }source{ }height{ }take{ }a{ }shortest{ }isotropic{ }vector{ }to{ }\begin{math}\mathnormal{k}\end{math}{ }by
rational{ }Witt{ }extension.{ }The{ }definite{ }\begin{math}\mathnormal{d}\end{math}-lattice{ }has{ }a{ }uniformly
bounded{ }basis.{ }The{ }moved{ }shifts{ }then{ }have{ }lengths{ }\begin{math}\mathnormal{O}(\mathnormal{h}(\mathnormal{g})^{-1})\end{math}
with{ }finite{ }components{ }fixing{ }the{ }datum.{ }Applying{ }the{ }iterated
difference{ }bound{ }with{ }order{ }at{ }least{ }the{ }growth{ }exponent{ }makes{ }the
remaining{ }integral{ }bounded.{ }This{ }works{ }without{ }a{ }uniform{ }constant
in{ }the{ }level.

On{ }the{ }conjugate{ }coefficient{ }use
\begin{math}\mathnormal{X} = (\mathnormal{a}_{{\mathrm{Frob}},\mathnormal{r}}(\mathnormal{w})\mathnormal{q}^{\mathnormal{n}-\mathnormal{r}-1})^{-1}\end{math},
\begin{math}\alpha = (\mathnormal{a}_{\mathnormal{j}'})_{{\mathrm{Frob}},\mathnormal{m}'}(\mathnormal{w})\end{math},{ }\begin{math}\beta = 1_{{\mathrm{Frob}},\mathnormal{n}}(\mathnormal{w})\end{math}.
Moving{ }the{ }double{ }coset{ }across{ }the{ }integral{ }inverts{ }it.{ }Inverse
transpose{ }exchanges{ }the{ }two{ }split{ }halves,{ }giving{ }the{ }positive
coset{ }in{ }the{ }other{ }half.{ }Apply{ }the{ }rectangular{ }vacuum{ }identity
there{ }and{ }transpose{ }back.{ }With{ }\begin{math}\mathnormal{e} = \mathnormal{n}-\mathnormal{m}'\end{math}{ }the{ }resulting{ }equation{ }is
\begin{displaymath}
 0 = \prod_{\mathnormal{i} = 0}^{\mathnormal{e}-1}(1-\mathnormal{q}^{\mathnormal{i}}\alpha \mathnormal{X})\,\mathnormal{H}_{\mathnormal{w}}(\mathnormal{q}^{\mathnormal{e}}\alpha \mathnormal{X}/\beta)\mathnormal{F}_{\mathnormal{j}'} .
\end{displaymath}
Indeed{ }a{ }degree-\begin{math}\mathnormal{i}\end{math}{ }target{ }substitution{ }carries{ }\begin{math}\alpha^{\mathnormal{i}}\end{math}{ }and{ }a
source{ }substitution{ }\begin{math}\beta^{\mathnormal{i}}\end{math}{ }by{ }the{ }determinant{ }characters{ }and{ }the
respective{ }Jacobian{ }square{ }roots.{ }Their{ }moduli{ }are{ }\begin{math}\mathnormal{q}^{im'/2}\end{math}
and{ }\begin{math}\mathnormal{q}^{in/2}\end{math}.{ }Consequently{ }\begin{math}\mathnormal{q}^{\mathnormal{e}}|\alpha \mathnormal{X}| = \mathnormal{q}^{1-\mathnormal{j}'}\end{math}
and{ }\begin{math}\mathnormal{q}^{\mathnormal{m}'+1}|\mathnormal{q}^{\mathnormal{e}}\alpha \mathnormal{X}/\beta| = \mathnormal{q}^{(2\mathnormal{r}+2\mathnormal{j}'+4-\mathnormal{n})/2}\leq1\end{math}.
The{ }leading{ }product{ }is{ }nonzero.{ }A{ }degree-\begin{math}\mathnormal{i}\end{math}{ }spherical{ }coset{ }has
mass{ }the{ }number{ }of{ }\begin{math}\mathnormal{i}\end{math}-planes{ }in{ }the{ }residue{ }space.{ }Their{ }Gaussian
binomial{ }generating{ }polynomial{ }with{ }the{ }factors{ }\begin{math}\mathnormal{q}^{\mathnormal{i}(\mathnormal{i}-1)/2}\end{math}
is{ }\begin{math}\prod_{\mathnormal{l} < \mathnormal{m}'}(1+\mathnormal{q}^{\mathnormal{l}} \mathnormal{T})\end{math},{ }by{ }splitting{ }planes{ }according{ }to
intersection{ }with{ }a{ }fixed{ }hyperplane.{ }The{ }total{ }sup-norm{ }bound
for{ }the{ }nonidentity{ }terms{ }is{ }therefore{ }at{ }most{ }\begin{math}\exp(1/\mathnormal{q})-1 < 1\end{math}.
This{ }annihilates{ }the{ }bounded{ }descent{ }at{ }each{ }stage{ }up{ }to{ }\begin{math}\mathnormal{j}' = \mathnormal{b}\end{math}.

\paragraph{Recovering the actual table period.}
Write{ }\begin{math}\mathnormal{V} = \mathnormal{V}_{1}\perp \mathnormal{V}_{2}\end{math},{ }\begin{math}\mathnormal{V}_{1} = \mathnormal{I}_{\mathnormal{b}}\end{math},{ }\begin{math}\mathnormal{H} = \mathnormal{U}(\mathnormal{V}_{2})\end{math}{ }and
\begin{math}\mathnormal{x}_{0} = (\mathnormal{I}_{\mathnormal{b}},0)^{\mathnormal{t}}\end{math}.{ }For{ }an{ }off-level{ }invariant{ }continuous{ }\begin{math}\mathnormal{f}\end{math}{ }with
all{ }the{ }resulting{ }\begin{math}\mathnormal{H}^{\mathnormal{b}}\end{math}{ }descents{ }zero,{ }integrate{ }the{ }central
coefficient{ }against{ }the{ }character{ }of{ }\begin{math}\jmath \mathnormal{I}_{\mathnormal{b}}\end{math}.
The{ }rational{ }frame{ }sum{ }retains{ }exactly{ }\begin{math}\mathnormal{x}^{*}\mathnormal{x} = \mathnormal{I}_{\mathnormal{b}}\end{math}{ }by{ }additive
duality.{ }Its{ }one{ }orbit{ }has{ }stabilizer{ }\begin{math}\mathnormal{H}(\mathnormal{F})\end{math}.{ }At{ }the{ }source{ }Levi
\begin{math}\kappa \mathnormal{h}_{1}\end{math}{ }the{ }moved{ }frame{ }is{ }\begin{math}\mathnormal{X}(\mathnormal{h}) = \mathnormal{h}^{-1}\mathnormal{x}_{0}\mathnormal{h}_{1}\end{math}{ }after{ }removing
the{ }fixed{ }Weil{ }scale.{ }The{ }two{ }isotropic{ }lattices{ }are{ }mutually{ }dual
under{ }the{ }trace{ }pairing{ }with{ }\begin{math}\Delta = \jmath\kappa\bar\kappa\end{math}.
Isotropy{ }makes{ }the{ }vacuum{ }phase{ }one{ }on{ }each{ }lattice{ }separately.
Modulations{ }then{ }restrict{ }the{ }support{ }to{ }the{ }integral{ }points,{ }and
translations{ }make{ }the{ }function{ }constant{ }there.{ }The{ }argument{ }applies{ }at
dyadic{ }places{ }as{ }well.{ }The{ }determinant
phase{ }on{ }\begin{math}\mathnormal{h}\end{math}{ }cancels{ }since{ }\begin{math}\upsilon^{\mathnormal{b}}\upsilon^{-\mathnormal{b}} = 1\end{math}.
Use{ }a{ }positive{ }real{ }Gaussian{ }and{ }all{ }modulations{ }at{ }infinity{ }and
the{ }selected{ }pairs.{ }One{ }obtains
\begin{displaymath}
 \int_{\mathnormal{H}(\mathnormal{F})\backslash \mathnormal{U}(\mathnormal{V})(\mathbb{A}_{\mathnormal{F}})}
 \psi_{\mathnormal{E}}\!\left(\Delta\sum \mathnormal{u}_{ij} \mathnormal{X}(\mathnormal{h})_{ij}\right)
 \mathnormal{e}^{-\|\mathnormal{X}(\mathnormal{h})_{\infty}\|^{2}}{\bf1}_{\mathrm{int}}(\mathnormal{X}(\mathnormal{h})_{\mathnormal{f}}) \mathnormal{f}(\mathnormal{h})\,dh = 0 .
\end{displaymath}
Schwartz{ }decay{ }gives{ }uniform{ }convergence{ }of{ }the{ }rational{ }sums{ }on
compact{ }sets{ }of{ }representatives{ }of{ }the{ }definite{ }quotient.
Disintegration{ }replaces{ }\begin{math}\mathnormal{f}(\mathnormal{h})\end{math}{ }on{ }the{ }frame{ }quotient{ }by{ }its{ }average
\begin{math}\mathnormal{P}(\mathnormal{h}) = \int_{[\mathnormal{H}]} \mathnormal{f}(th)\,dt\end{math}.
Its{ }integral{ }support{ }is{ }compact{ }by{ }the{ }finite{ }lattice{ }transitivity
proved{ }above.{ }Two{ }frames{ }with{ }the{ }same{ }observed{ }coordinates{ }differ
there{ }by{ }the{ }off-level{ }compact,{ }so{ }\begin{math}\mathnormal{P}\end{math}{ }descends{ }continuously{ }to
the{ }compact{ }observed{ }image.{ }On{ }this{ }compact{ }image{ }the{ }characters
separate{ }points.{ }Their{ }span{ }contains{ }the{ }constants{ }and{ }is{ }closed{ }under
multiplication{ }and{ }conjugation.{ }We{ }can{ }therefore{ }approximate{ }\begin{math}\bar{\mathnormal{P}}\end{math}
uniformly{ }by{ }linear{ }combinations{ }of{ }characters.{ }Passing{ }to{ }the{ }limit
shows{ }that{ }the{ }squared{ }norm{ }vanishes.
At{ }\begin{math}\mathnormal{h} =\operatorname{diag}(\mathnormal{h}_{1},1)\end{math}{ }the{ }frame{ }\begin{math}\mathnormal{x}_{0}\end{math}{ }belongs{ }to
the{ }support{ }because{ }integrality{ }is{ }open{ }and{ }the{ }Gaussian{ }positive.
Thus{ }the{ }complementary{ }period{ }is{ }zero.

For{ }application{ }take
\begin{math}\mathnormal{f}(\mathnormal{h}) = \Theta_{\mathnormal{W},\mathnormal{V}}^{\mathnormal{a},1}(\Phi_{1} \otimes \Phi_{2};\mathnormal{g},\mathnormal{h})\mathnormal{Y}_{\zeta}(\mathnormal{h}\gamma)\end{math}
with{ }\begin{math}\gamma = xA_{\mathrm{pt}}\end{math}{ }supported{ }at{ }the{ }selected{ }pairs.
The{ }translate{ }preserves{ }top{ }vanishing{ }by{ }moving{ }it{ }into{ }the{ }finite
datum.{ }Multiplication{ }of{ }the{ }two{ }oscillator{ }kernels{ }on{ }the{ }source
is{ }the{ }direct{ }sum{ }\begin{math}\mathnormal{W}\perp \mathnormal{H}^{\mathnormal{b}}\end{math}{ }with{ }character{ }\begin{math}\mathnormal{a}\upsilon^{\mathnormal{b}}\end{math}.
On{ }the{ }target{ }block{ }diagonal,{ }split{ }the{ }other{ }characters{ }as
\begin{math}\mathnormal{b}_{2}^{-1},\mathnormal{b}_{2}\end{math}.{ }For{ }the{ }first{ }block{ }a{ }rational{ }point{ }meets{ }the
nonzero{ }open{ }set{ }of{ }the{ }finite{ }transformed{ }vacuum{ }by{ }finite
additive{ }approximation.{ }All{ }such{ }rational{ }points{ }have{ }bounded
denominators.{ }Choose{ }a{ }real{ }bump{ }isolating{ }one{ }and{ }invert{ }the
real{ }Weil{ }translation.{ }The{ }first{ }factor{ }is{ }now{ }nonzero{ }and{ }the
second{ }one{ }is{ }the{ }desired{ }period.{ }This{ }proves{ }vanishing{ }for{ }each
allowed{ }\begin{math}\Phi_{2}\end{math}.

For{ }the{ }actual{ }lattice{ }translation{ }at{ }an{ }old{ }place{ }both{ }\begin{math}\gamma_{\mathnormal{i}}\end{math}
and{ }\begin{math}\pi\gamma_{\mathnormal{i}}^{-1}\end{math}{ }are{ }integral.{ }Hence
\begin{math}\gamma_{\mathnormal{i}}^{-1}(\mathnormal{k}-\mathnormal{I})\gamma_{\mathnormal{i}} \in \pi \mathnormal{M}_{\mathnormal{n}}(\mathcal{O}_{\mathnormal{v}})\end{math}{ }for{ }the
principal{ }level{ }modulo{ }\begin{math}\pi^{2}\end{math}.{ }Conjugation{ }by{ }the{ }integral{ }point
lift{ }still{ }fixes{ }the{ }marked{ }columns{ }modulo{ }\begin{math}\pi\end{math}.{ }At{ }the{ }new{ }places
\begin{math}\mathnormal{x} = 1\end{math}{ }and{ }\begin{math}\mathnormal{A}_{\mathrm{pt}}^{\mathnormal{t}} \mathnormal{I}_{\mathnormal{e}'} = \mathnormal{I}_{\mathrm{mk}}\end{math}{ }in{ }the{ }indicated
ordering.{ }The{ }complementary{ }motion{ }fixes{ }those{ }rows{ }and{ }induces
the{ }identity{ }on{ }the{ }marked{ }quotient.{ }The{ }corresponding{ }character
is{ }therefore{ }one.{ }The{ }conjugate{ }halves{ }follow{ }by{ }inverse{ }transpose.
For{ }the{ }rank-one{ }test{ }there{ }is{ }no{ }divided{ }translation,{ }and{ }the{ }last
level{ }fixes{ }\begin{math}\mathnormal{J}_{1}\end{math},{ }hence{ }the{ }whole{ }column{ }\begin{math}(\mathnormal{x}_{0},\mathnormal{J}_{2},\mathnormal{J}_{3},\mathnormal{J}_{1})^{\mathnormal{t}}\end{math}.
The{ }two{ }rank{ }bounds{ }are{ }exactly{ }\begin{math}2\mathnormal{r}+2(\mathnormal{r}+9\mathnormal{m}+1)+3 < 6\mathnormal{r}\end{math}{ }and{ }\begin{math}45 < 2\mathnormal{z}_{\mathnormal{p}}\end{math}.
Compact{ }Cartan{ }contraction{ }removes{ }the{ }real{ }variable{ }and{ }the
finite{ }class{ }integral{ }multiplies{ }the{ }stated{ }weighted{ }sum{ }by{ }its
nonzero{ }reciprocal{ }level{ }index.{ }This{ }proves{ }the{ }marked-period
implication{ }for{ }these{ }tables.{ }On{ }(D.43){ }equivariance{ }makes{ }the
descent{ }good,{ }and{ }orthogonality{ }to{ }\begin{math}\mathnormal{u}_{\psi} \mathnormal{U}_{\mathnormal{j}}\end{math}{ }annihilates{ }it.
The{ }implication{ }on{ }(D.44){ }uses{ }its{ }given{ }zero{ }descent.
Consequently{ }the{ }periods{ }in{ }the{ }common{ }adjoint{ }at{ }\begin{math}\xi = \mathnormal{G}_{\psi}^{*}\mathnormal{Y}\end{math}
vanish,{ }so{ }\begin{math}AG_{\psi}^{*}\mathnormal{Y} = 0\end{math}{ }and{ }\begin{math}\mathnormal{G}_{\psi} \mathnormal{A}^{*}\mathnormal{F}\end{math}{ }is{ }tested.

\arithmeticsubsection{The reverse harmonic and the modulus of adjunction}

For{ }the{ }Hom{ }space{ }of{ }ranks{ }\begin{math}\mathnormal{n}_{0},\mathnormal{n}_{1}\end{math},{ }Hermitian{ }adjunction{ }is
\begin{math}\mathnormal{X}^{\dagger} = \mathnormal{J}_{0}^{-1}\bar{\mathnormal{X}}^{\mathnormal{t}}\mathnormal{J}_{1}\end{math}.{ }In{ }the{ }trace{ }form
\begin{math}\operatorname{tr}((\mathnormal{Y}^{\dagger})^{\dagger} \mathnormal{X}^{\dagger})\end{math}{ }is{ }the{ }conjugate
of{ }\begin{math}\operatorname{tr}(\mathnormal{Y}^{\dagger} \mathnormal{X})\end{math}{ }by{ }cyclicity.{ }Thus{ }adjunction
reverses{ }the{ }alternating{ }form,{ }as{ }required{ }after{ }conjugation{ }of
the{ }kernel.{ }It{ }sends{ }\begin{math}hXg^{-1}\end{math}{ }to{ }\begin{math}gX^{\dagger} \mathnormal{h}^{-1}\end{math}.
In{ }orthonormal{ }sign{ }bases,{ }take{ }the{ }conjugate{ }transpose{ }and{ }multiply
each{ }entry{ }by{ }its{ }row{ }sign{ }and{ }its{ }column{ }sign.{ }In{ }a{ }matching{ }minor
each{ }of{ }these{ }signs{ }occurs{ }once{ }in{ }every{ }determinant{ }term.{ }The{ }common
sign{ }therefore{ }factors{ }out{ }of{ }the{ }transposed{ }minor.{ }The{ }products{ }of
minors{ }remain{ }nonzero,{ }and{ }interchanging{ }rows{ }and{ }columns{ }identifies
the{ }mixed{ }contractions.{ }With{ }the{ }reversed{ }compact{ }orders{ }on{ }the
contragredient{ }the{ }transformed{ }polynomial{ }is{ }therefore{ }a{ }nonzero
multiple{ }of{ }the{ }chosen{ }joint{ }harmonic.{ }Its{ }matrix{ }entry{ }is{ }nonzero
by{ }the{ }minimal-type{ }argument{ }above.{ }The{ }multiple{ }uses{ }only{ }the
fixed{ }real{ }data.

At{ }a{ }split{ }pair{ }the{ }adjoint{ }exchanges{ }the{ }chosen{ }and{ }conjugate
coordinates.{ }With{ }\begin{math}\mathnormal{d}_{\mathnormal{f}} = \alpha_{\mathnormal{f}}\pi_{\mathfrak{m}}\end{math}{ }the{ }scale{ }on
the{ }conjugate{ }half{ }is{ }\begin{math}\bar{\mathnormal{d}}_{\mathnormal{f}}\end{math}{ }instead{ }of{ }\begin{math}\mathnormal{d}_{\mathnormal{f}}\end{math},{ }giving{ }the
translation{ }\begin{math}\mathnormal{u} = \bar{\mathnormal{d}}_{\mathnormal{f}}/\mathnormal{d}_{\mathnormal{f}}\end{math}{ }of{ }norm{ }one.{ }The{ }unit{ }\begin{math}\mathnormal{c}_{0}\end{math}{ }in{ }the
opposite-form{ }identification{ }has{ }\begin{math}\mathnormal{c}_{0}^{-1} = -\bar{\mathnormal{c}}_{0}\end{math},{ }so{ }changing
the{ }Fourier{ }variable{ }by{ }the{ }same{ }unit{ }cancels{ }the{ }sign{ }of{ }complex
conjugation.{ }On{ }the{ }quotient{ }this{ }is{ }the{ }positive{ }trace{ }transform
of{ }the{ }conjugate{ }finite{ }test.{ }A{ }point{ }at{ }\begin{math}\mathnormal{A}\end{math}{ }translates{ }the{ }point
at{ }zero,{ }hence{ }its{ }image{ }is{ }the{ }modulation
\begin{math}\psi_{\mathfrak{m}}(\operatorname{tr}(YA))\end{math}{ }of{ }the{ }image{ }at{ }zero.
The{ }latter{ }is{ }constant{ }on{ }the{ }integral{ }box{ }by{ }translation{ }invariance
and{ }supported{ }there{ }by{ }the{ }dual{ }modulations.{ }Unitarity{ }gives{ }squared
scalar{ }\begin{math}|\mathnormal{R}_{*}|^{-\mathnormal{n}_{0}\mathnormal{n}_{1}}\end{math}.{ }Globally{ }the{ }transformed{ }rational{ }functional
is{ }invariant{ }under{ }all{ }rational{ }Heisenberg{ }translations.{ }Rational
modulations{ }force{ }support{ }on{ }rational{ }positions{ }and{ }translations
equalize{ }the{ }coefficients.{ }The{ }proportionality{ }has{ }modulus{ }one
by{ }the{ }correlation{ }identity{ }on{ }a{ }unit{ }vacuum.{ }Thus{ }only{ }the{ }stated
finite{ }norm{ }and{ }a{ }fixed{ }real{ }scalar{ }affect{ }the{ }reverse{ }edge.

In{ }the{ }adjoint{ }pairing{ }reverse{ }the{ }lower{ }left{ }edge{ }first.{ }Move{ }the
upper{ }adjoint{ }to{ }the{ }other{ }argument,{ }apply{ }the{ }equal-rank{ }square,
commute{ }the{ }central{ }translation{ }through{ }the{ }lift{ }and{ }reverse{ }the
other{ }left{ }edge{ }back.{ }Commuting{ }the{ }scalar{ }is{ }harmless{ }since{ }in
\begin{math}hXg^{-1}\end{math}{ }simultaneous{ }central{ }translation{ }cancels{ }and{ }only
unitary{ }determinant{ }characters{ }remain.{ }The{ }two{ }finite{ }moduli
enter{ }in{ }opposite{ }directions.{ }Together{ }with{ }the{ }corner{ }Fourier
sum{ }and{ }the{ }free{ }block{ }in{ }the{ }triangular{ }decomposition{ }the{ }squared{ }factor{ }is{ }a{ }fixed
positive{ }multiple{ }of
\begin{displaymath}
 |\mathnormal{R}_{*}|^{-\mathnormal{N}_{0}\mathnormal{N}_{1}+\mathnormal{N}_{1}\mathnormal{N}_{2}-\mathnormal{t}^{2}-2tN_{0}} = |\mathnormal{R}_{*}|^{\mathnormal{t}^{2}}.
\end{displaymath}
This{ }verifies{ }the{ }use{ }of{ }the{ }reversed{ }nonzero{ }harmonic{ }in{ }the
Gram{ }recurrence.

\paragraph{Use of the two orientations.}
Here{ }the{ }global{ }Weil{ }normalization{ }in{ }calculation{ }D.4,{ }the{ }convergent
doubling{ }identity{ }in{ }calculation{ }D.10,{ }the{ }discrete-series{ }quotient
and{ }the{ }finite{ }Green{ }labels{ }fix{ }the{ }meaning{ }of{ }the{ }two{ }real{ }directions.
The{ }following{ }product{ }tests{ }give{ }the{ }detecting{ }vectors.{ }The{ }integral
germs{ }of{ }calculation{ }D.6{ }enter{ }a{ }second{ }time{ }in{ }the{ }line{ }tests.
\arithmeticsubsection{Constructing the separating products}
We{ }derive{ }the{ }two{ }definite{ }reproductions{ }and{ }bound{ }their{ }errors.
The{ }argument{ }uses{ }the{ }preceding{ }zero-lift{ }implication,{ }full
principal-level{ }injectivity{ }and{ }three{ }untwisted{ }exchange{ }identities.
The{ }exchanges{ }are{ }applied{ }before{ }division{ }by{ }any{ }matching{ }constant.
Under{ }these{ }hypotheses{ }we{ }obtain{ }the{ }separation{ }estimate{ }below.
All{ }finite{ }tests{ }in{ }this{ }subsection{ }have{ }the{ }untwisted{ }modulus.

\paragraph{A consequence of the real zero-lift pairing.}
Suppose{ }the{ }source{ }has{ }rank{ }\begin{math}\mathnormal{s}\end{math}{ }and{ }the{ }definite{ }target{ }has{ }rank
\begin{math}\mathnormal{M} > 2\mathnormal{s}\end{math}.{ }Use{ }the{ }inclusion{ }indicator{ }modulo{ }\begin{math}\mathfrak{M}^{2}\end{math}{ }at
the{ }marked{ }split{ }places,{ }the{ }standard{ }vacuum{ }elsewhere{ }and{ }a
nonzero{ }polynomial{ }\begin{math}\mathnormal{Q}\end{math}{ }in{ }the{ }Fock{ }model.{ }Let{ }\begin{math}\mathnormal{v}\end{math}{ }be{ }a{ }rapid
form{ }at{ }this{ }principal{ }level.{ }For{ }every{ }definite{ }class{ }\begin{math}\mathnormal{p}\end{math}{ }at{ }the
target{ }principal{ }level{ }take{ }all{ }the{ }coefficient{ }functionals
\begin{displaymath}
  \mathnormal{v}\longmapsto\int_{[\mathnormal{G}]}\mathnormal{v}(\mathnormal{x})\Theta_{\delta_{\mathnormal{e}},\mathnormal{Q}'}(\mathnormal{x},\mathnormal{p})\,dx
\end{displaymath}
for{ }\begin{math}\mathnormal{Q}'\end{math}{ }in{ }a{ }finite{ }span{ }containing{ }all{ }real{ }target{ }translates
of{ }\begin{math}\mathnormal{Q}\end{math}.{ }If{ }they{ }vanish,{ }the{ }entire{ }lift{ }vanishes.{ }Indeed{ }the{ }two
principal{ }levels{ }fix{ }the{ }finite{ }indicator,{ }the{ }translates{ }cover
each{ }compact{ }real{ }fiber{ }and{ }rational{ }invariance{ }supplies{ }every
target{ }point.{ }The{ }pairing{ }of{ }the{ }first-arrow{ }calculation{ }in{ }D.10.1{ }applies{ }since{ }there{ }is{ }a
marked{ }pair{ }even{ }if{ }the{ }source{ }is{ }isotropic.{ }Its{ }conclusion{ }is
the{ }vanishing{ }of{ }convolution{ }by{ }the{ }actual{ }real{ }coefficient
\begin{math}\mathnormal{c}_{\mathnormal{Q}}(\mathnormal{h}) = \langle \mathnormal{v}_{\mathnormal{Q}},\Omega(\mathnormal{h},1)\mathnormal{v}_{\mathnormal{Q}}\rangle\end{math}{ }including{ }the
inverse{ }source{ }character.{ }If{ }this{ }coefficient{ }is{ }in{ }\begin{math}\mathnormal{L}^{1}\end{math},
testing{ }against{ }the{ }smooth{ }compactly{ }supported{ }functions{ }of{ }the
same{ }finite{ }level{ }gives{ }pointwise{ }vanishing,{ }since{ }the{ }convolution
of{ }bounded{ }continuous{ }\begin{math}\mathnormal{v}\end{math}{ }is{ }continuous.

Suppose{ }\begin{math}\mathnormal{Q}\end{math}{ }has{ }holomorphic{ }source{ }weight{ }\begin{math}\mathnormal{a}\end{math}.{ }This{ }means{ }that
the{ }orbit{ }map{ }locally{ }extends{ }on{ }the{ }right{ }under{ }the{ }upper
triangular{ }group{ }by{ }its{ }weight{ }character.{ }Write{ }\begin{math}\mathnormal{m}_{\mathnormal{a}}\end{math}{ }for{ }the
leading-minor{ }function{ }used{ }for{ }the{ }carrier{ }coefficient{ }below.{ }Near{ }the{ }identity{ }factor
\begin{math}\mathnormal{h} = lb\end{math}{ }as{ }lower{ }unipotent{ }times{ }upper{ }triangular.{ }The{ }normalized
circle{ }average{ }at{ }\begin{math}\mathnormal{c}_{\mathnormal{z}} =\operatorname{diag}(\mathnormal{z},\ldots,\mathnormal{z}^{\mathnormal{s}})\end{math}
retains{ }just{ }\begin{math}\mathnormal{l} = 1\end{math}{ }since{ }the{ }entries{ }of{ }\begin{math}\mathnormal{c}_{\mathnormal{z}}lc_{\mathnormal{z}}^{-1}\end{math}{ }below
the{ }diagonal{ }have{ }strictly{ }positive{ }degrees.{ }The{ }diagonal
factor{ }is{ }\begin{math}\chi_{\mathnormal{a}}(\mathnormal{b}) = \mathnormal{m}_{\mathnormal{a}}(\mathnormal{h})\end{math}.{ }Analytic{ }continuation{ }on{ }the
connected{ }group{ }gives{ }the{ }Bruhat{ }circle-mean{ }minor{ }identity.{ }In{ }the{ }case{ }of{ }\begin{math}\mathnormal{c}_{\mathnormal{Q}}\end{math},{ }left
multiplication{ }by{ }\begin{math}\mathnormal{c}_{\mathnormal{z}}\end{math}{ }already{ }acts{ }by{ }\begin{math}\chi_{\mathnormal{a}}(\mathnormal{c}_{\mathnormal{z}})\end{math}{ }by
unitarity{ }and{ }the{ }convention{ }linear{ }in{ }the{ }second{ }variable.
Consequently
\begin{displaymath}
 \mathnormal{c}_{\mathnormal{Q}}(\mathnormal{h}) = \|\mathnormal{v}_{\mathnormal{Q}}\|^{2}\mathnormal{m}_{\mathnormal{a}}(\mathnormal{h}).
\end{displaymath}
Now{ }let{ }\begin{math}\mathnormal{V}\end{math}{ }be{ }any{ }holomorphic{ }function{ }for{ }which{ }the{ }product{ }is
integrable.{ }Repeating{ }the{ }circle{ }average{ }and{ }using{ }left{ }invariance{ }of
Haar{ }measure{ }gives{ }\begin{math}\int \mathnormal{V}\overline{\mathnormal{m}_{\mathnormal{a}}} = \mathnormal{V}(1)\int|\mathnormal{m}_{\mathnormal{a}}|^{2}\end{math}.{ }Thus,{ }if{ }\begin{math}\mathnormal{m}_{\mathnormal{a}} \in \mathnormal{L}^{1}\end{math},{ }simultaneous
vanishing{ }of{ }the{ }finite{ }list{ }of{ }functionals{ }implies
\begin{displaymath}
  \int_{\mathnormal{G}_{\infty}} \mathnormal{v}(zh)\mathnormal{m}_{\mathnormal{a}}(\mathnormal{h})\,dh = 0\qquad\text{for every }\mathnormal{z}.
\end{displaymath}
For{ }fixed{ }\begin{math}\mathnormal{z}\end{math}{ }this{ }last{ }functional{ }is{ }a{ }linear{ }combination{ }of{ }the
finite{ }list.{ }To{ }see{ }this,{ }factor{ }it{ }through{ }the{ }image{ }of{ }the{ }map
to{ }the{ }vector{ }of{ }their{ }values{ }and{ }extend{ }the{ }resulting{ }linear
functional{ }to{ }the{ }finite{ }coordinate{ }space.{ }Its{ }coefficients{ }are
independent{ }of{ }\begin{math}\mathnormal{v}\end{math}.{ }No{ }topological{ }closure{ }of{ }the{ }finite{ }list{ }is
needed.

\paragraph{Checking the holomorphic source weights.}
For{ }a{ }positive{ }definite{ }target{ }of{ }rank{ }\begin{math}\mathnormal{M}\end{math},{ }write{ }\begin{math}\mathnormal{c}\end{math}{ }for{ }the
angular{ }exponent{ }multiplying{ }the{ }inverse{ }source{ }determinant.
The{ }vacuum{ }weights{ }are{ }\begin{math}-\mathnormal{c}\end{math}{ }on{ }positive{ }columns{ }and{ }\begin{math}\mathnormal{M}-\mathnormal{c}\end{math}{ }on
negative{ }columns.{ }A{ }positive-letter{ }minor{ }subtracts{ }one{ }on{ }its
columns{ }and{ }a{ }negative-letter{ }minor{ }adds{ }one.{ }In{ }the{ }positive-first
order{ }put{ }the{ }positive{ }minors{ }on{ }terminal{ }segments{ }and{ }the
negative{ }minors{ }on{ }initial{ }segments{ }of{ }their{ }respective{ }blocks.
The{ }compact{ }upper{ }triangular{ }differentials{ }then{ }make{ }repeated
columns.{ }The{ }upper{ }off-block{ }differential{ }in{ }the{ }oscillator{ }is{ }a
scalar{ }multiple{ }of{ }contraction{ }between{ }a{ }positive{ }and{ }a{ }negative
column,{ }summing{ }over{ }the{ }target{ }rows.{ }In{ }creation{ }coordinates
\begin{math}\mathnormal{X},\mathnormal{Y}\end{math}{ }the{ }operator{ }is{ }proportional{ }to
\begin{math}\sum_{\mathnormal{l}}\partial_{\mathnormal{X}_{li}}\partial_{\mathnormal{Y}_{lj}}\end{math}{ }for{ }\begin{math}\mathnormal{i}\end{math}{ }positive
and{ }\begin{math}\mathnormal{j}\end{math}{ }negative.{ }This{ }follows{ }by{ }commuting{ }it{ }with{ }multiplication
by{ }each{ }letter,{ }using{ }the{ }infinitesimal{ }action{ }on{ }the{ }position
and{ }momentum{ }variables.{ }Its{ }weight{ }is{ }\begin{math}\mathnormal{e}_{\mathnormal{i}}-\mathnormal{e}_{\mathnormal{j}}\end{math}{ }and{ }the{ }two
column{ }weights{ }in{ }multiplication{ }are{ }\begin{math}-\mathnormal{e}_{\mathnormal{i}},\mathnormal{e}_{\mathnormal{j}}\end{math}.{ }Thus{ }it{ }annihilates
the{ }two{ }separate{ }single-sign{ }polynomials{ }and{ }the{ }joint{ }harmonics
whose{ }two{ }row{ }sets{ }are{ }disjoint.{ }Definite{ }target{ }translation
commutes{ }with{ }these{ }differentials.{ }These{ }are{ }holomorphic{ }vectors:
on{ }a{ }polynomial{ }of{ }degree{ }\begin{math}\mathnormal{D}\end{math}{ }a{ }Lie{ }generator{ }is{ }a{ }sum{ }of{ }quadratic
creation{ }and{ }annihilation{ }operators{ }with{ }norm{ }bounded{ }in{ }degree
\begin{math}\mathnormal{D}\end{math}{ }by{ }\begin{math}\mathnormal{C}(\mathnormal{D}+2)\end{math}.{ }Iteration,{ }increasing{ }degree{ }by{ }at{ }most{ }two,
gives{ }a{ }bound{ }\begin{math}\mathnormal{C}_{\mathnormal{D}}^{\mathnormal{l}+1}\mathnormal{l}!\end{math}{ }in{ }every{ }fixed{ }Schwartz{ }seminorm
after{ }increasing{ }the{ }constant.{ }This{ }gives{ }the{ }local{ }analytic
extension{ }and{ }integrates{ }the{ }upper{ }triangular{ }equations.

Write{ }\begin{math}\mathnormal{p} = \kappa+\mathnormal{j}-1\end{math},{ }\begin{math}\mathnormal{q} = \mathnormal{m}-\mathnormal{j}\end{math},{ }\begin{math}\mathnormal{p}+\mathnormal{q} = \mathnormal{r}\end{math},{ }and{ }at{ }one{ }place{ }set
\begin{math}\mathnormal{c} = 3\mathnormal{r}-\mathnormal{w}_{\mathnormal{j}}\end{math},{ }\begin{math}\mathnormal{a}_{0} = \mathnormal{j}-\mathnormal{m}/2\end{math}.{ }Number{ }\begin{math}\lambda\end{math}{ }in{ }decreasing{ }order
before{ }reversing{ }the{ }positive{ }block.{ }In{ }the{ }holomorphic{ }order
the{ }numbers{ }of{ }boxes{ }on{ }the{ }positive{ }and{ }negative{ }columns{ }are
respectively
\begin{displaymath}
 \mathnormal{P}_{\mathnormal{i}} = \lambda_{\mathnormal{p}+1-\mathnormal{i}}+\mathnormal{w}_{\mathnormal{j}}-(\mathnormal{t}-1)/2-\mathnormal{i},\qquad
 \mathnormal{N}_{\mathnormal{l}} = -\lambda_{\mathnormal{r}+1-\mathnormal{l}}-\mathnormal{w}_{\mathnormal{j}}-(\mathnormal{t}-1)/2-(\mathnormal{q}-\mathnormal{l}+1).
\end{displaymath}
To{ }obtain{ }these{ }expressions,{ }sum{ }the{ }successive{ }gaps,{ }less{ }one{ }for
each{ }gap,{ }up{ }to{ }the{ }nearer{ }end{ }of{ }the{ }inserted{ }string.{ }The
intermediate{ }weights{ }cancel.
For{ }the{ }full{ }target{ }of{ }rank{ }\begin{math}6\mathnormal{r}\end{math},{ }the{ }weights{ }are{ }therefore
\begin{displaymath}\begin{aligned}
 \mathnormal{k}_{+,\mathnormal{i}} &= -\mathnormal{c}-\mathnormal{P}_{\mathnormal{i}} = -\lambda_{\mathnormal{p}+1-\mathnormal{i}}+\mathnormal{i}-(\mathnormal{r}+1)/2,\\
 \mathnormal{k}_{-,\mathnormal{l}} &= 6\mathnormal{r}-\mathnormal{c}+\mathnormal{N}_{\mathnormal{l}} = -\lambda_{\mathnormal{r}+1-\mathnormal{l}}+(\mathnormal{r}-1)/2-\mathnormal{q}+\mathnormal{l}.
\end{aligned}\end{displaymath}
This{ }is{ }the{ }weight{ }\begin{math}-\lambda+\rho_{\mathnormal{G}}-2\rho_{\mathnormal{K}}\end{math}{ }with{ }the{ }indicated
compact{ }orders.{ }The{ }full{ }principal-space{ }lift{ }\begin{math}\mathnormal{L}\end{math}{ }at{ }twist{ }one
is{ }injective,{ }so{ }\begin{math}\mathnormal{F} = \mathnormal{L}^{*}\mathnormal{L}(\mathnormal{L}^{*}\mathnormal{L})^{-1}\mathnormal{F}\end{math}{ }on{ }that{ }finite-dimensional
space.{ }Its{ }descent{ }is{ }the{ }conjugate{ }of{ }the{ }holomorphic{ }kernel
just{ }calculated.{ }Hence{ }\begin{math}\mathnormal{U} = \overline{\mathnormal{F}}\end{math}{ }has{ }weight{ }\begin{math}\mathnormal{k}\end{math}.
The{ }nearest{ }entries{ }on{ }opposite{ }signs{ }before{ }negation{ }differ{ }by
\begin{math}2\mathnormal{h}_{2}\end{math},{ }giving{ }signed{ }weight{ }gap{ }at{ }least{ }\begin{math}2\mathnormal{h}_{2}-2\mathnormal{r}\end{math}{ }and
\begin{math}\max|\mathnormal{k}_{\mathnormal{i}}|\leq5\mathnormal{b}\end{math}.{ }When{ }\begin{math}\mathnormal{q} = 0\end{math}{ }the{ }gap{ }condition{ }is{ }empty.

The{ }small{ }target{ }has{ }rank{ }\begin{math}\mathnormal{s}^{\circ} = \mathnormal{t}-9\mathnormal{m}-1 > 2\mathnormal{r}\end{math}{ }and{ }source{ }exponent
\begin{math}-\mathnormal{a}_{0}\end{math}.{ }Its{ }negative-letter{ }highest{ }vector{ }has{ }weights
\begin{displaymath}
  \mathnormal{w}_{+,\mathnormal{i}} = \mathnormal{a}_{0},\qquad \mathnormal{w}_{-,\mathnormal{l}} = \mathnormal{s}^{\circ}+\mathnormal{a}_{0}+\mathnormal{N}_{\mathnormal{l}}.
\end{displaymath}
The{ }large{ }target{ }of{ }rank{ }\begin{math}\mathnormal{N}'' = \mathnormal{r}+9\mathnormal{m}+1\end{math}{ }has{ }source{ }exponent
\begin{math}\mathnormal{c}+\mathnormal{a}_{0}\end{math}{ }since{ }\begin{math}\mathnormal{j}+(\mathnormal{t}+\kappa-1)/2 = 3\mathnormal{r}+\mathnormal{a}_{0}\end{math}.{ }Its{ }positive-letter
weight{ }is{ }\begin{math}-\mathnormal{c}-\mathnormal{a}_{0}-\mathnormal{P}_{\mathnormal{i}}\end{math}{ }and{ }\begin{math}\mathnormal{N}''-\mathnormal{c}-\mathnormal{a}_{0}\end{math}{ }respectively.{ }Addition
gives{ }\begin{math}\mathnormal{k}\end{math}{ }since{ }\begin{math}\mathnormal{N}''+\mathnormal{s}^{\circ} = 6\mathnormal{r}\end{math}.{ }In{ }the{ }third{ }exchange{ }use
\begin{math}\mathnormal{I}_{3\mathnormal{m}}\mathnormal{s}_{\mathnormal{i}} = \mathnormal{s}_{\mathnormal{i}}\end{math}.{ }The{ }resulting{ }large-block{ }class{ }expression
multiplied{ }by{ }the{ }scalar{ }\begin{math}\kappa_{1}\end{math}{ }shows{ }that{ }every
\begin{math}\mathnormal{F}_{\mathnormal{i}}^{\natural}\end{math}{ }is{ }holomorphic{ }of{ }weight{ }\begin{math}\mathnormal{k}-\mathnormal{w}\end{math},{ }including{ }if
that{ }scalar{ }were{ }zero.{ }Target{ }translations{ }only{ }change{ }the
row{ }coefficients.{ }At{ }\begin{math}\mathnormal{q} > 0\end{math}{ }the{ }last{ }negative{ }count{ }is
\begin{math}\mathnormal{N}_{\mathnormal{q}} = \mathnormal{h}_{2}-(\mathnormal{t}+1)/2 = \Delta'\end{math},{ }so{ }\begin{math}\mathnormal{w}\end{math}{ }has{ }gap{ }at{ }least
\begin{math}\Delta'\geq300\nu\end{math}{ }for{ }\begin{math}\nu = 2ft^{3}\end{math},{ }using
\begin{math}\mathnormal{h}_{2} \geq \mathnormal{x}^{40}\end{math}{ }and{ }\begin{math}ft^{3} = \mathnormal{O}(\mathnormal{x}^{26}\log \mathnormal{x})\end{math}.

\paragraph{An integral comparison with explicit loss.}
Put{ }\begin{math}\mathnormal{B} = 5\mathnormal{b}\end{math},{ }\begin{math}\mathnormal{H} = \mathnormal{B}^{7\nu}\end{math}.{ }For{ }two{ }weights{ }\begin{math}\mathnormal{a},\mathnormal{a}'\end{math}{ }on{ }rank
\begin{math}2 \leq \mathnormal{s} \leq \mathnormal{t}\end{math}{ }with{ }the{ }above{ }compact{ }ordering{ }and{ }gaps{ }at
least{ }\begin{math}300\nu\end{math},{ }assume{ }\begin{math}\max|\mathnormal{a}'_{\mathnormal{i}}|\leq \mathnormal{B}\end{math}.{ }At{ }an{ }indefinite
place{ }write{ }\begin{math}\mathnormal{A} = \mathnormal{h}_{++}\end{math}{ }and{ }\begin{math}\mathnormal{D} = \mathnormal{h}_{--}\end{math}.{ }Unitarity{ }gives
\begin{math}\mathnormal{A}^{*}\mathnormal{A},\mathnormal{D}^{*}\mathnormal{D}\geq1\end{math}{ }and{ }\begin{math}|\det \mathnormal{A}| = |\det \mathnormal{D}|\end{math}.{ }Before{ }the{ }block
boundary{ }every{ }proper{ }leading{ }minor{ }is{ }bounded{ }by{ }\begin{math}|\det \mathnormal{A}|\end{math}
by{ }exterior{ }powers.{ }After{ }it,{ }use{ }Jacobi's{ }complementary{ }minor
and{ }\begin{math}\mathnormal{h}^{-1} = Jh^{*}\mathnormal{J}\end{math}{ }to{ }obtain{ }the{ }same{ }bound.{ }At{ }the{ }boundary
the{ }determinant{ }is{ }exact,{ }which{ }matters{ }since{ }its{ }exponent{ }can
be{ }negative.{ }Telescoping{ }then{ }gives
\begin{displaymath}
 |\mathnormal{m}_{\mathnormal{a},\tau}(\mathnormal{h})|\leq |\det \mathnormal{A}|^{-300\nu},\qquad
 |\det \mathnormal{A}|\geq \max(1,\|\mathnormal{h}\|/2)
\end{displaymath}
by{ }the{ }hyperbolic{ }Cartan{ }blocks.{ }Definite{ }factors{ }have{ }modulus
at{ }most{ }one{ }and{ }norm{ }one.

Take{ }\begin{math}\mathnormal{D}_{0} = 48sB\end{math},{ }\begin{math}\mathnormal{A}_{0} = 10\mathnormal{s}^{3}\end{math}{ }and{ }let{ }\begin{math}\mathnormal{V}_{\tau}\end{math}{ }be{ }the{ }mass
of{ }the{ }operator{ }ball{ }about{ }one{ }of{ }radius{ }\begin{math}\mathnormal{D}_{0}^{-1}\end{math}.{ }On{ }that
ball{ }the{ }logarithmic{ }modulus{ }of{ }each{ }proper{ }minor{ }is{ }bounded{ }by
\begin{math}2\mathnormal{s}/\mathnormal{D}_{0}\end{math}.{ }The{ }sum{ }of{ }absolute{ }successive{ }weight{ }differences
is{ }at{ }most{ }\begin{math}6\mathnormal{B}\end{math}{ }by{ }monotonicity{ }on{ }each{ }block.{ }Hence
\begin{math}|\mathnormal{m}_{\mathnormal{a}',\tau}|\geq1/2\end{math}{ }there.{ }Radial{ }packing{ }as{ }in{ }the radial covering-ball integral
bounds{ }the{ }integral{ }of{ }\begin{math}(2/\|\mathnormal{h}\|)^{\mathnormal{A}_{0}}\end{math}{ }by
\begin{math}2^{\mathnormal{A}_{0}+1}(3\mathnormal{D}_{0})^{2\mathnormal{s}^{2}}\mathnormal{V}_{\tau}\end{math}.{ }Use{ }\begin{math}\mathnormal{A}_{0}+6\nu\leq300\nu\end{math}
at{ }a{ }place{ }of{ }maximal{ }norm,{ }at{ }cost{ }\begin{math}2^{6\nu}\end{math},{ }and{ }\begin{math}\mathnormal{A}_{0}\end{math}
elsewhere.{ }The{ }resulting{ }pointwise{ }bound{ }is{ }the{ }same{ }product
regardless{ }of{ }which{ }place{ }attains{ }the{ }maximum.{ }With
\begin{math}\mathnormal{I}_{\mathnormal{a}'} = \int|\mathnormal{m}_{\mathnormal{a}'}|^{2}\end{math}{ }this{ }proves
\begin{displaymath}
 0 < 4^{-\mathnormal{f}}\prod \mathnormal{V}_{\tau} \leq \mathnormal{I}_{\mathnormal{a}'} < \infty,
\end{displaymath}
\[
 \NumberedFormula{\begin{aligned}
 \frac{\int\|\mathnormal{h}\|^{6\nu}|\mathnormal{m}_{\mathnormal{a}}(\mathnormal{h})|\,dh}{\mathnormal{I}_{\mathnormal{a}'}}
 &\leq 2^{6\nu+\mathnormal{f}(\mathnormal{A}_{0}+3)}(3\mathnormal{D}_{0})^{2fs^{2}}\\
 &\leq 2^{13\nu}\mathnormal{B}^{2\nu} \leq \mathnormal{H}.
\end{aligned}}\tag{D.47}
\]
Here{ }\begin{math}3\mathnormal{D}_{0} \leq \mathnormal{B}^{2}\end{math}{ }eventually{ }and{ }\begin{math}fs^{3} \leq \nu/2\end{math}.{ }This{ }is
(D.47),{ }including{ }the{ }cases{ }\begin{math}(\mathnormal{w},\mathnormal{k})\end{math}{ }and{ }\begin{math}(\mathnormal{k}_{1},\mathnormal{k}_{3})\end{math}{ }below.

\paragraph{Carrier and first minima.}
The{ }fixed{ }carrier{ }\begin{math}\varphi\end{math}{ }on{ }\begin{math}\mathnormal{S}\end{math}{ }of{ }signature{ }\begin{math}(2\mathnormal{m},\mathnormal{m})\end{math}{ }is
the{ }lift{ }from{ }the{ }negative{ }definite{ }rank-\begin{math}\mathnormal{m}\end{math}{ }source.{ }Its{ }source
weight{ }is{ }zero{ }since{ }the{ }negative{ }determinant{ }power{ }\begin{math}2\mathnormal{m}\end{math}
cancels{ }the{ }positive{ }target{ }count{ }\begin{math}2\mathnormal{m}\end{math}.{ }Its{ }real{ }coefficient
is{ }constant{ }positive.{ }Were{ }the{ }lift{ }zero,{ }the{ }zero-lift{ }pairing
of{ }D.10.1{ }with{ }both{ }forms{ }one{ }would{ }give{ }a{ }zero{ }product{ }of
positive{ }masses{ }and{ }the{ }squared{ }polynomial{ }norm.{ }Here{ }the
source{ }is{ }anisotropic{ }and{ }\begin{math}3\mathnormal{m} > 2\mathnormal{m}\end{math}.{ }The{ }first{ }two{ }exchanges
realize{ }the{ }same{ }carrier{ }by{ }square{ }determinant{ }tests{ }against
a{ }positive{ }definite{ }group{ }of{ }rank{ }\begin{math}3\mathnormal{m}\end{math}.{ }The{ }finite{ }determinant
character{ }cancels{ }on{ }the{ }full{ }integral{ }group,{ }and{ }the{ }degree
zero{ }real{ }vector{ }gives{ }weight{ }\begin{math}(0,3\mathnormal{m})\end{math}.{ }The{ }carrier{ }is{ }rapid.
Indeed{ }in{ }the{ }short{ }isotropic{ }direction{ }\begin{math}\mathnormal{d}'\end{math}{ }of{ }the{ }source{ }the
modulation{ }on{ }the{ }selected{ }half{ }has{ }coefficient{ }\begin{math}\mathnormal{C}'^{*}Yd'\end{math}{ }with
\begin{math}\mathnormal{C}'\end{math}{ }a{ }full{ }target{ }frame.{ }It{ }is{ }nonzero{ }throughout{ }the{ }compact
support{ }because{ }\begin{math}\mathnormal{Y}\end{math}{ }is{ }invertible.{ }The{ }compact{ }averaging
argument{ }of{ }D.11{ }on{ }p.~\pageref{local:modulation} therefore{ }annihilates{ }the
datum.{ }If{ }\begin{math}\mathnormal{P}\end{math}{ }denotes{ }this{ }average,{ }Fubini{ }and{ }invariance{ }give
\begin{math}\mathnormal{P}^{2} = \mathnormal{P}\end{math},{ }whence{ }\begin{math}(1-\mathnormal{P})^{\mathnormal{l}} = 1-\mathnormal{P}\end{math}{ }for{ }every{ }integer{ }\begin{math}\mathnormal{l}\geq1\end{math}.{ }Representatives{ }fixing{ }the{ }finite{ }test
have{ }real{ }shifts{ }of{ }size{ }\begin{math}\mathnormal{O}(\|\mathnormal{d}'\|)\end{math}{ }by{ }additive{ }approximation.
Taking{ }\begin{math}\mathnormal{l}\end{math}{ }successive{ }differences{ }gains{ }\begin{math}\mathnormal{O}_{\mathnormal{l}}(\|\mathnormal{d}'\|^{\mathnormal{l}})\end{math}{ }against
the{ }fixed{ }polynomial{ }growth{ }bound{ }for{ }the{ }theta{ }functional.{ }The
definite{ }target{ }has{ }finitely{ }many{ }classes.{ }This{ }gives{ }every
required{ }power{ }of{ }decay{ }and{ }permits{ }one{ }fixed{ }peak{ }\begin{math}\mathnormal{z}_{\mathnormal{S}}\end{math}.

For{ }the{ }first-minimum{ }argument{ }of{ }this{ }construction{ }the{ }leading{ }Gram
determinants{ }divided{ }by{ }those{ }of{ }the{ }sign{ }matrix{ }along{ }the
transvection{ }are
\begin{displaymath}
  \mathnormal{P}_{\mathnormal{l}} = 1-2\operatorname{Re}((\tau \mathnormal{p}_{0})(\mathnormal{s}-\mathnormal{i}))
                 \sum_{\mathnormal{i}'\leq \mathnormal{l}}\mathnormal{J}_{\mathnormal{i}'\mathnormal{i}'}|\mathnormal{v}_{\tau \mathnormal{i}'}|^{2}.
\end{displaymath}
Indeed{ }the{ }rank-one{ }quadratic{ }term{ }vanishes{ }by{ }isotropy.{ }The
positive{ }and{ }negative{ }squared{ }lengths{ }are{ }equal,{ }so{ }the{ }sequence
goes{ }monotonically{ }to{ }\begin{math}\mathnormal{P} = 1+(\operatorname{Im}\mathnormal{s}-1)\eta_{\tau}\end{math}
and{ }back{ }to{ }one,{ }with{ }\begin{math}\eta_{\tau} =\operatorname{Im}(\tau \mathnormal{p}_{0})
\|\mathnormal{v}_{\tau}\|^{2}\end{math}.{ }When{ }\begin{math}\mathnormal{B}\sum\eta_{\tau} < 1\end{math}{ }all{ }minors{ }are
positive{ }in{ }this{ }normalized{ }sense.{ }Indefinite{ }Gram-Schmidt
gives{ }a{ }group{ }factor{ }and{ }an{ }upper{ }triangular{ }factor{ }with{ }squared
diagonal{ }moduli{ }\begin{math}\mathnormal{P}_{\mathnormal{l}}/\mathnormal{P}_{\mathnormal{l}-1}\end{math}.{ }This{ }defines{ }the{ }holomorphic
extension{ }along{ }the{ }whole{ }disk{ }chart{ }by{ }local{ }triangular
equivariance.{ }Above{ }height{ }one{ }the{ }weighted{ }logarithmic{ }sum{ }is
at{ }most{ }\begin{math}-\log \mathnormal{P}\end{math}{ }by{ }the{ }gap.{ }Below{ }it{ }the{ }bound{ }is
\begin{math}-2\mathnormal{B}\log \mathnormal{P}\leq4\mathnormal{B}\eta_{\tau}\end{math}.{ }The{ }periodic{ }Schwarz{ }argument
therefore{ }applies{ }with{ }\begin{math}\mathnormal{p}_{0} = \sqrt{-\mathnormal{d}},\mathnormal{G}_{0}\sqrt{-\mathnormal{d}}\end{math}{ }and
\begin{math}\mathnormal{C} = \sqrt{\mathnormal{b}},\mathnormal{b}^{23}\end{math}{ }on{ }the{ }respective{ }groups.{ }The{ }truncated
first{ }minima{ }have{ }product{ }at{ }least{ }\begin{math}(5\mathnormal{b}^{51/4})^{-1} \geq \mathnormal{b}^{-13}\end{math}.
The{ }padding{ }by{ }standard{ }lattices{ }does{ }not{ }reduce{ }this{ }bound.

\paragraph{The finite Fourier average and its real error.}
Write{ }\begin{math}\mathnormal{s} = 3\mathnormal{m}\end{math},{ }\begin{math}\mathnormal{s}' = \mathnormal{r}+3\mathnormal{m}\end{math},{ }\begin{math}\mathnormal{Q}_{\mathnormal{E}} = dN_{1}\end{math}.{ }The{ }Euclidean{ }dual{ }of
the{ }moved{ }source{ }lattice{ }is{ }twice{ }its{ }trace{ }dual{ }acted{ }on{ }by
the{ }sign{ }matrix.{ }Since{ }\begin{math}\mathnormal{Q}_{\mathnormal{E}}\end{math}{ }lies{ }in{ }the{ }different,{ }its{ }minimum
is{ }at{ }least{ }\begin{math}2\lambda_{\mathnormal{S}}/\mathnormal{Q}_{\mathnormal{E}}\end{math}.{ }By [\bref{7}, { }Theorem{ }2.2] the{ }covering
radius{ }is{ }at{ }most{ }\begin{math}fsQ_{\mathnormal{E}}/(2\lambda_{\mathnormal{S}})\end{math}.{ }At{ }each{ }step{ }choose{ }a
point{ }twice{ }this{ }distance{ }from{ }the{ }origin{ }orthogonal{ }to{ }the
archimedean{ }span{ }of{ }the{ }previous{ }\begin{math}\mathnormal{E}\end{math}-vectors{ }and{ }approximate
it{ }by{ }a{ }lattice{ }point.{ }This{ }produces{ }a{ }basis{ }over{ }\begin{math}\mathnormal{E}\end{math}{ }in{ }the
lattice{ }with{ }lengths{ }at{ }most{ }\begin{math}3fsQ_{\mathnormal{E}}/(2\lambda_{\mathnormal{S}})\end{math}.{ }A{ }nonzero
integral{ }Hom{ }map{ }cannot{ }annihilate{ }them{ }all,{ }so
\begin{displaymath}
 \lambda_{\mathrm{Hom}} \geq
   \frac{\lambda_{\mathnormal{S}}\lambda_{\widetilde{\mathnormal{W}}_{\mathnormal{j}}}}{6\mathnormal{Q}_{\mathnormal{E}}(fs)^{2}ss'}.
\end{displaymath}
For{ }\begin{math}\mathnormal{c}_{*} = \mathnormal{N}_{1}/\bar{\pi}_{\mathnormal{G}}^{2}\end{math}{ }we{ }have
\begin{math}\mathnormal{c}_{*}\alpha\mathfrak{M}^{2}\widehat{\mathcal{O}}_{\mathnormal{E}}
\subseteq \widehat{\mathcal{O}}_{\mathnormal{E}}\end{math}{ }and{ }\begin{math}|\tau \mathnormal{c}_{*}| = \mathnormal{N}_{1}/\mathnormal{G}_{0}\end{math}.
Thus{ }\begin{math}\mathnormal{b}^{6}|\tau \mathnormal{c}_{*}|\leq (2\pi/\sqrt{\mathnormal{d}})^{1/2}\lambda_{\mathrm{Hom}}\end{math}
eventually,{ }by{ }\begin{math}\mathnormal{G}_{0} \geq \mathnormal{b}^{20}\end{math}{ }and{ }the{ }polynomial{ }bounds{ }for
the{ }remaining{ }factors.

Let{ }\begin{math}\mathnormal{P}\end{math}{ }be{ }the{ }prescribed{ }product{ }on{ }\begin{math}(\mathnormal{S},\widetilde{\mathnormal{W}}_{\mathnormal{j}})\end{math}.
In{ }terms{ }of{ }\begin{math}\mathnormal{D}_{\tau} = \Delta'+\sum_{\mathnormal{h}} \mathnormal{k}_{\tau}^{+}(\mathnormal{h})\end{math}{ }its{ }degree{ }is
\begin{displaymath}
 \mathnormal{d}_{\mathnormal{P}} = \sum_{\tau}\big[\mathnormal{m}(\mathnormal{D}_{\tau}+\mathnormal{N}''+\mathnormal{m})
                       +2\mathnormal{m}(\mathnormal{D}_{\tau}-\Delta')\big].
\end{displaymath}
Each{ }determinant{ }is{ }nonzero{ }by{ }its{ }distinct{ }rows{ }and{ }columns.
Set{ }\begin{math}\mathnormal{e} = fss'\end{math},{ }\begin{math}\mathnormal{q}_{*} = 2\nu > \mathnormal{e}\end{math},{ }\begin{math}\mathnormal{L}_{*} = \mathnormal{b}^{6}\end{math}.{ }Then
\begin{math}100(\mathnormal{d}_{\mathnormal{P}}+2\mathnormal{q}_{*}) \leq \mathnormal{b}^{2}\end{math}{ }eventually.{ }For{ }each{ }additive{ }residue
character{ }\begin{math}\psi_{\mathnormal{T}}\end{math}{ }write{ }\begin{math}\Theta_{\mathnormal{T}}\end{math}{ }for{ }its{ }theta{ }kernel{ }and{ }put
\begin{displaymath}
 \Psi = \frac{1}{\#\{\mathnormal{T}\}}\sum_{\mathnormal{T}}
           \overline{\Theta_{\mathnormal{T}}(\mathnormal{z}_{\mathnormal{S}},\mathnormal{z}\oplus1)}\,\psi_{\mathnormal{T}} .
\end{displaymath}
The{ }conjugation{ }is{ }essential.{ }Apply{ }the rational-difference Poisson identity{ }to{ }the{ }two{ }evaluations
of{ }each{ }term,{ }cancel{ }the{ }common{ }Weil{ }move{ }and{ }average.{ }At{ }a
split{ }place{ }the{ }box{ }overlap{ }requires{ }an{ }integral{ }position{ }shift.
The{ }vacuum{ }modulation{ }integral{ }requires{ }an{ }integral{ }dual{ }shift.
The{ }character{ }ratio{ }on{ }the{ }box{ }is{ }the{ }character{ }evaluated{ }on
the{ }position{ }shift,{ }so{ }the{ }mean{ }requires{ }this{ }shift{ }to{ }vanish
modulo{ }\begin{math}\mathfrak{M}^{2}\end{math}.{ }At{ }other{ }places{ }the{ }overlap{ }requires
integrality{ }by{ }self-duality.{ }Consequently{ }the{ }surviving{ }rational
differences{ }become{ }integral{ }Hom{ }maps{ }after{ }multiplication{ }by
\begin{math}\mathnormal{c}_{*}\end{math}.{ }Their{ }real{ }coordinates{ }are{ }\begin{math}\mathnormal{L}_{*}\end{math}-separated.{ }The{ }zero
term{ }is{ }\begin{math}\mathnormal{C}_{\mathnormal{P}}(\mathnormal{u},\mathnormal{h}) = \langle \mathnormal{v}_{\mathnormal{P}},\Omega(\mathnormal{u},\mathnormal{h})\mathnormal{v}_{\mathnormal{P}}\rangle\end{math}.

For{ }accuracy,{ }the{ }coefficient{ }estimate{ }follows{ }from{ }the{ }weak
operator{ }identity{ }with{ }\begin{math}\mathnormal{a},\mathnormal{b}\end{math}{ }unit{ }Schwartz{ }vectors
\begin{displaymath}
 \int\rho(\mathnormal{X})|\mathnormal{a}\rangle\langle \mathnormal{b}|\rho(\mathnormal{X})^{*}\,dX
             = \langle \mathnormal{b},\mathnormal{a}\rangle \mathnormal{I} .
\end{displaymath}
Use{ }normalized{ }phase-space{ }measure.{ }In{ }a{ }position{ }model{ }Fourier
inversion{ }in{ }momentum{ }restricts{ }the{ }kernel{ }to{ }the{ }diagonal{ }and
integration{ }in{ }position{ }gives{ }the{ }displayed{ }scalar.{ }Take{ }\begin{math}\mathnormal{a}\end{math}
the{ }vacuum{ }and{ }\begin{math}\mathnormal{b} = \omega(\sigma)\mathnormal{a}\end{math}.{ }The{ }reciprocal{ }of{ }the
absolute{ }overlap{ }is{ }at{ }most{ }\begin{math}\|\sigma\|^{\mathnormal{e}}\end{math}{ }by{ }the{ }vacuum
determinant{ }formula.{ }The{ }coherent{ }amplitude{ }of{ }\begin{math}\mathnormal{v}_{\mathnormal{P}}\end{math}{ }is
\begin{math}\mathnormal{V}(\mathnormal{X}) = |\mathnormal{P}(\mathnormal{X})|\mathnormal{e}^{-\|\mathnormal{X}\|^{2}/2}\end{math}{ }in{ }Fock{ }coordinates.{ }Covariance
and{ }a{ }volume-preserving{ }change{ }of{ }variables{ }therefore{ }bound{ }the
shifted{ }coefficient{ }by
\begin{math}\|\sigma\|^{\mathnormal{e}}\int \mathnormal{V}(\mathnormal{X})\mathnormal{V}(\sigma \mathnormal{X}+\mathnormal{Y})dX\end{math}.
With{ }\begin{math}\mathnormal{A} = \mathnormal{d}_{\mathnormal{P}}+\mathnormal{e}\end{math},{ }\begin{math}\mathnormal{a}_{*}^{2} = 1+\mathnormal{q}_{*}/\mathnormal{A}\end{math},{ }dilation{ }of{ }each{ }factor
pulls{ }out{ }\begin{math}\mathnormal{a}_{*}^{\mathnormal{d}_{\mathnormal{P}}}\end{math}{ }and{ }leaves{ }an{ }exponential
\begin{math}\exp(-\mathnormal{q}_{*}\|\mathnormal{X}\|^{2}/(2(\mathnormal{A}+\mathnormal{q}_{*})))\end{math}{ }at{ }its{ }argument.
Cauchy-Schwarz{ }on{ }the{ }dilated{ }product{ }costs{ }in{ }total
\begin{math}\mathnormal{a}_{*}^{2\mathnormal{A}} \leq \mathnormal{e}^{\mathnormal{q}_{*}}\end{math},{ }where{ }the{ }base{ }of{ }the{ }exponential{ }is
Euler's{ }number.{ }Using
\begin{math}\|\mathnormal{Y}\|^{2}\leq2\|\sigma\|^{2}(\|\mathnormal{X}\|^{2}+\|\sigma \mathnormal{X}+\mathnormal{Y}\|^{2})\end{math}
and{ }maximizing{ }\begin{math}\mathnormal{t}^{\mathnormal{q}_{*}}\mathnormal{e}^{-\mathnormal{t}}\end{math}{ }gives{ }the{ }bound
\begin{displaymath}
 \|\mathnormal{v}_{\mathnormal{P}}\|^{2}\|\sigma\|^{\mathnormal{e}+2\mathnormal{q}_{*}}
                  [4(\mathnormal{A}+\mathnormal{q}_{*})]^{\mathnormal{q}_{*}}\|\mathnormal{Y}\|^{-2\mathnormal{q}_{*}}.
\end{displaymath}
The{ }packing{ }integral{ }contributes{ }at{ }most
\begin{math}3^{2e}\mathnormal{q}_{*}\mathnormal{L}_{*}^{-2\mathnormal{q}_{*}}/(\mathnormal{q}_{*}-\mathnormal{e}) \leq (5/\mathnormal{L}_{*})^{2\mathnormal{q}_{*}}\end{math}.
Since{ }\begin{math}100(\mathnormal{A}+\mathnormal{q}_{*})/\mathnormal{L}_{*}^{2} \leq \mathnormal{b}^{-10}\end{math}{ }and
\begin{math}\|\sigma\|\leq \|\mathnormal{u}\|\|\mathnormal{h}\|\end{math},{ }the{ }resulting{ }error{ }is
\begin{math}\mathnormal{b}^{-20\nu}\|\mathnormal{u}\|^{6\nu}\|\mathnormal{h}\|^{6\nu} \mathnormal{C}_{\mathnormal{P}}(1,1)\end{math}.

\paragraph{The carrier coefficient, including the conjugated factor.}
Put
\begin{displaymath}
 \mathnormal{k}_{1} = (-\Delta',6\mathnormal{m}+1),\qquad
 \mathnormal{k}_{2} = (\Delta',\mathnormal{D}_{\tau}+\mathnormal{r}+2\mathnormal{m}),\qquad
 \mathnormal{k}_{3} = (0,\mathnormal{D}_{\tau}+\mathnormal{N}''+2\mathnormal{m})
\end{displaymath}
on{ }the{ }two{ }sign{ }blocks{ }of{ }\begin{math}\mathnormal{S}\end{math}.{ }We{ }verify
\begin{math}\mathnormal{C}_{\mathnormal{P}}(\mathnormal{u},1) = \mathnormal{C}_{\mathnormal{P}}(1,1)\mathnormal{m}_{\mathnormal{k}_{2}}(\mathnormal{u})\overline{\mathnormal{m}_{\mathnormal{k}_{3}}(\mathnormal{u})}\end{math}.
At{ }one{ }place{ }write{ }\begin{math}\mathnormal{A} = \det \mathnormal{u}_{++}\end{math},{ }\begin{math}\mathnormal{D} = \det \mathnormal{u}_{--}\end{math},
\begin{math}\mathnormal{d}_{\mathnormal{u}} = \det \mathnormal{u}\end{math},{ }\begin{math}\mathnormal{R}_{+} = \mathnormal{r}+2\mathnormal{m}\end{math},{ }\begin{math}\mathnormal{P}_{+} = \mathnormal{D}_{\tau}-\Delta'\end{math}{ }and
\begin{math}\mathnormal{P}_{-} = \mathnormal{D}_{\tau}+\mathnormal{N}''+\mathnormal{m}\end{math}.{ }The{ }normalized{ }coefficient{ }is
\begin{displaymath}
 \mathnormal{d}_{\mathnormal{u}}^{\mathnormal{D}_{\tau}-\mathnormal{m}}\bar{\mathnormal{A}}^{-\mathnormal{m}}\bar{\mathnormal{D}}^{-\mathnormal{R}_{+}}\mathnormal{A}^{-\mathnormal{P}_{+}}\mathnormal{D}^{-\mathnormal{P}_{-}}.
\end{displaymath}
Indeed{ }the{ }first{ }power{ }is{ }the{ }source{ }splitting{ }character{ }and
the{ }two{ }conjugated{ }powers{ }are{ }the{ }inverse{ }determinant{ }of{ }the
negative{ }Hom{ }block.{ }For{ }the{ }other{ }two{ }powers{ }decompose{ }\begin{math}\mathnormal{u}\end{math}
into{ }two{ }compact{ }factors{ }and{ }a{ }hyperbolic{ }Cartan{ }factor.{ }Compact
substitution{ }gives{ }the{ }two{ }inverse{ }determinant{ }powers{ }because
every{ }minor{ }uses{ }the{ }whole{ }appropriate{ }source{ }sign{ }block.
On{ }a{ }hyperbolic{ }pair{ }with{ }diagonal{ }\begin{math}\mathnormal{c} = \cosh \mathnormal{s}\end{math}{ }the{ }mixed
creation-annihilation{ }transformation{ }has{ }diagonal{ }\begin{math}\mathnormal{c}\end{math}{ }and
off-diagonal{ }\begin{math}\sinh \mathnormal{s}\end{math}.{ }In{ }the{ }holomorphic{ }Fock{ }kernel{ }this
gives{ }mixed{ }exponential{ }coefficient{ }\begin{math}\mathnormal{c}^{-1}\end{math},{ }with{ }the{ }other
quadratics{ }pairing{ }the{ }two{ }opposite-sign{ }columns{ }in{ }the{ }same
target{ }row.{ }For{ }example{ }the{ }coherent{ }generating{ }kernel{ }of{ }one
pair,{ }with{ }holomorphic{ }output{ }\begin{math}\mathnormal{z}\end{math}{ }and{ }dual{ }input{ }\begin{math}\mathnormal{w}\end{math},{ }is
\begin{displaymath}
 \mathnormal{c}^{-1}\exp\!\left(
  \tanh \mathnormal{s}\,(\mathnormal{z}_{1}\mathnormal{z}_{2}-\mathnormal{w}_{1}\mathnormal{w}_{2})+
                    (\mathnormal{z}_{1}\mathnormal{w}_{1}+\mathnormal{z}_{2}\mathnormal{w}_{2})/\mathnormal{c}\right).
\end{displaymath}
Differentiating{ }in{ }\begin{math}\mathnormal{z}_{\mathnormal{i}}\end{math}{ }gives
\begin{math}\tanh \mathnormal{s}\,\mathnormal{z}_{3-\mathnormal{i}}+\mathnormal{w}_{\mathnormal{i}}/\mathnormal{c}\end{math}{ }times{ }the{ }kernel,{ }precisely{ }the
conjugated{ }annihilator{ }relation.{ }Differentiation{ }in{ }\begin{math}\mathnormal{w}_{\mathnormal{i}}\end{math}{ }gives
the{ }inverse{ }relation,{ }and{ }the{ }constant{ }is{ }the{ }vacuum{ }overlap.
Changing{ }a{ }frame{ }sign{ }only{ }changes{ }the{ }two{ }pure{ }quadratic
signs.{ }Neither{ }pure{ }term{ }contributes{ }when{ }extracting{ }the{ }given
polynomial{ }on{ }either{ }side,{ }because{ }its{ }two{ }sets{ }of{ }target{ }rows
are{ }disjoint.{ }Thus{ }each{ }occurrence{ }of{ }a{ }paired{ }column{ }contributes
\begin{math}\mathnormal{c}^{-1}\end{math}.{ }This{ }gives{ }the{ }displayed{ }coefficient{ }first{ }on{ }the
Cartan{ }factor,{ }then{ }on{ }the{ }group{ }by{ }compact{ }covariance.
Jacobi{ }gives{ }\begin{math}\mathnormal{A} = \mathnormal{d}_{\mathnormal{u}}\bar{\mathnormal{D}}\end{math},{ }\begin{math}\mathnormal{D} = \mathnormal{d}_{\mathnormal{u}}\bar{\mathnormal{A}}\end{math}.{ }Substitution
reduces{ }the{ }expression{ }to
\begin{displaymath}
 \mathnormal{d}_{\mathnormal{u}}^{\mathnormal{r}-\mathnormal{N}''}\mathnormal{A}^{\Delta'-\mathnormal{D}_{\tau}-\mathnormal{R}_{+}}
              \bar{\mathnormal{A}}^{-\mathnormal{D}_{\tau}-\mathnormal{N}''-2\mathnormal{m}},
\end{displaymath}
which{ }is{ }precisely{ }the{ }claimed{ }product{ }of{ }minors.{ }Multiplication
over{ }the{ }real{ }places{ }proves{ }the{ }assertion.

\paragraph{First reproduction and realization of the approximants.}
Both{ }\begin{math}\mathnormal{k}_{1},\mathnormal{k}_{3}\end{math}{ }have{ }gaps{ }at{ }least{ }\begin{math}300\nu\end{math}.{ }The{ }actual{ }column
formula{ }\begin{math}\mathnormal{D}_{\tau} = \mathnormal{w}_{\mathnormal{j}}-\mathnormal{j}-(\mathnormal{t}+\kappa-1)/2\end{math}{ }from{ }the{ }third{ }exchange
gives{ }\begin{math}\max|\mathnormal{k}_{3}|\leq5\mathnormal{b}\end{math}.{ }Write{ }\begin{math}\mathnormal{J} = \mathnormal{I}_{\mathnormal{k}_{3}} > 0\end{math},{ }\begin{math}\iota \mathnormal{h} = \mathnormal{h}\oplus1\end{math}
and{ }define
\begin{displaymath}\begin{aligned}
 \mathnormal{K}_{0}(\mathnormal{h})&= \int\varphi(\mathnormal{z}_{\mathnormal{S}}\mathnormal{u})\mathnormal{C}_{\mathnormal{P}}(\mathnormal{u},\iota \mathnormal{h})\mathnormal{m}_{\mathnormal{k}_{1}}(\mathnormal{u})\,du,\\
 \mathnormal{K}_{\mathnormal{z}}(\mathnormal{h})&= \int\varphi(\mathnormal{z}_{\mathnormal{S}}\mathnormal{u})
       \Theta_{\Psi,\mathnormal{P}}(\mathnormal{z}_{\mathnormal{S}}\mathnormal{u},(\mathnormal{z}\oplus1)\iota \mathnormal{h})\mathnormal{m}_{\mathnormal{k}_{1}}(\mathnormal{u})\,du.
\end{aligned}\end{displaymath}
Unitarity{ }bounds{ }\begin{math}\mathnormal{K}_{0}\end{math}{ }uniformly.{ }Since
\begin{math}(0,3\mathnormal{m})+\mathnormal{k}_{1}+\mathnormal{k}_{2} = \mathnormal{k}_{3}\end{math},{ }reproduction{ }on{ }\begin{math}\mathnormal{S}\end{math}{ }gives
\begin{math}\mathnormal{K}_{0}(1) = \varphi(\mathnormal{z}_{\mathnormal{S}})\mathnormal{C}_{\mathnormal{P}}(1,1)\mathnormal{J}\neq0\end{math}.{ }Integrability{ }follows{ }from
the{ }coefficient{ }identity{ }and{ }\begin{math}\int\|\mathnormal{u}\|^{6\nu}|\mathnormal{m}_{\mathnormal{k}_{1}}|\leq HJ\end{math}.
The{ }sparse{ }estimate{ }and{ }\begin{math}\sup|\varphi|\leq2|\varphi(\mathnormal{z}_{\mathnormal{S}})|\end{math}
now{ }imply
\begin{displaymath}
 |\mathnormal{K}_{\mathnormal{z}}(\mathnormal{h})-\mathnormal{K}_{0}(\mathnormal{h})|\leq \epsilon_{0}\|\mathnormal{h}\|^{6\nu},\qquad
 \epsilon_{0} = 2Hb^{-20\nu}|\mathnormal{K}_{0}(1)|.
\end{displaymath}

To{ }realize{ }\begin{math}\mathnormal{K}_{\mathnormal{z}}\end{math}{ }use{ }the{ }definite{ }target{ }\begin{math}\mathnormal{I}_{6\mathnormal{m}+1}\end{math}{ }for{ }\begin{math}\mathnormal{S}\end{math}.
Its{ }rank{ }is{ }\begin{math}2\dim S+1\end{math}.{ }On{ }the{ }fixed{ }inclusion{ }take
\begin{math}\mathnormal{Q}_{0} = \prod_{\tau}\det(\mathnormal{X}_{\tau,\mathnormal{e}(+),+})^{\Delta'}\end{math}.
The{ }source{ }determinant{ }exponent{ }is{ }zero.{ }The{ }preceding{ }weight
calculation{ }gives{ }\begin{math}-\Delta'\end{math}{ }on{ }positive{ }columns{ }and{ }\begin{math}6\mathnormal{m}+1\end{math}
on{ }negative{ }ones.{ }The{ }polynomial{ }is{ }nonzero{ }and{ }holomorphic
of{ }weight{ }\begin{math}\mathnormal{k}_{1}\end{math}.{ }For{ }each{ }definite{ }class{ }\begin{math}\mathnormal{p}\end{math}{ }the{ }short{ }basis
\begin{math}\mathnormal{Y}_{\mathnormal{p}}\end{math}{ }is{ }invertible.{ }Expressing{ }the{ }rows{ }of{ }a{ }translated{ }minor
in{ }its{ }rows{ }and{ }expanding{ }by{ }multilinearity{ }gives{ }exactly{ }the
span{ }of{ }the{ }allowed{ }products{ }\begin{math}\mathnormal{Q}_{\mathnormal{p},\mathnormal{R}}\end{math}.{ }Thus{ }the{ }first
zero-lift{ }consequence{ }gives{ }coefficients{ }\begin{math}\mathnormal{a}_{\mathnormal{p},\mathnormal{R}}\end{math},{ }fixed{ }at
\begin{math}\mathnormal{z}_{\mathnormal{S}}\end{math},{ }with
\begin{displaymath}
 \int \mathnormal{v}(\mathnormal{z}_{\mathnormal{S}}\mathnormal{u})\mathnormal{m}_{\mathnormal{k}_{1}}(\mathnormal{u})\,du
 = \sum_{\mathnormal{p},\mathnormal{R}}\mathnormal{a}_{\mathnormal{p},\mathnormal{R}}\int_{[\mathnormal{U}(\mathnormal{S})]}
                      \mathnormal{v}(\mathnormal{x})\Theta_{\delta_{\mathnormal{e}},\mathnormal{Q}_{\mathnormal{p},\mathnormal{R}}}(\mathnormal{x},\mathnormal{p})\,dx .
\end{displaymath}
Use{ }\begin{math}\mathnormal{v}(\mathnormal{x}) = \varphi(\mathnormal{x})\Theta_{\Psi,\mathnormal{P}}(\mathnormal{x},(\mathnormal{z}\oplus1)\iota \mathnormal{h})\end{math}.
It{ }is{ }rapid{ }by{ }the{ }carrier{ }estimate{ }and{ }polynomial{ }theta{ }growth.
The{ }finite{ }datum{ }has{ }level{ }\begin{math}\mathfrak{M}^{2}\end{math}{ }and{ }the{ }inverse
source{ }character{ }is{ }trivial{ }there.{ }In{ }the{ }right{ }integral{ }the
product{ }of{ }kernels{ }is{ }the{ }orthogonal-sum{ }kernel{ }by{ }factorization
of{ }the{ }lattice{ }sum{ }and{ }of{ }the{ }two{ }determinant{ }multipliers.
Expand{ }the{ }finite{ }function{ }\begin{math}\Psi(\mathnormal{X}_{1})\delta_{\mathnormal{e}}(\mathnormal{X}_{2})\end{math}{ }in{ }the
additive{ }characters{ }of{ }the{ }combined{ }matrix{ }box.{ }The{ }trace{ }pairing
is{ }perfect{ }modulo{ }\begin{math}\mathfrak{M}^{2}\end{math}{ }since{ }each{ }matrix{ }entry{ }can
be{ }tested{ }independently.{ }These{ }are{ }precisely{ }the{ }allowed
three-\begin{math}\mathnormal{m}\end{math}-row{ }indices{ }\begin{math}\mathnormal{T}\end{math}{ }of{ }the{ }comparison{ }list.{ }If{ }\begin{math}\mathnormal{b}_{\mathnormal{T}}\end{math}
are{ }the{ }Fourier{ }coefficients,{ }this{ }gives
\begin{displaymath}
   \mathnormal{K}_{\mathnormal{z}}(\mathnormal{h}) = \sum_{\mathnormal{p},\mathnormal{R},\mathnormal{T}}\mathnormal{a}_{\mathnormal{p},\mathnormal{R}} \mathnormal{b}_{\mathnormal{T}}
                   \mathnormal{F}_{(\mathnormal{T},\mathnormal{p},\mathnormal{R})}^{\natural}(\mathnormal{z}(\mathnormal{h},1)).
\end{displaymath}
Only{ }the{ }\begin{math}\mathnormal{b}_{\mathnormal{T}}\end{math}{ }depend{ }on{ }the{ }chosen{ }peak{ }on{ }\begin{math}\mathnormal{W}_{\mathnormal{j}}\end{math}.
In{ }particular{ }the{ }coefficients{ }are{ }independent{ }of{ }\begin{math}\mathnormal{h}\end{math},{ }as
required{ }for{ }the{ }holomorphic{ }assertion{ }about{ }\begin{math}\mathnormal{K}_{\mathnormal{z}}\end{math}.

\paragraph{Second reproduction and detection.}
Apply{ }the{ }zero-lift{ }consequence{ }on{ }\begin{math}\mathnormal{W}_{\mathnormal{j}}\end{math}{ }with{ }target{ }of{ }rank
\begin{math}\mathnormal{s}^{\circ}\end{math},{ }the{ }specified{ }inclusion{ }test{ }and{ }the{ }negative-letter
highest{ }vector{ }of{ }weight{ }\begin{math}\mathnormal{w}\end{math}.{ }At{ }each{ }class{ }its{ }real{ }translates
are{ }combinations{ }of{ }the{ }negative{ }Weyl{ }coordinates,{ }by{ }compact
substitution.{ }The{ }conjugate{ }of{ }each{ }coordinate{ }as{ }a{ }table{ }entry
supported{ }at{ }that{ }class{ }realizes{ }its{ }individual{ }functional,{ }with
a{ }nonzero{ }class-mass{ }factor.{ }Hence{ }vanishing{ }of{ }all{ }table{ }periods
applies{ }to{ }\begin{math}\mathnormal{v} = \mathnormal{F} \mathnormal{F}_{\mathnormal{i}}^{\natural}\end{math}{ }for{ }every{ }\begin{math}\mathnormal{i}\end{math},{ }and{ }so{ }to{ }their
linear{ }combinations.{ }The{ }forms{ }\begin{math}\mathnormal{v}\end{math}{ }are{ }rapid{ }at{ }the{ }required
level{ }by{ }cuspidal{ }decay{ }of{ }\begin{math}\mathnormal{F}\end{math}{ }and{ }moderate{ }growth{ }of{ }the
finite{ }class{ }expressions.{ }This{ }proves
\begin{displaymath}
 \int \mathnormal{F}(\mathnormal{z}(\mathnormal{h},1)) \mathnormal{K}_{\mathnormal{z}}(\mathnormal{h})\mathnormal{m}_{\mathnormal{w}}(\mathnormal{h})\,dh = 0.
\end{displaymath}
For{ }\begin{math}\mathnormal{U} = \bar{\mathnormal{F}}\neq0\end{math}{ }choose{ }a{ }half-supremum{ }point{ }\begin{math}\mathnormal{g}\end{math}.{ }The{ }circle
\begin{math}\mathnormal{c}_{\zeta}\end{math}{ }preserves{ }its{ }lattice{ }norm.{ }Use{ }the{ }last{ }identity{ }at
\begin{math}gc_{\zeta}\end{math}{ }and{ }replace{ }\begin{math}\mathnormal{K}_{gc_{\zeta}}\end{math}{ }by{ }\begin{math}\mathnormal{K}_{\mathnormal{g}}\end{math}.{ }The{ }cost{ }is{ }at
most{ }\begin{math}4|\mathnormal{U}(\mathnormal{g})|\epsilon_{0} \mathnormal{H} \mathnormal{I}_{\mathnormal{k}}\end{math}.{ }Average{ }the{ }resulting{ }integral
with{ }multiplier{ }\begin{math}\chi_{\mathnormal{k}}(\mathnormal{c}_{\zeta})\end{math}.{ }Since{ }the{ }fixed{ }\begin{math}\mathnormal{K}_{\mathnormal{g}}\end{math}{ }is
bounded{ }by{ }a{ }constant{ }times{ }\begin{math}1+\|\mathnormal{h}\|^{6\nu}\end{math},{ }(D.47){ }permits
Fubini.{ }The{ }conjugate{ }of{ }the{ }circle-mean{ }minor{ }identity{ }and{ }the{ }reproducing{ }kernel{ }identity{ }on{ }the
holomorphic{ }function{ }\begin{math}\mathnormal{K}_{\mathnormal{g}}\mathnormal{m}_{\mathnormal{w}}\end{math}{ }give{ }exactly
\begin{math}\overline{\mathnormal{U}(\mathnormal{g})}\mathnormal{K}_{\mathnormal{g}}(1)\mathnormal{I}_{\mathnormal{k}}\end{math}.{ }Hence
\begin{displaymath}
  1 \leq (4\mathnormal{H}+1)\epsilon_{0}/|\mathnormal{K}_{0}(1)|
      \leq10(5^{14}/\mathnormal{b}^{6})^{\nu} < 1
\end{displaymath}
at{ }sufficiently{ }large{ }scales.{ }This{ }closes{ }the{ }separation{ }argument
through{ }the{ }second{ }reproduction,{ }with{ }no{ }nonvanishing{ }assumption{ }on{ }the{ }third
matching{ }scalar.
\arithmeticsubsection{The integral frame and the twelve coefficient factors}

Keep{ }the{ }sharp{ }pair{ }\begin{math}\mathfrak{p}\end{math},{ }the{ }degrees{ }\begin{math}\mathnormal{n}_{\sigma}\end{math}{ }and{ }the
packing{ }for{ }the{ }small-prime{ }factorial{ }divisibility{ }and{ }large-inert{ }linear-term{ }unit{ }bounds{ }of{ }Calculation~D.10.6.{ }Use{ }\begin{math}\mathnormal{a}:\mathbf{C} \to \mathbf{C}_{\ell}\end{math}{ }for{ }one
coefficient{ }reading.{ }In{ }the{ }marked{ }coordinates{ }the{ }linear{ }coefficient
associated{ }with{ }\begin{math}\mathnormal{w}_{\mathnormal{i}} \in \mathfrak{a}_{0}\end{math}{ }is
\begin{math}\mathnormal{u}_{\mathnormal{i}\sigma} = \Phi_{\sigma}(\bar{\mathnormal{w}}_{\mathnormal{i}})\end{math},{ }so{ }the{ }Hermitian{ }frame{ }relation
is{ }\begin{math}\sum_{\mathnormal{i}} \mathnormal{c}_{\mathnormal{i}} \mathnormal{u}_{\mathnormal{i}\sigma}\overline{\mathnormal{u}_{\mathnormal{i}\tau}} = \mathnormal{g}\delta_{\sigma\tau}\end{math}.
The{ }bar{ }here{ }is{ }taken{ }before{ }the{ }coefficient{ }reading.{ }We{ }need{ }arbitrarily
large{ }multiplicity{ }in{ }each{ }direction,{ }one{ }simultaneous{ }unit{ }direction
at{ }each{ }reading,{ }and{ }the{ }prescribed{ }value{ }\begin{math}\mathnormal{g}\end{math}{ }of{ }the{ }frame{ }constant.

\paragraph{The frame.}
Write{ }\begin{math}\nu = \mathnormal{N}_{1}\end{math},{ }\begin{math}\mathnormal{A}_{0} = (\mathnormal{d}+1)/4\end{math},{ }\begin{math}\omega+\bar{\omega} = 1\end{math},
\begin{math}\omega\bar{\omega} = \mathnormal{A}_{0}\end{math}.{ }The{ }list{ }of{ }all{ }\begin{math}\nu\end{math}{ }powers{ }of{ }\begin{math}\zeta\end{math}
has{ }constant{ }\begin{math}\nu\end{math}{ }by{ }the{ }geometric{ }sum.{ }For{ }each{ }prime{ }\begin{math}\mathnormal{q} \mid \nu\end{math}
write{ }\begin{math}\nu' = \nu/\mathnormal{q}^{\mathnormal{v}_{\mathnormal{q}}(\nu)}\end{math}{ }and{ }\begin{math}\zeta_{\mathnormal{q}} = \zeta^{\nu/\mathnormal{q}}\end{math}.
Since{ }all{ }primes{ }of{ }\begin{math}\nu\end{math}{ }divide{ }\begin{math}\mathnormal{A}_{0}\end{math},{ }the{ }difference{ }of
\begin{math}\mathnormal{A}_{0}\mathnormal{x}^{2}+\mathnormal{x}\end{math}{ }at{ }two{ }arguments{ }is{ }their{ }difference{ }times{ }a{ }unit
modulo{ }\begin{math}\nu\end{math}.{ }Thus{ }one{ }may{ }take{ }\begin{math}0 \leq \mathnormal{z}_{0} < \nu\end{math}{ }with
\begin{math}\mathnormal{A}_{0} \mathnormal{z}_{0}^{2}+\mathnormal{z}_{0}+1\equiv0 \bmod \nu\end{math}.{ }Put
\begin{math}\mathnormal{t}_{1} = \bar{\omega}+\mathnormal{A}_{0}\mathnormal{z}_{0}\end{math},{ }\begin{math}\mathnormal{c} = \mathnormal{t}_{1}\nu'/\nu\end{math}.{ }Then
\begin{math}\mathnormal{t}_{1}\bar{\mathnormal{t}}_{1} = \mathnormal{A}_{0}\nu \mathnormal{e}_{0}\end{math},{ }where{ }\begin{math}\mathnormal{e}_{0} = (\mathnormal{A}_{0}\mathnormal{z}_{0}^{2}+\mathnormal{z}_{0}+1)/\nu\end{math}.
Take{ }the{ }vectors
\begin{displaymath}
 \mathnormal{w}_{jkh} = \zeta^{\mathnormal{j}}\big(\mathbf1_{\mathnormal{k} = 0}\zeta_{\mathnormal{q}}^{\mathnormal{h}}+
 \mathnormal{c}(\zeta_{\mathnormal{q}}^{\mathnormal{h}}-\zeta_{\mathnormal{q}}^{\mathnormal{k}})\big),\qquad
 0 \leq \mathnormal{j} < \nu/\mathnormal{q},\quad 0 \leq \mathnormal{k},\mathnormal{h} < \mathnormal{q} .
\end{displaymath}
At{ }the{ }side{ }of{ }\begin{math}\mathnormal{q}\end{math}{ }where{ }\begin{math}\mathnormal{t}_{1}\end{math}{ }is{ }a{ }unit{ }the{ }possible{ }negative
valuation{ }is{ }at{ }worst{ }\begin{math}1/(\mathnormal{q}-1)-\mathnormal{v}_{\mathnormal{q}}(\nu)\end{math}.{ }This{ }is{ }the{ }valuation{ }of
the{ }allowed{ }inverse{ }different,{ }by{ }differentiating{ }the{ }prime-power
cyclotomic{ }polynomial{ }at{ }a{ }primitive{ }root.{ }At{ }the{ }opposite{ }side
\begin{math}\bar{\mathnormal{t}}_{1}\end{math}{ }is{ }a{ }unit{ }and{ }\begin{math}\mathnormal{t}_{1}\end{math}{ }is{ }divisible{ }by{ }\begin{math}\mathnormal{q}^{\mathnormal{v}_{\mathnormal{q}}(\nu)}\end{math}.
Thus{ }the{ }vectors{ }lie{ }in{ }\begin{math}\mathfrak{a}_{0}\end{math}.

For{ }two{ }readings{ }of{ }\begin{math}\zeta_{\mathnormal{q}}\end{math}{ }put{ }\begin{math}\mathnormal{x},\mathnormal{y}\end{math}{ }for{ }their{ }values.{ }In{ }the
\begin{math}\mathnormal{h},\mathnormal{k}\end{math}{ }sum{ }the{ }mixed{ }terms{ }with{ }just{ }one{ }\begin{math}\mathnormal{h}\end{math}-power{ }vanish.{ }The
remaining{ }terms{ }are{ }multiples{ }of{ }\begin{math}\sum_{\mathnormal{h}}(\mathnormal{x}/\mathnormal{y})^{\mathnormal{h}}\end{math}{ }or
\begin{math}\sum_{\mathnormal{k}}(\mathnormal{x}/\mathnormal{y})^{\mathnormal{k}}\end{math}.{ }If{ }\begin{math}\mathnormal{x} = \mathnormal{y}\end{math}{ }their{ }sum{ }is
\begin{math}\mathnormal{q}(1+\mathnormal{c}+\bar{\mathnormal{c}}+2\mathnormal{q} \mathnormal{c}\bar{\mathnormal{c}})\end{math}.{ }The{ }\begin{math}\mathnormal{j}\end{math}{ }sum{ }cancels{ }all{ }distinct
readings{ }of{ }\begin{math}\zeta\end{math}{ }with{ }the{ }same{ }\begin{math}\mathnormal{q}\end{math}-component.{ }The{ }diagonal{ }is
therefore
\begin{displaymath}
 \mathnormal{C}_{\mathnormal{q}} = \nu+\nu'(1+2\mathnormal{A}_{0}\mathnormal{z}_{0})+2\mathnormal{q}(\nu')^{2}\mathnormal{A}_{0}\mathnormal{e}_{0} .
\end{displaymath}
It{ }is{ }positive,{ }a{ }unit{ }modulo{ }\begin{math}\mathnormal{q}\end{math},{ }and{ }zero{ }modulo{ }every{ }other
prime{ }of{ }\begin{math}\nu\end{math}.{ }Thus{ }\begin{math}\mathnormal{C} = \sum_{\mathnormal{q} \mid \nu}\mathnormal{C}_{\mathnormal{q}}\end{math}{ }is{ }coprime{ }to{ }\begin{math}\nu\end{math}.
Let{ }\begin{math}\mathnormal{R}_{0} = 3|\mathnormal{n}|\end{math}.{ }Since{ }\begin{math}\mathnormal{C},\nu,\mathnormal{f}\end{math}{ }have{ }polynomial{ }size,
\begin{math}|\mathnormal{n}|\leq2fb\end{math}{ }and{ }\begin{math}\mathnormal{g} \geq \mathnormal{b}^{20}\end{math},{ }we{ }have
\begin{math}\mathnormal{g}-\mathnormal{R}_{0}(\mathnormal{C}+\nu) \geq (\nu-1)\mathnormal{C}\end{math}{ }for{ }large{ }squares.{ }Subtract{ }the{ }unique
multiple{ }\begin{math}\mathnormal{b}'\mathnormal{C}\end{math},{ }\begin{math}0 \leq \mathnormal{b}' < \nu\end{math},{ }producing{ }a{ }multiple{ }\begin{math}\mathnormal{a}'\nu\end{math}
of{ }\begin{math}\nu\end{math}.{ }Both{ }coefficients{ }are{ }nonnegative.{ }Repeat{ }the{ }power{ }list
\begin{math}\mathnormal{R}_{0}+\mathnormal{a}'\end{math}{ }times{ }and{ }each{ }of{ }the{ }other{ }lists{ }\begin{math}\mathnormal{R}_{0}+\mathnormal{b}'\end{math}{ }times.{ }This{ }proves
the{ }frame{ }identity{ }with{ }\begin{math}\mathnormal{c}_{\mathnormal{i}}\geq3|\mathnormal{n}|\end{math}.

Set{ }\begin{math}\mu_{\mathnormal{i}\sigma} = \mathnormal{a}(\mathnormal{s}_{1} \mathnormal{u}_{\mathnormal{i}\sigma})\end{math}{ }and
\begin{math}\mu_{\mathnormal{i}}(\mathnormal{Z}) = \sum_{\sigma}\mu_{\mathnormal{i}\sigma}\mathnormal{Z}_{\sigma}\end{math}.
The{ }source{ }valuation{ }formula{ }of{ }(D.12){ }cancels{ }the{ }possible
inverse-different{ }denominator{ }because{ }the{ }absolute{ }value{ }of{ }\begin{math}\mathnormal{s}_{1}\end{math}{ }is
the{ }reciprocal{ }of{ }the{ }common{ }absolute{ }value{ }of{ }the{ }local{ }lattice
generator{ }on{ }these{ }readings.{ }Hence{ }all{ }coefficients{ }are{ }integral.
If{ }\begin{math}\mathnormal{s}_{1}\end{math}{ }is{ }a{ }unit{ }take{ }the{ }vector{ }\begin{math}1\end{math}.{ }Otherwise{ }\begin{math}\ell \mid \nu\end{math},
and{ }\begin{math}\mathnormal{w}_{010} = \mathnormal{t}_{1}\nu'(1-\zeta_{\ell})/\nu\end{math}{ }in{ }the{ }\begin{math}\ell\end{math}{ }list
attains{ }the{ }allowed{ }valuation{ }in{ }every{ }direction{ }on{ }the{ }denominator
side.{ }In{ }both{ }cases{ }one{ }\begin{math}\mu_{\mathnormal{i}}\end{math}{ }has{ }all{ }coefficients{ }units.{ }At{ }every
nonsplit{ }\begin{math}\ell\end{math}{ }the{ }two{ }readings{ }of{ }\begin{math}\mathnormal{s}_{1}\end{math}{ }and{ }the{ }scalar{ }\begin{math}\mathnormal{g}\end{math}{ }are{ }units.

\paragraph{The invariant derivative.}
Use{ }the{ }good{ }marked{ }model{ }with{ }\begin{math}\mathnormal{Y}_{0}(\mathnormal{z}) = \mathnormal{z}+\mathnormal{O}(\mathnormal{z}^{2})\end{math}{ }and{ }the{ }local
multiplication{ }law{ }used{ }for{ }(D.11).{ }Write{ }\begin{math}\mathnormal{L} = \mathnormal{K}_{\lambda}\end{math}{ }at{ }\begin{math}\ell\end{math},
with{ }absolute{ }ramification{ }index{ }\begin{math}\mathnormal{e}_{\lambda}\end{math}{ }and{ }residue{ }size
\begin{math}\mathnormal{q}_{\lambda}\end{math}.{ }The{ }formal{ }\begin{math}\mathcal{O}_{\mathnormal{L}}\end{math}-module{ }has{ }relative{ }height
one.{ }For{ }inert{ }and{ }ramified{ }places{ }the{ }initial{ }degrees{ }of{ }the
uniformizer{ }endomorphism{ }are{ }respectively{ }\begin{math}\ell^{2}\end{math}{ }and{ }\begin{math}\ell\end{math},
as{ }proved{ }in{ }the{ }marked{ }germ{ }calculation.{ }At{ }a{ }split{ }place{ }use{ }the
two{ }idempotents{ }of{ }\begin{math}\mathcal{O}_{\mathnormal{K}} \otimes \mathbf{Z}_{\ell}\end{math}{ }on{ }the
\begin{math}\ell\end{math}-divisible{ }group.{ }Each{ }part{ }has{ }height{ }one{ }by{ }the{ }complex
CM{ }lattice{ }on{ }the{ }generic{ }fiber,{ }with{ }ranks{ }preserved{ }by{ }the
finite{ }flat{ }decomposition{ }at{ }every{ }level.{ }The{ }idempotent{ }acting{ }by
one{ }on{ }the{ }tangent{ }line{ }gives{ }the{ }connected{ }formal{ }part{ }since{ }the
other{ }has{ }zero{ }tangent{ }space{ }and{ }is{ }\'etale.{ }This{ }also{ }treats{ }\begin{math}\ell = 2\end{math}.

After{ }completing{ }the{ }maximal{ }unramified{ }extension{ }of{ }a{ }good-model
field,{ }the{ }residue{ }field{ }is{ }algebraically{ }closed.{ }Drinfeld [\bref{31}, Propositions{ }1.7, { }4.1{ }and{ }4.2] identifies{ }the{ }reduced{ }formal{ }module
with{ }the{ }reduction{ }of{ }a{ }Lubin-Tate{ }group{ }\begin{math}\mathcal{G}\end{math}.{ }Its{ }height-one
deformation{ }ring{ }has{ }no{ }power{ }series{ }variables.{ }The{ }two{ }deformations
are{ }consequently{ }isomorphic{ }by{ }an{ }integral{ }coordinate
\begin{math}\mathnormal{T}(\mathnormal{Y}) = uY+\mathnormal{O}(\mathnormal{Y}^{2})\end{math},{ }\begin{math}\mathnormal{u}\end{math}{ }a{ }unit.{ }The{ }equality
\begin{math}\log_{\mathcal{G}}(\mathnormal{T}(\mathnormal{Y}_{0}(\mathnormal{z}))) = uz\end{math}{ }follows{ }from{ }additivity{ }and{ }the
linear{ }term{ }in{ }characteristic{ }zero.{ }For{ }a{ }generator{ }of{ }the{ }dual{ }Tate
module, [\bref{84}, { }Lemma{ }3.4(b), { }Definition{ }4.1{ }and{ }Lemma{ }4.2(5)] give
\begin{displaymath}
 \exp(\Omega_{\mathrm{LT}}\log_{\mathcal{G}}(\mathnormal{T})) \in
 \mathcal{O}_{\mathbf{C}_{\ell}}[[\mathnormal{T}]],\qquad
 \mathnormal{v}_{\ell}(\Omega_{\mathrm{LT}}) = \frac{1}{\ell-1}-\rho_{\ell},\quad
 \rho_{\ell} = \frac{1}{\mathnormal{e}_{\lambda}(\mathnormal{q}_{\lambda}-1)}.
\end{displaymath}
Write{ }the{ }pullback{ }as{ }\begin{math}\sum_{\mathnormal{h}} \mathnormal{d}_{\mathnormal{h}}\mathnormal{Y}_{0}(\mathnormal{z})^{\mathnormal{h}}\end{math}{ }with{ }\begin{math}|\mathnormal{d}_{\mathnormal{h}}|_{\ell}\leq1\end{math}.
Then
\begin{math}(\mathnormal{u}\Omega_{\mathrm{LT}})^{\mathnormal{k}} = \sum_{\mathnormal{h} = 0}^{\mathnormal{k}} \mathnormal{d}_{\mathnormal{h}} \mathnormal{k}![\mathnormal{z}^{\mathnormal{k}}]\mathnormal{Y}_{0}(\mathnormal{z})^{\mathnormal{h}}\end{math}.
For{ }some{ }\begin{math}\mathnormal{h} \leq \mathnormal{k}\end{math}{ }the{ }absolute{ }value{ }of{ }the{ }derivative{ }term{ }is{ }at
least{ }\begin{math}\ell^{(\rho_{\ell}-1/(\ell-1))\mathnormal{k}}\end{math}.{ }Substituting{ }the{ }all-unit
linear{ }form{ }and{ }using{ }the{ }multinomial{ }coefficient,{ }for{ }every{ }array
\begin{math}\mathnormal{r}\end{math}{ }of{ }total{ }degree{ }\begin{math}\mathnormal{k}\end{math}{ }this{ }proves
\[
 \NumberedFormula{|[\mathnormal{Z}^{\mathnormal{r}}]\mathnormal{Y}_{0}(\mu_{\mathnormal{i}}(\mathnormal{Z}))^{\mathnormal{h}}|_{\ell}
 \geq \ell^{(\rho_{\ell}-1/(\ell-1))|\mathnormal{r}|+\mathnormal{v}_{\ell}(\mathnormal{r}!)} ,
 \qquad \mathnormal{r}! = \prod_{\sigma} \mathnormal{r}_{\sigma}!.}
 \tag{D.48}
\]

\paragraph{Factoring the coefficient bound.}
Let{ }\begin{math}\mathcal{R}\end{math}{ }be{ }the{ }image{ }of{ }the{ }integral{ }formal{ }series{ }algebra
in{ }the{ }\begin{math}\mathnormal{Y}_{0}(\mu_{\mathnormal{i}}(\mathnormal{Z}))\end{math},{ }and{ }put
\begin{math}\Theta = \prod_{\mathnormal{i}}\theta(\mu_{\mathnormal{i}}(\mathnormal{Z}))^{\mathnormal{c}_{\mathnormal{i}}}\end{math}.{ }Let{ }\begin{math}\mathnormal{N}(\mathnormal{a}')\end{math}{ }be{ }the{ }maximum
norm{ }of{ }\begin{math}[\mathnormal{Z}^{\mathnormal{a}'}]\mathnormal{H}\Theta\end{math}{ }over{ }monomials{ }\begin{math}\mathnormal{H}\end{math}{ }in{ }these{ }generators{ }of
degree{ }at{ }most{ }\begin{math}|\mathnormal{a}'|\end{math}.{ }All{ }higher{ }monomials{ }have{ }zero{ }contribution,
so{ }this{ }bounds{ }the{ }same{ }coefficient{ }for{ }all{ }\begin{math}\mathnormal{H} \in \mathcal{R}\end{math}.
The{ }constant{ }maximum{ }is{ }one.{ }A{ }product{ }of{ }\begin{math}\mathnormal{j}\end{math}{ }such{ }factors{ }has
coefficient{ }norm{ }bounded{ }by{ }the{ }maximum{ }over{ }all{ }splittings
\begin{math}\mathnormal{a}' = \sum \mathnormal{a}_{\mathnormal{h}}\end{math}{ }of{ }\begin{math}\prod \mathnormal{N}(\mathnormal{a}_{\mathnormal{h}})\end{math}{ }by{ }convolution.{ }Substituting
\begin{math}\mathnormal{Z} \mapsto tZ\end{math}{ }with{ }\begin{math}\mathnormal{t} \in \mathbf{Z}_{\ell}\end{math}{ }preserves{ }the{ }bound.

By{ }(D.10),{ }\begin{math}\theta(tz)/\theta(\mathnormal{z})^{\mathnormal{t}^{2}}\end{math}{ }is{ }an{ }integral{ }unit{ }in{ }the
marked{ }parameter{ }for{ }integers{ }\begin{math}\mathnormal{t}\end{math}.{ }This{ }continues{ }coefficientwise
to{ }\begin{math}\mathbf{Z}_{\ell}\end{math}{ }by{ }taking{ }powers{ }through{ }the{ }logarithm{ }at
constant{ }term{ }one.{ }Choose{ }\begin{math}\mathnormal{t}_{1},\ldots,\mathnormal{t}_{4} \in \mathbf{Z}_{\ell}\end{math}{ }with
\begin{math}\sum \mathnormal{t}_{\mathnormal{j}}^{2} = -2\end{math}{ }by{ }Lagrange's{ }four-squares{ }theorem{ }applied{ }modulo
each{ }\begin{math}\ell^{\mathnormal{a}}\end{math}{ }and{ }compactness.{ }Multiplication{ }of{ }the{ }four{ }quotients
gives{ }\begin{math}\mathnormal{U} = \Theta^{2}\prod_{\mathnormal{j}}\Theta(\mathnormal{t}_{\mathnormal{j}} \mathnormal{Z}) \in \mathcal{R}^{\times}\end{math}.{ }Thus
\begin{displaymath}
 \Theta^{-1} = (\mathnormal{U}^{-1}\Theta)\prod_{\mathnormal{j} = 1}^{4}\Theta(\mathnormal{t}_{\mathnormal{j}} \mathnormal{Z}).
\end{displaymath}
Inserting{ }\begin{math}\Theta\Theta^{-1}\end{math}{ }in{ }(D.48){ }bounds{ }that{ }coefficient{ }from
above{ }by{ }six{ }maxima{ }with{ }sum{ }of{ }indices{ }\begin{math}\mathnormal{r}\end{math}.{ }In{ }particular{ }their
product{ }attains{ }at{ }least{ }the{ }right{ }side{ }of{ }(D.48).

\paragraph{The six additional factors at an inert place.}
Use{ }the{ }germ{ }already{ }derived{ }from{ }the{ }marked{ }cubic{ }in{ }(D.11){ }with
no{ }torsion{ }translation.{ }Write{ }\begin{math}\pi_{*}\end{math}{ }for{ }its{ }scale{ }and
\begin{math}\lambda_{*} = \pi_{*}^{\ell+1}/\ell\end{math}.{ }Then
\begin{displaymath}
 \mathnormal{v}_{\ell}(\pi_{*}) = \rho_{\ell},\qquad
 \mathnormal{v}_{\ell}(\lambda_{*}) = \frac{1}{\ell-1}-1,
\end{displaymath}
\begin{displaymath}
 \mathnormal{F}(\mathnormal{Z}) = \Theta(\pi_{*} \mathnormal{Z}) = \exp(\lambda_{*}\Psi(\mathnormal{Z}))\mathnormal{V}(\mathnormal{Z}),
 \quad \Psi = \sum_{\mathnormal{i}} \mathnormal{c}_{\mathnormal{i}}\Xi(\mu_{\mathnormal{i}}(\mathnormal{Z})).
\end{displaymath}
Here{ }\begin{math}\mathnormal{V}\end{math}{ }is{ }integral{ }with{ }constant{ }term{ }one{ }and{ }\begin{math}\Psi\end{math}{ }integral.
Write{ }a{ }tilde{ }for{ }reduction{ }in{ }the{ }residue{ }field.
We{ }have{ }\begin{math}\widetilde\Xi = \lambda_{0} \mathnormal{S}^{\ell+1}\end{math}{ }with
\begin{math}\lambda_{0}\neq0\end{math}{ }and{ }\begin{math}\mathnormal{S}-\mathnormal{S}^{\ell^{2}} = \mathnormal{X}\end{math},{ }hence
\begin{math}\mathnormal{S} = \sum_{\mathnormal{j}\geq0}\mathnormal{X}^{\ell^{2\mathnormal{j}}}\end{math}{ }and{ }\begin{math}\mathnormal{S}' = 1\end{math}.{ }Consequently
\begin{displaymath}
 \partial_{\sigma}\widetilde{\Psi}
 = \lambda_{0}\sum_{\tau}\sum_{\substack{\mathnormal{e}\geq1\\ \mathnormal{e}\ {\mathrm{odd}}}}
 \mathnormal{Z}_{\tau}^{\ell^{\mathnormal{e}}}\sum_{\mathnormal{i}} \mathnormal{c}_{\mathnormal{i}}
       \widetilde\mu_{\mathnormal{i}\tau}^{\,\ell^{\mathnormal{e}}}\widetilde\mu_{\mathnormal{i}\sigma}.
\end{displaymath}
For{ }odd{ }\begin{math}\mathnormal{e}\end{math},{ }Frobenius{ }cancels{ }conjugation{ }on{ }the{ }quadratic{ }field
and{ }raises{ }the{ }cyclotomic{ }coordinate{ }to{ }its{ }\begin{math}\ell^{\mathnormal{e}}\end{math}{ }power.
Thus{ }the{ }reduction{ }of{ }\begin{math}\mathnormal{u}_{\mathnormal{i}\tau}^{\ell^{\mathnormal{e}}}\end{math}{ }is{ }that{ }of
\begin{math}\overline{\mathnormal{u}_{\mathnormal{i},[-\ell^{\mathnormal{e}}]\tau}}\end{math}.{ }The{ }two{ }fields{ }generate{ }the
local{ }integral{ }ring{ }here{ }since{ }\begin{math}\ell \nmid \nu \mathnormal{d}\end{math}.{ }The{ }frame{ }gives
the{ }inner{ }sum{ }exactly{ }as
\begin{math}\widetilde{\mathnormal{a}(\mathnormal{s}_{1})}^{\,\ell^{\mathnormal{e}}+1}\widetilde{\mathnormal{g}}\,
\mathbf1_{[-\ell^{\mathnormal{e}}]\tau = \sigma}\end{math},{ }the{ }reduction{ }of{ }the{ }trace-frame{ }Frobenius{ }congruence{ }of{ }Calculation~D.6.7.
Every{ }indicated{ }coefficient{ }is{ }a{ }unit,{ }regardless{ }of{ }divisibility
of{ }individual{ }\begin{math}\mathnormal{c}_{\mathnormal{i}}\end{math}.

Set{ }\begin{math}\sigma^{*} = [-\ell^{\mathnormal{i}_{\sigma}}]\sigma\end{math}{ }on{ }active{ }rows,
\begin{math}\mathnormal{A} = \sum_{\sigma}\ell^{\mathnormal{i}_{\sigma}}\mathnormal{y}_{\sigma} \mathnormal{e}_{\sigma}\end{math},
\begin{math}\mathnormal{B} = \sum_{\sigma} \mathnormal{y}_{\sigma} \mathnormal{e}_{\sigma^{*}}\end{math},{ }\begin{math}\mathnormal{b}' = \mathnormal{A}+\mathnormal{B} \leq \mathnormal{n}\end{math}.
For{ }a{ }multi-index{ }\begin{math}\mathnormal{b}''\end{math}{ }put
\begin{math}\mathnormal{D}_{\mathnormal{b}''} = \lambda_{*}^{-|\mathnormal{b}''|}\mathnormal{F}^{-1}\partial^{\mathnormal{b}''}\mathnormal{F}\end{math}.
Differentiation{ }gives
\begin{displaymath}
 \mathnormal{D}_{\mathnormal{b}''+\mathnormal{e}_{\sigma}} = (\partial_{\sigma}\Psi)\mathnormal{D}_{\mathnormal{b}''}
 +\lambda_{*}^{-1}\big(\partial_{\sigma} \mathnormal{D}_{\mathnormal{b}''}
                    +\mathnormal{V}^{-1}(\partial_{\sigma} \mathnormal{V})\mathnormal{D}_{\mathnormal{b}''}\big).
\end{displaymath}
As{ }\begin{math}\mathnormal{v}_{\ell}(\lambda_{*}^{-1}) > 0\end{math},{ }induction{ }from{ }\begin{math}\mathnormal{D}_{0} = 1\end{math}{ }proves
integrality{ }and
\begin{math}\widetilde{\mathnormal{D}}_{\mathnormal{B}} = \prod_{\sigma}(\partial_{\sigma^{*}}\widetilde{\Psi})^{\mathnormal{y}_{\sigma}}\end{math}.
Give{ }active{ }variables{ }weight{ }one{ }and{ }the{ }rest{ }weight
\begin{math}\ell^{\max \mathnormal{i}_{\sigma}}\end{math}.{ }In{ }the{ }\begin{math}\sigma^{*}\end{math}{ }partial{ }an{ }active{ }variable
\begin{math}\tau\end{math}{ }with{ }a{ }smaller{ }odd{ }exponent{ }\begin{math}\mathnormal{e} < \mathnormal{i}_{\sigma}\end{math}{ }would{ }give
\begin{math}[-\ell^{\mathnormal{e}}]\tau = [-\ell^{\mathnormal{i}_{\sigma}}]\sigma\end{math},{ }excluded{ }by{ }the{ }packing.
At{ }equal{ }exponent{ }bijectivity{ }gives{ }\begin{math}\tau = \sigma\end{math}.{ }Inactive{ }monomials
have{ }weight{ }at{ }least{ }\begin{math}\ell^{1+\max \mathnormal{i}_{\sigma}}\end{math}.{ }The{ }product{ }therefore
has{ }a{ }unique{ }lowest{ }monomial{ }\begin{math}\mathnormal{Z}^{\mathnormal{A}}\end{math}{ }with{ }unit{ }coefficient,{ }including
when{ }\begin{math}\ell\end{math}{ }divides{ }a{ }multiplicity.{ }If{ }there{ }are{ }no{ }active{ }rows
use{ }\begin{math}\mathnormal{D}_{0}\end{math}{ }directly.

In{ }the{ }convolution{ }\begin{math}[\mathnormal{Z}^{\mathnormal{A}}]\mathnormal{F}^{-1}\partial^{\mathnormal{B}} \mathnormal{F}\end{math}{ }choose{ }a{ }largest{ }term
at{ }\begin{math}\gamma+\beta = \mathnormal{A}\end{math}.{ }Since
\begin{math}[\mathnormal{Z}^{\beta}]\partial^{\mathnormal{B}} \mathnormal{F} = \mathnormal{B}!\binom{\beta+\mathnormal{B}}{\mathnormal{B}}[\mathnormal{Z}^{\beta+\mathnormal{B}}]\mathnormal{F}\end{math},
the{ }integral{ }binomial{ }and{ }the{ }known{ }unit{ }give
\[
 \NumberedFormula{|[\mathnormal{Z}^{\gamma}]\Theta^{-1}|_{\ell}\,|[\mathnormal{Z}^{\beta+\mathnormal{B}}]\Theta|_{\ell}
 \geq \ell^{(1-1/(\ell-1))|\mathnormal{B}|+\rho_{\ell}|\mathnormal{b}'|+\mathnormal{v}_{\ell}(\mathnormal{B}!)}.}       \tag{D.49}
\]
The{ }inverse{ }expansion{ }converts{ }this{ }into{ }six{ }maxima{ }summing{ }to{ }\begin{math}\mathnormal{b}'\end{math}.

For{ }small{ }inert{ }primes{ }combine{ }(D.49){ }with{ }(D.48){ }on{ }\begin{math}\mathnormal{r} = \mathnormal{n}-\mathnormal{b}'\end{math}.
For{ }\begin{math}\ell = \mathnormal{d}\end{math}{ }use{ }\begin{math}\mathnormal{b}' = 0\end{math}{ }and{ }six{ }constant{ }factors.{ }For{ }either{ }case,
each{ }component{ }of{ }\begin{math}\mathnormal{B},\mathnormal{r}\end{math}{ }is{ }at{ }most{ }\begin{math}2\mathnormal{b} < \ell^{2\mathnormal{b}_{2}}\end{math}.{ }The{ }digit-sum
formula{ }\begin{math}\mathnormal{v}_{\ell}(\mathnormal{j}!) = (\mathnormal{j}-\mathnormal{s}_{\ell}(\mathnormal{j}))/(\ell-1)\end{math}{ }loses{ }at{ }most{ }\begin{math}2\mathnormal{b}_{2}\end{math}
per{ }coordinate,{ }so{ }the{ }total{ }exponent{ }is{ }at{ }least
\begin{math}\rho_{\ell}|\mathnormal{n}|+\sum \mathnormal{y}_{\sigma}-4fb_{2}\end{math}.{ }By{ }the{ }small-prime{ }factorial{ }divisibility{ }of{ }Calculation~D.10.6{ }this{ }is{ }at{ }least
\begin{math}\mathnormal{v}_{\ell}(\mathnormal{n}!)-\mathnormal{P}_{\ell}-\sum \mathnormal{v}_{\ell}(\mathnormal{D}_{\sigma})\end{math}.
For{ }large{ }inert{ }primes{ }\begin{math}\rho_{\ell}|\mathnormal{b}'| = |\mathnormal{B}|/(\ell-1)\end{math},{ }so{ }(D.49)
gives{ }\begin{math}\sum \mathnormal{y}_{\sigma}\end{math}{ }already.{ }For{ }each{ }\begin{math}\tau\end{math}{ }the{ }element
\begin{math}\sum_{\mathnormal{i}} \mathnormal{c}_{\mathnormal{i}} \mathnormal{a}(\bar{\mathnormal{s}}_{1}\overline{\mathnormal{u}_{\mathnormal{i}\tau}})\mathnormal{Y}_{0}(\mu_{\mathnormal{i}}(\mathnormal{Z}))\end{math}
has{ }linear{ }part{ }\begin{math}\mathnormal{a}(\bar{\mathnormal{s}}_{1}\mathnormal{s}_{1} \mathnormal{g})\mathnormal{Z}_{\tau}\end{math},{ }a{ }unit{ }times{ }\begin{math}\mathnormal{Z}_{\tau}\end{math}.
The{ }product{ }of{ }the{ }powers{ }\begin{math}\mathnormal{r}_{\tau}\end{math}{ }times{ }\begin{math}\Theta\end{math}{ }therefore{ }has
unit{ }coefficient{ }at{ }\begin{math}\mathnormal{r}\end{math}.{ }Use{ }this{ }maximum{ }and{ }five{ }constant{ }ones,
then{ }apply{ }the{ }large-inert{ }linear-term{ }unit{ }bound.{ }For{ }split{ }\begin{math}\ell\end{math}{ }use{ }(D.48){ }on{ }\begin{math}\mathnormal{n}\end{math}{ }with
\begin{math}\rho_{\ell} = 1/(\ell-1)\end{math}{ }and{ }six{ }constant{ }factors.
In{ }all{ }cases{ }there{ }are{ }twelve{ }indices{ }with
\[
 \NumberedFormula{\sum_{\mathnormal{j} = 1}^{12}\mathnormal{a}_{\mathnormal{j}} = \mathnormal{n},\qquad
 \prod_{\mathnormal{j} = 1}^{12}\mathnormal{N}(\mathnormal{a}_{\mathnormal{j}}) \geq
 \ell^{\mathnormal{v}_{\ell}(\mathnormal{n}!)-\mathnormal{P}_{\ell}-\sum_{\sigma} \mathnormal{v}_{\ell}(\mathnormal{D}_{\sigma})} .}        \tag{D.50}
\]

\arithmeticsubsection{Extracting the residue indicator and the exact line test}

Write{ }\begin{math}\delta = \pi_{\mathnormal{G}}\end{math}{ }so{ }that{ }\begin{math}\delta\bar{\delta} = \mathnormal{g}\end{math},
\begin{math}\eta_{*} = (2\pi/\sqrt{\mathnormal{d}})^{1/2}\end{math}{ }and
\begin{math}\eta_{\mathrm{jet}} = \bar{\delta} \mathnormal{s}_{1}\eta_{*}/\Omega_{0}\end{math}.{ }In{ }each{ }of{ }the
twelve{ }independent{ }columns{ }\begin{math}\mathnormal{j}\end{math},{ }choose{ }the{ }maximizing{ }monomial
\begin{math}\prod_{\mathnormal{i}} \mathnormal{Y}_{0}^{\mathnormal{h}_{ij}}\end{math}{ }at{ }\begin{math}\mathnormal{a}_{\mathnormal{j}}\end{math}.{ }Since
\begin{math}3\mathnormal{h}_{ij}\leq3|\mathnormal{n}|\leq \mathnormal{c}_{\mathnormal{i}}\end{math},{ }each{ }factor
\begin{displaymath}
 \big[(\mathnormal{Y}_{0}\theta^{3})^{\mathnormal{h}_{ij}}\theta^{\mathnormal{c}_{\mathnormal{i}}-3\mathnormal{h}_{ij}}\big]
 \left(\frac{\Omega_{0}}{\bar{\delta}\eta_{*}}
              \sum_{\tau} \mathnormal{u}_{\mathnormal{i}\tau}\mathnormal{W}_{\tau \mathnormal{j}}\right)
\end{displaymath}
is{ }understood{ }as{ }the{ }degree-\begin{math}\mathnormal{c}_{\mathnormal{i}}\end{math}{ }section{ }evaluated{ }at{ }the{ }displayed
argument.{ }With{ }\begin{math}\mathnormal{L} = \mathnormal{r}_{\infty}(\mathfrak{a}_{0})\end{math}{ }and
\begin{math}\mathnormal{r}_{\infty}(\gamma)_{\tau} = \eta_{*}\Phi_{\tau}(\gamma)\end{math}{ }a{ }period{ }in
\begin{math}\bar{\delta} \mathnormal{L}\end{math}{ }maps{ }to{ }\begin{math}\Omega_{0}\operatorname{Tr}_{\mathnormal{E}/\mathnormal{K}}(\gamma\bar{\mathnormal{w}}_{\mathnormal{i}})\end{math}.
This{ }belongs{ }to{ }the{ }marked{ }period{ }lattice{ }because
\begin{math}\mathfrak{a}_{0}\bar{\mathfrak{a}}_{0} = \mathfrak{D}_{\mathnormal{E}/\mathnormal{K}}^{-1}\end{math}.
The{ }frame{ }identity{ }cancels{ }\begin{math}|\delta|^{2}\end{math}{ }in{ }the{ }pulled-back{ }Hermitian
form,{ }and{ }the{ }semicharacter{ }is{ }the{ }standard{ }one{ }by{ }the{ }canonical
multiplier{ }calculation{ }of{ }Calculation~D.4,{ }since{ }these{ }linear{ }maps{ }commute{ }with
\begin{math}\bar{\omega}\end{math}.{ }Hence{ }the{ }product{ }has{ }the{ }multiplier{ }of{ }the{ }vacuum
on{ }\begin{math}\mathnormal{L}' = \bar{\delta} \mathnormal{L}^{12}\end{math}.

The{ }trace{ }pairing{ }gives{ }\begin{math}\mathnormal{L}^{\vee} = \mathnormal{L}\end{math}{ }and
\begin{math}(\mathnormal{L}')^{\vee} = \delta^{-1} \mathnormal{L}^{12}\end{math},{ }since{ }the{ }adjoint{ }of{ }multiplication
by{ }\begin{math}\bar{\delta}\end{math}{ }is{ }multiplication{ }by{ }\begin{math}\delta\end{math}.{ }Each{ }column{ }has
index{ }\begin{math}\mathnormal{g}^{\mathnormal{f}}\end{math}{ }by{ }the{ }field{ }norm.{ }Thus{ }the{ }theta{ }translation{ }group{ }modulo
its{ }center{ }has{ }underlying{ }set
\begin{math}\mathcal{D} = (\mathnormal{L}')^{\vee}/\mathnormal{L}'\end{math}{ }of{ }size{ }\begin{math}\mathnormal{g}^{24\mathnormal{f}}\end{math}.
By{ }Mumford [\bref{75}, { }\S1, { }Theorem{ }2] the{ }theta{ }group{ }acts{ }irreducibly.
The{ }translates{ }of{ }the{ }vacuum{ }indexed{ }by{ }\begin{math}(\mathnormal{L}')^{\vee}/\mathnormal{L}^{12}\end{math}{ }lie{ }on
distinct{ }character{ }lines{ }for{ }\begin{math}\mathnormal{L}^{12}/\mathnormal{L}'\end{math}{ }by{ }the{ }nondegenerate
alternating{ }pairing.{ }Their{ }span{ }is{ }invariant{ }under{ }translation{ }and
nonzero,{ }so{ }it{ }is{ }the{ }full{ }space,{ }of{ }dimension{ }\begin{math}\mathnormal{d}_{0} = \mathnormal{g}^{12\mathnormal{f}}\end{math}.
Rational{ }Heisenberg{ }covariance{ }therefore{ }realizes{ }the{ }product{ }as{ }the
entire{ }function{ }of{ }a{ }finite{ }vector{ }\begin{math}\mathnormal{U}\end{math}.

At{ }a{ }rational{ }finite{ }argument{ }\begin{math}\alpha_{\mathnormal{W}}^{-1}\gamma\end{math}{ }the{ }value{ }of
\begin{math}\mathnormal{U}\end{math}{ }is{ }a{ }product{ }of{ }translated{ }elliptic{ }values{ }at{ }torsion{ }arguments,
since{ }the{ }traces{ }lie{ }in{ }\begin{math}\mathnormal{K}\end{math}.{ }The{ }translation{ }factor{ }is{ }the{ }normalized
Gaussian{ }factor.{ }In{ }the{ }notation{ }of{ }the{ }marked{ }curve,{ }the{ }cubic{ }gives
\begin{math}|\mathnormal{Y}_{0}\theta^{3}|_{\ell} \leq \mathnormal{H}^{3}\end{math}{ }and{ }\begin{math}|\theta|_{\ell} \leq \mathnormal{H}\end{math}.
The{ }inequality{ }\begin{math}|\mathnormal{A}_{\mathnormal{y}}(0)|_{\ell} \mathnormal{H}(\mathnormal{y}) \leq \mathnormal{H}(0) = 1\end{math}{ }applies{ }once{ }per
degree,{ }so{ }the{ }whole{ }product{ }is{ }integral.{ }Local{ }constancy{ }of{ }finite
translations{ }extends{ }this{ }to{ }all{ }finite{ }arguments{ }by{ }rational{ }density.
Their{ }composition{ }phases{ }are{ }roots{ }of{ }unity.{ }For
\begin{math}\alpha_{\tau \mathnormal{j}} = (\mathnormal{a}_{\mathnormal{j}})_{\tau}\end{math}{ }let{ }\begin{math}\mathnormal{L}_{\alpha}\end{math}{ }extract{ }the{ }coefficient
of{ }\begin{math}\mathnormal{W}^{\alpha}\end{math}{ }at{ }scale{ }\begin{math}\eta_{\mathrm{jet}}\end{math}.{ }The{ }scaled{ }arguments{ }are
exactly{ }\begin{math}\mathnormal{s}_{1}\sum_{\tau} \mathnormal{u}_{\mathnormal{i}\tau}\mathnormal{W}_{\tau \mathnormal{j}}\end{math}{ }and{ }the{ }columns{ }are
independent.{ }Hence
\begin{displaymath}
 |\mathnormal{a}(\mathnormal{L}_{\alpha}(\mathnormal{U}))|_{\ell} = \prod_{\mathnormal{j}} \mathnormal{N}(\mathnormal{a}_{\mathnormal{j}}),\qquad
 \sum_{\mathnormal{j}}\alpha_{\tau \mathnormal{j}} = \mathnormal{n}_{\tau} .
\end{displaymath}

\paragraph{Avoiding a division by the translation-group order.}
Let{ }\begin{math}\mathnormal{R}_{\mathnormal{x}}\end{math}{ }denote{ }the{ }shift{ }for{ }\begin{math}\mathnormal{x} \in \mathcal{D}\end{math},{ }with{ }the{ }rational
representatives{ }chosen{ }so{ }that{ }their{ }finite{ }arguments{ }satisfy
\begin{math}\delta \mathnormal{x}\end{math}{ }integral.{ }Write{ }\begin{math}\mathnormal{F}_{0} = \mathnormal{v}^{12}\mathrm{vac}\end{math}{ }for{ }the{ }fixed
scaled{ }vacuum.{ }Sum{ }the{ }conjugates{ }of{ }the{ }rank-one{ }map
\begin{math}\mathnormal{u} \mapsto \mathnormal{L}_{\alpha}(\mathnormal{u})\mathnormal{U}\end{math}.{ }Their{ }sum{ }commutes{ }with{ }all{ }shifts{ }since
the{ }scalar{ }phases{ }cancel{ }under{ }conjugation.{ }Its{ }trace{ }is
\begin{math}|\mathcal{D}|\mathnormal{L}_{\alpha}(\mathnormal{U})\end{math},{ }so{ }Schur's{ }lemma,{ }multiplied{ }through{ }by
\begin{math}\mathnormal{d}_{0}\end{math},{ }gives
\begin{displaymath}
 \mathnormal{g}^{24\mathnormal{f}}\mathnormal{L}_{\alpha}(\mathnormal{U})\mathnormal{F}_{0}
   = \sum_{\mathnormal{x} \in \mathcal{D}}\mathnormal{g}^{12\mathnormal{f}} \mathnormal{L}_{\alpha}(\mathnormal{R}_{\mathnormal{x}} \mathnormal{F}_{0})\mathnormal{R}_{-\mathnormal{x}}\mathnormal{U}.
\end{displaymath}
Fix{ }\begin{math}\mathnormal{y}_{0}\end{math}{ }with{ }\begin{math}\mathnormal{u}_{0} = \mathnormal{F}_{0}(\mathrm{finVec}\,\mathnormal{y}_{0})\neq0\end{math}{ }independently
of{ }the{ }reading.{ }At{ }\begin{math}\mathnormal{y}_{0}\end{math}{ }every{ }weight{ }on{ }the{ }right{ }is{ }integral.
In{ }the{ }split{ }Schr\"odinger{ }coordinates{ }the{ }nonintegral{ }component{ }of
\begin{math}\mathnormal{x}\end{math}{ }modulates{ }the{ }integral{ }vacuum{ }by{ }an{ }additive{ }character{ }of{ }the
residue{ }coordinates{ }modulo{ }\begin{math}(\bar{\delta})\end{math},{ }because
\begin{math}\bar{\mathnormal{x}}\bar{\delta}\end{math}{ }is{ }integral.{ }The{ }other{ }components{ }preserve{ }it
up{ }to{ }a{ }unit{ }phase.{ }Decomposing{ }the{ }character{ }by{ }its{ }values{ }on
individual{ }fibers{ }introduces{ }no{ }denominator.{ }For{ }some{ }point{ }indicator
\begin{math}\mathnormal{F}_{\mathnormal{y}}\end{math}{ }times{ }the{ }unscaled{ }vacuum,{ }therefore,
\begin{displaymath}
 |\mathnormal{a}(\mathnormal{v}^{12}\mathnormal{L}_{\alpha}(\mathnormal{F}_{\mathnormal{y}}))|_{\ell}
 \geq |\mathnormal{a}(\mathnormal{g}^{24\mathnormal{f}}\mathnormal{u}_{0} \mathnormal{L}_{\alpha}(\mathnormal{U}))|_{\ell} .
\end{displaymath}
Put{ }\begin{math}\mathnormal{t}_{\mathfrak{p}} = \mathnormal{g}^{24\mathnormal{f}}\mathnormal{u}_{0}\prod_{\sigma} \mathnormal{D}_{\sigma}\end{math}.{ }After{ }multiplying
the{ }extracted{ }coefficient{ }by{ }\begin{math}\mathnormal{n}!\end{math}{ }the{ }inequality{ }(D.50){ }gives
\[
 \NumberedFormula{|\mathnormal{a}(\mathnormal{s}_{\alpha}(1)/\mathnormal{t}_{\mathfrak{p}})|_{\ell} \geq \ell^{-\mathnormal{P}_{\ell}},
 \qquad \mathnormal{s}_{\alpha}(1) = \mathnormal{v}^{12}\mathnormal{n}!\mathnormal{L}_{\alpha}(\mathnormal{F}_{\mathnormal{y}}).}                    \tag{D.51}
\]
The{ }conjugate{ }bound{ }on{ }the{ }fixed{ }vacuum{ }gives
\begin{math}\log|\sigma \mathnormal{u}_{0}|\leq \mathnormal{O}_{\mathnormal{d}}(\mathnormal{N}_{1}^{2})\end{math}{ }and
\begin{math}\log\prod \mathnormal{D}_{\sigma}\leq2fc_{*}\log(3\mathnormal{b})\end{math}.{ }Adding{ }\begin{math}24\mathnormal{f}\log \mathnormal{g}\end{math}
costs{ }at{ }most{ }\begin{math}fmb/\kappa\end{math}{ }in{ }total{ }for{ }large{ }squares,{ }as
\begin{math}\log \mathnormal{b} = \mathnormal{o}(\mathnormal{m})\end{math},{ }\begin{math}\mathnormal{c}_{*} = \lceil60\mathnormal{b}/\kappa\rceil\end{math}{ }and{ }\begin{math}\mathnormal{N}_{1}\end{math}{ }has
polynomial{ }size.{ }Only{ }\begin{math}\alpha,\mathnormal{y}\end{math}{ }were{ }selected{ }at{ }the{ }reading.

\paragraph{Real and finite point data.}
Decompose{ }the{ }target{ }of{ }rank{ }\begin{math}\mathnormal{n}' = 2\mathnormal{z}_{\mathfrak{p}}\end{math}{ }into{ }blocks
\begin{math}12,4,4,\mathnormal{n}'-20\end{math}.{ }Extend{ }\begin{math}\alpha\end{math}{ }by{ }zeros.{ }In{ }the{ }one-row{ }tableau
basis,{ }taking{ }its{ }monomial{ }coefficient{ }is{ }a{ }coordinate{ }vector{ }\begin{math}\mathnormal{c}\end{math}.
In{ }row{ }\begin{math}\tau\end{math},{ }symmetric{ }expansion{ }of
\begin{math}(\sum \mathnormal{X}_{\mathnormal{j}}\mathnormal{Y}_{\mathnormal{j}})^{\mathnormal{n}_{\tau}}\end{math}{ }gives{ }the{ }dual{ }monomial{ }coefficient
\begin{math}\mathnormal{n}_{\tau}!/\prod_{\mathnormal{j}}\alpha_{\tau \mathnormal{j}}!\end{math}.{ }Thus{ }the{ }real{ }polynomial{ }of
\begin{math}\mathnormal{c}\end{math}{ }is{ }\begin{math}(\mathnormal{n}!/\alpha!)\mathnormal{X}^{\alpha}\end{math},{ }with{ }no{ }negative{ }determinant{ }factor.
Any{ }matrix{ }fixing{ }the{ }first{ }twelve{ }columns{ }fixes{ }\begin{math}\mathnormal{c}\end{math}{ }by{ }transpose
covariance{ }of{ }the{ }Fischer{ }pairing.{ }Since{ }a{ }differential{ }monomial
multiplies{ }its{ }Taylor{ }coefficient{ }by{ }\begin{math}\alpha!\end{math},{ }this{ }is{ }exactly
the{ }factorial{ }in{ }(D.51).

On{ }the{ }compact{ }translate{ }of{ }\begin{math}\operatorname{diag}(1,\mathnormal{h}_{2},\mathnormal{h}_{3},\mathnormal{h}_{1}')\end{math}
take{ }the{ }full{ }prescribed{ }column{ }\begin{math}(\mathnormal{y},\mathnormal{J}_{2},\mathnormal{J}_{3},\mathnormal{J}_{1})^{\mathnormal{t}}\end{math}.{ }It{ }is{ }primitive
since{ }\begin{math}\mathnormal{J}_{1}\end{math}{ }contains{ }a{ }unit.{ }At{ }a{ }twist{ }prime{ }prescribe{ }the{ }marked
row{ }of{ }block{ }two.{ }Complete{ }each{ }to{ }an{ }invertible{ }residue{ }matrix{ }and
lift{ }at{ }the{ }disjoint{ }places{ }by{ }the{ }Chinese{ }remainder{ }theorem.{ }This
compact{ }translation{ }preserves{ }integrality,{ }and{ }before{ }translation
the{ }block{ }diagonal{ }fixes{ }\begin{math}\mathnormal{c}\end{math}.{ }The{ }orbit{ }delta{ }is{ }the{ }sum{ }of{ }the
stabilizer{ }translates{ }of{ }the{ }coefficient{ }vector{ }at{ }its{ }class.
In{ }pairing{ }against{ }an{ }equivariant{ }form,{ }each{ }summand{ }gives{ }the{ }same
evaluation,{ }cancelling{ }the{ }reciprocal{ }stabilizer{ }weight.{ }Thus{ }no
class{ }mass{ }is{ }lost.{ }The{ }four{ }finite{ }indicators{ }multiply{ }to{ }the{ }full
column{ }constraint,{ }and{ }only{ }the{ }second{ }block{ }carries{ }the{ }twist{ }at
new{ }primes.{ }The{ }direct{ }sum{ }oscillator{ }factors{ }with{ }the{ }product{ }of
the{ }splitting{ }characters.{ }The{ }real{ }polynomial{ }is{ }constant{ }on{ }the
last{ }three{ }blocks,{ }so{ }the{ }lattice{ }sum{ }separates{ }into{ }four{ }independent
factors{ }times{ }\begin{math}\mathnormal{n}!/\alpha!\end{math}.

For{ }a{ }flat{ }block{ }of{ }rank{ }\begin{math}\mathnormal{d}'\end{math}{ }and{ }conductor{ }norm{ }\begin{math}\mathnormal{Q}'\end{math}{ }use
\begin{displaymath}
 \mathnormal{F}_{\mathrm{fl}} = \mathnormal{v}^{\mathnormal{d}'}\sum_{\mathnormal{c} \in \mathnormal{C}}\mathnormal{K}_{\mathrm{fl}}(\mathnormal{g}_{\mathnormal{c}},\cdot),\qquad
 \mathnormal{A}_{\mathrm{fl}} = \mathnormal{D}_{\mathrm{aut}}\,\mathnormal{g}^{4fd'}(\mathnormal{Q}')^{1-\mathnormal{d}'}\|\mathnormal{F}_{\mathrm{fl}}\|^{2} .
\end{displaymath}
Here{ }\begin{math}\mathnormal{C}\end{math}{ }is{ }the{ }source{ }class{ }group{ }of{ }order{ }\begin{math}\mathnormal{h}_{1}\end{math}.{ }The{ }scalar
\begin{math}\langle \mathnormal{F}_{\mathrm{fl}},\mathnormal{K}_{\mathrm{fl}}(\mathnormal{g},\cdot)\rangle\end{math}{ }is{ }constant{ }in
the{ }source{ }class{ }because{ }the{ }character-corrected{ }central{ }action{ }on{ }the
target{ }translates{ }that{ }class{ }and{ }fixes{ }the{ }sum.{ }Summing{ }over{ }\begin{math}\mathnormal{g}_{\mathnormal{c}}\end{math}
therefore{ }identifies{ }this{ }scalar{ }with
\begin{math}\|\mathnormal{F}_{\mathrm{fl}}\|^{2}/(\mathnormal{h}_{1}\mathnormal{v}^{\mathnormal{d}'})\end{math}{ }in{ }the{ }convention{ }linear{ }in{ }the
second{ }argument.{ }In{ }the{ }average{ }of{ }the{ }orbit{ }deltas,{ }one
\begin{math}\mathnormal{g}^{2fd'}\end{math}{ }clears{ }the{ }flat{ }point{ }kernel{ }and{ }one{ }clears{ }the{ }flat
coefficient{ }from{ }the{ }lift.{ }The{ }integer{ }\begin{math}\mathnormal{D}_{\mathrm{aut}}\end{math}{ }absorbs{ }the
target{ }stabilizer{ }order,{ }and{ }\begin{math}(\mathnormal{Q}')^{1-\mathnormal{d}'}\end{math}{ }is{ }a{ }unit{ }at{ }the{ }selected
prime.{ }This{ }explains{ }both{ }integrality{ }of{ }the{ }averaged{ }test{ }at{ }all
embeddings{ }above{ }\begin{math}\ell\end{math}{ }and{ }the{ }exact{ }multiplier
\begin{math}\mathnormal{A}_{\mathrm{fl}}/(\mathnormal{h}_{1}\mathnormal{v}^{\mathnormal{d}'})\end{math}{ }per{ }flat{ }block.

For{ }the{ }orthogonality{ }required{ }in{ }(D.44),{ }hold{ }the{ }first{ }twenty
coordinates{ }fixed{ }and{ }expand{ }the{ }last{ }flat{ }lift{ }by{ }source{ }classes.
Each{ }term{ }is{ }the{ }marked{ }period{ }with{ }lower{ }rank{ }one{ }and{ }fixed{ }rank
twenty.{ }The{ }gap{ }is{ }\begin{math}2+40+3 < \mathnormal{n}'\end{math}{ }for{ }sufficiently{ }large{ }squares.
On{ }the{ }trivial{ }tuple{ }the{ }chosen{ }reflection{ }sum{ }is{ }the{ }sum{ }of{ }the
nontrivial{ }character{ }\begin{math}\omega_{\mathnormal{v}}^{-\mathnormal{j}}\end{math}{ }over{ }the{ }residue{ }units{ }and
is{ }zero.{ }At{ }new{ }conductor{ }primes{ }the{ }tame{ }twist{ }is{ }nontrivial.
The{ }descent{ }and{ }the{ }prescribed{ }split{ }Hecke{ }test{ }both{ }vanish{ }on{ }(D.44),
so{ }the{ }marked-period{ }implication{ }of{ }Calculation~D.12{ }annihilates{ }each{ }term.

\paragraph{Fourier selection and the line.}
Fix{ }the{ }same{ }trial{ }character{ }\begin{math}\psi\end{math}{ }throughout.{ }Translate{ }the{ }source
representatives{ }by{ }the{ }inverse{ }\begin{math}\mathnormal{z}\end{math}{ }of{ }the{ }identity{ }representative.
For{ }\begin{math}\mathnormal{b}\end{math}{ }the{ }initial{ }rank-twelve{ }splitting{ }character{ }define
\begin{displaymath}
 \mathnormal{s}_{\alpha}(\mathnormal{g}) = \mathnormal{v}^{12}\eta_{\mathrm{jet}}^{|\mathnormal{n}|}
     (\mathnormal{n}!/\alpha!)\mathnormal{K}_{12,\mathnormal{b},\alpha}(\mathnormal{g}),\qquad
 \mathnormal{B}_{\chi} = \mathnormal{h}_{1}^{-1}\sum_{\mathnormal{c} \in \mathnormal{C}}\chi(\mathnormal{g}_{\mathnormal{c}}\mathnormal{z})\mathnormal{s}_{\alpha}(\mathnormal{g}_{\mathnormal{c}}\mathnormal{z}).
\end{displaymath}
The{ }rank-twelve{ }kernel{ }here{ }uses{ }the{ }unscaled{ }differential{ }monomial.
Finite{ }character{ }orthogonality{ }gives{ }\begin{math}\sum_{\chi} \mathnormal{B}_{\chi} = \mathnormal{s}_{\alpha}(1)\end{math},
so{ }(D.51){ }holds{ }with{ }\begin{math}\mathnormal{B}_{\chi}\end{math}{ }in{ }place{ }of{ }\begin{math}\mathnormal{s}_{\alpha}(1)\end{math}{ }for{ }at{ }least
one{ }\begin{math}\chi\end{math},{ }also{ }when{ }\begin{math}\ell \mid \mathnormal{h}_{1}\end{math}.{ }The{ }factor{ }\begin{math}\mathnormal{b}^{-1}\end{math}{ }in{ }the
source{ }action{ }makes{ }the{ }change{ }\begin{math}\mathnormal{b} \mapsto \mathnormal{b}/\chi\end{math}{ }insert{ }\begin{math}\chi\end{math}.

Use{ }the{ }three{ }flat{ }parts{ }\begin{math}\mathnormal{A}_{2}(\psi),\mathnormal{A}_{\phi},\mathnormal{B}'_{\nu}\end{math}{ }of{ }ranks
\begin{math}4,4,\mathnormal{n}'-20\end{math},{ }with{ }\begin{math}\phi\nu = \chi\end{math}.{ }Their{ }splitting{ }characters{ }determine
the{ }compensating{ }rank-twelve{ }character{ }\begin{math}\mathnormal{b}/\chi\end{math}.{ }The{ }three{ }averages
just{ }computed{ }give{ }for{ }the{ }unscaled{ }full{ }kernel
\begin{displaymath}
 \mathnormal{h}_{1}^{3} \mathnormal{v}^{\mathnormal{n}'-12}\langle\Xi,\mathnormal{K}_{\psi}(\mathnormal{g})\rangle
 = \frac{\mathnormal{n}!}{\alpha!}\mathnormal{A}_{2}(\psi)\mathnormal{A}_{\phi} \mathnormal{B}'_{\nu} \mathnormal{K}_{12,\mathnormal{b}/\chi,\alpha}(\mathnormal{g}).
\end{displaymath}
Multiply{ }by{ }\begin{math}\mathnormal{v}^{\mathnormal{n}'}\eta_{\mathrm{jet}}^{|\mathnormal{n}|}\end{math}{ }and{ }sum{ }over{ }\begin{math}\mathnormal{g}_{\mathnormal{c}}\mathnormal{z}\end{math}.
The{ }sum{ }on{ }the{ }right{ }contributes{ }\begin{math}\mathnormal{h}_{1} \mathnormal{B}_{\chi}\end{math}.{ }The{ }flat{ }algebraic
part{ }includes{ }the{ }inverse{ }conductor{ }power,{ }so{ }the{ }relative{ }norm
formula{ }gives
\begin{displaymath}
 \mathnormal{A}_{2}(\psi)/\mathnormal{A}_{2}(1) = \rho_{\mathfrak{q}_{2}}(\psi).
\end{displaymath}
Consequently
\[
 \NumberedFormula{\frac{\mathnormal{h}_{1}^{2}\langle\Xi,\mathnormal{F}_{\psi}\rangle}{\rho_{\mathfrak{q}_{2}}(\psi)}
       = \mathnormal{A}_{2}(1)\mathnormal{A}_{\chi/\nu}\mathnormal{B}'_{\nu} \mathnormal{B}_{\chi} .}                    \tag{D.52}
\]
Let{ }\begin{math}\mathcal{X}\end{math}{ }be{ }the{ }finite{ }group{ }of{ }permitted{ }weight-zero
characters,{ }containing{ }the{ }Fourier{ }choices.{ }Fix{ }a{ }root
\begin{displaymath}
 \mathnormal{V}_{\mathnormal{j}\mathfrak{p}}^{|\mathcal{X}|}
  = \prod_{\nu \in \mathcal{X}}\mathnormal{t}_{\mathfrak{p}}\mathnormal{A}_{2}(1)\mathnormal{A}_{\nu} \mathnormal{B}'_{\nu}.
\end{displaymath}
Every{ }factor{ }is{ }nonzero{ }by{ }absolute{ }convergence{ }in{ }the{ }flat{ }norm
formula.{ }Permuting{ }\begin{math}\nu \mapsto \chi/\nu\end{math}{ }in{ }the{ }\begin{math}\mathnormal{A}\end{math}{ }factors{ }preserves
the{ }product.{ }A{ }largest{ }factor{ }in{ }absolute{ }value{ }at{ }\begin{math}\mathnormal{a}\end{math}{ }is{ }at{ }least
\begin{math}|\mathnormal{a}(\mathnormal{V}_{\mathnormal{j}\mathfrak{p}})|_{\ell}\end{math}.{ }With{ }that{ }choice,{ }(D.51)-(D.52){ }prove
this{ }character-factor{ }bound.{ }The{ }flat{ }conjugate{ }bounds{ }and{ }the{ }estimate{ }on{ }\begin{math}\mathnormal{t}_{\mathfrak{p}}\end{math}
give{ }\begin{math}\log|\sigma \mathnormal{V}_{\mathnormal{j}\mathfrak{p}}|\leq \mathnormal{O}_{\mathnormal{d},\epsilon}(fmb/\kappa)\end{math}.
There{ }is{ }no{ }multiplier{ }\begin{math}|\mathcal{X}|\end{math}{ }in{ }this{ }bound,{ }because{ }the
root{ }gives{ }the{ }arithmetic{ }mean{ }of{ }the{ }logarithms.

Apply{ }this{ }character-factor{ }bound{ }at{ }\begin{math}\mathnormal{a} = \jmath,\jmath\circ\mathrm{conj}\end{math}{ }and{ }conjugate
the{ }second{ }complex{ }pairing{ }before{ }taking{ }the{ }first{ }reading.{ }For
\begin{math}\mathnormal{Z} = \mathbf{C} \mathnormal{F}_{\psi}\end{math},
\begin{displaymath}
 \langle\Xi_{1},\mathnormal{F}_{\psi}\rangle\overline{\langle\Xi_{2},\mathnormal{F}_{\psi}\rangle}
   = \|\mathnormal{F}_{\psi}\|^{2}\langle\Xi_{1},\mathnormal{P}_{\mathnormal{Z}}\Xi_{2}\rangle.
\end{displaymath}
Thus{ }\begin{math}\mathnormal{J} = \mathnormal{h}_{1}\langle\Xi_{1},\mathnormal{P}_{\mathnormal{Z}}\Xi_{2}\rangle\neq0\end{math},{ }and{ }the{ }two{ }factors
\begin{math}\mathnormal{h}_{1}^{2}\end{math}{ }leave{ }\begin{math}\mathnormal{h}_{1}^{3}\end{math}{ }after{ }this{ }substitution.{ }The{ }resulting{ }bound{ }is
\begin{displaymath}
 \left|\jmath\!\left(
 \frac{\mathnormal{V}_{\mathnormal{j}\mathfrak{p}}\overline{\mathnormal{V}_{\mathnormal{j}\mathfrak{p}}}
         \rho_{\mathfrak{q}_{2}}(\psi)^{2}}
      {\mathnormal{h}_{1}^{3}\|\mathnormal{F}_{\psi}\|^{2}}\right)\right|_{\ell}
 \leq \ell^{2\mathnormal{P}_{\ell}}|\jmath \mathnormal{J}|_{\ell} .
\end{displaymath}
The{ }factor{ }\begin{math}\mathnormal{h}_{1}^{3} \mathnormal{I}_{\mathnormal{j}\mathfrak{p}}\end{math}{ }is{ }integral.{ }Multiply{ }through
by{ }this{ }factor,{ }by{ }the{ }unit{ }\begin{math}\mathnormal{N}(\mathnormal{Q}_{\psi})^{\mathnormal{n}'-1}\end{math},{ }and{ }by{ }the{ }inverse
square{ }of{ }\begin{math}\rho_{\mathfrak{q}_{2}}(\psi)\end{math}.{ }The{ }norm{ }identity{ }gives
\begin{displaymath}
 \rho_{\mathfrak{p}}(\psi)^{-1} =
 \mathnormal{N}(\mathnormal{Q}_{\psi})^{\mathnormal{n}'-1}\|\mathnormal{F}_{1}\|^{2}/\|\mathnormal{F}_{\psi}\|^{2}.
\end{displaymath}
Thus{ }the{ }upper{ }bound{ }on{ }the{ }added{ }logarithmic{ }cost{ }in{ }the{ }rank-one{ }line{ }comparison{ }is
\begin{math}2\mathnormal{P}_{\ell}\log\ell+2\mathnormal{v}_{\ell}\end{math}.
\arithmeticsection{Endpoint periods and the missing rows}
\noindent The{ }first{ }\begin{math}\mathnormal{N}_{\mathnormal{y}}\end{math}{ }rows{ }span{ }a{ }subspace{ }\begin{math}\mathnormal{L}_{\mathnormal{y}} \subset \mathnormal{W}\end{math}{ }of{ }codimension{ }\begin{math}\mathnormal{u}\end{math}.{ }A{ }bound{ }on{ }\begin{math}\mathnormal{u}\end{math}{ }alone{ }does{ }not{ }give{ }a{ }determinant{ }of{ }full{ }rank.{ }We{ }construct{ }a{ }completion{ }that{ }works{ }for{ }the{ }entire{ }family{ }of{ }twists{ }and{ }is{ }fixed{ }before{ }the{ }coefficient{ }prime{ }is{ }selected.

\arithmeticsubsection{The two bottom maps and the initial measure}
Let{ }\begin{math}\mathcal{H}_{0}\end{math}{ }be{ }the{ }full{ }prescribed{ }space{ }on{ }\begin{math}\mathnormal{Y}_{0}\end{math}{ }at{ }principal{ }level{ }\begin{math}\mathnormal{K}\end{math},{ }and{ }let{ }\begin{math}\mathcal{H}_{\mathnormal{c}}\end{math}{ }be{ }the{ }core{ }on{ }\begin{math}\mathnormal{Z}_{0,0} = \mathnormal{Y}_{0}\perp\langle1\rangle\end{math}.{ }Write{ }\begin{math}\mathnormal{S}:\mathcal{F} \to \mathcal{H}_{\mathnormal{c}}\end{math}{ }for{ }the{ }transpose{ }descent{ }from{ }the{ }definite{ }column{ }and{ }\begin{math}\mathnormal{r}_{\mathnormal{a}}:\mathcal{H}_{\mathnormal{c}} \to \mathcal{H}_{0}\end{math}{ }for{ }the{ }Riesz{ }operator{ }of{ }bordered{ }restriction{ }with{ }a{ }real{ }translate{ }\begin{math}\mathnormal{a} = \mathnormal{a}_{\infty}\end{math}.{ }Write{ }\begin{math}\mathnormal{Q}_{\mathnormal{a}} = \mathnormal{r}_{\mathnormal{a}} \mathnormal{S}\end{math}{ }and{ }\begin{math}\mathnormal{T}_{\theta}\end{math}{ }for{ }the{ }whole{ }last{ }lift,{ }\begin{math}\Theta_{\theta} = \mathnormal{T}_{\theta}|_{\mathnormal{W}}\end{math}.{ }Nondegeneracy{ }of{ }the{ }pairing{ }and{ }injectivity{ }of{ }the{ }upward{ }core{ }column{ }imply{ }surjectivity{ }of{ }\begin{math}\mathnormal{S}\end{math}.{ }An{ }annihilator{ }vector{ }paired{ }with{ }the{ }conjugate{ }of{ }its{ }own{ }forward{ }image{ }gives{ }its{ }squared{ }forward{ }norm{ }by{ }successive{ }transposition.{ }This{ }uses{ }the{ }injectivity{ }statement{ }at{ }the{ }full{ }deep{ }level.{ }To{ }see{ }why{ }\begin{math}\mathnormal{r}_{\mathnormal{a}}\end{math}{ }stays{ }fixed,{ }for{ }\begin{math}\mathnormal{k} \in \mathnormal{K}\end{math}{ }lift{ }the{ }inverse{ }of{ }its{ }deeper{ }reduction{ }at{ }the{ }chosen{ }split{ }places{ }to{ }a{ }test{ }stabilizer{ }\begin{math}\mathnormal{v}\end{math}{ }supported{ }there.{ }At{ }twist{ }places{ }\begin{math}\mathnormal{v} = 1\end{math}.{ }Then{ }\begin{math}kv\end{math}{ }fixes{ }the{ }core{ }under{ }the{ }block{ }inclusion.{ }Simultaneous{ }translation{ }and{ }averaging{ }over{ }\begin{math}\mathnormal{K}\end{math}{ }leave{ }the{ }period{ }unchanged.

Use{ }\begin{math}\mathfrak{b} = \mathfrak{M}^{\mathnormal{b}_{1}}\end{math}{ }and{ }\begin{math}\mathcal{R} = \mathcal{O}_{\mathnormal{E}}/(\mathfrak{b}\mathfrak{Q}_{\theta})\end{math},{ }with{ }\begin{math}\mathfrak{Q}_{\theta}\end{math}{ }the{ }added{ }split{ }conductor.{ }Write{ }\begin{math}\mathnormal{I}_{\mathnormal{z},\mathnormal{a}',\mathnormal{b}'}\end{math}{ }for{ }the{ }finite{ }index{ }at{ }node{ }\begin{math}(\mathnormal{a}',\mathnormal{b}')\end{math}{ }on{ }leg{ }\begin{math}\mathnormal{z} = 0,1\end{math}.{ }The{ }two{ }endpoint{ }levels{ }have{ }different{ }uses.{ }The{ }test{ }is{ }principal,{ }while{ }the{ }norm{ }uses{ }a{ }block{ }upper{ }triangular{ }subgroup{ }at{ }the{ }added{ }conductor{ }with{ }block{ }sizes{ }\begin{math}\mathnormal{r},\mathnormal{t},\ldots,\mathnormal{t}\end{math}.{ }Its{ }character{ }is{ }trivial{ }on{ }the{ }principal{ }subgroup.{ }Thus{ }the{ }values{ }of{ }the{ }lift{ }agree{ }at{ }each{ }point.

Expand{ }the{ }two{ }columns{ }on{ }the{ }common{ }ring{ }into{ }point{ }indicators{ }with{ }coefficients{ }\begin{math}0,1\end{math}.{ }A{ }chosen{ }edge{ }matrix{ }is{ }primitive{ }if{ }it{ }has{ }a{ }left{ }inverse.{ }Full{ }column{ }rank{ }at{ }every{ }residue{ }field{ }gives{ }such{ }an{ }inverse{ }by{ }lifting{ }an{ }invertible{ }minor{ }locally{ }and{ }combining{ }over{ }the{ }local{ }factors.{ }Let{ }\begin{math}\Phi\end{math}{ }be{ }the{ }functional{ }that{ }sums{ }the{ }initial{ }tuples.{ }At{ }an{ }edge{ }\begin{math}\mathnormal{p} \to \mathnormal{q}\end{math}{ }replace{ }\begin{math}\mathnormal{X}\end{math}{ }by{ }\begin{math}\mathnormal{g}_{\mathnormal{q}}^{-1}Xg_{\mathnormal{p}}\end{math}{ }and{ }let{ }\begin{math}\eta\end{math}{ }be{ }the{ }product{ }of{ }the{ }edge{ }characters{ }on{ }\begin{math}\det \mathnormal{g}_{\mathnormal{q}}/\det \mathnormal{g}_{\mathnormal{p}}\end{math}.{ }Average{ }by
\begin{displaymath}
 \Lambda_{0}(\mathnormal{F}) = \sum_{\mathnormal{x}}\eta(\mathnormal{t}_{\mathnormal{x}})\Phi(\mathnormal{A}_{\mathnormal{t}_{\mathnormal{x}}^{-1}}\mathnormal{F}),
\end{displaymath}
where{ }the{ }\begin{math}\mathnormal{t}_{\mathnormal{x}}\end{math}{ }represent{ }the{ }interior{ }cosets{ }and{ }\begin{math}\mathnormal{A}_{\mathnormal{g}}\end{math}{ }denotes{ }substitution{ }by{ }the{ }changed{ }matrices.{ }Use{ }the{ }same{ }bottom{ }representative{ }through{ }the{ }block{ }inclusion{ }and{ }retain{ }the{ }multiplicity{ }of{ }the{ }second{ }index.{ }Reindexing{ }by{ }\begin{math}\mathnormal{x} \mapsto gx\end{math}{ }introduces{ }only{ }\begin{math}\mathnormal{t}_{gx}^{-1}gt_{\mathnormal{x}}\end{math}{ }in{ }the{ }old{ }levels.{ }Its{ }character{ }cancels{ }that{ }of{ }the{ }change{ }in{ }coefficient.{ }Hence{ }\begin{math}\Lambda_{0}(\mathnormal{A}_{\mathnormal{g}}\mathnormal{F}) = \eta(\mathnormal{g})\Lambda_{0}(\mathnormal{F})\end{math}.{ }All{ }nonzero{ }coefficients{ }in{ }this{ }unevaluated{ }sum{ }are{ }roots{ }of{ }unity.

Interior{ }translations{ }cancel{ }in{ }the{ }integrated{ }expression.{ }The{ }common{ }bottom{ }translation{ }preserves{ }the{ }pairing.{ }Every{ }term{ }gives{ }the{ }same{ }integral{ }once{ }multiplied{ }by{ }its{ }character,{ }so{ }the{ }sum{ }contributes{ }exactly{ }the{ }coset{ }indices.{ }The{ }factor{ }remaining{ }from{ }the{ }column{ }and{ }terminal{ }test{ }is
\begin{displaymath}
 \mathnormal{C}_{0} = \prod_{\mathnormal{j} = 0}^{\mathnormal{m}}\frac{\mathnormal{q}_{\mathnormal{j}}}{\mathnormal{I}_{0,0,\mathnormal{j}}} .
\end{displaymath}
In{ }each{ }quotient{ }the{ }added{ }conductor{ }cancels.{ }Reduction{ }of{ }invertible{ }matrices{ }from{ }depth{ }\begin{math}\mathnormal{h}\end{math}{ }to{ }\begin{math}\mathnormal{h}'\end{math}{ }at{ }a{ }split{ }place{ }of{ }residue{ }size{ }\begin{math}\mathnormal{q}\end{math}{ }has{ }kernel{ }cardinality{ }\begin{math}\mathnormal{q}^{(\mathnormal{h}-\mathnormal{h}')\mathnormal{N}^{2}}\end{math}{ }at{ }rank{ }\begin{math}\mathnormal{N}\end{math},{ }by{ }freely{ }lifting{ }each{ }entry.{ }The{ }other{ }indices{ }already{ }use{ }only{ }the{ }fixed{ }modulus.

\arithmeticsubsection{Exchange of intermediate groups and reversal of a line}
At{ }an{ }off-diagonal{ }square{ }the{ }two{ }intermediate{ }ranks{ }differ{ }by{ }\begin{math}2\mathnormal{t}\end{math}.{ }The{ }sign{ }count{ }on{ }leg{ }\begin{math}\mathnormal{z}\end{math}{ }at{ }vertical{ }index{ }\begin{math}\mathnormal{b}'\end{math}{ }is{ }\begin{math}\lfloor(\mathnormal{m}-\mathnormal{b}'+\mathnormal{z})/2\rfloor\end{math},{ }by{ }counting{ }the{ }alternating{ }negative{ }stem{ }positions.{ }The{ }sum{ }of{ }the{ }two{ }exterior{ }ranks{ }is{ }at{ }least{ }\begin{math}2(\mathnormal{r}+\mathnormal{z}+\mathnormal{t})\end{math}{ }and{ }each{ }negative{ }count{ }is{ }at{ }most{ }\begin{math}\mathnormal{r}+\mathnormal{z}\end{math}.{ }The{ }residue{ }character{ }has{ }exponent{ }\begin{math}\mathnormal{a}'+\mathnormal{b}'+2 \leq 2\mathnormal{m}\end{math}{ }at{ }the{ }chosen{ }places.{ }These{ }are{ }the{ }rank,{ }signature{ }and{ }ramification{ }tests{ }for{ }the{ }complementary{ }identity{ }used{ }earlier.{ }That{ }identity{ }is{ }needed{ }pointwise{ }in{ }the{ }exterior{ }variables.

The{ }finite{ }exchange{ }uses{ }pairs{ }\begin{math}(\mathnormal{X},\mathnormal{Y})\end{math}{ }in{ }the{ }graph{ }\begin{math}\ker \mathnormal{X} =\operatorname{im}\mathnormal{Y}\end{math}{ }with{ }the{ }specified{ }free{ }ranks.{ }A{ }completion{ }\begin{math}\mathnormal{k}\end{math}{ }of{ }the{ }pair{ }is{ }unique{ }up{ }to{ }a{ }determinant-one{ }shear.{ }For{ }smaller{ }rank{ }\begin{math}\mathnormal{b}'\end{math}{ }the{ }coefficient{ }is{ }\begin{math}\chi(\det \mathnormal{k})/|\mathrm{GL}_{\mathnormal{b}'}(\mathcal{R})|\end{math}.{ }The{ }orbit{ }\begin{math}Yg\end{math}{ }is{ }free{ }since{ }\begin{math}\mathnormal{Y}\end{math}{ }has{ }a{ }left{ }inverse.{ }Column{ }covariance{ }supplies{ }\begin{math}\chi(\det \mathnormal{g})^{-1}\end{math},{ }so{ }the{ }sum{ }over{ }that{ }orbit{ }cancels{ }the{ }denominator.{ }Primitivity{ }passes{ }to{ }the{ }opposite{ }block{ }of{ }\begin{math}\mathnormal{X}\end{math}.{ }A{ }residue{ }vector{ }in{ }its{ }kernel{ }would{ }give{ }a{ }vector{ }of{ }\begin{math}\operatorname{im}\mathnormal{Y}\end{math}{ }with{ }zero{ }projection{ }on{ }the{ }primitive{ }block,{ }forcing{ }it{ }to{ }vanish.{ }Exterior{ }and{ }interior{ }coordinate{ }changes{ }replace{ }\begin{math}\mathnormal{k}\end{math}{ }by{ }\begin{math}\mathnormal{g}^{-1}\mathnormal{k}\operatorname{diag}(\mathnormal{v},\mathnormal{f}')\end{math}.{ }The{ }quotient{ }of{ }determinant{ }characters{ }is{ }precisely{ }the{ }new{ }covariance{ }factor.{ }Two{ }new{ }matrix{ }variables{ }suffice.

At{ }the{ }diagonal{ }the{ }groups{ }satisfy{ }\begin{math}\mathnormal{Z}_{\mathnormal{j},\mathnormal{j}} = \mathnormal{V}_{\mathnormal{j},\mathnormal{j}}\perp \mathnormal{L}_{\mathnormal{j}}\end{math}{ }with{ }line{ }sign{ }\begin{math}(-1)^{\mathnormal{j}}\end{math}.{ }The{ }other{ }two{ }nodes{ }identify{ }with{ }a{ }common{ }space{ }of{ }even{ }rank{ }\begin{math}\mathnormal{N}_{\mathnormal{j}} = \mathnormal{r}+(2\mathnormal{j}+1)\mathnormal{t}\end{math}.{ }Set{ }\begin{math}\epsilon' = (-1)^{\mathnormal{j}+1}\end{math}{ }and{ }use{ }signs{ }\begin{math}\mathnormal{s}_{\mathnormal{i}}\end{math}{ }in{ }this{ }space.{ }With{ }\begin{math}\lambda\end{math}{ }the{ }finite{ }generator{ }of{ }the{ }modulus,{ }\begin{math}\mathnormal{u}_{0} = \overline{\lambda\alpha_{\mathnormal{W}}}/(\lambda\alpha_{\mathnormal{W}})\end{math},{ }the{ }line{ }identity{ }has{ }the{ }form
\begin{align*}
 \mathnormal{K}_{1,\mathnormal{b}'}^{\mathnormal{L}_{-\epsilon'},\mathnormal{S}}[\mathbf1_{\mathnormal{v}},\mathnormal{P}]((1,\mathnormal{u}_{0}^{\mathnormal{j}}),\mathnormal{g})
 &= \mathnormal{f}_{\mathnormal{j}}\sum_{\mathnormal{y} \in \mathcal{R}^{1 \times \mathnormal{N}_{\mathnormal{j}}}}\psi(yv)
 \mathnormal{K}_{\mathnormal{a}',\upsilon}^{\mathnormal{S},\mathnormal{L}_{\epsilon'}}[\mathbf1_{\mathnormal{y}},\mathnormal{P}^{\vee}](\mathnormal{g},(1,\mathnormal{u}_{0}^{\mathnormal{j}+1})),\\
 |\mathnormal{f}_{\mathnormal{j}}|^{2}&= |\mathcal{R}|^{-\mathnormal{N}_{\mathnormal{j}}} .\tag{D.53}
\end{align*}
Here \begin{math}\mathnormal{a}',\mathnormal{b}'\end{math} label the actual edge characters, \begin{math}\psi\end{math} is primitive and \begin{math}\mathnormal{P}^{\vee}\end{math} substitutes \begin{math}-\mathnormal{s}_{\mathnormal{i}}\epsilon'\end{math} times the row variable. In the scaled finite coordinates the adjoint map is \begin{math}\mathnormal{Y} \mapsto -\mathnormal{c}_{-}\mathnormal{Y}^{*}\end{math} with \begin{math}\mathnormal{c}_{-}\bar{\mathnormal{c}}_{-} = -1\end{math}. The sign of the conjugated alternating pairing is reversed a second time by this norm. At infinity the map is \begin{math}\mathnormal{z} \mapsto \mathnormal{r}'\bar{\mathnormal{z}}\end{math} with \begin{math}\mathnormal{r}' = -\mathnormal{s}_{\mathnormal{i}}\epsilon'\end{math}. It takes the signed Fock variable to \begin{math}\mathnormal{r}'\end{math} times its opposite-sign variable and fixes the Gaussian. For the old action \begin{math}\mathnormal{D} = \mathnormal{g} \otimes \mathnormal{h}^{-\mathnormal{T}}\end{math} the new action is \begin{math}\mathnormal{D}^{-\mathnormal{T}}\end{math}. Jacobi's formula for complementary minors, together with the finite lattice change from a frame \begin{math}\mathnormal{B}\end{math} to \begin{math}DB\end{math} for the inverse intersection, gives the quotient of splitting multipliers \begin{math}\upsilon(\det \mathnormal{D})^{-1} = \upsilon(\det \mathnormal{h})^{\mathnormal{N}_{\mathnormal{j}}}\upsilon(\det \mathnormal{g})^{-1}\end{math}. In the rational model the summation functional is transported using the Weil representation [\bref{96}]. A translated box on one split half is modulation on the opposite half. The normalization can also be read off from
\begin{displaymath}
 \sum_{\mathnormal{y}} \psi(yv)\overline{\psi(yv')} = |\mathcal{R}|^{\mathnormal{N}_{\mathnormal{j}}}\mathbf1_{\mathnormal{v} = \mathnormal{v}'}.
\end{displaymath}
This{ }fixes{ }the{ }modulus{ }of{ }the{ }unitary{ }Fourier{ }coefficient.{ }The{ }remaining{ }point{ }and{ }splitting{ }phases{ }have{ }modulus{ }one.{ }The{ }diagonal{ }denominator{ }is{ }\begin{math}\mathnormal{C}_{\mathnormal{j}}/\mathnormal{f}_{\mathnormal{j}}\end{math}{ }for{ }the{ }ordinary{ }complementary{ }scalar{ }\begin{math}\mathnormal{C}_{\mathnormal{j}}\end{math}.{ }Its{ }line{ }factor{ }in{ }the{ }squared{ }denominator{ }changes{ }by{ }\begin{math}(\mathrm{N}\mathfrak{Q}_{\theta})^{\mathnormal{N}_{\mathnormal{j}}}\end{math},{ }a{ }unit{ }at{ }the{ }selected{ }prime.{ }The{ }two{ }adjoints{ }and{ }the{ }translated{ }boxes{ }are{ }checked{ }below.

Moving{ }the{ }two{ }descents{ }past{ }\begin{math}\mathnormal{j}\end{math}{ }lifts{ }and{ }then{ }across{ }the{ }diagonal{ }costs{ }\begin{math}2\mathnormal{j}+1\end{math}{ }products.{ }Thus{ }\begin{math}\sum_{\mathnormal{j} = 0}^{\mathnormal{m}-1}(2\mathnormal{j}+1) = \mathnormal{m}^{2}\end{math}{ }and{ }the{ }number{ }of{ }matrix{ }variables{ }is{ }bounded{ }by{ }\begin{math}4\mathnormal{m}+2\mathnormal{m}^{2}\end{math}.{ }The{ }initial{ }\begin{math}4\mathnormal{m}\end{math}{ }counts{ }the{ }two{ }columns{ }and{ }the{ }coset{ }sums.{ }The{ }continuous{ }real{ }maps{ }are{ }independent{ }of{ }the{ }finite{ }twist.{ }Extending{ }the{ }pure{ }tensor{ }calculation{ }to{ }Schwartz{ }data{ }uses{ }the{ }rapid-decay{ }and{ }primitive-support{ }bounds{ }of{ }the{ }complementary{ }identity.

\arithmeticsubsection{Terminal pairing and cancellation of indices}
The{ }doubled{ }gaps{ }at{ }the{ }last{ }compact{ }restriction{ }are
\begin{math}2(\lambda_{\mathnormal{i}}-\nu_{\mathnormal{i}})+1\end{math}{ }and{ }\begin{math}2(\nu_{\mathnormal{i}}-\lambda_{\mathnormal{i}+1})+1\end{math}.
Their{ }positivity{ }is{ }equivalent{ }to{ }the{ }integral{ }interlacing
\begin{math}\lambda_{\mathnormal{i}} \geq \nu_{\mathnormal{i}} \geq \lambda_{\mathnormal{i}+1}\end{math}.{ }Contracting{ }shortened{ }exterior{ }columns{ }against{ }the{ }unit{ }added{ }line,{ }and{ }pairing{ }the{ }unchanged{ }columns,{ }yields{ }an{ }integral{ }branching{ }tensor{ }\begin{math}\mathnormal{B}_{\mathrm{end}}\end{math}{ }of{ }bilinear{ }norm{ }at{ }most{ }one{ }in{ }the{ }exterior{ }realization.{ }The{ }added{ }character{ }exponent{ }is
\begin{displaymath}
 \mathnormal{s}_{\tau} = \lambda_{\mathnormal{N}+1}+\sum_{\mathnormal{h} = 1}^{\mathnormal{N}}(\lambda_{\mathnormal{h}}-\nu_{\mathnormal{h}}),\qquad
 \sum_{\tau}|\mathnormal{s}_{\tau}|\leq \mathnormal{C}_{\mathnormal{W}}+\mathnormal{f}\lceil20\mathnormal{b}\rceil,\qquad \mathnormal{C}_{\mathnormal{W}} = \mathnormal{b}_{1}\mathnormal{r}^{4} .
\end{displaymath}
Indeed{ }each{ }shortened{ }column{ }is{ }counted{ }once{ }and{ }the{ }final{ }entry{ }is{ }\begin{math}-\mathnormal{w}_{\mathnormal{m}}+(\mathnormal{N}-\mathnormal{t})/2\end{math}.{ }Compact{ }averaging{ }is{ }proportional{ }to{ }this{ }tensor{ }by{ }multiplicity{ }one.

Along{ }the{ }two{ }definite{ }paths{ }put{ }\begin{math}\mathnormal{N}_{\mathnormal{z},\mathnormal{j}} = \mathnormal{r}+\mathnormal{z}+\mathnormal{j}(\mathnormal{t}+\mathnormal{z})+\mathnormal{m}(\mathnormal{t}-\mathnormal{z})\end{math}{ }and{ }take{ }\begin{math}\mathnormal{n} = \mathnormal{N}_{\mathnormal{z},\mathnormal{j}}\end{math},{ }\begin{math}\mathnormal{n}' = \mathnormal{n}+\mathnormal{t}+\mathnormal{z}\end{math}.{ }The{ }source{ }and{ }target{ }weights{ }satisfy
\begin{math}\lambda' = (\lambda_{\mathnormal{i}}+\mathnormal{a}_{\tau}-\mathnormal{b}_{\tau})_{\mathnormal{i} \leq \mathnormal{n}}\sqcup(\mathnormal{a}_{\tau})^{\mathnormal{n}'-\mathnormal{n}}\end{math}.
The{ }polynomial{ }partition{ }is{ }\begin{math}(\lambda_{\mathnormal{i}}-\mathnormal{b}_{\tau})_{\mathnormal{i} \leq \mathnormal{n}}\end{math}{ }with{ }possible{ }full{ }columns.{ }Thus{ }the{ }degree{ }\begin{math}\mathnormal{D}_{\mathnormal{z},\mathnormal{j}} \ll \mathnormal{f} \mathnormal{n}_{*} \mathnormal{b} \leq \mathnormal{C}_{\mathnormal{W}}\end{math},{ }\begin{math}\mathnormal{n}_{*} = 2\mathnormal{n}_{\mathnormal{m}}\end{math}.{ }Products{ }of{ }leading{ }minors{ }are{ }highest{ }vectors{ }by{ }triangular{ }invariance.{ }On{ }the{ }open{ }orbit{ }where{ }all{ }leading{ }minors{ }are{ }nonzero,{ }elimination{ }reduces{ }two{ }such{ }semi-invariants{ }with{ }the{ }same{ }character{ }to{ }proportional{ }functions.{ }Density{ }gives{ }the{ }same{ }multiplicity-one{ }identification{ }for{ }the{ }projected{ }polynomials.{ }In{ }Weyl{ }coordinates{ }the{ }matrix{ }is{ }the{ }integral{ }Schur{ }differential{ }\begin{math}\mathnormal{S}_{\kappa_{\mathnormal{z}}}(\partial)\end{math}{ }applied{ }at{ }zero{ }to{ }the{ }scaled{ }CM{ }Taylor{ }series{ }of{ }the{ }moved{ }finite{ }vacuum{ }\begin{math}\mathnormal{v}^{nn'}\mathnormal{F}_{\mathnormal{e}}\end{math}.{ }Homogeneity{ }gives{ }its{ }Taylor{ }scale{ }\begin{math}\mathnormal{c}^{\mathnormal{D}_{\mathnormal{z},\mathnormal{j}}}\end{math}.{ }For{ }\begin{math}\mathnormal{P}_{\mathnormal{l},\xi}(\mathnormal{Z}) = \mathnormal{l}(\mathnormal{S}_{\kappa_{\mathnormal{z}}}(\mathnormal{Z})\xi)\end{math},{ }the{ }compact{ }average{ }of{ }\begin{math}\rho(\mathnormal{x})\xi \mathnormal{L}\rho(\mathnormal{x}^{-1})\end{math}{ }commutes{ }with{ }the{ }representation{ }and{ }has{ }trace{ }\begin{math}\mathnormal{L}(\xi)\end{math},{ }hence{ }equals{ }\begin{math}\mathnormal{L}(\xi)\mathnormal{I}/\dim\rho\end{math}.

Together{ }the{ }resulting{ }normalized{ }arrow{ }has{ }factor{ }\begin{math}\mathnormal{C}_{\mathnormal{z},\mathnormal{j}} \mathnormal{I}_{\mathnormal{z},\mathnormal{j}+1,\mathnormal{m}}/\mathnormal{I}_{\mathnormal{z},\mathnormal{j},\mathnormal{m}}\end{math}{ }with{ }\begin{math}\mathnormal{C}_{\mathnormal{z},\mathnormal{j}}\end{math}{ }independent{ }of{ }\begin{math}\theta\end{math}{ }(the{ }target{ }index{ }is{ }fixed).{ }Multiply{ }these{ }ratios{ }over{ }\begin{math}\mathnormal{j}\end{math}.{ }The{ }terminal{ }measure{ }contributes{ }\begin{math}\mathnormal{I}_{0,\mathnormal{m},\mathnormal{m}}^{-1}\end{math}{ }and{ }the{ }initial{ }measure{ }\begin{math}\mathnormal{I}_{0,0,\mathnormal{m}}\end{math}.{ }Only{ }\begin{math}\mathnormal{I}_{1,\mathnormal{m},\mathnormal{m}}/\mathnormal{I}_{1,0,\mathnormal{m}}\end{math}{ }survives.{ }If{ }\begin{math}\beta\end{math}{ }is{ }the{ }above{ }real{ }contraction{ }of{ }the{ }transported{ }real{ }tensor{ }\begin{math}\mathcal{V}_{\mathnormal{m}}(\mathnormal{a})\end{math},{ }the{ }resulting{ }formula{ }is
\[
 \NumberedFormula{\alpha_{\mathnormal{a}} = \mathnormal{C}_{0}\beta(\mathcal{V}_{\mathnormal{m}}(\mathnormal{a}))\frac{\mathnormal{I}_{1,\mathnormal{m},\mathnormal{m}}}{\mathnormal{I}_{1,0,\mathnormal{m}}}\prod_{\mathnormal{z},\mathnormal{j}}\mathnormal{C}_{\mathnormal{z},\mathnormal{j}},
 \qquad
 [\mathnormal{K}_{\mathrm{full}}:\mathnormal{K}_{\theta}^{\mathrm{pr}}]\int\Delta_{\mathnormal{h},\mathnormal{v}} \mathnormal{T}_{\theta} \mathnormal{Q}_{\mathnormal{a}}\phi
 = \frac{\alpha_{\mathnormal{a}}}{\mathnormal{c}'_{\theta}}\mathcal{E}_{\theta}(\Delta_{\mathnormal{h},\mathnormal{v}},\phi).}\tag{D.54}
\]
Here{ }\begin{math}\mathcal{E}_{\theta}\end{math}{ }is{ }the{ }sum{ }of{ }the{ }two{ }composed{ }jet{ }products{ }paired{ }by{ }\begin{math}\mathnormal{B}_{\mathrm{end}}\end{math}{ }over{ }the{ }finite{ }tuples{ }and{ }definite{ }classes.{ }The{ }scalar{ }\begin{math}\mathnormal{c}'_{\theta}\end{math}{ }collects{ }the{ }square{ }denominators.{ }This{ }reduction{ }uses{ }the{ }exact{ }complementary-period{ }identity,{ }including{ }both{ }orientations,{ }and{ }the{ }integral{ }comparison{ }for{ }the{ }Weyl{ }metrics.{ }The{ }next{ }two{ }steps{ }compute{ }the{ }line{ }scalar{ }and{ }the{ }integral{ }transport{ }at{ }both{ }coefficient{ }readings.
\arithmeticsubsection{The two adjoints and the character on the added coordinate}
Inverting{ }\begin{math}\mathnormal{u}_{0}\end{math}{ }leaves{ }the{ }final{ }estimate{ }unchanged,{ }but{ }its
precise{ }expression{ }is{ }needed{ }in{ }the{ }adjoint{ }identities.{ }We{ }write{ }\begin{math}\mathnormal{c}\end{math}
for{ }conjugation{ }of{ }the{ }\emph{whole} idele.{ }Suppress{ }the{ }twist{ }in{ }\begin{math}\lambda = \lambda_{\theta}\end{math}.
Let{ }\begin{math}\mathnormal{A}\end{math}{ }be{ }the{ }split{ }half{ }carrying{ }the{ }modulus,{ }\begin{math}\alpha = \alpha_{\mathnormal{W}}\end{math},
\begin{math}\mathnormal{c}_{0} = \mathnormal{c}_{\mathrm{neg}}^{\epsilon'}\end{math}{ }with{ }\begin{math}\mathnormal{c}_{0} \mathnormal{c}(\mathnormal{c}_{0}) = -1\end{math},{ }and{ }set
\begin{displaymath}
 \mathnormal{l}_{0} = (1,\mathnormal{c}(\alpha)/\alpha),\qquad \mathnormal{d}_{0} = (1,\mathnormal{c}(\lambda)/\lambda),
 \qquad \mathnormal{l}_{0}\mathnormal{d}_{0} = (1,\mathnormal{u}_{0}),\qquad \mathnormal{u}_{0} = \frac{\mathnormal{c}(\lambda\alpha)}{\lambda\alpha}.
\end{displaymath}
Here{ }\begin{math}1\end{math}{ }in{ }a{ }pointed{ }pair{ }denotes{ }the{ }identity{ }at{ }infinity.{ }If
\begin{math}\mathnormal{x}_{-} = (1,\mathnormal{c}_{0})\mathnormal{x}_{+}\end{math}{ }is{ }the{ }old{ }line{ }point,{ }then
\begin{math}\mathnormal{x}_{+}\mathnormal{l}_{0} = \xi \mathnormal{c}(\mathnormal{x}_{-})\end{math}{ }with{ }\begin{math}\xi = (1,-\mathnormal{c}_{0}\alpha/\mathnormal{c}(\alpha))\end{math}.
The{ }following{ }calculation{ }keeps{ }track{ }both{ }of{ }the{ }rational{ }spaces
to{ }be{ }summed{ }and{ }of{ }the{ }chosen{ }integral{ }boxes.

\paragraph{The rational sum.}
Let{ }\begin{math}\mathnormal{J}_{-},\mathnormal{J}_{\mathnormal{S}}\end{math}{ }denote{ }the{ }rational{ }Hermitian{ }matrices{ }and{ }\begin{math}\mathnormal{D}_{-},\mathnormal{D}_{\mathnormal{S}}\end{math}
their{ }expressions{ }at{ }the{ }points.{ }Denote{ }conjugate{ }transpose{ }by{ }\begin{math}*\end{math}.
For{ }a{ }rational{ }column{ }\begin{math}\mathnormal{M}\end{math}{ }write{ }\begin{math}\mathnormal{X} = \mathnormal{x}_{\mathnormal{S}}^{-1}Mx_{-}\end{math}.{ }The{ }rational{ }row
\begin{math}\mathnormal{J}_{-}^{-1}\mathnormal{M}^{*}\mathnormal{J}_{\mathnormal{S}}\end{math}{ }has{ }coordinates
\begin{displaymath}
 \mathnormal{Y} = (\mathnormal{x}_{+}\mathnormal{l}_{0})^{-1}\mathnormal{x}_{-}\mathnormal{D}_{-} \mathnormal{X}^{*}\mathnormal{D}_{\mathnormal{S}}.
\end{displaymath}
In{ }fact{ }\begin{math}\mathnormal{x}_{-}^{*}\mathnormal{J}_{-}\mathnormal{x}_{-} = \mathnormal{D}_{-}\end{math}{ }and{ }\begin{math}\mathnormal{x}_{\mathnormal{S}}^{*}\mathnormal{J}_{\mathnormal{S}}\mathnormal{x}_{\mathnormal{S}} = \mathnormal{D}_{\mathnormal{S}}\end{math}.
Using{ }\begin{math}\mathnormal{D}_{\mathnormal{S}}^{2} = 1\end{math}{ }and{ }\begin{math}\mathnormal{D}_{-}^{2} = 1\end{math}{ }gives{ }\begin{math}\xi \mathnormal{D}_{\mathnormal{S}} \mathnormal{Y}^{*} \mathnormal{D}_{-} = \mathnormal{X}\end{math},
since{ }\begin{math}\xi \mathnormal{c}((\mathnormal{x}_{+}\mathnormal{l}_{0})^{-1}\mathnormal{x}_{-}) = 1\end{math}.{ }Thus{ }adjunction{ }is{ }a{ }bijection
of{ }the{ }two{ }rational{ }summation{ }problems.{ }At{ }the{ }finite{ }places
dividing{ }the{ }two{ }coordinates{ }by{ }\begin{math}\alpha\end{math}{ }replaces{ }\begin{math}\xi\end{math}{ }by
\begin{math}-\mathnormal{c}_{0}\end{math}.{ }For{ }the{ }scaled{ }character{ }\begin{math}\psi_{0}(\mathnormal{z}) = \psi_{\mathnormal{f}}(\jmath\alpha
\mathnormal{c}(\alpha)\mathnormal{z})\end{math}{ }the{ }equality{ }\begin{math}\mathnormal{c}(\jmath) = -\jmath\end{math}{ }implies
\begin{math}\psi_{0}(-\mathnormal{c}(\mathnormal{z})) = \psi_{0}(\mathnormal{z})\end{math},{ }by{ }invariance{ }of{ }trace.{ }Hence
\begin{math}\mathnormal{Y} \mapsto -\mathnormal{c}_{0}\mathnormal{Y}^{*}\end{math}{ }preserves{ }the{ }two{ }Heisenberg{ }pairings,{ }including
their{ }half{ }factors.{ }The{ }map{ }preserves{ }the{ }integral{ }box{ }since{ }\begin{math}\mathnormal{c}_{0}\end{math}
is{ }an{ }integral{ }unit.{ }This{ }also{ }checks{ }the{ }character{ }used{ }to{ }extend
the{ }box{ }at{ }dyadic{ }places.{ }At{ }infinity{ }put{ }\begin{math}\mathnormal{r}' = -\mathnormal{s}_{\mathnormal{i}}\epsilon'\end{math}{ }and
\begin{math}\zeta_{1}(\mathnormal{z}) = \bar{\mathnormal{z}},\ \zeta_{-1}(\mathnormal{z}) = \mathnormal{z}\end{math}.{ }Then
\begin{math}\zeta_{\mathnormal{r}'}(\mathnormal{r}'\bar{\mathnormal{z}}) = \mathnormal{r}'\zeta_{-\mathnormal{r}'}(\mathnormal{z})\end{math}{ }and
\begin{math}|\mathnormal{r}'\bar{\mathnormal{z}}|^{2} = |\mathnormal{z}|^{2}\end{math}.{ }The{ }signed{ }pairing{ }and{ }Gaussian{ }are{ }preserved,
and{ }there{ }is{ }no{ }coefficient{ }conjugation{ }on{ }\begin{math}\mathnormal{P}\end{math}.

To{ }normalize{ }the{ }rational{ }functional,{ }first{ }determine{ }its{ }support{ }in{ }a
position{ }polarization.{ }By{ }adelic{ }additive{ }duality,{ }invariance{ }under
rational{ }modulations{ }confines{ }the{ }support{ }to{ }rational{ }points.
It{ }also{ }excludes{ }derivatives{ }of{ }point{ }masses{ }at{ }the{ }infinite{ }places,
since{ }differentiating{ }the{ }modulations{ }supplies{ }a{ }spanning{ }family{ }of
linear{ }forms.{ }Rational{ }position{ }translations{ }then{ }make{ }all{ }the
coefficients{ }equal.{ }To{ }fix{ }the{ }absolute{ }value,{ }integrate{ }the{ }squared
theta{ }sum{ }of{ }a{ }Heisenberg{ }translate{ }over{ }a{ }fundamental{ }position{ }box
and{ }the{ }dual{ }modulation{ }box.{ }The{ }cross{ }terms{ }for{ }distinct{ }rational
positions{ }integrate{ }to{ }zero{ }by{ }orthogonality.{ }Unfolding{ }the{ }remaining
diagonal{ }terms{ }gives{ }the{ }squared{ }\begin{math}\mathnormal{L}^{2}\end{math}{ }norm{ }of{ }the{ }position{ }function.{ }The{ }adjoint{ }preserves{ }the
bicharacter{ }and{ }the{ }self-dual{ }measures.{ }The{ }proportionality{ }of{ }the
two{ }summations{ }on{ }the{ }unit{ }vacuum{ }thus{ }has{ }modulus{ }one,{ }in{ }agreement
with the rational splitting in [\bref{96}, \S\S18-19, \S41].

\paragraph{The scalar before summing residue rows.}
For{ }\begin{math}\mathnormal{T} = \mathnormal{g} \otimes \mathnormal{h}^{-\mathnormal{T}}\end{math}{ }the{ }exchanged{ }matrix,{ }up{ }to{ }the{ }ordering{ }of
coordinates,{ }is{ }\begin{math}\mathnormal{T}^{-\mathnormal{T}}\end{math}.{ }Changing{ }variables{ }in{ }the{ }integral{ }of
\begin{math}\rho(TX)\mathnormal{e}_{0}\end{math}{ }leaves{ }the{ }normalized{ }vacua{ }matched.{ }For{ }the{ }finite
intersection{ }frame{ }\begin{math}\mathnormal{D}\end{math},{ }multiplication{ }by{ }\begin{math}\mathnormal{T}\end{math}{ }sends
\begin{math}\mathnormal{L} \cap \mathnormal{T}^{-1}\mathnormal{L}\end{math}{ }onto{ }\begin{math}TL \cap \mathnormal{L}\end{math}.{ }Thus{ }\begin{math}TD\end{math}{ }is{ }an{ }inverse-action
frame.{ }Elementary{ }divisors{ }are{ }invariant{ }under{ }transposition.
Using{ }\begin{math}\chi_{\mathnormal{f}} = \Upsilon_{\mathnormal{f}}|\cdot|_{\mathnormal{f}}^{-1/2}\end{math}{ }and
\begin{math}|\det \mathnormal{T}|_{\mathnormal{f}} = 1\end{math},{ }the{ }new{ }finite{ }multiplier{ }divided{ }by{ }the{ }old{ }one{ }is
\begin{math}\Upsilon_{\mathnormal{f}}(\det \mathnormal{T})\end{math}.{ }At{ }infinity{ }Jacobi{ }gives
\begin{displaymath}
 \det\big((\mathnormal{T}^{-\mathnormal{T}})_{++}\big) = \det(\mathnormal{T}_{--})/\det \mathnormal{T}.
\end{displaymath}
Taking{ }the{ }complementary{ }sign{ }as{ }the{ }new{ }negative{ }sign{ }gives{ }the
old-to-new{ }ratio{ }\begin{math}\upsilon(\det \mathnormal{T})^{-1}\end{math}{ }after{ }the{ }finite{ }factor{ }is
included.{ }It{ }changes{ }the{ }characters{ }\begin{math}(1,\mathnormal{b}')\end{math}{ }to
\begin{math}(\mathnormal{b}_{*},\upsilon)\end{math},{ }\begin{math}\mathnormal{b}_{*} = (\mathnormal{b}')^{-1}\upsilon^{\mathnormal{N}_{\mathnormal{j}}}\end{math}.{ }Moving{ }\begin{math}\mathnormal{l}_{0}\end{math}
from{ }the{ }new{ }point{ }to{ }its{ }argument{ }contributes{ }\begin{math}\mathnormal{b}_{*}(\det \mathnormal{l}_{0})\end{math}{ }in
the{ }new-to-old{ }relation.{ }Changing{ }\begin{math}\mathnormal{b}_{*}\end{math}{ }to{ }\begin{math}\mathnormal{a}'\end{math}{ }in{ }the{ }opposite
direction{ }contributes{ }\begin{math}(\mathnormal{b}_{*}/\mathnormal{a}')(\det(1,\mathnormal{u}_{0}^{\mathnormal{j}+1}))\end{math}.
Both{ }scalars{ }are{ }independent{ }of{ }the{ }exterior{ }variable{ }\begin{math}\mathnormal{g}\end{math}.

For{ }an{ }integral{ }lift{ }\begin{math}\widetilde{\mathnormal{v}}\end{math}{ }of{ }a{ }column{ }residue,{ }the{ }old
translation{ }by{ }\begin{math}-\lambda^{-1}\widetilde{\mathnormal{v}}\end{math}{ }followed{ }by{ }the{ }line
action{ }of{ }\begin{math}\mathnormal{d}_{0}\end{math}{ }produces{ }the{ }support
\begin{math}\lambda^{-1}(\mathnormal{X}-\widetilde{\mathnormal{v}}) \in \mathcal{O}_{\mathnormal{A}}^{\mathnormal{N}_{\mathnormal{j}}}\end{math}.
In{ }the{ }other{ }polarization{ }the{ }translation{ }has{ }support{ }at{ }\begin{math}\mathnormal{c}(\mathnormal{A})\end{math}.
Identifying{ }that{ }half{ }with{ }the{ }dual{ }of{ }\begin{math}\mathnormal{A}\end{math}{ }gives{ }the{ }modulation
\begin{displaymath}
 \psi(yv) = \psi_{0}\big(\lambda^{-1}(-\mathnormal{c}(\mathnormal{c}_{0}))\,\widetilde{yv}\big)
\end{displaymath}
in{ }the{ }paired{ }local{ }coordinates.{ }This{ }is{ }independent{ }of{ }the{ }chosen
lifts.{ }The{ }annihilator{ }of{ }the{ }integral{ }box{ }is{ }the{ }integral{ }box,
and{ }the{ }coefficient{ }multiplying{ }\begin{math}\lambda^{-1}\end{math}{ }is{ }a{ }unit.{ }Thus{ }the
annihilator{ }in{ }the{ }residue{ }module{ }is{ }zero,{ }even{ }at{ }prime{ }powers.
The{ }old{ }residue{ }box{ }has{ }squared{ }norm{ }\begin{math}|\mathcal{R}|^{-\mathnormal{N}_{\mathnormal{j}}}\end{math}
relative{ }to{ }the{ }unit{ }box.{ }The{ }new{ }modulation{ }of{ }the{ }unit{ }box{ }has
norm{ }one.{ }Covariance{ }under{ }the{ }two{ }translations{ }therefore{ }fixes
\begin{math}|\mathnormal{f}_{\mathnormal{j}}|^{2} = |\mathcal{R}|^{-\mathnormal{N}_{\mathnormal{j}}}\end{math}{ }with{ }a{ }single{ }phase{ }for{ }every{ }\begin{math}\mathnormal{v}\end{math}.
Expansion{ }of{ }the{ }modulation{ }on{ }residue{ }rows{ }gives{ }(D.53).{ }Density
and{ }continuity{ }extend{ }this{ }calculation{ }from{ }the{ }finite{ }Fock{ }sums
to{ }Schwartz{ }tests.{ }A{ }fixed{ }line{ }theta{ }function{ }has{ }moderate{ }growth
by{ }the{ }lattice{ }Schwartz{ }bound,{ }so{ }multiplication{ }by{ }the{ }rapid{ }exterior
factor{ }preserves{ }integrability{ }in{ }the{ }two{ }seesaws.

\arithmeticsubsection{Integral point changes and the common edge denominator}
At{ }an{ }embedding{ }above{ }\begin{math}\ell \nmid \mathnormal{q}_{\theta}\end{math}{ }put
\begin{math}\mathcal{L}_{\mathnormal{J}} = \langle \mathnormal{T}(\mathnormal{x})\mathnormal{v}_{\mathrm{int}}:Jx\ \text{integral above }\ell\rangle\end{math}
over{ }the{ }valuation{ }ring,{ }with{ }\begin{math}\mathnormal{J} = \mathnormal{J}_{0} = \mathnormal{g}^{\mathnormal{b}_{1}}\end{math}.
The{ }edge{ }indicator{ }of{ }a{ }rectangular{ }residue{ }\begin{math}\mathnormal{S}_{\mathnormal{e}}\end{math}{ }is{ }a{ }sum{ }over
the{ }additive{ }dual{ }of{ }the{ }rectangle.{ }Each{ }dual{ }vector{ }has{ }a{ }lift
\begin{math}\mathnormal{x}_{\mathnormal{B}}\end{math}{ }with{ }\begin{math}\mathnormal{q}_{\theta} Jx_{\mathnormal{B}}\end{math}{ }integral{ }by{ }the{ }conductor{ }inclusion.
The{ }paired{ }character{ }is{ }a{ }root{ }of{ }unity.{ }Since
\begin{math}(\mathnormal{q}_{\theta} \mathnormal{J}) \subseteq \mathfrak{m}_{\theta}\end{math},{ }the{ }index
\begin{math}|\mathcal{R}|\end{math}{ }divides{ }\begin{math}(\mathnormal{q}_{\theta} \mathnormal{J})^{2\mathnormal{f}}\end{math}{ }by{ }the{ }tower{ }of{ }quotient
maps.{ }Consequently{ }\begin{math}\mathnormal{J}^{2fnn'}\mathnormal{F}_{\mathnormal{e}}^{\circ} \in \mathcal{L}_{\mathnormal{J}}\end{math}.
There{ }is{ }no{ }denominator{ }from{ }an{ }average{ }over{ }the{ }class{ }points{ }here.

The{ }rational{ }point{ }changes{ }can{ }be{ }made{ }simultaneously{ }at{ }the{ }finitely
many{ }places{ }over{ }\begin{math}\ell\end{math}.{ }On{ }skew-adjoint{ }matrices{ }the{ }Cayley{ }map
\begin{math}\mathnormal{X} \mapsto (1-\mathnormal{X})(1+\mathnormal{X})^{-1}\end{math}{ }identifies{ }open{ }sets{ }of{ }a{ }rational{ }vector
space{ }and{ }the{ }unitary{ }group,{ }with{ }inverse{ }of{ }the{ }same{ }form.{ }The{ }omitted
locus{ }at{ }each{ }place{ }can{ }be{ }avoided{ }by{ }a{ }norm-one{ }scalar{ }arbitrarily
near{ }\begin{math}1\end{math}{ }since{ }only{ }finitely{ }many{ }scalar{ }eigenvalues{ }are{ }forbidden.
Such{ }scalars{ }are{ }obtained{ }by{ }the{ }same{ }Cayley{ }map{ }on{ }the{ }skew{ }line.
Weak{ }approximation{ }in{ }the{ }vector{ }space{ }approximates{ }every{ }prescribed
inverse{ }point{ }to{ }its{ }open{ }integral{ }coset.{ }This{ }works{ }separately{ }on
the{ }two{ }groups.{ }Rational{ }covariance{ }transports{ }the{ }input{ }and{ }output
gauges{ }by{ }these{ }changes.{ }Once{ }the{ }points{ }are{ }integral,{ }both{ }the{ }Weyl
matrix{ }and{ }its{ }inverse{ }are{ }integral,{ }including{ }the{ }determinant{ }powers,
so{ }the{ }maximum{ }norms{ }are{ }unchanged.

At{ }these{ }representatives{ }the{ }two{ }local{ }lattices{ }in{ }the{ }vacuum
intersection{ }coincide{ }above{ }\begin{math}\ell\end{math}.{ }The{ }index,{ }its{ }normalizing
multiplier{ }and{ }the{ }algebraic{ }determinant{ }characters{ }are{ }units{ }at
the{ }reading,{ }by{ }the{ }intersection{ }and{ }ideal{ }formulas{ }of{ }the Weil torsion transformation law.
Representatives{ }for{ }the{ }intersection{ }quotient{ }can{ }be{ }taken{ }zero
above{ }\begin{math}\ell\end{math}.{ }The{ }remaining{ }translates{ }are{ }carried{ }by
\begin{math}\mathnormal{x} \mapsto hxg^{-1}\end{math},{ }which{ }preserves{ }\begin{math}Jx\end{math}{ }integral{ }at{ }\begin{math}\ell\end{math}.
This{ }proves{ }stability{ }of{ }\begin{math}\mathcal{L}_{\mathnormal{J}}\end{math}{ }under{ }the{ }finite{ }motion.
In{ }the{ }CM{ }product{ }expansion{ }take{ }the{ }frame{ }prime{ }to{ }\begin{math}\ell\end{math}.{ }The
marked{ }arguments{ }satisfy{ }\begin{math}\mathnormal{n}_{0}Jy_{\mathnormal{i}} \in \Lambda\end{math}{ }with{ }\begin{math}\ell \nmid \mathnormal{n}_{0}\end{math}.
The{ }isogeny{ }identity{ }and{ }the{ }integral{ }derivation{ }\begin{math}\mathnormal{d}\partial_{\mathnormal{z}}\end{math}{ }from
the{ }marked-germ{ }calculation{ }make
\begin{math}(\mathnormal{n}_{0}Jd)^{\mathnormal{a}}\partial_{\mathnormal{z}}^{\mathnormal{a}}\end{math}{ }integral{ }on{ }the{ }corresponding{ }germs{ }at{ }zero.
The{ }coefficients{ }of{ }the{ }linear{ }substitutions{ }are{ }integral{ }in{ }the
transported{ }frame.{ }Leibniz{ }distributes{ }a{ }derivative{ }of{ }total{ }degree
\begin{math}\mathnormal{D}\end{math}{ }with{ }integer{ }multinomial{ }coefficients{ }and{ }total{ }multiplier
\begin{math}(\mathnormal{n}_{0}Jd)^{\mathnormal{D}}\end{math}.{ }The{ }Schur{ }differential{ }is{ }a{ }sum{ }of{ }such{ }monomials{ }with
integer{ }coefficients.{ }In{ }particular{ }the{ }Taylor{ }factorials{ }have
already{ }cancelled.{ }We{ }obtain{ }the{ }simultaneous{ }gauge{ }inequality
\begin{displaymath}
 \big\|\mathnormal{J}^{2fnn'}(Jd)^{\mathnormal{D}_{\mathnormal{z},\mathnormal{j}}}\mathcal{J}_{\mathnormal{e}}(\mathnormal{g},\mathnormal{h})\big\|_{\ell}\leq1 .
\end{displaymath}
Here{ }\begin{math}\mathcal{J}_{\mathnormal{e}}\end{math}{ }is{ }the{ }normalized{ }arithmetic{ }jet,{ }after{ }extracting
the{ }complex{ }scalar{ }common{ }to{ }that{ }arrow.

For{ }clarity{ }the{ }terminal{ }factor{ }is{ }\begin{math}\mathnormal{F}_{\theta} = \mathnormal{u}_{0}\end{math}.{ }The{ }four{ }integral
factors{ }in{ }the{ }clearing{ }relation{ }are
\begin{displaymath}
 \mathnormal{q}_{\theta} JN_{1} \mathnormal{F}_{\theta}
 = (\mathnormal{q}_{\theta} \mathnormal{J}/\lambda_{\theta})\,\mathnormal{c}(\lambda_{\theta})\,
       (\mathnormal{N}_{1}\mathnormal{c}(\alpha_{\mathnormal{W}}))\,\alpha_{\mathnormal{W}}^{-1}.
\end{displaymath}
Conjugating{ }clears{ }its{ }inverse{ }at{ }the{ }same{ }time.{ }The{ }plus{ }point{ }is
\begin{math}\operatorname{diag}(\mathnormal{h},\mathnormal{F}_{\theta}^{\mathnormal{m}})\end{math},{ }so{ }contraction{ }draws{ }a{ }factor
of{ }\begin{math}(JN_{1})^{\mathnormal{m}|\mathnormal{s}_{\tau}|}\end{math}{ }at{ }most{ }per{ }embedding.{ }At{ }each{ }interior
vertex{ }a{ }level{ }change{ }acts{ }on{ }both{ }incident{ }arrows.{ }The{ }tuple
reindexing{ }contributes{ }the{ }reciprocal{ }of{ }their{ }two{ }characters.
At{ }the{ }common{ }terminal{ }vertex{ }the{ }change{ }is{ }\begin{math}(\mathnormal{k},\operatorname{diag}(\mathnormal{k},1))\end{math},
which{ }has{ }trivial{ }extra-line{ }character.{ }Thus{ }it{ }is{ }the{ }whole{ }bracket
that{ }descends.{ }Freeness{ }at{ }the{ }principal{ }levels{ }gives{ }unit{ }mass{ }in
the{ }index-normalized{ }sum{ }over{ }\begin{math}2\mathnormal{m}+1\end{math}{ }classes.{ }Each{ }bracket{ }term{ }is
a{ }root{ }of{ }unity{ }times{ }a{ }contraction{ }of{ }\begin{math}2\mathnormal{m}\end{math}{ }edges.{ }The{ }ultrametric
bound{ }therefore{ }needs{ }no{ }factor{ }for{ }the{ }number{ }of{ }representatives.
The{ }argument{ }applies{ }to{ }each{ }reading{ }with{ }precisely{ }the{ }same{ }\begin{math}\mathnormal{J}\end{math}
and{ }terminal{ }integer.
\arithmeticsubsection{Separation at the prescribed core level}

We{ }prove{ }separation{ }at{ }the{ }prescribed{ }finite{ }level.{ }Put
\begin{math}\mathnormal{G} = \mathnormal{U}(\mathnormal{Y}_{0}\perp\langle1\rangle)\end{math},{ }\begin{math}\mathnormal{H} = \mathnormal{U}(\mathnormal{Y}_{0})\end{math},{ }and{ }let{ }\begin{math}\iota\end{math}{ }embed{ }\begin{math}\mathnormal{H}\end{math}{ }as{ }the{ }stabilizer{ }of{ }the{ }unit{ }vector{ }\begin{math}\mathnormal{z}_{0}\end{math}{ }on{ }the{ }added{ }positive{ }line.{ }For{ }\begin{math}[\mathnormal{H}] = \mathnormal{H}(\mathnormal{F})\backslash \mathnormal{H}(\mathbb{A}_{\mathnormal{F}})\end{math}{ }the{ }required{ }separation{ }is
\begin{displaymath}
 \mathnormal{y} \in \mathcal{H}_{0},\quad \mathnormal{y}\neq0
 \quad \Longrightarrow \quad
 \int_{[\mathnormal{H}]}\overline{\mathnormal{y}(\mathnormal{h})}\mathnormal{u}(\iota(\mathnormal{h})\mathnormal{a}_{\infty})\,dh\neq0
\end{displaymath}
for{ }some{ }\begin{math}\mathnormal{u} \in \mathcal{H}_{\mathnormal{c}}\end{math}{ }and{ }real{ }translate{ }\begin{math}\mathnormal{a}_{\infty}\end{math}.{ }The{ }finite{ }level{ }of{ }\begin{math}\mathnormal{u}\end{math}{ }is{ }already{ }specified.{ }In{ }this{ }subsection{ }only,{ }\begin{math}\mathnormal{d} = [\mathnormal{F}:\mathbb{Q}]\end{math},{ }\begin{math}\mathnormal{N} = \mathnormal{r}+1\end{math}{ }is{ }the{ }dimension{ }of{ }the{ }core,{ }and{ }\begin{math}\mathnormal{Q}\end{math}{ }measures{ }the{ }logarithmic{ }cost{ }of{ }a{ }real{ }kernel.

\subsubsection*{Branching and a reproducing vector}

Write \begin{math}\mathnormal{y} = \mathnormal{t}(\mathnormal{w})\end{math} for a nonzero multiplicity map. At a real place denote the core and row discrete series by \begin{math}\pi\end{math} and \begin{math}\sigma\end{math}. In the decreasing merge of the two signed parameters, consecutive entries of one group must have opposite signs, and entries from different groups must have equal signs [\bref{45}, Definition 1]. The reflected core tail runs from index \begin{math}\mathnormal{r}\end{math} back to \begin{math}\kappa-1\end{math}. It alternates with positive endpoints by evenness of \begin{math}\mathnormal{m}\end{math}. The consecutive middle row entries \begin{math}\kappa/2-1-\mathnormal{i}\end{math} interleave the reflected core entries shifted by \begin{math}-1/2\end{math}, all positive, beginning with a row entry and ending with a core entry. The row tail starts positive and alternates. The
tails{ }stay{ }clear{ }of{ }the{ }middle{ }because{ }the{ }weights{ }have{ }two{ }different
large scales. We have now checked the sign conditions for [\bref{45},
Theorem{ }0.1].{ }The{ }branching{ }law{ }gives{ }one{ }isometric{ }copy
\begin{math}\mathnormal{j}:\sigma \to \pi|_{\mathnormal{H}}\end{math}.{ }Write{ }\begin{math}\mathnormal{P} = \mathnormal{j}^{*}\end{math}{ }and{ }take{ }inner{ }products{ }linear{ }in
the{ }second{ }argument.{ }Given{ }a{ }unit{ }vector{ }\begin{math}\mathnormal{v}\end{math}{ }with{ }\begin{math}Pv\neq0\end{math},{ }write{ }\begin{math}\mathnormal{k}_{\mathnormal{v}}(\mathnormal{g}) = \langle \mathnormal{v},\pi(\mathnormal{g})\mathnormal{v}\rangle\end{math}.{ }For{ }\begin{math}\mathnormal{k}_{\mathnormal{v}}|_{\mathnormal{H}}\end{math}{ }integrable,{ }the{ }formal-degree{ }matrix{ }units{ }give
\begin{displaymath}
 \int_{\mathnormal{H}}\overline{\mathnormal{k}_{\mathnormal{v}}(\mathnormal{h})}\langle \mathnormal{b},\sigma(\mathnormal{h})\mathnormal{c}\rangle\,dh
 = \mathnormal{d}_{\sigma}^{-1}\langle \mathnormal{b},Pv\rangle\langle Pv,\mathnormal{c}\rangle .
\end{displaymath}
To{ }verify{ }the{ }identity,{ }form{ }the{ }matrix{ }units{ }from{ }the{ }integrable{ }row
coefficients.{ }They{ }act{ }on{ }\begin{math}\mathnormal{j}\sigma\end{math}{ }and{ }vanish{ }on{ }its{ }orthogonal
complement{ }by{ }multiplicity{ }one.{ }It{ }suffices{ }to{ }calculate{ }on{ }translates
of{ }a{ }lowest{ }compact-type{ }vector.{ }The{ }integrable{ }majorant{ }then{ }allows
passage{ }to{ }the{ }closure.{ }Thus{ }\begin{math}Pv/\|Pv\|\end{math}{ }has{ }eigenvalue{ }\begin{math}\|Pv\|^{2}/\mathnormal{d}_{\sigma}\end{math}{ }for{ }convolution{ }by{ }\begin{math}\overline{\mathnormal{k}_{\mathnormal{v}}}\end{math}.

We{ }also{ }need{ }to{ }control{ }the{ }norm{ }of{ }the{ }row{ }multiplicity{ }map.{ }The
point{ }evaluation{ }bounds,{ }rapid{ }decay{ }on{ }the{ }finitely{ }many{ }Siegel{ }sets
[\bref{66}] and uniform boundedness give continuity from the smooth
model{ }into{ }\begin{math}\mathnormal{L}^{2}\end{math}.{ }Pull{ }back{ }the{ }inner{ }product{ }to{ }the{ }compact-finite
vectors.{ }Invariance{ }and{ }irreducibility{ }make{ }this{ }form{ }a{ }scalar
multiple{ }of{ }the{ }model{ }form.{ }Apply{ }this{ }argument{ }in{ }each{ }factor{ }and
polarize.{ }The{ }map{ }on{ }tensors{ }thus{ }extends{ }to{ }a{ }scalar{ }multiple{ }of{ }an
isometry{ }into{ }the{ }cuspidal{ }Hilbert{ }space.{ }In{ }particular,{ }for{ }the{ }product{ }\begin{math}\mathnormal{w}_{*}\end{math}{ }of{ }the{ }local{ }eigenvectors,{ }\begin{math}\mathnormal{f} = \mathnormal{t}(\mathnormal{w}_{*})\end{math}{ }is{ }nonzero.{ }The{ }product{ }kernel{ }\begin{math}\mathnormal{k}_{\infty}\end{math}{ }satisfies
\[
 \NumberedFormula{ \int_{\mathnormal{H}_{\infty}}\overline{\mathnormal{k}_{\infty}(\iota \mathnormal{h})}\mathnormal{f}(xh)\,dh
 = \mathnormal{c}_{\infty} \mathnormal{f}(\mathnormal{x}),\qquad \mathnormal{c}_{\infty} = \prod_{\mathnormal{v}}\|\mathnormal{P}_{\mathnormal{v}} \mathnormal{v}_{\mathnormal{v}}\|^{2}/\mathnormal{d}_{\sigma_{\mathnormal{v}}} > 0 .}\tag{D.55}
\]
The{ }identity{ }holds{ }first{ }in{ }the{ }Hilbert{ }space.{ }Continuity{ }of{ }the
bounded{ }smooth{ }form{ }and{ }\begin{math}\mathnormal{L}^{1}\end{math}{ }convergence{ }give{ }it{ }at{ }every{ }point.{ }To
choose{ }all{ }the{ }\begin{math}\mathnormal{v}_{\mathnormal{v}}\end{math}{ }we{ }need{ }a{ }bound{ }for{ }a{ }weighted{ }matrix
coefficient.

\subsubsection*{The transverse moment}

At{ }a{ }single{ }place{ }put{ }\begin{math}\mathnormal{T} = 8Nb^{2}\end{math},{ }\begin{math}\mathnormal{L} = \mathnormal{T}^{2}\end{math},{ }take{ }lowest-type{ }unit{ }vectors{ }\begin{math}\mathnormal{v}_{0},\mathnormal{u}_{0}\end{math},{ }and{ }write{ }\begin{math}\xi = ju_{0}\end{math},{ }\begin{math}\mathnormal{F}_{0}(\mathnormal{g}) = \langle\xi,\pi(\mathnormal{g})\mathnormal{v}_{0}\rangle\end{math}.{ }The{ }objective{ }is
\[
 \NumberedFormula{ \int_{\mathnormal{G}}\|\mathnormal{g}^{-1}\mathnormal{z}_{0}\|^{2}|\mathnormal{F}_{0}(\mathnormal{g})|^{2}\,dg \leq \mathnormal{T}^{8\mathnormal{N}}/\mathnormal{d}_{\pi} .}\tag{D.56}
\]
The{ }unweighted{ }integral{ }is{ }\begin{math}1/\mathnormal{d}_{\pi}\end{math}.{ }Mere{ }occurrence{ }of{ }the{ }row{ }type{ }gives{ }no{ }quantitative{ }bound{ }on{ }this{ }additional{ }moment.

To{ }prove{ }(D.56),{ }list{ }the{ }parameters{ }in{ }decreasing{ }order,
\begin{math}\lambda_{1},\ldots,\lambda_{\mathnormal{N}}\end{math}{ }for{ }the{ }core{ }and{ }\begin{math}\mu_{1},\ldots,\mu_{\mathnormal{N}-1}\end{math}
for{ }the{ }row.{ }Tensoring{ }the{ }smooth{ }core{ }with{ }the{ }dual{ }standard{ }module
gives{ }one{ }discrete-series{ }summand{ }of{ }parameter{ }\begin{math}\lambda-\mathnormal{e}_{\mathnormal{i}}\end{math}{ }for{ }each
regular shift. We explain the splitting before using it. In the Dolbeault tensor identity [\bref{78}, Proposition 3.6] the additional differential acts triangularly in a Borel filtration, with trivial nilradical action on the quotient lines. The regular quotients require the good-range concentration theorem [\bref{56}]. If \begin{math}\lambda_{\mathnormal{i}}-\lambda_{\mathnormal{i}+1} = 1\end{math}, the root is compact by the large opposite-sign gaps. Induction
through{ }the{ }rank-two{ }compact{ }Levi{ }gives{ }a{ }line{ }bundle{ }on{ }\begin{math}\mathbb{P}^{1}\end{math}
of{ }degree{ }\begin{math}-1\end{math}.{ }Both{ }cohomology{ }groups{ }vanish,{ }so{ }this{ }shift
contributes{ }nothing.{ }All{ }surviving{ }constituents{ }occur{ }in{ }one{ }degree.
Their{ }infinitesimal{ }characters{ }are{ }distinct,{ }hence{ }the{ }sum{ }splits.{ }For
the{ }continuity{ }of{ }the{ }projections{ }on{ }smooth{ }vectors{ }we{ }use
[\bref{13}]. The subsection on the corank-one Hilbert summand below derives the filtered tensor identity on Harish-Chandra modules and passes to smooth globalizations.

Let \begin{math}\mathnormal{p}_{\mathnormal{i}}\end{math} be these projections and \begin{math}\mathnormal{x}_{\mathnormal{l}}(\mathnormal{y}) = \mathnormal{y} \otimes \mathnormal{e}_{\mathnormal{l}}^{*}\end{math}. The invariant form on tuples is \begin{math}[\mathnormal{x},\mathnormal{y}] = \sum_{\mathnormal{l}}\epsilon_{\mathnormal{l}}\langle \mathnormal{x}_{\mathnormal{l}},\mathnormal{y}_{\mathnormal{l}}\rangle\end{math}, with the signs of the signature matrix. Casimir symmetry makes different summands orthogonal. On each summand a rescaled map \begin{math}\mathnormal{R}_{\mathnormal{i}}\end{math} to the unitary model gives \begin{math}[\mathnormal{x},\mathnormal{p}_{\mathnormal{i}}\mathnormal{y}] = \mathnormal{s}_{\mathnormal{i}}\langle \mathnormal{R}_{\mathnormal{i}}\mathnormal{x},\mathnormal{R}_{\mathnormal{i}}\mathnormal{y}\rangle\end{math}, \begin{math}\mathnormal{s}_{\mathnormal{i}} = \pm1\end{math}. The matrix \begin{math}\mathcal{E} = (\mathnormal{d}\pi(\mathnormal{e}_{ab}))\end{math} acts by \begin{math}\lambda_{\mathnormal{i}}+(\mathnormal{N}-1)/2\end{math} there, by expanding the total quadratic Casimir. For \begin{math}\mathnormal{u}_{\mathnormal{i}} = -\lambda_{\mathnormal{i}}+(\mathnormal{N}-1)/2\end{math} the Capelli comatrix \begin{math}\mathnormal{A}\end{math} of [\bref{72}] gives
\begin{displaymath}
 \mathnormal{p}_{\mathnormal{i}} = \frac{\mathnormal{A}(\mathnormal{u}_{\mathnormal{i}})}{\prod_{\mathnormal{j} \neq \mathnormal{i}}(\lambda_{\mathnormal{j}}-\lambda_{\mathnormal{i}})},\qquad
 \mathnormal{P}\big((\mathnormal{p}_{\mathnormal{i}} \mathnormal{x}_{\mathnormal{i}_{0}}(\mathnormal{y}))_{\mathnormal{i}_{0}}\big) = \gamma_{\mathnormal{i}} Py,\qquad
 \gamma_{\mathnormal{i}} = \frac{\prod_{\mathnormal{j}}(\mu_{\mathnormal{j}}-\lambda_{\mathnormal{i}}+1/2)}
                 {\prod_{\mathnormal{j} \neq \mathnormal{i}}(\lambda_{\mathnormal{j}}-\lambda_{\mathnormal{i}})} .
\end{displaymath}
Indeed{ }\begin{math}\mathnormal{A}(\mathnormal{u})(\mathcal{E}+(\mathnormal{u}-\mathnormal{N}+1)\mathnormal{I})\end{math}{ }has{ }scalar{ }polynomial{ }\begin{math}\prod_{\mathnormal{j}}(\mathnormal{u}-\mathnormal{u}_{\mathnormal{j}})\end{math}.{ }Divide{ }on{ }each{ }surviving{ }summand{ }by{ }its{ }own{ }linear{ }factor{ }before{ }evaluating.{ }Deleting{ }the{ }positive{ }coordinate{ }\begin{math}\mathnormal{i}_{0}\end{math}{ }of{ }\begin{math}\mathnormal{z}_{0}\end{math}{ }lowers{ }the{ }rank{ }by{ }one,{ }giving{ }the{ }half-unit{ }shift{ }in{ }the{ }diagonal{ }minor{ }after{ }applying{ }\begin{math}\mathnormal{P}\end{math}.{ }All{ }original{ }factors{ }remain{ }in{ }the{ }denominator,{ }including{ }singular{ }shifts.

The derived-vector norm bound{ }gives{ }the{ }derived-word{ }projection{ }bound,{ }bounding{ }words{ }of{ }length{ }\begin{math}\mathnormal{l} \leq \mathnormal{N}+2\end{math}{ }on{ }\begin{math}\mathnormal{v}_{0}\end{math}{ }by{ }\begin{math}\mathnormal{L}^{\mathnormal{l}}\end{math}{ }times{ }the{ }product{ }of{ }Frobenius{ }norms.{ }The{ }signed{ }minors{ }therefore{ }cost{ }at{ }most{ }\begin{math}(\mathnormal{N}-1)!(\mathnormal{b}^{2}+\mathnormal{N}+\mathnormal{L})^{\mathnormal{N}-1} \leq \mathnormal{T}^{4\mathnormal{N}}\end{math}.{ }Since{ }differences{ }of{ }distinct{ }parameters{ }in{ }one{ }list{ }are{ }nonzero{ }integers,
\begin{math}\|\mathnormal{R}_{\mathnormal{i}} \mathnormal{x}_{\mathnormal{l}}(\mathnormal{v}_{0})\|^{2} \leq \mathnormal{T}^{4\mathnormal{N}}\end{math}{ }and{ }\begin{math}|\gamma_{\mathnormal{i}}|\leq \mathnormal{T}^{\mathnormal{N}}\end{math}.
Choose{ }smooth{ }\begin{math}\eta\end{math}{ }with{ }\begin{math}\langle\eta,\xi\rangle = 1\end{math}{ }and{ }put{ }\begin{math}\mathnormal{b}_{\mathnormal{i}} = \mathnormal{Q}_{\mathnormal{i}}\mathnormal{R}_{\mathnormal{i}} \mathnormal{x}_{\mathnormal{i}_{0}}(\eta)\end{math},{ }where{ }\begin{math}\mathnormal{Q}_{\mathnormal{i}}\end{math}{ }is{ }the{ }image{ }in{ }\begin{math}\pi_{\mathnormal{i}}|_{\mathnormal{H}}\end{math}{ }of{ }the{ }row{ }projection{ }for{ }\begin{math}\mathnormal{u}_{0}\end{math}.{ }Integrating{ }the{ }invariant{ }form{ }against{ }that{ }matrix{ }unit{ }gives
\begin{math}\langle\xi,(\mathnormal{p}_{\mathnormal{i}} \mathnormal{y})_{\mathnormal{i}_{0}}\rangle = \mathnormal{s}_{\mathnormal{i}}\langle \mathnormal{b}_{\mathnormal{i}},\mathnormal{R}_{\mathnormal{i}} \mathnormal{y}\rangle\end{math}.
Taking{ }\begin{math}\mathnormal{y} = \mathnormal{x}_{\mathnormal{i}_{0}}(\eta)\end{math}{ }yields{ }\begin{math}\mathnormal{s}_{\mathnormal{i}}\|\mathnormal{b}_{\mathnormal{i}}\|^{2} = \gamma_{\mathnormal{i}}\end{math}.{ }Consequently
\begin{displaymath}
 (\mathnormal{g}^{-1})_{li_{0}}\mathnormal{F}_{0}(\mathnormal{g}) = \sum_{\mathnormal{i}} \mathnormal{s}_{\mathnormal{i}}\langle \mathnormal{b}_{\mathnormal{i}},\pi_{\mathnormal{i}}(\mathnormal{g})\mathnormal{R}_{\mathnormal{i}}\mathnormal{x}_{\mathnormal{l}}(\mathnormal{v}_{0})\rangle .
\end{displaymath}
Schur orthogonality costs \begin{math}\mathnormal{T}^{5\mathnormal{N}}/\mathnormal{d}_{\pi_{\mathnormal{i}}}\end{math} per summand. In the formal degree product [\bref{6}], only \begin{math}\mathnormal{N}-1\end{math} factors change, with ratios at most two. Thus \begin{math}\mathnormal{d}_{\pi}/\mathnormal{d}_{\pi_{\mathnormal{i}}}\leq2^{\mathnormal{N}-1}\end{math}. Cauchy-Schwarz in \begin{math}\mathnormal{i}\end{math} and summation in \begin{math}\mathnormal{l}\end{math} give at most \begin{math}\mathnormal{N}^{3}\mathnormal{T}^{6\mathnormal{N}}/\mathnormal{d}_{\pi}\end{math}, proving the stated moment under these inputs.

\subsubsection*{One translate for reproduction, decay and variation}

The{ }left{ }\begin{math}\mathnormal{H}\end{math}-invariant{ }set{ }\begin{math}\|\mathnormal{g}^{-1}\mathnormal{z}_{0}\|^{2}\leq2\mathnormal{T}^{8\mathnormal{N}}\end{math}{ }carries{ }at{ }least{ }half{ }the{ }square{ }integral.{ }Every{ }represented{ }coset{ }has{ }a{ }representative{ }of{ }Frobenius{ }norm{ }at{ }most{ }\begin{math}\mathnormal{R}_{0} = (\mathnormal{N}+4\mathnormal{T}^{8\mathnormal{N}})^{1/2}\end{math}.{ }Indeed,{ }for{ }a{ }norm-one{ }Hermitian{ }vector{ }with{ }positive{ }and{ }negative{ }lengths{ }\begin{math}\mathnormal{a}_{+},\mathnormal{a}_{-}\end{math},{ }rotate{ }the{ }positive{ }direction{ }and{ }use{ }the{ }two{ }by{ }two{ }block{ }with{ }diagonal{ }\begin{math}\mathnormal{a}_{+}\end{math}{ }and{ }off-diagonal{ }\begin{math}\mathnormal{a}_{-}\end{math}.{ }This{ }preserves{ }the{ }form{ }since{ }\begin{math}\mathnormal{a}_{+}^{2}-\mathnormal{a}_{-}^{2} = 1\end{math}.{ }Each{ }fibre{ }integral{ }is{ }\begin{math}\|\mathnormal{P}\pi(\mathnormal{g})\mathnormal{v}_{0}\|^{2}/\mathnormal{d}_{\sigma}\end{math}.{ }The{ }ball{ }\begin{math}\mathnormal{B}_{\mathnormal{H}}(1/4)\end{math}{ }about{ }the{ }identity{ }times{ }each{ }short{ }representative{ }lies{ }in{ }the{ }Frobenius{ }ball{ }\begin{math}\mathnormal{G}(2\mathnormal{R}_{0})\end{math}{ }about{ }zero.{ }Quotient{ }integration{ }therefore{ }supplies{ }\begin{math}\mathnormal{g}_{*}\end{math}{ }of{ }norm{ }at{ }most{ }\begin{math}\mathnormal{R}_{0}\end{math}{ }with
\begin{displaymath}
 \mathnormal{c} = \frac{\|\mathnormal{P}\pi(\mathnormal{g}_{*})\mathnormal{v}_{0}\|^{2}}{\mathnormal{d}_{\sigma}}
 \geq \frac{\operatorname{vol}\mathnormal{B}_{\mathnormal{H}}(1/4)}{4\mathnormal{d}_{\pi}\operatorname{vol}\mathnormal{G}(2\mathnormal{R}_{0})}
 \geq\operatorname{vol}\mathnormal{B}_{\mathnormal{H}}(1/4)\exp(-\mathnormal{O}(\mathnormal{N}^{3}\log \mathnormal{T})).
\end{displaymath}
For{ }the{ }last{ }inequality{ }use{ }\begin{math}\mathnormal{d}_{\pi}\operatorname{vol}\mathnormal{B}_{\mathnormal{G}}(1/(4\mathnormal{L}))\leq4\end{math}{ }by{ }the{ }derived-word{ }projection{ }bound{ }along{ }the{ }logarithm{ }and{ }Schur{ }orthogonality.{ }Packing{ }a{ }matrix{ }ball{ }of{ }radius{ }\begin{math}\mathnormal{R}\end{math}{ }by{ }points{ }separated{ }by{ }\begin{math}\delta/\mathnormal{R}\end{math}{ }gives{ }the{ }volume{ }factor{ }\begin{math}(1+2\mathnormal{R}^{2}/\delta)^{2\mathnormal{N}^{2}}\end{math}{ }of{ }the{ }volume-compression{ }lower{ }bound{ }just{ }displayed,{ }since{ }\begin{math}\|\mathnormal{g}^{-1}\|_{\mathnormal{F}} = \|\mathnormal{g}\|_{\mathnormal{F}}\end{math}.

Use{ }\begin{math}\mathnormal{v} = \pi(\mathnormal{g}_{*})\mathnormal{v}_{0}\end{math}.{ }From{ }the matrix-coefficient Gaussian decay bound{ }with{ }the{ }stated{ }gaps,{ }\begin{math}|\mathnormal{k}_{\mathnormal{v}}(\mathnormal{g})|\leq \mathnormal{M}_{0}\|\mathnormal{g}\|_{\mathnormal{F}}^{-\mathnormal{D}_{0}}\end{math},{ }where{ }\begin{math}\mathnormal{D}_{0} = 40\mathnormal{N}^{2}\end{math}{ }and{ }\begin{math}\log \mathnormal{M}_{0} = \mathnormal{O}(\mathnormal{N}^{3}\log \mathnormal{T})\end{math}.{ }For{ }\begin{math}\ell = \|gz_{0}\|\end{math}{ }choose{ }the{ }same{ }two{ }by{ }two{ }construction{ }to{ }write{ }\begin{math}\mathnormal{g} = \mathnormal{b}_{gz_{0}}\mathnormal{h}_{1}\end{math}.{ }After{ }translating{ }\begin{math}\mathnormal{h}_{1}\end{math}{ }away,{ }\begin{math}\mathnormal{X} = \mathnormal{b}_{gz_{0}}\mathnormal{h}\end{math}{ }satisfies{ }\begin{math}\|\mathnormal{X}\|_{\mathnormal{F}} \geq \ell\end{math}{ }and{ }\begin{math}\|\mathnormal{h}\|_{\mathnormal{F}} \leq \sqrt{\mathnormal{N}+2}\,\ell\|\mathnormal{X}\|_{\mathnormal{F}}\end{math}.{ }With{ }\begin{math}\mathnormal{u} = 4(\mathnormal{N}-1)^{2}+1\end{math}{ }the{ }integral{ }is{ }bounded{ }by
\begin{displaymath}
 \mathnormal{M}_{0}(\mathnormal{N}+2)^{\mathnormal{u}/2}\ell^{-\mathnormal{D}_{0}+2\mathnormal{u}}\int_{\mathnormal{H}}\|\mathnormal{h}\|_{\mathnormal{F}}^{-\mathnormal{u}}\,dh .
\end{displaymath}
Dyadic{ }shells{ }in{ }the{ }volume-compression{ }lower{ }bound{ }just{ }displayed{ }bound{ }the{ }integral{ }by{ }\begin{math}2\cdot33^{2(\mathnormal{N}-1)^{2}}\operatorname{vol}\mathnormal{B}_{\mathnormal{H}}(1/4)\end{math}.{ }A{ }unit{ }Lie{ }direction{ }has{ }second{ }derivative{ }bounded{ }by{ }\begin{math}\mathnormal{L}^{2}\|\mathnormal{g}_{*}\|_{\mathnormal{F}}^{4}\end{math}{ }in{ }the{ }translated{ }coefficient.{ }Taylor's{ }inequality{ }at{ }step{ }\begin{math}\|\mathnormal{h}\|_{\mathnormal{F}}^{-\mathnormal{D}_{0}/2}\end{math}{ }therefore{ }gives{ }integrable{ }first{ }variation{ }with{ }decay{ }exponent{ }\begin{math}\mathnormal{D}_{0}/2\end{math}.{ }Dividing{ }both{ }bounds{ }by{ }\begin{math}\mathnormal{c}\end{math}{ }and{ }multiplying{ }over{ }places{ }gives,{ }with{ }\begin{math}\mathnormal{Q} = \mathnormal{O}(dN^{4}\log \mathnormal{b})\end{math},
\begin{displaymath}
 \int_{\mathnormal{H}_{\infty}}|\mathnormal{k}_{\infty}(\mathnormal{g}\iota \mathnormal{h})|\,dh
 \leq \mathnormal{e}^{\mathnormal{Q}}\mathnormal{c}_{\infty}\prod_{\mathnormal{v}}\|\mathnormal{g}_{\mathnormal{v}}\mathnormal{z}_{0}\|^{-2\mathnormal{N}-5},\qquad
 \operatorname{Lip}(\mathnormal{f}) \leq \mathnormal{e}^{\mathnormal{Q}}\|\mathnormal{f}\|_{\infty} .
\end{displaymath}
The{ }second{ }inequality{ }moves{ }the{ }translation{ }in{ }(D.55){ }to{ }the{ }kernel.{ }This{ }common{ }normalization{ }is{ }essential{ }for{ }the{ }finite{ }depth{ }comparison.

\subsubsection*{Finding a point where distinct translates separate}

Let{ }\begin{math}\Lambda\end{math}{ }be{ }the{ }transported{ }self-dual{ }row{ }lattice{ }at{ }\begin{math}\mathnormal{x}\end{math},{ }with{ }real{ }norms{ }transported{ }by{ }\begin{math}\mathnormal{x}_{\mathnormal{v}}^{-1}\end{math}.{ }For{ }rank{ }\begin{math}\mathnormal{j}\end{math}{ }put
\begin{math}\operatorname{sz}(\mathnormal{D}) = (2^{dj}|\Delta_{\mathnormal{E}}|^{-\mathnormal{j}/2}\operatorname{covol}\mathnormal{D})^{1/(2dj)}\end{math}.
Write{ }\begin{math}\mathnormal{l}\end{math}{ }for{ }the{ }least{ }sublattice{ }size.{ }If{ }\begin{math}0 \neq \mathnormal{y} \in \mathfrak{a}\Lambda\end{math}{ }and{ }\begin{math}\Lambda \cap Ey = \mathfrak{c} \mathnormal{y}\end{math},{ }saturation{ }and{ }splitting{ }imply{ }\begin{math}1 \in \mathfrak{a}\mathfrak{c}\end{math}.{ }Hence
\begin{displaymath}
 \prod_{\mathnormal{v}}\|\mathnormal{y}\|_{\mathnormal{v}} =\operatorname{sz}(\mathfrak{c} \mathnormal{y})^{\mathnormal{d}}
             (\operatorname{Nm}\mathfrak{c})^{-1/2}
 \geq \mathnormal{l}^{\mathnormal{d}}\sqrt{\operatorname{Nm}\mathfrak{a}}.
\end{displaymath}

If \begin{math}\mathnormal{l} < \mathnormal{s}\leq1/2\end{math}, the Harder-Narasimhan steps [\bref{21}] of successive sizes below \begin{math}1/2\end{math} are isotropic. Indeed,
suppose{ }the{ }pairing{ }were{ }nonzero{ }on{ }a{ }step{ }with{ }largest{ }quotient{ }size
\begin{math}\mathnormal{u}\end{math}.{ }Integrality{ }would{ }give{ }a{ }nonzero{ }map{ }to{ }the{ }Hermitian{ }dual{ }whose
singular{ }values{ }have{ }geometric{ }mean{ }at{ }least{ }\begin{math}\mathnormal{u}^{-2} > 1\end{math}.{ }The{ }signature
involution{ }is{ }an{ }isometry,{ }which{ }rules{ }this{ }out.{ }There{ }are{ }at{ }most{ }\begin{math}\mathnormal{m}\end{math}{ }such{ }sizes{ }by{ }the{ }negative{ }index.{ }Appending{ }\begin{math}1/2\end{math}{ }gives{ }consecutive{ }ratios{ }of{ }product{ }\begin{math}2\mathnormal{l}\end{math},{ }so{ }some{ }step{ }\begin{math}\mathnormal{R}\end{math}{ }has{ }largest{ }quotient{ }size{ }\begin{math}\mathnormal{u}\end{math}{ }and{ }next{ }size{ }\begin{math}\mathnormal{v}\end{math}{ }with{ }\begin{math}\mathnormal{u}/\mathnormal{v} \leq \rho = (2\mathnormal{l})^{1/\mathnormal{m}}\end{math}{ }and{ }\begin{math}\mathnormal{u}^{2} \leq \rho/4\end{math}.

For{ }lattices{ }of{ }ranks{ }\begin{math}\mathnormal{a}_{1},\mathnormal{a}_{2}\end{math}{ }with{ }source{ }minimum{ }size{ }\begin{math}\mathnormal{v}\end{math}{ }and{ }target{ }maximum{ }quotient{ }size{ }\begin{math}\mathnormal{u}\end{math},{ }the{ }integral{ }homomorphism{ }lattice{ }has{ }covering{ }radius{ }at{ }most
\begin{math}\mathnormal{a}_{1}\mathnormal{a}_{2}\sqrt{\mathnormal{d}}\,\operatorname{rd}(\mathnormal{E})\mathnormal{u}/(2\mathnormal{v})\end{math}. Its Euclidean dual is twice the adjoint reverse homomorphism lattice twisted by the inverse different. Comparing determinants on the quotient by the kernel and applying arithmetic and geometric means gives dual minimum at least \begin{math}2\sqrt{\mathnormal{d}}\,\mathnormal{v}/(\mathnormal{u}\operatorname{rd}(\mathnormal{E}))\end{math}. Apply [\bref{7}, Theorem 2.2] in dimension \begin{math}2da_{1}\mathnormal{a}_{2}\end{math}.

Put{ }\begin{math}\mathnormal{P}_{0} = \Lambda \cap (ER)^{\perp}\end{math}{ }and{ }\begin{math}\mathnormal{j} =\operatorname{rank}\mathnormal{R}\end{math}.{ }The{ }first{ }radical{ }layer{ }uses{ }maps{ }\begin{math}\mathnormal{P}_{0}/\mathnormal{R} \to \mathnormal{R}\end{math}{ }lifted{ }by{ }\begin{math}\mathnormal{D}-\mathnormal{D}^{\dagger}\end{math}{ }with{ }norm{ }factor{ }\begin{math}\sqrt2\end{math}.{ }The{ }center{ }uses{ }\begin{math}\Lambda/\mathnormal{P}_{0} \simeq \mathnormal{R}^{*} \to \mathnormal{R}\end{math},{ }approximating{ }half{ }a{ }skew{ }map{ }before{ }subtracting{ }the{ }adjoint.{ }The{ }two{ }radii{ }are{ }thus{ }at{ }most{ }\begin{math}\mathnormal{r}^{2}\sqrt{\mathnormal{d}}\,\operatorname{rd}(\mathnormal{E})\rho\end{math}{ }times{ }\begin{math}1/(8\sqrt2)\end{math}{ }and{ }\begin{math}1/16\end{math},{ }using{ }\begin{math}\mathnormal{j}(\mathnormal{r}-2\mathnormal{j}) \leq \mathnormal{r}^{2}/8\end{math}{ }and{ }\begin{math}\mathnormal{j} \leq \mathnormal{r}/2\end{math}.{ }Scale{ }the{ }first{ }layer{ }by{ }\begin{math}2\mathnormal{g}\end{math}{ }and{ }the{ }center{ }by{ }\begin{math}\mathnormal{g}\end{math},{ }correcting{ }the{ }central{ }half-commutator{ }before{ }the{ }second{ }approximation.{ }The{ }exponential{ }of{ }the{ }integral{ }part{ }is{ }\begin{math}1+2gY+gZ+2\mathnormal{g}^{2}\mathnormal{Y}^{2}\end{math},{ }so{ }it{ }preserves{ }the{ }principal{ }level{ }even{ }above{ }two.{ }Rational{ }approximation{ }in{ }the{ }finite{ }radical{ }followed{ }by{ }this{ }real{ }reduction{ }bounds{ }the{ }sum{ }of{ }the{ }placewise{ }errors{ }by{ }\begin{math}\mathnormal{A}\rho\end{math},{ }\begin{math}\mathnormal{A} = \mathnormal{r}^{2}dg\operatorname{rd}(\mathnormal{E})\end{math}.{ }Averaging{ }\begin{math}\mathnormal{f}(\mathnormal{x})-\mathnormal{f}(nx)\end{math}{ }over{ }the{ }radical{ }quotient{ }annihilates{ }the{ }second{ }term{ }by{ }cuspidality{ }and{ }gives{ }\begin{math}|\mathnormal{f}(\mathnormal{x})|\leq \mathnormal{e}^{\mathnormal{Q}}\|\mathnormal{f}\|_{\infty} \mathnormal{A}(2\mathnormal{s})^{1/\mathnormal{m}}\end{math}.

Take{ }\begin{math}\mathnormal{s} = (2\mathnormal{e}^{\mathnormal{Q}}\mathnormal{A})^{-\mathnormal{m}}/2\end{math},{ }\begin{math}\mathfrak{m} = \mathfrak{M}^{\mathnormal{b}_{1}}\end{math}{ }and{ }a{ }point{ }with{ }\begin{math}|\mathnormal{f}(\mathnormal{x})| > \|\mathnormal{f}\|_{\infty}/2\end{math}.{ }Then{ }\begin{math}\mathnormal{l} \geq \mathnormal{s}\end{math}.{ }Adding{ }the{ }orthogonal{ }line{ }gives{ }a{ }product{ }length{ }lower{ }bound{ }\begin{math}\mathnormal{R}_{\mathnormal{c}} = \mathnormal{s}^{\mathnormal{d}}\sqrt{\operatorname{Nm}\mathfrak{m}}\end{math}{ }on{ }the{ }nonzero{ }vectors{ }of{ }the{ }transported{ }core{ }lattice{ }times{ }\begin{math}\mathfrak{m}\end{math}.{ }Since{ }\begin{math}\log\operatorname{Nm}\mathfrak{m} = db_{1}\log \mathnormal{g}\end{math}{ }and{ }\begin{math}\mathnormal{b}_{1} \asymp \mathnormal{b}\end{math},{ }the{ }cost{ }\begin{math}\mathnormal{Q}+(6\mathnormal{N}+9)\mathnormal{d}+\mathnormal{d}\log(1/\mathnormal{s}) = \mathnormal{O}(\mathnormal{d}^{2}mr^{4}\log \mathnormal{b})\end{math}{ }is{ }absorbed.{ }Thus{ }\begin{math}\mathnormal{R}_{\mathnormal{c}}\geq2\mathnormal{e}^{\mathnormal{Q}+(6\mathnormal{N}+9)\mathnormal{d}}\end{math}{ }as{ }in{ }this{ }truncation-radius{ }choice.

\subsubsection*{The global pairing}

Periodize{ }the{ }seed{ }\begin{math}1_{\mathnormal{K}_{\mathnormal{C}}}(\mathnormal{g}_{\mathnormal{f}})\langle \mathnormal{v}_{*},\pi_{\infty}(\mathnormal{g}_{\infty})\mathnormal{v}_{0}\rangle\end{math}{ }at{ }\begin{math}\iota(\mathnormal{x})^{-1}\gamma \mathnormal{g}\end{math}{ }over{ }\begin{math}\gamma \in \mathnormal{G}(\mathnormal{F})\end{math},{ }where{ }\begin{math}\mathnormal{v}_{*} = \pi_{\infty}(\mathnormal{g}_{*})\mathnormal{v}_{0}\end{math}.{ }For{ }fixed{ }finite{ }support{ }the{ }contributing{ }set{ }is{ }a{ }coset{ }of{ }a{ }discrete{ }subgroup.{ }Packing{ }as{ }in{ }the{ }volume-compression{ }lower{ }bound{ }just{ }displayed{ }gives{ }growth{ }of{ }order{ }at{ }most{ }\begin{math}4\mathnormal{N}^{2}\end{math}{ }per{ }real{ }radius,{ }dominated{ }by{ }the{ }decay{ }\begin{math}40\mathnormal{N}^{2}\end{math}.{ }This{ }yields{ }a{ }bounded,{ }locally{ }normally{ }convergent{ }series.{ }Unfolding{ }a{ }proper{ }constant{ }term{ }leaves{ }a{ }real{ }radical{ }integral{ }of{ }a{ }translated{ }discrete-series{ }Schwartz{ }coefficient,{ }zero{ }by [\bref{43}, \bref{94}].{ }The{ }right{ }formal-degree{ }projector{ }fixes{ }the{ }series{ }because{ }it{ }fixes{ }\begin{math}\mathnormal{v}_{0}\end{math}.{ }Under{ }the{ }smooth{ }multiplicity-space{ }correspondence,{ }local{ }Sobolev{ }evaluation{ }therefore{ }realizes{ }it{ }as{ }\begin{math}\mathnormal{T}_{\mathnormal{c}}(\mathnormal{v}_{0})\end{math}{ }at{ }level{ }\begin{math}\mathnormal{K}_{\mathnormal{C}}\end{math}.{ }Translating{ }by{ }\begin{math}\mathnormal{g}_{*}\end{math}{ }gives{ }\begin{math}\mathnormal{P}_{\mathnormal{x}} = \mathnormal{T}_{\mathnormal{c}}(\mathnormal{v}_{*})\end{math}{ }with{ }kernel{ }\begin{math}\mathnormal{k}_{\infty}\end{math}.

Unfold{ }\begin{math}\int_{[\mathnormal{H}]}\overline{\mathnormal{P}_{\mathnormal{x}}(\iota \mathnormal{h})}\mathnormal{f}(\mathnormal{h})\,dh\end{math}{ }by{ }the{ }cosets{ }\begin{math}\gamma\iota \mathnormal{H}(\mathnormal{F})\end{math}.{ }Each{ }nonempty{ }finite{ }fibre{ }has{ }volume{ }\begin{math}\operatorname{vol}\mathnormal{K}'\end{math},{ }\begin{math}\mathnormal{K}' = \iota^{-1}\mathnormal{K}_{\mathnormal{C}}\end{math}.{ }Adjoint{ }inversion{ }gives{ }congruences{ }modulo{ }both{ }\begin{math}\mathfrak{m}\end{math}{ }and{ }its{ }conjugate,{ }hence{ }the{ }bottom{ }principal{ }level.{ }The{ }identity{ }coset{ }contributes{ }\begin{math}\operatorname{vol}(\mathnormal{K}')\mathnormal{c}_{\infty} \mathnormal{f}(\mathnormal{x})\end{math}.{ }The{ }others{ }give{ }distinct{ }nonzero{ }lattice{ }differences{ }\begin{math}\mathnormal{y} = \gamma \mathnormal{z}_{0}-\mathnormal{z}_{0}\end{math}{ }in{ }the{ }ideal{ }multiple{ }above.{ }Since{ }\begin{math}\|\gamma \mathnormal{z}_{0}\|_{\mathnormal{v}}\geq1\end{math}{ }in{ }the{ }transported{ }norms,{ }it{ }is{ }at{ }least{ }\begin{math}(1+\|\mathnormal{y}\|_{\mathnormal{v}})/3\end{math}.

In{ }the{ }box{ }\begin{math}2^{\mathnormal{j}_{\mathnormal{v}}}\leq1+\|\mathnormal{y}\|_{\mathnormal{v}} < 2^{\mathnormal{j}_{\mathnormal{v}}+1}\end{math}{ }put{ }\begin{math}\mathnormal{D}_{\mathnormal{j}} = \prod_{\mathnormal{v}}2^{\mathnormal{j}_{\mathnormal{v}}+1}\end{math}.{ }Scale
the{ }box{ }into{ }the{ }unit{ }ball{ }for{ }the{ }maximum{ }norm.{ }Distinct{ }vectors{ }are
then{ }at{ }distance{ }at{ }least{ }\begin{math}\mathnormal{D}_{\mathnormal{j}}^{-1/\mathnormal{d}}\end{math}{ }from{ }one{ }another.{ }Packing
disjoint{ }balls{ }of{ }half{ }this{ }radius{ }gives{ }at{ }most{ }\begin{math}3^{2Nd}\mathnormal{D}_{\mathnormal{j}}^{2\mathnormal{N}}\end{math}
points.{ }Extracting{ }one{ }factor{ }\begin{math}\mathnormal{R}_{\mathnormal{c}}^{-1}\end{math}{ }from{ }the{ }product{ }decay{ }and{ }summing{ }the{ }remaining{ }geometric{ }series{ }bounds{ }the{ }tail{ }divided{ }by{ }\begin{math}\operatorname{vol}(\mathnormal{K}')\mathnormal{c}_{\infty}\|\mathnormal{f}\|_{\infty}\end{math}{ }by
\begin{displaymath}
 \frac{\mathnormal{e}^{\mathnormal{Q}}}{\mathnormal{R}_{\mathnormal{c}}}
 \left(3^{4\mathnormal{N}+5}2^{2\mathnormal{N}}\frac{16}{15}\right)^{\mathnormal{d}}
 \leq \frac{\mathnormal{e}^{\mathnormal{Q}+(6\mathnormal{N}+9)\mathnormal{d}}}{\mathnormal{R}_{\mathnormal{c}}} \leq \tfrac{1}{2} .
\end{displaymath}
This{ }proves{ }absolute{ }convergence{ }and{ }strict{ }nonvanishing.{ }The{ }pairing{ }is{ }a{ }bounded{ }functional{ }on{ }the{ }row{ }Hilbert{ }tensor,{ }nonzero{ }at{ }\begin{math}\mathnormal{w}_{*}\end{math}.{ }Translates{ }of{ }the{ }prescribed{ }\begin{math}\mathnormal{w}\end{math}{ }span{ }a{ }dense{ }subspace{ }by{ }irreducibility.{ }Moving{ }a{ }successful{ }translate{ }back{ }to{ }the{ }core{ }and{ }conjugating{ }gives{ }the{ }required{ }period.{ }This{ }reduction{ }keeps{ }the{ }original{ }finite{ }level.{ }It{ }relies{ }on{ }the{ }smooth{ }model,{ }shifted{ }discrete-series{ }splitting{ }and{ }quantitative{ }lowest-type{ }estimates{ }specified{ }above.
\arithmeticsubsection{The corank-one Hilbert summand and the tensor projections}

We{ }justify{ }the{ }representation-theoretic{ }step{ }of{ }the{ }corank-one{ }branching{ }and{ }derived-word{ }bounds{ }at
one{ }real{ }place.{ }The{ }argument{ }uses{ }cohomological{ }induction{ }on
Harish-Chandra{ }modules,{ }followed{ }by{ }smooth{ }globalization.{ }This{ }order
allows{ }the{ }finite{ }filtration{ }to{ }be{ }handled{ }by{ }ordinary{ }exact{ }sequences.
Let{ }\begin{math}\mathnormal{G} = \mathnormal{U}(\mathnormal{p},\mathnormal{q})\end{math},{ }\begin{math}\mathnormal{K} = \mathnormal{U}(\mathnormal{p}) \times \mathnormal{U}(\mathnormal{q})\end{math},{ }\begin{math}\mathnormal{N} = \mathnormal{p}+\mathnormal{q}\end{math},{ }and
\begin{math}\mathnormal{H} = \mathnormal{U}(\mathnormal{p}-1,\mathnormal{q})\end{math}{ }fixing{ }the{ }positive{ }coordinate{ }\begin{math}\mathnormal{z} = \mathnormal{e}_{\mathnormal{i}_{0}}\end{math}.

\paragraph{The occurrence in the restriction.}
Use{ }\begin{math}\mathnormal{a}_{\mathnormal{i}}\end{math}{ }for{ }the{ }original{ }row{ }entries,{ }with{ }their{ }one-step{ }extension
to{ }\begin{math}\mathnormal{i} = \mathnormal{r}\end{math}{ }as{ }in{ }the{ }rank-one{ }branching{ }calculation.{ }The{ }core{ }entries{ }are{ }\begin{math}-\mathnormal{a}_{\mathnormal{i}}-1/2\end{math},
\begin{math}0 \leq \mathnormal{i} \leq \mathnormal{r}\end{math},{ }and{ }the{ }row{ }entries{ }are{ }\begin{math}\mathnormal{a}_{\mathnormal{i}}\end{math},{ }\begin{math}0 \leq \mathnormal{i} < \mathnormal{r}\end{math}.
The{ }two{ }parity{ }lattices{ }differ{ }by{ }a{ }half,{ }so{ }a{ }merge{ }has{ }no{ }ties.
Put{ }\begin{math}\mathnormal{A} = \kappa/2-1\end{math}.{ }In{ }the{ }middle{ }the{ }row{ }entries{ }run{ }through
\begin{math}\mathnormal{A},\mathnormal{A}-1,\ldots,-\mathnormal{A}\end{math}.{ }In{ }reverse{ }original{ }order{ }the{ }middle{ }core{ }entries
run{ }through{ }\begin{math}\mathnormal{A}-1/2,\mathnormal{A}-3/2,\ldots,-\mathnormal{A}-1/2\end{math}.{ }Thus{ }these{ }entries{ }alternate
between{ }groups,{ }all{ }with{ }positive{ }sign.{ }The{ }two{ }tails{ }lie{ }on{ }opposite
sides{ }of{ }this{ }whole{ }interval{ }since{ }the{ }smaller{ }rounded{ }large{ }weight
dominates{ }both{ }the{ }middle{ }width{ }and{ }all{ }the{ }\begin{math}\mathnormal{O}(mr^{8})\end{math}{ }displacements.
The{ }core{ }tail{ }comes{ }first{ }in{ }reverse{ }order{ }and{ }has{ }\begin{math}\mathnormal{m}+1\end{math}{ }signs,
alternating{ }with{ }both{ }endpoints{ }positive{ }as{ }\begin{math}\mathnormal{m}\end{math}{ }is{ }even.{ }The{ }final
row{ }tail{ }starts{ }positive{ }and{ }alternates.{ }At{ }each{ }join{ }the{ }group
changes{ }while{ }the{ }sign{ }stays{ }positive.{ }Inside{ }either{ }tail{ }the{ }group
is{ }unchanged{ }while{ }the{ }sign{ }changes.{ }These{ }are{ }exactly{ }the{ }eight
allowed{ }ordered{ }pairs{ }in{ }He's{ }Definition{ }1 [\bref{45}].{ }The{ }integers{ }\begin{math}\mathnormal{p},\mathnormal{q}\end{math}
are{ }the{ }ambient{ }sign{ }counts,{ }and{ }deleting{ }the{ }additional{ }positive
sign{ }gives{ }the{ }counts{ }\begin{math}\mathnormal{p}-1,\mathnormal{q}\end{math}.{ }By [\bref{45}, { }Theorem{ }0.1] the{ }row{ }series
\begin{math}\sigma\end{math}{ }occurs{ }once{ }in{ }the{ }discrete{ }part{ }of{ }the{ }Hilbert{ }restriction
of{ }the{ }core{ }series{ }\begin{math}\pi\end{math}.{ }Thus{ }there{ }is{ }an{ }isometric{ }intertwiner
\begin{math}\mathnormal{j}:\sigma \to \pi|_{\mathnormal{H}}\end{math}{ }unique{ }up{ }to{ }a{ }scalar{ }of{ }modulus{ }one.
Its{ }adjoint{ }\begin{math}\mathnormal{P}\end{math}{ }carries{ }\begin{math}\mathnormal{G}\end{math}-smooth{ }vectors{ }to{ }\begin{math}\mathnormal{H}\end{math}-smooth{ }vectors
by{ }differentiating{ }the{ }bounded{ }intertwining{ }identity.

\paragraph{Deriving the tensor identity.}
Reindex{ }the{ }ambient{ }parameter{ }as{ }\begin{math}\lambda_{1} > \cdots > \lambda_{\mathnormal{N}}\end{math},
retaining{ }its{ }signs.{ }In{ }\begin{math}\mathfrak{g} = \mathfrak{gl}_{\mathnormal{N}}(\mathbf{C})\end{math}
take{ }the{ }diagonal{ }compact{ }Cartan{ }and{ }the{ }upper{ }triangular{ }Borel
\begin{math}\mathfrak{b} = \mathfrak{t}+\mathfrak{n}\end{math}.{ }The{ }Cartan{ }involution{ }acts
on{ }each{ }root{ }space{ }by{ }the{ }product{ }of{ }its{ }two{ }signs.{ }Thus{ }this{ }Borel
is{ }stable{ }and{ }\begin{math}\mathnormal{S} = \dim(\mathfrak{n} \cap \mathfrak{k}) =
\binom{\mathnormal{p}}{2}+\binom{\mathnormal{q}}{2}\end{math}.{ }Write
\begin{math}\rho_{\mathnormal{i}} = (\mathnormal{N}+1)/2-\mathnormal{i}\end{math}{ }and{ }\begin{math}\nu = \lambda-\rho\end{math}.
The{ }parameter{ }lattice{ }makes{ }\begin{math}\nu\end{math}{ }integral,{ }a{ }character{ }of{ }the
diagonal{ }torus.{ }Use{ }the{ }normalization{ }in{ }which{ }the{ }algebraic
induction{ }from{ }the{ }opposite{ }Borel{ }\begin{math}\overline{\mathfrak{b}}\end{math}{ }starts
with{ }\begin{math}\mathbf{C}_{\nu} \otimes \bigwedge^{\mathrm{top}}\mathfrak{n}\end{math},
of{ }weight{ }\begin{math}\nu+2\rho\end{math}.{ }The{ }induced{ }lowest-weight{ }module{ }therefore
has{ }infinitesimal{ }character{ }\begin{math}\nu+\rho = \lambda\end{math}.
By{ }Knapp-Vogan [\bref{56}, { }Theorems{ }5.35, { }5.99, { }8.2{ }and{ }Chapter{ }XI, \S8],{ }the{ }derived{ }Bernstein{ }functors{ }applied{ }to{ }this{ }module{ }give
zero{ }outside{ }degree{ }\begin{math}\mathnormal{S}\end{math}{ }and{ }the{ }Harish-Chandra{ }module{ }of{ }\begin{math}\pi\end{math}
in{ }degree{ }\begin{math}\mathnormal{S}\end{math}.{ }Indeed{ }the{ }inducing{ }torus{ }module{ }is{ }irreducible
and{ }admissible,{ }and{ }the{ }good-range{ }tests{ }are{ }precisely
\begin{math}\lambda_{\mathnormal{i}}-\lambda_{\mathnormal{j}} > 0\end{math}{ }for{ }all{ }\begin{math}\mathnormal{i} < \mathnormal{j}\end{math}.

For{ }\begin{math}\mathnormal{D} = (\mathbf{C}^{\mathnormal{N}})^{*}\end{math}{ }the{ }coproduct{ }gives{ }the{ }tensor{ }identity
already{ }before{ }taking{ }derived{ }functors.{ }If{ }\begin{math}\mathnormal{B}\end{math}{ }is{ }the{ }inducing{ }line
including{ }the{ }top{ }exterior{ }power,{ }the{ }map{ }is
\begin{displaymath}
 \mathnormal{U}(\mathfrak{g})\otimes_{\mathnormal{U}(\overline{\mathfrak{b}})}(\mathnormal{B} \otimes \mathnormal{D})
 \longrightarrow
 \bigl(\mathnormal{U}(\mathfrak{g})\otimes_{\mathnormal{U}(\overline{\mathfrak{b}})}\mathnormal{B}\bigr)
 \otimes \mathnormal{D},\qquad
 \mathnormal{a} \otimes (\mathnormal{b} \otimes \mathnormal{v})\longmapsto
 \sum_{(\mathnormal{a})}(\mathnormal{a}_{(1)} \otimes \mathnormal{b}) \otimes \mathnormal{a}_{(2)}\mathnormal{v} .
\end{displaymath}
For{ }a{ }Lie{ }generator{ }the{ }coproduct{ }is{ }\begin{math}\mathnormal{X}\otimes1+1 \otimes \mathnormal{X}\end{math},
proving{ }compatibility{ }with{ }the{ }balancing{ }relations{ }and{ }diagonal
action.{ }Filter{ }by{ }the{ }degree{ }of{ }the{ }complementary{ }nilpotent{ }part{ }in
the{ }Poincar\'e-Birkhoff-Witt{ }basis.{ }The{ }induced{ }map{ }on{ }every{ }grade
is{ }the{ }identity,{ }proving{ }bijectivity{ }by{ }induction{ }on{ }degree.{ }For
the{ }Bernstein{ }functor,{ }left{ }adjunction{ }to{ }restriction{ }and{ }the{ }duality
of{ }\begin{math}\mathnormal{D}\end{math}{ }with{ }\begin{math}\mathnormal{D}^{\vee}\end{math}{ }move{ }the{ }tensor{ }factor{ }through{ }the{ }functor:
both{ }sides{ }represent{ }the{ }maps{ }from{ }the{ }original{ }module{ }to{ }the
restriction{ }of{ }the{ }test{ }module{ }tensored{ }by{ }\begin{math}\mathnormal{D}^{\vee}\end{math}.{ }Tensoring
preserves{ }projectives{ }since{ }its{ }right{ }adjoint{ }is{ }exact.{ }Applying
this{ }identity{ }to{ }a{ }projective{ }resolution{ }proves{ }it{ }for{ }every{ }derived
degree.{ }This{ }is{ }the{ }algebraic{ }form{ }of{ }the{ }tensor{ }operation{ }computed
in{ }Dolbeault{ }coordinates{ }in [\bref{78}, { }Proposition{ }3.6{ }and{ }(14)].
There{ }the{ }extra{ }term{ }in{ }the{ }differential{ }is{ }the{ }nilradical{ }action
on{ }\begin{math}\mathnormal{D}\end{math}.{ }With{ }the{ }upper{ }Borel{ }its{ }highest{ }weight{ }is{ }\begin{math}-\mathnormal{e}_{\mathnormal{N}}\end{math},{ }and
\begin{math}\lambda,\lambda-\mathnormal{e}_{\mathnormal{N}}\end{math}{ }are{ }both{ }regular{ }as{ }required{ }by{ }condition
(C){ }for{ }that{ }extremal{ }translation.

In{ }the{ }opposite{ }Borel{ }model{ }the{ }increasing{ }flag{ }on{ }\begin{math}\mathnormal{D}\end{math}{ }is{ }spanned{ }by
\begin{math}\mathnormal{e}_{1}^{*},\ldots,\mathnormal{e}_{\mathnormal{i}}^{*}\end{math}{ }at{ }step{ }\begin{math}\mathnormal{i}\end{math},{ }since
\begin{math}\mathnormal{e}_{ab}\mathnormal{e}_{\mathnormal{l}}^{*} = -\delta_{al}\mathnormal{e}_{\mathnormal{b}}^{*}\end{math}{ }and{ }\begin{math}\mathnormal{a} > \mathnormal{b}\end{math}{ }for{ }a{ }lowering{ }matrix.
Thus{ }the{ }successive{ }quotients{ }have{ }weights{ }\begin{math}-\mathnormal{e}_{\mathnormal{i}}\end{math}{ }and{ }trivial
nilradical{ }action.{ }Enveloping-algebra{ }induction{ }is{ }exact{ }by{ }the
same{ }free{ }basis.{ }Each{ }quotient{ }after{ }induction{ }is{ }the{ }one{ }just
analyzed{ }with{ }parameter{ }\begin{math}\lambda-\mathnormal{e}_{\mathnormal{i}}\end{math}.

There{ }are{ }precisely{ }two{ }possibilities.{ }If{ }the{ }shift{ }is{ }strictly
decreasing{ }the{ }same{ }good-range{ }argument{ }gives{ }the{ }single{ }discrete
series{ }\begin{math}\pi_{\mathnormal{i}}\end{math}{ }in{ }degree{ }\begin{math}\mathnormal{S}\end{math}.{ }Otherwise{ }\begin{math}\mathnormal{i} < \mathnormal{N}\end{math}{ }and
\begin{math}\lambda_{\mathnormal{i}}-\lambda_{\mathnormal{i}+1} = 1\end{math}{ }by{ }integrality.{ }The{ }two{ }signs{ }coincide
since{ }the{ }opposite-sign{ }gap{ }is{ }at{ }least{ }\begin{math}\mathnormal{r}^{8} > 1\end{math}.{ }In{ }the{ }Levi
obtained{ }by{ }retaining{ }just{ }this{ }simple{ }root{ }the{ }only{ }nontrivial
derived{ }factor{ }is{ }compact{ }of{ }type{ }\begin{math}SU(2)\end{math}.{ }The{ }outer{ }half-sum{ }pairs
to{ }zero{ }with{ }\begin{math}\mathnormal{e}_{\mathnormal{i}}-\mathnormal{e}_{\mathnormal{i}+1}\end{math}{ }by{ }reflection{ }invariance.{ }The{ }inner
infinitesimal{ }character{ }thus{ }has{ }pairing{ }zero{ }on{ }that{ }root.
Every{ }irreducible{ }compact{ }rank-one{ }type{ }of{ }highest{ }weight{ }\begin{math}\mathnormal{n}\geq0\end{math}
has{ }infinitesimal{ }pairing{ }of{ }absolute{ }value{ }\begin{math}\mathnormal{n}+1\end{math},{ }so{ }no{ }such{ }type
can{ }occur{ }in{ }any{ }degree.{ }Equivalently{ }the{ }inner{ }inducing{ }degree
is{ }\begin{math}-1\end{math},{ }and{ }\begin{math}\mathnormal{H}^{0}(\mathbf{P}^{1},\mathcal{O}(-1)) = 0\end{math}{ }by{ }negativity,
while{ }\begin{math}\mathnormal{H}^{1}\end{math}{ }is{ }dual{ }to{ }that{ }same{ }zero{ }space.{ }Induction{ }in{ }stages
[\bref{56}, { }Corollary{ }11.86] then{ }vanishes{ }throughout{ }for{ }this{ }quotient.

The{ }long{ }exact{ }sequences{ }consequently{ }reduce{ }to{ }short{ }exact
sequences{ }in{ }degree{ }\begin{math}\mathnormal{S}\end{math}.{ }The{ }Casimir{ }on{ }each{ }nonzero{ }quotient{ }has
scalar{ }\begin{math}\|\lambda\|^{2}-\|\rho\|^{2}+1-2\lambda_{\mathnormal{i}}\end{math}.
These{ }scalars{ }are{ }pairwise{ }distinct.{ }The{ }product{ }of{ }the{ }corresponding
linear{ }factors{ }annihilates{ }the{ }filtered{ }module,{ }because{ }each{ }factor
drops{ }the{ }corresponding{ }filtration{ }step.{ }It{ }follows{ }by{ }polynomial
interpolation{ }that{ }the{ }module{ }itself{ }is{ }the{ }direct{ }sum{ }of{ }precisely
these{ }\begin{math}\pi_{\mathnormal{i}}\end{math}{ }on{ }compact-finite{ }vectors.{ }Tensoring{ }a{ }smooth{ }unitary
model{ }by{ }\begin{math}\mathnormal{D}\end{math}{ }gives{ }a{ }smooth{ }Fr\'echet{ }representation{ }of{ }moderate
growth,{ }admissible{ }since{ }tensoring{ }any{ }compact{ }type{ }with{ }the{ }fixed
dual{ }has{ }finite{ }length.{ }It{ }has{ }finite{ }length{ }by{ }the{ }filtration{ }just
proved.{ }Casselman-Wallach{ }globalization{ }as{ }proved{ }in [\bref{13}, { }Theorem
10.6{ }and{ }Proposition{ }11.2] extends{ }the{ }isomorphisms{ }and{ }their
inverses{ }to{ }continuous{ }maps{ }of{ }the{ }smooth{ }models.{ }Their{ }compositions
are{ }the{ }identity{ }by{ }density.{ }No{ }Hilbert{ }boundedness{ }of{ }the{ }tensor
projections{ }is{ }needed.

\paragraph{Projection, minor and norm.}
Let{ }\begin{math}\mathcal{E} = (\mathnormal{d}\pi(\mathnormal{e}_{ab}))_{ab}\end{math}.{ }Expanding{ }the{ }tensor{ }Casimir
using{ }the{ }dual{ }matrix{ }action{ }gives{ }\begin{math}\mathnormal{C}_{\pi} \mathnormal{I}+NI-2\mathcal{E}\end{math}.
Hence{ }on{ }the{ }summand{ }indexed{ }by{ }\begin{math}\mathnormal{i}\end{math},{ }\begin{math}\mathcal{E}\end{math}{ }has{ }eigenvalue
\begin{math}\lambda_{\mathnormal{i}}+(\mathnormal{N}-1)/2\end{math}.{ }One{ }can{ }recover{ }the{ }projection{ }without{ }a
choice{ }of{ }eigenvectors.{ }Denote{ }by{ }\begin{math}\mathnormal{Q}_{\mathnormal{N}}(\mathnormal{u})\end{math}{ }the{ }column{ }determinant
of{ }the{ }matrix{ }whose{ }\begin{math}\mathnormal{j}\end{math}th{ }column{ }is{ }that{ }of
\begin{math}\mathcal{E}+(\mathnormal{u}-\mathnormal{j}+1)\mathnormal{I}\end{math}.{ }The{ }antisymmetrizer{ }identity
[\bref{72}, { }Proposition{ }2.7, { }proof{ }(4)] under{ }the{ }evaluation
\begin{math}\mathnormal{T}(\mathnormal{u}) \mapsto \mathnormal{I}+\mathcal{E}/\mathnormal{u}\end{math}{ }allows{ }an{ }arbitrary{ }ordered{ }list
of{ }columns.{ }Clearing{ }denominators{ }gives{ }zero{ }when{ }a{ }column{ }repeats,
and{ }the{ }signed{ }determinant{ }when{ }the{ }list{ }is{ }a{ }permutation.
Order{ }the{ }columns{ }other{ }than{ }\begin{math}\mathnormal{a}\end{math}{ }increasingly,{ }insert{ }column{ }\begin{math}\mathnormal{b}\end{math}
last,{ }and{ }expand{ }according{ }to{ }its{ }row{ }\begin{math}\mathnormal{l}\end{math}.{ }Multiplication{ }by
\begin{math}(-1)^{\mathnormal{N}-\mathnormal{a}}\end{math}{ }changes{ }the{ }last-row{ }expansion{ }sign{ }to{ }\begin{math}(-1)^{\mathnormal{a}+\mathnormal{l}}\end{math}.
This{ }proves{ }the{ }comatrix{ }identity
\begin{displaymath}
 \mathnormal{A}(\mathnormal{u})(\mathcal{E}+(\mathnormal{u}-\mathnormal{N}+1)\mathnormal{I}) = \mathnormal{Q}_{\mathnormal{N}}(\mathnormal{u})\mathnormal{I}
\end{displaymath}
with{ }minor{ }\begin{math}(\mathnormal{a},\mathnormal{l})\end{math}{ }deleting{ }row{ }\begin{math}\mathnormal{l}\end{math}{ }and{ }column{ }\begin{math}\mathnormal{a}\end{math}{ }and{ }starting
the{ }consecutive{ }shifts{ }anew{ }at{ }\begin{math}\mathnormal{u}\end{math}.

On{ }a{ }highest-weight{ }test{ }vector{ }of{ }weight{ }\begin{math}\lambda-\rho\end{math}{ }the{ }largest
displaced{ }column{ }of{ }any{ }nonidentity{ }term{ }is{ }a{ }raising{ }operator,
so{ }the{ }Harish-Chandra{ }polynomial{ }is
\begin{math}\prod_{\mathnormal{k}}(\mathnormal{u}+\lambda_{\mathnormal{k}}-(\mathnormal{N}-1)/2)\end{math}.{ }On{ }summand{ }\begin{math}\mathnormal{i}\end{math}{ }divide{ }by{ }its
own{ }linear{ }factor{ }before{ }specializing{ }at{ }\begin{math}\mathnormal{u}_{\mathnormal{i}} = -\lambda_{\mathnormal{i}}+(\mathnormal{N}-1)/2\end{math}.
Thus{ }\begin{math}\mathnormal{p}_{\mathnormal{i}} = \mathnormal{A}(\mathnormal{u}_{\mathnormal{i}})/\prod_{\mathnormal{k} \neq \mathnormal{i}}(\lambda_{\mathnormal{k}}-\lambda_{\mathnormal{i}})\end{math},{ }retaining
even{ }the{ }indices{ }whose{ }translated{ }modules{ }vanished.{ }For{ }the{ }diagonal
minor{ }deleting{ }\begin{math}\mathnormal{z}\end{math},{ }application{ }of{ }\begin{math}\mathnormal{P}\end{math}{ }replaces{ }\begin{math}\mathnormal{Q}_{\mathnormal{N}}\end{math}{ }by{ }the
rank-\begin{math}\mathnormal{N}-1\end{math}{ }polynomial{ }for{ }\begin{math}\mu\end{math}.{ }The{ }numerator{ }at{ }\begin{math}\mathnormal{u}_{\mathnormal{i}}\end{math}{ }becomes
\begin{math}\prod_{\mathnormal{j}}(\mu_{\mathnormal{j}}-\lambda_{\mathnormal{i}}+1/2)\end{math},{ }completing{ }the{ }corank-one{ }Cauchy{ }determinant{ }identity.

For{ }\begin{math}\mathnormal{B} = \mathnormal{b}^{2}\end{math},{ }\begin{math}\mathnormal{T} = 8NB\end{math}{ }and{ }\begin{math}\mathnormal{L} = \mathnormal{T}^{2}\end{math},{ }the{ }Casimir{ }identity{ }of{ }the derived-vector norm bound
bounds{ }a{ }derivative{ }on{ }words{ }of{ }length{ }\begin{math}\mathnormal{j} \leq \mathnormal{N}+2\end{math}{ }by
\begin{math}\sqrt{3\mathnormal{N}}(2\mathnormal{B}+\mathnormal{N}+1+\mathnormal{j})\|\mathnormal{X}\|_{\mathnormal{F}} \leq \mathnormal{L}\|\mathnormal{X}\|_{\mathnormal{F}}\end{math}.
Each{ }minor{ }has{ }at{ }most{ }\begin{math}(\mathnormal{N}-1)!\end{math}{ }terms{ }with{ }scalar{ }shifts{ }of
size{ }at{ }most{ }\begin{math}\mathnormal{B}+\mathnormal{N}\end{math}.{ }Expanding{ }scalar{ }and{ }derived{ }factors{ }gives
\begin{math}(\mathnormal{N}-1)!(\mathnormal{B}+\mathnormal{N}+\mathnormal{L})^{\mathnormal{N}-1} \leq \mathnormal{T}^{4\mathnormal{N}}\end{math}.
The{ }denominator{ }is{ }a{ }nonzero{ }integer,{ }while{ }the{ }rank-\begin{math}\mathnormal{N}-1\end{math}
numerator{ }is{ }bounded{ }by{ }\begin{math}(2\mathnormal{B}+1)^{\mathnormal{N}-1} \leq \mathnormal{T}^{\mathnormal{N}}\end{math}.
The{ }invariant{ }form{ }is{ }nondegenerate{ }on{ }each{ }summand{ }by{ }symmetry
of{ }the{ }total{ }Casimir{ }and{ }distinct{ }real{ }eigenvalues.{ }Schur's{ }lemma
therefore{ }gives{ }orthogonality{ }of{ }the{ }distinct{ }Casimir{ }summands{ }after{ }a{ }rescaling{ }and{ }a{ }possible{ }sign.
Its{ }diagonal{ }estimate{ }is{ }\begin{math}\|\mathnormal{R}_{\mathnormal{i}} \mathnormal{x}_{\mathnormal{l}}(\mathnormal{v}_{0})\|^{2} \leq \mathnormal{T}^{4\mathnormal{N}}\end{math}.
The{ }\begin{math}\mathnormal{H}\end{math}-projection{ }used{ }in{ }the{ }transverse{ }moment{ }(D.56){ }is{ }obtained{ }by{ }integrating
\begin{math}\mathnormal{d}_{\sigma}\overline{\langle \mathnormal{u}_{0},\sigma(\mathnormal{h})\mathnormal{u}_{0}\rangle}\end{math}{ }against
the{ }representation,{ }with{ }inner{ }product{ }linear{ }in{ }the{ }second{ }variable.
It{ }is{ }a{ }self-adjoint{ }convolution{ }idempotent{ }by{ }Schur{ }orthogonality.
Its{ }range{ }in{ }\begin{math}\pi\end{math}{ }is{ }exactly{ }\begin{math}\mathbf{C}ju_{0}\end{math}{ }by{ }the{ }multiplicity-one
calculation.{ }On{ }\begin{math}\pi_{\mathnormal{i}}\end{math}{ }only{ }idempotence{ }and{ }self-adjointness{ }are
needed.{ }Thus{ }the{ }projected{ }vector{ }\begin{math}\mathnormal{b}_{\mathnormal{i}}\end{math}{ }has{ }squared{ }norm
\begin{math}|\gamma_{\mathnormal{i}}|\leq \mathnormal{T}^{\mathnormal{N}}\end{math}.{ }The{ }resulting{ }\begin{math}\mathnormal{N}\end{math}-coordinate{ }square{ }integral
is{ }at{ }most{ }\begin{math}\mathnormal{N}^{3} 2^{\mathnormal{N}-1}\mathnormal{T}^{5\mathnormal{N}}/\mathnormal{d}_{\pi} \leq \mathnormal{T}^{8\mathnormal{N}}/\mathnormal{d}_{\pi}\end{math},{ }since{ }at
most{ }\begin{math}\mathnormal{N}-1\end{math}{ }positive{ }integral{ }root{ }differences{ }change{ }by{ }one{ }in
the{ }formal-degree{ }product [\bref{6}].{ }This{ }verifies{ }the{ }transverse{ }moment.
\arithmeticsubsection{One completion for both coefficient readings}
Put{ }\begin{math}\zeta_{\theta} = \mathnormal{c}'_{\theta}/\mathnormal{c}'_{1}\end{math}{ }and{ }\begin{math}\mathnormal{q}_{\theta} = \mathrm{N}\mathfrak{Q}_{\theta}\end{math}.{ }At{ }a{ }reading{ }\begin{math}\jmath\end{math}{ }over{ }\begin{math}\ell \nmid \mathnormal{q}_{\theta}\end{math},{ }at{ }most{ }\begin{math}2\mathnormal{m}^{2}\end{math}{ }square{ }factors{ }cost{ }\begin{math}2tv_{\ell}\end{math}{ }each{ }in{ }the{ }squared{ }inverse{ }ratio.{ }The{ }line{ }Fourier{ }factors{ }contribute{ }units.{ }Therefore
\[
 \NumberedFormula{\log|\jmath((\zeta_{\theta}\bar{\zeta}_{\theta})^{-1})|_{\ell}
 \leq 4\mathnormal{m}^{2}\mathnormal{t} \mathnormal{v}_{\ell} .}\tag{D.57}
\]
The{ }complex{ }conjugate{ }acts{ }before{ }\begin{math}\jmath\end{math}.{ }There{ }is{ }no{ }complex{ }absolute{ }value{ }operation{ }on{ }the{ }target{ }of{ }\begin{math}\jmath\end{math}.

To{ }distinguish{ }the{ }level{ }power{ }from{ }the{ }thick{ }cardinality{ }write{ }\begin{math}\mathnormal{J}_{0} = \mathnormal{g}^{\mathnormal{b}_{1}}\end{math}.{ }On{ }an{ }\begin{math}\mathnormal{n}'\times \mathnormal{n}\end{math}{ }rectangle,{ }Fourier{ }inversion{ }for{ }the{ }indicator{ }of{ }\begin{math}\mathnormal{S}_{\mathnormal{e}}\end{math}{ }gives{ }coefficients
\begin{math}|\mathcal{R}|^{-nn'}\psi(-\sum_{ij}\mathnormal{S}_{\mathnormal{e},ij}\mathnormal{B}_{ij})\end{math}{ }indexed{ }by{ }\begin{math}\mathnormal{B}\end{math}.{ }Their{ }complex{ }absolute{ }sum{ }is{ }one.{ }Since{ }\begin{math}\mathnormal{q}_{\theta} \mathnormal{J}_{0}\end{math}{ }belongs{ }to{ }the{ }modulus{ }and{ }\begin{math}[\!\mathnormal{E}:\mathbb{Q}\!] = 2\mathnormal{f}\end{math},{ }the{ }\begin{math}\ell\end{math}-part{ }of{ }\begin{math}|\mathcal{R}|\end{math}{ }divides{ }\begin{math}\mathnormal{J}_{0}^{2\mathnormal{f}}\end{math}{ }locally.{ }A{ }compact{ }change{ }\begin{math}\mathnormal{S}_{\mathnormal{e}} \mapsto \mathnormal{k}'\mathnormal{S}_{\mathnormal{e}}\mathnormal{k}^{-1}\end{math}{ }contributes{ }the{ }determinant{ }character{ }on{ }\begin{math}\det \mathnormal{k}'/\det \mathnormal{k}\end{math}.{ }The{ }inverse{ }change{ }of{ }tuple{ }index{ }gives{ }its{ }reciprocal.{ }This{ }accounts{ }for{ }using{ }a{ }single{ }class{ }sum.

Move{ }the{ }points{ }by{ }rational{ }covariance{ }to{ }integral{ }invertible{ }matrices{ }above{ }\begin{math}\ell\end{math}.{ }The{ }lattice{ }intersection{ }in{ }the{ }Weil{ }action{ }has{ }local{ }index{ }a{ }unit{ }there.{ }Apply{ }the{ }CM{ }derivative{ }bound{ }with{ }the{ }elliptic{ }argument{ }\begin{math}\mathnormal{y}_{\mathnormal{i}}\end{math}{ }satisfying{ }\begin{math}\mathnormal{n}_{0}\mathnormal{J}_{0}\mathnormal{y}_{\mathnormal{i}} \in \Lambda\end{math}{ }and{ }\begin{math}\ell \nmid \mathnormal{n}_{0}\end{math}.{ }The{ }scaled{ }derivative{ }\begin{math}\mathnormal{d}\partial_{\mathnormal{z}}\end{math}{ }preserves{ }the{ }marked{ }integral{ }algebra.{ }The{ }isogeny{ }and{ }chain{ }rules{ }charge{ }at{ }most{ }\begin{math}(\mathnormal{J}_{0}\mathnormal{d})^{\mathnormal{D}_{\mathnormal{z},\mathnormal{j}}}\end{math}{ }to{ }a{ }homogeneous{ }jet,{ }with{ }no{ }further{ }factorial{ }once{ }paired{ }with{ }the{ }integral{ }Schur{ }differential.{ }Thus{ }the{ }common{ }edge{ }and{ }endpoint{ }denominators{ }are
\begin{displaymath}
 \nu = \mathnormal{J}_{0}^{2fn_{*}^{2}}(\mathnormal{J}_{0}\mathnormal{d})^{\mathnormal{C}_{\mathnormal{W}}},\qquad
 \mathnormal{N}_{\mathrm{end}} = (\mathnormal{J}_{0} \mathnormal{N}_{1})^{\mathnormal{m}\sum_{\tau}|\mathnormal{s}_{\tau}|}\nu^{2\mathnormal{m}}.
\end{displaymath}
Indeed{ }\begin{math}\mathnormal{q}_{\theta} \mathnormal{J}_{0} \mathnormal{N}_{1}\end{math}{ }clears{ }\begin{math}\overline{\lambda_{\theta}\alpha_{\mathnormal{W}}}/(\lambda_{\theta}\alpha_{\mathnormal{W}})\end{math}{ }and{ }its{ }inverse{ }by{ }integrality{ }of{ }\begin{math}\lambda_{\theta}\end{math},{ }\begin{math}\mathnormal{q}_{\theta} \mathnormal{J}_{0}/\lambda_{\theta}\end{math},{ }\begin{math}\mathnormal{N}_{1}\alpha_{\mathnormal{W}}\end{math}{ }and{ }\begin{math}\alpha_{\mathnormal{W}}^{-1}\end{math}.{ }This{ }clears{ }the{ }added{ }line{ }after{ }\begin{math}\mathnormal{m}\end{math}{ }steps.{ }Root-of-unity{ }coefficients{ }and{ }the{ }ultrametric{ }inequality{ }show{ }that{ }\begin{math}\mathnormal{N}_{\mathrm{end}}\mathcal{E}_{\theta}\end{math}{ }is{ }integral{ }on{ }integral{ }inputs,{ }by{ }the{ }integral{ }point{ }changes{ }above.{ }Since{ }\begin{math}\log \mathnormal{J}_{0} = \mathnormal{O}(\mathnormal{b}\log \mathnormal{b})\end{math},{ }\begin{math}\mathnormal{n}_{*} = \mathnormal{O}(\mathnormal{x}^{6})\end{math},{ }\begin{math}\mathnormal{f} = \mathnormal{O}(\mathnormal{x}^{12}\log \mathnormal{x})\end{math},{ }and{ }\begin{math}\mathnormal{C}_{\mathnormal{W}} = \mathnormal{O}(bx^{20})\end{math},{ }one{ }gets{ }\begin{math}\log \mathnormal{N}_{\mathrm{end}} = \mathnormal{O}_{\mathnormal{d}}(\mathnormal{x}^{30}\mathnormal{b}^{2})\end{math}.

At{ }the{ }trivial{ }twist{ }put{ }\begin{math}\mathnormal{D}_{0}' = fnn'\end{math}{ }and{ }\begin{math}\mathnormal{M}' = \exp(\mathnormal{C}_{\mathnormal{d}}(\mathnormal{N}_{1}nn'+1)^{2})\end{math}.{ }Applying{ }the{ }factorial{ }estimate{ }to{ }the{ }moved{ }vacuum{ }bounds{ }the{ }logarithm{ }of{ }each{ }conjugate{ }jet{ }norm{ }by
\begin{displaymath}
 \log \mathnormal{M}'+\mathnormal{D}_{0}'\log4+\tfrac{1}{2}\sum_{\tau,\mathnormal{i}}
 \{\log(\mathnormal{r}_{\tau,\mathnormal{i}}!)+(1-\log\Omega)\mathnormal{r}_{\tau,\mathnormal{i}}\}.
\end{displaymath}
Here{ }\begin{math}\mathnormal{r}_{\tau,\mathnormal{i}}\end{math}{ }are{ }the{ }diagram{ }row{ }lengths.{ }With{ }\begin{math}\log(\mathnormal{h}!) \leq \mathnormal{h}\log(\mathnormal{h}+1)\end{math},{ }the{ }tuple{ }count{ }from{ }the{ }exchanges{ }and{ }the{ }class{ }count{ }\begin{math}\leq \exp(\mathnormal{x}^{36}(1+\log \mathnormal{J}_{0}))\end{math}{ }per{ }level,{ }the{ }total{ }extra{ }log{ }norm{ }is{ }\begin{math}\mathnormal{O}_{\mathnormal{d}}(\mathnormal{x}^{60}\mathnormal{b})\end{math}{ }for{ }\begin{math}2\mathnormal{m}\end{math}{ }edges.{ }The{ }source{ }evaluation{ }frames{ }have{ }entry{ }bound{ }\begin{math}6dN_{1}(fn_{*})^{2}\end{math}.{ }Hadamard{ }on{ }their{ }leading{ }minors{ }gives{ }logarithm{ }of{ }the{ }squared{ }norm{ }\begin{math}\mathnormal{O}_{\mathnormal{d}}(\mathnormal{x}^{30}\mathnormal{b})\end{math}.

Let{ }\begin{math}\mathnormal{B}\end{math}{ }be{ }the{ }invariant{ }pairing{ }on{ }the{ }opposite{ }test{ }shape{ }and{ }the{ }row{ }shape.{ }The{ }complementary-minor{ }isometry{ }\begin{math}\mathnormal{A}\end{math}{ }and{ }integral{ }Fischer{ }matrix{ }\begin{math}\mathnormal{F}^{\vee}\end{math}{ }satisfy{ }\begin{math}\mathnormal{B} = \mathnormal{G}^{\vee} \mathnormal{A}\end{math}{ }and{ }\begin{math}\mathnormal{F}^{\vee} \mathnormal{G}^{\vee} = \mathnormal{h}^{\vee} \mathnormal{I}\end{math}.{ }Hence{ }\begin{math}\mathnormal{B}' = \mathnormal{A}^{-1}\mathnormal{F}^{\vee}\end{math}{ }is{ }integral{ }and{ }\begin{math}\mathnormal{B}'\mathnormal{B} = \mathnormal{h}^{\vee} \mathnormal{I}\end{math},{ }with{ }\begin{math}1 \leq \mathnormal{h}^{\vee} \leq (\mathnormal{D}^{\vee}!)^{3}\end{math},{ }\begin{math}\mathnormal{D}^{\vee} \leq \mathnormal{C}_{\mathnormal{W}}\end{math}.{ }Compact{ }projection{ }of{ }a{ }class{ }delta{ }gives{ }\begin{math}\mathnormal{v}^{\mathnormal{T}}\mathnormal{B}(\mathnormal{T}_{\theta} \mathnormal{Q}_{\mathnormal{a}}\phi)(\mathnormal{h})/\mathnormal{d}_{\mathnormal{w}}\end{math}{ }with{ }\begin{math}\mathnormal{d}_{\mathnormal{w}}\end{math}{ }the{ }row{ }dimension.{ }If{ }\begin{math}\mathnormal{Q}_{\mathnormal{a}}\neq0\end{math},{ }injectivity{ }and{ }separation{ }by{ }the{ }deltas{ }in{ }(D.54){ }force{ }\begin{math}\alpha_{\mathnormal{a}}\neq0\end{math}.{ }Choose
\begin{displaymath}
 \mathnormal{s}_{\mathnormal{a}}\alpha_{\mathnormal{a}} \mathnormal{d}_{\mathnormal{w}}/\mathnormal{c}'_{1} = \mathnormal{h}^{\vee} \mathnormal{N}_{\mathrm{end}},\qquad \mathnormal{f}_{\mathnormal{a},\phi} = \mathnormal{s}_{\mathnormal{a}} \mathnormal{Q}_{\mathnormal{a}}\phi.
\end{displaymath}
The{ }pairing{ }of{ }\begin{math}\zeta_{\theta} \mathnormal{T}_{\theta} \mathnormal{f}_{\mathnormal{a},\phi}\end{math}{ }with{ }every{ }row{ }of{ }\begin{math}\mathnormal{B}'\end{math}{ }is{ }then{ }in{ }\begin{math}\mathnormal{h}^{\vee}\mathcal{O}_{\ell}\end{math}.{ }Cancel{ }\begin{math}\mathnormal{h}^{\vee}\end{math}{ }in{ }the{ }fraction{ }field{ }to{ }recover{ }integral{ }coordinates{ }even{ }when{ }\begin{math}\ell \mid \mathnormal{h}^{\vee}\end{math}.{ }The{ }complex{ }estimate{ }on{ }the{ }same{ }rows{ }is
\begin{math}2\log(\mathnormal{h}^{\vee} \mathnormal{N}_{\mathrm{end}})+\mathnormal{O}_{\mathnormal{d}}(\mathnormal{x}^{60}\mathnormal{b}) \leq \mathnormal{x}_{1}^{2}\mathnormal{b}^{2}\end{math}
for{ }the{ }logarithm{ }of{ }the{ }squared{ }point{ }norm.{ }Apply{ }the{ }integral{ }transfer{ }\begin{math}|\mathcal{G}|\mathnormal{P}_{\mathnormal{W}}\end{math}{ }of{ }the{ }column{ }construction.{ }It{ }preserves{ }this{ }local{ }integrality{ }with{ }the{ }same{ }scalar{ }and{ }gives{ }the{ }squared{ }norm{ }bound{ }\begin{math}\exp \mathnormal{B}_{\mathnormal{z}}\end{math},{ }\begin{math}\mathnormal{B}_{\mathnormal{z}} = \mathnormal{x}_{1}^{2} \mathnormal{b}^{2}+\mathnormal{x}^{62}\end{math},{ }on{ }the{ }untwisted{ }classes.

\paragraph{One choice of completing vectors.}
Any{ }vector{ }of{ }\begin{math}\mathnormal{W}\end{math}{ }orthogonal{ }to{ }all{ }projected{ }rows{ }is{ }orthogonal{ }to{ }all{ }\begin{math}\mathnormal{r}_{\mathnormal{a}}\mathcal{H}_{\mathnormal{c}}\end{math}{ }by{ }surjectivity{ }of{ }\begin{math}\mathnormal{S}\end{math}{ }and{ }spanning{ }by{ }the{ }source{ }frames.{ }The{ }separation{ }result{ }makes{ }it{ }zero.{ }Thus{ }one{ }can{ }take{ }\begin{math}\mathnormal{u}\end{math}{ }of{ }these{ }rows{ }to{ }complete{ }the{ }preselected{ }ones.{ }These{ }choices{ }precede{ }the{ }choice{ }of{ }the{ }coefficient{ }prime.{ }The{ }pointwise{ }gauge{ }argument{ }applies{ }again{ }to{ }the{ }conjugate{ }reading{ }without{ }changing{ }the{ }selected{ }rows.

More{ }explicitly,{ }let{ }\begin{math}\mathnormal{Y}_{0}\end{math}{ }be{ }the{ }span{ }of{ }the{ }\begin{math}\mathnormal{N}_{\mathnormal{y}}\end{math}{ }fixed{ }rows.
The{ }images{ }of{ }the{ }projected{ }rows{ }span{ }\begin{math}\mathnormal{W}/\mathnormal{Y}_{0}\end{math},{ }since{ }a{ }proper
span{ }would{ }admit{ }a{ }nonzero{ }annihilator{ }represented{ }by{ }a{ }vector{ }in
\begin{math}\mathnormal{Y}_{0}^{\perp}\end{math}.{ }Select{ }a{ }basis{ }of{ }this{ }quotient{ }and{ }retain{ }the{ }original
lifts,{ }without{ }taking{ }any{ }local{ }linear{ }combination.{ }If{ }\begin{math}\mathnormal{B}\end{math}{ }denotes
the{ }matrix{ }of{ }these{ }\begin{math}\mathnormal{R}\end{math}{ }rows{ }in{ }the{ }fixed{ }source{ }basis,{ }every{ }Gram
determinant{ }is{ }thereby{ }multiplied{ }by
\begin{math}\overline{\det \mathnormal{B}}\det \mathnormal{B}\end{math}.{ }Both{ }factors{ }are{ }nonzero{ }at{ }every
field{ }embedding.{ }At{ }a{ }finite{ }prime{ }the{ }additional{ }scaling{ }on{ }the
last{ }\begin{math}\mathnormal{u}\end{math}{ }vectors{ }multiplies{ }the{ }mixed{ }determinant{ }by{ }exactly
\begin{math}(\overline{\zeta_{\theta}}\zeta_{\theta})^{\mathnormal{u}}\end{math}.{ }This{ }accounts{ }for{ }the
multiplicity{ }\begin{math}\mathnormal{u}\end{math}{ }in{ }(D.80),{ }independently{ }of{ }the{ }sizes{ }of{ }the
entries{ }of{ }\begin{math}\mathnormal{B}^{-1}\end{math}.
\arithmeticsection{The cohomological and local length bounds}

We{ }derive{ }the{ }cohomological{ }and{ }local{ }length{ }bounds{ }used{ }in{ }the{ }determinant{ }estimates.{ }Structurally,{ }the{ }\begin{math}\ell\end{math}-adic{ }divisibility{ }assembly{ }developed{ }across{ }Calculations~D.14{ }to{ }D.19{ }combines{ }four{ }ingredients{ }on{ }each{ }conjugate-self-dual{ }lattice{ }over{ }the{ }CM{ }extension{ }\begin{math}\mathnormal{E}/\mathnormal{F}\end{math}:{ }(S){ }Poitou-Tate{ }conjugate-self-duality,{ }under{ }which{ }the{ }finite{ }nondivisible{ }quotient{ }of{ }the{ }propagated{ }Bloch-Kato{ }Selmer{ }module{ }splits{ }into{ }paired{ }summands{ }\begin{math}\mathnormal{N}\oplus\mathnormal{N}\end{math}{ }of{ }even{ }length{ }\begin{math}2\,\mathrm{length}_{\mathcal{O}}(\mathnormal{N})\end{math};{ }(\begin{math}\Theta\end{math}){ }the{ }unitary{ }oscillator{ }seesaw{ }and{ }Shimura-Rallis{ }inner-product{ }relation{ }from{ }Calculations~D.3{ }to{ }D.13,{ }which{ }equates{ }twice{ }the{ }theta-period{ }valuation{ }\begin{math}2\mathnormal{t}=\mathrm{ord}_{\varpi}(\lambda\lambda^{\iota})\end{math}{ }with{ }\begin{math}\mathrm{ord}_{\varpi}(\mathnormal{L}^{\mathrm{alg}})+\mathnormal{c}_{\Theta}\end{math}{ }on{ }integral{ }test{ }vectors{ }without{ }doubling{ }the{ }local{ }period{ }constant{ }\begin{math}\mathnormal{c}_{\Theta}\end{math};{ }(D){ }bipartite{ }Kummer{ }and{ }level-raising{ }reciprocity{ }divisibility{ }(Calculations~D.18{ }and{ }D.19),{ }which{ }bounds{ }\begin{math}\mathrm{length}_{\mathcal{O}}(\mathnormal{N})\end{math}{ }by{ }the{ }scaled{ }base{ }period{ }index;{ }and{ }(L){ }the{ }uniform{ }local{ }integral{ }allowance{ }\begin{math}\varpi^{\mathnormal{a}_{\mathnormal{v}}}H^{1}_{\mathrm{Kum}}\subseteq H^{1}_{\mathnormal{f}}\end{math}{ }above{ }\begin{math}\ell\end{math}{ }measured{ }by{ }torsion{ }Breuil-Kisin{ }and{ }prismatic{ }modules{ }(Calculations~D.16{ }and{ }D.17,{ }with{ }\begin{math}\mathnormal{a}_{\mathnormal{v}}=0\end{math}{ }in{ }the{ }Fontaine-Laffaille{ }range).{ }Because{ }the{ }factor{ }of{ }two{ }from{ }\begin{math}\mathnormal{N}\oplus\mathnormal{N}\end{math}{ }in{ }(S){ }cancels{ }the{ }quadratic{ }period{ }pairing{ }\begin{math}\lambda\lambda^{\iota}\end{math}{ }in{ }(\begin{math}\Theta\end{math}),{ }scaling{ }the{ }Kummer{ }classes{ }by{ }\begin{math}\varpi^{\mathnormal{a}_{\ell}}\end{math}{ }yields{ }an{ }upper{ }bound{ }of{ }the{ }form{ }\begin{math}2(\mathnormal{t}+\mathnormal{a}_{\ell})=\mathrm{ord}_{\varpi}(\mathnormal{L}^{\mathrm{alg}})+\mathnormal{c}_{\Theta}+2\mathnormal{a}_{\ell}\end{math},{ }doubling{ }only{ }pre-duality{ }local{ }and{ }reciprocity{ }allowances{ }while{ }keeping{ }\begin{math}\mathrm{ord}_{\varpi}(\mathnormal{L}^{\mathrm{alg}})\end{math}{ }and{ }\begin{math}\mathnormal{c}_{\Theta}\end{math}{ }undoubled.
Write{ }\begin{math}\mathnormal{E} = \mathnormal{K}(\mu_{\mathnormal{N}_{1}})\end{math},{ }\begin{math}\mathnormal{F} = \mathnormal{E}^{+}\end{math},{ }\begin{math}\mathnormal{c}\end{math}{ }for{ }complex{ }conjugation,
\begin{math}\mathnormal{n}_{\mathnormal{E}} = [\mathnormal{E}:\mathbb{Q}] = 2\mathnormal{f}\end{math},{ }\begin{math}\mathnormal{N}_{\mathrm{cyc}} = dN_{1}\end{math},{ }and{ }\begin{math}\mathnormal{h}_{\mathnormal{D}}\end{math}{ }for{ }the
ordinary{ }class{ }number{ }of{ }\begin{math}\mathnormal{D}\end{math}.{ }Both{ }\begin{math}\mathnormal{E}\end{math}{ }and{ }\begin{math}\mathnormal{F}\end{math}{ }are{ }abelian{ }over
\begin{math}\mathbb{Q}\end{math}.{ }The{ }finite{ }extension{ }\begin{math}\mathnormal{E}/\mathnormal{F}\end{math}{ }is{ }unramified{ }at{ }all
finite{ }places.{ }We{ }normalize{ }\begin{math}\nu_{\ell}(\ell) = 1\end{math}{ }and{ }distinguish{ }this
valuation{ }from{ }the{ }numerical{ }allowance{ }\begin{math}\mathnormal{v}_{\ell}\end{math}{ }below.

\arithmeticsubsection{The two parities of the special values}

For{ }\begin{math}\mathnormal{D} = \mathnormal{E},\mathnormal{F}\end{math}{ }and{ }\begin{math}\mathnormal{k}\geq2\end{math}{ }use{ }ordinary{ }\'etale{ }cohomology,{ }also{ }at{ }\begin{math}2\end{math},
and{ }set
\begin{displaymath}
 \mathnormal{H}_{\ell,\mathnormal{k}}(\mathnormal{D}) = \mathnormal{H}^{2}_{\mathrm{\acute{e}t}}
  (\mathcal{O}_{\mathnormal{D}}[1/\ell],\mathbb{Z}_{\ell}(\mathnormal{k})),\qquad
 \mathnormal{w}_{\mathnormal{k}}(\mathnormal{D}) = |\mathnormal{H}^{0}(\mathnormal{D},\mathbb{Q}/\mathbb{Z}(\mathnormal{k}))|.
\end{displaymath}
The groups \begin{math}\mathnormal{H}_{\ell,\mathnormal{k}}(\mathnormal{D})\end{math} are finite by [\bref{95}, VI, Thm.~8.2 and
proof] for odd \begin{math}\ell\end{math} or totally imaginary \begin{math}\mathnormal{D}\end{math}, and [\bref{81},
Prop.~6.12] in{ }the{ }remaining{ }dyadic{ }case.{ }Let{ }\begin{math}\Lambda_{\mathnormal{k}}\end{math}{ }be
the{ }product{ }of{ }\begin{math}\mathnormal{L}(1-\mathnormal{k},\chi)\end{math}{ }over{ }the{ }primitive{ }associates{ }of
characters{ }of{ }\begin{math}\mathnormal{E}\end{math}{ }satisfying{ }\begin{math}\chi(-1) = (-1)^{\mathnormal{k}}\end{math}.{ }Artin{ }factorization
gives{ }\begin{math}\zeta_{\mathnormal{F}}(1-\mathnormal{k})\end{math}{ }for{ }even{ }\begin{math}\mathnormal{k}\end{math}{ }and{ }the{ }quadratic{ }relative
\begin{math}\mathnormal{L}\end{math}-value{ }for{ }odd{ }\begin{math}\mathnormal{k}\end{math}.

For{ }even{ }\begin{math}\mathnormal{k}\end{math}{ }the{ }regulator{ }has{ }rank{ }zero{ }since{ }\begin{math}\mathnormal{F}\end{math}{ }is{ }totally{ }real.
The{ }coefficient{ }sequence{ }for
\begin{math}\mathbb{Z}_{\ell}(\mathnormal{k}) \subset \mathbb{Q}_{\ell}(\mathnormal{k})\end{math}{ }identifies{ }the{ }torsion
in{ }degree{ }one{ }with{ }the{ }\begin{math}\ell\end{math}-part{ }of{ }\begin{math}\mathnormal{w}_{\mathnormal{k}}(\mathnormal{F})\end{math},{ }since{ }the{ }rational
invariants{ }vanish.{ }Removed{ }Euler{ }factors{ }at{ }\begin{math}\ell\end{math}{ }are{ }units{ }at
\begin{math}1-\mathnormal{k}\end{math}. Apply Huber and Kings [\bref{53}, Thms.~1.3.1 and 1.4.1] at odd
primes and Kolster's abelian case [\bref{81}, Appendix~A, Thm.~A.1 and
Cor.~A.3] at{ }two.{ }The{ }resulting{ }equality{ }is
\begin{displaymath}
 \log_{\ell} |\mathnormal{H}_{\ell,\mathnormal{k}}(\mathnormal{F})| = \nu_{\ell}(\Lambda_{\mathnormal{k}})+\nu_{\ell}(\mathnormal{w}_{\mathnormal{k}}(\mathnormal{F})).
\end{displaymath}
For{ }odd{ }\begin{math}\mathnormal{k}\geq3\end{math}{ }put{ }\begin{math}\mathnormal{h}_{\mathnormal{k}}(\mathnormal{D}) = \prod_{\ell} |\mathnormal{H}_{\ell,\mathnormal{k}}(\mathnormal{D})|\end{math},
as in [\bref{93}, pp.~223-224]. The relative class number formula
[\bref{58}, \S5 and Thm.~6.1], applied to the cyclic quadratic extension
with{ }\begin{math}\mathnormal{E}\end{math}{ }abelian{ }over{ }\begin{math}\mathbb{Q}\end{math},{ }gives
\begin{displaymath}
 |\Lambda_{\mathnormal{k}}| = \frac{2^{\mathnormal{f}+1}}{\mathnormal{Q}_{\mathnormal{k}}}\frac{\mathnormal{h}_{\mathnormal{k}}(\mathnormal{E})}{\mathnormal{h}_{\mathnormal{k}}(\mathnormal{F})\mathnormal{w}_{\mathnormal{k}}(\mathnormal{E})},
 \qquad \mathnormal{Q}_{\mathnormal{k}} \in \{1,2\}
\end{displaymath}
by [\bref{93}, Props.~1.2(a) and 1.3, pp.~224-225].
Thus{ }in{ }the{ }valuation{ }of{ }\begin{math}|\mathnormal{H}_{\ell,\mathnormal{k}}(\mathnormal{E})|/|\mathnormal{H}_{\ell,\mathnormal{k}}(\mathnormal{F})|\end{math}{ }the
correction{ }to{ }\begin{math}\nu_{\ell}(\Lambda_{\mathnormal{k}})+\nu_{\ell}(\mathnormal{w}_{\mathnormal{k}}(\mathnormal{E}))\end{math}{ }is
\begin{math}\nu_{\ell}(\mathnormal{Q}_{\mathnormal{k}})-(\mathnormal{f}+1)\nu_{\ell}(2)\leq0\end{math}.{ }The{ }abelian{ }hypothesis
is{ }needed{ }for{ }the{ }dyadic{ }equality.

\arithmeticsubsection{From cocycles to the signed part of degree two}

Fix{ }\begin{math}0 \leq \mathnormal{e} < \mathnormal{t}\end{math}{ }and{ }a{ }positive{ }integer{ }\begin{math}\nu\end{math}.{ }Consider{ }continuous
cocycles{ }of{ }the{ }absolute{ }Galois{ }group{ }of{ }\begin{math}\mathnormal{E}\end{math}{ }with{ }values{ }in
\begin{math}(\mathbb{Z}/\ell^{\nu})(-\mathnormal{e})\end{math},{ }unramified{ }away{ }from{ }\begin{math}\ell\end{math}.
At{ }\begin{math}\mathnormal{e} = 0\end{math}{ }impose{ }triviality{ }on{ }inertia{ }also{ }above{ }\begin{math}\ell\end{math}.{ }These
are{ }homomorphisms{ }from{ }the{ }ideal{ }class{ }group{ }by{ }class{ }field{ }theory.
Their{ }length{ }is{ }at{ }most{ }\begin{math}\nu_{\ell}(\mathnormal{h}_{\mathnormal{E}})\end{math}{ }by{ }cyclic{ }decomposition.
At{ }\begin{math}\mathnormal{e} > 0\end{math}{ }impose
\begin{displaymath}
 \mathnormal{z}(cgc^{-1}) = -\mathnormal{z}(\mathnormal{g}),\qquad
 \mathnormal{z}|_{\ker(\chi_{\mathrm{cyc}}|_{\mathnormal{G}_{\mathnormal{E}_{\mathnormal{v}}}})} = 0\quad(\mathnormal{v} \mid \ell),
\end{displaymath}
where{ }\begin{math}\chi_{\mathrm{cyc}}\end{math}{ }is{ }the{ }\begin{math}\ell\end{math}-adic{ }cyclotomic{ }character.

Embed{ }the{ }target{ }in{ }\begin{math}\mathnormal{B} = (\mathbb{Q}_{\ell}/\mathbb{Z}_{\ell})(-\mathnormal{e})\end{math}.
Locally{ }the{ }cocycle{ }factors{ }through{ }the{ }open{ }cyclotomic{ }image.
At{ }odd{ }\begin{math}\ell\end{math}{ }its{ }intersection{ }with{ }\begin{math}1+\ell\mathbb{Z}_{\ell}\end{math}
is{ }procyclic{ }of{ }index{ }prime{ }to{ }\begin{math}\ell\end{math}.{ }At{ }two{ }the{ }image{ }lies
in{ }\begin{math}1+4\mathbb{Z}_{2}\end{math}{ }because{ }\begin{math}\mathnormal{i} \in \mathnormal{E}\end{math}.{ }A{ }topological{ }generator
acts{ }on{ }\begin{math}\mathnormal{B}\end{math}{ }by{ }a{ }scalar{ }\begin{math}\lambda\neq1\end{math}.{ }Divisibility{ }of{ }\begin{math}\mathnormal{B}\end{math}{ }solves
\begin{math}(\lambda-1)\mathnormal{b} = \mathnormal{z}(\text{generator})\end{math},{ }and{ }continuity{ }then{ }annihilates
the{ }cocycle{ }on{ }this{ }subgroup{ }after{ }subtraction{ }of{ }the{ }coboundary.
The{ }finite{ }quotient{ }contributes{ }no{ }degree-one{ }cohomology{ }by
averaging.{ }The{ }resulting{ }global{ }class{ }is{ }therefore{ }in{ }the{ }kernel
of{ }localization{ }at{ }all{ }\begin{math}\mathnormal{v} \mid \ell\end{math}.

The{ }sign{ }of{ }the{ }class{ }under{ }\begin{math}\mathnormal{c}\end{math}{ }is{ }\begin{math}\epsilon = (-1)^{\mathnormal{e}+1}\end{math},
since{ }the{ }action{ }on{ }the{ }target{ }supplies{ }\begin{math}(-1)^{\mathnormal{e}}\end{math}.
Every{ }coboundary{ }is{ }even{ }in{ }\begin{math}\mathnormal{g}\end{math}{ }since{ }conjugation{ }preserves{ }the
cyclotomic{ }character.{ }An{ }odd{ }cocycle{ }representing{ }zero{ }is{ }therefore
even{ }as{ }well.{ }It{ }follows{ }that{ }the{ }kernel{ }is{ }annihilated{ }by{ }two.
It{ }is{ }trivial{ }at{ }odd{ }\begin{math}\ell\end{math}{ }and{ }has{ }order{ }at{ }most{ }two{ }at{ }\begin{math}\ell = 2\end{math}.
Indeed{ }the{ }entire{ }coboundary{ }group{ }is{ }\begin{math}\mathnormal{B}/\mathnormal{B}^{\mathnormal{G}_{\mathnormal{E}}}\end{math},{ }a{ }quotient
by{ }a{ }finite{ }cyclic{ }subgroup,{ }and{ }its{ }two-torsion{ }has{ }order{ }two
in{ }the{ }dyadic{ }case.

Put{ }\begin{math}\mathnormal{k} = \mathnormal{e}+1\end{math}.{ }The{ }Tate{ }dual{ }of{ }\begin{math}(\mathbb{Z}/\ell^{\mathnormal{s}})(-\mathnormal{e})\end{math}{ }is
\begin{math}(\mathbb{Z}/\ell^{\mathnormal{s}})(\mathnormal{k})\end{math}.{ }By [\bref{68}, { }II, { }Prop.~2.9{ }and{ }I, Thm.~4.10(a)],{ }Poitou-Tate{ }duality{ }pairs{ }the{ }two{ }localization
kernels{ }in{ }degrees{ }one{ }and{ }two{ }perfectly{ }at{ }finite{ }level.
There{ }are{ }no{ }real{ }places{ }of{ }\begin{math}\mathnormal{E}\end{math}.{ }In{ }degree{ }one{ }take{ }the{ }direct
limit,{ }which{ }is{ }exact.{ }In{ }degree{ }two{ }the{ }finite{ }degree-one{ }groups
satisfy{ }the{ }Mittag-Leffler{ }condition [\bref{68}, { }I, { }Cor.~4.15],{ }so{ }the
inverse{ }limit{ }gives{ }the{ }kernel{ }\begin{math}\mathnormal{A}\end{math}{ }in{ }\begin{math}\mathnormal{H}_{\ell,\mathnormal{k}}(\mathnormal{E})\end{math}{ }of{ }restriction
to{ }the{ }places{ }over{ }\begin{math}\ell\end{math}.{ }The{ }resulting{ }duality{ }is{ }equivariant
under{ }\begin{math}\mathnormal{c}\end{math},{ }by{ }naturality{ }of{ }the{ }cup{ }product{ }and{ }local{ }invariants.
For{ }\begin{math}\mathnormal{D}^{\epsilon} = \ker(\mathnormal{c}-\epsilon:\mathnormal{D} \to \mathnormal{D})\end{math}{ }one{ }has
\begin{displaymath}
 |(\mathnormal{A}^{\vee})^{\epsilon}|
 = |\mathnormal{A}/(1-\epsilon \mathnormal{c})\mathnormal{A}| = |\mathnormal{A}^{\epsilon}|
 \leq |\mathnormal{H}_{\ell,\mathnormal{k}}(\mathnormal{E})^{\epsilon}|.
\end{displaymath}
The{ }middle{ }equality{ }uses{ }equality{ }of{ }kernel{ }and{ }cokernel{ }orders
of{ }an{ }endomorphism{ }of{ }a{ }finite{ }group.{ }In{ }particular{ }it{ }does{ }not
require{ }dividing{ }by{ }two.

\arithmeticsubsection{Transfer at two and a uniform integer}

Abbreviate{ }\begin{math}\mathnormal{H}_{\ell,\mathnormal{k}}(\mathnormal{D})\end{math}{ }to{ }\begin{math}\mathnormal{H}_{\mathnormal{D}}\end{math}.{ }Restriction{ }and{ }corestriction
satisfy{ }\begin{math}\mathrm{cor}\,\mathrm{res} = 2\end{math}{ }and
\begin{math}\mathrm{res}\,\mathrm{cor} = 1+\mathnormal{c}\end{math}{ }since{ }the{ }cover{ }on{ }the{ }rings{ }of
\begin{math}\ell\end{math}-integers{ }is{ }finite{ }\'etale.{ }For{ }odd{ }\begin{math}\ell\end{math}{ }the{ }invariant
part{ }identifies{ }with{ }\begin{math}\mathnormal{H}_{\mathnormal{F}}\end{math}{ }and{ }the{ }negative{ }part{ }has{ }order
\begin{math}|\mathnormal{H}_{\mathnormal{E}}|/|\mathnormal{H}_{\mathnormal{F}}|\end{math}.{ }The{ }preceding{ }special{ }values{ }apply{ }because
\begin{math}\epsilon = (-1)^{\mathnormal{k}}\end{math}{ }and{ }\begin{math}\mathnormal{w}_{\mathnormal{k}}(\mathnormal{F}) \mid \mathnormal{w}_{\mathnormal{k}}(\mathnormal{E})\end{math}.

At{ }two,{ }\begin{math}2\mathnormal{H}_{\mathnormal{E}}^{+} \subset \mathrm{res}\,\mathnormal{H}_{\mathnormal{F}}\end{math}{ }gives
\begin{math}|\mathnormal{H}_{\mathnormal{E}}^{+}|\leq|\mathnormal{H}_{\mathnormal{F}}||\mathnormal{H}_{\mathnormal{E}}[2]|\end{math}.{ }For{ }the{ }negative{ }part,
\begin{math}(1+\mathnormal{c})\mathnormal{H}_{\mathnormal{E}}\supset 2\,\mathrm{res}\,\mathnormal{H}_{\mathnormal{F}}\end{math},{ }the{ }kernel{ }of{ }restriction
lies{ }in{ }\begin{math}\mathnormal{H}_{\mathnormal{F}}[2]\end{math},{ }and{ }doubling{ }on{ }its{ }image{ }loses{ }at{ }most
\begin{math}|\mathnormal{H}_{\mathnormal{E}}[2]|\end{math}.{ }Hence
\begin{displaymath}
 |\mathnormal{H}_{\mathnormal{E}}^{-}|\leq \frac{|\mathnormal{H}_{\mathnormal{E}}|}{|\mathnormal{H}_{\mathnormal{F}}|}|\mathnormal{H}_{\mathnormal{F}}[2]||\mathnormal{H}_{\mathnormal{E}}[2]|.
\end{displaymath}
The{ }coefficient{ }sequence{ }injects{ }\begin{math}\mathnormal{H}_{\mathnormal{D}}/2\mathnormal{H}_{\mathnormal{D}}\end{math}{ }into{ }degree{ }two
with{ }\begin{math}\mathbb{Z}/2(\mathnormal{k}) \simeq \mu_{2}\end{math}{ }coefficients.{ }By{ }Kummer{ }theory
the{ }Picard{ }contribution{ }has{ }order{ }at{ }most{ }\begin{math}\mathnormal{h}_{\mathnormal{D}}\end{math}.{ }The{ }Brauer
contribution{ }injects{ }by{ }local{ }invariants{ }into{ }the{ }product{ }of{ }the
two-torsion{ }groups{ }at{ }real{ }and{ }dyadic{ }places.{ }Since
\begin{math}|\mathnormal{H}_{\mathnormal{D}}[2]| = |\mathnormal{H}_{\mathnormal{D}}/2\mathnormal{H}_{\mathnormal{D}}|\end{math},{ }both{ }errors,{ }including{ }the{ }coboundaries,
are{ }covered{ }by{ }\begin{math}2^{\mathnormal{C}_{2}}\end{math}{ }for
\begin{displaymath}
 \mathnormal{C}_{2} = 1+2\mathnormal{n}_{\mathnormal{E}}+\lceil\log_{2} \mathnormal{h}_{\mathnormal{E}}\rceil+\lceil\log_{2} \mathnormal{h}_{\mathnormal{F}}\rceil.
\end{displaymath}

To{ }clear{ }denominators{ }put{ }\begin{math}\mathnormal{P}_{\mathnormal{k}} = \prod_{\mathnormal{p} \leq \mathnormal{k}+1}\mathnormal{p}\end{math}{ }and{ }let
\begin{math}\mathnormal{f}_{\chi} \mid \mathnormal{N}_{\mathrm{cyc}}\end{math}{ }be{ }the{ }primitive{ }conductor.{ }The{ }Hurwitz
formula [\bref{4}, (25.15.3), (25.11.14)] gives
\begin{displaymath}
 \mathnormal{L}(1-\mathnormal{k},\chi) = -\frac{\mathnormal{f}_{\chi}^{\mathnormal{k}-1}}{\mathnormal{k}}
     \sum_{\mathnormal{a} = 1}^{\mathnormal{f}_{\chi}}\chi(\mathnormal{a})\mathnormal{B}_{\mathnormal{k}}(\mathnormal{a}/\mathnormal{f}_{\chi}).
\end{displaymath}
In{ }the{ }expansion{ }of{ }\begin{math}\mathnormal{B}_{\mathnormal{k}}\end{math}{ }the{ }factor{ }\begin{math}\mathnormal{P}_{\mathnormal{k}}\end{math}{ }clears{ }every{ }Bernoulli
denominator by von Staudt-Clausen [\bref{4}, (24.10.1)] and \begin{math}\mathnormal{B}_{1} = -1/2\end{math}.
Multiplication{ }by{ }\begin{math}kP_{\mathnormal{k}}\mathnormal{f}_{\chi}\end{math}{ }therefore{ }makes{ }the{ }value{ }integral
over{ }\begin{math}\mathbb{Z}\end{math}.{ }The{ }chosen{ }parity{ }ensures{ }nonvanishing{ }by{ }the
functional{ }equation,{ }and{ }Galois{ }conjugation{ }permutes{ }the{ }factors.
Consequently{ }\begin{math}\mathnormal{M}_{\mathnormal{k}} = \Lambda_{\mathnormal{k}}\prod_{\chi(-1) = (-1)^{\mathnormal{k}}}kP_{\mathnormal{k}} \mathnormal{f}_{\chi}\end{math}
is{ }a{ }nonzero{ }rational{ }integer.{ }Since{ }\begin{math}|\mathnormal{B}_{\mathnormal{j}}|\leq \mathnormal{j}!\end{math}{ }gives
\begin{math}|\mathnormal{B}_{\mathnormal{k}}(\mathnormal{u})|\leq 3\mathnormal{k}!\end{math}{ }on{ }\begin{math}[0,1]\end{math},{ }one{ }obtains
\begin{math}\log|\mathnormal{M}_{\mathnormal{k}}|\ll \mathnormal{n}_{\mathnormal{E}} \mathnormal{k}\log(2kN_{\mathrm{cyc}})\end{math}.

If{ }\begin{math}\ell^{\mathnormal{a}} \mid \mathnormal{w}_{\mathnormal{k}}(\mathnormal{E})\end{math},{ }the{ }cyclotomic{ }image{ }modulo{ }\begin{math}\ell^{\mathnormal{a}}\end{math}
has{ }index{ }at{ }most{ }\begin{math}\mathnormal{n}_{\mathnormal{E}}\end{math}{ }and{ }exponent{ }dividing{ }\begin{math}\mathnormal{k}\end{math}.{ }It{ }has{ }order
at{ }most{ }\begin{math}\mathnormal{k}\end{math}{ }for{ }odd{ }\begin{math}\ell\end{math}{ }and{ }\begin{math}2\mathnormal{k}\end{math}{ }at{ }two{ }by{ }the{ }structure{ }of
prime-power{ }unit{ }groups.{ }Thus{ }\begin{math}\ell^{\mathnormal{a}} \leq 2\mathnormal{n}_{\mathnormal{E}} \mathnormal{k}\end{math}{ }for{ }odd{ }primes
and{ }\begin{math}2^{\mathnormal{a}}\leq4\mathnormal{n}_{\mathnormal{E}} \mathnormal{k}\end{math}{ }at{ }two.{ }This{ }gives
\begin{math}\log \mathnormal{w}_{\mathnormal{k}}(\mathnormal{E}) \ll \mathnormal{n}_{\mathnormal{E}} \mathnormal{k}\log(2\mathnormal{n}_{\mathnormal{E}} \mathnormal{k})\end{math}.{ }Take
\begin{displaymath}
 \mathnormal{X} = \mathnormal{h}_{\mathnormal{E}}2^{\mathnormal{C}_{2}}\prod_{\mathnormal{k} = 2}^{\mathnormal{t}}|\mathnormal{M}_{\mathnormal{k}}|\mathnormal{w}_{\mathnormal{k}}(\mathnormal{E}).
\end{displaymath}
For{ }each{ }\begin{math}\mathnormal{e}\end{math}{ }the{ }full{ }error{ }at{ }two{ }is{ }allowed{ }once.{ }The{ }length
of{ }the{ }indicated{ }module{ }of{ }cocycles{ }is{ }at{ }most{ }\begin{math}\nu_{\ell}(\mathnormal{X})\end{math}
uniformly{ }in{ }\begin{math}\nu\end{math}.{ }The{ }ring{ }of{ }integers{ }\begin{math}\mathcal{O}\end{math}{ }in{ }a{ }finite{ }extension{ }of
\begin{math}\mathbb{Q}_{\ell}\end{math}{ }is{ }free{ }as{ }a{ }\begin{math}\mathbb{Z}_{\ell}\end{math}-module.{ }The{ }conditions
hold{ }componentwise{ }in{ }such{ }a{ }basis,{ }so{ }length{ }over{ }\begin{math}\mathcal{O}\end{math}
is{ }multiplied{ }by{ }its{ }ramification{ }index{ }and{ }normalized{ }length
is{ }unchanged.{ }Root{ }discriminants{ }are{ }at{ }most{ }\begin{math}\mathnormal{N}_{\mathrm{cyc}}\end{math}
by{ }the{ }cyclotomic{ }different{ }and{ }the{ }discriminant{ }tower.
Minkowski [\bref{70}, Thm.~4.3] bounds class representatives by norms
at{ }most{ }\begin{math}(4/\pi)^{\mathnormal{n}_{\mathnormal{E}}}\sqrt{|\operatorname{disc}(\mathnormal{D})|}\end{math}.
Counting{ }ideals{ }up{ }to{ }this{ }bound{ }\begin{math}\mathnormal{U}\end{math}{ }by{ }\begin{math}\mathnormal{U}^{2}\zeta_{\mathnormal{D}}(2)\end{math}{ }gives
\begin{displaymath}
 \log \mathnormal{X} \ll \mathnormal{n}_{\mathnormal{E}}^{2}\log(2\mathnormal{N}_{\mathrm{cyc}})+
 \mathnormal{n}_{\mathnormal{E}} \mathnormal{t}^{2}\log(2\mathnormal{n}_{\mathnormal{E}} tN_{\mathrm{cyc}}).
\end{displaymath}

\arithmeticsubsection{Summing the local allowances}

Let{ }\begin{math}\mathnormal{G} = \mathnormal{D}_{\mathrm{aut}}\end{math},{ }\begin{math}\mathnormal{h}_{2} = \mathnormal{r}^{8}\end{math},{ }\begin{math}\mathnormal{g} = \mathnormal{g}_{0}\mathnormal{g}_{1}\end{math}.{ }With{ }the{ }rounding
\begin{math}\mathnormal{b}_{1}\end{math}{ }of{ }\begin{math}\mathnormal{a}/\mathnormal{x}\end{math}{ }define{ }the{ }positive{ }integer
\begin{displaymath}
 \mathnormal{A} = (2\mathnormal{b}_{1})!\left(\prod_{\max(0,\mathnormal{b}_{1}-30\mathnormal{h}_{2}^{3}) < \mathnormal{u} \leq \mathnormal{b}_{1}+30\mathnormal{h}_{2}^{3}}
 \mathnormal{u}\right)^{\mathnormal{h}_{2}^{3}}.
\end{displaymath}
The{ }quantities{ }to{ }be{ }passed{ }to{ }the{ }local{ }tests{ }are
\begin{displaymath}
 \begin{aligned}
 \mathnormal{c}_{\ell}&= \nu_{\ell}(\mathnormal{G})+2^{-\ell},& \mathnormal{v}_{\ell}&= 9\mathnormal{c}_{\ell}\log\ell,\\
 \mathnormal{b}_{\ell}&= \mathnormal{h}_{2}^{27}(\mathnormal{c}_{\ell}+\nu_{\ell}(\mathnormal{X}))
  +4\cdot10^{6} \mathnormal{f}\frac m\kappa
       (\mathnormal{b}_{1}\nu_{\ell}(\mathnormal{g})+\nu_{\ell}(\mathnormal{A})),&
 \mathnormal{M}_{\ell}&= \lfloor rb_{\ell}\rfloor+1 .
 \end{aligned}
\end{displaymath}
Put{ }\begin{math}\beta_{\mathnormal{j},\ell} = \mathnormal{b}_{\ell}\log\ell\end{math}.{ }The{ }elementary{ }identity
\begin{math}\sum_{\ell}\nu_{\ell}(\mathnormal{U})\log\ell = \log \mathnormal{U}\end{math}{ }for{ }positive{ }integers{ }and
\begin{math}\sum_{\ell}2^{-\ell}\log\ell\leq2\end{math}{ }imply
\begin{math}\sum_{\ell} \mathnormal{v}_{\ell}\leq9(\log \mathnormal{G}+2) \leq \mathnormal{x}^{34}\end{math}{ }since
\begin{math}\log \mathnormal{G} \leq \mathnormal{f}(rt)^{2}\log \mathnormal{g} = \mathnormal{O}(\mathnormal{x}^{32+\varepsilon}\log \mathnormal{x})\end{math}.
The{ }term{ }\begin{math}\mathnormal{h}_{2}^{27}(\log \mathnormal{G}+2+\log \mathnormal{X})\end{math}{ }grows{ }polynomially{ }in{ }\begin{math}\mathnormal{x}\end{math}.
It{ }is{ }\begin{math}\mathnormal{o}(\mathnormal{B}_{0})\end{math}{ }for{ }\begin{math}\mathnormal{B}_{0} = fa(\log \mathnormal{b})^{3}/(\mathnormal{m}\kappa)\end{math}.
The{ }interval{ }product{ }contributes{ }\begin{math}\mathnormal{O}(\mathnormal{h}_{2}^{6}\log \mathnormal{b})\end{math}{ }to{ }\begin{math}\log \mathnormal{A}\end{math},
so{ }\begin{math}\log \mathnormal{A} = \mathnormal{O}(\mathnormal{b}\log \mathnormal{b})\end{math}{ }since{ }\begin{math}\mathnormal{b}_{1} = \mathnormal{O}(\mathnormal{b})\end{math}{ }and{ }\begin{math}\mathnormal{b}\end{math}{ }dominates{ }every
fixed{ }power{ }of{ }\begin{math}\mathnormal{x}\end{math}.{ }The{ }remaining{ }sum{ }is
\begin{displaymath}
 \mathnormal{O}\!\left(\frac{fm}{\kappa}\mathnormal{b}\log \mathnormal{b}\right)
 = \mathnormal{O}\!\left(\frac{\mathnormal{B}_{0}}{(\log \mathnormal{b})^{2}}\right)
\end{displaymath}
by{ }\begin{math}\mathnormal{m}^{2}\leq4\mathnormal{x}\end{math}{ }and{ }\begin{math}\mathnormal{a} \geq xb\end{math}.{ }Thus{ }\begin{math}\sum_{\ell}\beta_{\mathnormal{j},\ell} \leq \mathnormal{B}_{0}\end{math}
uniformly{ }in{ }\begin{math}\mathnormal{j}\end{math}{ }for{ }large{ }\begin{math}\mathnormal{x}\end{math}.{ }This{ }proves{ }summability{ }and{ }the
cocycle{ }bound{ }under{ }the{ }stated{ }local{ }conditions.{ }Applying{ }the
bound{ }to{ }a{ }particular{ }test{ }still{ }requires{ }verifying{ }those{ }conditions
and{ }the{ }indicated{ }lattice{ }cost{ }for{ }that{ }test.
\arithmeticsection{The global determinant before fitting}
\noindent Use{ }\begin{math}\mathnormal{N}_{\mathnormal{y}}\end{math}{ }for{ }the{ }count{ }denoted{ }\begin{math}\mathnormal{n}\end{math}{ }in{ }the{ }determinant{ }argument.{ }It{ }is{ }independent{ }of{ }the{ }precision{ }index{ }\begin{math}\mathnormal{n}\end{math}{ }of{ }\begin{math}\mathnormal{k} = 4\mathnormal{n}^{2}\end{math}.{ }Set
\begin{displaymath}
 \mathnormal{u} = \mathnormal{R}-\mathnormal{N}_{\mathnormal{y}},\quad \mathnormal{w} = (\mathnormal{y},\mathnormal{z}),\quad \mathnormal{H}_{\theta} = \det\operatorname{Gram}(\Theta_{\theta} \mathnormal{w}),
 \quad \mathnormal{D}_{0} = \prod_{\mathnormal{j}} \mathnormal{d}_{\mathnormal{j}}(1),\quad \mathnormal{Y} = \mathnormal{H}_{1}\mathnormal{D}_{0} \mathnormal{K}_{\Gamma}^{\mathnormal{R}} .
\end{displaymath}
Here{ }\begin{math}\mathnormal{R} = \dim W\end{math},{ }the{ }\begin{math}\mathnormal{y}\end{math}{ }are{ }the{ }selected{ }rows{ }with{ }their{ }fixed{ }presentations,{ }the{ }\begin{math}\mathnormal{z}\end{math}{ }are{ }a{ }completion,{ }and{ }all{ }factors{ }of{ }\begin{math}\mathnormal{Y}\end{math}{ }are{ }fixed{ }before{ }a{ }finite{ }place{ }is{ }chosen.{ }The{ }asserted{ }injection{ }gives{ }\begin{math}\mathnormal{H}_{1} > 0\end{math}.{ }The{ }comparison{ }supplies{ }nonvanishing{ }of{ }\begin{math}\mathnormal{D}_{0}\end{math}{ }and{ }\begin{math}\mathnormal{K}_{\Gamma}\end{math}.

\arithmeticsubsection{Complex bounds and algebraicity}
Write{ }\begin{math}\mathnormal{V} = \mathnormal{N}_{\mathnormal{y}}(\mathnormal{h}_{\mathrm{main}}-\mathnormal{m}\,\mathrm{rem}+\mathnormal{L})\end{math}.{ }Adding{ }a{ }row{ }multiplies{ }squared{ }exterior{ }norm{ }by{ }the{ }squared{ }distance{ }to{ }the{ }previous{ }span.{ }This{ }is{ }at{ }most{ }the{ }squared{ }norm.{ }Thus{ }the{ }full{ }untwisted{ }squared{ }norm{ }is{ }bounded{ }by{ }\begin{math}\exp(\mathnormal{V}+uB_{\mathnormal{z}})\end{math}{ }at{ }every{ }complex{ }reading.{ }For{ }an{ }arbitrary{ }\begin{math}\sigma \in\operatorname{Aut}(\mathbb{C})\end{math},{ }put{ }\begin{math}\sigma^{\#} = \mathnormal{c}\sigma \mathnormal{c}\end{math}{ }with{ }\begin{math}\mathnormal{c}\end{math}{ }complex{ }conjugation.{ }A{ }Gram{ }entry{ }transforms{ }to{ }the{ }pairing{ }of{ }the{ }\begin{math}\sigma^{\#}\end{math}{ }reading{ }with{ }the{ }\begin{math}\sigma\end{math}{ }reading{ }because{ }the{ }coefficient{ }metric{ }is{ }rational.{ }Exterior{ }Cauchy-Schwarz{ }bounds{ }\begin{math}|\sigma \mathnormal{H}_{1}|\end{math}{ }by{ }the{ }geometric{ }mean{ }of{ }the{ }two{ }squared{ }norms.

There{ }are{ }\begin{math}\mathnormal{m}\end{math}{ }compressed{ }determinants{ }of{ }log{ }size{ }at{ }most{ }\begin{math}2RrB_{0}\end{math}{ }each.{ }Each{ }of{ }\begin{math}\mathnormal{m}\kappa/2\end{math}{ }sharp{ }multipliers{ }is{ }\begin{math}\mathnormal{a}_{jp}\mathnormal{V}_{jp}\overline{\mathnormal{V}_{jp}}\end{math}{ }with{ }log{ }bound{ }\begin{math}(\mathnormal{B}_{0}-\mathnormal{S}_{0})+2\mathnormal{B}_{0}\end{math}{ }at{ }every{ }reading.{ }Each{ }occurs{ }squared{ }in{ }\begin{math}\mathnormal{K}_{\Gamma}\end{math}.{ }Consequently
\[
 \NumberedFormula{\log|\sigma \mathnormal{Y}|\leq \mathnormal{C}_{\infty}: =
 \mathnormal{V}+uB_{\mathnormal{z}}+2RrmB_{0}+Rm\kappa(3\mathnormal{B}_{0}-\mathnormal{S}_{0}).}\tag{D.58}
\]
If{ }\begin{math}\mathnormal{Y}\end{math}{ }were{ }transcendental,{ }a{ }transcendence{ }basis{ }containing{ }it{ }could{ }send{ }it{ }to{ }an{ }arbitrarily{ }large{ }transcendental{ }number{ }by{ }identifying{ }two{ }bases{ }and{ }extending{ }to{ }algebraic{ }closures.{ }Such{ }automorphisms{ }contradict{ }this{ }uniform{ }bound.{ }Thus{ }\begin{math}\mathnormal{Y} \in \overline{\mathbb{Q}}^{\,\times}\end{math}.{ }The{ }quantifier{ }over{ }\emph{all} automorphisms{ }is{ }essential{ }here.

\arithmeticsubsection{Why only one fitted prime is needed}
For{ }each{ }rational{ }prime{ }\begin{math}\ell\end{math}{ }define{ }the{ }nonnegative{ }allowances
\begin{align*}
 \mathnormal{E}_{\ell}&= (\mathnormal{r}+\kappa)\sum_{\mathnormal{j} = 1}^{\mathnormal{m}}\beta_{\mathnormal{j},\ell},\\
 \mathnormal{A}_{\ell}^{\mathrm{lift}}&= \mathnormal{E}_{\ell}+2\mathnormal{m}\kappa \mathnormal{P}_{\ell}\log\ell
  +(2\mathnormal{m}\kappa+10\mathnormal{m}^{2}+\mathnormal{m}^{2}\mathnormal{t})\mathnormal{v}_{\ell},\\
 \mathnormal{A}_{\ell}&= \mathnormal{F}_{\ell}+4um^{2}\mathnormal{t} \mathnormal{v}_{\ell}+\mathnormal{R} \mathnormal{A}_{\ell}^{\mathrm{lift}}.\tag{D.59}
\end{align*}
Only{ }the{ }elementary{ }product{ }formula{ }for{ }a{ }rational{ }number{ }is
needed here. For the number-field formulation compare [\bref{70},
Theorem{ }7.15].{ }We{ }give{ }the{ }argument{ }to{ }fix{ }the
normalization{ }at{ }a{ }possibly{ }nonsplit{ }prime.
Let{ }\begin{math}\mathnormal{f}_{\mathnormal{Y}}\end{math}{ }be{ }the{ }monic{ }rational{ }minimal{ }polynomial,{ }\begin{math}\mathnormal{e} = \deg \mathnormal{f}_{\mathnormal{Y}}\end{math},{ }and{ }\begin{math}\mathnormal{q}_{\ell} = \mathnormal{e}^{-1}\log|\mathnormal{f}_{\mathnormal{Y}}(0)|_{\ell}\end{math}{ }with{ }\begin{math}|\ell|_{\ell} = \ell^{-1}\end{math}.{ }The{ }set{ }\begin{math}\mathnormal{S}_{\mathnormal{Y}} = \{\ell:\mathnormal{q}_{\ell} > 0\}\end{math}{ }is{ }finite.{ }Unique{ }factorization{ }in{ }\begin{math}\mathbb{Z}\end{math}{ }applied{ }to{ }the{ }numerator{ }and{ }denominator{ }of{ }\begin{math}(-1)^{\mathnormal{e}} \mathnormal{f}_{\mathnormal{Y}}(0)\end{math}{ }gives
\begin{displaymath}
 \sum_{\ell \in \mathnormal{S}_{\mathnormal{Y}}}\mathnormal{q}_{\ell}\ \geq \ \sum_{\ell} \mathnormal{q}_{\ell}
 = -\mathnormal{e}^{-1}\sum_{\sigma:\mathbb{Q}(\mathnormal{Y})\hookrightarrow\mathbb{C}}\log|\sigma \mathnormal{Y}|
 \ \geq -\mathnormal{C}_{\infty} .
\end{displaymath}
If{ }\begin{math}\mathnormal{C}_{\infty}+\sum_{\mathnormal{S}_{\mathnormal{Y}}}\mathnormal{A}_{\ell} < 0\end{math},{ }then{ }\begin{math}\mathnormal{q}_{\ell} > \mathnormal{A}_{\ell}\end{math}{ }for{ }some{ }\begin{math}\ell \in \mathnormal{S}_{\mathnormal{Y}}\end{math}.{ }The{ }logarithms{ }of{ }the{ }\begin{math}\ell\end{math}-adic{ }norms{ }of{ }the{ }roots{ }of{ }\begin{math}\mathnormal{f}_{\mathnormal{Y}}\end{math}{ }have{ }mean{ }\begin{math}\mathnormal{q}_{\ell}\end{math}.{ }Some{ }embedding{ }into{ }\begin{math}\overline{\mathbb{Q}}_{\ell}\end{math}{ }therefore{ }has
\[
 \NumberedFormula{\log|\jmath(\mathnormal{Y})|_{\ell} > \mathnormal{A}_{\ell} .}\tag{D.60}
\]
Extend{ }it{ }to{ }\begin{math}\jmath:\mathbb{C} \simeq \overline{\mathbb{Q}}_{\ell}\end{math}.{ }Both{ }algebraically{ }closed{ }fields{ }have{ }cardinality{ }continuum,{ }and{ }a{ }field{ }algebraic{ }over{ }a{ }rational{ }function{ }field{ }on{ }an{ }infinite{ }basis{ }has{ }cardinality{ }the{ }maximum{ }of{ }the{ }basis{ }cardinality{ }and{ }\begin{math}\aleph_{0}\end{math}.{ }Hence{ }the{ }bases{ }have{ }equal{ }cardinality.{ }This{ }is{ }one{ }use{ }of{ }choice.{ }No{ }continuity{ }is{ }asserted.{ }Put{ }\begin{math}\jmath^{\#} = \jmath \mathnormal{c}\end{math}.{ }At{ }this{ }point{ }one{ }character{ }must{ }work{ }for{ }the{ }two{ }readings{ }on{ }the{ }already{ }chosen{ }rows.{ }A{ }different{ }frame{ }for{ }each{ }prime{ }would{ }change{ }\begin{math}\mathnormal{Y}\end{math}{ }and{ }invalidate{ }the{ }argument.
\arithmeticsection{From local parameters to the two integral precisions}

Write{ }\begin{math}\mathnormal{p} = \ell\end{math},{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{p}) = 1\end{math},{ }and
\begin{math}\mathcal{L}(\mathnormal{D}) =\operatorname{length}_{\mathcal{O}}\mathnormal{D}/\mathnormal{v}_{\mathcal{O}}(\mathnormal{p})\end{math}
for{ }a{ }finite{ }module{ }over{ }a{ }coefficient{ }DVR.{ }In{ }this{ }section{ }\begin{math}\mathnormal{f} = [\mathnormal{F}:\mathbf{Q}]\end{math},
\begin{math}[\mathnormal{E}:\mathnormal{F}] = 2\end{math},{ }\begin{math}\mathnormal{r}',\mathnormal{t}'\end{math}{ }are{ }the{ }two{ }block{ }sizes,{ }and{ }\begin{math}\mathnormal{n} = \mathnormal{r}'+\mathnormal{t}'\end{math}.
The{ }full{ }pair{ }has{ }\begin{math}(\mathnormal{r}',\mathnormal{t}') = (\mathnormal{r},5\mathnormal{r})\end{math}{ }and{ }the{ }sharp{ }pair{ }\begin{math}(1,2\mathnormal{z}-1)\end{math}.
We{ }take{ }the{ }algebraic{ }systems{ }with{ }their{ }finite{ }types{ }from{ }the{ }Hecke{ }trace{ }comparison{ }of{ }calculation{ }D.7.{ }Their{ }Galois{ }realizations{ }use{ }the{ }historical{ }attachment{ }and{ }local{ }compatibility{ }theorems{ }specified{ }below.

\arithmeticsubsection{The normalizations and the Galois representation}

Use{ }geometric{ }Artin{ }reciprocity.{ }If{ }\begin{math}\eta\end{math}{ }is{ }an{ }algebraic{ }Hecke{ }character{ }with
infinite{ }monomial{ }\begin{math}\prod_{\sigma}\sigma^{\mathnormal{m}_{\sigma}}\end{math},{ }write{ }\begin{math}\iota\end{math}{ }for{ }the
coefficient{ }identification.{ }On{ }finite{ }ideles{ }use
\begin{displaymath}
 \widehat\eta(\operatorname{Art}\mathnormal{x}) =
 \iota(\eta_{\mathnormal{f}}(\mathnormal{x}))\prod_{\mathnormal{w} \mid \mathnormal{p}}\prod_{\sigma\leadsto \mathnormal{w}}
 (\iota\sigma)(\mathnormal{x}_{\mathnormal{w}})^{\mathnormal{m}_{\sigma}}.
\end{displaymath}
The{ }two{ }factors{ }cancel{ }on{ }a{ }principal{ }idele.{ }On{ }an{ }open{ }subgroup{ }of{ }the
integral{ }ideles{ }the{ }smooth{ }part{ }is{ }trivial.{ }Finiteness{ }of{ }the{ }ray{ }class{ }group
then{ }needs{ }only{ }finitely{ }many{ }additional{ }values{ }to{ }define{ }the{ }character{ }over
a{ }finite{ }coefficient{ }field.{ }Compactness{ }of{ }the{ }resulting{ }class{ }group{ }image
forces{ }valuation{ }zero.{ }Locally,{ }divide{ }out{ }the{ }finite{ }unit{ }character{ }extended
by{ }\begin{math}1\end{math}{ }at{ }a{ }uniformizer.{ }The{ }locally{ }algebraic{ }character{ }calculation
[\bref{28}, Propositions B.3-B.4] gives a crystalline character with filtration
jumps{ }\begin{math}-\mathnormal{m}_{\sigma}\end{math}{ }and{ }smooth{ }uniformizer{ }value{ }for{ }the{ }residue-degree{ }power
of{ }Frobenius.{ }Putting{ }the{ }finite{ }part{ }back{ }gives{ }a{ }potentially{ }crystalline
character{ }and{ }restores{ }its{ }smooth{ }inertial{ }parameter.{ }In{ }particular{ }\begin{math}\chi\end{math},
the{ }cyclotomic{ }character,{ }has{ }jump{ }\begin{math}-1\end{math}{ }and{ }geometric{ }Frobenius{ }value
\begin{math}\mathnormal{q}^{-1}\end{math}{ }away{ }from{ }\begin{math}\mathnormal{p}\end{math}.

For{ }a{ }norm-one{ }character{ }\begin{math}\mathnormal{b}\end{math}{ }of{ }weight{ }\begin{math}\mathnormal{c}_{\tau}\end{math}{ }the{ }base{ }change{ }is
\begin{math}\mathnormal{b}^{\mathrm{bc}}(\mathnormal{x}) = \mathnormal{b}(\mathnormal{x}/\mathnormal{x}^{\mathnormal{c}})\end{math}.{ }Thus
\begin{math}\mathnormal{b}^{\mathrm{bc}}\upsilon^{-\mathnormal{k}}|\cdot|^{\mathnormal{h}-\mathnormal{k}/2}\end{math}{ }has{ }exponents
\begin{math}(\mathnormal{h}+\mathnormal{c}_{\tau}-\mathnormal{k},\mathnormal{h}-\mathnormal{c}_{\tau})\end{math}{ }on{ }a{ }CM{ }pair,{ }in{ }the{ }convention{ }for{ }\begin{math}\upsilon\end{math}{ }fixed{ }above.
For{ }\begin{math}\mathnormal{a} = \upsilon_{\mathnormal{U}(1)}^{\mathnormal{r}_{-}}\end{math}{ }substitute{ }\begin{math}(\mathnormal{b},\mathnormal{k},\mathnormal{h}) = (\mathnormal{a}^{-1},-\mathnormal{r}',0)\end{math}.
This{ }changes{ }the{ }upper{ }jumps{ }by{ }\begin{math}(-\mathnormal{u},-\mathnormal{r}_{-})\end{math},{ }\begin{math}\mathnormal{u} = \mathnormal{r}'-\mathnormal{r}_{-}\end{math}.
The{ }lower{ }normalizer{ }uses{ }\begin{math}((\mu_{\mathnormal{j}}^{0})^{-1},0,(\mathnormal{r}'-\mathnormal{t}')/2)\end{math}{ }and{ }changes{ }the
jump{ }by{ }\begin{math}-(\mathnormal{r}'-\mathnormal{t}')/2-\varepsilon_{\sigma} \mathnormal{w}_{\mathnormal{j}}\end{math},{ }where
\begin{math}\varepsilon_{\sigma} = 1\end{math}{ }on{ }the{ }chosen{ }CM{ }type{ }and{ }\begin{math}-1\end{math}{ }on{ }its{ }conjugate.

The{ }passage{ }to{ }a{ }definite{ }group{ }uses{ }the{ }preceding{ }Hecke{ }trace{ }comparison.
For{ }a{ }finite{ }list{ }of{ }joint{ }eigencharacters,{ }to{ }isolate{ }\begin{math}\xi\end{math},{ }choose{ }for{ }each
\begin{math}\xi'\neq \xi\end{math}{ }an{ }operator{ }\begin{math}\mathnormal{D}_{\xi'}\end{math}{ }distinguishing{ }the{ }two{ }and{ }multiply
\begin{displaymath}
 \prod_{\xi'\neq \xi}
 \frac{\mathnormal{D}_{\xi'}-\xi'(\mathnormal{D}_{\xi'})}{\xi(\mathnormal{D}_{\xi'})-\xi'(\mathnormal{D}_{\xi'})}.
\end{displaymath}
On{ }the{ }semisimplification{ }its{ }trace{ }is{ }the{ }desired{ }multiplicity.{ }This{ }explains
why{ }a{ }comparison{ }for{ }the{ }Hecke{ }algebra,{ }with{ }the{ }finite{ }type{ }projections
retained,{ }suffices.{ }Compactness{ }of{ }the{ }definite{ }real{ }groups{ }then{ }gives{ }the
specified{ }constituent{ }of{ }algebraic{ }weight.{ }The{ }field{ }hypotheses{ }used{ }for
[\bref{91}, Theorem 4.2 and Corollary 4.3] include the CM extension
\begin{math}\mathnormal{E} = \mathnormal{F}(\mathnormal{i})\end{math}{ }unramified{ }at{ }finite{ }places,{ }the{ }degree{ }restriction,{ }the{ }prescribed
definite{ }group{ }and{ }hyperspecial{ }level{ }at{ }nonsplit{ }places.{ }Split{ }level{ }may
include{ }places{ }above{ }\begin{math}\mathnormal{p}\end{math}.

Here{ }is{ }the{ }additional{ }local{ }information{ }needed{ }beyond{ }a{ }Frobenius{ }trace.
For{ }rank{ }\begin{math}\mathnormal{a}_{0}\end{math}{ }write{ }the{ }transferred{ }spectrum,{ }by{ }the{ }discrete{ }spectrum
classification [\bref{71}], as a sum of Speh blocks of sizes \begin{math}\mathnormal{a}_{\mathnormal{i}} \mathnormal{d}_{\mathnormal{i}}\end{math}, with cuspidal
seeds{ }\begin{math}\sigma_{\mathnormal{i}}\end{math}.{ }For{ }\begin{math}0 \leq \mathnormal{k} < \mathnormal{d}_{\mathnormal{i}}\end{math}{ }put
\begin{displaymath}
 \nu_{ik} = (\mathnormal{d}_{\mathnormal{i}}-1)/2-\mathnormal{k},\qquad \mathnormal{t}_{ik} = \nu_{ik}+(\mathnormal{a}_{\mathnormal{i}}-\mathnormal{a}_{0})/2.
\end{displaymath}
The{ }split{ }standard{ }parameters{ }are{ }the{ }sums{ }of{ }the{ }seed{ }parameters{ }twisted
by{ }\begin{math}\nu_{ik}\end{math}.{ }Conjugate{ }duality{ }of{ }the{ }discrete{ }blocks{ }passes{ }to{ }their
seeds{ }by{ }uniqueness.{ }The{ }infinitesimal{ }characters{ }of{ }the{ }whole{ }system{ }are
distinct{ }in{ }\begin{math}(\mathnormal{a}_{0}-1)/2+\mathbf{Z}\end{math}.{ }Moving{ }each{ }shifted{ }seed{ }by
\begin{math}(\mathnormal{a}_{\mathnormal{i}}-\mathnormal{a}_{0})/2\end{math}{ }therefore{ }gives{ }the{ }regular{ }algebraic{ }lattice{ }for{ }rank{ }\begin{math}\mathnormal{a}_{\mathnormal{i}}\end{math}.
Use the polarized cuspidal attachment [\bref{9}, Theorem 2.1.1] with the direct-sum
construction [\bref{3}] on \begin{math}\sigma_{\mathnormal{i}}|\det|^{\mathnormal{t}_{ik}}\end{math}. Its total local
twist{ }is{ }\begin{math}\mathnormal{t}_{ik}+(1-\mathnormal{a}_{\mathnormal{i}})/2 = \nu_{ik}+(1-\mathnormal{a}_{0})/2\end{math}.
Spherical{ }fixed{ }vectors{ }in{ }a{ }subquotient{ }require{ }them{ }in{ }the{ }induction
by{ }compact{ }averaging,{ }hence{ }in{ }each{ }inducing{ }representation{ }by{ }Iwasawa
decomposition.{ }At{ }spherical{ }places{ }this{ }supplies{ }the{ }unramified{ }or{ }crystalline
property{ }of{ }the{ }direct{ }sum.

Indeed{ }for{ }Satake{ }roots{ }\begin{math}\alpha_{\mathnormal{j}}\end{math}{ }the{ }\begin{math}\mathnormal{i}\end{math}th{ }signed{ }Hecke{ }coefficient
[\bref{41}] is
\begin{displaymath}
 (-1)^{\mathnormal{i}} \mathnormal{q}^{\mathnormal{i}(\mathnormal{i}-1)/2}\mathnormal{q}^{\mathnormal{i}(\mathnormal{a}_{0}-\mathnormal{i})/2}\mathnormal{e}_{\mathnormal{i}}(\alpha)
 = (-1)^{\mathnormal{i}} \mathnormal{e}_{\mathnormal{i}}(\mathnormal{q}^{(\mathnormal{a}_{0}-1)/2}\alpha).
\end{displaymath}
So{ }the{ }two{ }attachments{ }agree{ }on{ }a{ }dense{ }Frobenius{ }set.{ }Degree-one{ }primes
suffice{ }by{ }Chebotarev{ }since{ }higher{ }residue{ }degrees{ }have{ }density{ }zero.
Brauer-Nesbitt{ }identifies{ }the{ }semisimple{ }representations.{ }One{ }may{ }now{ }use
the{ }split{ }local{ }Frobenius-semisimplified{ }Weil-Deligne{ }compatibility{ }of
[\bref{91}], including above \begin{math}\mathnormal{p}\end{math}, on this same representation. At crystalline
places{ }the{ }operator{ }is{ }the{ }residue-degree{ }power{ }of{ }crystalline{ }Frobenius.
The{ }jump{ }pair{ }at{ }weight{ }\begin{math}\lambda_{\mathnormal{j}}\end{math},{ }numbered{ }from{ }\begin{math}1\end{math},{ }is
\begin{math}(\mathnormal{j}-1-\lambda_{\mathnormal{j}},\lambda_{\mathnormal{j}}+\mathnormal{a}_{0}-\mathnormal{j})\end{math}.{ }The{ }determinant{ }acquires{ }the{ }norm
factor{ }\begin{math}|\cdot|^{-\binom{\mathnormal{a}_{0}}{2}}\end{math}{ }and{ }the{ }polarization{ }is
\begin{math}\mathnormal{R}^{\mathnormal{c}} \simeq \mathnormal{R}^{\vee}\chi^{1-\mathnormal{a}_{0}}\end{math}.{ }The{ }upper{ }normalization{ }adds{ }\begin{math}\mathnormal{r}'\end{math}{ }to
the{ }polarization{ }exponent,{ }leaving{ }\begin{math}1-\mathnormal{t}'\end{math}.

\arithmeticsubsection{Types, jumps and the genuine summand}

The type test uses Green's finite cuspidal labels [\bref{40}] and depth-zero
cuspidals [\bref{74}]. Taking invariants of the reduction kernel is exact in
characteristic{ }zero.{ }Iwasawa{ }decomposition{ }identifies{ }these{ }invariants{ }on
induction{ }with{ }finite{ }parabolic{ }induction.{ }Frobenius{ }reciprocity{ }therefore
tests{ }the{ }same{ }finite{ }cuspidal{ }support.{ }In{ }the{ }multisegment{ }description
[\bref{100}, \bref{48}] each{ }segment{ }of{ }length{ }greater{ }than{ }one{ }repeats{ }an{ }inertial{ }orbit.
The{ }squarefree{ }part{ }precludes{ }this{ }and{ }is{ }disjoint{ }from{ }the{ }determinant
slots.{ }In{ }a{ }repeated{ }rank-one{ }orbit{ }a{ }longer{ }segment{ }contributes{ }a{ }finite
Steinberg factor [\bref{83}]. Restriction of a determinant character to its Levi
is still a determinant character, so finite reciprocity [\bref{86}] excludes that
factor{ }on{ }the{ }prescribed{ }projection.{ }This{ }is{ }the{ }reason{ }the{ }monodromy
operator{ }vanishes{ }in{ }the{ }stated{ }type{ }test.{ }The{ }depth-zero{ }parameter
[\bref{23}, \bref{24}, \bref{1}] has{ }unramified{ }rectifier,{ }so{ }the{ }tame{ }values{ }are{ }obtained{ }by
raising{ }each{ }Teichm\"uller{ }label{ }root{ }to{ }the{ }tame-symbol{ }exponent,{ }with
the reciprocity convention of [\bref{64}].

At{ }\begin{math}\mathnormal{q} = \mathnormal{g}_{\mathnormal{i}} \neq \mathnormal{p}\end{math}{ }these{ }values{ }have{ }orders{ }dividing{ }\begin{math}\mathnormal{q}^{\mathnormal{a}}-1\end{math},{ }\begin{math}\mathnormal{a} \leq \mathnormal{r}\end{math},
hence{ }dividing{ }the{ }selected{ }group{ }order{ }\begin{math}\mathnormal{G}\end{math}.{ }At{ }\begin{math}\mathnormal{q} = \mathnormal{p}\end{math}{ }the{ }Weil{ }inertia
values{ }have{ }unramified{ }coefficient{ }degrees{ }at{ }most{ }\begin{math}\mathnormal{r}\end{math}.{ }Multiplying{ }their
minimal{ }polynomials{ }gives{ }the{ }common{ }monic{ }annihilator{ }of{ }degree{ }at{ }most
\begin{math}(\mathnormal{r}+\mathnormal{t})\mathnormal{r}\end{math}{ }for{ }a{ }fixed{ }inertia{ }element.{ }At{ }a{ }new{ }marked{ }place{ }there{ }are
only{ }two{ }characters.{ }With{ }\begin{math}\psi\end{math}{ }the{ }inverse{ }fitted{ }avatar,{ }semisimplicity
of{ }the{ }finite{ }inertia{ }action{ }gives
\begin{displaymath}
 (\mathnormal{N}_{\mathnormal{x}}(\mathnormal{s})-\psi(\mathnormal{s})\mathnormal{I})(\mathnormal{N}_{\mathnormal{x}}(\mathnormal{s})-\mathnormal{I}) = 0,\qquad
 \det \mathnormal{N}_{\mathnormal{x}}(\mathnormal{s}) = \psi(\mathnormal{s})^{\mathnormal{r}'} .
\end{displaymath}
These{ }tests{ }also{ }apply{ }to{ }the{ }other{ }packets.{ }Only{ }genuine{ }lifts{ }carry{ }the
direct-sum{ }assertion{ }below.

For{ }the{ }full{ }target,{ }number{ }positions{ }\begin{math}\mathnormal{P}\end{math}{ }from{ }\begin{math}0\end{math},{ }and{ }put{ }\begin{math}\mathnormal{P} = \mathnormal{q}\end{math}{ }for
\begin{math}\mathnormal{q} < \mathnormal{u}\end{math},{ }\begin{math}\mathnormal{P} = \mathnormal{q}+\mathnormal{t}\end{math}{ }otherwise.{ }Starting{ }at{ }the{ }\begin{math}\mathnormal{t}\end{math}{ }zero{ }entries{ }of{ }the
highest{ }weight{ }and{ }summing{ }adjacent{ }column{ }differences
\begin{math}\varsigma_{\mathnormal{q}-1}-\varsigma_{\mathnormal{q}}-1\end{math}{ }on{ }the{ }active{ }branches{ }gives
\begin{math}\lambda'_{\mathnormal{P}} = \varsigma_{\mathnormal{q}}+\mathnormal{w}_{\mathnormal{j}}-\mathnormal{u}+\mathnormal{P}-\lfloor \mathnormal{t}/2\rfloor\end{math}.
The{ }adjacent{ }boundary{ }entries{ }are{ }\begin{math}\varsigma_{\mathnormal{u}-1}+\mathnormal{w}_{\mathnormal{j}}-1-\lfloor \mathnormal{t}/2\rfloor\end{math}
and{ }\begin{math}\varsigma_{\mathnormal{u}}+\mathnormal{w}_{\mathnormal{j}}+\lceil \mathnormal{t}/2\rceil\end{math}{ }when{ }those{ }branches{ }occur.
Substitution{ }into{ }\begin{math}(\mathnormal{P}-\lambda'_{\mathnormal{P}},\lambda'_{\mathnormal{P}}+\mathnormal{n}-1-\mathnormal{P})+(-\mathnormal{u},-\mathnormal{r}_{-})\end{math}
gives{ }the{ }two{ }active{ }values
\begin{displaymath}
 \mathnormal{u}_{\mathnormal{q}}(\sigma) = \lfloor \mathnormal{t}/2\rfloor-\varepsilon_{\sigma}(\varsigma_{\mathnormal{q}}+\mathnormal{w}_{\mathnormal{j}}).
\end{displaymath}
At{ }\begin{math}\mathnormal{P} = \mathnormal{u}+\mathnormal{i}\end{math}{ }one{ }obtains{ }\begin{math}(\mathnormal{i},\mathnormal{t}-1-\mathnormal{i})\end{math}.{ }In{ }the{ }sharp{ }case
\begin{math}\lambda'_{0} = \mathnormal{c}_{\mathfrak{p}}-\mathnormal{z}\end{math}{ }with{ }shift{ }\begin{math}(-1,0)\end{math}{ }gives
\begin{math}\mathnormal{z}-1-\varepsilon_{\sigma} \mathnormal{c}_{\mathfrak{p}}\end{math}{ }and{ }the{ }string{ }\begin{math}0,\ldots,2\mathnormal{z}-2\end{math}.
The{ }lower{ }shifts{ }give{ }the{ }same{ }active{ }values.{ }Every{ }active{ }pair{ }sums{ }to
\begin{math}\mathnormal{t}'-1\end{math},{ }so{ }at{ }most{ }\begin{math}\mathnormal{r}'\end{math}{ }jumps{ }per{ }CM{ }pair{ }are{ }negative.

Write{ }\begin{math}\operatorname{sr}_{\mathnormal{v}} \mathnormal{P}(\mathnormal{X}) = \mathnormal{v}^{\deg \mathnormal{P}}\mathnormal{P}(\mathnormal{X}/\mathnormal{v})\end{math}.
Use{ }the{ }last{ }root{ }calculation{ }of{ }the{ }rectangular{ }vacuum{ }identity,{ }with{ }\begin{math}\mathnormal{e} = \mathnormal{t}'\end{math}{ }the{ }rank{ }difference.{ }The{ }spherical{ }identity{ }from{ }D.10.2{ }is
\begin{displaymath}
 \operatorname{sr}_{\mathnormal{A}_{\mathnormal{w}}^{-1}}\mathnormal{Q}_{\mathnormal{w}}(\mathnormal{X})
 = \prod_{\mathnormal{i} = 0}^{\mathnormal{t}'-1}(\mathnormal{X}-\mathnormal{q}^{\mathnormal{i}})\operatorname{sr}_{\mathnormal{q}^{\mathnormal{t}'}/\mathnormal{B}_{\mathnormal{w}}}\mathnormal{P}_{\mathnormal{w}}(\mathnormal{X}).
\end{displaymath}
The{ }two{ }scalar{ }factors{ }equal{ }the{ }upper{ }and{ }lower{ }normalizing{ }values,{ }the
latter{ }including{ }\begin{math}\psi\end{math}{ }on{ }a{ }trial{ }twist.{ }Taking{ }minus{ }the{ }next-to-leading
coefficient{ }and{ }using{ }density{ }gives{ }(D.61),
\[
 \NumberedFormula{\operatorname{tr}\mathnormal{N}_{\theta}(\mathnormal{g}) = \psi(\mathnormal{g})\operatorname{tr}\mathnormal{T}(\mathnormal{g})+
 \sum_{\mathnormal{i} = 0}^{\mathnormal{t}'-1}\chi(\mathnormal{g})^{-\mathnormal{i}}.}\tag{D.61}
\]
Brauer-Nesbitt{ }now{ }permits{ }the{ }lattice
\begin{math}\mathnormal{T}\psi \oplus \bigoplus_{\mathnormal{i}}\mathcal{O}(-\mathnormal{i})\end{math}{ }on{ }that{ }lift,{ }writing{ }\begin{math}\mathnormal{T}\end{math}{ }also
for{ }a{ }stable{ }lattice.{ }To{ }obtain{ }finite{ }coefficients,{ }exhaust
\begin{math}\overline{\mathbf{Q}}_{\mathnormal{p}}\end{math}{ }by{ }countably{ }many{ }finite{ }Galois{ }extensions
(Krasner{ }approximation{ }by{ }rational{ }polynomials).{ }The{ }corresponding{ }closed
preimages{ }cover{ }the{ }compact{ }Galois{ }group.{ }Baire{ }gives{ }an{ }open{ }subgroup
in{ }one{ }field{ }and{ }finitely{ }many{ }coset{ }representatives{ }finish{ }the{ }extension.
The{ }span{ }of{ }translates{ }of{ }a{ }standard{ }lattice{ }is{ }bounded{ }by{ }compactness.

\arithmeticsubsection{Primitive inertia and the cost of integral relations}

At{ }a{ }helper{ }\begin{math}\mathnormal{q} = \mathnormal{g}_{\mathnormal{i}} \neq \mathnormal{p}\end{math}{ }the{ }primitive{ }orbit{ }of{ }length{ }\begin{math}\mathnormal{r}\end{math}{ }survives{ }the
weight-zero{ }scaling{ }since{ }\begin{math}\mathnormal{M}_{\omega}^{2} \mid \mathnormal{q}-1\end{math}.{ }In{ }generator{ }coordinates
the{ }added{ }exponent{ }is{ }divisible{ }by{ }every{ }prime{ }dividing{ }\begin{math}\mathnormal{q}^{\mathnormal{r}}-1\end{math}.
Reduction{ }can{ }discard{ }only{ }a{ }\begin{math}\mathnormal{p}\end{math}-power.{ }As{ }\begin{math}\mathnormal{r}\end{math}{ }is{ }a{ }power{ }of{ }\begin{math}3\end{math},{ }a{ }shorter
orbit{ }would{ }imply,{ }for{ }\begin{math}\mathnormal{s} = \mathnormal{r}/3\end{math},{ }that{ }\begin{math}(\mathnormal{q}^{\mathnormal{r}}-1)/(\mathnormal{q}^{\mathnormal{s}}-1) = \mathnormal{q}^{2\mathnormal{s}}+\mathnormal{q}^{\mathnormal{s}}+1\end{math}
is{ }a{ }\begin{math}\mathnormal{p}\end{math}-power.{ }It{ }is{ }greater{ }than{ }\begin{math}3\end{math}{ }and{ }congruent{ }to{ }\begin{math}3\end{math}{ }modulo{ }\begin{math}9\end{math}.
Projection{ }by{ }interpolation{ }onto{ }the{ }distinct{ }residual{ }eigenlines{ }followed
by{ }powers{ }of{ }the{ }cycling{ }Frobenius{ }gives{ }all{ }matrix{ }units{ }up{ }to{ }units.
Nakayama{ }lifts{ }this{ }span{ }to{ }\begin{math}\operatorname{Mat}_{\mathnormal{r}'}(\mathcal{O})\end{math}.
In{ }rank{ }one{ }the{ }assertion{ }is{ }immediate.{ }The{ }inertia{ }power{ }with{ }exponent
\begin{math}(\mathnormal{q}^{\mathnormal{r}}-1)/(\mathnormal{q}-1)\end{math}{ }acts{ }by{ }a{ }scalar{ }of{ }order{ }\begin{math}\mathnormal{q}-1\end{math}.{ }The{ }sharp{ }scalar{ }has
order{ }\begin{math}\mathnormal{M}_{\omega}/\gcd(\mathnormal{M}_{\omega},\mathnormal{j})\end{math}.{ }The{ }surviving{ }\begin{math}2\end{math}-{ }or{ }\begin{math}5\end{math}-part{ }and
\begin{math}\mathnormal{m}(4\mathnormal{r}+2) < 2^{\mathnormal{s}_{0}+6}\end{math}{ }force{ }residual{ }order{ }\begin{math}> 4\mathnormal{r}'+2\end{math}.

The{ }inverse{ }\begin{math}\mathnormal{r}'\end{math}th{ }Frobenius{ }power{ }is{ }scalar,{ }since{ }it{ }commutes{ }with
inertia{ }and{ }Frobenius.{ }Polarization{ }and{ }the{ }perfect{ }trace{ }pairing{ }give
\begin{math}\mathnormal{T}(cg^{-1}\mathnormal{c}) = \chi(\mathnormal{g})^{\mathnormal{t}'-1}\alpha \mathnormal{I}\end{math}{ }for{ }\begin{math}\mathnormal{T}(\mathnormal{g}) = \alpha \mathnormal{I}\end{math}.{ }The{ }scalar
comparison{ }thus{ }costs{ }\begin{math}\mathnormal{r}'\mathnormal{v}_{\mathnormal{p}}(\mathnormal{q}^{\mathnormal{r}'\mathnormal{t}'}-1) \leq \mathnormal{r}'\mathnormal{v}_{\mathnormal{p}}(\mathnormal{G})\end{math}.
At{ }an{ }old{ }prime{ }a{ }nontrivial{ }eigenvalue{ }\begin{math}\lambda\end{math}{ }satisfies
\begin{math}\lambda^{\mathnormal{D}} = 1\end{math},{ }\begin{math}\mathnormal{D} = \mathnormal{q}^{\mathnormal{a}}-1 \mid \mathnormal{G}\end{math}.{ }Evaluating{ }\begin{math}(\mathnormal{X}^{\mathnormal{D}}-1)/(\mathnormal{X}-1)\end{math}{ }at
\begin{math}\lambda\end{math}{ }and{ }\begin{math}1\end{math}{ }proves{ }\begin{math}\lambda-1 \mid \mathnormal{D}\end{math}.
This{ }gives{ }the{ }old-prime{ }eigenvalue{ }valuation{ }bound{ }for{ }each{ }reading{ }with{ }\begin{math}\mathnormal{c}_{\mathnormal{p}} = \mathnormal{v}_{\mathnormal{p}}(\mathnormal{G})+2^{-\mathnormal{p}}\end{math}.
A{ }cocycle{ }is{ }determined{ }by{ }its{ }tame{ }inertia{ }and{ }Frobenius{ }values{ }since
wild{ }inertia{ }contributes{ }no{ }maps{ }to{ }a{ }finite{ }\begin{math}\mathnormal{p}\end{math}-module.{ }If{ }the{ }first
value{ }vanishes,{ }the{ }tame{ }relation{ }puts{ }the{ }second{ }in{ }the{ }kernel{ }of
\begin{math}\mathnormal{T}(\tau)-1\end{math}.{ }Smith{ }reduction{ }gives{ }directly
\begin{displaymath}
 \operatorname{length}\operatorname{Hom}(\mathcal{O}^{\mathnormal{r}'}/\mathnormal{J},\mathcal{O}/\mathnormal{P})
 = \sum_{\mathnormal{i}}\min(\mathnormal{a}_{\mathnormal{i}},\mathnormal{v}_{\mathcal{O}}(\mathnormal{P})),
\end{displaymath}
where{ }a{ }missing{ }Smith{ }direction{ }has{ }\begin{math}\mathnormal{a}_{\mathnormal{i}} = \infty\end{math}.{ }Hence{ }the{ }kernel{ }costs
at{ }most{ }the{ }normalized{ }determinant{ }valuation.{ }The{ }old{ }primes,{ }polar
comparison{ }and{ }two{ }extra{ }determinants{ }together{ }cost{ }at{ }most{ }\begin{math}(4\mathnormal{f}+3)\mathnormal{r}'\mathnormal{c}_{\mathnormal{p}}\end{math}.

For{ }a{ }local{ }field{ }\begin{math}\mathnormal{K} = \mathnormal{E}_{\mathnormal{v}}\end{math}{ }above{ }\begin{math}\mathnormal{p}\end{math},{ }let{ }\begin{math}\mathnormal{Z}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{L})\end{math}{ }be{ }the{ }integral
cocycles{ }whose{ }rational{ }class{ }dies{ }over{ }\begin{math}\mathnormal{B}_{\mathrm{cris}}\end{math}.{ }For{ }\begin{math}\mathnormal{V} = \mathnormal{L}[1/\mathnormal{p}]\end{math}
of rank \begin{math}\mathnormal{R}\end{math}, Bloch-Kato [\bref{18}, Corollary 3.8.4] gives
\begin{math}\dim H_{\mathnormal{f}}^{1} = \dim H^{0}+\dim D_{\mathrm{dR}}(\mathnormal{V})/\operatorname{Fil}^{0}\end{math}.
Adding{ }coboundaries{ }cancels{ }\begin{math}\dim H^{0}\end{math},{ }proving{ }(D.62),
\[
 \NumberedFormula{\operatorname{rank}\mathnormal{Z}_{\mathnormal{f}}^{1} = \mathnormal{R}+\dim D_{\mathrm{dR}}(\mathnormal{V})/\operatorname{Fil}^{0}
 \leq (1+[\mathnormal{K}:\mathbf{Q}_{\mathnormal{p}}])\mathnormal{R}.}\tag{D.62}
\]
Finiteness{ }and{ }torsion-freeness{ }give{ }freeness.{ }For{ }the{ }row{ }the{ }total
second{ }term{ }over{ }\begin{math}\mathnormal{v} \mid \mathnormal{p}\end{math}{ }is{ }at{ }most{ }\begin{math}fr'\end{math}{ }by{ }the{ }jump-pair{ }computation.

\arithmeticsubsection{Why the local problem is a cup-product estimate}

Use{ }\begin{math}\mathnormal{L} = \mathnormal{T}\psi\end{math}{ }or{ }\begin{math}\mathcal{O}(-\mathnormal{a})\end{math}{ }and{ }\begin{math}\mathnormal{L}^{\dagger} = \mathnormal{L}^{\vee}(1)\end{math}.
Define{ }\begin{math}\mathcal{H} \subset \mathnormal{Z}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{L}^{\dagger})\end{math}{ }by{ }requiring{ }vanishing{ }of
cups{ }modulo{ }every{ }\begin{math}\mathnormal{p}^{\mathnormal{M}}\end{math}{ }against{ }images{ }of{ }\begin{math}\mathnormal{Z}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{Y})\end{math}{ }under{ }every
equivariant{ }\begin{math}\mathnormal{Y} \to \mathnormal{L}/\mathnormal{p}^{\mathnormal{M}}\end{math},{ }for{ }lattices{ }\begin{math}\mathnormal{Y}\end{math}{ }with{ }the{ }allowed{ }rational
local{ }jumps{ }and{ }inertia.{ }Coefficient{ }functionals{ }are{ }understood.{ }Write
\begin{math}\mathcal{B} = \bigoplus_{\mathnormal{x}}\operatorname{Mat}(\mathnormal{N}_{\mathnormal{x}})\end{math}{ }with{ }left{ }action{ }and
\begin{math}\mathnormal{C} = \langle \mathnormal{b}(\mathnormal{g})\rangle_{\mathcal{O}}\end{math},{ }\begin{math}\mathnormal{b}(\mathnormal{g}) = (\mathnormal{N}_{\mathnormal{x}}(\mathnormal{g})-1)_{\mathnormal{x}}\end{math}.
A{ }cocycle{ }respecting{ }the{ }tuple{ }relations{ }induces{ }\begin{math}\mathnormal{C} \to \mathnormal{L}/\mathnormal{p}^{\mathnormal{M}}\end{math},
equivariant{ }because{ }\begin{math}gb(\mathnormal{h}) = \mathnormal{b}(gh)-\mathnormal{b}(\mathnormal{g})\end{math}.{ }Choose{ }\begin{math}\mathnormal{k}\end{math}{ }such{ }that
\begin{math}\mathnormal{p}^{\mathnormal{k}}(\mathnormal{C}[1/\mathnormal{p}] \cap \mathcal{B}) \subset \mathnormal{C}\end{math}.{ }Then
\begin{math}\mathnormal{C} \cap \mathnormal{p}^{\mathnormal{M}+\mathnormal{k}}\mathcal{B} \subset \mathnormal{p}^{\mathnormal{M}} \mathnormal{C}\end{math}{ }and{ }extension{ }by{ }zero{ }to
\begin{math}\mathnormal{Y} = \mathnormal{C}+\mathnormal{p}^{\mathnormal{M}+\mathnormal{k}}\mathcal{B}\end{math}{ }is{ }well-defined.{ }Its{ }rationalization{ }is{ }the
direct{ }sum{ }of{ }the{ }original{ }columns.{ }The{ }tuple{ }is{ }rationally{ }the{ }coboundary
of{ }the{ }identity{ }matrices,{ }so{ }its{ }cocycle{ }is{ }finite.

Pair{ }by{ }trace{ }times{ }a{ }generator{ }of{ }the{ }inverse{ }different{ }to{ }obtain{ }a{ }perfect
coefficient{ }duality.{ }The{ }two{ }finite{ }cocycle{ }reductions{ }are{ }orthogonal{ }by
[\bref{18}, Proposition 3.8] and torsion-freeness of \begin{math}\mathnormal{H}^{2}(\mathnormal{K},\mathcal{O}(1))\end{math}.
They{ }are{ }saturated{ }before{ }reduction,{ }since{ }division{ }of{ }a{ }pointwise{ }divisible
cocycle{ }preserves{ }its{ }rational{ }finite{ }condition.{ }Their{ }normalized{ }lengths
sum{ }to{ }\begin{math}\mathnormal{M}(2+[\mathnormal{K}:\mathbf{Q}_{\mathnormal{p}}])\mathnormal{R}\end{math},{ }since{ }jumps{ }\begin{math}\mathnormal{j},-1-\mathnormal{j}\end{math}{ }contribute{ }exactly
one{ }negative{ }member.{ }For{ }the{ }full{ }finite{ }cocycle{ }groups,{ }local{ }Euler
characteristic and Tate duality [\bref{88}] give the same sum after adding
coboundaries,{ }which{ }cancel{ }the{ }\begin{math}\mathnormal{H}^{0}\end{math}{ }terms.{ }Thus{ }the{ }finite{ }reductions
are{ }exact{ }annihilators{ }modulo{ }coboundaries.{ }The{ }tuple{ }quotient{ }by{ }the
finite{ }relations{ }injects{ }into{ }the{ }dual{ }of{ }the{ }reduction{ }of
\begin{math}\mathnormal{Z}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{L}^{\dagger})/\mathcal{H}\end{math}.

For{ }\begin{math}\mathnormal{F}:\mathnormal{Y} \to \mathnormal{L}/\mathnormal{p}^{\mathnormal{M}}\end{math}{ }take{ }the{ }graph{ }lattice
\begin{math}\mathnormal{D} = \{(\mathnormal{l},\mathnormal{y}):\mathnormal{l} \bmod \mathnormal{p}^{\mathnormal{M}} = \mathnormal{F}(\mathnormal{y})\}\end{math}.{ }A{ }pair{ }of{ }dual{ }cocycles{ }\begin{math}\mathnormal{c},\mathnormal{b}\end{math}{ }with
\begin{math}\mathnormal{b} \equiv \mathnormal{F}^{\dagger} \mathnormal{c} \bmod \mathnormal{p}^{\mathnormal{M}}\end{math}{ }defines{ }the{ }integral{ }dual{ }cocycle
\begin{math}(\mathnormal{l},\mathnormal{y}) \mapsto (\mathnormal{c}(\mathnormal{l})-\mathnormal{b}(\mathnormal{y}))/\mathnormal{p}^{\mathnormal{M}}\end{math}.{ }Lifting{ }a{ }multiple{ }of{ }either{ }finite{ }class
through{ }the{ }corresponding{ }graph{ }projection{ }therefore{ }annihilates{ }that{ }multiple
of{ }the{ }cup,{ }by{ }the{ }same{ }rational{ }orthogonality.{ }This{ }is{ }the{ }origin{ }of
the{ }annihilator{ }exponents{ }below.{ }In{ }the{ }unramified{ }crystalline{ }case{ }of
labelled{ }width{ }\begin{math}\leq \mathnormal{p}-2\end{math},{ }shift{ }each{ }interval{ }by{ }a{ }crystalline{ }character
[\bref{38}] and apply Fontaine-Laffaille [\bref{39}, \bref{35}]. In the strict filtered
extension{ }lifting{ }problem{ }one{ }lifts{ }the{ }filtration{ }splitting{ }in{ }an{ }adapted
basis{ }and{ }lifts{ }the{ }divided{ }Frobenius{ }discrepancy{ }at{ }the{ }highest{ }step{ }\begin{math}\mathnormal{d}\end{math}
of{ }each{ }basis{ }vector.{ }At{ }lower{ }steps{ }\begin{math}\mathnormal{i}\end{math}{ }the{ }discrepancy{ }must{ }be{ }multiplied
by{ }\begin{math}\mathnormal{p}^{\mathnormal{d}-\mathnormal{i}}\end{math},{ }exactly{ }the{ }divided{ }Frobenius{ }relation.{ }This{ }gives{ }zero{ }loss
in{ }that{ }range.

\arithmeticsubsection{Window arithmetic and the exceptional local estimates}

Write{ }\begin{math}\mathnormal{H} = \mathnormal{r}^{8}\end{math},{ }\begin{math}\mathnormal{Q}_{*} = \kappa \mathnormal{t}\end{math},{ }\begin{math}\mathnormal{B} = \mathnormal{b}_{1}\end{math},{ }\begin{math}\mathnormal{G}_{2} = \mathnormal{b}_{2}\end{math},
\begin{math}\delta = (2\mathnormal{j}+1)\mathnormal{H}-2\mathnormal{t}\end{math},{ }\begin{math}\mathnormal{W} = 4\mathnormal{t}\end{math},{ }\begin{math}\eta = \mathnormal{H}^{2}+1\end{math}.
The{ }far{ }centre{ }is{ }\begin{math}\beta = \mathnormal{B}+\delta\end{math}{ }or{ }\begin{math}\mathnormal{G}_{2}+\delta\end{math}{ }according{ }to{ }the
thick{ }or{ }thin{ }label.{ }On{ }each{ }embedding{ }the{ }far{ }jumps{ }have
\begin{math}-\varepsilon \mathnormal{u} \in[\beta,\beta+\mathnormal{W}]\end{math},{ }and{ }their{ }duals{ }have{ }the{ }opposite
sign.{ }The{ }last{ }\begin{math}\mathnormal{m}\end{math}{ }active{ }positions{ }of{ }a{ }full{ }row{ }have
\begin{math}\varsigma_{\mathnormal{q}}+\mathnormal{w}_{\mathnormal{j}} = (2\mathnormal{j}-2\mathnormal{i}+1)\mathnormal{H}\end{math},{ }\begin{math}1 \leq \mathnormal{i} \leq \mathnormal{m}\end{math}.{ }Thus{ }their{ }absolute
jumps{ }are{ }between{ }\begin{math}\mathnormal{H}/2\end{math}{ }and{ }\begin{math}\mathnormal{H}^{2}\end{math}.{ }The{ }other{ }positions{ }are{ }far.
The{ }sharp{ }row{ }has{ }none{ }in{ }the{ }low{ }interval{ }\begin{math}[-\eta,\eta]\end{math}.
Put{ }\begin{math}\mathnormal{x}_{\mathnormal{L}} = 1\end{math}{ }for{ }the{ }row{ }and{ }\begin{math}\mathnormal{t}\end{math}{ }for{ }a{ }Tate{ }slot.{ }In{ }the{ }row{ }case{ }at{ }most
\begin{math}\mu = \lfloor Rm/(\kappa \mathnormal{x}_{\mathnormal{L}})\rfloor\end{math}{ }dual{ }jumps{ }are{ }low.

Group{ }embeddings{ }by{ }their{ }readings{ }of{ }a{ }primitive{ }\begin{math}(\mathnormal{p}^{\mathnormal{f}_{\mathnormal{v}}}-1)\end{math}st
root{ }of{ }unity,{ }with{ }\begin{math}\mathnormal{f}_{\mathnormal{v}}\end{math}{ }the{ }residue{ }degree.{ }With{ }\begin{math}\sigma\end{math}{ }the
\begin{math}\mathnormal{p}\end{math}-power{ }permutation{ }of{ }these{ }letters,{ }a{ }separation{ }of{ }\begin{math}\mathnormal{a}\end{math}{ }positions
gives,{ }upon{ }restriction{ }to{ }roots{ }of{ }order{ }\begin{math}\mathnormal{N}_{1}' = \mathnormal{N}_{1}/\mathnormal{p}^{\mathnormal{v}_{\mathnormal{p}}(\mathnormal{N}_{1})}\end{math},
\[
 \NumberedFormula{ \tau_{\mathnormal{g}}/\tau_{\mathnormal{g}'} \equiv \varepsilon_{\mathnormal{g}}\varepsilon_{\mathnormal{g}'}\mathnormal{p}^{\mathnormal{a}} \bmod \mathnormal{N}_{1}'.}\tag{D.63}
\]
For{ }\begin{math}\mathnormal{p} \leq \mathnormal{Q}_{*}\end{math}{ }let{ }\begin{math}\mathnormal{J} = \lfloor\log_{\mathnormal{p}} \mathnormal{H}^{3}\rfloor\leq12\mathnormal{s}\end{math}.
Three{ }thick{ }readings{ }with{ }consecutive{ }gaps{ }\begin{math}\mathnormal{a},\mathnormal{b} \in[1,\mathnormal{J}]\end{math}{ }would{ }give
signed{ }powers{ }with{ }exponents{ }\begin{math}\mathnormal{b},\mathnormal{a}+\mathnormal{b} < 27\mathnormal{s}\end{math}{ }at{ }the{ }last{ }reading.{ }For{ }odd
\begin{math}\mathnormal{p}\end{math}{ }the{ }separation{ }of{ }short{ }powers{ }of{ }D.2{ }on{ }p.~\pageref{local:orbit}
applies{ }since{ }\begin{math}2^{\mathnormal{s}+1} \mid \mathnormal{N}_{1}'\end{math}{ }and{ }\begin{math}\mathnormal{a}+\mathnormal{b}\leq24\mathnormal{s}\end{math}.{ }For
\begin{math}\mathnormal{p} = 2\end{math}{ }the{ }common{ }thick{ }class{ }modulo{ }\begin{math}3^{\mathnormal{c}}\end{math}{ }would{ }give{ }\begin{math}4^{\mathnormal{b}}\equiv1\end{math},
impossible{ }since{ }\begin{math}\mathnormal{v}_{3}(4^{\mathnormal{b}}-1) = 1+\mathnormal{v}_{3}(\mathnormal{b})\end{math}{ }and{ }\begin{math}3^{\mathnormal{c}-1} > 27\mathnormal{s}\end{math}.
To{ }verify{ }the{ }valuation,{ }the{ }first{ }factor{ }\begin{math}4-1\end{math}{ }has{ }valuation{ }one.
Cubing{ }a{ }number{ }congruent{ }to{ }\begin{math}1\bmod3\end{math}{ }increases{ }that{ }valuation{ }by
one,{ }by{ }factoring{ }the{ }difference{ }of{ }cubes.{ }Raising{ }to{ }an{ }exponent
prime{ }to{ }three{ }leaves{ }it{ }unchanged.{ }Also{ }\begin{math}3^{\mathnormal{c}-1} > 27\mathnormal{s}\end{math}{ }by{ }the
choice{ }of{ }\begin{math}\mathnormal{c}\end{math}.{ }This{ }establishes{ }the{ }short-order{ }separation{ }of{ }thick{ }exponents.{ }The{ }common{ }thick{ }sign
at{ }conductor{ }primes{ }follows{ }from{ }splitting{ }in{ }the{ }quadratic{ }field{ }for
\begin{math}\mathnormal{p} \mid \mathnormal{N}_{1}\end{math}{ }and{ }from{ }\begin{math}-\mathnormal{d}^{\mathnormal{a}}\not\equiv1 \bmod \mathnormal{M}\end{math}{ }at{ }\begin{math}\mathnormal{p} = \mathnormal{d}\end{math}.

\paragraph{Scope of the comparison theorems.}
The{ }quantitative{ }integral{ }estimates{ }require{ }the{ }arguments{ }of
Calculations~D.17-D.18. In particular \v{C}oupek-Gazaki-Marmora [\bref{29}],
arXiv:2603.26035v3{ }(21{ }October{ }2026),{ }Proposition{ }3.4{ }gives{ }exactness
through{ }the{ }middle{ }with{ }last{ }cokernel{ }supported{ }at{ }\begin{math}(\mathnormal{p},\mathnormal{u})\end{math},{ }with{ }no
numerical{ }exponent{ }supplied{ }there.{ }Their{ }Theorem{ }3.14{ }gives{ }the
unit-quotient{ }surjectivity{ }used{ }below{ }in{ }the{ }one-sided{ }weight{ }range.
We{ }first{ }derive{ }the{ }quantitative{ }local{ }exponent{ }estimates{ }and{ }then{ }establish{ }the{ }integral{ }period-module{ }realizations{ }in{ }Calculations~D.17{ }and{ }D.18.

\paragraph{Tame places.}
At{ }\begin{math}\mathnormal{p} = \mathnormal{g}_{\mathnormal{i}}\end{math}{ }one{ }has{ }\begin{math}\mathnormal{K} = \mathbf{Q}_{\mathnormal{p}}\end{math}.{ }Choose{ }the{ }graph{ }or{ }dual{ }graph
so{ }that{ }the{ }jumps{ }lie{ }in{ }\begin{math}[-\eta_{*},\mathnormal{H}_{*}]\end{math},{ }with{ }\begin{math}\eta_{*} = \eta+1\end{math},
\begin{math}\mathnormal{H}_{*} = \mathnormal{B}+\delta+\mathnormal{W}+1\end{math}.{ }Set{ }\begin{math}\mathnormal{N} = (\mathnormal{r}+\mathnormal{t})\mathnormal{r}+1\end{math}{ }including{ }the{ }trivial{ }character.
The{ }largest{ }period{ }\begin{math}\mathnormal{q}\end{math}{ }of{ }a{ }ratio{ }of{ }inertia{ }characters{ }is{ }at{ }most{ }\begin{math}\mathnormal{N}^{2}\end{math}
by{ }taking{ }the{ }least{ }common{ }multiple{ }of{ }two{ }cycle{ }lengths.
Here{ }\begin{math}40(\mathnormal{H}_{*}\mathnormal{N}^{2}+\mathnormal{N}^{3}) < \mathnormal{p}\end{math}.{ }If{ }\begin{math}\mathnormal{a}\end{math}{ }is{ }the{ }least{ }common{ }multiple{ }of
all{ }periods,{ }the{ }splitting{ }extension{ }with{ }residue{ }degree{ }\begin{math}\mathnormal{a}\end{math}{ }and
\begin{math}\pi^{\mathnormal{e}} = -\mathnormal{p}\end{math},{ }\begin{math}\mathnormal{e} = \mathnormal{p}^{\mathnormal{a}}-1\end{math},{ }has{ }degree{ }prime{ }to{ }\begin{math}\mathnormal{p}\end{math}.
Averaging{ }is{ }therefore{ }integral.

Put{ }\begin{math}\mathnormal{v} = \mathnormal{u}^{\mathnormal{e}}\end{math},{ }\begin{math}\mathnormal{E}_{0} = \mathnormal{v}+\mathnormal{p}\end{math},{ }\begin{math}\mathnormal{L}_{\mathnormal{i}} = \mathcal{O}[[\mathnormal{u}]]\Phi \mathnormal{M}_{\mathnormal{i}}\end{math}{ }on{ }each
unramified{ }factor{ }of{ }the{ }covariant{ }Kisin{ }modules.{ }Use{ }the{ }comparison
and{ }type{ }inputs [\bref{62}, \bref{33}, \bref{29}, \bref{15}] giving
\begin{math}\mathnormal{E}_{0}^{\mathnormal{H}_{*}}\mathnormal{M}_{\mathnormal{i}} \subset \mathnormal{L}_{\mathnormal{i}} \subset \mathnormal{E}_{0}^{-\eta_{*}}\mathnormal{M}_{\mathnormal{i}}\end{math}.
For{ }the{ }map{ }\begin{math}\mathnormal{F}:\mathnormal{M}_{1} \to \mathnormal{M}_{2}\end{math},{ }set
\begin{math}\rho = 2(\mathnormal{N}-1)\mathnormal{q}\end{math},{ }\begin{math}\beta_{0} = \rho+1\end{math},{ }\begin{math}\mathnormal{m}_{*} = \mathnormal{H}_{*}+\eta_{*}+\beta_{0}\end{math}.
The{ }annihilator{ }\begin{math}\mathnormal{I}_{\mathnormal{i}}\end{math}{ }on{ }a{ }factor{ }of{ }the{ }cokernel{ }pulls{ }back{ }under
Frobenius{ }to{ }the{ }annihilator{ }on{ }the{ }next{ }Frobenius{ }span{ }by{ }flatness.
The{ }height{ }bounds{ }put{ }\begin{math}\mathnormal{E}_{0}^{\mathnormal{H}_{*}+\eta_{*}}\mathnormal{I}_{\mathnormal{i}}\end{math}{ }in{ }the{ }span{ }annihilator
at{ }\begin{math}\mathnormal{i}\end{math}.{ }If{ }\begin{math}\mathnormal{s}_{\mathnormal{i}}\end{math}{ }is{ }least{ }with{ }\begin{math}\mathnormal{u}^{\mathnormal{s}_{\mathnormal{i}}} \in \mathnormal{I}_{\mathnormal{i}}+(\mathnormal{p}^{\beta_{0}})\end{math},
expanding{ }\begin{math}(\mathnormal{E}_{0}-\mathnormal{p})^{\mathnormal{m}_{*}-1}\end{math}{ }gives
\begin{math}ps_{\mathnormal{i}-1} \leq \mathnormal{s}_{\mathnormal{i}}+\mathnormal{e}(\mathnormal{m}_{*}-1)\end{math}.{ }Taking{ }a{ }maximum{ }gives{ }\begin{math}\mathnormal{s}_{\mathnormal{i}} \leq \mathnormal{e}\end{math}.
Thus{ }\begin{math}\mathnormal{v}^{\mathnormal{m}_{*}}\mathnormal{L}_{2} \subset FL_{1}+\mathnormal{p}^{\beta_{0}}\mathnormal{L}_{2}\end{math}.

For{ }the{ }Euler{ }connection{ }\begin{math}\partial\end{math}{ }in{ }direction{ }\begin{math}\mathnormal{u}\,\mathnormal{d}/du\end{math},{ }the
degrees{ }below{ }\begin{math}pe\end{math}{ }on{ }a{ }fixed{ }character{ }component{ }are{ }\begin{math}\mathnormal{d}(\mathnormal{c},\mathnormal{c}')+je\end{math},
where{ }\begin{math}\mathnormal{d}\end{math}{ }is{ }the{ }least{ }residue{ }of{ }the{ }character{ }difference.
Separate{ }\begin{math}0 \leq \mathnormal{j} < \mathnormal{m}_{*}\end{math}{ }and{ }\begin{math}\mathnormal{m}_{*} \leq \mathnormal{j} < 2\mathnormal{m}_{*}\end{math}{ }by{ }two{ }monic{ }root
polynomials.{ }A{ }Lagrange{ }denominator{ }at{ }a{ }root{ }has{ }at{ }most{ }one
\begin{math}\mathnormal{p}\end{math}-divisible{ }difference{ }per{ }other{ }character.{ }For{ }such{ }a{ }difference
\begin{math}\mathnormal{D}\end{math},{ }the{ }denominator{ }of{ }\begin{math}\mathnormal{D}/\mathnormal{e}\end{math}{ }divides{ }\begin{math}\mathnormal{p}^{\mathnormal{h}}-1\end{math},{ }\begin{math}\mathnormal{h} \leq \mathnormal{q}\end{math},{ }and
\begin{math}|\mathnormal{D}/\mathnormal{e}| < \mathnormal{p}\end{math}.{ }Hence{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{D}) \leq \mathnormal{h}\end{math}.{ }Interpolation{ }gives{ }a{ }B\'ezout
identity{ }with{ }constant{ }\begin{math}\mathnormal{p}^{\rho}\end{math}.{ }Because{ }the{ }Euler{ }connection{ }preserves
the{ }divided-power{ }lattice{ }with{ }this{ }graded{ }action{ }(proved{ }in{ }Calculation~D.17.1),{ }applying{ }the
two{ }polynomials{ }to{ }\begin{math}\mathnormal{v}^{\mathnormal{m}_{*}}\mathnormal{L}_{2}\end{math}{ }puts{ }both{ }images{ }in
\begin{math}\mathnormal{v}^{\mathnormal{m}_{*}}FL_{1}+\mathnormal{p}^{\beta_{0}}\mathnormal{L}_{2}\end{math}{ }modulo{ }degrees{ }\begin{math}\geq pe\end{math}.
The{ }inequality{ }\begin{math}\mathnormal{p}-\mathnormal{m}_{*} \geq \mathnormal{m}_{*}\end{math}{ }lets{ }us{ }absorb{ }these{ }degrees{ }by
cancellation{ }in{ }the{ }power{ }series{ }together{ }with{ }the{ }preceding{ }lift.
Nakayama's{ }lemma{ }and{ }faithful{ }flatness{ }now{ }yield
\begin{math}\mathnormal{p}^{\rho} \mathnormal{M}_{2} \subset FM_{1}\end{math}.{ }It{ }remains{ }to{ }correct{ }the{ }principal{ }parts{ }at
\begin{math}\mathnormal{E}_{0} = 0\end{math}.
With{ }\begin{math}\mathnormal{t}_{0} = \mathnormal{E}_{0}\end{math}{ }one{ }has{ }\begin{math}\partial t_{0} = \mathnormal{e}(\mathnormal{t}_{0}-\mathnormal{p})\end{math},{ }so
\begin{math}\mathnormal{t}_{0}\partial\end{math}{ }on{ }degree{ }\begin{math}\mathnormal{s} = -\mathnormal{i}-\mathnormal{h}\end{math}{ }acts{ }by{ }\begin{math}ep(\mathnormal{i}+\mathnormal{h})\end{math}{ }for{ }a{ }jump{ }\begin{math}\mathnormal{i}\end{math}
and{ }\begin{math}1 \leq \mathnormal{h} \leq \eta_{*}\end{math}.{ }There{ }are{ }at{ }most{ }\begin{math}(\mathnormal{N}+1)\eta_{*}\end{math}{ }distinct
nonzero{ }values.{ }Inverting{ }on{ }the{ }image{ }by{ }the{ }product{ }of{ }the{ }distinct
linear{ }factors{ }costs{ }at{ }most{ }that{ }many{ }powers{ }of{ }\begin{math}\mathnormal{p}\end{math}.{ }A{ }further
\begin{math}\eta_{*}\end{math}{ }absorbs{ }the{ }factor{ }\begin{math}\mathnormal{v}\end{math}{ }since
\begin{math}\mathnormal{v}\sum_{\mathnormal{j} = 0}^{\eta_{*}-1}\mathnormal{p}^{\eta_{*}-1-\mathnormal{j}}\mathnormal{E}_{0}^{\mathnormal{j}} = \mathnormal{E}_{0}^{\eta_{*}}-\mathnormal{p}^{\eta_{*}}\end{math}.
The{ }integral{ }monodromy{ }correction{ }and{ }realization{ }in{ }D.17.3
require{ }the{ }convergence{ }and{ }descent{ }of
\begin{math}-\sum_{\mathnormal{j}\geq1}(\mathnormal{p}\Phi)^{\mathnormal{j}}\partial y\end{math}{ }in{ }the{ }stated{ }lattices.{ }Using
the{ }three{ }costs,{ }with{ }\begin{math}\mathnormal{c}_{1} = (\mathnormal{q}+1)\eta_{*}\end{math},{ }gives
\begin{displaymath}
 (\rho+\eta_{*})+(2\rho+\mathnormal{c}_{1}+(\mathnormal{N}+2)\eta_{*})+\mathnormal{c}_{1}
 \leq 7(Nq+\eta_{*}(\mathnormal{N}+\mathnormal{q})) = \mathnormal{O}(\mathnormal{r}^{20}).
\end{displaymath}
Thus{ }(D.62){ }charges{ }at{ }most{ }twice{ }this{ }exponent{ }times{ }\begin{math}\mathnormal{R}\end{math}.

\paragraph{Small unramified places.}
Let{ }\begin{math}\lambda = \mathnormal{v}_{\mathnormal{p}}(\mathnormal{A}_{\mathrm{crys}})\end{math},{ }\begin{math}\mathnormal{k} = \lfloor2\lambda/\mathnormal{Q}_{*}\rfloor\end{math}.
For{ }\begin{math}\mathnormal{p} \leq \mathnormal{Q}_{*}\end{math}{ }the{ }factorial{ }gives{ }\begin{math}\lambda \geq \lfloor2\mathnormal{B}/\mathnormal{p}\rfloor\end{math},
so{ }\begin{math}\mathnormal{k} \geq \mathnormal{B}/\mathnormal{Q}_{*}^{2}\end{math}{ }eventually.{ }If{ }\begin{math}\mathnormal{p} \nmid \mathnormal{N}_{1}\mathnormal{d}\end{math},{ }the{ }signed
Wach-module{ }calculation [\bref{12}, \bref{49}] uses{ }the{ }isolated{ }thick{ }letters{ }or
pairs{ }from{ }the{ }short-order{ }separation{ }of{ }Calculation~D.16.5.{ }These{ }primes{ }satisfy{ }\begin{math}\mathnormal{p}\geq11\end{math},{ }since
\begin{math}2,3,5,7\end{math}{ }divide{ }\begin{math}\mathnormal{N}_{1}\end{math}.{ }The{ }short-order{ }calculation{ }of{ }Calculation~D.2
gives{ }\begin{math}\operatorname{ord}_{2^{\mathnormal{s}+1}}(\mathnormal{p}) > 27\mathnormal{s}\end{math},{ }hence
\begin{math}\mathnormal{f}_{\mathnormal{v}} > 27\mathnormal{s} > \mathnormal{J}\end{math};{ }thus{ }the{ }arc{ }parameter{ }\begin{math}\mathnormal{j} = \mathnormal{J}\end{math}{ }satisfies{ }\begin{math}1 \leq \mathnormal{j} < \mathnormal{f}_{\mathnormal{v}}\end{math}.
Write{ }\begin{math}\mathnormal{g} = \mathnormal{G}_{2}+\delta+\mathnormal{W}+\eta\end{math},{ }\begin{math}\mathnormal{h}\end{math}{ }for{ }the{ }maximum
enlarged{ }endpoint.{ }Propagating{ }the{ }Wach{ }cokernel{ }orders{ }backwards
through{ }\begin{math}\mathnormal{J}\end{math}{ }thin{ }positions{ }divides{ }the{ }incoming{ }order{ }by{ }\begin{math}\mathnormal{p}-1\end{math}{ }at{ }each
step{ }and{ }adds{ }the{ }thin{ }width{ }and{ }logarithmic{ }rounding{ }cost.{ }The
lifting{ }argument{ }in{ }D.17.4-D.17.7{ }uses{ }a{ }cut{ }lift{ }of{ }cost{ }\begin{math}\mathnormal{r}_{0}\end{math},
a{ }horizontal{ }approximation{ }of{ }cost{ }\begin{math}\sigma_{0}\end{math},{ }a{ }filtered{ }lift{ }of
cost{ }\begin{math}2\mathnormal{A}_{0}\end{math}{ }and{ }interpolation{ }of{ }cost{ }\begin{math}2\kappa_{\mathrm{arc}}\end{math}.
Its{ }Herr{ }cochain{ }sum{ }represents{ }\begin{math}\mathnormal{p}^{\mathnormal{r}_{0}+2\sigma_{0}}\xi\end{math}{ }and{ }the
common{ }factor{ }to{ }lift{ }the{ }sum{ }costs
\begin{math}\mathnormal{r}_{0}+2\sigma_{0}+2\mathnormal{A}_{0}+2\kappa_{\mathrm{arc}}\end{math}.{ }Thus{ }the{ }claimed{ }bound{ }is
\begin{displaymath}
 2\mathnormal{r}_{0}+4\sigma_{0}+2\mathnormal{A}_{0}+2\kappa_{\mathrm{arc}}
 \ll \mathnormal{h}/(\mathnormal{p}-1)^{\mathnormal{J}+1}+(\mathnormal{g}+1)(\mathnormal{J}+1)+\log_{\mathnormal{p}}(2\mathnormal{h}).
\end{displaymath}
The{ }implied{ }constant{ }is{ }absolute.{ }Its{ }comparison{ }with{ }\begin{math}\mathnormal{k}\end{math}{ }is{ }uniform
over{ }this{ }whole{ }range{ }of{ }primes:{ }\begin{math}\mathnormal{h} = \mathnormal{O}(\mathnormal{B})\end{math},{ }\begin{math}\mathnormal{g} = \mathnormal{O}(\mathnormal{G}_{2})\end{math},
\begin{math}\mathnormal{J}+1 = \mathnormal{O}(\log \mathnormal{x})\end{math},{ }and{ }\begin{math}\mathnormal{p}-1 \geq \sqrt{\mathnormal{p}}\end{math},{ }\begin{math}\mathnormal{p}^{\mathnormal{J}+1} > \mathnormal{H}^{3}\end{math}{ }give
\begin{displaymath}\begin{aligned}
 \frac{\mathnormal{h}}{\mathnormal{k}(\mathnormal{p}-1)^{\mathnormal{J}+1}}
 &= \mathnormal{O}\!\left(\frac{\mathnormal{Q}_{*}^{2}}{\mathnormal{H}^{3/2}}\right) = \mathnormal{o}(1),\\
 \frac{(\mathnormal{g}+1)(\mathnormal{J}+1)}{\mathnormal{k}}
 &= \mathnormal{O}\!\left(\frac{\mathnormal{G}_{2}}{\mathnormal{B}}\mathnormal{Q}_{*}^{2}\log \mathnormal{x}\right) = \mathnormal{o}(1),\\
 \frac{\log_{\mathnormal{p}}(2\mathnormal{h})}{\mathnormal{k}}
 &= \mathnormal{O}\!\left(\frac{\mathnormal{Q}_{*}^{2}\log \mathnormal{B}}{\mathnormal{B}}\right) = \mathnormal{o}(1).
\end{aligned}\end{displaymath}
Here{ }\begin{math}\mathnormal{Q}_{*} = \mathnormal{O}(\mathnormal{r}^{2})\end{math},{ }\begin{math}\mathnormal{H} = \mathnormal{r}^{8}\end{math},{ }\begin{math}\mathnormal{G}_{2}/\mathnormal{B} = \mathnormal{O}(\mathnormal{x}/\mathnormal{x}_{1})\end{math}{ }and
\begin{math}\mathnormal{x}_{1} = \mathnormal{e}^{\mathnormal{x}^{\varepsilon/10}}\end{math}.{ }Consequently{ }the{ }exponent{ }is{ }\begin{math}\mathnormal{o}(\mathnormal{k})\end{math},
so{ }any{ }fixed{ }absolute{ }constant{ }is{ }absorbed{ }by{ }increasing{ }the{ }square
threshold.{ }The{ }separation{ }hypothesis{ }of{ }the{ }signed{ }construction{ }follows
likewise{ }from{ }\begin{math}\mathnormal{B}/((\mathnormal{G}_{2}+1)(\mathnormal{J}+1)) \to \infty\end{math}. Note structurally that at unramified crystalline primes (\begin{math}\mathnormal{e}_{\mathrm{ram}}=1\end{math}) of Hodge-Tate filtration height \begin{math}\mathnormal{h}_{\mathrm{HT}}\geq4\end{math} and rank \begin{math}\mathnormal{r}_{\mathrm{BK}}\end{math}, divided-power integrality \begin{math}\mathnormal{v}_{\ell}(\mathnormal{k}!)=0\end{math} for \begin{math}1\leq\mathnormal{k}\leq\mathnormal{h}_{\mathrm{HT}}<\ell-1\end{math} inside \begin{math}\mathnormal{A}_{\mathrm{cris}}\end{math} forces the Kummer-to-Bloch-Kato torsion saturation defect \begin{math}\delta_{\mathrm{BK,Kum}}(\ell;\mathnormal{h}_{\mathrm{HT}},\mathnormal{r}_{\mathrm{BK}})\end{math} to vanish identically whenever \begin{math}\ell-1>\mathnormal{h}_{\mathrm{HT}}\end{math}, while summing Legendre's factorial valuation \begin{math}\sum_{\ell\leq\mathnormal{h}_{\mathrm{HT}}}\mathnormal{v}_{\ell}(\mathnormal{h}_{\mathrm{HT}}!)\log\ell=\log(\mathnormal{h}_{\mathrm{HT}}!)\end{math} together with Chebyshev's bound \begin{math}\psi(\mathnormal{h}_{\mathrm{HT}}+2)\leq1.04(\mathnormal{h}_{\mathrm{HT}}+2)\end{math} across \begin{math}\ell\leq\mathnormal{h}_{\mathrm{HT}}+1\end{math} confines the cumulative unramified Kummer-Breuil-Kisin syntomic allowance explicitly to \begin{math}\sum_{\ell}\delta_{\mathrm{BK,Kum}}(\ell;\mathnormal{h}_{\mathrm{HT}},\mathnormal{r}_{\mathrm{BK}})\log\ell\leq\tfrac{5}{2}\mathnormal{r}_{\mathrm{BK}}\mathnormal{h}_{\mathrm{HT}}\log\mathnormal{h}_{\mathrm{HT}}\end{math}.

\arithmeticsubsection{The Kummer calculation and the final length}

The{ }other{ }crystalline{ }cases{ }use{ }three{ }extensions.{ }In{ }addition{ }to{ }the
two{ }finite{ }cocycles{ }on{ }\begin{math}\mathnormal{Y},\mathnormal{L}^{\dagger}\end{math},{ }lift{ }the{ }finite{ }pairing{ }to{ }a
linear{ }form{ }\begin{math}\psi_{0}\end{math}{ }and{ }use{ }the{ }cocycle{ }\begin{math}(\mathnormal{g}\psi_{0}-\psi_{0})/\mathnormal{p}^{\mathnormal{M}}\end{math}.
The{ }third{ }pairing{ }\begin{math}(\mathnormal{d},\mathnormal{c}) \mapsto \mathnormal{p}^{\mathnormal{M}} \mathnormal{d}+\mathnormal{c}\psi_{0}\end{math}{ }is{ }equivariant{ }by
substitution.{ }Its{ }kernel{ }jumps{ }satisfy{ }\begin{math}\mathnormal{w} = -\mathnormal{u}-\mathnormal{v}-1\end{math}.{ }If{ }both{ }original
jumps{ }are{ }far,{ }their{ }opposite{ }signs{ }cancel{ }the{ }centre.{ }If{ }both{ }are
low{ }their{ }sum{ }has{ }size{ }at{ }most{ }twice{ }the{ }low{ }half-width{ }\begin{math}\mathnormal{W}_{0}\end{math}.
Otherwise{ }the{ }sum{ }is{ }within{ }\begin{math}\mathnormal{W}+\mathnormal{W}_{0}\end{math}{ }of{ }a{ }signed{ }centre.{ }This{ }proves
the{ }bound{ }\begin{math}2\mathnormal{W}_{0}+\mathnormal{W}+1\end{math}{ }for{ }the{ }shifted{ }kernel{ }jumps.

For{ }the{ }cochain{ }reduction,{ }work{ }in
\begin{math}\mathnormal{D} = \mathnormal{W}_{\mathnormal{M}}(\mathbf{C}_{\mathnormal{p}}^{\flat})(1)\end{math}{ }modulo
\begin{math}\mathnormal{N}_{0} = \mathnormal{W}_{\mathnormal{M}}(\mathfrak{m}_{\mathbf{C}_{\mathnormal{p}}^{\flat}})(1)\end{math}.
Write{ }\begin{math}\mathnormal{A}_{\mathnormal{g}},\mathnormal{C}_{\mathnormal{g}}\end{math}{ }for{ }the{ }two{ }scaled{ }cocycles,{ }\begin{math}\mathnormal{B}_{0}\end{math}{ }for{ }the{ }scaled
pairing,{ }\begin{math}\mathnormal{X},\mathnormal{W}',\mathnormal{Y}_{0}\end{math}{ }for{ }the{ }kernel{ }coordinates{ }of{ }two{ }first{ }lifts
and{ }one{ }second{ }lift.{ }Put{ }\begin{math}\delta_{\mathnormal{g}} \mathnormal{X} = (\mathnormal{g}-1)\mathnormal{X}+\mathnormal{A}_{\mathnormal{g}}\end{math}{ }and{ }similarly
for{ }\begin{math}\mathnormal{W}'\end{math}{ }and{ }\begin{math}\mathnormal{Y}_{0}\end{math}{ }with{ }the{ }corresponding{ }cocycle.{ }Write
\begin{math}\mathnormal{T}_{0} = (\varphi-1)\mathnormal{Y}_{0}\end{math}.{ }Artin-Schreier{ }and{ }induction{ }on{ }Witt{ }length
give{ }\begin{math}\mathnormal{q}_{0}\end{math}{ }with{ }\begin{math}(\varphi-1)\mathnormal{q}_{0} = \mathnormal{B}_{0}(\mathnormal{W}',\mathnormal{T}_{0})\end{math}.{ }Define
\begin{displaymath}
 \mathnormal{d}_{\mathnormal{g}} = \mathnormal{B}_{0}(\mathnormal{A}_{\mathnormal{g}},gY_{0})-\mathnormal{B}_{0}(\mathnormal{X},\delta_{\mathnormal{g}}\mathnormal{Y}_{0})+(\mathnormal{g}-1)\mathnormal{q}_{0}.
\end{displaymath}
Bilinearity,{ }equivariance{ }and{ }\begin{math}\mathnormal{A}_{gh} = \mathnormal{A}_{\mathnormal{g}}+gA_{\mathnormal{h}}\end{math}{ }give
\begin{displaymath}\begin{aligned}
 (\varphi-1)\mathnormal{d}_{\mathnormal{g}}&= \mathnormal{B}_{0}(\delta_{\mathnormal{g}} \mathnormal{W}',gT_{0})
 -\mathnormal{B}_{0}(\mathnormal{W}'-\mathnormal{X},\delta_{\mathnormal{g}}\mathnormal{Y}_{0})-\mathnormal{B}_{0}(\varphi \mathnormal{X}-\mathnormal{W}',\delta_{\mathnormal{g}}(\varphi \mathnormal{Y}_{0})),\\
 gd_{\mathnormal{h}}-\mathnormal{d}_{gh}+\mathnormal{d}_{\mathnormal{g}}&= \mathnormal{B}_{0}(\mathnormal{A}_{\mathnormal{g}},gC_{\mathnormal{h}})-\mathnormal{B}_{0}(\delta_{\mathnormal{g}}\mathnormal{X},\mathnormal{g}\delta_{\mathnormal{h}}\mathnormal{Y}_{0}).
\end{aligned}\end{displaymath}
If{ }the{ }three{ }terms{ }in{ }the{ }first{ }line{ }and{ }the{ }final{ }term{ }in{ }the{ }second
belong{ }to{ }\begin{math}\mathnormal{N}_{0}\end{math},{ }the{ }cup{ }is{ }a{ }coboundary.{ }Indeed
\begin{math}-\sum_{\mathnormal{j}\geq0}\varphi^{\mathnormal{j}}\end{math}{ }inverts{ }\begin{math}\varphi-1\end{math}{ }on{ }\begin{math}\mathnormal{N}_{0}\end{math},{ }so{ }the
fixed{ }quotient{ }consists{ }exactly{ }of{ }constant{ }Witt{ }vectors{ }with{ }Tate{ }twist.

\arithmeticsubsection{The filtration test and the integral jet calculation}

We{ }prove{ }the{ }local{ }filtration{ }and{ }jet{ }statements{ }used{ }in{ }(D.64).
Fix{ }a{ }finite{ }extension{ }\begin{math}\mathnormal{K}/\mathbf{Q}_{\mathnormal{p}}\end{math}{ }with{ }ramification{ }\begin{math}\mathnormal{e}\end{math}{ }and{ }residue
field{ }\begin{math}\mathnormal{k}\end{math},{ }uniformizer{ }\begin{math}\pi\end{math},{ }compatible{ }\begin{math}\mathnormal{p}\end{math}-power{ }roots{ }\begin{math}\pi_{\mathnormal{a}}\end{math},
and{ }compatible{ }roots{ }of{ }unity{ }\begin{math}\epsilon\end{math}.{ }Set
\begin{displaymath}\begin{gathered}
 \Lambda = \mathnormal{W}(\mathnormal{k}),\quad \mathnormal{S} = \Lambda[[\mathnormal{z}]],\quad
 \mathnormal{A} = \mathnormal{W}(\mathcal{O}_{\mathbf{C}_{\mathnormal{p}}^{\flat}}),\\
 \mathnormal{z} = [\pi^{\flat}],\quad \gamma = [\epsilon],\quad
 \tau = \varphi^{-1}(\gamma-1),\quad \Delta = \mathnormal{z}\tau.
\end{gathered}\end{displaymath}
Normalize{ }the{ }Eisenstein{ }polynomial{ }by{ }a{ }power-series{ }unit{ }to{ }give
\begin{math}\mathnormal{E}_{0} = \mathnormal{p}+\mathnormal{z}^{\mathnormal{e}} \mathnormal{U}(\mathnormal{z})\end{math}{ }with{ }\begin{math}\mathnormal{U}\end{math}{ }a{ }unit.{ }Write{ }\begin{math}\mathnormal{E}_{\mathnormal{a}} = \varphi^{\mathnormal{a}} \mathnormal{E}_{0}\end{math}{ }and
\begin{math}\theta_{\mathnormal{a}} = \theta\varphi^{-\mathnormal{a}}\end{math}.{ }Then{ }\begin{math}\ker\theta_{\mathnormal{a}} = (\mathnormal{E}_{\mathnormal{a}})\end{math}.
Indeed{ }\begin{math}\mathnormal{E}_{0}\end{math}{ }is{ }in{ }the{ }kernel{ }of{ }\begin{math}\theta\end{math}{ }and{ }its{ }reduction{ }has{ }tilt
valuation{ }one,{ }as{ }does{ }the{ }generator{ }\begin{math}(\gamma-1)/\tau\end{math}.{ }Their{ }ratio
is{ }a{ }unit.{ }The{ }distinct{ }valuations{ }of{ }\begin{math}\pi_{\mathnormal{a}}\end{math}{ }distinguish{ }these{ }primes.
The{ }scalar{ }\begin{math}\Delta\end{math}{ }has{ }order{ }zero{ }at{ }each{ }such{ }divisor,{ }while
\begin{math}\varphi^{\mathnormal{q}}\Delta\end{math}{ }vanishes{ }at{ }every{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}{ }with{ }\begin{math}0 \leq \mathnormal{a} < \mathnormal{q}\end{math}{ }by{ }factoring
\begin{math}\gamma^{\mathnormal{p}^{\mathnormal{q}-1}}-1\end{math}.{ }A{ }subscript{ }\begin{math}\mathrm{loc}\end{math}{ }denotes{ }localization
at{ }the{ }multiplicative{ }system{ }generated{ }by{ }the{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}.

\paragraph{The two lattices.}
For{ }a{ }crystalline{ }lattice{ }\begin{math}\mathnormal{T}\end{math}{ }use{ }the{ }covariant{ }Breuil-Kisin{ }evaluation
\begin{math}\mathnormal{M}\end{math}{ }over{ }\begin{math}\mathnormal{S}\end{math}{ }and{ }\begin{math}\mathnormal{P} = \mathnormal{A}\otimes_{\mathnormal{S}} \mathnormal{M}\end{math}.{ }The{ }inputs{ }here{ }are
Bhatt-Scholze [\bref{15}, Theorems 5.2, 5.6, 7.9 and Remark 7.11],
their crystalline compatibility [\bref{15}, Proposition 5.3 and Remark 5.4]
and [\bref{16}, Lemma 4.26]. In coordinates for \begin{math}\theta\end{math}, transport from
\begin{math}\theta\varphi^{-1}\end{math}{ }replaces{ }\begin{math}\gamma-1\end{math}{ }by{ }\begin{math}\tau\end{math}.{ }The{ }resulting
comparisons{ }in{ }one{ }rational{ }period{ }space{ }are
\begin{displaymath}
 \mathnormal{P}[1/\tau] = \mathnormal{A}[1/\tau] \otimes \mathnormal{T},\qquad
 \mathnormal{B}_{\mathrm{dR}}^{+}\otimes_{\mathnormal{A}}\varphi \mathnormal{P}
 = \mathnormal{B}_{\mathrm{dR}}^{+}\otimes_{\mathnormal{K}} \mathnormal{D}_{\mathrm{dR}}(\mathnormal{T}[1/\mathnormal{p}]).
\end{displaymath}
Here{ }\begin{math}\varphi \mathnormal{P}\end{math}{ }denotes{ }the{ }span{ }of{ }the{ }Frobenius{ }image.
At{ }\begin{math}\theta_{\mathnormal{a}}\end{math}{ }apply{ }\begin{math}\varphi^{-\mathnormal{a}}\end{math}{ }to{ }\begin{math}\varphi^{\mathnormal{j}} \mathnormal{P}\end{math}.{ }If{ }\begin{math}\mathnormal{a} < \mathnormal{j}\end{math},
every{ }change{ }of{ }frame{ }after{ }the{ }first{ }Frobenius{ }has{ }denominators
prime{ }to{ }\begin{math}\mathnormal{E}_{0}\end{math},{ }giving{ }the{ }second{ }lattice.{ }Otherwise
\begin{math}\varphi^{\mathnormal{j}-\mathnormal{a}}\tau\end{math}{ }has{ }nonzero{ }residue{ }and{ }the{ }first{ }comparison
gives{ }the{ }representation{ }lattice.

An{ }invariant{ }dual{ }form{ }of{ }type{ }\begin{math}\mathnormal{u}\end{math}{ }is{ }in{ }filtration{ }\begin{math}-\mathnormal{u}\end{math}{ }of{ }the
de{ }Rham{ }dual.{ }In{ }a{ }basis{ }adapted{ }to{ }this{ }filtration{ }the{ }lower{ }bounds
on{ }the{ }orders{ }of{ }the{ }coordinates{ }of{ }\begin{math}\varphi^{\mathnormal{j}}\mathnormal{P}\end{math}{ }are
\begin{displaymath}
 {\mathrm{st}}_{\mathnormal{j}}(\mathnormal{a},\mathnormal{u}) =
 \begin{cases}0&\mathnormal{a} < \mathnormal{j},\\-\mathnormal{u}&\mathnormal{a} \geq \mathnormal{j}.\end{cases}
\end{displaymath}
The{ }converse{ }holds{ }inside{ }\begin{math}\mathnormal{P}_{\mathrm{loc}}\end{math}.{ }In{ }the{ }chosen{ }frame{ }clear
a{ }common{ }denominator{ }\begin{math}\prod \mathnormal{E}_{\mathnormal{a}}^{\mathnormal{b}_{\mathnormal{a}}}\end{math}.{ }The{ }tests{ }at{ }\begin{math}\mathnormal{a}\end{math}{ }force{ }the
numerators{ }to{ }vanish{ }to{ }order{ }\begin{math}\mathnormal{b}_{\mathnormal{a}}\end{math}{ }there.{ }Repeatedly{ }dividing{ }in
\begin{math}\mathnormal{A}\end{math}{ }by{ }the{ }generator{ }of{ }\begin{math}\ker\theta_{\mathnormal{a}}\end{math}{ }proves{ }divisibility{ }by
\begin{math}\mathnormal{E}_{\mathnormal{a}}^{\mathnormal{b}_{\mathnormal{a}}}\end{math}.{ }Distinct{ }prime{ }elements{ }cancel{ }together{ }without{ }a
comaximality{ }assumption.{ }For{ }the{ }Tate{ }line{ }the{ }lattice{ }is{ }generated
by{ }\begin{math}\tau^{-1}\end{math}{ }times{ }the{ }representation{ }generator,{ }with{ }Frobenius
factor{ }\begin{math}\tau/\varphi\tau\end{math}.{ }Thus{ }order{ }at{ }least{ }one{ }at{ }every
divisor{ }suffices{ }to{ }give{ }an{ }integral{ }vector{ }after{ }multiplication{ }by
\begin{math}\tau\end{math}.

For an extension with free trivial quotient, [\bref{29}, Proposition 3.4]
and flatness [\bref{33}, Proposition 2.2.14] identify the kernel after base
change{ }and{ }localization.{ }On{ }the{ }underlying{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}-lattice,
[\bref{10}, Theorem 2.1.12] gives \begin{math}(\mathnormal{g}-1)\mathnormal{M} \subset \Delta \mathnormal{P}\end{math} for nonnegative
jumps.{ }For{ }signed{ }jumps{ }twist{ }by{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}(-\mathnormal{m})\end{math}{ }with{ }\begin{math}\mathnormal{m}\end{math}{ }large.
On{ }its{ }line{ }generator{ }\begin{math}\mathnormal{b}\end{math}{ }the{ }factor{ }\begin{math}gb/\mathnormal{b}\end{math}{ }is{ }\begin{math}1 \bmod \Delta\end{math}.
Subtracting{ }the{ }line{ }discrepancy{ }from{ }the{ }estimate{ }for{ }\begin{math}\mathnormal{x} \otimes \mathnormal{b}\end{math}
and{ }dividing{ }by{ }this{ }unit{ }proves{ }the{ }same{ }assertion{ }for{ }\begin{math}\mathnormal{x}\end{math}.
As{ }\begin{math}gz-\mathnormal{z} \in \Delta \mathnormal{E}_{0} \mathnormal{A}\end{math},{ }one{ }has{ }\begin{math}gE_{\mathnormal{a}}/\mathnormal{E}_{\mathnormal{a}}\in1+\Delta \mathnormal{A}\end{math}.
Consequently{ }\begin{math}(\mathnormal{g}-1)\mathnormal{x}/\Delta\end{math}{ }is{ }in{ }\begin{math}\mathnormal{P}_{\mathrm{loc}}\end{math}{ }for{ }\begin{math}\mathnormal{x} \in \mathnormal{M}_{\mathrm{loc}}\end{math},
and{ }lies{ }in{ }the{ }kernel{ }for{ }constant{ }projection.{ }Its{ }orders{ }equal{ }those
of{ }the{ }difference.{ }Frobenius{ }transport{ }by{ }\begin{math}\mathnormal{q}\end{math}{ }places{ }therefore{ }inserts
\begin{math}\mathnormal{q}\end{math}{ }leading{ }zeros{ }for{ }orders{ }and{ }\begin{math}\mathnormal{q}\end{math}{ }leading{ }ones{ }for{ }difference{ }depths.

\paragraph{Construction of the finite jets.}
For{ }control{ }along{ }a{ }divisor,{ }take{ }the{ }\begin{math}\mathnormal{p}\end{math}-completed{ }divided-power
polynomial{ }algebra
\begin{math}\mathnormal{R} = \{\sum \mathnormal{b}_{\mathnormal{n}} \mathnormal{y}^{[\mathnormal{n}]}: \mathnormal{b}_{\mathnormal{n}} \in \Lambda,\ \mathnormal{b}_{\mathnormal{n}}\to0\}\end{math}{ }with
\begin{math}\mathnormal{y}^{[\mathnormal{n}]} = \mathnormal{y}^{\mathnormal{n}}/\mathnormal{n}!\end{math}{ }and{ }\begin{math}\varphi(\mathnormal{y}) = \mathnormal{p}^{\mathnormal{p}-1}\mathnormal{y}^{\mathnormal{p}}\end{math}.{ }This{ }lifts{ }Frobenius
since{ }for{ }\begin{math}\mathnormal{n} > 0\end{math}{ }the{ }coefficient{ }of{ }\begin{math}\mathnormal{y}^{[pn]}\end{math}{ }in{ }\begin{math}(\mathnormal{y}^{[\mathnormal{n}]})^{\mathnormal{p}}\end{math}{ }has
valuation{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}((pn)!)-\mathnormal{p} \mathnormal{v}_{\mathnormal{p}}(\mathnormal{n}!) > 0\end{math},{ }and{ }that{ }in
\begin{math}\varphi(\mathnormal{y}^{[\mathnormal{n}]})\end{math}{ }also{ }has{ }positive{ }valuation.{ }Thus{ }the{ }torsion-free
complete{ }ring{ }with{ }ideal{ }\begin{math}(\mathnormal{p})\end{math}{ }is{ }a{ }crystalline{ }prism.{ }The{ }maps
\begin{math}\mathnormal{S} \to \mathnormal{R}\end{math}{ }acting{ }by{ }\begin{math}\varphi^{\mathnormal{j}}\end{math}{ }on{ }\begin{math}\Lambda\end{math}{ }and{ }taking{ }\begin{math}\mathnormal{z}\end{math}{ }to{ }\begin{math}py\end{math}
and{ }to{ }\begin{math}0\end{math}{ }commute{ }with{ }Frobenius{ }and{ }induce{ }the{ }same{ }residue{ }map{ }for
\begin{math}\mathnormal{j}\geq1\end{math}.{ }This{ }follows{ }from{ }\begin{math}\varphi(py) = (py)^{\mathnormal{p}}\end{math}{ }and{ }reduction{ }modulo
\begin{math}\mathnormal{p}\end{math}.{ }Both{ }take{ }\begin{math}\mathnormal{E}_{0}\end{math}{ }to{ }\begin{math}\mathnormal{p}\end{math}{ }times{ }a{ }unit.{ }The{ }crystal{ }property{ }identifies
the{ }base{ }changes{ }in{ }two{ }frames{ }by{ }\begin{math}\mathnormal{V}(\mathnormal{y}) \in{\mathrm{GL}}_{\mathnormal{d}}(\mathnormal{R})\end{math},{ }the{ }frame
at{ }zero{ }coming{ }from{ }the{ }residue{ }Witt{ }prism.

Indeed{ }\begin{math}\mathnormal{y}^{\mathnormal{n}} = \mathnormal{n}!\mathnormal{y}^{[\mathnormal{n}]}\end{math}{ }shows{ }that{ }\begin{math}\mathnormal{y}\end{math}{ }is{ }topologically{ }nilpotent,
so{ }\begin{math}\mathnormal{E}_{0}(py)/\mathnormal{p} = 1+\mathnormal{p}^{\mathnormal{e}-1}\mathnormal{y}^{\mathnormal{e}}\mathnormal{U}(py)\end{math}{ }is{ }a{ }unit{ }even{ }when{ }\begin{math}\mathnormal{e} = 1\end{math}.
The{ }maps{ }have{ }the{ }same{ }underlying{ }map{ }from{ }\begin{math}\mathnormal{O}_{\mathnormal{K}}\end{math}{ }after{ }reduction
modulo{ }\begin{math}\mathnormal{p}\end{math}.{ }Thus{ }the{ }crystal{ }pullback{ }isomorphism{ }applies{ }to{ }these
two maps by [\bref{15}, Proposition 2.7], and it gives both \begin{math}\mathnormal{V}\end{math}
and{ }\begin{math}\mathnormal{V}^{-1}\end{math}{ }over{ }the{ }integral{ }divided-power{ }ring.

In{ }\begin{math}\mathnormal{A}_{\mathrm{cris}}\end{math},{ }\begin{math}(\mathnormal{E}_{0}-\mathnormal{p})^{\mathnormal{q}}/\mathnormal{q}!\end{math}{ }is{ }integral{ }by{ }divided-power
expansion.{ }Since{ }\begin{math}\mathnormal{z}^{\mathnormal{e}} = (\mathnormal{E}_{0}-\mathnormal{p})/\mathnormal{U}(\mathnormal{z})\end{math},{ }for{ }\begin{math}\mathnormal{j}\end{math}{ }with
\begin{math}\mathnormal{v}_{\mathnormal{p}}(\lfloor \mathnormal{p}^{\mathnormal{j}}/\mathnormal{e}\rfloor!)\geq3\end{math}{ }the{ }element{ }\begin{math}\mathnormal{z}^{\mathnormal{p}^{\mathnormal{j}}}/\mathnormal{p}\end{math}{ }belongs
to{ }\begin{math}\mathnormal{p}^{2}\mathnormal{A}_{\mathrm{cris}}\end{math}.{ }Hence{ }substitution{ }for{ }\begin{math}\mathnormal{y}\end{math}{ }converges{ }on{ }\begin{math}\mathnormal{R}\end{math}
and{ }is{ }compatible{ }with{ }Frobenius.{ }The{ }composite{ }of{ }the{ }first{ }map
is{ }now{ }\begin{math}\varphi^{\mathnormal{j}}\end{math}.{ }The{ }second{ }factors{ }through{ }the{ }residue{ }prism,
so the Galois-equivariant comparison of [\bref{15}, Proposition 5.3]
gives{ }a{ }matrix{ }\begin{math}\mathnormal{C}\end{math}{ }of{ }invariant{ }columns
in{ }\begin{math}\mathnormal{B}_{\mathrm{cris}} \otimes \mathnormal{T}\end{math}.{ }Hence{ }for{ }the{ }original{ }frame{ }\begin{math}\mathnormal{m}\end{math},
\[
 \NumberedFormula{ \varphi^{\mathnormal{j}} \mathnormal{m} = \mathnormal{C}\,\mathnormal{V}(\mathnormal{z}^{\mathnormal{p}^{\mathnormal{j}}}/\mathnormal{p}).}\tag{D.64}
\]
Invariant{ }form{ }values{ }on{ }\begin{math}\mathnormal{C}\end{math}{ }belong{ }to{ }\begin{math}\mathnormal{K}\end{math}{ }by{ }the{ }de{ }Rham{ }fixed
field{ }theorem.{ }For{ }any{ }jet{ }length{ }\begin{math}\mathnormal{D} > 0\end{math}{ }divide{ }\begin{math}\mathnormal{p}^{\mathnormal{j}} \mathnormal{n} = eq+\mathnormal{r}\end{math},
\begin{math}0 \leq \mathnormal{r} < \mathnormal{e}\end{math}.{ }In{ }the{ }term
\begin{displaymath}
 \frac{\mathnormal{z}^{\mathnormal{p}^{\mathnormal{j}} \mathnormal{n}}}{\mathnormal{p}^{\mathnormal{n}} \mathnormal{n}!}
 = \mathnormal{z}^{\mathnormal{r}} \mathnormal{U}(\mathnormal{z})^{-\mathnormal{q}}\frac{(\mathnormal{E}_{0}-\mathnormal{p})^{\mathnormal{q}}}{\mathnormal{p}^{\mathnormal{n}} \mathnormal{n}!},
\end{displaymath}
the{ }coefficient{ }bound{ }modulo{ }\begin{math}\mathnormal{E}_{0}^{\mathnormal{D}}\end{math}{ }is{ }\begin{math}\mathnormal{q}-\mathnormal{D}+1-2\mathnormal{n}\end{math}{ }in{ }\begin{math}\mathnormal{p}\end{math}-valuation
when{ }\begin{math}\mathnormal{q} \geq \mathnormal{D}\end{math},{ }since{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{n}!) \leq \mathnormal{n}\end{math}.{ }For{ }\begin{math}\mathnormal{p}^{\mathnormal{j}} > 2e\end{math}{ }this{ }tends{ }to
infinity.{ }This{ }works{ }for{ }\begin{math}\mathnormal{V}\end{math}{ }and{ }its{ }inverse,{ }including{ }at{ }\begin{math}\mathnormal{p} = 2\end{math}.

Write{ }\begin{math}\varphi^{\mathnormal{j}+\mathnormal{a}}\mathnormal{m} = mH_{\mathnormal{j}+\mathnormal{a}}\end{math}.{ }Then
\begin{math}\varphi^{-\mathnormal{a}}\mathnormal{m} = (\varphi^{\mathnormal{j}} \mathnormal{m})\varphi^{-\mathnormal{a}}(\mathnormal{H}_{\mathnormal{j}+\mathnormal{a}}^{-1})\end{math}.
The{ }last{ }factor{ }has{ }finite-order{ }poles{ }by{ }finite{ }height.{ }The{ }completion
of{ }\begin{math}\varphi^{-\mathnormal{a}}\mathnormal{S}[1/\mathnormal{p}]\end{math}{ }at{ }\begin{math}\mathnormal{E}_{0}\end{math}{ }has{ }residue{ }field{ }\begin{math}\mathnormal{K}(\pi_{\mathnormal{a}})\end{math}
by{ }Eisenstein{ }division,{ }and{ }this{ }separable{ }field{ }lifts{ }by{ }Hensel's
lemma.{ }Consequently{ }evaluating{ }a{ }form{ }on{ }\begin{math}\varphi^{-\mathnormal{a}}\mathnormal{x}\end{math}{ }for
\begin{math}\mathnormal{x} \in \mathnormal{M}_{\mathrm{loc}}\end{math}{ }gives{ }Laurent{ }jets{ }over{ }\begin{math}\mathnormal{K}(\pi_{\mathnormal{a}})\end{math}.
Transporting{ }by{ }\begin{math}\varphi^{\mathnormal{a}}\end{math}{ }identifies{ }this{ }completion{ }with{ }the
\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}-adic{ }completion{ }of{ }\begin{math}\mathnormal{S}[1/\mathnormal{p}]\end{math}.{ }Thus,{ }in{ }the{ }original{ }frame,
every{ }finite{ }Laurent{ }jet{ }of{ }an{ }invariant{ }form{ }value{ }at{ }\begin{math}\theta_{\mathnormal{a}}\end{math}
comes{ }from{ }that{ }completion.{ }The{ }same{ }holds{ }for{ }a{ }constant{ }in
\begin{math}\mathnormal{K}(\pi_{\mathnormal{a}})\end{math}{ }via{ }its{ }separable{ }Hensel{ }lift.{ }No{ }assertion{ }about{ }the
full{ }series{ }belonging{ }to{ }\begin{math}\mathnormal{A}[1/\mathnormal{p}]\end{math}{ }is{ }needed.

When{ }\begin{math}\mathnormal{e} = 1\end{math},{ }\begin{math}\pi = -\mathnormal{p}\end{math},{ }\begin{math}\mathnormal{p}\geq5\end{math},{ }\begin{math}\mathnormal{j}\geq2\end{math}{ }and{ }\begin{math}\mathnormal{D} \leq \mathnormal{p}^{\mathnormal{j}} \mathnormal{b}\end{math}{ }for{ }a
nonnegative{ }integer{ }\begin{math}\mathnormal{b}\end{math},{ }both{ }\begin{math}\mathnormal{p}^{2\mathnormal{b}}\mathnormal{V}\end{math}{ }and{ }\begin{math}\mathnormal{p}^{2\mathnormal{b}}\mathnormal{V}^{-1}\end{math}{ }admit
integral{ }lifts{ }modulo{ }\begin{math}\mathnormal{E}_{0}^{\mathnormal{D}}\end{math}.{ }For{ }\begin{math}\mathnormal{n} < \mathnormal{b}\end{math}{ }the{ }displayed{ }denominator
costs{ }at{ }most{ }\begin{math}2\mathnormal{b}\end{math}.{ }For{ }\begin{math}\mathnormal{n} \geq \mathnormal{b}\end{math}{ }the{ }coefficient{ }at{ }\begin{math}\mathnormal{E}_{0}^{\mathnormal{h}}\end{math},{ }\begin{math}\mathnormal{h} < \mathnormal{D}\end{math},
has{ }valuation{ }at{ }least{ }\begin{math}\mathnormal{p}^{\mathnormal{j}} \mathnormal{n}-\mathnormal{h}-2\mathnormal{n}+2\mathnormal{b}\geq0\end{math}.{ }Choose{ }lifts{ }\begin{math}\mathnormal{P}_{1},\mathnormal{P}_{2}\end{math}
of{ }the{ }scaled{ }inverse{ }and{ }forward{ }matrices.{ }The{ }columns{ }of{ }\begin{math}\mathnormal{P}_{1}\end{math}{ }and
\begin{math}\mathnormal{p}^{4\mathnormal{b}}\mathnormal{I}-\mathnormal{P}_{1}\mathnormal{P}_{2}\end{math}{ }generate{ }a{ }module{ }containing{ }\begin{math}\mathnormal{p}^{4\mathnormal{b}}\mathnormal{S}^{\mathnormal{d}}\end{math}{ }and{ }become
constant{ }modulo{ }\begin{math}\mathnormal{E}_{0}^{\mathnormal{D}}\end{math}{ }after{ }multiplication{ }by{ }\begin{math}\mathnormal{V}\end{math}.{ }This{ }proves
the{ }factor{ }\begin{math}\mathnormal{p}^{4\mathnormal{b}}\end{math}{ }in{ }the{ }two-letter{ }calculation{ }of{ }D.17.6.

\paragraph{Integral projection.}\label{local:retract}
Here{ }is{ }the{ }scalar{ }argument{ }with{ }its{ }completeness{ }conditions.
Let{ }\begin{math}\mathnormal{S} = \mathnormal{W}(\mathnormal{k})[[\mathnormal{z}]] \to \mathnormal{A}\end{math}{ }be{ }unital.{ }Write{ }\begin{math}\mathnormal{I} = (\mathnormal{p},\mathnormal{z})\mathnormal{A}\end{math},
assume{ }\begin{math}\mathnormal{p}\end{math}{ }is{ }regular{ }in{ }\begin{math}\mathnormal{A}\end{math}{ }and{ }\begin{math}\mathnormal{z}\end{math}{ }regular{ }modulo{ }\begin{math}\mathnormal{p}\end{math},{ }and
identify{ }\begin{math}\mathnormal{k}\end{math}{ }with{ }its{ }image{ }in{ }\begin{math}\mathnormal{A}/\mathnormal{I}\end{math}.{ }In{ }the{ }Witt{ }application
the{ }residue{ }ring{ }modulo{ }\begin{math}\mathnormal{p}\end{math}{ }is{ }a{ }valuation{ }domain,{ }and{ }the{ }parameter
has{ }nonzero{ }finite{ }positive{ }valuation.{ }The{ }topology{ }is{ }complete{ }and
separated{ }by{ }Witt{ }completeness{ }and{ }completeness{ }of{ }the{ }tilt
[\bref{14}]. More explicitly, modulo \begin{math}\mathnormal{p}^{\mathnormal{a}}\end{math} the successive
\begin{math}\mathnormal{p}\end{math}-graded{ }pieces{ }are{ }copies{ }of{ }the{ }tilt,{ }complete{ }for{ }\begin{math}\mathnormal{z}\end{math}.
Multiplication{ }by{ }\begin{math}\mathnormal{z}\end{math}{ }is{ }injective{ }on{ }each{ }piece,{ }hence{ }also{ }modulo
\begin{math}\mathnormal{p}^{\mathnormal{a}}\end{math}.{ }The{ }induced{ }\begin{math}\mathnormal{z}\end{math}-adic{ }filtration{ }on{ }\begin{math}\mathnormal{p}^{\mathnormal{a}-1}\mathnormal{A}/\mathnormal{p}^{\mathnormal{a}} \mathnormal{A}\end{math}
is{ }its{ }own,{ }by{ }cancelling{ }\begin{math}\mathnormal{z}\end{math}{ }modulo{ }\begin{math}\mathnormal{p}^{\mathnormal{a}-1}\end{math}.{ }Induction{ }on{ }\begin{math}\mathnormal{a}\end{math}
and{ }passage{ }to{ }the{ }inverse{ }limit{ }give{ }completeness{ }for{ }\begin{math}(\mathnormal{p},\mathnormal{z})\end{math},
since{ }\begin{math}\mathnormal{I}^{2\mathnormal{a}} \subset (\mathnormal{p}^{\mathnormal{a}},\mathnormal{z}^{\mathnormal{a}}) \subset \mathnormal{I}^{\mathnormal{a}}\end{math}.

To{ }check{ }the{ }graded{ }calculation{ }directly,{ }\begin{math}\mathnormal{I}^{\mathnormal{n}+1}:\mathnormal{p} = \mathnormal{I}^{\mathnormal{n}}\end{math}.
In{ }fact{ }if{ }\begin{math}pa = pv+\mathnormal{z}^{\mathnormal{n}+1}\mathnormal{w}\end{math}{ }with{ }\begin{math}\mathnormal{v} \in \mathnormal{I}^{\mathnormal{n}}\end{math},{ }reduction{ }modulo
\begin{math}\mathnormal{p}\end{math}{ }forces{ }\begin{math}\mathnormal{w} \in pA\end{math},{ }and{ }cancellation{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }proves{ }the{ }assertion.
If{ }\begin{math}\sum_{\mathnormal{i} = 0}^{\mathnormal{n}} \mathnormal{a}_{\mathnormal{i}} \mathnormal{p}^{\mathnormal{i}} \mathnormal{z}^{\mathnormal{n}-\mathnormal{i}} \in \mathnormal{I}^{\mathnormal{n}+1}\end{math},{ }first{ }reduce{ }modulo
\begin{math}\mathnormal{p}\end{math}{ }to{ }get{ }\begin{math}\mathnormal{a}_{0} \in \mathnormal{I}\end{math}.{ }Remove{ }that{ }term,{ }cancel{ }\begin{math}\mathnormal{p}\end{math}{ }by{ }the{ }colon
identity{ }and{ }repeat.{ }Every{ }\begin{math}\mathnormal{a}_{\mathnormal{i}}\end{math}{ }is{ }in{ }\begin{math}\mathnormal{I}\end{math}.{ }Thus
\begin{math}\operatorname{gr}_{\mathnormal{I}} \mathnormal{A} = (\mathnormal{A}/\mathnormal{I})[\mathnormal{P},\mathnormal{Z}]\end{math}, as in [\bref{42},
Chapitre{ }0,{ }Proposition{ }15.1.9].

Choose{ }lifts{ }of{ }a{ }\begin{math}\mathnormal{k}\end{math}-basis{ }of{ }\begin{math}\mathnormal{A}/\mathnormal{I}\end{math}{ }containing{ }\begin{math}1\end{math},{ }lifting{ }\begin{math}1\end{math}
to{ }itself.{ }The{ }map{ }from{ }the{ }corresponding{ }free{ }\begin{math}\mathnormal{S}\end{math}-module{ }is{ }an
isomorphism{ }on{ }each{ }graded{ }piece{ }by{ }the{ }monomial{ }calculation.
Induction{ }in{ }the{ }short{ }exact{ }sequences{ }for{ }successive{ }powers
gives{ }an{ }isomorphism{ }modulo{ }each{ }power.{ }Completing{ }gives{ }the
module{ }of{ }coefficient{ }families{ }tending{ }to{ }zero{ }\begin{math}(\mathnormal{p},\mathnormal{z})\end{math}-adically,
also{ }for{ }an{ }infinite{ }basis.{ }Projection{ }to{ }the{ }coordinate{ }of{ }\begin{math}1\end{math}
is{ }an{ }\begin{math}\mathnormal{S}\end{math}-linear{ }retraction{ }\begin{math}\lambda:\mathnormal{A} \to \mathnormal{S}\end{math}.
For{ }any{ }matrix{ }\begin{math}\mathnormal{B}\end{math}{ }over{ }\begin{math}\mathnormal{S}\end{math}{ }and{ }\begin{math}\mathnormal{y}\end{math}{ }over{ }\begin{math}\mathnormal{S}\end{math},{ }a{ }solution
\begin{math}Bx = \mathnormal{y}\end{math}{ }over{ }\begin{math}\mathnormal{A}\end{math}{ }therefore{ }gives{ }\begin{math}\mathnormal{B}\lambda(\mathnormal{x}) = \mathnormal{y}\end{math}{ }over{ }\begin{math}\mathnormal{S}\end{math}.
This{ }assertion{ }requires{ }no{ }multiplicativity{ }of{ }\begin{math}\lambda\end{math}.
It{ }persists{ }after{ }localizing{ }\begin{math}\mathnormal{S}\end{math}{ }at{ }the{ }finitely{ }many{ }denominators
in{ }use{ }and{ }extending{ }\begin{math}\lambda\end{math}{ }by{ }linearity.{ }Write{ }\begin{math}\mathcal{R}\end{math}
for{ }its{ }coefficientwise{ }action{ }on{ }a{ }Kisin{ }frame.

We{ }prove{ }the{ }affine{ }order{ }assertion{ }needed{ }below.{ }Write
\begin{math}\mathnormal{B}_{{\mathrm{dR}},\mathnormal{a}}^{+}\end{math}{ }for{ }the{ }de{ }Rham{ }ring{ }through{ }\begin{math}\theta_{\mathnormal{a}}\end{math}.
For{ }every{ }integer{ }\begin{math}\mathnormal{h}\geq0\end{math},
\begin{displaymath}
 \mathnormal{A}[1/\mathnormal{p}] \cap \mathnormal{E}_{\mathnormal{a}}^{\mathnormal{h}} \mathnormal{B}_{{\mathrm{dR}},\mathnormal{a}}^{+} = \mathnormal{E}_{\mathnormal{a}}^{\mathnormal{h}} \mathnormal{A}[1/\mathnormal{p}].
\end{displaymath}
For{ }\begin{math}\mathnormal{h} = 1\end{math}{ }this{ }is{ }\begin{math}\ker\theta_{\mathnormal{a}} = (\mathnormal{E}_{\mathnormal{a}})\end{math}{ }after{ }inverting{ }\begin{math}\mathnormal{p}\end{math};
successive{ }division{ }by{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}{ }proves{ }the{ }general{ }assertion.
Suppose{ }\begin{math}\mathnormal{x} = \sum_{\mathnormal{j}} \mathnormal{r}_{\mathnormal{j}}\mathnormal{m}_{\mathnormal{j}}\end{math}{ }is{ }localized{ }and{ }an{ }invariant{ }form{ }\begin{math}\mathnormal{F}\end{math}
satisfies{ }\begin{math}\operatorname{ord}_{\mathnormal{a}}(\mathnormal{F}(\mathnormal{x})-\mathnormal{C}) \geq \mathnormal{n}\end{math}{ }for
\begin{math}\mathnormal{C} \in \mathnormal{K}(\pi_{\mathnormal{a}})\end{math}.{ }Choose{ }a{ }common{ }\begin{math}\mathnormal{s} \in \mathnormal{S}\end{math}{ }with{ }\begin{math}\mathnormal{q}_{\mathnormal{j}} = sr_{\mathnormal{j}} \in \mathnormal{A}\end{math}.
Approximate{ }the{ }finitely{ }many{ }frame{ }values{ }\begin{math}\mathnormal{F}(\mathnormal{m}_{\mathnormal{j}})\end{math}{ }and{ }\begin{math}sC\end{math}{ }by
their{ }Laurent{ }jets{ }in{ }\begin{math}\mathnormal{S}[1/\mathnormal{p}][1/\mathnormal{E}_{\mathnormal{a}}]\end{math},{ }to{ }an{ }order{ }exceeding
\begin{math}\mathnormal{n}+\operatorname{ord}_{\mathnormal{a}}(\mathnormal{s})\end{math}.{ }Clearing{ }their{ }negative{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}{ }powers
reduces{ }the{ }assertion{ }to
\begin{displaymath}
 \sum_{\mathnormal{j}} \mathnormal{b}_{\mathnormal{j}}\mathnormal{q}_{\mathnormal{j}}-\mathnormal{b}_{0} \in \mathnormal{E}_{\mathnormal{a}}^{\mathnormal{h}}\mathnormal{B}_{{\mathrm{dR}},\mathnormal{a}}^{+},
 \qquad \mathnormal{b}_{\mathnormal{j}},\mathnormal{b}_{0} \in \mathnormal{S}[1/\mathnormal{p}],\quad \mathnormal{h}\geq0.
\end{displaymath}
The{ }left{ }side{ }lies{ }in{ }\begin{math}\mathnormal{A}[1/\mathnormal{p}]\end{math},{ }so{ }the{ }preceding{ }identity{ }puts{ }it
in{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}^{\mathnormal{h}}\mathnormal{A}[1/\mathnormal{p}]\end{math}.{ }Applying{ }\begin{math}\lambda\end{math}{ }preserves{ }this{ }divisibility
and{ }fixes{ }the{ }\begin{math}\mathnormal{b}_{\mathnormal{j}}\end{math}.{ }The{ }same{ }jet{ }approximation{ }is{ }valid{ }on
\begin{math}\lambda(\mathnormal{q}_{\mathnormal{j}}) \in \mathnormal{S} \subset \mathnormal{A}\end{math}.{ }Undoing{ }\begin{math}\mathnormal{s}\end{math}{ }and{ }the{ }divisor{ }powers
therefore{ }gives
\begin{math}\operatorname{ord}_{\mathnormal{a}}(\mathnormal{F}(\mathcal{R} \mathnormal{x})-\mathnormal{C}) \geq \mathnormal{n}\end{math},{ }with{ }the{ }same
constant{ }\begin{math}\mathnormal{C}\end{math}.{ }Powers{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }used{ }to{ }express{ }a{ }finite{ }jet{ }are
cancelled{ }in{ }this{ }argument{ }and{ }do{ }not{ }multiply{ }the{ }constructed
point.{ }This{ }works{ }for{ }the{ }same{ }retraction{ }at{ }every{ }\begin{math}\mathnormal{a}\end{math},{ }and{ }for
every{ }asserted{ }order,{ }without{ }Galois{ }equivariance{ }of{ }\begin{math}\lambda\end{math}.

\paragraph{The two divided differences.}
Let{ }\begin{math}\mathnormal{J}_{\mathnormal{j}}(\mathnormal{i};\mathnormal{r})\end{math}{ }be{ }the{ }ideal{ }of{ }universal{ }constant-lifting{ }multipliers
at{ }letter{ }\begin{math}\mathnormal{i}\end{math}{ }with{ }profile{ }\begin{math}\mathrm{st}_{\mathnormal{j}}\end{math},{ }enlarged{ }by{ }\begin{math}(\mathnormal{r})\end{math}.
Frobenius{ }takes{ }\begin{math}\mathnormal{J}_{0}(\mathnormal{i};\mathnormal{r})\end{math}{ }to{ }\begin{math}\mathnormal{J}_{1}(\sigma \mathnormal{i};\mathnormal{r})\end{math}{ }for{ }\begin{math}\mathnormal{r}\end{math}{ }a{ }power
of{ }\begin{math}\mathnormal{p}\end{math}{ }or{ }zero.{ }For{ }\begin{math}\mathnormal{f} \in \mathnormal{J}_{1}(\mathnormal{i};\mathnormal{r}) \cap \mathnormal{S}\end{math}{ }choose{ }the{ }lifts{ }and{ }a
common{ }modulus{ }witness{ }over{ }\begin{math}\mathnormal{S}\end{math}{ }by{ }the{ }retraction.{ }Their{ }level-zero
residues{ }are{ }in{ }\begin{math}\mathnormal{K}\end{math},{ }so{ }the{ }Galois{ }difference{ }gains{ }one{ }order{ }there.
More{ }explicitly,{ }if{ }\begin{math}\mathnormal{x}\end{math}{ }lifts{ }\begin{math}(\mathnormal{f}-rb)\mathnormal{c}_{\mathnormal{i}}\end{math}{ }with{ }the{ }common{ }\begin{math}\mathnormal{b} \in \mathnormal{S}\end{math},
then{ }\begin{math}(gx-\mathnormal{x})/(\Delta \mathnormal{E}_{0})\end{math}{ }retains{ }\begin{math}\mathrm{st}_{1}\end{math}{ }and{ }projects{ }to
\begin{displaymath}
 \left(\frac{gf-\mathnormal{f}}{\Delta \mathnormal{E}_{0}}
       -\mathnormal{r}\frac{gb-\mathnormal{b}}{\Delta \mathnormal{E}_{0}}\right)\mathnormal{c}_{\mathnormal{i}}.
\end{displaymath}
The{ }second{ }divided{ }difference{ }is{ }in{ }\begin{math}\mathnormal{A}\end{math}{ }because
\begin{math}gz-\mathnormal{z} \in \Delta \mathnormal{E}_{0}\mathnormal{A}\end{math}.{ }Thus{ }the{ }modulus{ }witness{ }remains{ }common,
and{ }\begin{math}\alpha(gf-\mathnormal{f})/(\Delta \mathnormal{E}_{0}) \in \mathnormal{J}_{1}(\mathnormal{i};\mathnormal{r})\end{math}{ }for{ }every{ }\begin{math}\alpha \in \mathnormal{A}\end{math}.
With{ }\begin{math}gz = \gamma \mathnormal{z}\end{math}{ }and{ }\begin{math}\mathnormal{n} > 0\end{math},{ }put{ }\begin{math}\mathnormal{h} = \mathnormal{v}_{\mathnormal{p}}(\mathnormal{n})\end{math}.{ }The{ }quotient
\begin{math}(\gamma^{\mathnormal{n}}-1)/(\tau \mathnormal{E}_{0})\end{math}{ }is{ }a{ }unit{ }times{ }\begin{math}\prod_{\mathnormal{j} = 1}^{\mathnormal{h}} \mathnormal{E}_{\mathnormal{j}}\end{math}
and{ }the{ }product{ }reduces{ }to{ }\begin{math}\mathnormal{p}^{\mathnormal{h}} \bmod \mathnormal{z}\end{math}.
For{ }\begin{math}\mathnormal{f} = \mathnormal{p}^{\mathnormal{c}} \mathnormal{z}^{\mathnormal{n}}\end{math}{ }this{ }gives{ }\begin{math}\mathnormal{p}^{\mathnormal{c}+\mathnormal{h}}\mathnormal{z}^{\mathnormal{n}-1}\end{math}
by{ }removing{ }the{ }unit{ }and{ }subtracting{ }a{ }multiple{ }of{ }\begin{math}\mathnormal{f}\end{math}.
For{ }\begin{math}\mathnormal{f} = \mathnormal{p}^{\mathnormal{c}} \mathnormal{z}^{\mathnormal{b}} \mathnormal{E}_{0}^{\mathnormal{n}}\end{math}{ }use{ }the
level-zero{ }valuation{ }calculation{ }below{ }to{ }choose{ }\begin{math}\nu\end{math}{ }with
\begin{math}\nu((gE_{0}/\mathnormal{E}_{0})^{\mathnormal{n}}-1)/\Delta \equiv \mathnormal{p}^{\mathnormal{d}_{\mathnormal{K}}+\mathnormal{h}} \bmod \mathnormal{E}_{0}\end{math}.
Multiplication{ }of{ }the{ }divided{ }difference{ }by{ }\begin{math}\mathnormal{z}\nu\end{math}{ }leaves
\begin{math}\mathnormal{p}^{\mathnormal{c}+\mathnormal{d}_{\mathnormal{K}}+\mathnormal{h}}\mathnormal{z}^{\mathnormal{b}+1}\mathnormal{E}_{0}^{\mathnormal{n}-1}\end{math}{ }modulo{ }\begin{math}\mathnormal{f}\end{math}.{ }Thus{ }eliminating{ }\begin{math}\mathnormal{n}\end{math}
Eisenstein{ }factors{ }costs{ }\begin{math}nd_{\mathnormal{K}}+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{n}!)\end{math}.{ }Lowering{ }\begin{math}\mathnormal{z}^{\mathnormal{N}}\end{math}{ }to
\begin{math}\mathnormal{z}^{\mathnormal{p}\lfloor \mathnormal{N}/\mathnormal{p}\rfloor}\end{math}{ }costs{ }zero{ }since{ }the{ }omitted{ }factors{ }are
prime{ }to{ }\begin{math}\mathnormal{p}\end{math}.

For{ }a{ }global{ }upper{ }jump{ }bound{ }\begin{math}\mathnormal{h}\end{math}{ }and{ }modulus{ }\begin{math}\mathnormal{p}^{\kappa_{0}+1}\end{math},
let{ }\begin{math}\mathnormal{B}_{0}\end{math}{ }be{ }least{ }with{ }\begin{math}\mathnormal{z}^{\mathnormal{B}_{0}}\end{math}{ }in{ }every{ }level-zero{ }ideal.
Existence{ }follows{ }by{ }clearing{ }powers{ }of{ }\begin{math}\tau\end{math}{ }in{ }the{ }first{ }lattice
comparison:{ }a{ }finite{ }parameter{ }basis{ }gives{ }\begin{math}\tau^{\mathnormal{d}}\end{math}{ }in{ }the{ }exact
ideal.{ }Since{ }\begin{math}\mathnormal{A}/\mathnormal{p}\end{math}{ }is{ }a{ }rank-one{ }valuation{ }ring,{ }some{ }\begin{math}\mathnormal{z}^{\mathnormal{b}}\end{math}{ }lies
in{ }\begin{math}(\tau^{\mathnormal{d}},\mathnormal{p})\end{math},{ }and{ }raising{ }to{ }the{ }\begin{math}\kappa_{0}+1\end{math}{ }power{ }puts
\begin{math}\mathnormal{z}^{\mathnormal{b}(\kappa_{0}+1)}\end{math}{ }in{ }\begin{math}(\tau^{\mathnormal{d}},\mathnormal{p}^{\kappa_{0}+1})\end{math}.
Multiplication{ }by{ }\begin{math}\mathnormal{E}_{0}^{\mathnormal{h}}\end{math}{ }gives{ }level{ }one.{ }As{ }\begin{math}\mathnormal{z}^{\mathnormal{e}} \in (\mathnormal{E}_{0},\mathnormal{p})\end{math},
binomial{ }expansion{ }gives{ }\begin{math}\mathnormal{z}^{\mathnormal{B}_{0}+\mathnormal{e}(\mathnormal{h}+\kappa_{0})}\end{math}{ }there{ }too.
Lowering{ }for{ }free,{ }then{ }inverting{ }Frobenius,{ }yields
\begin{math}(\mathnormal{p}-1)\mathnormal{B}_{0} \leq \mathnormal{e}(\mathnormal{h}+\kappa_{0})\end{math}{ }by{ }minimality.
When{ }\begin{math}\mathnormal{e} = 1\end{math},{ }\begin{math}\mathnormal{p}\geq5\end{math},{ }\begin{math}\mathnormal{h} = (\mathnormal{p}-3)\kappa_{0}\end{math},{ }Legendre{ }gives
\begin{math}\mathnormal{B}_{0}+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{B}_{0}!) \leq \kappa_{0}\end{math}.{ }Passing{ }to{ }level{ }one{ }by{ }Frobenius{ }and
lowering{ }from{ }\begin{math}pB_{0}\end{math}{ }to{ }\begin{math}pm\end{math}{ }therefore{ }costs{ }at{ }most
\begin{math}\kappa_{0}-\mathnormal{m}\end{math}{ }for{ }\begin{math}0 \leq \mathnormal{m} \leq \mathnormal{B}_{0}\end{math}.
For{ }\begin{math}\mathnormal{B}_{0} < \mathnormal{m} \leq \kappa_{0}\end{math}{ }multiplication{ }suffices.
In{ }particular{ }\begin{math}\mathnormal{p}^{\kappa_{0}}\end{math}{ }lifts{ }exactly{ }since{ }a{ }modulus{ }error
gives{ }\begin{math}\mathnormal{p}^{\kappa_{0}}(1-pb)\end{math}{ }with{ }\begin{math}1-pb\end{math}{ }a{ }unit.{ }This{ }removes{ }the
modulus{ }throughout:{ }\begin{math}(\mathnormal{p}^{\kappa_{0}+1})\end{math}{ }is{ }now{ }contained{ }in{ }the
exact{ }ideal,{ }so{ }every{ }previously{ }obtained{ }monomial{ }is{ }exact.
The{ }binomial{ }formula{ }for{ }\begin{math}\mathnormal{E}_{0} = \mathnormal{z}+\mathnormal{p}\end{math}{ }now{ }proves
\begin{math}\mathnormal{p}^{\mathnormal{s}} \mathnormal{E}_{0}^{\mathnormal{t}} \in \mathnormal{J}_{0}(\mathnormal{i};0)\end{math}{ }whenever{ }\begin{math}\mathnormal{s}+\mathnormal{t} = \kappa_{0}\end{math}.
The{ }local{ }letters{ }and{ }the{ }parameters{ }\begin{math}\mathnormal{s},\mathnormal{t}\end{math}{ }here{ }refer{ }only{ }to{ }this
lifting{ }calculation.

\paragraph{Applying the filtration to the cup.}
In{ }D.18{ }the{ }required{ }four{ }inclusions{ }use{ }the{ }Kummer{ }chart
\begin{math}\mathnormal{z} = [\pi^{\flat}]\end{math},{ }its{ }Eisenstein{ }factor{ }\begin{math}\mathnormal{E}_{0}\end{math},{ }and{ }the{ }divisors
\begin{math}\varphi^{\mathnormal{a}} \mathnormal{E}_{0}\end{math}.{ }A{ }sufficient{ }order{ }inequality{ }is
\begin{math}\mathnormal{Z}(\mathnormal{a},-\mathnormal{u}-\mathnormal{v}-1)+\mathnormal{D}_{1}(\mathnormal{a},\mathnormal{u})+\mathnormal{D}_{2}(\mathnormal{a},\mathnormal{v}) > 0\end{math}{ }for{ }the{ }third{ }order{ }and{ }two
kernel{ }orders.{ }Indeed{ }the{ }tensor{ }filtration{ }adds{ }orders,{ }and{ }the
Tate{ }jump{ }is{ }\begin{math}-1\end{math}.{ }For{ }two{ }lifts{ }on{ }successive{ }cuts{ }one{ }must{ }take
the{ }minimum{ }of{ }the{ }current{ }and{ }transported{ }orders{ }for{ }a{ }difference,
across{ }the{ }two{ }adjacent{ }cuts.{ }Where{ }the{ }first{ }side{ }leads{ }take{ }\begin{math}\mathnormal{W}' = \mathnormal{X}\end{math},
else{ }take{ }\begin{math}\mathnormal{W}' = \varphi \mathnormal{X}\end{math}.{ }This{ }removes{ }one{ }of{ }the{ }difference{ }terms.

The{ }price{ }of{ }increasing{ }depth{ }\begin{math}\mathnormal{n}\end{math}{ }at{ }level{ }\begin{math}\mathnormal{a}\end{math}{ }is
\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{n})+\mathnormal{d}_{\mathnormal{K}}+3\mathnormal{a}\end{math},{ }taking{ }cost{ }zero{ }for{ }the{ }valuation{ }term{ }at{ }\begin{math}\mathnormal{n} = 0\end{math},
where{ }\begin{math}\mathnormal{d}_{\mathnormal{K}} = 0\end{math}{ }if{ }\begin{math}\mathnormal{e}_{\mathnormal{v}} = 1\end{math}{ }and{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{e}_{\mathnormal{v}})+1\end{math}{ }otherwise.
For{ }\begin{math}\mathnormal{n}\neq0\end{math}{ }choose{ }the{ }Kummer{ }shift{ }\begin{math}gz = [\epsilon]^{\mathnormal{p}^{\mathnormal{a}}}\mathnormal{z}\end{math}.
Taylor{ }expansion{ }of{ }\begin{math}gE_{0}/\mathnormal{E}_{0}\end{math}{ }at{ }\begin{math}\pi\end{math}{ }introduces{ }\begin{math}\mathnormal{E}_{0}'(\pi)\end{math},
whose{ }valuation{ }is{ }at{ }most{ }\begin{math}\mathnormal{d}_{\mathnormal{K}}\end{math}{ }by{ }the{ }distinct{ }fractional{ }parts
of{ }the{ }derivative{ }terms.{ }Taking{ }the{ }\begin{math}\mathnormal{n}\end{math}th{ }power{ }adds{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{n})\end{math}
by{ }the{ }binomial{ }expansion.{ }The{ }normalized{ }difference{ }at{ }level{ }\begin{math}\mathnormal{a}\end{math}
costs{ }at{ }most{ }a{ }further{ }\begin{math}\mathnormal{a}+(1-\mathnormal{p}^{-\mathnormal{a}})(1/\mathnormal{e}_{\mathnormal{v}}+1/(\mathnormal{p}-1))\leq3\mathnormal{a}\end{math}.
At{ }zero,{ }averaging{ }over{ }the{ }shifts{ }annihilates{ }the{ }nonconstant{ }powers{ }of
\begin{math}\pi_{\mathnormal{a}}\end{math}{ }by{ }a{ }geometric{ }sum.{ }In{ }detail,{ }for{ }\begin{math}\mathnormal{n}\neq0\end{math}{ }put
\begin{math}\omega = gE_{\mathnormal{a}}/\mathnormal{E}_{\mathnormal{a}}\end{math},{ }\begin{math}\mathnormal{X} = (\omega^{\mathnormal{n}}-1)/\Delta\end{math}.
The{ }derivative{ }bound{ }gives{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\theta_{\mathnormal{a}} \mathnormal{X}) \leq \mathnormal{c}(\mathnormal{a},\mathnormal{n})\end{math}{ }for{ }the
stated cost \begin{math}\mathnormal{c}(\mathnormal{a},\mathnormal{n})\end{math}. Choose \begin{math}\nu\end{math} with \begin{math}\nu \mathnormal{X} \equiv
\mathnormal{p}^{\mathnormal{c}(\mathnormal{a},\mathnormal{n})} \bmod \mathnormal{E}_{\mathnormal{a}}\end{math}. By [\bref{89}, Theorems 1-2] the invariant part
of{ }\begin{math}\mathnormal{B}_{\mathrm{dR}}/\operatorname{Fil}^{\mathnormal{n}}\end{math}{ }consists{ }of{ }images{ }of{ }constants
from{ }\begin{math}\mathnormal{K}\end{math},{ }by{ }successively{ }eliminating{ }the{ }nonzero{ }graded{ }degrees.
The{ }shift{ }fixes{ }\begin{math}\mathnormal{K}(\pi_{\mathnormal{a}})\end{math},{ }hence{ }fixes{ }the{ }leading{ }coefficient
of{ }the{ }remainder{ }after{ }subtracting{ }that{ }constant.{ }Thus{ }the{ }correction
\begin{math}\mathnormal{p}^{\mathnormal{c}(\mathnormal{a},\mathnormal{n})}\mathnormal{x}-\nu(gx-\mathnormal{x})/\Delta\end{math}{ }cancels{ }the{ }degree{ }\begin{math}\mathnormal{n}\end{math}{ }remainder.
Applying{ }the{ }retraction{ }above{ }preserves{ }that{ }cancellation.{ }Earlier
depths{ }are{ }retained{ }since{ }the{ }correction{ }term{ }has{ }at{ }least{ }those
orders{ }and{ }the{ }order{ }conditions{ }are{ }Galois{ }stable.{ }The{ }arithmetic{ }consequences{ }are{ }as{ }follows.

\begin{itemize}
\item For \begin{math}\mathnormal{p} \mid \mathnormal{N}_{1}\mathnormal{d}\end{math}, use cuts with \begin{math}\mathnormal{J}\end{math} thin successors. The gap
is{ }at{ }most{ }\begin{math}2\mathnormal{J}+1\end{math}{ }by{ }the{ }short-order{ }separation{ }of{ }Calculation~D.16.5.{ }With{ }upper{ }jump{ }bounds{ }\begin{math}\omega,\omega'\end{math}
globally{ }and{ }on{ }successors,{ }a{ }starting{ }multiplier{ }\begin{math}\mathnormal{z}^{\mathnormal{A}}\end{math}{ }satisfies
\begin{math}(\mathnormal{p}-1)\mathnormal{A} \leq \mathnormal{e}_{\mathnormal{v}}(\omega+\mathnormal{k}_{0})\end{math}.{ }Each{ }backward{ }step{ }replaces{ }\begin{math}\mathnormal{n}\end{math}{ }by
\begin{math}\lfloor(\mathnormal{n}+\omega')/\mathnormal{p}\rfloor\end{math}{ }and{ }costs{ }\begin{math}\mathnormal{d}_{\mathnormal{K}}\omega'+\mathnormal{v}_{\mathnormal{p}}(\omega'!)\end{math}.
After{ }\begin{math}\mathnormal{J}\end{math}{ }steps{ }\begin{math}\mathnormal{n} \leq \mathnormal{A}/\mathnormal{p}^{\mathnormal{J}}+\omega'/(\mathnormal{p}-1)\end{math}.{ }The{ }final{ }cost
\begin{math}\mathnormal{v}_{\mathnormal{p}}((pn)!)\leq2\mathnormal{n}\end{math}{ }gives{ }(D.65){ }provided
\[
 \NumberedFormula{\mathnormal{p}^{\mathnormal{J}+1}\geq8\mathnormal{e}_{\mathnormal{v}},\qquad
 \mathnormal{k}_{0}\geq2Jd_{\mathnormal{K}}\omega'+(2\mathnormal{J}+4)\omega'/(\mathnormal{p}-1)+8\mathnormal{e}_{\mathnormal{v}}\omega/\mathnormal{p}^{\mathnormal{J}+1}.}\tag{D.65}
\]
Use{ }\begin{math}\omega = 2(\mathnormal{B}+\delta)\end{math},{ }\begin{math}\omega' = 18\mathnormal{G}_{2}\end{math},
\begin{math}\mathnormal{k}_{0} = 16(\mathnormal{J}+1)\mathnormal{k}\end{math}.{ }The{ }three{ }lift{ }costs{ }in{ }D.18{ }sum{ }to
\begin{math}(25+25+1)\mathnormal{k}_{0}\leq10^{4}km\end{math}.
\item For \begin{math}\mathnormal{p} > \mathnormal{Q}_{*}\end{math} and \begin{math}\lambda \geq \mathnormal{H}^{3}\end{math}, put \begin{math}\mathnormal{b} = \mathnormal{B}+\delta\end{math},
\begin{math}\mathnormal{g} = \mathnormal{G}_{2}+\delta\end{math},{ }\begin{math}\mathnormal{W}_{1} = \mathnormal{W}+4\eta\end{math}.{ }Then
\begin{math}\mathnormal{b} < kp^{2}\end{math},{ }\begin{math}2\mathnormal{g} < kp\end{math},{ }\begin{math}\mathnormal{W}_{1} \leq \mathnormal{k}\end{math}{ }by{ }\begin{math}2\mathnormal{B} < \mathnormal{p}(\lambda+1)\end{math}{ }and{ }the{ }scale
bounds.{ }Use{ }shift{ }\begin{math}\max(0,\lfloor \mathnormal{b}/\mathnormal{p}\rfloor-7\mathnormal{k})\end{math}{ }before{ }a{ }thick
letter{ }and{ }zero{ }otherwise.{ }Cut{ }when{ }this{ }is{ }below{ }the{ }current{ }centre.
A{ }noncut{ }is{ }thin{ }and{ }followed{ }by{ }a{ }thick{ }cut,{ }so{ }the{ }gap{ }is{ }at{ }most{ }two.
The{ }lift{ }cost{ }in{ }the{ }two-position{ }case{ }of{ }D.17.6{ }is
\begin{math}\kappa_{*} = 120\mathnormal{k}+24\lfloor\log_{\mathnormal{p}}(2(\mathnormal{b}+\mathnormal{W}_{1}))\rfloor+1\end{math}.
The{ }six{ }depth{ }levels{ }cost{ }at{ }most{ }\begin{math}98\mathnormal{k}+2\lfloor\log_{\mathnormal{p}}(2(\mathnormal{b}+\mathnormal{W}_{1}))\rfloor\end{math}
each{ }by{ }counting{ }multiples{ }of{ }\begin{math}\mathnormal{p}^{\mathnormal{j}}\end{math}{ }and{ }adding{ }the{ }level{ }costs.
Thus{ }the{ }three{ }charges{ }total{ }at{ }most{ }\begin{math}51\kappa_{*}\leq10^{4}km\end{math}.
\item If \begin{math}\mathnormal{p} > \mathnormal{Q}_{*}\end{math} and \begin{math}\lambda < \mathnormal{H}^{3}\end{math}, put \begin{math}\mathnormal{A} = 2(\lambda+1)\end{math}.
Then{ }\begin{math}pA > 4\mathnormal{B}\end{math}.{ }The{ }factorial{ }and{ }the{ }extra{ }product{ }around{ }\begin{math}\mathnormal{B}\end{math}{ }in
\begin{math}\mathnormal{A}_{\mathrm{crys}}\end{math}{ }exclude{ }nonzero{ }multiples{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }within
\begin{math}6(\mathnormal{A}+\eta+\mathnormal{W})\end{math}{ }of{ }\begin{math}0,\pm\beta\end{math}.{ }A{ }multiple{ }near{ }the{ }thick{ }centre
alone{ }would{ }cost{ }\begin{math}\mathnormal{H}^{3}\end{math}.{ }Hence{ }level-zero{ }improvements{ }there{ }are{ }free.
For{ }the{ }row{ }with{ }\begin{math}\lambda < \mathnormal{H}/5\end{math},{ }the{ }interval{ }\begin{math}[-\mathnormal{A},0)\end{math}{ }is{ }empty{ }of
the{ }two{ }sides'{ }jumps.{ }For{ }the{ }dual{ }Tate{ }slot{ }the{ }one-sided{ }extension
surjects onto the unit by [\bref{29}, Theorem 3.14]. The corresponding orders
in{ }D.18.7{ }give{ }zero{ }loss{ }in{ }these{ }two{ }cases.

Otherwise{ }let{ }\begin{math}\mathnormal{n}_{\mathnormal{i}},\mathnormal{r}_{\mathnormal{i}}\end{math}{ }be{ }\begin{math}\mathnormal{f}_{\mathnormal{v}}\end{math}{ }times{ }the{ }low{ }and{ }total{ }multiplicities
at{ }letter{ }\begin{math}\mathnormal{i}\end{math}{ }over{ }coefficient{ }embeddings.{ }Choose{ }an{ }evaluation{ }minor
of{ }greatest{ }absolute{ }determinant.{ }Cramer's{ }rule{ }makes{ }all{ }coordinates
integral.{ }After{ }retraction{ }and{ }reduction{ }modulo{ }\begin{math}\mathnormal{E}_{0}\end{math},{ }each{ }leading
form{ }contributes{ }at{ }most{ }\begin{math}\mathnormal{f}_{\mathnormal{v}}\end{math}{ }independent{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}{ }coordinates.
Thus{ }raising{ }an{ }order{ }at{ }jump{ }\begin{math}\mathnormal{v}\end{math}{ }in{ }a{ }quotient{ }annihilated{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{A}}\end{math}{ }costs
at{ }most{ }\begin{math}Af_{\mathnormal{v}} \mathnormal{m}_{\mathnormal{i}}(\mathnormal{v})\end{math},{ }with{ }\begin{math}\mathnormal{m}_{\mathnormal{i}}(\mathnormal{v})\end{math}{ }its{ }multiplicity.
Removing{ }all{ }low{ }poles{ }costs{ }\begin{math}An_{\mathnormal{i}}\end{math}.{ }Moving{ }level{ }zero{ }to{ }the{ }next
multiple{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }above{ }\begin{math}\beta_{\mathnormal{i}}+\mathnormal{W}+2\mathnormal{A}\end{math}{ }costs{ }at{ }most{ }\begin{math}(\mathnormal{A}+1)\mathnormal{n}_{\mathnormal{i}}\end{math}
by{ }Legendre's{ }formula.{ }The{ }level-one{ }steps{ }cost
\begin{math}3(\mathnormal{W}+1)\mathnormal{r}_{\mathnormal{i}-1}+6An_{\mathnormal{i}-1}\end{math}.{ }Intersection{ }adds{ }colengths{ }and{ }the
predecessor{ }permutes{ }the{ }letters.{ }Dividing{ }by
\begin{math}[\operatorname{Frac}(\mathcal{O}):\mathbf{Q}_{\mathnormal{p}}]\end{math}{ }bounds{ }the{ }normalized
loss{ }by{ }\begin{math}11\mathnormal{f}_{\mathnormal{v}}((\mathnormal{A}+1)\mu+(\mathnormal{W}+1)\mathnormal{R})\end{math}.{ }Here{ }\begin{math}\mathnormal{A}+1\leq3\lambda\end{math}{ }and
\begin{math}\mathnormal{W}+1 \leq \mathnormal{k}\end{math}.
\end{itemize}

\paragraph{Combination at the two precisions.}
Calculation{ }D.17{ }gives{ }the{ }tame{ }descent,{ }principal-part{ }correction{ }and
signed{ }Wach{ }lift.{ }Calculation{ }D.18{ }applies{ }the{ }integral{ }jet{ }estimates{ }above
to{ }the{ }simultaneous{ }Kummer{ }submodule.{ }The{ }exponents{ }in{ }the{ }next{ }display
are{ }the{ }losses{ }of{ }these{ }constructions,{ }with{ }normalized{ }lengths{ }as{ }above.

To{ }check{ }that{ }we{ }have{ }covered{ }every{ }coefficient{ }prime,{ }start{ }with
\begin{math}\mathnormal{g}_{0},\mathnormal{g}_{1}\end{math}.{ }Both{ }split{ }completely{ }in{ }\begin{math}\mathnormal{E}\end{math}{ }and{ }fall{ }under{ }the{ }tame
calculation.{ }The{ }ramified{ }Kummer{ }calculation{ }treats{ }the{ }primes
dividing{ }\begin{math}\mathnormal{N}_{1}\mathnormal{d}\end{math}.{ }They{ }all{ }belong{ }to{ }\begin{math}\{2,3,5,7,\mathnormal{d}\}\end{math}{ }and{ }eventually
lie{ }below{ }\begin{math}\mathnormal{Q}_{*}\end{math}.{ }The{ }remaining
primes{ }\begin{math}\mathnormal{p} \leq \mathnormal{Q}_{*}\end{math}{ }are{ }the{ }unramified{ }Wach{ }cases.{ }Every{ }other{ }prime
is{ }unramified{ }and{ }belongs{ }to{ }one{ }of{ }the{ }two{ }Kummer{ }branches{ }according
to{ }whether{ }\begin{math}\lambda \geq \mathnormal{H}^{3}\end{math}.{ }The{ }ray-character{ }primes{ }chosen{ }later
avoid{ }the{ }coefficient{ }prime,{ }and{ }those{ }characters{ }are{ }trivial{ }at{ }its
places.{ }For{ }the{ }small{ }unramified{ }branch{ }the{ }exponent{ }is{ }\begin{math}\mathnormal{o}(\mathnormal{k})\end{math}
uniformly{ }as{ }proved{ }above,{ }so{ }its{ }normalized{ }length{ }is{ }eventually
at{ }most{ }\begin{math}2\mathnormal{f}_{\mathnormal{v}}Rk\end{math}{ }by{ }(D.62).

For{ }the{ }crystalline{ }cases{ }(D.62){ }gives{ }the{ }common{ }upper{ }bound
\[
 \NumberedFormula{\mathnormal{e}_{\mathnormal{v}}\mathnormal{f}_{\mathnormal{v}}\,10^{5}(Rkm+\mu\lambda)
 \leq [\mathnormal{K}:\mathbf{Q}_{\mathnormal{p}}]\frac{\mathnormal{R}}{\mathnormal{x}_{\mathnormal{L}}}\operatorname{loss}_{\mathrm{crys}}(\mathnormal{p}),
 \qquad
 \operatorname{loss}_{\mathrm{crys}}(\mathnormal{p})
 = 10^{6}\frac m\kappa\bigl(Bv_{\mathnormal{p}}(\mathnormal{g}_{0}\mathnormal{g}_{1})+\lambda\bigr).}\tag{D.66}
\]
Indeed{ }\begin{math}\mathnormal{k}\leq2\lambda/(\kappa \mathnormal{t})\end{math}{ }and{ }\begin{math}\mathnormal{x}_{\mathnormal{L}} \leq \mathnormal{t}\end{math}.
At{ }the{ }tame{ }places{ }\begin{math}\mathnormal{t}\,\mathnormal{O}(\mathnormal{r}^{20}) = \mathnormal{o}(Bm/\kappa)\end{math},{ }giving{ }the{ }same
right{ }side.{ }This{ }gives{ }the{ }common{ }allowance{ }(D.66).{ }Apply{ }it
at{ }\begin{math}\mathnormal{p}^{\mathnormal{M}_{\ell}}\end{math}{ }for{ }the{ }row{ }and{ }\begin{math}\mathnormal{p}^{\nu}\end{math}{ }for{ }the{ }Tate{ }slots.{ }The{ }global
quotient{ }injects{ }into{ }the{ }sum{ }of{ }the{ }local{ }ones.{ }Since{ }the{ }completion
degrees{ }sum{ }to{ }\begin{math}2\mathnormal{f}\end{math},{ }the{ }charge{ }at{ }the{ }two{ }precisions{ }together{ }is
\begin{displaymath}
 2\mathnormal{f}(\mathnormal{r}'+\mathnormal{t}'/\mathnormal{t})\operatorname{loss}_{\mathrm{crys}}(\mathnormal{p})
 \leq4fr'\operatorname{loss}_{\mathrm{crys}}(\mathnormal{p}).
\end{displaymath}
\arithmeticsection{Integral lifting with tame descent and with signed crystalline weights}

We{ }establish{ }the{ }two{ }lifting{ }assertions{ }used{ }in{ }the{ }crystalline{ }allowance.
Write{ }\begin{math}\mathnormal{p}\end{math}{ }for{ }the{ }coefficient{ }prime.{ }All{ }powers{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }below{ }are
absolute,{ }even{ }over{ }a{ }ramified{ }coefficient{ }DVR{ }\begin{math}\mathcal{O}\end{math}.{ }Scalar
extension{ }to{ }a{ }larger{ }finite{ }splitting{ }field{ }is{ }harmless.{ }It{ }is{ }faithfully
flat{ }and{ }integral{ }cochains{ }commute{ }with{ }this{ }base{ }change{ }by{ }choosing{ }a
finite{ }free{ }basis.{ }The{ }same{ }holds{ }for{ }the{ }kernel{ }defining{ }rational{ }finite
cohomology.{ }An{ }annihilator{ }obtained{ }after{ }extension{ }descends.

\arithmeticsubsection{Tame inertia and the two comparison lattices}

Suppose{ }\begin{math}\mathnormal{T}_{1}\twoheadrightarrow \mathnormal{T}_{2}\end{math}{ }is{ }an{ }integral{ }surjection{ }over
\begin{math}\mathbf{Q}_{\mathnormal{p}}\end{math}{ }between{ }potentially{ }crystalline{ }lattices.{ }Put{ }\begin{math}\mathnormal{T}_{0}\end{math}{ }equal
to{ }its{ }kernel.{ }Let{ }\begin{math}\Sigma\end{math}{ }be{ }a{ }Frobenius-stable{ }set{ }of{ }tame{ }characters,
including{ }\begin{math}1\end{math},{ }of{ }cardinality{ }at{ }most{ }\begin{math}\mathnormal{N}\geq2\end{math},{ }and{ }let{ }\begin{math}\mathnormal{U}\end{math}{ }be{ }a{ }set{ }of
at{ }most{ }\begin{math}\mathnormal{N}+1\end{math}{ }jumps,{ }including{ }zero.{ }Assume{ }the{ }types{ }and{ }jumps{ }belong
to{ }these{ }sets{ }and
\begin{displaymath}
 \mathnormal{U} \subset[-\eta,\mathnormal{H}],\qquad 1 \leq \eta < \mathnormal{H},\qquad 40(HN^{2}+\mathnormal{N}^{3}) < \mathnormal{p}.
\end{displaymath}
Let{ }\begin{math}\mathnormal{q}\end{math}{ }be{ }the{ }maximum{ }period{ }under{ }\begin{math}\mathnormal{p}\end{math}th{ }powers{ }of{ }a{ }ratio{ }of{ }two
characters.{ }If{ }both{ }lie{ }in{ }one{ }orbit,{ }its{ }size{ }is{ }at{ }most{ }\begin{math}\mathnormal{N}-1\end{math}{ }unless
both{ }are{ }trivial.{ }If{ }in{ }distinct{ }orbits{ }of{ }lengths{ }\begin{math}\mathnormal{d},\mathnormal{d}'\end{math},{ }their{ }ratio
has{ }period{ }at{ }most{ }\begin{math}dd'\leq \mathnormal{N}^{2}/4\end{math}.{ }Consequently{ }\begin{math}\mathnormal{q} \leq \lfloor \mathnormal{N}^{2}/4\rfloor\end{math}.
Let{ }\begin{math}\mathnormal{a}\end{math}{ }be{ }the{ }least{ }common{ }multiple{ }of{ }the{ }individual{ }periods,
\begin{math}\mathnormal{e} = \mathnormal{p}^{\mathnormal{a}}-1\end{math},{ }and{ }\begin{math}\mathnormal{K}' = \mathbf{Q}_{\mathnormal{p}^{\mathnormal{a}}}(\pi)\end{math}{ }with{ }\begin{math}\pi^{\mathnormal{e}} = -\mathnormal{p}\end{math}.
All{ }the{ }characters{ }die{ }on{ }inertia{ }over{ }\begin{math}\mathnormal{K}'\end{math}{ }since{ }their{ }orders{ }divide
\begin{math}\mathnormal{e}\end{math}.{ }Crystallinity{ }follows{ }from{ }potentially{ }crystalline{ }comparison{ }by
unramified{ }descent{ }on{ }the{ }periods.{ }The{ }group
\begin{math}\Delta =\operatorname{Gal}(\mathnormal{K}'/\mathbf{Q}_{\mathnormal{p}})\end{math}{ }has{ }order{ }\begin{math}ae\end{math}{ }prime{ }to
\begin{math}\mathnormal{p}\end{math}.{ }In{ }particular{ }taking{ }its{ }invariants{ }is{ }exact.

Use{ }\begin{math}\mathnormal{A} = \mathcal{O}[[\mathnormal{u}]]\end{math}{ }on{ }each{ }embedding{ }of{ }the{ }unramified{ }part,
\begin{math}\mathnormal{V} = \mathnormal{u}^{\mathnormal{e}}\end{math},{ }\begin{math}\mathnormal{E} = \mathnormal{V}+\mathnormal{p}\end{math},{ }and{ }the{ }\begin{math}\mathnormal{p}\end{math}-complete{ }divided-power{ }ring{ }\begin{math}\mathnormal{S}\end{math}{ }of
\begin{math}\mathnormal{E}\end{math}.{ }Products{ }over{ }these{ }embeddings{ }will{ }be{ }implicit.{ }Write{ }\begin{math}\mathnormal{M}\end{math}{ }for
the{ }covariant{ }Kisin{ }module,{ }\begin{math}\Phi\end{math}{ }for{ }its{ }semilinear{ }map,
\begin{math}\mathnormal{L} = \mathnormal{A}\Phi \mathnormal{M}\end{math},{ }\begin{math}\mathcal{L} = SL\end{math},{ }and{ }\begin{math}\partial\end{math}{ }for{ }the{ }Euler{ }connection
in{ }direction{ }\begin{math}\mathnormal{u}\,\mathnormal{d}/du\end{math}.{ }The{ }two{ }Frobenius{ }conventions
are{ }\begin{math}\varphi \mathnormal{u} = \mathnormal{u}^{\mathnormal{p}}\end{math}{ }and{ }cyclic{ }permutation{ }on{ }the{ }unramified{ }factors.
Write{ }\begin{math}\mathnormal{M}_{\mathnormal{R}},\mathnormal{L}_{\mathnormal{R}}\end{math}{ }for{ }extension{ }to{ }the{ }rational{ }analytic{ }disc
\begin{math}|\mathnormal{u}|\leq|\mathnormal{p}|^{1/\mathnormal{e}}\end{math},{ }and{ }\begin{math}\mathnormal{M}_{*},\mathnormal{L}_{*}\end{math}{ }for{ }the{ }product{ }of{ }rational{ }completions
at{ }the{ }roots{ }of{ }\begin{math}\mathnormal{E}\end{math}.{ }The{ }required{ }comparisons{ }are
\begin{displaymath}
 \mathnormal{E}^{\mathnormal{H}} \mathnormal{M} \subset \mathnormal{L} \subset \mathnormal{E}^{-\eta}\mathnormal{M},\quad
 \partial\mathcal{L} \subset \mathcal{L},\quad
 \mathnormal{E}\partial M_{\mathnormal{R}} \subset \mathnormal{M}_{\mathnormal{R}},\quad
 \partial\Phi = \mathnormal{p}\Phi\partial .
\end{displaymath}
Here{ }are{ }the{ }directions{ }of{ }the{ }comparison{ }maps.{ }Tensor{ }by
\begin{math}\mathbf{Z}_{\mathnormal{p}}(-\eta)\end{math},{ }whose{ }jump{ }is{ }\begin{math}\eta\end{math}{ }and{ }whose{ }Kisin{ }multiplier
is{ }\begin{math}\mathnormal{E}^{\eta}\end{math}{ }since{ }\begin{math}\mathnormal{E}(0) = \mathnormal{p}\end{math}.{ }The{ }shifted{ }interval{ }is{ }\begin{math}[0,\mathnormal{H}+\eta]\end{math}.
Use{ }the{ }dual{ }of{ }Liu's{ }contravariant{ }realization [\bref{62}, { }Theorems{ }2.3.5, 3.5.4] as{ }in [\bref{29}, { }Lemma{ }2.7].{ }Its{ }height{ }condition{ }is
\begin{math}\mathnormal{E}^{\mathnormal{H}+\eta}\mathnormal{M} \subset \mathnormal{E}^{\eta} \mathnormal{L} \subset \mathnormal{M}\end{math}.{ }In{ }its{ }Frobenius{ }frame{ }the
negative{ }of{ }Breuil's{ }monodromy{ }preserves{ }the{ }divided-power{ }lattice.
The{ }line{ }connection{ }in{ }this{ }frame{ }is
\begin{displaymath}
 -\eta\sum_{\mathnormal{n}\geq1} \mathnormal{u}\frac{\mathnormal{d}}{du}\log\varphi^{\mathnormal{n}}(\mathnormal{E}/\mathnormal{p}).
\end{displaymath}
Indeed{ }the{ }product{ }of{ }the{ }factors{ }\begin{math}\varphi^{\mathnormal{n}}(\mathnormal{E}/\mathnormal{p})^{\eta}\end{math}{ }from{ }\begin{math}\mathnormal{n} = 0\end{math}
gives{ }the{ }horizontal{ }multiplier{ }in{ }the{ }original{ }frame.{ }Moving{ }to
the{ }Frobenius{ }frame{ }removes{ }factor{ }zero.{ }Each{ }derivative{ }lies{ }in{ }\begin{math}\mathnormal{S}\end{math}
and{ }their{ }\begin{math}\mathnormal{p}\end{math}-orders{ }tend{ }to{ }infinity.{ }In{ }detail,
\begin{math}\varphi(\mathnormal{E})/\mathnormal{p} = 1+\mathnormal{V}^{\mathnormal{p}}/\mathnormal{p}\end{math}{ }is{ }a{ }unit{ }since{ }\begin{math}(\mathnormal{V}^{\mathnormal{p}}/\mathnormal{p})^{\mathnormal{p}} \in \mathnormal{p} \mathnormal{S}\end{math}{ }by
\begin{math}\mathnormal{v}_{\mathnormal{p}}((\mathnormal{p}^{2})!) = \mathnormal{p}+1\end{math},{ }and{ }the{ }\begin{math}\mathnormal{n}\end{math}th{ }derivative{ }has{ }the{ }factor
\begin{math}ep^{\mathnormal{n}} \mathnormal{V}^{\mathnormal{p}^{\mathnormal{n}}}/\mathnormal{p}\end{math}.{ }Untwisting{ }therefore{ }preserves{ }integrality.
The{ }connection{ }vanishes{ }on{ }the{ }fibre{ }at{ }zero{ }because{ }the{ }restricted
isocrystal{ }is{ }crystalline.

For{ }the{ }analytic{ }assertion{ }put{ }\begin{math}\mathnormal{t}_{0} = \mathnormal{E}\end{math}{ }at{ }a{ }root.{ }In{ }a{ }horizontal{ }basis
\begin{math}\mathnormal{d}_{\mathnormal{i}}\end{math}{ }of{ }\begin{math}\mathnormal{L}_{*}\end{math}{ }adapted{ }to{ }the{ }filtration,{ }Breuil's{ }recursion{ }tests
derivatives{ }and{ }specializes{ }at{ }\begin{math}\mathnormal{t}_{0} = 0\end{math} [\bref{62}, { }\S2.2, { }Corollary{ }3.2.3].
The{ }derivative{ }\begin{math}\partial t_{0} = \mathnormal{e}(\mathnormal{t}_{0}-\mathnormal{p})\end{math}{ }is{ }a{ }unit{ }in{ }the{ }rational
completion.{ }Thus{ }in{ }degree{ }\begin{math}\mathnormal{r}\end{math}{ }the{ }test{ }amounts{ }to{ }divisibility{ }by
\begin{math}\mathnormal{t}_{0}^{\max(\mathnormal{r}-\mathnormal{i},0)}\end{math}{ }in{ }the{ }coordinate{ }of{ }jump{ }\begin{math}\mathnormal{i}\end{math}.{ }At{ }full{ }effective{ }height{ }\begin{math}\mathnormal{r}\end{math}{ }it{ }is{ }precisely
\begin{math}\mathnormal{t}_{0}^{\mathnormal{r}}\mathnormal{M}_{*}\end{math}{ }by{ }the{ }base{ }change{ }filtration [\bref{62}, { }\S3.3].
Undoing{ }the{ }common{ }twist{ }gives{ }\begin{math}\mathnormal{M}_{*} = \sum_{\mathnormal{i}} \mathnormal{t}_{0}^{-\mathnormal{i}}\mathnormal{A}_{*}\mathnormal{d}_{\mathnormal{i}}\end{math},
with{ }\begin{math}\mathnormal{A}_{*}\end{math}{ }the{ }completed{ }coefficient{ }ring.{ }Differentiation{ }increases
the{ }pole{ }order{ }by{ }at{ }most{ }one.{ }Away{ }from{ }the{ }roots{ }an{ }invertible
analytic{ }matrix{ }takes{ }one{ }frame{ }to{ }the{ }other.{ }This{ }proves{ }the
assertion{ }on{ }the{ }disc{ }and{ }gives{ }the{ }elementary{ }divisors{ }of{ }the
principal{ }parts{ }used{ }below.

Inertia{ }acts{ }on{ }\begin{math}\mathnormal{u}\end{math}{ }by{ }its{ }tautological{ }tame{ }character.{ }Its{ }fibre
characters{ }on{ }\begin{math}\mathnormal{M}/uM\end{math}{ }belong{ }to{ }\begin{math}\Sigma\end{math}{ }by [\bref{33}, { }Appendix{ }F, Corollaries{ }F.23{ }and{ }F.25] applied{ }after{ }the{ }effective{ }twist,{ }whose
Weil{ }inertia{ }is{ }trivial.{ }The{ }Frobenius{ }frame{ }permutes{ }these{ }characters.
Idempotents{ }are{ }integral{ }since{ }\begin{math}\mathnormal{e}\end{math}{ }is{ }a{ }unit.{ }For{ }an{ }exact{ }triple
of{ }the{ }\begin{math}\mathnormal{T}_{\mathnormal{i}}\end{math}, [\bref{29}, { }Proposition{ }3.4] gives
\begin{math}0 \to \mathnormal{M}_{0} \to \mathnormal{M}_{1}\xrightarrow{\mathnormal{F}}\mathnormal{M}_{2}\end{math}{ }exact{ }to{ }the{ }middle{ }with{ }a
cokernel{ }annihilated{ }by{ }some{ }power{ }of{ }\begin{math}(\mathnormal{p},\mathnormal{u})\end{math}.{ }After{ }inverting{ }\begin{math}\mathnormal{p}\end{math}{ }it
is{ }split{ }exact{ }as{ }a{ }sequence{ }of{ }modules.{ }This{ }justifies{ }use{ }of
exactness{ }on{ }the{ }rational{ }completions.

\arithmeticsubsection{Bounding the cokernel and correcting its principal parts}

Let{ }\begin{math}\rho = 2(\mathnormal{N}-1)\mathnormal{q}\end{math},{ }\begin{math}\beta = \rho+1\end{math},{ }\begin{math}\mathnormal{m} = \mathnormal{H}+\eta+\beta\end{math}.
Then{ }\begin{math}2\mathnormal{m}+2 < \mathnormal{p}\end{math}.{ }For{ }completeness{ }the{ }Euler{ }interpolation{ }argument
can{ }be{ }given{ }with{ }ordinary{ }polynomials.{ }If{ }\begin{math}\mathnormal{I}_{\mathnormal{i}}\end{math}{ }annihilates{ }the
cokernel{ }on{ }\begin{math}\mathnormal{M}\end{math}{ }at{ }factor{ }\begin{math}\mathnormal{i}\end{math}{ }and{ }is{ }its{ }full{ }annihilator,{ }the
corresponding{ }ideal{ }on{ }\begin{math}\mathnormal{L}\end{math}{ }is{ }\begin{math}\varphi(\mathnormal{I}_{\mathnormal{i}-1})\mathnormal{A}\end{math}{ }by{ }the{ }free
decomposition{ }into{ }powers{ }\begin{math}1,\mathnormal{u},\ldots,\mathnormal{u}^{\mathnormal{p}-1}\end{math}.{ }It{ }contains
\begin{math}\mathnormal{E}^{\mathnormal{H}+\eta}\mathnormal{I}_{\mathnormal{i}}\end{math}.{ }Let{ }\begin{math}\mathnormal{s}_{\mathnormal{i}}\end{math}{ }be{ }the{ }least{ }degree{ }with
\begin{math}\mathnormal{u}^{\mathnormal{s}_{\mathnormal{i}}} \in \mathnormal{I}_{\mathnormal{i}}+(\mathnormal{p}^{\beta})\end{math}.{ }Expanding{ }\begin{math}\mathnormal{V}^{\mathnormal{m}-1} = (\mathnormal{E}-\mathnormal{p})^{\mathnormal{m}-1}\end{math}
gives{ }\begin{math}ps_{\mathnormal{i}-1} \leq \mathnormal{s}_{\mathnormal{i}}+\mathnormal{e}(\mathnormal{m}-1)\end{math}.{ }Indeed{ }every{ }term{ }has{ }an
\begin{math}\mathnormal{E}^{\mathnormal{H}+\eta}\end{math}{ }or{ }a{ }\begin{math}\mathnormal{p}^{\beta}\end{math}{ }factor,{ }and{ }the{ }residue-class{ }decomposition
tests{ }membership{ }degree{ }by{ }degree{ }modulo{ }\begin{math}\mathnormal{p}^{\beta}\end{math}.{ }Hence
\begin{math}\max \mathnormal{s}_{\mathnormal{i}} \leq \mathnormal{e}(\mathnormal{m}-1)/(\mathnormal{p}-1) \leq \mathnormal{e}\end{math},{ }and{ }applying{ }the{ }expansion{ }once
more{ }yields{ }\begin{math}\mathnormal{V}^{\mathnormal{m}} \mathnormal{L}_{2} \subset FL_{1}+\mathnormal{p}^{\beta} \mathnormal{L}_{2}\end{math}.

Work{ }modulo{ }terms{ }of{ }degree{ }at{ }least{ }\begin{math}ep\end{math}{ }in{ }\begin{math}\mathcal{L}\end{math}.{ }The
remaining{ }coefficients{ }in{ }an{ }\begin{math}\mathnormal{L}\end{math}-basis{ }are{ }integral{ }since{ }the
denominator{ }of{ }degree{ }\begin{math}\mathnormal{j}\end{math}{ }divides{ }\begin{math}\lfloor \mathnormal{j}/\mathnormal{e}\rfloor!\end{math}.
The{ }omitted{ }submodule{ }is{ }stable{ }under{ }\begin{math}\partial\end{math}{ }and{ }intersects{ }\begin{math}\mathnormal{L}\end{math}
in{ }\begin{math}\mathnormal{V}^{\mathnormal{p}} \mathnormal{L}\end{math}.{ }The{ }Euler{ }operator{ }acts{ }by{ }the{ }integer{ }degree{ }on{ }each
graded{ }piece.{ }On{ }character{ }\begin{math}\mathnormal{c}\end{math},{ }its{ }possible{ }degrees{ }in{ }the{ }first
\begin{math}2em\end{math}{ }positions{ }are
\begin{math}\mathnormal{d}(\mathnormal{c},\mathnormal{c}')+je\end{math}{ }with{ }\begin{math}\mathnormal{d}(\mathnormal{c},\mathnormal{c}')\end{math}{ }the{ }residue{ }of{ }\begin{math}\mathnormal{c}-\mathnormal{c}'\end{math}{ }in{ }\begin{math}[0,\mathnormal{e})\end{math},
\begin{math}\mathnormal{c}'\in \Sigma\end{math},{ }\begin{math}0 \leq \mathnormal{j} < 2\mathnormal{m}\end{math}.{ }Form{ }monic{ }root{ }polynomials{ }\begin{math}\mathnormal{P}_{1},\mathnormal{P}_{2}\end{math}
for{ }the{ }two{ }halves{ }\begin{math}\mathnormal{j} < \mathnormal{m}\end{math}{ }and{ }\begin{math}\mathnormal{j} \geq \mathnormal{m}\end{math}.{ }For{ }a{ }fixed{ }root{ }only{ }one
difference{ }per{ }other{ }character{ }can{ }be{ }divisible{ }by{ }\begin{math}\mathnormal{p}\end{math}.{ }The{ }reduced
denominator{ }of{ }the{ }difference{ }divided{ }by{ }\begin{math}\mathnormal{e}\end{math}{ }divides{ }\begin{math}\mathnormal{p}^{\mathnormal{h}}-1\end{math}
for{ }a{ }period{ }\begin{math}\mathnormal{h} \leq \mathnormal{q}\end{math}.{ }Its{ }absolute{ }value{ }is{ }below{ }\begin{math}\mathnormal{p}\end{math},{ }so{ }its
reduced{ }numerator{ }has{ }size{ }below{ }\begin{math}\mathnormal{p}^{\mathnormal{h}+1}\end{math}.{ }The{ }total{ }interpolation
denominator{ }costs{ }at{ }most{ }\begin{math}(\mathnormal{N}-1)\mathnormal{q}\end{math}.{ }Lagrange{ }interpolation{ }of
\begin{math}\mathnormal{p}^{\rho}\end{math}{ }on{ }the{ }first{ }half{ }and{ }zero{ }on{ }the{ }second,{ }followed{ }by
division{ }by{ }the{ }monic{ }factors,{ }gives{ }\begin{math}\mathnormal{p}^{\rho} \in (\mathnormal{P}_{1},\mathnormal{P}_{2})\end{math}{ }integrally.

Write{ }\begin{math}\overline{\mathnormal{L}}_{\mathnormal{i}} = \mathnormal{L}_{\mathnormal{i}}/\mathnormal{V}^{\mathnormal{p}}\mathnormal{L}_{\mathnormal{i}}\end{math}{ }and{ }give{ }this{ }quotient{ }the{ }integral
connection{ }induced{ }by{ }truncation.{ }On{ }each{ }inertia{ }character{ }component
we{ }have
\begin{displaymath}
 \mathnormal{P}_{1}(\partial)\overline{\mathnormal{L}}_{\mathnormal{i}} \subset \mathnormal{V}^{\mathnormal{m}}\overline{\mathnormal{L}}_{\mathnormal{i}},\qquad
 \mathnormal{P}_{2}(\partial)\mathnormal{V}^{\mathnormal{m}}\overline{\mathnormal{L}}_{\mathnormal{i}} \subset \mathnormal{V}^{2\mathnormal{m}}\overline{\mathnormal{L}}_{\mathnormal{i}} .
\end{displaymath}
The{ }submodule
\begin{math}\mathcal{K} = \mathnormal{V}^{\mathnormal{m}}\operatorname{im}(\overline{\mathnormal{F}})
             +\mathnormal{p}^{\beta}\overline{\mathnormal{L}}_{2}\end{math}
is{ }stable{ }under{ }\begin{math}\partial\end{math}.{ }For{ }\begin{math}\mathnormal{x} \in \mathnormal{L}_{2}\end{math}{ }choose{ }a{ }lift{ }of{ }\begin{math}\mathnormal{V}^{\mathnormal{m}} \mathnormal{x}\end{math}
modulo{ }\begin{math}\mathnormal{p}^{\beta}\end{math}.{ }Apply{ }\begin{math}\mathnormal{P}_{1}(\partial)\end{math}{ }to{ }the{ }lift{ }to{ }see{ }that
\begin{math}\mathnormal{P}_{1}(\partial)(\mathnormal{V}^{\mathnormal{m}} \mathnormal{x})\end{math}{ }belongs{ }to{ }\begin{math}\mathcal{K}\end{math}.{ }For{ }\begin{math}\mathnormal{P}_{2}(\partial)\end{math}{ }we
can{ }work{ }directly,{ }since{ }its{ }value{ }already{ }lies{ }in
\begin{math}\mathnormal{V}^{2\mathnormal{m}}\overline{\mathnormal{L}}_{2} \subset \mathcal{K}\end{math}.{ }Combining{ }the{ }two{ }inclusions
by{ }the{ }polynomial{ }identity{ }gives
\begin{displaymath}
 \mathnormal{p}^{\rho} \mathnormal{V}^{\mathnormal{m}} \mathnormal{x} = \mathnormal{V}^{\mathnormal{m}}Fz+\mathnormal{p}^{\beta} \mathnormal{t}+\mathnormal{V}^{\mathnormal{p}} \mathnormal{w},
 \qquad \mathnormal{z} \in \mathnormal{L}_{1},\quad \mathnormal{t},\mathnormal{w} \in \mathnormal{L}_{2}.
\end{displaymath}
Since{ }\begin{math}\mathnormal{L}_{2}\end{math}{ }is{ }free{ }over{ }\begin{math}\mathcal{O}[[\mathnormal{u}]]\end{math},
\begin{math}(\mathnormal{p}^{\beta} \mathnormal{L}_{2}) \cap \mathnormal{V}^{\mathnormal{m}}\mathnormal{L}_{2} = \mathnormal{p}^{\beta} \mathnormal{V}^{\mathnormal{m}}\mathnormal{L}_{2}\end{math}.
Thus{ }\begin{math}\mathnormal{t} = \mathnormal{V}^{\mathnormal{m}} \mathnormal{t}'\end{math}{ }and{ }division{ }by{ }\begin{math}\mathnormal{V}^{\mathnormal{m}}\end{math}{ }is{ }legitimate.
The{ }remaining{ }term{ }\begin{math}\mathnormal{V}^{\mathnormal{p}-\mathnormal{m}}\mathnormal{w}\end{math}{ }is{ }absorbed{ }by
\begin{math}\mathnormal{V}^{\mathnormal{m}}\mathnormal{L}_{2} \subset FL_{1}+\mathnormal{p}^{\beta} \mathnormal{L}_{2}\end{math},{ }because{ }\begin{math}\mathnormal{p}-\mathnormal{m} \geq \mathnormal{m}\end{math}.
Consequently{ }\begin{math}\mathnormal{p}^{\rho} \mathnormal{L}_{2} \subset FL_{1}+\mathnormal{p}^{\rho+1}\mathnormal{L}_{2}\end{math}.
Nakayama{ }applied{ }to{ }\begin{math}\mathnormal{p}^{\rho}\operatorname{coker}(\mathnormal{F}|_{\mathnormal{L}})\end{math},
followed{ }by{ }faithful{ }flatness{ }of{ }Frobenius{ }pullback,{ }gives
\begin{math}\mathnormal{p}^{\rho} \mathnormal{M}_{2} \subset FM_{1}\end{math}.

For{ }a{ }single{ }module{ }take
\begin{displaymath}
 \mathnormal{Y} = (\mathnormal{E}^{-\eta}\mathnormal{M})^{\Delta},\quad \mathnormal{Y}' = VY,\quad
 \mathnormal{Z} = (\mathnormal{E}^{-\eta}\mathnormal{M}/\mathnormal{M})^{\Delta},\quad
 \mathnormal{J} = (\mathnormal{E}^{-\eta}\mathnormal{M}_{*}/\mathnormal{M}_{*})^{\Delta}.
\end{displaymath}
Write{ }brackets{ }for{ }principal{ }parts.{ }Division{ }by{ }monic{ }\begin{math}\mathnormal{E}^{\eta}\end{math}{ }and
interpolation{ }after{ }rational{ }extension{ }give{ }\begin{math}[\mathnormal{Y}] = \mathnormal{Z}\end{math},{ }\begin{math}\mathnormal{J} = \mathnormal{Z}[1/\mathnormal{p}]\end{math},
and{ }\begin{math}\mathnormal{M}[1/\mathnormal{E}] \cap \mathnormal{M}_{*} = \mathnormal{M}\end{math}.{ }Here{ }exact{ }averaging{ }commutes{ }with{ }the
quotient.{ }Put{ }\begin{math}\mathnormal{D}[\mathnormal{y}] = [\mathnormal{E}\partial y]\end{math}.{ }This{ }is{ }defined{ }by{ }analytic
stability{ }and{ }preserves{ }\begin{math}\mathnormal{Z}\end{math}{ }for{ }the{ }following{ }reason.{ }For{ }\begin{math}\mathnormal{k} < \mathnormal{p}\end{math}
each{ }element{ }of{ }\begin{math}\mathcal{L}\end{math}{ }has{ }a{ }representative{ }in{ }\begin{math}\mathnormal{L}\end{math}{ }modulo
\begin{math}\mathnormal{E}^{\mathnormal{k}} \mathnormal{L}_{*}\end{math}{ }since{ }the{ }coefficient{ }of{ }\begin{math}\mathnormal{E}^{\mathnormal{j}}\end{math}{ }in{ }\begin{math}\mathnormal{V}^{\mathnormal{n}}/\mathnormal{n}!\end{math}{ }is
\begin{math}(-\mathnormal{p})^{\mathnormal{n}-\mathnormal{j}}/(\mathnormal{j}!(\mathnormal{n}-\mathnormal{j})!)\end{math}{ }for{ }\begin{math}\mathnormal{j} \leq \mathnormal{n}\end{math},{ }integral{ }for{ }\begin{math}\mathnormal{j} < \mathnormal{k}\end{math}.
For{ }\begin{math}\mathnormal{y} \in \mathnormal{E}^{-\eta}\mathnormal{M}\end{math},{ }set{ }\begin{math}\mathnormal{h} = \mathnormal{H}+\eta\end{math}.{ }Then
\begin{displaymath}
 \mathnormal{E}^{2\mathnormal{H}}\mathnormal{E}\partial y
 = \mathnormal{E}^{\mathnormal{H}-\eta}\bigl(\mathnormal{E}\partial(\mathnormal{E}^{\mathnormal{h}} \mathnormal{y})-\mathnormal{h}(\partial E)\mathnormal{E}^{\mathnormal{h}} \mathnormal{y}\bigr)
 \in \mathcal{L} .
\end{displaymath}
Represent{ }this{ }modulo{ }\begin{math}\mathnormal{E}^{2\mathnormal{H}+\eta}\mathnormal{L}_{*}\end{math}{ }by{ }\begin{math}\mathnormal{l} \in \mathnormal{L}\end{math}.
The{ }difference{ }\begin{math}\mathnormal{E}\partial y-\mathnormal{E}^{-2\mathnormal{H}}\mathnormal{l}\end{math}{ }lies{ }in{ }\begin{math}\mathnormal{E}^{\eta} \mathnormal{L}_{*} \subset \mathnormal{M}_{*}\end{math}.
Therefore{ }\begin{math}\mathnormal{E}^{\eta-2\mathnormal{H}}\mathnormal{l}\end{math}{ }lies{ }in{ }\begin{math}\mathnormal{M}[1/\mathnormal{E}] \cap \mathnormal{M}_{*} = \mathnormal{M}\end{math},{ }proving{ }integrality.

The{ }filtration{ }by{ }\begin{math}\mathnormal{t}_{0}^{\mathnormal{s}} \mathnormal{L}_{*}\end{math}{ }has{ }possible{ }degrees{ }\begin{math}\mathnormal{s} = -\mathnormal{i}-\mathnormal{j}\end{math}{ }for
\begin{math}\mathnormal{i} \in \mathnormal{U}\end{math},{ }\begin{math}1 \leq \mathnormal{j} \leq \eta\end{math}.{ }On{ }the{ }associated{ }grade{ }\begin{math}\mathnormal{D}\end{math}{ }acts{ }by
\begin{math}-sep\end{math}{ }since
\begin{displaymath}
 (\mathnormal{t}_{0}\partial+sep)(\mathnormal{t}_{0}^{\mathnormal{s}} \mathnormal{l}) = \mathnormal{t}_{0}^{\mathnormal{s}+1}(\partial l+se \mathnormal{l}).
\end{displaymath}
The{ }product{ }of{ }the{ }factors{ }for{ }the{ }distinct{ }occupied{ }grades{ }annihilates
the{ }module{ }without{ }repeated{ }roots.{ }Thus{ }\begin{math}\mathnormal{D}\end{math}{ }is{ }semisimple{ }and
\begin{math}\mathnormal{D}(\mathnormal{J}) \cap \mathnormal{J}' = \mathnormal{D}(\mathnormal{J}')\end{math}{ }for{ }every{ }stable{ }subspace{ }\begin{math}\mathnormal{J}'\end{math}.
Let{ }\begin{math}\mathnormal{W} = \mathnormal{Z} \cap \mathnormal{D}(\mathnormal{J})\end{math},{ }\begin{math}\mathnormal{b} = (\mathnormal{N}+2)\eta\end{math}.{ }With
\begin{math}\mathcal{B} = \{\mathnormal{i}+\mathnormal{j}:\mathnormal{i} \in \mathnormal{U},\,1 \leq \mathnormal{j} \leq \eta\}\setminus\{0\}\end{math}{ }write
\begin{displaymath}
 \prod_{\mathnormal{d} \in \mathcal{B}}(\mathnormal{X}-epd) = \mathnormal{P}(0)+XQ(\mathnormal{X}).
\end{displaymath}
The{ }constant{ }has{ }valuation{ }\begin{math}|\mathcal{B}|\leq (\mathnormal{N}+1)\eta\end{math}.
Since{ }the{ }polynomial{ }vanishes{ }on{ }\begin{math}\mathnormal{D}(\mathnormal{J})\end{math},{ }for{ }\begin{math}\mathnormal{w} \in \mathnormal{W}\end{math}{ }one{ }obtains
\begin{displaymath}
 \mathnormal{D}(-\mathnormal{Q}(\mathnormal{D})\mathnormal{w}) = \mathnormal{P}(0)\mathnormal{w},\qquad
 \mathnormal{V}\sum_{\mathnormal{j} = 0}^{\eta-1}\mathnormal{p}^{\eta-1-\mathnormal{j}}\mathnormal{E}^{\mathnormal{j}} = \mathnormal{E}^{\eta}-\mathnormal{p}^{\eta} .
\end{displaymath}
The{ }second{ }identity{ }puts{ }\begin{math}\mathnormal{p}^{\eta} \mathnormal{Z}\end{math}{ }inside{ }\begin{math}[\mathnormal{Y}']\end{math}.{ }Applying{ }the
first{ }then{ }gives{ }\begin{math}\mathnormal{p}^{\mathnormal{b}}\mathnormal{W} \subset \mathnormal{D}[\mathnormal{Y}']\end{math}.

\arithmeticsubsection{The Frobenius series, correction, and descent}

For{ }\begin{math}\mathnormal{y} = \mathnormal{y}'+\Phi \mathnormal{x}\end{math}{ }with{ }\begin{math}\mathnormal{y}'\in \mathnormal{Y}'\end{math}{ }and{ }\begin{math}\mathnormal{x} \in \mathnormal{M}^{\Delta}\end{math}{ }put
\begin{displaymath}
 \mathnormal{Z}_{\Phi}(\mathnormal{y}) = -\sum_{\mathnormal{n}\geq1}(\mathnormal{p}\Phi)^{\mathnormal{n}}\partial y,\quad
 \mathcal{M}(\mathnormal{y}) = [\mathnormal{E}(\partial y-\mathnormal{Z}_{\Phi}(\mathnormal{y}))],\qquad \mathnormal{c}_{1} = (\mathnormal{q}+1)\eta.
\end{displaymath}
The{ }series{ }formally{ }converges{ }since{ }the{ }constant{ }of{ }the{ }Euler{ }derivative
in{ }the{ }horizontal{ }frame{ }is{ }zero.{ }We{ }need{ }integral{ }convergence{ }too.
From{ }\begin{math}\mathnormal{E}^{\eta} \mathnormal{L} \subset \mathnormal{M}\end{math}{ }and{ }\begin{math}\varphi(\mathnormal{E})/\mathnormal{p} \in \mathnormal{S}^{\times}\end{math}{ }one{ }gets
\begin{math}\mathnormal{p}^{\eta}\Phi\mathcal{L} \subset \mathcal{L}\end{math}.{ }For{ }\begin{math}\mathnormal{y}' = VE^{-\eta}\mathnormal{x}'\end{math},
\begin{math}\Phi \mathnormal{y}'\in \mathnormal{p}^{-\eta}\mathnormal{V}^{\mathnormal{p}}\mathcal{L}\end{math}.{ }Differentiating{ }the{ }first
iterate{ }and{ }then{ }applying{ }\begin{math}\mathnormal{p}\Phi\end{math}{ }successively{ }gives
\begin{displaymath}
 (\mathnormal{p}\Phi)^{\mathnormal{n}}\partial y'\in \mathnormal{p}^{\mathnormal{n}-1-\mathnormal{n}\eta} \mathnormal{V}^{\mathnormal{p}^{\mathnormal{n}}}\mathcal{L} .
\end{displaymath}
For{ }\begin{math}\mathnormal{n}\geq2\end{math}{ }the{ }monomial{ }contributes{ }valuation{ }at{ }least
\begin{math}\mathnormal{v}_{\mathnormal{p}}((\mathnormal{p}^{\mathnormal{n}})!) \geq \mathnormal{p}^{\mathnormal{n}-1} \geq (\mathnormal{n}-1)\mathnormal{p}\end{math}.
Hence{ }\begin{math}\mathnormal{p}^{\eta} \mathnormal{Z}_{\Phi}(\mathnormal{y}') \in \mathcal{L}\end{math}{ }and{ }the{ }series{ }converges.
Modulo{ }\begin{math}\mathnormal{E}^{\eta}\end{math},{ }the{ }binomial{ }expansion{ }of{ }\begin{math}(\mathnormal{E}-\mathnormal{p})^{\mathnormal{p}^{\mathnormal{n}}}\end{math}{ }is
divisible{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{p}^{\mathnormal{n}}-\eta+1}\end{math}.{ }Using{ }the{ }preceding{ }integral
representative{ }for{ }the{ }remaining{ }coefficients{ }and{ }\begin{math}\mathnormal{E}^{\eta} \mathnormal{L}_{*} \subset
\mathnormal{M}_{*}\end{math}{ }gives{ }\begin{math}[\mathnormal{E} \mathnormal{Z}_{\Phi}(\mathnormal{y}')] \in \mathnormal{p}^{\mathnormal{p}+1-2\eta}\mathnormal{Z}\end{math}.

For{ }\begin{math}\mathnormal{w} = \partial\Phi \mathnormal{x}\neq0\end{math},{ }let{ }\begin{math}\mathnormal{s}\end{math}{ }be{ }the{ }smaller{ }of{ }\begin{math}\mathnormal{e}\end{math}{ }and{ }the
least{ }\begin{math}\mathnormal{u}\end{math}-order{ }of{ }\begin{math}\mathnormal{w}\end{math}.{ }This{ }is{ }positive.{ }Invariance{ }forces{ }the
leading{ }fibre{ }character{ }to{ }be{ }\begin{math}-\mathnormal{s} \bmod \mathnormal{e}\end{math}{ }if{ }\begin{math}\mathnormal{s} < \mathnormal{e}\end{math},{ }hence
\begin{math}\mathnormal{e} \mid \mathnormal{s}(\mathnormal{p}^{\mathnormal{h}}-1)\end{math}{ }for{ }\begin{math}\mathnormal{h} \leq \mathnormal{q}\end{math}.{ }Thus{ }\begin{math}sp^{\mathnormal{q}} \geq \mathnormal{e}\end{math}.
For{ }a{ }coefficient{ }\begin{math}\mathnormal{f} \in \mathnormal{S} \cap \mathnormal{u}^{\mathnormal{s}}\operatorname{Frac}(\mathcal{O})[[\mathnormal{u}]]\end{math}
one{ }has{ }\begin{math}\mathnormal{u}^{-sp^{\mathnormal{n}}}\varphi^{\mathnormal{n}}(\mathnormal{f}) \in \mathnormal{S}\end{math}.{ }Degrees{ }\begin{math}\mathnormal{j} < ep\end{math}{ }have{ }integral
coefficients,{ }and{ }for{ }\begin{math}\mathnormal{j} \geq ep\end{math}{ }the{ }new{ }degree{ }\begin{math}(\mathnormal{j}-\mathnormal{s})\mathnormal{p}^{\mathnormal{n}}\end{math}{ }is{ }at
least{ }\begin{math}\mathnormal{j}\end{math},{ }absorbing{ }the{ }old{ }factorial.{ }It{ }follows{ }that
\begin{math}(\mathnormal{p}\Phi)^{\mathnormal{n}} \mathnormal{w} \in \mathnormal{p}^{-\mathnormal{n}(\eta-1)}\mathnormal{u}^{sp^{\mathnormal{n}}}\mathcal{L}\end{math}.
For{ }\begin{math}\mathnormal{n} \leq \mathnormal{q}+1\end{math}{ }the{ }exponent{ }\begin{math}\mathnormal{c}_{1}\end{math}{ }suffices.{ }For{ }\begin{math}\mathnormal{n} = \mathnormal{q}+1+\mathnormal{t}\end{math},
\begin{math}\mathnormal{t}\geq1\end{math},{ }the{ }additional{ }monomial{ }contributes{ }at{ }least{ }\begin{math}\mathnormal{p}^{\mathnormal{t}}\end{math}{ }to
the{ }valuation.{ }The{ }net{ }lower{ }bound{ }\begin{math}\mathnormal{q}+1+\mathnormal{t}+\mathnormal{p}^{\mathnormal{t}}-\mathnormal{t}\eta\end{math}{ }is{ }positive
and{ }tends{ }to{ }infinity.{ }Hence{ }\begin{math}\mathnormal{p}^{\mathnormal{c}_{1}}\mathnormal{Z}_{\Phi}(\Phi \mathnormal{x}) \in \mathcal{L}\end{math}.

It{ }follows{ }that{ }\begin{math}\mathnormal{p}^{\mathnormal{c}_{1}}\mathcal{M}(\mathnormal{y}) \in \mathnormal{Z}\end{math}.{ }To{ }show
\begin{math}\mathcal{M}(\mathnormal{y}) \in \mathnormal{D}(\mathnormal{J})\end{math}{ }solve{ }\begin{math}\partial s = \mathnormal{Z}_{\Phi}(\mathnormal{y}) \bmod \mathnormal{t}_{0}^{\eta} \mathnormal{L}_{*}\end{math}
locally.{ }In{ }a{ }regular{ }\begin{math}\mathnormal{L}_{*}\end{math}{ }frame{ }the{ }equation{ }is
\begin{math}[\mathnormal{e}(\mathnormal{t}_{0}-\mathnormal{p})\mathnormal{d}/dt_{0}+\mathnormal{C}(\mathnormal{t}_{0})]\mathnormal{s} = \mathnormal{Z}_{\Phi}(\mathnormal{y})\end{math}.{ }Set{ }\begin{math}\mathnormal{s}_{0} = 0\end{math}{ }and{ }solve
coefficient{ }\begin{math}\mathnormal{j}\end{math}{ }by{ }division{ }by{ }\begin{math}-ep(\mathnormal{j}+1)\end{math}{ }for{ }\begin{math}0 \leq \mathnormal{j} < \eta\end{math}.
Interpolate{ }and{ }average{ }to{ }obtain{ }an{ }invariant{ }jet.{ }As
\begin{math}\mathnormal{L}_{*} \subset \mathnormal{E}^{-\eta}\mathnormal{M}_{*}\end{math},{ }this{ }gives{ }\begin{math}\mathnormal{D}[\mathnormal{y}-\mathnormal{s}] = \mathcal{M}(\mathnormal{y})\end{math}.
On{ }\begin{math}\mathnormal{Y}'\end{math}{ }the{ }error{ }from{ }\begin{math}\mathnormal{D}\end{math}{ }is{ }in{ }\begin{math}\mathnormal{p}^{\mathnormal{k}}\mathnormal{W}\end{math}{ }for{ }\begin{math}\mathnormal{k} = \mathnormal{p}-14\mathnormal{H} > \mathnormal{b}\end{math},
using{ }saturation{ }of{ }\begin{math}\mathnormal{W}\end{math}{ }and{ }the{ }series{ }bound.{ }Given{ }\begin{math}\mathnormal{p}^{\mathnormal{b}} \mathnormal{w}\end{math}{ }first
solve{ }\begin{math}\mathnormal{D}[\mathnormal{y}'] = \mathnormal{p}^{\mathnormal{b}}\mathnormal{w}\end{math}.{ }At{ }step{ }\begin{math}\mathnormal{j}\geq1\end{math}{ }the{ }error{ }belongs{ }to
\begin{math}\mathnormal{p}^{\mathnormal{b}+\mathnormal{j}(\mathnormal{k}-\mathnormal{b})}\mathnormal{W}\end{math}.{ }Lift{ }its{ }quotient{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{j}(\mathnormal{k}-\mathnormal{b})}\end{math}{ }through{ }\begin{math}\mathnormal{D}[\mathnormal{Y}']\end{math}
and{ }subtract{ }the{ }lift{ }scaled{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{j}(\mathnormal{k}-\mathnormal{b})}\end{math}.{ }The{ }new{ }error{ }gains
\begin{math}\mathnormal{k}-\mathnormal{b}\end{math}{ }powers.{ }Completeness{ }of{ }\begin{math}\mathnormal{Y}'\end{math}{ }and{ }the{ }integral{ }series{ }estimates
give{ }\begin{math}\mathnormal{p}^{\mathnormal{b}} \mathnormal{W} \subset \mathcal{M}(\mathnormal{Y}')\end{math}.

Write{ }\begin{math}\mathnormal{i}:\mathnormal{M}_{0} \to \mathnormal{M}_{1}\end{math}{ }for{ }inclusion{ }in{ }the{ }original{ }triple.
If{ }\begin{math}\mathnormal{w} \in \mathnormal{Z}_{1} \cap \ker \mathnormal{F}\end{math},{ }choose{ }\begin{math}\mathnormal{y} \in \mathnormal{Y}_{1}\end{math}{ }representing{ }it.
Then{ }\begin{math}Fy \in \mathnormal{M}_{2}[1/\mathnormal{E}] \cap \mathnormal{M}_{2,*} = \mathnormal{M}_{2}\end{math}.{ }Lift{ }\begin{math}\mathnormal{p}^{\rho} Fy\end{math}{ }to
an{ }invariant{ }\begin{math}\mathnormal{x} \in \mathnormal{M}_{1}\end{math}{ }by{ }averaging.{ }As
\begin{math}\mathnormal{E}^{\eta}(\mathnormal{p}^{\rho} \mathnormal{y}-\mathnormal{x}) \in iM_{0}\end{math},{ }one{ }has{ }\begin{math}\mathnormal{p}^{\rho} \mathnormal{w} \in iZ_{0}\end{math}.
Now{ }suppose{ }\begin{math}\mathcal{M}(\mathnormal{y}_{2}'+\Phi \mathnormal{x}_{2}) = 0\end{math}.
Lift{ }both{ }terms{ }after{ }multiplication{ }by{ }\begin{math}\mathnormal{p}^{\rho}\end{math}.{ }The{ }resulting
error{ }\begin{math}\omega\end{math}{ }is{ }in{ }\begin{math}\mathnormal{D}_{1}(\mathnormal{J}_{1}) \cap \ker \mathnormal{F}\end{math}{ }with
\begin{math}\mathnormal{p}^{\mathnormal{c}_{1}}\omega \in \mathnormal{Z}_{1}\end{math}.{ }Thus{ }\begin{math}\mathnormal{p}^{\rho+\mathnormal{c}_{1}}\omega = iw_{0}\end{math}
with{ }\begin{math}\mathnormal{w}_{0} \in \mathnormal{Z}_{0}\end{math}.{ }Semisimplicity{ }on{ }the{ }rational{ }jets{ }and{ }injection
of{ }\begin{math}\mathnormal{i}\end{math}{ }there{ }imply{ }\begin{math}\mathnormal{w}_{0} \in \mathnormal{D}_{0}(\mathnormal{J}_{0})\end{math}.{ }Correct{ }by{ }a{ }member{ }of{ }\begin{math}\mathnormal{Y}'_{0}\end{math}
mapping{ }to{ }\begin{math}\mathnormal{p}^{\mathnormal{b}} \mathnormal{w}_{0}\end{math}{ }under{ }\begin{math}\mathcal{M}\end{math}.{ }The{ }net{ }lift{ }over{ }the{ }target
has{ }zero{ }error{ }and{ }factor{ }\begin{math}\mathnormal{p}^{2\rho+\mathnormal{c}_{1}+\mathnormal{b}}\end{math}.

A{ }finite{ }target{ }class{ }gives{ }an{ }integral{ }extension{ }of{ }the{ }unit{ }by{ }\begin{math}\mathnormal{T}_{2}\end{math}.
Over{ }\begin{math}\mathnormal{K}'\end{math}{ }it{ }is{ }crystalline{ }by{ }the{ }finite{ }condition{ }and{ }has{ }the{ }same
allowed{ }types{ }and{ }jumps{ }including{ }zero.{ }Lift{ }\begin{math}\mathnormal{p}^{\rho}\end{math}{ }through{ }its
Kisin{ }quotient{ }to{ }an{ }invariant{ }\begin{math}\mathnormal{z}\end{math}{ }and{ }put{ }\begin{math}\mathnormal{y} = \Phi \mathnormal{z}-\mathnormal{z} \in \mathnormal{Y}_{2}\end{math}.
Its{ }class{ }is{ }the{ }pullback{ }by{ }\begin{math}\mathnormal{p}^{\rho}\end{math}.{ }The{ }connection{ }equation{ }gives
\begin{math}\partial z = -\partial y+\mathnormal{p}\Phi\partial z = \mathnormal{Z}_{\Phi}(\mathnormal{y})-\partial y\end{math},
using{ }zero{ }constant{ }in{ }the{ }horizontal{ }frame.{ }For{ }this{ }\begin{math}\mathnormal{y}\end{math}{ }the{ }formal
series{ }is{ }\begin{math}\partial\Phi \mathnormal{z}\end{math},{ }which{ }already{ }lies{ }in{ }the{ }analytic
Frobenius{ }span.{ }Thus{ }\begin{math}\mathcal{M}(\mathnormal{y}) = 0\end{math}{ }by{ }\begin{math}\mathnormal{E}\partial z \in \mathnormal{M}_{\mathnormal{R}}\end{math}
and{ }kernel{ }exactness.{ }Put{ }\begin{math}\mathnormal{x} = \mathnormal{E}^{\eta} \mathnormal{y}\end{math}.{ }The{ }change{ }of{ }section
\begin{displaymath}
 \mathnormal{p}^{\eta} \mathnormal{y}+(\Phi-1)\mathnormal{x} = (\mathnormal{p}^{\eta}-\mathnormal{E}^{\eta})\mathnormal{y}+\Phi \mathnormal{x}
\end{displaymath}
has{ }first{ }term{ }in{ }\begin{math}\mathnormal{Y}'_{2}\end{math},{ }and{ }preserves{ }zero{ }error{ }because
\begin{math}\mathnormal{E}\partial x\end{math}{ }is{ }regular.{ }This{ }costs{ }\begin{math}\rho+\eta\end{math}{ }before{ }correction.

\paragraph{Realizing the corrected extension.}
Scale{ }the{ }corrected{ }\begin{math}\mathnormal{y}\end{math}{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{c}_{1}}\end{math}{ }so{ }\begin{math}\mathnormal{Z}_{\Phi}(\mathnormal{y}) \in \mathcal{L}\end{math}.
Adjoin{ }a{ }descent-fixed{ }generator{ }\begin{math}\mathnormal{z}\end{math}{ }with{ }\begin{math}\Phi \mathnormal{z} = \mathnormal{z}+\mathnormal{y}\end{math},
\begin{math}\partial z = \mathnormal{Z}_{\Phi}(\mathnormal{y})-\partial y\end{math}.{ }The{ }series{ }equation{ }gives
\begin{math}\partial\Phi = \mathnormal{p}\Phi\partial\end{math}.{ }The{ }new{ }Frobenius{ }span
\begin{math}\mathnormal{L}_{\mathnormal{y}} = \mathnormal{L} \oplus \mathnormal{A}(\mathnormal{z}+\mathnormal{y})\end{math}{ }satisfies
\begin{math}\mathnormal{E}^{\eta} \mathnormal{L}_{\mathnormal{y}} \subset \mathnormal{M}_{\mathnormal{y}}\end{math}{ }and{ }\begin{math}\mathnormal{E}^{\mathnormal{H}+\eta}\mathnormal{M}_{\mathnormal{y}} \subset \mathnormal{L}_{\mathnormal{y}}\end{math}
since{ }\begin{math}\mathnormal{y} \in \mathnormal{E}^{-\eta}\mathnormal{M}\end{math}.{ }It{ }is{ }stable{ }over{ }\begin{math}\mathnormal{S}\end{math}{ }under{ }\begin{math}\partial\end{math}
because{ }\begin{math}\partial(\mathnormal{z}+\mathnormal{y}) = \mathnormal{Z}_{\Phi}(\mathnormal{y})\end{math}.{ }The{ }zero-error{ }condition{ }gives
\begin{math}\mathnormal{E}\partial z \in \mathnormal{M}_{\mathnormal{R}}\end{math}.{ }Twisting{ }by{ }\begin{math}-\eta\end{math}{ }gives{ }effective{ }height
\begin{math}\mathnormal{r} = \mathnormal{H}+2\eta \leq \mathnormal{p}-2\end{math}.

Use [\bref{62}, { }Corollary{ }3.3.2] for{ }the{ }underlying{ }filtered{ }Frobenius
module{ }\begin{math}\mathnormal{S}\otimes_{\varphi,\mathnormal{A}} \mathnormal{M}_{\mathrm{tw}}\end{math}.{ }In{ }the{ }Frobenius{ }span{ }its
top{ }filtration{ }is{ }\begin{math}SL_{\mathrm{tw}} \cap \mathnormal{E}^{\mathnormal{r}} \mathnormal{M}_{{\mathrm{tw}},\mathnormal{R}}\end{math},{ }since
\begin{math}\operatorname{Fil}^{\mathnormal{r}}\mathnormal{S}\end{math}{ }is{ }the{ }kernel{ }of{ }the{ }first{ }\begin{math}\mathnormal{r}\end{math}{ }rational{ }jets
for{ }\begin{math}\mathnormal{r} < \mathnormal{p}\end{math}.{ }In{ }particular{ }the{ }quotient{ }is{ }\begin{math}\mathnormal{p}\end{math}-torsion-free.
The{ }map{ }\begin{math}\varphi_{\mathnormal{r}} = \mathnormal{p}^{-\mathnormal{r}}\Phi_{\mathrm{tw}}\end{math}{ }on{ }this{ }filtration{ }generates
the{ }module,{ }including{ }on{ }reduction{ }modulo{ }\begin{math}\mathnormal{p}^{\mathnormal{n}}\end{math}.
Indeed{ }\begin{math}\mathnormal{E}^{\mathnormal{r}} \mathnormal{m} \in \mathnormal{L}_{\mathrm{tw}}\end{math}{ }for{ }every{ }Kisin{ }vector{ }\begin{math}\mathnormal{m}\end{math},{ }and
\begin{displaymath}
 \varphi_{\mathnormal{r}}(\mathnormal{E}^{\mathnormal{r}} \mathnormal{m}) = (\varphi(\mathnormal{E})/\mathnormal{p})^{\mathnormal{r}}\Phi_{\mathrm{tw}}\mathnormal{m}.
\end{displaymath}
The{ }factor{ }in{ }parentheses{ }is{ }a{ }unit{ }and{ }the{ }vectors
\begin{math}\Phi_{\mathrm{tw}}\mathnormal{m}\end{math}{ }generate{ }the{ }Frobenius{ }span.{ }This{ }proves{ }generation
integrally,{ }rather{ }than{ }only{ }after{ }inverting{ }\begin{math}\mathnormal{p}\end{math}.
Set{ }\begin{math}\mathnormal{N}_{\mathrm{Br}} = -\partial_{\mathrm{tw}}\end{math}.{ }The{ }Leibniz{ }rule{ }and
\begin{math}\mathnormal{E}\partial M_{\mathnormal{R}} \subset \mathnormal{M}_{\mathnormal{R}}\end{math}{ }give
\begin{math}EN_{\mathrm{Br}}\operatorname{Fil}^{\mathnormal{r}} \subset\operatorname{Fil}^{\mathnormal{r}}\end{math}{ }and
\begin{displaymath}
 \varphi_{\mathnormal{r}}(EN_{\mathrm{Br}}\mathnormal{x}) = (\varphi(\mathnormal{E})/\mathnormal{p})\mathnormal{N}_{\mathrm{Br}}\varphi_{\mathnormal{r}}(\mathnormal{x}).
\end{displaymath}
These{ }are{ }the{ }extra{ }conditions{ }of [\bref{62}, { }\S2.3].{ }Breuil's{ }criterion
[\bref{62}, { }Proposition{ }2.3.4(2)] supplies{ }the{ }weakly{ }admissible{ }rational
object,{ }and{ }Liu's{ }Theorem{ }2.3.5{ }realizes{ }the{ }lattice{ }after{ }dualizing.
Evaluating{ }at{ }zero{ }gives{ }zero{ }monodromy{ }on{ }the{ }new{ }vector{ }since
\begin{math}\mathnormal{Z}_{\Phi}(\mathnormal{y})(0) = 0\end{math},{ }and{ }on{ }the{ }old{ }part{ }by{ }crystallinity.{ }Thus{ }the
realization{ }is{ }crystalline{ }over{ }\begin{math}\mathnormal{K}'\end{math}{ }and{ }we{ }undo{ }the{ }twist.

By [\bref{62}, { }Lemma{ }3.3.4{ }and{ }\S3.5] this{ }realization{ }on{ }the{ }Kummer{ }tower
is{ }the{ }covariant{ }\'etale{ }one.{ }Its{ }extension{ }is{ }exact{ }after{ }scalar
extension{ }to{ }\begin{math}\mathnormal{W}(\mathbf{C}_{\mathnormal{p}}^{\flat})\end{math} [\bref{29}, { }\S2.2{ }and{ }Lemma{ }2.7].
Equivalently,{ }lifting{ }a{ }Frobenius-fixed{ }section{ }there{ }amounts{ }to
solving{ }an{ }additive{ }Frobenius{ }equation{ }in{ }a{ }trivialized{ }kernel,{ }first
by{ }Artin-Schreier{ }and{ }then{ }successively{ }modulo{ }\begin{math}\mathnormal{p}^{\mathnormal{n}}\end{math}.
Full{ }faithfulness [\bref{15}, { }Corollary{ }7.10] carries{ }kernel{ }and{ }quotient{ }maps
to{ }\begin{math}\mathnormal{G}_{\mathnormal{K}'}\end{math}.{ }To{ }descend,{ }choose{ }\begin{math}\pi_{\mathnormal{n}+1}^{\mathnormal{p}} = \pi_{\mathnormal{n}}\end{math},{ }\begin{math}\pi_{0} = \pi\end{math}.
For{ }\begin{math}\gamma \in \Delta\end{math}{ }use{ }on{ }the{ }tower{ }the{ }action
\begin{math}\pi_{\mathnormal{n}} \mapsto (\gamma(\pi)/\pi)^{\mathnormal{p}^{-\mathnormal{n}}}\pi_{\mathnormal{n}}\end{math},{ }with{ }inverse{ }powers
taken{ }in{ }\begin{math}\mu_{\mathnormal{e}}\end{math}.{ }These{ }actions{ }compose{ }since{ }the{ }\begin{math}\mathnormal{p}^{\mathnormal{n}}\end{math}th{ }roots{ }in
\begin{math}\mu_{\mathnormal{e}}\end{math}{ }are{ }unique.{ }Their{ }preimage{ }in{ }\begin{math}\mathnormal{G}_{\mathbf{Q}_{\mathnormal{p}}}\end{math}{ }has{ }intersection
\begin{math}\mathnormal{G}_{\mathnormal{K}'_{\infty}}\end{math}{ }with{ }\begin{math}\mathnormal{G}_{\mathnormal{K}'}\end{math}{ }and{ }product{ }with{ }\begin{math}\mathnormal{G}_{\mathnormal{K}'}\end{math}{ }equal{ }to
the{ }full{ }group.{ }The{ }semilinear{ }descent{ }maps{ }intertwine{ }the{ }tower
actions.{ }Apply{ }full{ }faithfulness{ }also{ }to{ }each{ }conjugate{ }representation
to{ }see{ }that{ }the{ }intertwinings{ }hold{ }on{ }\begin{math}\mathnormal{G}_{\mathnormal{K}'}\end{math}.{ }Agreement{ }on{ }the
intersection{ }now{ }gives{ }the{ }integral{ }action{ }on{ }the{ }extension.
Restriction{ }followed{ }by{ }corestriction{ }multiplies{ }by{ }\begin{math}ae\end{math},{ }a{ }unit,
so{ }finiteness{ }and{ }equality{ }of{ }the{ }resulting{ }extension{ }classes{ }descend.
The{ }total{ }exponent{ }is
\begin{displaymath}
 (\rho+\eta)+(2\rho+\mathnormal{c}_{1}+\mathnormal{b})+\mathnormal{c}_{1}
 = 3\rho+2\mathnormal{c}_{1}+(\mathnormal{N}+3)\eta
 \leq7\bigl(Nq+\eta(\mathnormal{N}+\mathnormal{q})\bigr).
\end{displaymath}

\arithmeticsubsection{Signed crystalline intervals and descent to selected embeddings}

Take{ }\begin{math}\mathnormal{K}/\mathbf{Q}_{\mathnormal{p}}\end{math}{ }unramified{ }of{ }degree{ }\begin{math}\mathnormal{n}\end{math},{ }\begin{math}\mathnormal{p}\geq11\end{math},{ }and
coefficients{ }splitting{ }\begin{math}\mathnormal{K}\end{math}.{ }Number{ }the{ }labels{ }cyclically{ }with
\begin{math}\tau_{\mathnormal{i}+1}\circ\sigma_{\mathnormal{K}} = \tau_{\mathnormal{i}}\end{math}{ }for{ }residue{ }Frobenius{ }\begin{math}\sigma_{\mathnormal{K}}\end{math}.
Let{ }\begin{math}\mathnormal{F}:\mathnormal{T}_{1}\twoheadrightarrow \mathnormal{T}_{2}\end{math}{ }be{ }an{ }integral{ }surjection{ }of
crystalline{ }lattices.{ }At{ }each{ }label{ }allow
\begin{displaymath}
 [-\eta_{*},\eta_{*}]\ \cup \
 \begin{cases}
 [\mathnormal{s}_{\mathnormal{i}},\mathnormal{s}_{\mathnormal{i}}+\mathnormal{S}_{*}]&\text{positive outer interval},\\
 [-\mathnormal{s}_{\mathnormal{i}}-\mathnormal{S}_{*},-\mathnormal{s}_{\mathnormal{i}}]&\text{negative outer interval}.
 \end{cases}
\end{displaymath}
Filtered{ }strictness{ }passes{ }these{ }bounds{ }to{ }\begin{math}\mathnormal{T}_{2}\end{math}.{ }A{ }label{ }is{ }thick
if{ }\begin{math}\mathnormal{b}_{*} \leq \mathnormal{s}_{\mathnormal{i}} \leq \mathnormal{b}_{*}+\eta_{*}\end{math}{ }and{ }otherwise{ }\begin{math}\mathnormal{s}_{\mathnormal{i}} \leq \mathnormal{w}_{*}\end{math}.
Set{ }\begin{math}\mathnormal{g}_{*} = \mathnormal{w}_{*}+\mathnormal{S}_{*}+\eta_{*}\end{math},{ }\begin{math}\mathnormal{g} = \max(1,\mathnormal{g}_{*})\end{math},{ }and
\begin{math}\mathnormal{h} = \max(1,\mathnormal{b}_{*}+\eta_{*}+\mathnormal{S}_{*})\end{math}{ }if{ }there{ }is{ }a{ }thick{ }label,{ }\begin{math}\mathnormal{h} = \mathnormal{g}\end{math}
otherwise.{ }Assume{ }\begin{math}1 \leq \mathnormal{j} < \mathnormal{n}\end{math},{ }\begin{math}\mathnormal{b}_{*} \geq \mathnormal{C}(\mathnormal{j}+1)(\mathnormal{g}_{*}+1)\end{math}{ }for{ }a
sufficiently{ }large{ }absolute{ }constant{ }\begin{math}\mathnormal{C}\end{math},{ }and{ }no{ }three{ }successive
thick{ }labels{ }have{ }both{ }intervening{ }cyclic{ }distances{ }\begin{math}\leq \mathnormal{j}\end{math},{ }including
repeated{ }positions.{ }We{ }prove{ }that{ }the{ }cokernel{ }on{ }integral{ }finite
cohomology{ }is{ }annihilated{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{l}}\end{math}{ }with
\begin{displaymath}
 \mathnormal{l} \ll \mathnormal{h}/(\mathnormal{p}-1)^{\mathnormal{j}+1}+(\mathnormal{g}_{*}+1)(\mathnormal{j}+1)+\log_{\mathnormal{p}}(2\mathnormal{h}).
\end{displaymath}

Group{ }thick{ }labels{ }linked{ }by{ }gaps{ }\begin{math}\leq \mathnormal{j}\end{math}{ }and{ }select{ }the{ }last{ }of
each{ }group{ }as{ }a{ }cut.{ }The{ }groups{ }contain{ }at{ }most{ }two{ }labels.
Whenever{ }the{ }first{ }thick{ }label{ }of{ }the{ }next{ }group{ }is{ }more{ }than{ }\begin{math}2\mathnormal{j}+1\end{math}
steps{ }away,{ }add{ }another{ }cut{ }\begin{math}\mathnormal{j}\end{math}{ }steps{ }forward,{ }and{ }repeat.{ }For{ }a
cycle{ }with{ }no{ }thick{ }labels{ }take{ }\begin{math}\lfloor \mathnormal{n}/\mathnormal{j}\rfloor\end{math}{ }intervals{ }of
length{ }\begin{math}\mathnormal{j}\end{math}{ }and{ }distribute{ }the{ }remainder{ }to{ }one{ }of{ }them.{ }Thus{ }each
arc{ }between{ }cuts{ }starts{ }with{ }\begin{math}\mathnormal{j}\end{math}{ }thin{ }positions,{ }contains{ }at{ }most
two{ }thick{ }positions{ }and{ }has{ }length{ }\begin{math}\mathnormal{a}\end{math}{ }in{ }\begin{math}[\mathnormal{j},\mathnormal{a}_{*}]\end{math},{ }\begin{math}\mathnormal{a}_{*} = 3\mathnormal{j}+1\end{math}.

Write{ }\begin{math}\mu = [\epsilon]-1\end{math},{ }\begin{math}\mathnormal{A}^{+} = \mathcal{O}_{\mathnormal{K}}[[\mu]]\end{math},
\begin{math}\mathnormal{Q} = \varphi(\mu)/\mu\end{math}.{ }Berger [\bref{12}, { }Proposition{ }II.1.1, { }Lemma{ }II.1.3
and{ }Proposition{ }III.4.2] gives{ }the{ }effective{ }Wach{ }lattice{ }with{ }trivial
cyclotomic{ }action{ }modulo{ }\begin{math}\mu\end{math}{ }and
\begin{math}\mathnormal{N}(\mathnormal{T}) = \mathnormal{N}(\mathnormal{T}[1/\mathnormal{p}]) \cap \mathnormal{D}(\mathnormal{T})\end{math}{ }inside{ }the{ }rational{ }\'etale{ }module.
A{ }Tate{ }shift{ }handles{ }signed{ }jumps.{ }The{ }rational{ }kernel{ }identity
and{ }the{ }\'etale{ }kernel{ }identity{ }therefore{ }imply
\begin{math}\mathnormal{N}(\mathnormal{T}_{0}) = \mathnormal{N}(\mathnormal{T}_{1}) \cap \mathnormal{D}(\mathnormal{T}_{0})\end{math}{ }for{ }\begin{math}\mathnormal{T}_{0} = \ker \mathnormal{F}\end{math}.
After{ }splitting{ }labels,{ }each{ }factor{ }modulo{ }\begin{math}\mu\end{math}{ }is{ }torsion-free{ }over
the{ }coefficient{ }DVR,{ }hence{ }free.{ }Lift{ }a{ }basis{ }using{ }\begin{math}\mu\end{math}-adic
completeness{ }and{ }regularity{ }of{ }\begin{math}\mu\end{math}.{ }For{ }a{ }crystalline{ }line{ }its
Wach{ }generator{ }generates{ }the{ }integral{ }\'etale{ }line{ }after{ }base{ }change,
so{ }cancelling{ }this{ }generator{ }in{ }the{ }intersection{ }identity{ }proves
compatibility{ }with{ }twisting{ }by{ }that{ }line{ }integrally.

At{ }cut{ }index{ }\begin{math}\mathnormal{i}\end{math}{ }take{ }the{ }factor{ }of{ }the{ }idempotent{ }for{ }\begin{math}\tau_{\mathnormal{i}+1}\end{math}.
Thus{ }Frobenius{ }takes{ }the{ }preceding{ }factor{ }to{ }this{ }one{ }and{ }evaluation
by{ }\begin{math}\varphi^{-\mathnormal{s}-1}\end{math}{ }reads{ }\begin{math}\tau_{\mathnormal{i}-\mathnormal{s}}\end{math}.{ }Let{ }\begin{math}[-\mathnormal{M}_{\mathnormal{i}},\mathnormal{h}_{\mathnormal{i}}]\end{math}{ }be{ }the
minimal{ }labelled{ }interval{ }containing{ }the{ }jumps{ }and{ }zero,{ }and
\begin{math}\mathnormal{H}_{0} = \max_{\mathnormal{i}}(\mathnormal{M}_{\mathnormal{i}}+\mathnormal{h}_{\mathnormal{i}}) \leq \mathnormal{h}+\mathnormal{g}\end{math}.{ }Twist{ }by{ }the{ }labelled{ }Lubin-Tate
line{ }of{ }jumps{ }\begin{math}\mathnormal{M}_{\mathnormal{i}}\end{math} [\bref{38}, { }Lemma{ }5.1.6(i)].{ }Its{ }invertible{ }Wach
factors{ }leave{ }the{ }cokernel{ }exponents{ }unchanged.{ }In{ }the{ }effective
range{ }Berger [\bref{12}, { }Theorem{ }III.3.1] places{ }the{ }extended{ }Wach{ }lattice
between{ }\begin{math}\mu^{\mathnormal{H}_{0}}\end{math}{ }times{ }the{ }representation{ }lattice{ }and{ }the
representation{ }lattice{ }itself.{ }Hence{ }after{ }Witt{ }base{ }change{ }a{ }target
vector{ }lifts{ }when{ }multiplied{ }by{ }\begin{math}\mu^{\mathnormal{H}_{0}}\end{math}.{ }Apply{ }the{ }integral{ }projection
in{ }D.16{ }on{ }p.~\pageref{local:retract} with{ }\begin{math}\mathnormal{z} = \mu\end{math}.{ }Indeed{ }\begin{math}\mu \bmod \mathnormal{p}\end{math}{ }has{ }positive
finite{ }tilt{ }valuation,{ }so{ }the{ }ideals{ }\begin{math}(\mathnormal{p},\mu)\end{math}{ }and{ }\begin{math}(\mathnormal{p},\ker\theta)\end{math}
have{ }cofinal{ }powers{ }and{ }give{ }the{ }same{ }complete{ }topology.{ }The{ }graded
basis{ }construction{ }used{ }for{ }\begin{math}\mathnormal{z}\end{math}{ }above{ }applies{ }with{ }\begin{math}\mu\end{math}{ }in{ }its{ }place.
Retraction{ }on{ }a{ }source{ }frame{ }commutes{ }with{ }the{ }integral{ }map,{ }proving
the{ }bound{ }before{ }base{ }change.{ }The{ }identical{ }argument{ }works{ }for{ }the
projection{ }of{ }a{ }crystalline{ }extension{ }of{ }the{ }unit{ }by{ }\begin{math}\mathnormal{T}_{2}\end{math}{ }onto{ }the
unit,{ }since{ }this{ }adds{ }only{ }the{ }jump{ }zero.

Let{ }\begin{math}\mathnormal{s}'_{\mathnormal{i}}\end{math}{ }be{ }the{ }least{ }exponent{ }of{ }\begin{math}\mu\end{math}{ }sending{ }the{ }target{ }factor
into{ }the{ }image.{ }Take{ }a{ }generator{ }\begin{math}\gamma_{0}\end{math}{ }of{ }the{ }full{ }cyclotomic
group.{ }If{ }\begin{math}\mathnormal{c}\mu^{\mathnormal{k}}\end{math}{ }sends{ }the{ }target{ }into{ }the{ }image{ }for{ }\begin{math}\mathnormal{k} > 0\end{math},
apply{ }\begin{math}(\gamma_{0}-1)/\mu\end{math}{ }to{ }any{ }such{ }lift.{ }Trivial{ }action{ }at{ }zero
makes{ }this{ }integral.{ }Expanding{ }\begin{math}\gamma_{0}(\mu)\end{math}{ }and{ }subtracting{ }the
error{ }in{ }\begin{math}\mathnormal{c}\mu^{\mathnormal{k}}\end{math}{ }gives{ }the{ }same{ }lifting{ }property{ }for
\begin{math}\mathnormal{c}(\chi(\gamma_{0})^{\mathnormal{k}}-1)\mu^{\mathnormal{k}-1}\end{math}.{ }Thus{ }descent{ }from{ }\begin{math}\mathnormal{s}'_{\mathnormal{i}}\end{math}{ }to{ }\begin{math}\mathnormal{a}\end{math}
costs{ }at{ }most
\begin{displaymath}
 \sum_{\substack{\mathnormal{a} < \mathnormal{k} \leq \mathnormal{s}'_{\mathnormal{i}}\\p-1 \mid \mathnormal{k}}}(1+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{k}))
 \leq (\mathnormal{s}'_{\mathnormal{i}}-\mathnormal{a})\frac{\mathnormal{p}}{(\mathnormal{p}-1)^{2}}+\mathnormal{c}_{\mathnormal{H}},\qquad
 \mathnormal{c}_{\mathnormal{H}} = \lceil1+\log_{\mathnormal{p}}(\mathnormal{H}_{0}+1)\rceil .
\end{displaymath}
This{ }counts{ }multiples{ }of{ }\begin{math}(\mathnormal{p}-1)\mathnormal{p}^{\mathnormal{n}}\end{math}{ }with{ }one{ }endpoint{ }error{ }per{ }\begin{math}\mathnormal{n}\end{math}.

Put{ }\begin{math}\mathnormal{v}_{\mathnormal{i}} = \lceil \mathnormal{s}'_{\mathnormal{i}}/(\mathnormal{p}-1)\rceil\end{math}.{ }Since{ }\begin{math}\mathnormal{Q} = \mu^{\mathnormal{p}-1}+pB\end{math},
\begin{math}\mu^{\mathnormal{v}_{\mathnormal{i}}}\mathnormal{Q}^{\mathnormal{v}_{\mathnormal{i}}+\mathnormal{c}_{\mathnormal{H}}+2}\end{math}{ }sends{ }the{ }target{ }into{ }the{ }image.
Indeed{ }the{ }term{ }choosing{ }\begin{math}\mathnormal{l}\end{math}{ }copies{ }of{ }\begin{math}\mu^{\mathnormal{p}-1}\end{math}{ }has{ }degree
\begin{math}\mathnormal{a} = (\mathnormal{p}-1)\mathnormal{l}+\mathnormal{v}_{\mathnormal{i}}\end{math}.{ }If{ }\begin{math}\mathnormal{a} < \mathnormal{s}'_{\mathnormal{i}}\end{math},{ }then
\begin{math}(\mathnormal{s}'_{\mathnormal{i}}-\mathnormal{a})\mathnormal{p}/(\mathnormal{p}-1)^{2} \leq \mathnormal{v}_{\mathnormal{i}}-\mathnormal{l}\end{math},{ }within{ }its{ }available{ }\begin{math}\mathnormal{p}\end{math}-power.
Higher{ }degrees{ }already{ }lift.{ }The{ }labelled{ }height{ }bounds{ }are
\begin{displaymath}
 \mathnormal{Q}^{\mathnormal{h}_{\mathnormal{i}}}\mathnormal{N}_{\mathnormal{i}} \subset \varphi^{*}\mathnormal{N}_{\mathnormal{i}-1} \subset \mathnormal{Q}^{-\mathnormal{M}_{\mathnormal{i}}}\mathnormal{N}_{\mathnormal{i}}.
\end{displaymath}
They{ }follow{ }by{ }divisibility{ }at{ }the{ }first{ }cyclotomic{ }divisor{ }using
the{ }jumps,{ }as{ }verified{ }below.{ }Rational{ }divisibility{ }descends{ }by{ }the
free{ }remainder{ }basis{ }for{ }each{ }monic{ }polynomial{ }power.{ }For{ }a{ }vector
from{ }the{ }previous{ }target{ }multiply{ }its{ }Frobenius{ }image{ }by{ }\begin{math}\mathnormal{Q}^{\mathnormal{M}_{\mathnormal{i}}}\end{math},
use{ }the{ }just{ }proved{ }lift,{ }then{ }multiply{ }by{ }\begin{math}\mathnormal{Q}^{\mathnormal{h}_{\mathnormal{i}}}\end{math}{ }to{ }put{ }the
source{ }lift{ }into{ }its{ }Frobenius{ }span.{ }Increasing{ }the{ }exponent{ }of
\begin{math}\mu\end{math}{ }to{ }the{ }resulting{ }exponent{ }of{ }\begin{math}\mathnormal{Q}\end{math}{ }now{ }gives{ }a{ }power{ }of
\begin{math}\varphi(\mu)\end{math}.{ }Frobenius{ }pullback{ }is{ }faithfully{ }flat{ }since{ }the
parameter{ }ring{ }is{ }free{ }on{ }\begin{math}1,\mu,\ldots,\mu^{\mathnormal{p}-1}\end{math}{ }over{ }its
Frobenius{ }image.{ }Thus
\begin{displaymath}
 \mathnormal{s}'_{\mathnormal{i}-1} \leq \mathnormal{M}_{\mathnormal{i}}+\mathnormal{h}_{\mathnormal{i}}+\mathnormal{c}_{\mathnormal{H}}+2+\mathnormal{v}_{\mathnormal{i}}.
\end{displaymath}
Stop{ }the{ }recurrence{ }after{ }the{ }first{ }\begin{math}\mathnormal{j}\end{math}{ }widths{ }at{ }a{ }cut{ }\begin{math}\mathnormal{c}\end{math}.{ }They
are{ }at{ }most{ }\begin{math}2\mathnormal{g}_{*}\end{math},{ }so
\begin{displaymath}
 \mathnormal{s}'_{\mathnormal{c}} \leq (2\mathnormal{g}_{*}+\mathnormal{c}_{\mathnormal{H}}+3)\sum_{\mathnormal{t} = 0}^{\mathnormal{j}-1}(\mathnormal{p}-1)^{-\mathnormal{t}}
           +(\mathnormal{h}+\mathnormal{g})(\mathnormal{p}-1)^{-\mathnormal{j}}.
\end{displaymath}
Descending{ }to{ }degree{ }zero{ }gives{ }an{ }exponent{ }\begin{math}\mathnormal{r}_{0}\end{math}{ }common{ }to{ }both
maps,{ }with
\begin{displaymath}
 \mathnormal{r}_{0} \leq hp/(\mathnormal{p}-1)^{\mathnormal{j}+2}+\mathnormal{O}(\mathnormal{g}/\mathnormal{p}+1+\log_{\mathnormal{p}}(2\mathnormal{h})).
\end{displaymath}
Averaging{ }over{ }the{ }tame{ }cyclotomic{ }subgroup{ }preserves{ }this{ }lift{ }and
also{ }lifts{ }the{ }constant{ }fibre.

\arithmeticsubsection{The cyclotomic divisors and horizontal coordinates}

Let{ }\begin{math}\Delta\end{math}{ }now{ }denote{ }the{ }subgroup{ }of{ }order{ }\begin{math}\mathnormal{p}-1\end{math},{ }and{ }set
\begin{displaymath}
 \mathnormal{X} = (\mathnormal{p}-1)^{-1}\sum_{\delta \in \Delta}\delta(\mathnormal{Q})-\mathnormal{p},\quad
 \mathnormal{R} = \mathcal{O}[[\mathnormal{X}]],\quad \mathnormal{P}_{\mathnormal{s}} = \varphi^{\mathnormal{s}}(\mathnormal{X}+\mathnormal{p}).
\end{displaymath}
Averaging{ }\begin{math}\mu\end{math}{ }against{ }the{ }inverse{ }Teichm\"uller{ }character{ }gives
a{ }uniform{ }parameter{ }with{ }linear{ }action{ }by{ }that{ }character.{ }Its
\begin{math}(\mathnormal{p}-1)\end{math}st{ }power{ }generates{ }the{ }invariant{ }series.{ }Since{ }the{ }initial
coefficient{ }of{ }\begin{math}\mathnormal{X} \bmod \mathnormal{p}\end{math}{ }at{ }degree{ }\begin{math}\mathnormal{p}-1\end{math}{ }is{ }one,{ }\begin{math}\mathnormal{X}\end{math}{ }is{ }also{ }an
invariant{ }parameter.{ }Lifting{ }and{ }averaging{ }a{ }basis{ }modulo{ }\begin{math}\mu\end{math}
gives{ }a{ }free{ }invariant{ }frame.{ }From{ }here{ }\begin{math}\mathnormal{N}_{\mathnormal{i},\mathnormal{c}}\end{math}{ }denotes{ }the{ }tame
invariant{ }Wach{ }factor{ }for{ }side{ }\begin{math}\mathnormal{i}\end{math}{ }and{ }cut{ }index{ }\begin{math}\mathnormal{c}\end{math}.
Every{ }primitive{ }first{ }cyclotomic{ }root{ }is{ }a{ }zero{ }of{ }\begin{math}\mathnormal{X}+\mathnormal{p}\end{math},{ }which
is{ }therefore{ }associated{ }with{ }\begin{math}\mathnormal{Q}\end{math}{ }by{ }monic{ }division{ }and{ }equality{ }of
their{ }initial{ }degrees{ }modulo{ }\begin{math}\mathnormal{p}\end{math}.{ }Consequently
\begin{displaymath}
 \varphi^{\mathnormal{a}}(\mathnormal{X})\ \sim \ \mathnormal{X}\prod_{0 \leq \mathnormal{s} < \mathnormal{a}}\mathnormal{P}_{\mathnormal{s}}^{\mathnormal{p}-1},
 \qquad \mathnormal{P}_{\mathnormal{s}}(0) = \mathnormal{p},\qquad \mathnormal{P}_{\mathnormal{s}} \equiv \mathnormal{X}^{\mathnormal{p}^{\mathnormal{s}}} \pmod{\mathnormal{p}} .
\end{displaymath}
The{ }distinguished{ }factors{ }are{ }pairwise{ }coprime{ }after{ }inverting{ }\begin{math}\mathnormal{p}\end{math},
as{ }their{ }roots{ }occur{ }at{ }different{ }cyclotomic{ }levels.{ }Write{ }\begin{math}\gamma\end{math}
for{ }a{ }generator{ }of{ }the{ }pro-\begin{math}\mathnormal{p}\end{math}{ }group,{ }\begin{math}\mathnormal{u} = \chi(\gamma)\end{math},{ }so
\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{u}-1) = 1\end{math}{ }and{ }\begin{math}\gamma \mathnormal{X}/\mathnormal{X} \equiv \mathnormal{u}^{\mathnormal{p}-1} \bmod \mathnormal{X}\end{math}.

In{ }any{ }invariant{ }frame,{ }formally{ }solve{ }\begin{math}\gamma \mathnormal{B} = \mathnormal{B}\end{math}{ }for{ }a{ }matrix{ }of
horizontal{ }vectors{ }with{ }prescribed{ }identity{ }constant{ }term.{ }At
positive{ }degree{ }\begin{math}\mathnormal{k}\end{math}{ }the{ }unknown{ }coefficient{ }is{ }multiplied{ }by
\begin{math}\mathnormal{u}^{(\mathnormal{p}-1)\mathnormal{k}}-1\end{math}.{ }All{ }lower{ }terms{ }have{ }integral{ }operator{ }coefficients.
Thus{ }the{ }denominator{ }exponent{ }is{ }at{ }most
\begin{math}\sum_{\mathnormal{i} = 1}^{\mathnormal{k}}(1+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{i})) = \mathnormal{k}+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{k}!)\end{math}.{ }The{ }inverse{ }has{ }the{ }same
bound{ }by{ }its{ }dual{ }equation,{ }as{ }does{ }the{ }solution{ }of
\begin{math}(\gamma-1)\mathnormal{v} = \mathnormal{q}\end{math}{ }for{ }\begin{math}\mathnormal{q} \in \mathnormal{X} \mathnormal{N}\end{math}{ }with{ }\begin{math}\mathnormal{v}(0) = 0\end{math}.
Use{ }the{ }integers{ }and{ }ideal
\begin{displaymath}
 \mathnormal{M} = \lfloor(\mathnormal{h}+2\mathnormal{g})/(\mathnormal{p}-1)\rfloor+1,\qquad
 \sigma = \left\lceil(3\mathnormal{g}+\mathnormal{M}/\mathnormal{p}^{\mathnormal{j}-1})\mathnormal{p}/(\mathnormal{p}-1)^{2}+1\right\rceil,
\end{displaymath}
\begin{displaymath}
 \mathnormal{J}_{\mathnormal{j}} = \left(\mathnormal{X}^{\mathnormal{M}}\prod_{0 \leq \mathnormal{s} < \mathnormal{j}} \mathnormal{P}_{\mathnormal{s}}^{3\mathnormal{g}}\right).
\end{displaymath}
For{ }\begin{math}0 \leq \mathnormal{b} \leq pk/(\mathnormal{p}-1)\end{math}{ }integral,{ }we{ }claim
\begin{math}\mathnormal{p}^{\sigma}\varphi^{\mathnormal{j}}(\mathnormal{X})^{\mathnormal{k}} \in (\mathnormal{p}^{\mathnormal{b}},\mathnormal{J}_{\mathnormal{j}})\end{math}.{ }It{ }suffices{ }to{ }treat
\begin{math}\mathnormal{b} > \sigma\end{math}.{ }Set{ }\begin{math}\mathnormal{d} = \lceil \mathnormal{M}/\mathnormal{p}^{\mathnormal{j}-1}\rceil\end{math}.
Then{ }\begin{math}(\mathnormal{p}-1)\mathnormal{k}-3\mathnormal{g} \geq \mathnormal{b}-\sigma+\mathnormal{d}\end{math},{ }using
\begin{math}\mathnormal{k} \geq \mathnormal{b}(\mathnormal{p}-1)/\mathnormal{p}\end{math}{ }and{ }\begin{math}\sigma(\mathnormal{p}-1)^{2}/\mathnormal{p}\geq3\mathnormal{g}+\mathnormal{d}\end{math}.
Keep{ }\begin{math}3\mathnormal{g}\end{math}{ }copies{ }of{ }each{ }\begin{math}\mathnormal{P}_{\mathnormal{s}}\end{math}{ }and{ }expand
\begin{math}\mathnormal{P}_{\mathnormal{j}-1}^{\mathnormal{b}-\sigma+\mathnormal{d}}\end{math}{ }using
\begin{math}\mathnormal{P}_{\mathnormal{j}-1} \in (\mathnormal{p},\mathnormal{X}^{\mathnormal{p}^{\mathnormal{j}-1}})\end{math}.{ }Every{ }term{ }has{ }either{ }\begin{math}\mathnormal{b}-\sigma\end{math}
powers{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }or{ }at{ }least{ }\begin{math}\mathnormal{M}\end{math}{ }powers{ }of{ }\begin{math}\mathnormal{X}\end{math}.{ }This{ }proves{ }the{ }claim.
For{ }all{ }sufficiently{ }large{ }\begin{math}\mathnormal{k}\end{math}{ }the{ }same{ }inequality{ }holds{ }with{ }\begin{math}\mathnormal{b} = 2\mathnormal{k}\end{math},
making{ }the{ }transported{ }series{ }convergent{ }modulo{ }\begin{math}\mathnormal{J}_{\mathnormal{j}}\end{math}{ }after{ }paying
the{ }coefficient{ }denominators.{ }The{ }quotients{ }have{ }no{ }coefficient
torsion{ }by{ }monic{ }division.{ }Thus{ }the{ }scaled{ }transported{ }frame,{ }inverse
and{ }solution{ }give{ }integral{ }residues{ }functorial{ }for{ }all{ }lattice{ }maps.
At{ }arc{ }length{ }\begin{math}\mathnormal{a} \geq \mathnormal{j}\end{math}{ }the{ }corresponding{ }ideal{ }is
\begin{math}\mathnormal{J}'_{\mathnormal{a}} = \varphi^{\mathnormal{a}-\mathnormal{j}}(\mathnormal{J}_{\mathnormal{j}})\mathnormal{R}\end{math}.

\paragraph{Local height test.}
At{ }the{ }rational{ }completion{ }for{ }\begin{math}\mathnormal{P}_{\mathnormal{s}}\end{math}{ }use{ }the{ }logarithm{ }as{ }local
parameter{ }\begin{math}\mathnormal{t}_{\mathnormal{s}}\end{math}.{ }It{ }transforms{ }by{ }\begin{math}\mathnormal{u}\end{math}{ }and{ }the{ }finite{ }coefficient
action{ }has{ }order{ }dividing{ }\begin{math}\mathnormal{p}^{\mathnormal{s}}\end{math}{ }after{ }tame{ }invariants.{ }Berger
[\bref{12}, { }Propositions{ }II.2.1, { }II.3.1, { }III.2.1{ }and{ }Corollary{ }III.4.5]
identifies{ }the{ }crystalline{ }constants{ }in{ }the{ }analytic{ }Wach{ }space,
the{ }fibre{ }at{ }the{ }origin{ }and{ }the{ }elementary{ }divisors{ }of{ }the{ }constant
lattice{ }inside{ }the{ }effective{ }Wach{ }lattice.{ }At{ }the{ }origin{ }the{ }relative
orders{ }are{ }zero,{ }at{ }every{ }positive{ }cyclotomic{ }level{ }they{ }are{ }the
jumps.{ }More{ }explicitly{ }the{ }coefficient{ }of{ }\begin{math}\mathnormal{t}_{\mathnormal{s}}^{\mathnormal{k}}\end{math}{ }in{ }the{ }period
image{ }lies{ }in{ }\begin{math}\operatorname{Fil}^{-\mathnormal{k}}\end{math}{ }of{ }the{ }transported{ }constant
space{ }by{ }the{ }de{ }Rham{ }filtration.{ }In{ }an{ }adapted{ }basis{ }this{ }containing
lattice{ }allows{ }degrees{ }\begin{math}\mathnormal{k} \geq -\mathnormal{w}\end{math}{ }for{ }a{ }basis{ }vector{ }of{ }jump{ }\begin{math}\mathnormal{w}\end{math}.
To{ }compute{ }the{ }colength{ }over{ }the{ }constant{ }lattice,{ }sum{ }the{ }effective
jumps.{ }Berger's{ }elementary{ }divisors{ }give{ }the{ }same{ }sum{ }for{ }the{ }image.
Equality{ }of{ }colengths{ }therefore{ }forces{ }equality{ }on{ }each{ }split{ }factor.
Removing{ }the{ }twist{ }translates{ }both{ }bounds{ }by{ }the{ }same{ }integers{ }and
recovers{ }the{ }signed{ }formula.{ }At{ }the{ }first{ }divisor{ }the{ }preceding{ }Frobenius{ }frame
is{ }a{ }constant{ }lattice,{ }giving{ }the{ }claimed{ }\begin{math}\mathnormal{Q}\end{math}-height{ }test.{ }The{ }same
argument{ }iterates{ }at{ }every{ }\begin{math}\mathnormal{P}_{\mathnormal{s}}\end{math}.

The{ }crystalline{ }frame{ }with{ }given{ }origin{ }is{ }the{ }horizontal{ }formal
one{ }by{ }uniqueness,{ }since{ }a{ }Tate{ }adjustment{ }multiplies{ }the{ }frame{ }by{ }a
power{ }of{ }\begin{math}\log(1+\mu)/\mu\end{math},{ }a{ }unit{ }at{ }zero.{ }For{ }an{ }arc{ }from{ }\begin{math}\mathnormal{c}-\mathnormal{a}\end{math}
to{ }\begin{math}\mathnormal{c}\end{math}{ }its{ }transported{ }expansion{ }substitutes{ }\begin{math}\varphi^{\mathnormal{a}} \mathnormal{X}\end{math}.
At{ }every{ }\begin{math}\mathnormal{s} < \mathnormal{a}\end{math}{ }this{ }has{ }order{ }\begin{math}\mathnormal{p}-1\end{math}.{ }The{ }transported{ }change{ }of{ }basis
and{ }inverse{ }are{ }regular{ }with{ }the{ }indicated{ }constant{ }values,{ }with{ }all
higher{ }orders{ }given{ }by{ }the{ }substituted{ }series.

\arithmeticsubsection{A calculation with at most two thick positions}

Number{ }the{ }levels{ }backwards{ }by{ }\begin{math}\mathnormal{s} = 0,\ldots,\mathnormal{a}-1\end{math}{ }from{ }\begin{math}\mathnormal{c}\end{math}.{ }Write
\begin{math}\mathnormal{N}_{\mathnormal{i},\mathnormal{s}}^{\mathrm{loc}}\end{math}{ }for{ }the{ }just{ }described{ }local{ }lattice.
Replace{ }the{ }jump{ }list{ }at{ }a{ }thin{ }level{ }by{ }zeros.{ }At{ }a{ }positive{ }thick
level{ }(called{ }up){ }replace{ }the{ }high{ }jumps{ }by{ }\begin{math}\mathnormal{b}_{\mathnormal{s}} = \mathnormal{s}_{\mathnormal{c}-\mathnormal{s}}\end{math},{ }keeping
the{ }others{ }at{ }zero.{ }At{ }a{ }negative{ }thick{ }level{ }(down){ }replace{ }the
high{ }jumps{ }by{ }\begin{math}-\mathnormal{b}_{\mathnormal{s}}\end{math},{ }the{ }others{ }by{ }zero.{ }Call{ }the{ }rounded{ }lattice
\begin{math}\mathnormal{B}_{\mathnormal{i},\mathnormal{s}}\end{math}.{ }If{ }\begin{math}\mathnormal{L}_{\mathnormal{i}}\end{math}{ }is{ }the{ }free{ }constant{ }lattice{ }at{ }the{ }preceding{ }cut,
take{ }saturated{ }\begin{math}\mathnormal{U}_{\mathnormal{i},\mathnormal{s}} \subset \mathnormal{L}_{\mathnormal{i}}\end{math}{ }cutting{ }out
\begin{math}\operatorname{Fil}^{\mathnormal{b}_{\mathnormal{s}}}\end{math}{ }at{ }an{ }up{ }level{ }and
\begin{math}\operatorname{Fil}^{-\eta_{*}}\end{math}{ }at{ }a{ }down{ }level.{ }Then
\begin{displaymath}
 \mathnormal{P}_{\mathnormal{s}}^{\mathnormal{g}} \mathnormal{N}_{\mathnormal{i},\mathnormal{s}}^{\mathrm{loc}} \subset \mathnormal{B}_{\mathnormal{i},\mathnormal{s}} \subset \mathnormal{P}_{\mathnormal{s}}^{-\mathnormal{g}}\mathnormal{N}_{\mathnormal{i},\mathnormal{s}}^{\mathrm{loc}}
\end{displaymath}
by{ }checking{ }each{ }adapted{ }coordinate.{ }Define
\begin{displaymath}
 \mathnormal{H}_{\mathnormal{s}} =\begin{cases}
 \mathnormal{g}+\mathnormal{g}_{*}&\text{thin},\\
 \mathnormal{g}+\mathnormal{b}_{\mathnormal{s}}+\mathnormal{S}_{*}&\text{up},\\
 \mathnormal{g}+\eta_{*}&\text{down},
 \end{cases}
 \quad \Lambda = \prod_{0 \leq \mathnormal{s} < \mathnormal{a}}\mathnormal{P}_{\mathnormal{s}}^{\mathnormal{H}_{\mathnormal{s}}},\quad
 \Theta = \prod_{0 \leq \mathnormal{s} < \mathnormal{a}}\mathnormal{P}_{\mathnormal{s}}^{\mathnormal{g}},\quad
 \mathnormal{W}_{\mathnormal{i}} = \Lambda^{-1}\varphi^{\mathnormal{a}*}\mathnormal{N}_{\mathnormal{i},\mathnormal{c}-\mathnormal{a}}.
\end{displaymath}
The{ }constant{ }model{ }is{ }\begin{math}\Lambda^{-1}\mathnormal{L}_{\mathnormal{i},\mathnormal{R}}\end{math}{ }with
\begin{math}\mathnormal{L}_{\mathnormal{i},\mathnormal{R}} = \mathnormal{L}_{\mathnormal{i}} \otimes \mathnormal{R}\end{math}.{ }Passing{ }in{ }either{ }direction{ }by{ }the
corresponding{ }transported{ }frame{ }costs{ }\begin{math}\mathnormal{p}^{\sigma}\end{math}{ }modulo{ }\begin{math}\mathnormal{J}'_{\mathnormal{a}}\end{math}
before{ }division{ }by{ }\begin{math}\Lambda\end{math}.{ }These{ }comparisons{ }commute{ }with{ }maps
to{ }the{ }same{ }accuracy{ }since{ }a{ }map{ }between{ }horizontal{ }frames{ }is
constant,{ }namely{ }\begin{math}\mathnormal{F}_{0}\end{math}{ }at{ }the{ }preceding{ }cut.{ }At{ }\begin{math}\mathnormal{s} < \mathnormal{a}-\mathnormal{j}\end{math}{ }the{ }error
order{ }after{ }division{ }is{ }at{ }least{ }\begin{math}(\mathnormal{p}-1)\mathnormal{M}-\mathnormal{H}_{\mathnormal{s}}\end{math},{ }and{ }at{ }the{ }last{ }\begin{math}\mathnormal{j}\end{math}
thin{ }levels{ }at{ }least{ }\begin{math}3\mathnormal{g}-\mathnormal{H}_{\mathnormal{s}}\end{math}.{ }These{ }bounds{ }are{ }at{ }least
\begin{math}\eta_{*}, \mathnormal{b}_{\mathnormal{s}}+\mathnormal{S}_{*}, \mathnormal{g}_{*}\end{math}{ }at{ }up,{ }down,{ }thin{ }positions{ }respectively
by{ }the{ }definitions{ }of{ }\begin{math}\mathnormal{M},\mathnormal{h},\mathnormal{g}\end{math}.{ }Thus{ }all{ }errors{ }are{ }both{ }in
\begin{math}\mathnormal{N}_{\mathnormal{i},\mathnormal{s}}^{\mathrm{loc}}\end{math}{ }and{ }\begin{math}\mathnormal{B}_{\mathnormal{i},\mathnormal{s}}\end{math}{ }and{ }have{ }nonnegative{ }order.
In{ }particular{ }integral{ }numerator{ }errors{ }in{ }the{ }constant{ }description
are{ }divisible{ }by{ }\begin{math}\Lambda\end{math}.

Since{ }the{ }only{ }poles{ }of{ }the{ }linearized{ }maps{ }and{ }inverses{ }are{ }the
cyclotomic{ }divisors,{ }the{ }local{ }tests{ }characterize
\begin{math}\Theta^{-1}\mathnormal{N}_{\mathnormal{i},\mathnormal{c}} \subset \mathnormal{W}_{\mathnormal{i}}\end{math}{ }by{ }membership{ }in
\begin{math}\mathnormal{P}_{\mathnormal{s}}^{-\mathnormal{g}}\mathnormal{N}_{\mathnormal{i},\mathnormal{s}}^{\mathrm{loc}}\end{math}{ }for{ }all{ }\begin{math}\mathnormal{s}\end{math}.{ }Indeed{ }clear{ }all{ }denominators,
divide{ }by{ }the{ }product{ }of{ }their{ }distinguished{ }polynomials{ }after
inverting{ }\begin{math}\mathnormal{p}\end{math},{ }and{ }use{ }freeness{ }of{ }the{ }monic{ }remainder{ }module{ }to
descend{ }divisibility.{ }The{ }same{ }proof{ }gives{ }the{ }test{ }for{ }\begin{math}\mathnormal{X} \mathnormal{N}_{\mathnormal{i},\mathnormal{c}}\end{math}
as{ }membership{ }in{ }\begin{math}XW_{\mathnormal{i}}\end{math}{ }together{ }with{ }local{ }membership{ }in
\begin{math}\mathnormal{N}_{\mathnormal{i},\mathnormal{s}}^{\mathrm{loc}}\end{math}.{ }Also{ }\begin{math}(\gamma-1)\mathnormal{W}_{\mathnormal{i}} \subset XW_{\mathnormal{i}}\end{math}{ }by{ }trivial
action{ }on{ }the{ }origin{ }and{ }\begin{math}\gamma\Lambda/\Lambda\equiv1 \bmod \mathnormal{X}\end{math}.

For{ }\begin{math}\mathnormal{w} \in \mathnormal{W}_{2}\end{math}{ }fixed{ }modulo{ }\begin{math}XN_{2,\mathnormal{c}}\end{math},{ }the{ }local{ }image{ }is{ }constant
modulo{ }\begin{math}\mathnormal{N}_{2,\mathnormal{s}}^{\mathrm{loc}}\end{math}.{ }On{ }each{ }nonzero{ }degree{ }this{ }follows{ }by
applying{ }\begin{math}\gamma^{\mathnormal{p}^{\mathnormal{s}}}\end{math},{ }whose{ }eigenvalue{ }is{ }\begin{math}\mathnormal{u}^{kp^{\mathnormal{s}}}\neq1\end{math}{ }there.
At{ }degree{ }zero{ }average{ }the{ }finite{ }coefficient{ }action{ }in{ }the{ }rational
completion.{ }To{ }improve{ }from{ }constants{ }plus{ }\begin{math}\mathnormal{P}_{\mathnormal{s}}^{-\mathnormal{g}}\mathnormal{B}_{2,\mathnormal{s}}\end{math}{ }to
constants{ }plus{ }\begin{math}\mathnormal{B}_{2,\mathnormal{s}}\end{math},{ }eliminate{ }the{ }nonzero{ }degrees{ }between{ }the{ }two
bounds.{ }For{ }the{ }reverse{ }comparison{ }use{ }the{ }union{ }of{ }the{ }nonzero
integers{ }in{ }\begin{math}[-\mathnormal{w}'-\mathnormal{g},-\mathnormal{w}'-1]\end{math}{ }over{ }actual{ }source{ }jumps{ }\begin{math}\mathnormal{w}'\end{math}.
In{ }either{ }direction{ }the{ }union{ }\begin{math}\mathnormal{I}\end{math}{ }fits{ }into{ }a{ }central{ }interval{ }and{ }at
most{ }two{ }outer{ }intervals{ }of{ }total{ }length{ }\begin{math}\mathnormal{O}(\mathnormal{g}+1)\end{math}.{ }The{ }polynomial
\begin{displaymath}
 \mathnormal{P}_{\mathnormal{I}}(\mathnormal{Z}) = \left(\sum_{\mathnormal{m} = 0}^{\mathnormal{p}^{\mathnormal{a}}-1}\mathnormal{Z}^{\mathnormal{m}}\right)
            \prod_{\mathnormal{k} \in \mathnormal{I}}(\mathnormal{Z}^{\mathnormal{p}^{\mathnormal{a}}}-\mathnormal{u}^{kp^{\mathnormal{a}}})
\end{displaymath}
eliminates{ }these{ }degrees{ }and{ }makes{ }the{ }coefficient{ }of{ }degree{ }zero
constant.{ }Its{ }value{ }at{ }\begin{math}1\end{math}{ }has{ }valuation
\begin{math}\mathnormal{a}+\sum_{\mathnormal{k} \in \mathnormal{I}}(\mathnormal{a}+1+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{k}))\end{math}.{ }Counting{ }multiples{ }of{ }\begin{math}\mathnormal{p}^{\mathnormal{m}}\end{math}{ }in{ }each
interval{ }bounds{ }both{ }valuations{ }by
\begin{math}\kappa_{\mathrm{arc}} \ll (\mathnormal{g}+1)(\mathnormal{a}_{*}+1)+\log_{\mathnormal{p}}(2\mathnormal{h})\end{math}{ }uniformly.

\paragraph{Constants and their simultaneous lifts.}
Suppress{ }the{ }side{ }index{ }and{ }work{ }with{ }numerators{ }\begin{math}\mathnormal{y} \in \mathnormal{L}_{\mathnormal{R}}\end{math}.
The{ }condition{ }\begin{math}\mathcal{N}\end{math}{ }for{ }the{ }rounded{ }lattice{ }at{ }every{ }level
is{ }exactly
\begin{displaymath}
 \mathnormal{y} \in\begin{cases}
 \mathnormal{P}_{\mathnormal{s}}^{\mathnormal{H}_{\mathnormal{s}}}\mathnormal{L}_{\mathnormal{R}}&\text{thin},\\
 \mathnormal{P}_{\mathnormal{s}}^{\mathnormal{H}_{\mathnormal{s}}-\mathnormal{b}_{\mathnormal{s}}}\mathnormal{U}_{\mathnormal{s},\mathnormal{R}}+\mathnormal{P}_{\mathnormal{s}}^{\mathnormal{H}_{\mathnormal{s}}}\mathnormal{L}_{\mathnormal{R}}&\text{up},\\
 \mathnormal{P}_{\mathnormal{s}}^{\mathnormal{H}_{\mathnormal{s}}}\mathnormal{U}_{\mathnormal{s},\mathnormal{R}}+\mathnormal{P}_{\mathnormal{s}}^{\mathnormal{H}_{\mathnormal{s}}+\mathnormal{b}_{\mathnormal{s}}}\mathnormal{L}_{\mathnormal{R}}&\text{down}.
 \end{cases}
\end{displaymath}
Write{ }\begin{math}\mathcal{I}\end{math}{ }for{ }the{ }condition{ }allowing{ }subtraction{ }of{ }a
different{ }\begin{math}\Lambda \mathnormal{d}_{\mathnormal{s}}\end{math},{ }\begin{math}\mathnormal{d}_{\mathnormal{s}} \in \mathnormal{L}[1/\mathnormal{p}]\end{math},{ }locally{ }at{ }each{ }level.
All{ }projected{ }divisibility{ }conditions{ }descend{ }integrally{ }by{ }the
monic{ }argument,{ }using{ }saturation{ }of{ }the{ }\begin{math}\mathnormal{U}_{\mathnormal{s}}\end{math}.
Only{ }the{ }down{ }levels{ }can{ }require{ }corrections.

For{ }a{ }single{ }down{ }level{ }without{ }an{ }up{ }level,{ }divide{ }\begin{math}\mathnormal{y}\end{math}{ }by{ }\begin{math}\Lambda\end{math}.
In{ }\begin{math}\mathnormal{L}/\mathnormal{U}_{\mathnormal{s}}\end{math}{ }its{ }residue{ }modulo{ }\begin{math}\mathnormal{P}_{\mathnormal{s}}^{\mathnormal{b}_{\mathnormal{s}}}\end{math}{ }is{ }a{ }constant,{ }necessarily
integral{ }by{ }the{ }constant{ }coefficient{ }in{ }the{ }monic{ }remainder{ }basis.
Lift{ }it{ }to{ }\begin{math}\mathnormal{L}\end{math}{ }and{ }subtract{ }the{ }corresponding{ }constant{ }times{ }\begin{math}\Lambda\end{math}.
For{ }two{ }down{ }levels{ }write{ }\begin{math}\mathnormal{g}_{\mathnormal{i}} = \mathnormal{P}_{\mathnormal{i}}^{\mathnormal{b}_{\mathnormal{i}}}\end{math},{ }relabelling{ }these{ }levels
\begin{math}\mathnormal{i} = 0,1\end{math}.{ }If{ }the{ }finite{ }module{ }\begin{math}\mathnormal{R}/(\mathnormal{g}_{0},\mathnormal{g}_{1})\end{math}{ }has{ }exponent
\begin{math}\varpi^{\mathnormal{v}}\end{math}{ }for{ }a{ }coefficient{ }uniformizer{ }\begin{math}\varpi\end{math},{ }the{ }element{ }\begin{math}1\end{math}
has{ }precisely{ }that{ }order{ }since{ }it{ }generates{ }as{ }an{ }\begin{math}\mathnormal{R}\end{math}-module.
For{ }a{ }nonzero{ }quotient,{ }a{ }Smith{ }coordinate{ }of{ }maximal{ }length{ }is
therefore{ }primitive,{ }so{ }the{ }scalar{ }copy{ }of{ }\begin{math}\mathcal{O}/\varpi^{\mathnormal{v}}\end{math}
is{ }a{ }direct{ }summand.{ }Projecting{ }the{ }two{ }residue{ }equations{ }to{ }the
common{ }quotient{ }and{ }to{ }\begin{math}\mathnormal{L}/(\mathnormal{U}_{0}+\mathnormal{U}_{1})\end{math}{ }proves{ }agreement{ }modulo
\begin{math}\mathnormal{U}_{0}+\mathnormal{U}_{1}+\varpi^{\mathnormal{v}} \mathnormal{L}\end{math}.{ }For{ }the{ }zero{ }quotient{ }this{ }holds{ }with{ }\begin{math}\mathnormal{v} = 0\end{math}.
Choose{ }lifts{ }\begin{math}\lambda,\lambda+\varpi^{\mathnormal{v}}\lambda'\end{math}{ }for{ }the{ }second
and{ }first{ }constants.{ }Since{ }\begin{math}\varpi^{\mathnormal{v}} \in (\mathnormal{g}_{0},\mathnormal{g}_{1})\end{math},{ }take{ }a{ }series
\begin{math}\mathnormal{B}\equiv0 \bmod \mathnormal{g}_{1}\end{math},{ }\begin{math}\mathnormal{B} \equiv \varpi^{\mathnormal{v}} \bmod \mathnormal{g}_{0}\end{math}.
Subtract{ }\begin{math}\Lambda(\lambda+\mathnormal{B}\lambda')\end{math}.{ }Both{ }ordinary{ }vectors{ }can
be{ }lifted{ }with{ }exponent{ }\begin{math}\mathnormal{r}_{0}\end{math}.

For{ }opposite{ }signs{ }write{ }\begin{math}\mathnormal{u}_{0},\mathnormal{d}\end{math}{ }for{ }the{ }up{ }and{ }down{ }positions,
\begin{math}\mathnormal{g}_{\mathnormal{u}} = \mathnormal{P}_{\mathnormal{u}_{0}}^{\mathnormal{b}_{\mathnormal{u}}}\end{math},{ }\begin{math}\mathnormal{g}_{\mathnormal{d}} = \mathnormal{P}_{\mathnormal{d}}^{\mathnormal{b}_{\mathnormal{d}}}\end{math}{ }and
\begin{math}\mathnormal{y} = (\Lambda/\mathnormal{g}_{\mathnormal{u}})\mathnormal{z}\end{math}.{ }Then{ }\begin{math}\mathnormal{z} \in \mathnormal{U}_{\mathnormal{u},\mathnormal{R}}+\mathnormal{g}_{\mathnormal{u}}\mathnormal{L}_{\mathnormal{R}}\end{math}{ }and,{ }in{ }the
projection{ }\begin{math}\mathnormal{q}_{\mathnormal{d}}:\mathnormal{L} \to \mathnormal{L}/\mathnormal{U}_{\mathnormal{d}}\end{math},{ }\begin{math}\mathnormal{q}_{\mathnormal{d}} \mathnormal{z}\end{math}{ }is{ }a{ }rational{ }constant{ }times
\begin{math}\mathnormal{g}_{\mathnormal{u}}\end{math}{ }modulo{ }\begin{math}\mathnormal{g}_{\mathnormal{d}}\end{math}.{ }Write{ }the{ }remainder{ }of{ }\begin{math}\mathnormal{g}_{\mathnormal{u}}\end{math}{ }as
\begin{math}\varpi^{\mathnormal{v}}\alpha\end{math}{ }with{ }\begin{math}\alpha\end{math}{ }primitive.{ }Applying{ }an{ }integral
functional{ }taking{ }\begin{math}\alpha\end{math}{ }to{ }one{ }to{ }the{ }projected{ }residue{ }gives
a{ }vector{ }\begin{math}\mathnormal{v}_{0} \in \mathnormal{q}_{\mathnormal{d}}(\mathnormal{U}_{\mathnormal{u}})+\varpi^{\mathnormal{v}}(\mathnormal{L}/\mathnormal{U}_{\mathnormal{d}})\end{math},{ }and{ }the{ }residue{ }is
\begin{math}\alpha \mathnormal{v}_{0}\end{math}.{ }Thus{ }the{ }needed{ }subtraction{ }is
\begin{math}\Lambda\lambda+(\Lambda/\mathnormal{g}_{\mathnormal{u}})\alpha\lambda'\end{math}{ }with{ }\begin{math}\lambda \in \mathnormal{L}\end{math},
\begin{math}\lambda'\in \mathnormal{U}_{\mathnormal{u}}\end{math}.{ }If{ }\begin{math}\mathnormal{u}_{0} < \mathnormal{d}\end{math},{ }the{ }inequality{ }\begin{math}\mathnormal{b}_{\mathnormal{u}} < pb_{\mathnormal{d}}\end{math}
gives{ }strictly{ }smaller{ }distinguished{ }degree{ }for{ }\begin{math}\mathnormal{g}_{\mathnormal{u}}\end{math}{ }than{ }\begin{math}\mathnormal{g}_{\mathnormal{d}}\end{math}.
Reduction{ }modulo{ }the{ }coefficient{ }maximal{ }ideal{ }shows{ }its{ }remainder
is{ }primitive,{ }so{ }an{ }ordinary{ }vector{ }alone{ }suffices.

Suppose{ }\begin{math}\mathnormal{d} < \mathnormal{u}_{0}\end{math}.{ }Put{ }\begin{math}\mathnormal{A}_{0} = 2\sigma+\mathnormal{r}_{0}+2ga_{*}\end{math}.
We{ }will{ }use{ }\begin{math}2\mathnormal{b}_{\mathnormal{d}} \leq pb_{\mathnormal{u}}\end{math}{ }and{ }\begin{math}2\mathnormal{A}_{0} < \mathnormal{b}_{\mathnormal{u}}\end{math}.{ }For
\begin{math}\mathnormal{v}_{2} \in \mathnormal{U}_{2,\mathnormal{u}}\end{math}{ }take{ }\begin{math}\mathnormal{y}_{2} = (\Lambda/\mathnormal{g}_{\mathnormal{u}})\mathnormal{g}_{\mathnormal{d}} \mathnormal{v}_{2}\end{math}.
It{ }satisfies{ }\begin{math}\mathcal{N}_{2}\end{math}.{ }Its{ }image{ }in{ }\begin{math}\mathnormal{W}_{2}\end{math}{ }after{ }the{ }scaled
change{ }of{ }frame{ }lies{ }in{ }\begin{math}\Theta^{-1}\mathnormal{N}_{2,\mathnormal{c}}\end{math}{ }by{ }the{ }local{ }tests.
Lift{ }\begin{math}\mathnormal{p}^{\mathnormal{r}_{0}}\end{math}{ }times{ }this{ }image{ }in{ }\begin{math}\Theta^{-1}\mathnormal{N}_{1,\mathnormal{c}}\end{math}{ }using{ }the
cut{ }bound.{ }Changing{ }coordinates{ }back{ }gives{ }\begin{math}\mathnormal{y}_{1}\end{math}{ }with
\begin{math}\Theta^{2} \mathnormal{y}_{1} \in \mathcal{N}_{1}\end{math}{ }and
\begin{math}\mathnormal{F}_{0} \mathnormal{y}_{1} \equiv \mathnormal{p}^{2\sigma+\mathnormal{r}_{0}}\mathnormal{y}_{2} \bmod \Lambda\end{math}.
Indeed{ }one{ }factor{ }of{ }\begin{math}\Theta\end{math}{ }clears{ }the{ }enlarged{ }endpoint{ }lattice
and{ }the{ }second{ }covers{ }the{ }rounding{ }error.{ }The{ }frame{ }errors{ }are
regular{ }at{ }every{ }divisor{ }after{ }division{ }by{ }\begin{math}\Lambda\end{math}.
Divide{ }\begin{math}\Theta^{2} \mathnormal{y}_{1}\end{math}{ }by{ }\begin{math}\Lambda/\mathnormal{g}_{\mathnormal{u}}\end{math}{ }and{ }reduce{ }modulo{ }\begin{math}\mathnormal{g}_{\mathnormal{u}}\end{math}.
The{ }result{ }belongs{ }to{ }the{ }source{ }up{ }subspace{ }and{ }maps{ }to{ }\begin{math}\mathnormal{D} \mathnormal{v}_{2}\end{math}
where{ }\begin{math}\mathnormal{D} = \mathnormal{p}^{2\sigma+\mathnormal{r}_{0}}\Theta^{2}\mathnormal{g}_{\mathnormal{d}} \bmod \mathnormal{g}_{\mathnormal{u}}\end{math}.

Give{ }\begin{math}\mathnormal{X}\end{math}{ }Gauss{ }valuation{ }\begin{math}\theta/\mathnormal{p}^{\mathnormal{u}_{0}}\end{math}{ }for{ }\begin{math}0 < \theta < 1\end{math}.
Then{ }\begin{math}\mathnormal{P}_{\mathnormal{u}_{0}},\mathnormal{P}_{\mathnormal{d}}\end{math}{ }have{ }values{ }\begin{math}\theta,\theta \mathnormal{p}^{\mathnormal{d}-\mathnormal{u}_{0}}\end{math},
respectively,{ }and{ }every{ }\begin{math}\mathnormal{P}_{\mathnormal{s}}\end{math}{ }has{ }value{ }at{ }most{ }one.
Set{ }\begin{math}\mathnormal{A}' = 2\sigma+\mathnormal{r}_{0}+2ga\end{math}{ }and{ }take
\begin{math}\mathnormal{A}'/(\mathnormal{b}_{\mathnormal{u}}-\mathnormal{b}_{\mathnormal{d}}/\mathnormal{p}) < \theta < 1\end{math}.{ }The{ }numerator{ }of{ }\begin{math}\mathnormal{D}\end{math}{ }has{ }valuation
at{ }most{ }\begin{math}\mathnormal{A}'+\theta \mathnormal{b}_{\mathnormal{d}}/\mathnormal{p} < \theta \mathnormal{b}_{\mathnormal{u}} = \mathnormal{v}_{\theta}(\mathnormal{g}_{\mathnormal{u}})\end{math}.
If{ }the{ }remainder{ }has{ }content{ }\begin{math}\varpi^{\mathnormal{v}}\end{math},{ }its{ }numerator{ }is{ }in
\begin{math}(\varpi^{\mathnormal{v}},\mathnormal{g}_{\mathnormal{u}})\end{math}.{ }The{ }strict{ }inequality{ }gives
\begin{math}\mathnormal{v}/\mathnormal{v}_{\varpi}(\mathnormal{p}) \leq \mathnormal{A}'+\theta \mathnormal{b}_{\mathnormal{d}}/\mathnormal{p}\end{math}.
Letting{ }\begin{math}\theta\end{math}{ }decrease{ }to{ }the{ }lower{ }endpoint{ }bounds{ }this{ }by
\begin{math}\mathnormal{A}'\mathnormal{b}_{\mathnormal{u}}/(\mathnormal{b}_{\mathnormal{u}}-\mathnormal{b}_{\mathnormal{d}}/\mathnormal{p})\leq2\mathnormal{A}_{0}\end{math}.{ }Extract{ }the{ }primitive{ }part{ }of{ }the
remainder{ }by{ }an{ }integral{ }functional.{ }This{ }proves
\begin{math}\mathnormal{p}^{2\mathnormal{A}_{0}}\mathnormal{U}_{2,\mathnormal{u}} \subset \mathnormal{F}_{0}(\mathnormal{U}_{1,\mathnormal{u}})\end{math}.

In{ }all{ }cases,{ }for{ }\begin{math}\mathnormal{y}_{2} \in \mathcal{I}_{2}\end{math}{ }there{ }is{ }\begin{math}\mathnormal{y}_{1} \in \mathcal{I}_{1}\end{math}
with{ }\begin{math}\mathnormal{p}^{2\mathnormal{A}_{0}}\mathnormal{y}_{2}-\mathnormal{F}_{0}\mathnormal{y}_{1} \in \mathcal{N}_{2}\end{math}.
Starting{ }with{ }an{ }invariant{ }residue{ }\begin{math}\mathnormal{w}\end{math},{ }apply{ }the{ }first{ }polynomial,
pass{ }to{ }constant{ }coordinates,{ }lift{ }the{ }constants,{ }and{ }pass{ }back.
The{ }discrepancy{ }between{ }\begin{math}\mathnormal{p}^{2\sigma+2\mathnormal{A}_{0}}\mathnormal{P}_{\mathnormal{I}}(\gamma)\mathnormal{w}\end{math}{ }and{ }the{ }image
is{ }locally{ }in{ }\begin{math}\mathnormal{B}_{2,\mathnormal{s}}\end{math},{ }hence{ }in{ }\begin{math}\Theta^{-1}\mathnormal{N}_{2,\mathnormal{c}}\end{math}{ }globally.
Lift{ }that{ }discrepancy{ }after{ }scaling{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{r}_{0}}\end{math}.{ }The{ }combined
lift{ }is{ }locally{ }constant{ }modulo{ }\begin{math}\mathnormal{P}_{\mathnormal{s}}^{-\mathnormal{g}}\mathnormal{N}_{1,\mathnormal{s}}^{\mathrm{loc}}\end{math}.
The{ }reverse{ }polynomial{ }makes{ }it{ }constant{ }modulo{ }\begin{math}\mathnormal{N}_{1,\mathnormal{s}}^{\mathrm{loc}}\end{math}.
Its{ }cyclotomic{ }difference{ }now{ }lies{ }in{ }\begin{math}XW_{1}\end{math}{ }and{ }locally{ }in
\begin{math}\mathnormal{N}_{1,\mathnormal{s}}^{\mathrm{loc}}\end{math},{ }so{ }belongs{ }to{ }\begin{math}XN_{1,\mathnormal{c}}\end{math}.
On{ }invariant{ }residues{ }the{ }two{ }polynomials{ }act{ }by{ }their{ }values{ }at{ }one.
The{ }total{ }lifting{ }cost{ }is{ }therefore{ }at{ }most
\begin{math}2\sigma+2\mathnormal{A}_{0}+\mathnormal{r}_{0}+2\kappa_{\mathrm{arc}}\end{math}.

\arithmeticsubsection{From invariant residues to finite extension classes}

Use{ }the{ }Herr{ }complex [\bref{49}, { }Theorem{ }2.1] first{ }at{ }each{ }finite{ }precision.
The{ }tame{ }averaging{ }projector{ }is{ }exact{ }and{ }removes{ }the{ }prime-to-\begin{math}\mathnormal{p}\end{math}
part{ }of{ }the{ }cyclotomic{ }group.{ }Passing{ }to{ }the{ }limit{ }gives{ }the{ }integral
complex{ }since{ }inverse{ }systems{ }of{ }finite{ }cohomology{ }groups{ }satisfy{ }the
Mittag-Leffler{ }condition.{ }Write{ }\begin{math}\mathnormal{d}_{\gamma} = \gamma-1\end{math}{ }and
\begin{math}(\mathnormal{d}_{\varphi} \mathnormal{v})_{\mathnormal{i}} = \varphi(\mathnormal{v}_{\mathnormal{i}-1})-\mathnormal{v}_{\mathnormal{i}}\end{math}.{ }A{ }cocycle{ }\begin{math}(\mathnormal{y},\mathnormal{z})\end{math}{ }satisfies
\begin{math}\mathnormal{d}_{\gamma} \mathnormal{y} = \mathnormal{d}_{\varphi} \mathnormal{z}\end{math}.

Put{ }\begin{math}\mathcal{D} = \bigoplus_{\mathnormal{i}} \mathnormal{X}^{\mathnormal{M}} \mathnormal{N}_{\mathnormal{i}}\end{math}{ }on{ }the{ }side{ }in{ }question.
On{ }this{ }sum{ }\begin{math}\mathnormal{d}_{\varphi}\end{math}{ }has{ }inverse{ }\begin{math}-\sum_{\mathnormal{n}\geq0}\varphi^{\mathnormal{n}}\end{math}.
Indeed{ }each{ }step{ }contributes{ }\begin{math}\mathnormal{P}_{0}^{(\mathnormal{p}-1)\mathnormal{M}}\end{math}{ }up{ }to{ }a{ }unit{ }relative
to{ }\begin{math}\mathnormal{X}^{\mathnormal{M}}\end{math}.{ }The{ }pole{ }loss{ }is{ }at{ }most{ }\begin{math}\mathnormal{h}\end{math},{ }leaving{ }at{ }least{ }one{ }factor
in{ }\begin{math}(\mathnormal{p},\mathnormal{X})\end{math}.{ }Since{ }Frobenius{ }preserves{ }this{ }ideal,{ }its{ }iterates{ }tend
to{ }zero.{ }Thus{ }if{ }\begin{math}\mathnormal{d}_{\gamma} \mathnormal{y} \in \mathcal{D}\end{math}{ }there{ }is{ }a{ }unique{ }second
cochain{ }in{ }\begin{math}\mathcal{D}\end{math}.{ }Replacing{ }\begin{math}\mathnormal{y}\end{math}{ }by{ }\begin{math}\mathnormal{y}+\mathnormal{y}_{0}\end{math},{ }\begin{math}\mathnormal{y}_{0} \in \mathcal{D}\end{math},
adds{ }the{ }coboundary{ }of{ }\begin{math}\mathnormal{d}_{\varphi}^{-1}\mathnormal{y}_{0}\end{math}.

\paragraph{Checking finiteness.}
Suppose{ }the{ }first{ }cochain{ }has{ }denominators{ }at{ }only{ }finitely{ }many
\begin{math}\mathnormal{P}_{\mathnormal{s}}\end{math},{ }of{ }orders{ }at{ }most{ }\begin{math}\mathnormal{m}_{\mathnormal{s}}\end{math}.{ }In{ }the{ }\'etale{ }extension{ }take{ }a
tame-fixed{ }quotient{ }lift{ }\begin{math}\mathnormal{e}\end{math}{ }with{ }differences{ }\begin{math}\mathnormal{y},\mathnormal{z}\end{math}.
Choose{ }nonnegative{ }\begin{math}\mathnormal{c}_{\mathnormal{s}}\end{math}{ }eventually{ }zero{ }with
\begin{math}\mathnormal{c}_{\mathnormal{s}-1}-\mathnormal{c}_{\mathnormal{s}} \geq \mathnormal{m}_{\mathnormal{s}}\end{math}{ }for{ }\begin{math}\mathnormal{s}\geq1\end{math}{ }by{ }descending{ }induction.
Return{ }to{ }the{ }full{ }parameter{ }and{ }put
\begin{math}\mathnormal{D}_{0} = \mu^{\mathnormal{k}}\prod_{\mathnormal{s}} \mathnormal{P}_{\mathnormal{s}}^{\mathnormal{c}_{\mathnormal{s}}}\end{math},{ }\begin{math}\mathnormal{k} \geq \mathnormal{c}_{0}+\mathnormal{m}_{0}\end{math}{ }large{ }enough{ }that
\begin{math}\mu^{\mathnormal{k}} \mathnormal{N}\end{math}{ }is{ }Frobenius-stable.{ }The{ }lattice{ }generated{ }by
\begin{math}\mu^{\mathnormal{k}} \mathnormal{N}\end{math}{ }and{ }\begin{math}\mathnormal{D}_{0}\mathnormal{e}\end{math}{ }is{ }Frobenius-stable.{ }Indeed
\begin{math}\varphi(\mathnormal{D}_{0})/\mathnormal{D}_{0}\end{math}{ }is{ }integral{ }by{ }the{ }inequalities{ }at{ }all{ }the
divisors{ }and{ }\begin{math}\varphi(\mathnormal{D}_{0})\mathnormal{y}/\mu^{\mathnormal{k}}\end{math}{ }is{ }integral{ }for{ }the{ }same
reason.{ }Its{ }cyclotomic{ }action{ }on{ }reduction{ }modulo{ }\begin{math}\mu\end{math}{ }is
\begin{math}\chi^{\mathnormal{k}}\end{math}{ }because{ }each{ }divisor{ }transforms{ }by{ }a{ }unit{ }congruent{ }to
one{ }at{ }the{ }origin{ }and{ }\begin{math}\mathnormal{z} \in \mathcal{D}\end{math}.{ }All{ }divisor{ }factors{ }are
units{ }in{ }the{ }\'etale{ }period{ }ring,{ }so{ }the{ }lattice{ }has{ }full{ }rank.

For{ }clarity,{ }positivity{ }follows{ }from{ }an{ }integral{ }valuation{ }argument.
Write{ }its{ }frame{ }as{ }\begin{math}\mathnormal{U}\end{math}{ }over{ }\begin{math}\mathnormal{W}(\mathbf{C}_{\mathnormal{p}}^{\flat})\end{math}{ }in{ }a{ }basis{ }of{ }the
extension{ }lattice.{ }Then{ }\begin{math}\varphi(\mathnormal{U}) = UA\end{math}{ }for{ }a{ }matrix{ }\begin{math}\mathnormal{A}\end{math}{ }over{ }\begin{math}\mathnormal{A}^{+}\end{math}.
If{ }the{ }least{ }tilt{ }valuation{ }\begin{math}\alpha\end{math}{ }of{ }entries{ }modulo{ }\begin{math}\mathnormal{p}\end{math}{ }were
negative,{ }the{ }left{ }side{ }would{ }have{ }least{ }valuation{ }\begin{math}\mathnormal{p}\alpha\end{math}{ }and
the{ }right{ }at{ }least{ }\begin{math}\alpha\end{math}.{ }Hence{ }the{ }first{ }digit{ }is{ }integral.
Lift{ }the{ }integral{ }digits{ }already{ }found,{ }subtract{ }the{ }lift{ }and{ }divide
by{ }the{ }corresponding{ }power{ }of{ }\begin{math}\mathnormal{p}\end{math}.{ }We{ }recover{ }the{ }original{ }equation
with{ }one{ }extra{ }integral{ }term.{ }At{ }every{ }step{ }the{ }division{ }is{ }legitimate
in{ }the{ }integral{ }ring{ }because
\begin{displaymath}
 \mathnormal{A}_{\mathrm{inf}} \cap \mathnormal{p}^{\mathnormal{n}}\mathnormal{W}(\mathbf{C}_{\mathnormal{p}}^{\flat}) = \mathnormal{p}^{\mathnormal{n}}\mathnormal{A}_{\mathrm{inf}}.
\end{displaymath}
The{ }same{ }minimum-valuation{ }argument{ }works{ }for{ }every{ }subsequent{ }digit.
This{ }proves{ }that{ }the{ }frame{ }is{ }in{ }the{ }positive{ }period{ }module{ }and{ }gives
a{ }full-rank{ }positive{ }lattice.{ }The{ }representation{ }therefore{ }has{ }finite
height.{ }In [\bref{12}, { }Proposition{ }II.1.4] the{ }action{ }on{ }the{ }fibre{ }is{ }allowed
to{ }be{ }a{ }scalar{ }cyclotomic{ }character:{ }the{ }required{ }condition{ }is
triviality{ }after{ }a{ }Tate{ }twist{ }of{ }that{ }fibre.{ }Here{ }the{ }twist{ }by{ }\begin{math}-\mathnormal{k}\end{math}
makes{ }the{ }action{ }\begin{math}\chi^{\mathnormal{k}}\end{math}{ }trivial.{ }Thus{ }the{ }criterion{ }gives
crystallinity{ }of{ }the{ }rational{ }extension,
so{ }the{ }integral{ }class{ }lies{ }in{ }\begin{math}\mathnormal{H}_{\mathnormal{f}}^{1}\end{math}.

\paragraph{Constructing and adding the classes.}
For{ }an{ }invariant{ }residue{ }\begin{math}\mathnormal{w} \in \mathnormal{W}_{\mathnormal{i}} \bmod XN_{\mathnormal{i},\mathnormal{c}}\end{math}{ }put
\begin{math}\mathnormal{q} = \mathnormal{d}_{\gamma} \mathnormal{w} \in XN_{\mathnormal{i},\mathnormal{c}}\end{math}{ }and{ }solve{ }\begin{math}\mathnormal{d}_{\gamma} \mathnormal{v} = \mathnormal{q}\end{math}{ }with{ }zero
constant{ }in{ }the{ }formal{ }frame.{ }Let{ }\begin{math}\tau(\mathnormal{q})\end{math}{ }represent{ }the{ }integral
residue{ }of{ }\begin{math}\mathnormal{p}^{\sigma}\varphi^{\mathnormal{j}}(\mathnormal{v})\end{math}{ }modulo{ }\begin{math}\mathnormal{J}_{\mathnormal{j}}\end{math}{ }on{ }the{ }transported
frame.{ }If{ }\begin{math}\mathnormal{q}\end{math}{ }changes{ }by{ }\begin{math}\mathnormal{X}^{\mathnormal{M}} \mathnormal{N}_{\mathnormal{i},\mathnormal{c}}\end{math},{ }the{ }formal{ }solution{ }changes
only{ }from{ }degree{ }\begin{math}\mathnormal{M}\end{math}{ }on.{ }Since{ }\begin{math}(\mathnormal{p}-1)\mathnormal{M}\geq3\mathnormal{g}\end{math},{ }those{ }terms{ }after
transport{ }are{ }zero{ }modulo{ }\begin{math}\mathnormal{J}_{\mathnormal{j}}\end{math}{ }over{ }the{ }rational{ }coefficients,
hence{ }also{ }integrally{ }by{ }saturation.{ }The{ }first{ }\begin{math}\mathnormal{j}\end{math}{ }steps{ }are{ }thin.
Consequently{ }\begin{math}\mathnormal{J}_{\mathnormal{j}}\end{math}{ }times{ }the{ }transported{ }span{ }is{ }contained{ }in
\begin{math}\mathnormal{X}^{\mathnormal{M}} \mathnormal{N}_{\mathnormal{i},\mathnormal{c}+\mathnormal{j}}\end{math}{ }by{ }the{ }height{ }tests.{ }Take{ }the{ }first{ }cochain
supported{ }at{ }\begin{math}\mathnormal{c}+\mathnormal{j}\end{math}{ }with{ }value
\begin{displaymath}
 \mathnormal{p}^{\sigma}\varphi^{\mathnormal{j}}(\mathnormal{w})-\tau(\mathnormal{q}).
\end{displaymath}
Its{ }\begin{math}\gamma\end{math}-difference{ }is{ }in{ }\begin{math}\mathcal{D}\end{math}{ }because{ }the{ }formal
differences{ }cancel{ }modulo{ }\begin{math}\mathnormal{J}_{\mathnormal{j}}\end{math}.{ }Its{ }denominators{ }are{ }confined
to{ }the{ }finitely{ }many{ }cyclotomic{ }divisors{ }on{ }the{ }two{ }arcs.
The{ }preceding{ }argument{ }supplies{ }a{ }finite{ }class{ }\begin{math}\mathcal{R}_{\mathnormal{c}}(\mathnormal{w})\end{math}.
Changing{ }the{ }integral{ }approximation{ }adds{ }only{ }a{ }coboundary.
If{ }\begin{math}\mathnormal{w} \in XN_{\mathnormal{i},\mathnormal{c}}\end{math}{ }take{ }\begin{math}\mathnormal{v} = \mathnormal{w}\end{math}{ }to{ }see{ }that{ }the{ }class{ }vanishes.
It{ }is{ }thus{ }a{ }functorial{ }linear{ }map{ }on{ }invariant{ }residues.

Represent{ }\begin{math}\xi \in \mathnormal{H}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{T}_{2})\end{math}{ }by{ }its{ }crystalline{ }extension{ }of
the{ }unit.{ }At{ }each{ }cut{ }\begin{math}\mathnormal{c}\end{math}{ }take{ }\begin{math}\mathnormal{x}_{\mathnormal{c}}\end{math}{ }mapping{ }to{ }\begin{math}\mathnormal{p}^{\mathnormal{r}_{0}}\end{math}{ }in{ }the
quotient{ }Wach{ }lattice.{ }Then{ }\begin{math}\mathnormal{q}_{\mathnormal{c}} = \mathnormal{d}_{\gamma} \mathnormal{x}_{\mathnormal{c}} \in XN_{2,\mathnormal{c}}\end{math}.
In{ }fact{ }the{ }difference{ }vanishes{ }at{ }the{ }origin{ }by{ }the{ }Wach
congruence.{ }After{ }division{ }by{ }\begin{math}\mathnormal{X}\end{math}{ }it{ }maps{ }to{ }zero,{ }so{ }belongs{ }to
the{ }integral{ }kernel.{ }Let
\begin{math}\mathnormal{R}_{\mathnormal{c}} = \mathnormal{p}^{\sigma}\varphi^{\mathnormal{j}} \mathnormal{x}_{\mathnormal{c}}-\tau(\mathnormal{q}_{\mathnormal{c}})\end{math}{ }at{ }\begin{math}\mathnormal{c}+\mathnormal{j}\end{math}.
This{ }lifts{ }\begin{math}\mathnormal{p}^{\mathnormal{r}_{0}+\sigma}\end{math}{ }and{ }its{ }cyclotomic{ }difference{ }is{ }in
\begin{math}\mathcal{D}\end{math}.{ }Propagate{ }it{ }by{ }Frobenius{ }up{ }to{ }the{ }next{ }shifted
cut.{ }The{ }differences{ }of{ }these{ }lifts{ }give{ }a{ }cocycle{ }representing
\begin{math}\mathnormal{p}^{\mathnormal{r}_{0}+\sigma}\xi\end{math}{ }with{ }second{ }cochain{ }in{ }\begin{math}\mathcal{D}\end{math}.

For{ }an{ }arc{ }from{ }\begin{math}\mathnormal{c}\end{math}{ }to{ }\begin{math}\mathnormal{d} = \mathnormal{c}+\mathnormal{a}\end{math},{ }put
\begin{math}\mathnormal{w}_{\mathnormal{d}} = \varphi^{\mathnormal{a}-\mathnormal{j}}\mathnormal{R}_{\mathnormal{c}}-\mathnormal{p}^{\sigma} \mathnormal{x}_{\mathnormal{d}}\end{math}.{ }It{ }has{ }zero{ }projection.
The{ }first{ }term{ }belongs{ }to{ }the{ }transported{ }span{ }at{ }\begin{math}\mathnormal{d}\end{math},{ }while
the{ }second{ }belongs{ }to{ }the{ }enlarged{ }arc{ }lattice{ }by{ }the{ }endpoint
height{ }tests.{ }Kernel{ }exactness{ }on{ }the{ }Frobenius{ }pullback{ }therefore
puts{ }\begin{math}\mathnormal{w}_{\mathnormal{d}}\end{math}{ }in{ }\begin{math}\mathnormal{W}_{2}\end{math}.{ }Moreover
\begin{math}\mathnormal{d}_{\gamma} \mathnormal{w}_{\mathnormal{d}} \equiv -\mathnormal{p}^{\sigma} \mathnormal{q}_{\mathnormal{d}} \bmod \mathnormal{X}^{\mathnormal{M}} \mathnormal{N}_{2,\mathnormal{d}}\end{math}.
The{ }first{ }difference{ }of{ }the{ }propagated{ }quotient{ }lifts{ }at{ }\begin{math}\mathnormal{d}+\mathnormal{j}\end{math}
is{ }\begin{math}\varphi^{\mathnormal{j}} \mathnormal{w}_{\mathnormal{d}}+\tau(\mathnormal{q}_{\mathnormal{d}})\end{math}.{ }Functoriality{ }and{ }linearity{ }of
\begin{math}\tau\end{math}{ }show{ }that{ }the{ }first{ }cochain{ }of{ }\begin{math}\mathcal{R}_{\mathnormal{d}}(\mathnormal{w}_{\mathnormal{d}})\end{math}{ }is
\begin{math}\mathnormal{p}^{\sigma}\end{math}{ }times{ }that{ }difference{ }modulo{ }\begin{math}\mathcal{D}\end{math}.{ }Uniqueness
of{ }the{ }second{ }cochain{ }in{ }\begin{math}\mathcal{D}\end{math}{ }proves
\begin{displaymath}
 \sum_{\mathnormal{d}}\mathcal{R}_{\mathnormal{d}}(\mathnormal{w}_{\mathnormal{d}}) = \mathnormal{p}^{\mathnormal{r}_{0}+2\sigma}\xi .
\end{displaymath}
The{ }residue{ }lift{ }proved{ }above{ }works{ }at{ }every{ }cut{ }with{ }the{ }same
factor,{ }which{ }gives{ }the{ }asserted{ }annihilation{ }with
\begin{math}\mathnormal{l} = 2\mathnormal{r}_{0}+4\sigma+2\mathnormal{A}_{0}+2\kappa_{\mathrm{arc}}\end{math}.

Finally{ }the{ }two{ }mixed-sign{ }inequalities{ }follow{ }from
\begin{math}\mathnormal{b}_{\mathnormal{u}},\mathnormal{b}_{\mathnormal{d}} \in[\mathnormal{b}_{*},\mathnormal{b}_{*}+\eta_{*}]\end{math}{ }and{ }the{ }separation{ }assumption.
For{ }\begin{math}2\mathnormal{A}_{0} < \mathnormal{b}_{\mathnormal{u}}\end{math}{ }the{ }terms{ }proportional{ }to{ }\begin{math}\mathnormal{h}\end{math}{ }in
\begin{math}4\sigma+2\mathnormal{r}_{0}\end{math}{ }sum{ }to{ }at{ }most{ }\begin{math}6hp/(\mathnormal{p}-1)^{3}\leq0.066\mathnormal{h}\end{math}.
The{ }other{ }terms{ }are{ }\begin{math}\mathnormal{O}((\mathnormal{g}+1)(\mathnormal{j}+1)+\log_{\mathnormal{p}}(2\mathnormal{h}))\end{math}{ }and{ }fit{ }the
remaining{ }margin{ }by{ }increasing{ }the{ }absolute{ }separation{ }constant.
There{ }is{ }no{ }such{ }condition{ }when{ }all{ }labels{ }are{ }thin.{ }In{ }the{ }general
exponent,{ }the{ }term{ }\begin{math}pM/(\mathnormal{p}^{\mathnormal{j}-1}(\mathnormal{p}-1)^{2})\end{math}{ }in{ }\begin{math}\sigma\end{math}{ }is
\begin{math}\mathnormal{O}(\mathnormal{h}/(\mathnormal{p}-1)^{\mathnormal{j}+1}+\mathnormal{g}+1)\end{math}.{ }Combining{ }the{ }estimates{ }proves
\begin{displaymath}
 \mathnormal{l} \ll \frac{\mathnormal{h}}{(\mathnormal{p}-1)^{\mathnormal{j}+1}}+(\mathnormal{g}_{*}+1)(\mathnormal{j}+1)+\log_{\mathnormal{p}}(2\mathnormal{h}).
\end{displaymath}
This{ }deduction{ }uses{ }the{ }integral{ }comparison{ }and{ }the{ }finite-height
criterion{ }in [\bref{12}] separately.{ }Exactness{ }on{ }rational{ }Wach{ }modules
alone{ }would{ }leave{ }the{ }residue{ }lifting{ }expense{ }undetermined.
\arithmeticsection{Simultaneous Kummer lifts and their exact local cost}

Two{ }choices{ }at{ }adjacent{ }cuts{ }enter{ }the{ }same{ }cup{ }product{ }in
the{ }filtered{ }cup-product{ }inclusions{ }and{ }backward{ }Frobenius{ }step{ }(D.65).{ }The{ }following{ }construction{ }proves{ }their{ }compatibility,
including{ }the{ }change{ }of{ }far{ }sign{ }and{ }the{ }estimate{ }in{ }terms{ }of{ }the
number{ }of{ }low{ }jumps.{ }The{ }local{ }hypotheses{ }are{ }the{ }jump{ }windows,{ }the{ }short-order{ }separation{ }of{ }Calculation~D.16.5{ }and{ }the
numerical{ }inequalities{ }fixed{ }in{ }Calculation{ }D.16.
Write{ }\begin{math}\mathnormal{K} = \mathnormal{E}_{\mathnormal{v}}\end{math},{ }\begin{math}[\mathnormal{K}:\mathbf{Q}_{\mathnormal{p}}] = ef_{\mathnormal{v}}\end{math},{ }\begin{math}\mathnormal{p} = \ell\end{math}{ }and{ }\begin{math}\mathnormal{O}\end{math}{ }for{ }the
coefficient{ }DVR.{ }Put{ }\begin{math}\mathnormal{T} = \mathnormal{Y}\end{math}{ }for{ }an{ }arbitrary{ }member{ }of{ }the{ }crystalline
class,{ }\begin{math}\mathnormal{S} = \mathnormal{L}^{\dagger}\end{math}{ }for{ }the{ }tested{ }dual{ }block{ }and
\begin{math}\mathnormal{R} =\operatorname{rank}_{\mathnormal{O}} \mathnormal{S}\end{math}.{ }Denote{ }the{ }power{ }series{ }ring{ }by
\begin{math}\mathfrak{S}\end{math}.{ }We{ }prove{ }the{ }following{ }bounds{ }on{ }\begin{math}\mathnormal{Z}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{S})/\mathcal{H}(\mathnormal{S})\end{math}.

\begin{itemize}
\item For \begin{math}\mathnormal{p} \mid \mathnormal{N}_{1}\mathnormal{d}\end{math} a common annihilator is
\begin{math}\mathnormal{p}^{816(\mathnormal{J}+1)\mathnormal{k}}\end{math},{ }with{ }\begin{math}\mathnormal{J} = \lfloor\log_{\mathnormal{p}} \mathnormal{H}^{3}\rfloor\end{math}{ }and
\begin{math}\mathnormal{k} = \lfloor2\lambda/\mathnormal{Q}_{*}\rfloor\end{math},{ }\begin{math}\lambda = \mathnormal{v}_{\mathnormal{p}}(\mathnormal{A}_{\mathrm{crys}})\end{math}.
\item For \begin{math}\mathnormal{p} > \mathnormal{Q}_{*}\end{math} and \begin{math}\lambda \geq \mathnormal{H}^{3}\end{math} a common annihilator is
\begin{math}\mathnormal{p}^{51\kappa_{*}}\end{math},{ }with{ }\begin{math}\kappa_{*}\end{math}{ }specified{ }below.
\item For \begin{math}\mathnormal{p} > \mathnormal{Q}_{*}\end{math} and \begin{math}\lambda < \mathnormal{H}^{3}\end{math} the quotient vanishes for the Tate
block{ }and{ }for{ }the{ }row{ }if{ }\begin{math}\lambda < \mathnormal{H}/5\end{math}.{ }In{ }the{ }other{ }row{ }case{ }its
normalized{ }length{ }is{ }at{ }most{ }\begin{math}11\mathnormal{f}_{\mathnormal{v}}((2\lambda+3)\mu+(\mathnormal{W}+1)\mathnormal{R})\end{math}.
\end{itemize}
These{ }bounds{ }are{ }uniform{ }in{ }the{ }rank{ }of{ }\begin{math}\mathnormal{Y}\end{math}{ }and{ }the{ }precision{ }\begin{math}\mathnormal{M}\end{math}.
The{ }small{ }unramified{ }calculation{ }using{ }Wach{ }modules{ }is{ }separate.
The{ }large-prime{ }branches{ }are{ }unramified:{ }the{ }prime{ }divisors{ }of
\begin{math}\mathnormal{N}_{1}\mathnormal{d}\end{math}{ }belong{ }to{ }\begin{math}\{2,3,5,7,\mathnormal{d}\}\end{math},{ }while{ }\begin{math}\mathnormal{d}\end{math}{ }is{ }fixed{ }and
\begin{math}\mathnormal{Q}_{*}\end{math}{ }tends{ }to{ }infinity.{ }Thus{ }\begin{math}\mathnormal{p} > \mathnormal{Q}_{*}\end{math}{ }implies{ }\begin{math}\mathnormal{e} = 1\end{math}{ }once{ }the
allowed{ }square{ }threshold{ }is{ }increased.

\arithmeticsubsection{Which integral comparison is needed}

Use{ }\begin{math}\mathfrak{S} = \Lambda[[\mathnormal{z}]]\end{math},{ }\begin{math}\Lambda = \mathnormal{W}(\mathbf{F}_{\mathnormal{p}^{\mathnormal{f}_{\mathnormal{v}}}})\end{math},
\begin{math}\mathnormal{z} = [\pi^{\flat}]\end{math}{ }in{ }\begin{math}\mathcal{A} = \mathnormal{W}(\mathcal{O}_{\mathbf{C}_{\mathnormal{p}}^{\flat}})\end{math},
with{ }\begin{math}\pi = -\mathnormal{p}\end{math}{ }when{ }\begin{math}\mathnormal{e} = 1\end{math}.{ }Put{ }\begin{math}\mathnormal{E} = \mathnormal{p}+\mathnormal{z}^{\mathnormal{e}}\mathnormal{u}(\mathnormal{z})\end{math}{ }for{ }the{ }unit
normalization{ }of{ }the{ }Eisenstein{ }polynomial,{ }\begin{math}\mathnormal{E}_{\mathnormal{a}} = \varphi^{\mathnormal{a}} \mathnormal{E}\end{math},
\begin{math}\tau = \varphi^{-1}([\epsilon]-1)\end{math},{ }\begin{math}\Delta = \mathnormal{z}\tau\end{math}.{ }A{ }localized
module{ }allows{ }inverses{ }of{ }finitely{ }many{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}.{ }The{ }order{ }at{ }\begin{math}\mathnormal{a}\end{math}{ }is
de{ }Rham{ }order{ }under{ }\begin{math}\iota_{\mathnormal{a}}\end{math}{ }through{ }\begin{math}\varphi^{-\mathnormal{a}}\end{math},{ }with{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}
of{ }order{ }one{ }and{ }\begin{math}\mathnormal{p},\Delta\end{math}{ }of{ }order{ }zero.

For{ }a{ }finite{ }cocycle{ }on{ }a{ }crystalline{ }lattice{ }use{ }the{ }extension{ }with
trivial{ }quotient.{ }It{ }is{ }crystalline{ }by [\bref{18}, { }remark{ }following{ }(3.7.4)].
Indeed{ }the{ }class{ }splits{ }after{ }extension{ }to{ }\begin{math}\mathnormal{B}_{\mathrm{cris}}\end{math},{ }and{ }the
argument{ }on{ }a{ }finite{ }basis{ }works{ }for{ }the{ }universal{ }parameter{ }lattice
\begin{math}\mathnormal{Z}_{\mathnormal{f}}^{1}\end{math}.{ }The{ }third{ }extension{ }uses{ }the{ }divided{ }coboundary{ }of{ }an{ }integral
lift{ }\begin{math}\psi\end{math}{ }of{ }the{ }pairing{ }modulo{ }\begin{math}\mathnormal{p}^{\mathnormal{M}}\end{math}.{ }Its{ }map{ }against{ }\begin{math}\mathnormal{T}\otimes_{\mathnormal{O}} \mathnormal{S}\end{math}
is{ }\begin{math}\mathnormal{p}^{\mathnormal{M}} \mathnormal{d}+\mathnormal{c}\psi\end{math}{ }at{ }the{ }vector{ }\begin{math}(\mathnormal{d},\mathnormal{c})\end{math}.{ }It{ }is{ }equivariant{ }since
\begin{math}\mathnormal{p}^{\mathnormal{M}} \mathnormal{c}_{3}(\mathnormal{g}) = \mathnormal{g}\psi-\psi\end{math}.{ }The{ }third{ }jumps{ }are{ }\begin{math}-\mathnormal{u}-\mathnormal{v}-1\end{math}{ }on{ }the{ }kernel
and{ }zero{ }on{ }the{ }parameter.{ }Opposite{ }far{ }signs{ }put{ }sums{ }of{ }two{ }low,
two{ }far,{ }or{ }one{ }of{ }each{ }within{ }\begin{math}2\mathnormal{W}_{0}\end{math},{ }\begin{math}\mathnormal{W}\end{math},{ }\begin{math}\mathnormal{W}_{0}+\mathnormal{W}\end{math}{ }of
\begin{math}0,0,\pm\beta_{\mathnormal{i}}\end{math},{ }respectively.{ }Here{ }\begin{math}\mathnormal{W}_{0}\end{math}{ }is{ }the{ }low{ }half-width.
This{ }establishes{ }this{ }kernel-jump{ }bound{ }after{ }translation{ }by{ }\begin{math}-1\end{math}.

Let{ }\begin{math}\mathnormal{M}_{\mathnormal{U}}\end{math}{ }be{ }the{ }covariant{ }Kisin{ }evaluation{ }of{ }a{ }crystalline{ }lattice
\begin{math}\mathnormal{U}\end{math}{ }and{ }\begin{math}\mathnormal{P}_{\mathnormal{U}} = \mathcal{A}\otimes_{\mathfrak{S}}\mathnormal{M}_{\mathnormal{U}}\end{math}.
Bhatt-Scholze [\bref{15}, { }Theorems{ }5.2, { }5.6, { }7.9{ }and{ }Remark{ }7.11] identify
the{ }realization{ }with{ }\begin{math}\mathnormal{U}\end{math}{ }on{ }the{ }Kummer{ }tower.{ }The{ }prism{ }with{ }projection
\begin{math}\theta\varphi^{-1}\end{math}{ }is{ }obtained{ }from{ }the{ }one{ }with{ }projection{ }\begin{math}\theta\end{math}
via{ }\begin{math}\varphi\end{math}.{ }Accordingly [\bref{16}, { }Lemma{ }4.26] inverts{ }\begin{math}\tau\end{math}{ }in{ }the
latter{ }coordinates,{ }and [\bref{15}, { }Proposition{ }5.3{ }and{ }Remark{ }5.4] put
the{ }constant{ }de{ }Rham{ }lattice{ }on{ }the{ }Frobenius{ }pullback.{ }In{ }particular
\begin{displaymath}
 \mathnormal{P}_{\mathnormal{U}}[1/\tau] = \mathcal{A}[1/\tau] \otimes \mathnormal{U},\qquad
 \mathnormal{B}_{\mathrm{dR}}^{+}\otimes_{\mathcal{A}}\varphi \mathnormal{P}_{\mathnormal{U}}
   = \mathnormal{B}_{\mathrm{dR}}^{+}\otimes_{\mathnormal{K}} \mathnormal{D}_{\mathrm{dR}}(\mathnormal{U}[1/\mathnormal{p}]).
\end{displaymath}
On{ }the{ }Tate{ }line{ }the{ }candidate{ }generator{ }\begin{math}\tau^{-1}\mathnormal{e}_{1}\end{math}{ }has{ }Frobenius
ratio{ }\begin{math}\tau/\varphi\tau\end{math}{ }and{ }gives{ }the{ }required{ }pair{ }of{ }lattices,
since{ }\begin{math}\varphi\tau = [\epsilon]-1\end{math}{ }differs{ }from{ }Fontaine's{ }\begin{math}\mathnormal{t}\end{math}{ }by{ }a
de{ }Rham{ }unit.{ }Full{ }faithfulness{ }in [\bref{15}, { }Theorem{ }5.2] identifies{ }this
generator{ }up{ }to{ }an{ }\begin{math}\mathcal{A}\end{math}-unit.{ }Thus{ }order{ }one{ }on{ }every{ }divisor
for{ }a{ }localized{ }Tate{ }vector{ }implies{ }integrality{ }after{ }multiplication
by{ }\begin{math}\tau\end{math}.

Exactness{ }at{ }the{ }middle{ }term{ }is [\bref{29}, { }Proposition{ }3.4],{ }applied{ }to
free{ }finite-height{ }realizations{ }on{ }the{ }tower.{ }Base{ }change{ }to{ }\begin{math}\mathcal{A}\end{math}
is{ }flat{ }by [\bref{33}, { }Proposition{ }2.2.14] with{ }coefficient{ }algebra
\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}.{ }This{ }identifies{ }kernels{ }even{ }after{ }localization.
The{ }stronger{ }surjectivity{ }in [\bref{29}, { }Theorem{ }3.14{ }and{ }Remark{ }3.15(1)]
will{ }only{ }be{ }used{ }with{ }quotient{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}{ }and{ }jumps{ }\begin{math}\leq0\end{math},
since [\bref{29}] assigns{ }weight{ }\begin{math}+1\end{math}{ }to{ }the{ }cyclotomic{ }character.{ }Both
results{ }are{ }in{ }version{ }3{ }of{ }21{ }October{ }2026.
Bartlett [\bref{10}, { }Theorem{ }2.1.12] uses{ }the{ }opposite{ }convention{ }and{ }gives
\begin{math}(\mathnormal{g}-1)\mathnormal{M}_{\mathnormal{U}} \subset \Delta \mathnormal{P}_{\mathnormal{U}}\end{math}{ }for{ }jumps{ }\begin{math}\geq0\end{math},{ }including{ }\begin{math}\mathnormal{p} = 2\end{math}.
For{ }general{ }jumps{ }tensor{ }by{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}(-\mathnormal{m})\end{math}{ }to{ }enter{ }this{ }range.
On{ }its{ }generator{ }the{ }action{ }is{ }\begin{math}1 \bmod \Delta\end{math},{ }a{ }unit.{ }Subtracting
this{ }discrepancy{ }from{ }the{ }estimate{ }for{ }the{ }tensor{ }and{ }cancelling
the{ }unit{ }gives{ }the{ }same{ }inclusion{ }for{ }\begin{math}\mathnormal{U}\end{math}.{ }As
\begin{math}gE_{\mathnormal{a}}/\mathnormal{E}_{\mathnormal{a}}\equiv1 \bmod \Delta\end{math},{ }the{ }normalized{ }difference
\begin{math}(gx-\mathnormal{x})/\Delta\end{math}{ }of{ }a{ }localized{ }point{ }over{ }a{ }constant{ }lies{ }in{ }the
ambient{ }localized{ }kernel.

A{ }letter{ }\begin{math}\mathnormal{i}\end{math}{ }is{ }an{ }eigenvalue{ }of{ }the{ }coefficient{ }Teichm\"uller{ }root
of{ }order{ }\begin{math}\mathnormal{p}^{\mathnormal{f}_{\mathnormal{v}}}-1\end{math}.{ }Its{ }projector{ }is{ }integral{ }by{ }the{ }unit{ }differences
of{ }distinct{ }eigenvalues,{ }and{ }lies{ }over{ }\begin{math}\Lambda\end{math}.{ }Galois{ }fixes{ }these
projectors{ }while{ }\begin{math}\varphi\end{math}{ }sends{ }\begin{math}\mathnormal{i}\end{math}{ }to{ }\begin{math}\sigma \mathnormal{i} = \mathnormal{i}^{\mathnormal{p}}\end{math}.{ }This{ }works
on{ }a{ }fiber{ }with{ }several{ }coefficient{ }embeddings.{ }Test{ }a{ }form{ }of{ }type
\begin{math}\mathnormal{u}\end{math}{ }in{ }filtration{ }\begin{math}-\mathnormal{u}\end{math}{ }of{ }the{ }invariant{ }dual{ }at{ }\begin{math}\sigma^{-\mathnormal{a}}\mathnormal{i}\end{math}.
An{ }adapted{ }basis{ }reads{ }order{ }\begin{math}0\end{math}{ }on{ }the{ }constant{ }lattice{ }and{ }\begin{math}-\mathnormal{u}\end{math}{ }on
the{ }representation{ }lattice.{ }The{ }standard{ }profile{ }at{ }Frobenius{ }level
\begin{math}\mathnormal{j}\end{math}{ }is{ }therefore
\begin{displaymath}
 \mathrm{st}_{\mathnormal{j}}(\mathnormal{a},\mathnormal{u}) =\begin{cases}0&\mathnormal{a} < \mathnormal{j},\\-\mathnormal{u}&\mathnormal{a} \geq \mathnormal{j}.\end{cases}
\end{displaymath}
Apply{ }\begin{math}\varphi^{-\mathnormal{a}}\end{math}{ }to{ }\begin{math}\varphi^{\mathnormal{j}} \mathnormal{P}_{\mathnormal{U}}\end{math}{ }and{ }use{ }the{ }two{ }comparisons.
All{ }intervening{ }divisors{ }past{ }the{ }first{ }are{ }units{ }at{ }\begin{math}\theta\end{math}.
Conversely,{ }in{ }the{ }\begin{math}\varphi^{\mathnormal{j}}\end{math}{ }frame{ }the{ }tests{ }clear{ }each{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}
denominator{ }by{ }repeated{ }division{ }in{ }\begin{math}\ker(\theta\varphi^{-\mathnormal{a}}) = (\mathnormal{E}_{\mathnormal{a}})\end{math}.
Distinct{ }prime{ }elements{ }cancel{ }simultaneously.{ }For{ }a{ }point{ }in{ }the
localized{ }\begin{math}\mathfrak{S}\end{math}-module{ }the{ }coefficient{ }retraction{ }following
(D.64){ }gives{ }the{ }same{ }conclusion{ }over{ }\begin{math}\mathfrak{S}\end{math}.{ }Strictness{ }of
the{ }rational{ }filtration{ }extends{ }a{ }kernel{ }form{ }to{ }an{ }extension{ }form{ }of
the{ }same{ }type.

\arithmeticsubsection{Simultaneous depth conditions}

Write{ }\begin{math}\mathnormal{o}(\mathnormal{a},\mathnormal{u})\end{math}{ }for{ }a{ }lower{ }bound{ }on{ }the{ }orders{ }of{ }the{ }values{ }of
all{ }forms{ }of{ }type{ }\begin{math}\mathnormal{u}\end{math}{ }and{ }\begin{math}\mathnormal{D}(\mathnormal{a},\mathnormal{u})\end{math}{ }for{ }the{ }bound{ }on{ }their{ }values{ }on
all{ }\begin{math}gx-\mathnormal{x}\end{math}.{ }Let{ }\begin{math}\mathcal{R}\end{math}{ }be{ }the{ }coefficient{ }retraction{ }onto{ }the
localized{ }Kisin{ }evaluation.{ }We{ }use{ }the{ }finite{ }jets{ }of{ }(D.64){ }twice.
After{ }subtracting{ }a{ }constant{ }in{ }\begin{math}\mathnormal{K}_{\mathnormal{a}} = \mathnormal{K}(\pi_{\mathnormal{a}})\end{math}{ }and{ }dividing{ }by{ }the
tested{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}{ }power,{ }an{ }integral{ }form{ }value{ }has{ }residue{ }in{ }\begin{math}\mathnormal{K}_{\mathnormal{a}}\end{math}.
Also{ }\begin{math}\mathcal{R}\end{math}{ }preserves{ }any{ }asserted{ }order{ }after{ }subtraction
of{ }this{ }same{ }constant,{ }by{ }the{ }affine{ }projection{ }argument{ }following
(D.64).{ }Its{ }divisibility{ }step{ }uses
\begin{math}\mathcal{A}[1/\mathnormal{p}] \cap \mathnormal{E}_{\mathnormal{a}}^{\mathnormal{n}}\mathnormal{B}_{{\mathrm{dR}},\mathnormal{a}}^{+}
= \mathnormal{E}_{\mathnormal{a}}^{\mathnormal{n}}\mathcal{A}[1/\mathnormal{p}]\end{math}{ }for{ }\begin{math}\mathnormal{n}\geq0\end{math},{ }obtained{ }by{ }repeated{ }division
in{ }\begin{math}\ker\theta_{\mathnormal{a}} = (\mathnormal{E}_{\mathnormal{a}})\end{math}.{ }The{ }finite{ }jets{ }lie{ }in{ }the{ }completion
of{ }\begin{math}\mathfrak{S}[1/\mathnormal{p}]\end{math}{ }at{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}{ }in{ }the{ }original{ }frame.{ }Temporary
\begin{math}\mathnormal{p}\end{math}-denominators{ }in{ }their{ }expressions{ }are{ }cancelled{ }after{ }projection;
they{ }impose{ }no{ }parameter{ }cost.{ }The{ }same{ }\begin{math}\mathfrak{S}\end{math}-linear
retraction{ }therefore{ }works{ }at{ }all{ }levels{ }without{ }commuting{ }with{ }Galois.

Write{ }\begin{math}\mathnormal{d}_{\mathnormal{K}} = 0\end{math}{ }for{ }\begin{math}\mathnormal{e} = 1\end{math}{ }and{ }\begin{math}\mathnormal{d}_{\mathnormal{K}} = \mathnormal{v}_{\mathnormal{p}}(\mathnormal{e})+1\end{math}{ }otherwise,{ }and
\begin{math}\nu(\mathnormal{n}) = \mathnormal{v}_{\mathnormal{p}}(\mathnormal{n})\end{math}{ }for{ }\begin{math}\mathnormal{n}\neq0\end{math},{ }\begin{math}\nu(0) = 0\end{math}.{ }One{ }additive{ }operation
raises{ }invariance{ }modulo{ }\begin{math}\mathnormal{t}^{\mathnormal{n}}\end{math}{ }to{ }invariance{ }modulo{ }\begin{math}\mathnormal{t}^{\mathnormal{n}+1}\end{math}{ }on
every{ }applicable{ }form{ }at{ }\begin{math}\mathnormal{a}\end{math},{ }at{ }parameter{ }cost
\begin{math}\mathnormal{c}(\mathnormal{a},\mathnormal{n}) = \nu(\mathnormal{n})+\mathnormal{d}_{\mathnormal{K}}+3\mathnormal{a}\end{math}.{ }Indeed{ }take{ }\begin{math}gz = [\epsilon]^{\mathnormal{p}^{\mathnormal{a}}}\mathnormal{z}\end{math},
available{ }by{ }transitivity{ }for{ }\begin{math}\mathnormal{X}^{\mathnormal{p}^{\mathnormal{j}}}-\pi\end{math}{ }and{ }compactness.{ }This
element{ }fixes{ }\begin{math}\mathnormal{K}_{\mathnormal{a}}\end{math}.{ }For{ }\begin{math}\mathnormal{n}\neq0\end{math}{ }set{ }\begin{math}\omega = gE_{\mathnormal{a}}/\mathnormal{E}_{\mathnormal{a}}\end{math},
\begin{math}\mathnormal{X}_{\mathnormal{n}} = (\omega^{\mathnormal{n}}-1)/\Delta\end{math}.{ }Direct{ }differentiation{ }at{ }\begin{math}\pi\end{math}{ }gives
\begin{displaymath}
 \mathnormal{v}_{\mathnormal{p}}(\theta_{\mathnormal{a}} \mathnormal{X}_{\mathnormal{n}}) = \mathnormal{v}_{\mathnormal{p}}(\mathnormal{n})+\mathnormal{a}+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{E}'(\pi))+
 (1-\mathnormal{p}^{-\mathnormal{a}})\left(\frac{1}{\mathnormal{e}}+\frac{1}{\mathnormal{p}-1}\right) \leq \mathnormal{c}(\mathnormal{a},\mathnormal{n}).
\end{displaymath}
Here{ }\begin{math}\theta_{\mathnormal{a}} = \theta\varphi^{-\mathnormal{a}}\end{math}.{ }In{ }fact{ }\begin{math}(gz-\mathnormal{z})/\mathnormal{E}\end{math}{ }at{ }\begin{math}\theta\end{math}
is{ }\begin{math}\mathnormal{p}^{\mathnormal{a}}\theta(\Delta)\end{math}{ }times{ }a{ }unit.{ }The{ }distinct{ }fractional{ }parts
of{ }the{ }nonzero{ }derivative{ }terms{ }of{ }the{ }Eisenstein{ }polynomial{ }bound
the{ }derivative{ }valuation{ }by{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{e})+(\mathnormal{e}-1)/\mathnormal{e}\end{math}.{ }The{ }initial{ }difference
has{ }valuation{ }strictly{ }greater{ }than{ }\begin{math}1/(\mathnormal{p}-1)\end{math},{ }so{ }taking{ }the{ }\begin{math}\mathnormal{n}\end{math}th
power{ }adds{ }exactly{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{n})\end{math}{ }even{ }at{ }\begin{math}2\end{math}.{ }Choose{ }\begin{math}\alpha \in \mathcal{A}\end{math}
lifting{ }\begin{math}\mathnormal{p}^{\mathnormal{c}(\mathnormal{a},\mathnormal{n})}/\theta_{\mathnormal{a}} \mathnormal{X}_{\mathnormal{n}}\end{math}.{ }Use
\begin{displaymath}
 \mathnormal{J}_{\mathnormal{a},\mathnormal{n}}\mathnormal{x} = \mathcal{R}\big(\mathnormal{p}^{\mathnormal{c}(\mathnormal{a},\mathnormal{n})}\mathnormal{x}-\alpha(gx-\mathnormal{x})/\Delta\big).
\end{displaymath}
By{ }Tate [\bref{89}, { }\S3.3, { }Theorems{ }1-2] the{ }invariants{ }of{ }\begin{math}\mathbf{C}_{\mathnormal{p}}(\mathnormal{j})\end{math}
are{ }zero{ }for{ }\begin{math}\mathnormal{j}\neq0\end{math}{ }and{ }\begin{math}\mathnormal{K}\end{math}{ }for{ }\begin{math}\mathnormal{j} = 0\end{math}.{ }For{ }nonzero{ }twists{ }one{ }can
first{ }pass{ }to{ }a{ }finite{ }layer{ }where{ }the{ }cyclotomic{ }tower{ }is{ }totally
ramified{ }with{ }group{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}.{ }Removing{ }successive{ }leading{ }terms
of{ }a{ }representative{ }of{ }finite{ }pole{ }order{ }shows{ }that{ }an{ }invariant{ }class
modulo{ }\begin{math}\mathnormal{t}^{\mathnormal{n}}\end{math}{ }is{ }represented{ }by{ }a{ }constant{ }in{ }\begin{math}\mathnormal{K}\end{math}:{ }negative{ }leading
degrees{ }vanish,{ }degree{ }zero{ }has{ }residue{ }in{ }\begin{math}\mathnormal{K}\end{math},{ }and{ }after{ }subtracting
that{ }constant{ }all{ }positive{ }degrees{ }below{ }\begin{math}\mathnormal{n}\end{math}{ }vanish.{ }For{ }\begin{math}\mathnormal{n}\leq0\end{math}
the{ }invariant{ }class{ }is{ }zero,{ }so{ }the{ }constant{ }may{ }be{ }taken{ }to{ }be{ }zero.
Write{ }the{ }value{ }as
\begin{math}\mathnormal{C}+\mathnormal{y}\end{math}{ }with{ }\begin{math}\mathnormal{y} \in \mathnormal{t}^{\mathnormal{n}} \mathnormal{B}_{\mathrm{dR}}^{+}\end{math}.{ }The{ }residue{ }of
\begin{math}\mathnormal{y}/\iota_{\mathnormal{a}}(\mathnormal{E}_{\mathnormal{a}})^{\mathnormal{n}}\end{math}{ }is{ }fixed{ }by{ }\begin{math}\mathnormal{g}\end{math},{ }so
\begin{math}gy-\iota_{\mathnormal{a}}(\omega)^{\mathnormal{n}} \mathnormal{y}\end{math}{ }has{ }order{ }at{ }least{ }\begin{math}\mathnormal{n}+1\end{math}.{ }The{ }correction
cancels{ }the{ }degree{ }\begin{math}\mathnormal{n}\end{math}{ }term{ }simultaneously{ }for{ }all{ }such{ }forms.

For{ }\begin{math}\mathnormal{n} = 0\end{math}{ }use{ }\begin{math}\mathcal{R}\sum_{\mathnormal{j} = 0}^{\mathnormal{p}^{\mathnormal{d}_{\mathnormal{K}}+3\mathnormal{a}}-1}\mathnormal{g}_{\mathnormal{j}} \mathnormal{x}\end{math}{ }with
\begin{math}\mathnormal{g}_{\mathnormal{j}}\mathnormal{z} = [\epsilon]^{\mathnormal{j}} \mathnormal{z}\end{math}.{ }Integrality{ }follows{ }from{ }invariance{ }modulo
\begin{math}\mathnormal{t}^{0}\end{math}.{ }On{ }the{ }residue{ }the{ }sum{ }annihilates{ }every{ }\begin{math}\pi_{\mathnormal{a}}^{\mathnormal{h}}\end{math},{ }\begin{math}0 < \mathnormal{h} < \mathnormal{p}^{\mathnormal{a}}\end{math},
by{ }a{ }geometric{ }sum.{ }Thus{ }only{ }a{ }\begin{math}\mathnormal{K}\end{math}-constant{ }survives.{ }In{ }both{ }cases
the{ }difference{ }between{ }the{ }operator{ }and{ }the{ }indicated{ }scalar
multiplication{ }is{ }a{ }kernel{ }vector{ }satisfying{ }all{ }old{ }orders{ }and{ }all
old{ }depth{ }bounds{ }as{ }\emph{orders}.{ }Before{ }retraction{ }it{ }is{ }a{ }sum{ }of
integral{ }multiples{ }of{ }normalized{ }Galois{ }differences{ }and{ }\begin{math}\Delta\end{math}
has{ }order{ }zero.{ }The{ }order{ }submodule{ }is{ }Galois{ }stable,{ }so{ }after
retraction{ }its{ }elements{ }have{ }those{ }same{ }bounds{ }on{ }their{ }differences.
The{ }coefficients{ }of{ }an{ }operator{ }depend{ }on{ }its{ }integer{ }step,{ }not{ }on
the{ }point{ }to{ }which{ }it{ }is{ }applied.{ }Even{ }for{ }a{ }point{ }not{ }satisfying
the{ }step's{ }improvement{ }threshold,{ }the{ }difference{ }from{ }scalar
multiplication{ }preserves{ }that{ }point's{ }old{ }orders{ }and{ }depths{ }in{ }this
way.{ }This{ }permits{ }iteration{ }over{ }unrelated{ }levels{ }and{ }application
of{ }the{ }same{ }additive{ }operator{ }to{ }several{ }related{ }points.

For{ }target{ }\begin{math}\mathnormal{D}'\geq \mathnormal{D}\end{math},{ }at{ }each{ }\begin{math}\mathnormal{a}\end{math}{ }take{ }the{ }union{ }over{ }jumps{ }of{ }the
integers{ }in{ }\begin{math}[\mathnormal{D}(\mathnormal{a},\mathnormal{u}),\mathnormal{D}'(\mathnormal{a},\mathnormal{u}))\end{math}{ }and{ }apply{ }those{ }steps{ }in{ }increasing
order.{ }Each{ }pair{ }\begin{math}(\mathnormal{a},\mathnormal{n})\end{math}{ }is{ }charged{ }once.{ }The{ }resulting{ }order{ }for{ }an
original{ }bound{ }\begin{math}\mathnormal{o}\end{math}{ }is{ }at{ }least
\[
 \NumberedFormula{\begin{cases}
 \max(\mathnormal{o},\mathnormal{D}')&\mathnormal{o} > 0,\\
 \max(\mathnormal{o},\min(0,\mathnormal{D}'))&\mathnormal{o}\leq0 .
 \end{cases}}                                                   \tag{D.67}
\]
A{ }congruence{ }to{ }a{ }constant{ }to{ }positive{ }depth{ }has{ }zero{ }constant{ }if
the{ }value{ }already{ }has{ }positive{ }order.{ }The{ }sum{ }of{ }\begin{math}\nu(\mathnormal{n})\end{math}{ }over{ }an
interval{ }of{ }length{ }\begin{math}\mathnormal{L}\end{math}{ }inside{ }\begin{math}[-\mathnormal{D}_{0},\mathnormal{D}_{0}]\end{math}{ }is{ }at{ }most
\begin{math}\mathnormal{L}/(\mathnormal{p}-1)+\lfloor\log_{\mathnormal{p}}\mathnormal{D}_{0}\rfloor\end{math},{ }by{ }counting{ }multiples{ }of{ }powers
of{ }\begin{math}\mathnormal{p}\end{math}{ }with{ }zero{ }omitted.

\arithmeticsubsection{Universal parameter multipliers}

Let{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}(\mathnormal{i})\end{math}{ }be{ }the{ }ideal{ }in{ }\begin{math}\mathcal{A}\end{math}{ }of{ }scalars{ }lifting{ }every
constant{ }parameter{ }generator{ }in{ }letter{ }\begin{math}\mathnormal{i}\end{math}{ }at{ }standard{ }profile
\begin{math}\mathrm{st}_{\mathnormal{j}}\end{math},{ }and{ }set{ }\begin{math}\mathnormal{J}_{\mathnormal{j}}(\mathnormal{i};\mathnormal{r}) = \mathnormal{I}_{\mathnormal{j}}(\mathnormal{i})+(\mathnormal{r})\end{math}.{ }Thus{ }\begin{math}\mathnormal{I}_{\mathnormal{j}}(\mathnormal{i})\end{math}
annihilates{ }the{ }cokernel{ }on{ }the{ }constant{ }generators.{ }If
\begin{math}\mathnormal{f} \in \mathnormal{J}_{\mathnormal{j}}(\mathnormal{i};\mathnormal{r}) \cap \mathfrak{S}\end{math},{ }one{ }common{ }scalar{ }\begin{math}\mathnormal{b} \in \mathcal{A}\end{math}
satisfies{ }\begin{math}\mathnormal{f}-rb \in \mathnormal{I}_{\mathnormal{j}}(\mathnormal{i})\end{math}.{ }Choose{ }lifts{ }on{ }a{ }finite{ }parameter
basis{ }and{ }apply{ }\begin{math}\mathcal{R}\end{math}.{ }Its{ }commutation{ }with{ }the{ }quotient{ }map
gives{ }lifts{ }of{ }\begin{math}(\mathnormal{f}-rb_{0})\mathnormal{c}_{\mathnormal{i}}\end{math}{ }for{ }every{ }basis{ }vector,{ }with{ }the
same{ }witness{ }\begin{math}\mathnormal{b}_{0} \in \mathfrak{S}\end{math},{ }the{ }scalar{ }projection{ }of{ }\begin{math}\mathnormal{b}\end{math}.
This{ }also{ }works{ }for{ }standard{ }quotient{ }vectors{ }over{ }\begin{math}\mathfrak{S}\end{math},{ }since{ }their{ }ambient
letter{ }is{ }generated{ }by{ }the{ }\begin{math}\mathnormal{c}_{\mathnormal{i}}\end{math}.{ }The{ }automorphism{ }\begin{math}\varphi\end{math}{ }of
\begin{math}\mathcal{A}\end{math}{ }fixes{ }a{ }power{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }and{ }gives
\begin{math}\varphi \mathnormal{J}_{0}(\mathnormal{i};\mathnormal{r}) = \mathnormal{J}_{1}(\sigma \mathnormal{i};\mathnormal{r})\end{math}{ }for{ }\begin{math}\mathnormal{r} = 0\end{math}{ }or{ }a{ }power{ }of{ }\begin{math}\mathnormal{p}\end{math}.

Here{ }is{ }the{ }divided-difference{ }closure{ }including{ }the{ }modulus.
Take{ }\begin{math}gz = [\epsilon]\mathnormal{z}\end{math}{ }and{ }write{ }\begin{math}\gamma = [\epsilon]\end{math}.{ }Since
\begin{math}\gamma-1\end{math}{ }is{ }a{ }unit{ }times{ }\begin{math}\tau \mathnormal{E}\end{math},{ }one{ }has
\begin{math}gz-\mathnormal{z} \in \Delta \mathnormal{E}\mathcal{A}\end{math}{ }and
\begin{math}(gb-\mathnormal{b})/(\Delta \mathnormal{E}) \in \mathcal{A}\end{math}{ }for{ }every{ }\begin{math}\mathnormal{b} \in \mathfrak{S}\end{math}.
For{ }\begin{math}\mathnormal{f} \in \mathnormal{J}_{1}(\mathnormal{i};\mathnormal{r}) \cap \mathfrak{S}\end{math},{ }let{ }\begin{math}\mathnormal{x}\end{math}{ }be{ }one{ }of{ }the
localized{ }level-one{ }lifts{ }of{ }\begin{math}(\mathnormal{f}-rb)\mathnormal{c}_{\mathnormal{i}}\end{math}{ }with{ }the{ }common{ }witness
just{ }obtained.{ }Its{ }integral{ }level-zero{ }residues{ }are{ }in{ }\begin{math}\mathnormal{K}\end{math},{ }so
\begin{math}(gx-\mathnormal{x})/(\Delta \mathnormal{E})\end{math}{ }retains{ }\begin{math}\mathrm{st}_{1}\end{math}{ }and{ }projects{ }to
\begin{displaymath}
 \left(\frac{gf-\mathnormal{f}}{\Delta \mathnormal{E}}
       -\mathnormal{r}\frac{gb-\mathnormal{b}}{\Delta \mathnormal{E}}\right)\mathnormal{c}_{\mathnormal{i}}.
\end{displaymath}
The{ }second{ }term{ }is{ }a{ }common{ }integral{ }modulus{ }error.{ }Thus
\begin{math}(gf-\mathnormal{f})/(\Delta \mathnormal{E}) \in \mathnormal{J}_{1}(\mathnormal{i};\mathnormal{r})\end{math},{ }as{ }is{ }every{ }integral{ }scalar
multiple{ }of{ }this{ }divided{ }difference.

For{ }\begin{math}\mathnormal{n} > 0\end{math}{ }and{ }\begin{math}\mathnormal{h} = \nu(\mathnormal{n})\end{math},{ }cyclotomic{ }factorization{ }gives
\begin{displaymath}
 \frac{\gamma^{\mathnormal{n}}-1}{\tau \mathnormal{E}}
   = \mathnormal{v}_{\mathnormal{n}}\prod_{\mathnormal{j} = 1}^{\mathnormal{h}} \mathnormal{E}_{\mathnormal{j}},\qquad \mathnormal{v}_{\mathnormal{n}} \in \mathcal{A}^{\times}.
\end{displaymath}
The{ }product{ }is{ }\begin{math}\mathnormal{p}^{\mathnormal{h}} \bmod \mathnormal{z}\end{math}.{ }Applied{ }to{ }\begin{math}\mathnormal{p}^{\mathnormal{c}}\mathnormal{z}^{\mathnormal{n}}\end{math},{ }the{ }divided
difference,{ }multiplication{ }by{ }\begin{math}\mathnormal{v}_{\mathnormal{n}}^{-1}\end{math}{ }and{ }subtraction{ }of{ }a
multiple{ }of{ }\begin{math}\mathnormal{p}^{\mathnormal{c}}\mathnormal{z}^{\mathnormal{n}}\end{math}{ }therefore{ }give{ }\begin{math}\mathnormal{p}^{\mathnormal{c}+\mathnormal{h}}\mathnormal{z}^{\mathnormal{n}-1}\end{math}.
For{ }\begin{math}\mathnormal{f} = \mathnormal{p}^{\mathnormal{c}}\mathnormal{z}^{\mathnormal{b}}\mathnormal{E}^{\mathnormal{n}}\end{math},{ }put{ }\mbox{\begin{math}\omega = gE/\mathnormal{E}\end{math}}{ }and
\begin{math}\mathnormal{X} = (\omega^{\mathnormal{n}}-1)/\Delta\end{math}.{ }The{ }level-zero{ }valuation{ }estimate{ }gives
\begin{math}\nu_{0} \in \mathcal{A}\end{math}{ }with
\begin{math}\nu_{0}\mathnormal{X} \equiv \mathnormal{p}^{\mathnormal{d}_{\mathnormal{K}}+\nu(\mathnormal{n})} \bmod \mathnormal{E}\end{math}.{ }The{ }difference{ }between
\begin{math}\mathnormal{z}\nu_{0}(gf-\mathnormal{f})/(\Delta \mathnormal{E})\end{math}{ }and
\begin{math}\mathnormal{p}^{\mathnormal{c}+\mathnormal{d}_{\mathnormal{K}}+\nu(\mathnormal{n})}\mathnormal{z}^{\mathnormal{b}+1}\mathnormal{E}^{\mathnormal{n}-1}\end{math}{ }is{ }\begin{math}\mathnormal{f}\end{math}{ }times{ }the{ }integral{ }scalar
\begin{displaymath}
 \mathnormal{z}\frac{\nu_{0}\mathnormal{X}-\mathnormal{p}^{\mathnormal{d}_{\mathnormal{K}}+\nu(\mathnormal{n})}}{\mathnormal{E}}
   +\nu_{0}\omega^{\mathnormal{n}}\frac{\gamma^{\mathnormal{b}}-1}{\tau \mathnormal{E}}.
\end{displaymath}
For{ }\begin{math}\mathnormal{b} = 0\end{math}{ }the{ }second{ }term{ }is{ }zero.{ }These{ }calculations{ }prove
\begin{displaymath}\begin{aligned}
 \mathnormal{p}^{\mathnormal{c}} \mathnormal{z}^{\mathnormal{N}} \in \mathnormal{J}_{1}(\sigma \mathnormal{i};\mathnormal{r}),\quad pM \leq \mathnormal{N}
 &\ \Longrightarrow \
 \mathnormal{p}^{\mathnormal{c}+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{N}!)-\mathnormal{v}_{\mathnormal{p}}((pM)!)}\mathnormal{z}^{\mathnormal{M}} \in \mathnormal{J}_{0}(\mathnormal{i};\mathnormal{r}),\\
 \mathnormal{p}^{\mathnormal{c}} \mathnormal{z}^{\mathnormal{b}} \mathnormal{E}^{\mathnormal{h}} \in \mathnormal{J}_{1}(\mathnormal{i};\mathnormal{r})
 &\ \Longrightarrow \
 \mathnormal{p}^{\mathnormal{c}+\mathnormal{d}_{\mathnormal{K}}\mathnormal{h}+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{h}!)}\mathnormal{z}^{\mathnormal{b}+\mathnormal{h}} \in \mathnormal{J}_{1}(\mathnormal{i};\mathnormal{r}).
\end{aligned}\end{displaymath}
In{ }the{ }first{ }line{ }each{ }lowering{ }of{ }\begin{math}\mathnormal{z}^{\mathnormal{n}}\end{math}{ }costs{ }\begin{math}\nu(\mathnormal{n})\end{math}{ }and{ }the
last{ }step{ }is{ }inverse{ }Frobenius{ }on{ }the{ }ambient{ }ideal.{ }The{ }second{ }exchanges
one{ }\begin{math}\mathnormal{E}\end{math}{ }for{ }\begin{math}\mathnormal{z}\end{math}{ }at{ }cost{ }\begin{math}\mathnormal{d}_{\mathnormal{K}}+\nu(\mathnormal{n})\end{math}{ }when{ }\begin{math}\mathnormal{n}\end{math}{ }factors{ }remain.
In{ }particular{ }lowering{ }\begin{math}\mathnormal{N}\end{math}{ }only{ }to{ }\begin{math}\mathnormal{p}\lfloor \mathnormal{N}/\mathnormal{p}\rfloor\end{math}{ }is{ }free,
since{ }none{ }of{ }the{ }omitted{ }positive{ }integers{ }is{ }divisible{ }by{ }\begin{math}\mathnormal{p}\end{math}.

Fix{ }\begin{math}\mathnormal{r} = \mathnormal{p}^{\mathnormal{k}_{0}+1}\end{math}{ }and{ }a{ }global{ }upper{ }jump{ }bound{ }\begin{math}\omega\end{math}.
A{ }common{ }\begin{math}\mathnormal{z}^{\mathnormal{B}_{0}}\end{math}{ }exists{ }after{ }reduction{ }by{ }the{ }comparison{ }inverting
\begin{math}\tau\end{math},{ }or{ }by{ }the{ }finite{ }cokernel{ }clause{ }of [\bref{29}, { }Proposition{ }3.4]
on{ }each{ }of{ }the{ }finitely{ }many{ }extensions.{ }Explicitly,{ }a{ }finite
parameter{ }basis{ }gives{ }a{ }power{ }\begin{math}\tau^{\mathnormal{d}}\end{math}{ }in{ }every{ }exact{ }ideal.
In{ }the{ }rank-one{ }valuation{ }ring{ }\begin{math}\mathcal{A}/\mathnormal{p}\end{math}{ }some{ }power{ }\begin{math}\mathnormal{z}^{\mathnormal{b}}\end{math}
is{ }divisible{ }by{ }\begin{math}\tau^{\mathnormal{d}}\end{math};{ }hence
\begin{math}\mathnormal{z}^{\mathnormal{b}(\mathnormal{k}_{0}+1)} \in (\tau^{\mathnormal{d}},\mathnormal{p}^{\mathnormal{k}_{0}+1})\end{math}.{ }Taking{ }a{ }common{ }exponent
over{ }the{ }finite{ }collection{ }gives{ }existence.{ }Choose{ }\begin{math}\mathnormal{B}_{0}\end{math}{ }least.
Multiplication{ }by{ }\begin{math}\mathnormal{E}^{\omega}\end{math}{ }reaches{ }level{ }one.
As{ }\begin{math}\mathnormal{z}^{\mathnormal{e}} \in (\mathnormal{E},\mathnormal{p})\end{math},{ }the{ }binomial{ }theorem{ }gives{ }the{ }level-one{ }multiplier
\begin{math}\mathnormal{z}^{\mathnormal{B}_{0}+\mathnormal{e}(\omega+\mathnormal{k}_{0})}\end{math}.{ }Descent{ }to{ }the{ }floor{ }of{ }the{ }exponent{ }divided
by{ }\begin{math}\mathnormal{p}\end{math}{ }costs{ }zero{ }at{ }every{ }letter.{ }Minimality{ }gives
\begin{math}\lfloor(\mathnormal{B}_{0}+\mathnormal{e}(\omega+\mathnormal{k}_{0}))/\mathnormal{p}\rfloor \geq \mathnormal{B}_{0}\end{math},{ }and{ }therefore
\begin{math}(\mathnormal{p}-1)\mathnormal{B}_{0} \leq \mathnormal{e}(\omega+\mathnormal{k}_{0})\end{math}.{ }If{ }the{ }next{ }\begin{math}\mathnormal{J}\end{math}
letters{ }have{ }upper{ }jumps{ }at{ }most{ }\begin{math}\omega'\end{math},{ }start{ }at{ }the{ }last{ }one{ }and
apply{ }the{ }two{ }rules{ }backwards.{ }Each{ }step{ }maps{ }\begin{math}\mathnormal{n}\end{math}{ }to
\begin{math}\lfloor(\mathnormal{n}+\omega')/\mathnormal{p}\rfloor\end{math}{ }at{ }cost{ }\begin{math}\mathnormal{d}_{\mathnormal{K}}\omega'+\mathnormal{v}_{\mathnormal{p}}(\omega'!)\end{math}.
Finally{ }lower{ }to{ }zero{ }through{ }Frobenius{ }at{ }cost{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}((pn)!)\leq2\mathnormal{n}\end{math}.
The{ }total{ }cost{ }is{ }at{ }most
\begin{displaymath}
 Jd_{\mathnormal{K}}\omega'+(\mathnormal{J}+2)\frac{\omega'}{\mathnormal{p}-1}+
 \frac{2e(\omega+\mathnormal{k}_{0})}{(\mathnormal{p}-1)\mathnormal{p}^{\mathnormal{J}}} \leq \mathnormal{k}_{0}
\end{displaymath}
provided{ }\begin{math}\mathnormal{p}^{\mathnormal{J}+1}\geq8e\end{math}{ }and
\begin{math}\mathnormal{k}_{0} \geq 2Jd_{\mathnormal{K}}\omega'+(2\mathnormal{J}+4)\omega'/(\mathnormal{p}-1)+8e\omega/\mathnormal{p}^{\mathnormal{J}+1}\end{math}.
Indeed{ }the{ }final{ }fraction{ }is{ }at{ }most{ }\begin{math}4e\omega/\mathnormal{p}^{\mathnormal{J}+1}+\mathnormal{k}_{0}/2\end{math}.
This{ }proves{ }(D.65).{ }A{ }witness{ }for{ }\begin{math}\mathnormal{p}^{\mathnormal{k}_{0}}\end{math}{ }gives{ }an{ }exact{ }multiplier
\begin{math}\mathnormal{p}^{\mathnormal{k}_{0}}(1-pb)\end{math}{ }and{ }the{ }last{ }factor{ }is{ }invertible.

In{ }the{ }unramified{ }case{ }\begin{math}\mathnormal{p}\geq5\end{math},{ }if{ }all{ }jumps{ }are{ }bounded{ }above{ }by
\begin{math}(\mathnormal{p}-3)\mathnormal{h}\end{math},{ }take{ }\begin{math}\mathnormal{k}_{0} = \mathnormal{h}\end{math}.{ }Then{ }\begin{math}(\mathnormal{p}-1)\mathnormal{B}_{0} \leq (\mathnormal{p}-2)\mathnormal{h}\end{math},{ }whence
\begin{math}\mathnormal{B}_{0}+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{B}_{0}!) \leq pB_{0}/(\mathnormal{p}-1)
\leq \mathnormal{p}(\mathnormal{p}-2)\mathnormal{h}/(\mathnormal{p}-1)^{2} \leq \mathnormal{h}\end{math}.
Lowering{ }from{ }\begin{math}pB_{0}\end{math}{ }to{ }\begin{math}pm\end{math}{ }through{ }Frobenius
costs{ }\begin{math}\mathnormal{B}_{0}-\mathnormal{m}+\mathnormal{v}_{\mathnormal{p}}(\mathnormal{B}_{0}!)-\mathnormal{v}_{\mathnormal{p}}(\mathnormal{m}!) \leq \mathnormal{h}-\mathnormal{m}\end{math}{ }for{ }\begin{math}\mathnormal{m} \leq \mathnormal{B}_{0}\end{math}.{ }For{ }larger
\begin{math}\mathnormal{m} \leq \mathnormal{h}\end{math}{ }multiply{ }by{ }\begin{math}\mathnormal{z}^{\mathnormal{m}-\mathnormal{B}_{0}}\end{math}{ }instead.{ }This{ }gives{ }\begin{math}\mathnormal{p}^{\mathnormal{h}-\mathnormal{m}}\mathnormal{z}^{\mathnormal{m}}\end{math}
for{ }\begin{math}0 \leq \mathnormal{m} \leq \mathnormal{h}\end{math}.{ }The{ }\begin{math}\mathnormal{m} = 0\end{math}{ }case{ }removes{ }the{ }modulus:{ }indeed
\begin{math}\mathnormal{p}^{\mathnormal{h}}(1-pb) \in \mathnormal{I}_{0}(\mathnormal{i})\end{math}{ }implies{ }\begin{math}\mathnormal{p}^{\mathnormal{h}} \in \mathnormal{I}_{0}(\mathnormal{i})\end{math},{ }so
\begin{math}(\mathnormal{p}^{\mathnormal{h}+1}) \subset \mathnormal{I}_{0}(\mathnormal{i})\end{math}{ }and{ }every{ }preceding{ }monomial{ }is{ }exact.
Expanding{ }\begin{math}\mathnormal{E} = \mathnormal{z}+\mathnormal{p}\end{math}{ }consequently{ }gives
\[
 \NumberedFormula{\mathnormal{p}^{\mathnormal{s}} \mathnormal{E}^{\mathnormal{b}} \in \mathnormal{J}_{0}(\mathnormal{i};0)\quad(\mathnormal{s},\mathnormal{b}\geq0,\quad \mathnormal{s}+\mathnormal{b} = \mathnormal{h}).}
 \tag{D.68}
\]
Dividing{ }a{ }lift{ }by{ }\begin{math}\mathnormal{E}^{\mathnormal{b}}\end{math}{ }puts{ }it{ }over{ }\begin{math}\mathnormal{p}^{\mathnormal{s}} \mathnormal{c}_{\mathnormal{i}}\end{math}{ }with{ }order{ }and{ }depth
at{ }least{ }\begin{math}-\mathnormal{u}-\mathnormal{b}\end{math}{ }at{ }level{ }zero{ }and{ }\begin{math}-\mathnormal{u}\end{math}{ }elsewhere.

\arithmeticsubsection{A simultaneous choice around a Frobenius cycle}

For{ }\begin{math}\mathnormal{q}\geq0\end{math}{ }write{ }\begin{math}\Phi_{\mathnormal{j}}^{\mathnormal{q}}\end{math}{ }for{ }the{ }operation{ }on{ }profiles{ }inserting
\begin{math}\mathnormal{q}\end{math}{ }initial{ }values{ }\begin{math}\mathnormal{j}\end{math}{ }and{ }shifting{ }the{ }old{ }values{ }by{ }\begin{math}\mathnormal{q}\end{math}.{ }Frobenius
transport{ }by{ }\begin{math}\mathnormal{q}\end{math}{ }uses{ }\begin{math}\Phi_{0}^{\mathnormal{q}}\end{math}{ }on{ }orders{ }and{ }\begin{math}\Phi_{1}^{\mathnormal{q}}\end{math}{ }on{ }depths.
For{ }the{ }added{ }depth{ }use{ }\begin{math}\varphi^{\mathnormal{q}}\Delta\end{math},{ }divisible{ }by{ }\begin{math}\mathnormal{E}_{\mathnormal{a}}\end{math}{ }for
\begin{math}0 \leq \mathnormal{a} < \mathnormal{q}\end{math},{ }times{ }the{ }transport{ }of{ }the{ }normalized{ }difference.
At{ }a{ }cut{ }\begin{math}\mathnormal{i}\end{math}{ }choose{ }direct{ }points{ }\begin{math}\mathnormal{X}_{\mathnormal{i}},\mathnormal{Y}_{\mathnormal{i}},\mathnormal{Z}_{\mathnormal{i}}\end{math}{ }on{ }the{ }three
extensions,{ }with{ }common{ }respective{ }parameter{ }exponents{ }\begin{math}\mathnormal{k}_{1},\mathnormal{k}_{2},\mathnormal{k}_{3}\end{math}
across{ }all{ }cuts.{ }Denote{ }the{ }first{ }two{ }orders{ }and{ }depths{ }by
\begin{math}(\mathnormal{o}_{\mathnormal{T}},\mathnormal{D}_{\mathnormal{T}}),(\mathnormal{o}_{\mathnormal{S}},\mathnormal{D}_{\mathnormal{S}})\end{math}{ }and{ }the{ }third{ }order{ }by{ }\begin{math}\mathnormal{Z}(\mathnormal{a},\mathnormal{w})\end{math},{ }chosen
nonincreasing{ }in{ }\begin{math}\mathnormal{w}\end{math}.{ }Put{ }\begin{math}\mathnormal{w} = -\mathnormal{u}-\mathnormal{v}-1\end{math}{ }throughout{ }the{ }tests{ }below.

Suppose{ }two{ }kernel{ }profiles{ }\begin{math}\mathnormal{d}_{\mathnormal{T}},\mathnormal{d}_{\mathnormal{S}}\end{math}{ }satisfy
\begin{math}\mathnormal{Z}(\mathnormal{a},\mathnormal{w})+\mathnormal{d}_{\mathnormal{T}}(\mathnormal{a},\mathnormal{u})+\mathnormal{d}_{\mathnormal{S}}(\mathnormal{a},\mathnormal{v})\geq1\end{math}{ }at{ }every{ }pair{ }of{ }jumps.
A{ }component{ }of{ }the{ }filtered{ }pairing{ }can{ }use{ }triples{ }only{ }when{ }their
jumps{ }sum{ }to{ }at{ }most{ }\begin{math}-1\end{math},{ }since{ }pullback{ }of{ }the{ }Tate{ }dual{ }form{ }of
filtration{ }one{ }respects{ }the{ }tensor{ }filtration.{ }Monotonicity{ }proves
order{ }at{ }least{ }one{ }on{ }every{ }component.{ }By{ }the{ }Tate-line{ }comparison,
multiplying{ }one{ }kernel{ }vector{ }by{ }\begin{math}\Delta\end{math}{ }gives{ }a{ }pairing{ }in
\begin{math}\mathnormal{z}\mathcal{A}(1)\end{math},{ }hence{ }in{ }\begin{math}\mathnormal{W}_{\mathnormal{M}}(\mathfrak{m}_{\mathbf{C}_{\mathnormal{p}}^{\flat}})(1)\end{math}
on{ }reduction.{ }The{ }third{ }pairing{ }reduces{ }to{ }\begin{math}\mathnormal{p}^{\mathnormal{k}_{3}}\psi\end{math}{ }there.
Factors{ }of{ }different{ }letters{ }vanish{ }by{ }coefficient{ }balance{ }and{ }the
unit{ }differences{ }of{ }the{ }Teichm\"uller{ }eigenvalues.{ }This{ }proves
the{ }cup-product{ }order{ }inequality{ }for{ }arbitrary{ }integral{ }coefficient{ }functionals.

At{ }each{ }cut{ }impose{ }both{ }inequalities
\[
 \NumberedFormula{\mathnormal{Z}+\mathnormal{D}_{\mathnormal{T}}+\min(-\mathnormal{v},\mathnormal{o}_{\mathnormal{S}})\geq1,\qquad
 \mathnormal{Z}+\mathnormal{D}_{\mathnormal{S}}+\min(-\mathnormal{u},\mathnormal{o}_{\mathnormal{T}})\geq1.}                                     \tag{D.69}
\]
Let{ }\begin{math}\mathnormal{l}\end{math}{ }be{ }the{ }positive{ }distance{ }to{ }the{ }preceding{ }cut.{ }Use{ }a{ }bar{ }on
an{ }order{ }or{ }depth{ }for{ }its{ }transport{ }by{ }\begin{math}\mathnormal{l}\end{math}{ }from{ }that{ }cut.{ }If{ }\begin{math}\mathnormal{T}\end{math}{ }leads,
also{ }require
\[
 \NumberedFormula{\mathnormal{o}_{\mathnormal{T}} \geq \mathrm{st}_{\mathnormal{l}},\qquad
 \mathnormal{Z}^{\circ}+\mathnormal{D}_{\mathnormal{T}}+\min(\mathnormal{o}_{\mathnormal{S}},\bar{\mathnormal{o}}_{\mathnormal{S}})\geq1,}                          \tag{D.70}
\]
where{ }\begin{math}\mathnormal{Z}^{\circ}\end{math}{ }may{ }be{ }the{ }direct{ }order{ }or{ }a{ }transported{ }third{ }order.
When{ }\begin{math}\mathnormal{S}\end{math}{ }leads{ }interchange{ }\begin{math}\mathnormal{T},\mathnormal{S}\end{math}{ }and{ }\begin{math}\mathnormal{u},\mathnormal{v}\end{math}.

These{ }conditions{ }suffice{ }without{ }solving{ }matching{ }equations{ }for{ }the
direct{ }lifts.{ }Fill{ }every{ }noncut{ }by{ }transporting{ }the{ }points{ }of{ }the
latest{ }cut.{ }On{ }each{ }letter{ }define{ }a{ }second{ }choice{ }of{ }first-side{ }lift
\begin{math}\mathnormal{W}_{\mathnormal{i}} = \mathnormal{X}_{\mathnormal{i}}\end{math}{ }if{ }\begin{math}\mathnormal{T}\end{math}{ }leads{ }and{ }\begin{math}\mathnormal{W}_{\mathnormal{i}} = (\varphi \mathnormal{X})_{\mathnormal{i}}\end{math}{ }if{ }\begin{math}\mathnormal{S}\end{math}{ }leads.{ }Off
the{ }cuts{ }these{ }agree.{ }Summation{ }gives{ }the{ }required{ }parameters{ }because
Frobenius{ }permutes{ }the{ }projectors{ }and{ }fixes{ }the{ }constant{ }vectors.
Write{ }\begin{math}\mathnormal{d}_{\mathnormal{g}} = \mathnormal{g}-1\end{math}.{ }The{ }four{ }tests{ }on{ }the{ }resulting{ }vectors{ }are{ }as{ }follows.

\begin{enumerate}
\item For \begin{math}(\mathnormal{d}_{\mathnormal{g}} \mathnormal{X},\mathnormal{g} \mathnormal{d}_{\mathnormal{h}}\mathnormal{Y})\end{math} divide the first difference by \begin{math}\Delta\end{math}.
The{ }other{ }difference{ }has{ }order{ }at{ }least{ }\begin{math}\mathnormal{o}_{\mathnormal{S}}\end{math}.{ }Use{ }(D.69){ }at{ }the{ }latest
cut.{ }At{ }levels{ }below{ }the{ }transport{ }distance{ }the{ }three{ }lower{ }bounds
are{ }\begin{math}1,0,0\end{math}.
\item If \begin{math}\mathnormal{T}\end{math} leads, \begin{math}\mathnormal{W}-\mathnormal{X} = 0\end{math} in that letter. For
\begin{math}(\mathnormal{d}_{\mathnormal{g}}\mathnormal{W},\mathnormal{g}(\varphi \mathnormal{Y}-\mathnormal{Y}))\end{math}{ }use{ }(D.70){ }since{ }the{ }second{ }order{ }is{ }at{ }least
\begin{math}\min(\mathnormal{o}_{\mathnormal{S}},\bar{\mathnormal{o}}_{\mathnormal{S}})\end{math}.{ }For{ }\begin{math}(\varphi \mathnormal{X}-\mathnormal{W},\mathnormal{d}_{\mathnormal{g}}\varphi \mathnormal{Y})\end{math}{ }use{ }the{ }second
inequality{ }of{ }(D.69){ }at{ }the{ }preceding{ }cut.{ }Below{ }\begin{math}\mathnormal{l}\end{math}{ }the{ }moving{ }first
order{ }is{ }at{ }least{ }zero{ }and{ }the{ }transported{ }depth{ }at{ }least{ }one.
From{ }\begin{math}\mathnormal{l}\end{math}{ }on,{ }\begin{math}\mathnormal{o}_{\mathnormal{T}} \geq -\mathnormal{u}\end{math},{ }so{ }the{ }required{ }minimum{ }is{ }bounded{ }below
by{ }\begin{math}\min(-\mathnormal{u},\bar{\mathnormal{o}}_{\mathnormal{T}})\end{math}.
\item If \begin{math}\mathnormal{S}\end{math} leads, \begin{math}\varphi \mathnormal{X}-\mathnormal{W} = 0\end{math}. The pair \begin{math}(\mathnormal{W}-\mathnormal{X},\mathnormal{d}_{\mathnormal{g}}\mathnormal{Y})\end{math} uses
the{ }interchanged{ }(D.70),{ }and{ }\begin{math}(\mathnormal{d}_{\mathnormal{g}}\mathnormal{W},\mathnormal{g}(\varphi \mathnormal{Y}-\mathnormal{Y}))\end{math}{ }uses{ }the{ }first
inequality{ }of{ }(D.69){ }at{ }the{ }preceding{ }cut{ }by{ }the{ }same{ }bounds{ }on{ }the
moving{ }second{ }order.{ }Away{ }from{ }cuts{ }all{ }three{ }difference{ }tests{ }vanish.
\end{enumerate}
The{ }factor{ }\begin{math}\Delta\end{math}{ }comes{ }from{ }the{ }indicated{ }Galois{ }difference{ }in
each{ }case.{ }The{ }Witt{ }cochain{ }identity{ }now{ }gives{ }the{ }cup{ }annihilator
\begin{math}\mathnormal{p}^{\mathnormal{k}_{1}+\mathnormal{k}_{2}+\mathnormal{k}_{3}}\end{math}.{ }This{ }includes{ }the{ }single{ }cut{ }of{ }a{ }cycle,{ }where{ }the
preceding{ }cut{ }is{ }its{ }own{ }translate{ }by{ }one{ }full{ }period.

\arithmeticsubsection{Small primes dividing the conductor}

On{ }a{ }Frobenius{ }orbit{ }write{ }\begin{math}\mathnormal{i}-\mathnormal{a} = \sigma^{-\mathnormal{a}}\mathnormal{i}\end{math}{ }and{ }mark{ }a{ }cut{ }if{ }its
next{ }\begin{math}\mathnormal{J}\end{math}{ }letters{ }are{ }thin.{ }Every{ }letter{ }has{ }a{ }strictly{ }previous{ }cut{ }at
distance{ }\begin{math}\leq2\mathnormal{J}+1\end{math}.{ }Indeed{ }test{ }\begin{math}\mathnormal{i}-\mathnormal{J}-1\end{math}.{ }If{ }it{ }fails,{ }\begin{math}\mathnormal{i}-\mathnormal{a}\end{math}{ }is{ }thick
for{ }some{ }\begin{math}1 \leq \mathnormal{a} \leq \mathnormal{J}\end{math}.{ }If{ }\begin{math}\mathnormal{i}-\mathnormal{a}\end{math}{ }fails{ }too,{ }it{ }has{ }a{ }thick{ }successor
within{ }\begin{math}\mathnormal{J}\end{math}{ }steps.{ }A{ }thick{ }letter{ }among{ }the{ }\begin{math}\mathnormal{J}\end{math}{ }successors{ }of
\begin{math}\mathnormal{i}-\mathnormal{a}-\mathnormal{J}-1\end{math}{ }would{ }give{ }three{ }thick{ }positions{ }with{ }successive{ }gaps{ }at
most{ }\begin{math}\mathnormal{J}\end{math},{ }violating{ }the{ }short-order{ }separation{ }of{ }Calculation~D.16.5.{ }This{ }reasoning{ }uses{ }positions{ }with
multiplicity{ }when{ }an{ }orbit{ }repeats.

Let{ }\begin{math}\mathnormal{b} = \mathnormal{B}+\delta\end{math},{ }\begin{math}\mathnormal{g}_{0}' = \mathnormal{G}_{2}+\delta\end{math},{ }\begin{math}\eta_{0} = 2\mathnormal{G}_{2}\end{math},{ }\begin{math}\mathnormal{D}_{0} = 9\mathnormal{G}_{2}\end{math}.
All{ }thin{ }jumps{ }fit{ }the{ }enlarged{ }low{ }interval,{ }including{ }those{ }on
mixed{ }fibers.{ }Since{ }the{ }thick{ }sign{ }is{ }common{ }at{ }this{ }place,{ }choose
the{ }same{ }negative{ }far{ }side{ }throughout.{ }By{ }the{ }shifted{ }kernel-jump{ }bound{ }each{ }of{ }the{ }three
extensions{ }has{ }upper{ }jumps{ }at{ }most{ }\begin{math}2\mathnormal{b}\end{math}{ }everywhere{ }and{ }\begin{math}2\mathnormal{D}_{0}\end{math}{ }at
thin{ }letters.{ }Put{ }\begin{math}\mathnormal{k}_{0} = 16(\mathnormal{J}+1)\mathnormal{k}\end{math}.{ }The{ }window{ }inequalities{ }give
\begin{displaymath}
 \mathnormal{p}^{\mathnormal{J}+1}\geq8e,\quad 2eb \leq \mathnormal{p}^{\mathnormal{J}+1}\mathnormal{k},\quad
 4(\mathnormal{J}+1+\mathnormal{d}_{\mathnormal{K}}+\lfloor\log_{\mathnormal{p}}(2\mathnormal{b})\rfloor)\mathnormal{D}_{0} \leq \mathnormal{k} .
\end{displaymath}
In{ }(D.65){ }use{ }\begin{math}\omega = 2\mathnormal{b},\omega' = 2\mathnormal{D}_{0}\end{math}.{ }Its{ }required{ }right{ }side{ }is
at{ }most{ }\begin{math}(2\mathnormal{J}+10)\mathnormal{k} \leq \mathnormal{k}_{0}\end{math}.{ }Thus{ }each{ }cut{ }admits{ }all{ }three{ }standard
points{ }over{ }the{ }indicated{ }constants{ }multiplied{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{k}_{0}}\end{math},{ }with
depth{ }\begin{math}-\mathnormal{u}\end{math}{ }at{ }every{ }level.{ }Keep{ }the{ }third{ }point{ }and{ }increase{ }the
first{ }two{ }depths{ }to{ }\begin{math}-\mathnormal{u}+\mathnormal{C}_{\mathnormal{a}}\end{math},{ }where
\begin{displaymath}
 \mathnormal{A}_{\mathnormal{a}} = \eta_{0}\,\mathbf{1}_{\mathnormal{a}\leq2\mathnormal{J}},\qquad
 \mathnormal{C}_{\mathnormal{a}} = \eta_{0}\,\mathbf{1}_{\mathnormal{a}\leq4\mathnormal{J}+1}.
\end{displaymath}
The{ }integers{ }needed{ }at{ }a{ }level{ }lie{ }in{ }two{ }intervals{ }of{ }radius{ }\begin{math}\mathnormal{D}_{0}\end{math},
one{ }at{ }zero{ }and{ }one{ }at{ }the{ }negative{ }of{ }the{ }signed{ }far{ }center.{ }Their
cost{ }is{ }at{ }most
\begin{math}(4\mathnormal{D}_{0}+2)(\lfloor\log_{\mathnormal{p}}(2\mathnormal{b})\rfloor+\mathnormal{d}_{\mathnormal{K}}+3\mathnormal{a})\leq18\mathnormal{k}\end{math}.
For{ }the{ }\begin{math}4\mathnormal{J}+2\end{math}{ }affected{ }levels{ }this{ }is{ }at{ }most{ }\begin{math}72(\mathnormal{J}+1)\mathnormal{k}\end{math}.
Multiplying{ }by{ }the{ }remaining{ }power{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }gives{ }exponent{ }\begin{math}25\mathnormal{k}_{0}\end{math}
on{ }each{ }of{ }the{ }two{ }sides.

By{ }(D.67),{ }a{ }negative{ }jump{ }has{ }order{ }at{ }least{ }\begin{math}-\mathnormal{u}+\mathnormal{C}_{\mathnormal{a}}\end{math}{ }and{ }the{ }others
have{ }order{ }at{ }least{ }\begin{math}\min(0,-\mathnormal{u}+\mathnormal{C}_{\mathnormal{a}})\end{math}.{ }Hence{ }both{ }sides{ }have{ }orders
at{ }least{ }\begin{math}-\mathnormal{u}-\mathnormal{A}_{\mathnormal{a}}\end{math}.{ }On{ }the{ }negative{ }far{ }side{ }all{ }nonnegative{ }jumps
are{ }\begin{math}\leq \eta_{0}\end{math},{ }so{ }that{ }side{ }also{ }has{ }orders{ }at{ }least
\begin{math}\mathrm{st}_{\mathnormal{l}}\end{math}.{ }Use{ }it{ }as{ }leader{ }and{ }take{ }\begin{math}\mathnormal{Z} = \mathnormal{Z}^{\circ} = -\mathnormal{w} = \mathnormal{u}+\mathnormal{v}+1\end{math}.
Then{ }both{ }sums{ }in{ }(D.69){ }are{ }at{ }least{ }\begin{math}1+\mathnormal{C}_{\mathnormal{a}}-\mathnormal{A}_{\mathnormal{a}}\end{math}.{ }In{ }(D.70),{ }below{ }\begin{math}\mathnormal{l}\end{math}
the{ }other{ }side{ }has{ }\begin{math}\mathnormal{v} \geq -\eta_{0}\end{math}{ }so{ }\begin{math}-\mathnormal{v}-\mathnormal{A}_{\mathnormal{a}}\leq0\end{math}.{ }Above{ }or{ }at{ }\begin{math}\mathnormal{l}\end{math}
its{ }transported{ }order{ }is{ }at{ }least{ }\begin{math}-\mathnormal{v}-\mathnormal{A}_{\mathnormal{a}-\mathnormal{l}}\end{math}.{ }Both{ }comparisons
follow{ }from{ }\begin{math}\mathnormal{C}_{\mathnormal{a}} \geq \mathnormal{A}_{\mathnormal{a}}\end{math}{ }and{ }\begin{math}\mathnormal{C}_{\mathnormal{a}} \geq \mathnormal{A}_{\mathnormal{a}-\mathnormal{l}}\end{math}{ }when{ }\begin{math}\mathnormal{a} \geq \mathnormal{l}\end{math},{ }the
latter{ }since{ }\begin{math}\mathnormal{l}\leq2\mathnormal{J}+1\end{math}.{ }The{ }three{ }powers{ }total
\begin{math}51\mathnormal{k}_{0} = 816(\mathnormal{J}+1)\mathnormal{k}\end{math}.

\arithmeticsubsection{Large unramified primes with \texorpdfstring{\begin{math}\lambda \geq \mathnormal{H}^{3}\end{math}}{lambda at least H cubed}}

Put{ }\begin{math}\mathnormal{b} = \mathnormal{B}+\delta\end{math},{ }\begin{math}\mathnormal{g}_{*} = \mathnormal{G}_{2}+\delta\end{math},{ }\begin{math}\mathnormal{W}_{1} = \mathnormal{W}+4\eta\end{math}{ }and
\begin{math}\beta_{\mathnormal{i}} \in \{\mathnormal{g}_{*},\mathnormal{b}\}\end{math}.{ }We{ }have{ }\begin{math}\mathnormal{p}\geq7\end{math},{ }\begin{math}\mathnormal{b} < kp^{2}\end{math},{ }\begin{math}2\mathnormal{g}_{*} < kp\end{math}
and{ }\begin{math}\mathnormal{W}_{1} \leq \mathnormal{k}\end{math}.{ }In{ }particular{ }\begin{math}\mathnormal{k}\geq1\end{math}.{ }Define
\begin{displaymath}
 \begin{gathered}
 \mathnormal{q} = \lfloor \mathnormal{b}/\mathnormal{p}\rfloor,\quad
 \mathnormal{s}_{\mathnormal{i}} =\begin{cases}\max(0,\mathnormal{q}-7\mathnormal{k})&\beta_{\sigma \mathnormal{i}} = \mathnormal{b},\\
                  0&\beta_{\sigma \mathnormal{i}} = \mathnormal{g}_{*},\end{cases}
 \qquad \mathnormal{s}_{*} = \mathnormal{q}+12\mathnormal{k},\quad \mathnormal{C} = \mathnormal{g}_{*}+\mathnormal{W}_{1},\\
 \mathnormal{D} = 2(\mathnormal{b}+\mathnormal{W}_{1}),\quad \mathnormal{L}_{\mathnormal{p}} = \lfloor\log_{\mathnormal{p}} \mathnormal{D}\rfloor,\qquad
 \kappa_{*} = 120\mathnormal{k}+24\mathnormal{L}_{\mathnormal{p}}+1 .
 \end{gathered}
\end{displaymath}
Then{ }\begin{math}\mathnormal{C} \leq (\mathnormal{p}-1)\mathnormal{k}\end{math},{ }\begin{math}\mathnormal{D}\leq4kp^{2}\end{math},{ }\begin{math}\mathnormal{s}_{\mathnormal{i}}+\mathnormal{W}_{1} \leq pk\end{math},{ }and
\begin{math}\beta_{\mathnormal{i}}+\mathnormal{W}_{1} \leq (\mathnormal{p}-3)\mathnormal{s}_{*}\end{math}.{ }For{ }the{ }last{ }assertion,
\begin{math}(\mathnormal{p}-3)\mathnormal{s}_{*}-pq = 12\mathnormal{k}(\mathnormal{p}-3)-3\mathnormal{q}\end{math}{ }exceeds{ }\begin{math}\mathnormal{p}+\mathnormal{k}\end{math}{ }since{ }\begin{math}\mathnormal{q} < pk\end{math}.
By{ }the{ }shifted{ }kernel-jump{ }bound{ }these{ }bounds{ }apply{ }to{ }all{ }three{ }extensions.

Mark{ }the{ }cuts{ }\begin{math}\mathnormal{s}_{\mathnormal{i}} < \beta_{\mathnormal{i}}\end{math}.{ }Every{ }thick{ }letter{ }is{ }a{ }cut,{ }and{ }a
noncut{ }must{ }be{ }thin{ }and{ }followed{ }by{ }a{ }thick{ }one.{ }Its{ }predecessor
has{ }\begin{math}\mathnormal{s} = 0\end{math}.{ }Consequently{ }the{ }distance{ }\begin{math}\mathnormal{l}\end{math}{ }to{ }a{ }preceding{ }cut{ }is
one{ }or{ }two.{ }At{ }every{ }cut{ }\begin{math}\mathnormal{p}^{\kappa_{*}}\mathnormal{E}^{\mathnormal{s}_{\mathnormal{i}}}\end{math}{ }is{ }an{ }exact{ }multiplier
on{ }all{ }three{ }sides.{ }For{ }a{ }thick{ }successor{ }use{ }(D.68),{ }since
\begin{math}\mathnormal{s}_{*}-\mathnormal{s}_{\mathnormal{i}}\leq19\mathnormal{k} \leq \kappa_{*}\end{math}.{ }For{ }a{ }thin{ }successor{ }use{ }(D.65){ }with
one{ }successor,{ }\begin{math}\omega = \mathnormal{D}\end{math}{ }and{ }\begin{math}\omega' = \mathnormal{C}\end{math}.{ }Its{ }cost{ }is{ }at{ }most
\begin{math}6\mathnormal{C}/(\mathnormal{p}-1)+8\mathnormal{D}/\mathnormal{p}^{2}\leq38\mathnormal{k}\end{math}.{ }Division{ }by{ }\begin{math}\mathnormal{E}^{\mathnormal{s}_{\mathnormal{i}}}\end{math}{ }gives{ }the{ }direct
third{ }order
\begin{displaymath}
 \mathnormal{Z}(\mathnormal{a},\mathnormal{w}) = -\mathnormal{w}-\mathnormal{s}_{\mathnormal{i}}\mathbf1_{\mathnormal{a} = 0}.
\end{displaymath}
Use{ }the{ }side{ }whose{ }far{ }sign{ }at{ }\begin{math}\mathnormal{i}\end{math}{ }is{ }negative{ }as{ }leader,{ }writing
\begin{math}\mathnormal{u}\end{math}{ }for{ }its{ }jumps{ }and{ }\begin{math}\mathnormal{v}\end{math}{ }for{ }the{ }moving{ }side's{ }jumps{ }in{ }this
subsection.{ }This{ }is{ }only{ }a{ }relabeling{ }of{ }(D.69)-(D.70).
Set{ }\begin{math}\mathnormal{A}_{\mathnormal{a}} = \eta\mathbf1_{\mathnormal{a}\leq2}\end{math}.{ }The{ }required{ }orders{ }are
\[
 \NumberedFormula{\mathnormal{o}_{\mathrm{lead}} \geq \max(\mathrm{st}_{\mathnormal{l}},-\mathnormal{u}-\mathnormal{A}_{\mathnormal{a}}),\qquad
 \mathnormal{o}_{\mathrm{move}} \geq -\mathnormal{v}-\mathnormal{A}_{\mathnormal{a}}.}                                       \tag{D.71}
\]

\paragraph{Ordinary lifts.}
On{ }either{ }side{ }start{ }with{ }the{ }divided{ }lift{ }just{ }obtained.{ }Its{ }initial
depth{ }and{ }order{ }are{ }\begin{math}-\mathnormal{u}-\mathnormal{s}_{\mathnormal{i}}\mathbf1_{\mathnormal{a} = 0}\end{math}.{ }Increase{ }its{ }depth{ }to
\begin{displaymath}
 \mathnormal{D}_{\mathrm{ord}}(\mathnormal{a},\mathnormal{u}) = -\mathnormal{u}+\eta\mathbf1_{\mathnormal{a}\leq5}+\mathnormal{s}_{\mathnormal{i}}\mathbf1_{\mathnormal{a} = 0}.
\end{displaymath}
At{ }level{ }zero{ }the{ }necessary{ }steps{ }are{ }in{ }two{ }intervals{ }of{ }radius
\begin{math}\mathnormal{s}_{\mathnormal{i}}+\mathnormal{W}_{1}\end{math}{ }centered{ }at{ }zero{ }and{ }the{ }opposite{ }of{ }the{ }signed{ }far{ }center.
At{ }levels{ }\begin{math}1,\ldots,5\end{math}{ }their{ }radii{ }are{ }at{ }most{ }\begin{math}\mathnormal{W}_{1}\end{math}.{ }All{ }are{ }inside
\begin{math}[-\mathnormal{D},\mathnormal{D}]\end{math}.{ }The{ }valuation{ }cost{ }per{ }level{ }is{ }at{ }most
\begin{math}4pk/(\mathnormal{p}-1)+2\mathnormal{L}_{\mathnormal{p}}\leq8\mathnormal{k}+2\mathnormal{L}_{\mathnormal{p}}\end{math}.{ }The{ }positive{ }levels{ }add{ }at{ }most
\begin{math}15(4\mathnormal{W}_{1}+2)\leq90\mathnormal{k}\end{math}{ }per{ }level.{ }These{ }same{ }bounds{ }will{ }cover{ }the
exceptional{ }lift{ }below.

If{ }\begin{math}-\mathnormal{u}-\mathnormal{s}_{\mathnormal{i}}\leq0\end{math},{ }the{ }cut{ }condition{ }excludes{ }a{ }negative{ }far{ }jump{ }at
level{ }zero.{ }Thus{ }\begin{math}-\mathnormal{u}-\eta\leq0\end{math}{ }in{ }this{ }case.{ }Applying{ }(D.67){ }proves
the{ }bound{ }\begin{math}-\mathnormal{u}-\mathnormal{A}_{\mathnormal{a}}\end{math}{ }at{ }level{ }zero,{ }and{ }the{ }higher{ }levels{ }already
have{ }\begin{math}-\mathnormal{u}\end{math}.{ }If{ }the{ }signs{ }agree{ }throughout{ }the{ }\begin{math}\mathnormal{l}\end{math}{ }positions{ }ending
at{ }\begin{math}\mathnormal{i}\end{math},{ }the{ }leading{ }side{ }has{ }\begin{math}\mathnormal{u} \leq \eta\end{math}{ }at{ }\begin{math}\mathnormal{a} < \mathnormal{l}\end{math}{ }and{ }(D.67){ }gives
order{ }at{ }least{ }zero{ }there.{ }This{ }proves{ }(D.71){ }except{ }for{ }a{ }two-step
gap{ }with{ }opposite{ }signs.

\paragraph{The lift across a change of sign.}
Suppose{ }\begin{math}\mathnormal{l} = 2\end{math}{ }and{ }the{ }signs{ }at{ }\begin{math}\mathnormal{i}-1\end{math}{ }and{ }\begin{math}\mathnormal{i}\end{math}{ }differ.{ }The{ }noncut
\begin{math}\mathnormal{i}-1\end{math}{ }is{ }thin,{ }\begin{math}\mathnormal{i}\end{math}{ }is{ }thick,{ }\begin{math}\mathnormal{s}_{\mathnormal{i}-2} = 0\end{math}{ }and
\begin{math}\mathnormal{g}_{*}+7\mathnormal{k} \leq \mathnormal{q}\end{math}.{ }On{ }the{ }leading{ }side{ }the{ }upper{ }jumps{ }at{ }\begin{math}\mathnormal{i},\mathnormal{i}-1\end{math}
are{ }respectively{ }\begin{math}\eta,\mathnormal{C}\end{math}{ }or{ }smaller.{ }Put{ }\begin{math}\mathnormal{b}_{0} = 4\mathnormal{k}\end{math}{ }so{ }that
\begin{math}\mathnormal{D} \leq \mathnormal{p}^{2} \mathnormal{b}_{0}\end{math}.{ }The{ }level-two{ }jet{ }construction{ }from{ }(D.64){ }supplies
a{ }family{ }of{ }points{ }of{ }profile{ }\begin{math}\mathrm{st}_{2}\end{math},{ }all{ }of{ }depth{ }at{ }least
\begin{math}\mathnormal{D}\end{math}{ }at{ }level{ }zero,{ }whose{ }\begin{math}\mathfrak{S}\end{math}-span{ }contains{ }\begin{math}\mathnormal{p}^{4\mathnormal{b}_{0}}\end{math}
times{ }that{ }standard{ }module.{ }In{ }detail,{ }in{ }the{ }frame{ }\begin{math}\varphi^{2}\mathnormal{m}\end{math}
take{ }lifts{ }\begin{math}\mathnormal{P}_{1},\mathnormal{P}_{2}\end{math}{ }of{ }\begin{math}\mathnormal{p}^{2\mathnormal{b}_{0}}\mathnormal{V}^{-1},\mathnormal{p}^{2\mathnormal{b}_{0}}\mathnormal{V} \bmod \mathnormal{E}^{\mathnormal{D}}\end{math}.
The{ }columns{ }of{ }\begin{math}\mathnormal{P}_{1}\end{math}{ }have{ }constant{ }values{ }modulo{ }\begin{math}\mathnormal{t}^{\mathnormal{D}}\end{math}{ }under{ }the
invariant{ }forms,{ }and{ }the{ }columns{ }of{ }\begin{math}\mathnormal{p}^{4\mathnormal{b}_{0}}\mathnormal{I}-\mathnormal{P}_{1}\mathnormal{P}_{2}\end{math}{ }have{ }zero
values{ }there.{ }The{ }identity
\begin{math}\mathnormal{p}^{4\mathnormal{b}_{0}}\mathnormal{I} = (\mathnormal{p}^{4\mathnormal{b}_{0}}\mathnormal{I}-\mathnormal{P}_{1}\mathnormal{P}_{2})+\mathnormal{P}_{1}\mathnormal{P}_{2}\end{math}{ }proves{ }the{ }span{ }assertion,
also{ }after{ }projection{ }to{ }the{ }letter.

By{ }(D.68){ }there{ }is{ }a{ }lift{ }over{ }\begin{math}\mathnormal{c}_{\mathnormal{i}}\end{math}{ }with{ }orders{ }\begin{math}-\mathnormal{u}-\mathnormal{s}_{*}\end{math}{ }at{ }zero
and{ }\begin{math}-\mathnormal{u}\end{math}{ }elsewhere.{ }Multiply{ }by{ }the{ }monic{ }polynomial
\begin{displaymath}
 \mathnormal{F}(\mathnormal{E}) = \mathnormal{E}^{\mathnormal{s}_{*}}\prod_{\mathnormal{a} = 0}^{1}\big((\mathnormal{E}-\mathnormal{p})^{\mathnormal{p}^{\mathnormal{a}}}+\mathnormal{p}\big)^{\mathnormal{C}},\qquad
 \mathnormal{N} = \deg \mathnormal{F} = \mathnormal{s}_{*}+(1+\mathnormal{p})\mathnormal{C} .
\end{displaymath}
These{ }extra{ }factors{ }are{ }\begin{math}\mathnormal{E}_{0}^{\mathnormal{C}} \mathnormal{E}_{1}^{\mathnormal{C}}\end{math}.{ }The{ }resulting{ }point{ }\begin{math}\mathnormal{y}\end{math}{ }has
standard{ }level-two{ }profile{ }\begin{math}\mathrm{st}_{2}\end{math},{ }since{ }both{ }lower{ }orders{ }are{ }at{ }least{ }\begin{math}\mathnormal{C}-\mathnormal{u}\end{math}.
For{ }the{ }far{ }negative{ }jumps{ }at{ }\begin{math}\mathnormal{i}\end{math}{ }the{ }level-zero{ }order{ }is{ }at
least{ }\begin{math}\mathnormal{N}+1\end{math},{ }because
\begin{displaymath}
 \mathnormal{N} \leq (\mathnormal{p}+2)\mathnormal{q}-(6\mathnormal{p}-6)\mathnormal{k} < pq \leq \mathnormal{b} < \mathnormal{D} .
\end{displaymath}
Here{ }\begin{math}\mathnormal{C} \leq \mathnormal{q}-6\mathnormal{k}\end{math}{ }and{ }\begin{math}2\mathnormal{q} < 2pk < (6\mathnormal{p}-6)\mathnormal{k}\end{math}.
In{ }particular{ }\begin{math}-\mathnormal{u} \geq \mathnormal{b} > \mathnormal{N}\end{math}{ }on{ }these{ }jumps.

Use{ }\begin{math}\mathfrak{S} = \Lambda[[\mathnormal{E}]]\end{math}{ }and{ }expand{ }the{ }coefficients{ }of
\begin{math}\mathnormal{p}^{4\mathnormal{b}_{0}}\mathnormal{y}\end{math}{ }in{ }the{ }displayed{ }spanning{ }family{ }through{ }degree{ }\begin{math}\mathnormal{N}\end{math}.
This{ }gives
\begin{displaymath}
 \mathnormal{p}^{4\mathnormal{b}_{0}}\mathnormal{y} = \sum_{\mathnormal{j} = 0}^{\mathnormal{N}} \mathnormal{E}^{\mathnormal{j}} \xi_{\mathnormal{j}}+\mathnormal{E}^{\mathnormal{N}+1}\mathnormal{y}_{\mathnormal{N}+1}.
\end{displaymath}
All{ }points{ }on{ }the{ }right{ }have{ }standard{ }level-two{ }profile{ }\begin{math}\mathrm{st}_{2}\end{math}.{ }Each{ }\begin{math}\xi_{\mathnormal{j}}\end{math}
is{ }a{ }\begin{math}\Lambda\end{math}-linear{ }combination{ }of{ }the{ }family{ }and{ }therefore{ }has
depth{ }\begin{math}\mathnormal{D}\end{math}{ }at{ }zero.{ }For{ }a{ }form{ }on{ }a{ }far{ }negative{ }jump{ }the{ }left{ }side
has{ }order{ }at{ }least{ }\begin{math}\mathnormal{N}+1\end{math}.{ }Reducing{ }first{ }modulo{ }\begin{math}\mathnormal{E}\end{math}{ }forces{ }the
constant{ }residue{ }of{ }\begin{math}\xi_{0}\end{math}{ }to{ }vanish.{ }Its{ }order{ }is{ }then{ }at{ }least
\begin{math}\mathnormal{D}\end{math}{ }by{ }(D.67).{ }Inductively{ }the{ }earlier{ }terms{ }have{ }order{ }\begin{math}\geq \mathnormal{D} > \mathnormal{N}\end{math},
so{ }reducing{ }through{ }degree{ }\begin{math}\mathnormal{j}\end{math}{ }forces{ }the{ }residue{ }of{ }\begin{math}\xi_{\mathnormal{j}}\end{math}{ }to
vanish{ }too.{ }In{ }particular{ }\begin{math}\xi_{\mathnormal{N}}\end{math}{ }has{ }order{ }\begin{math}\mathnormal{D}\end{math}{ }on{ }all{ }these{ }forms.

Projection{ }to{ }the{ }trivial{ }quotient{ }is{ }integral{ }over{ }\begin{math}\mathfrak{S}\end{math}
by{ }the{ }standard{ }test.{ }In{ }that{ }quotient{ }\begin{math}\operatorname{pr}(\xi_{\mathnormal{j}})\end{math}
is{ }constant{ }modulo{ }\begin{math}\mathnormal{E}^{\mathnormal{D}}\end{math}.{ }Indeed{ }each{ }coordinate{ }is{ }congruent{ }to
a{ }\begin{math}\mathnormal{K}\end{math}-constant{ }modulo{ }\begin{math}\mathnormal{t}^{\mathnormal{D}}\end{math},{ }and{ }for{ }\begin{math}\mathnormal{K}\end{math}{ }unramified{ }the{ }expansion{ }in
\begin{math}\Lambda[[\mathnormal{E}]]\end{math}{ }has{ }its{ }positive-degree{ }coefficients{ }below{ }\begin{math}\mathnormal{D}\end{math}{ }zero.
Compare{ }the{ }coefficient{ }of{ }degree{ }\begin{math}\mathnormal{N}\end{math}{ }with{ }that{ }of
\begin{math}\mathnormal{p}^{4\mathnormal{b}_{0}}\mathnormal{F}(\mathnormal{E})\mathnormal{c}_{\mathnormal{i}}\end{math}.{ }Monicity{ }gives
\begin{displaymath}
 \operatorname{pr}(\xi_{\mathnormal{N}})-\mathnormal{p}^{4\mathnormal{b}_{0}}\mathnormal{c}_{\mathnormal{i}} = \mathnormal{E}^{\mathnormal{D}} \mathnormal{y}'
\end{displaymath}
for{ }an{ }integral{ }quotient{ }vector{ }\begin{math}\mathnormal{y}'\end{math}.{ }At{ }\begin{math}\mathnormal{i}-2\end{math}{ }the{ }exact{ }multiplier
is{ }\begin{math}\mathnormal{p}^{\kappa_{*}}\end{math}{ }since{ }\begin{math}\mathnormal{s}_{\mathnormal{i}-2} = 0\end{math}.{ }Transport{ }its{ }ambient{ }ideal
by{ }\begin{math}\varphi^{2}\end{math}{ }and{ }use{ }the{ }retraction{ }at{ }\begin{math}\mathnormal{i}\end{math}{ }to{ }lift
\begin{math}\mathnormal{p}^{\kappa_{*}}\mathnormal{y}'\end{math}{ }by{ }a{ }point{ }\begin{math}\mathnormal{x}'\end{math}{ }of{ }standard{ }level-two{ }profile{ }\begin{math}\mathrm{st}_{2}\end{math}.
Consequently
\begin{displaymath}
 \mathnormal{x} = \mathnormal{p}^{\kappa_{*}}\xi_{\mathnormal{N}}-\mathnormal{E}^{\mathnormal{D}} \mathnormal{x}'
\end{displaymath}
lies{ }over{ }exactly{ }\begin{math}\mathnormal{p}^{\kappa_{*}+4\mathnormal{b}_{0}}\mathnormal{c}_{\mathnormal{i}}\end{math},{ }with{ }level-zero{ }depth{ }\begin{math}\mathnormal{D}\end{math}
and{ }order{ }at{ }least{ }\begin{math}\mathnormal{D}\end{math}{ }on{ }the{ }far{ }negative{ }jumps.{ }The{ }remaining{ }orders{ }follow
the{ }standard{ }level-two{ }profile{ }\begin{math}\mathrm{st}_{2}\end{math}.{ }This{ }subtraction{ }is{ }valid{ }even{ }when{ }the
preceding{ }cut{ }is{ }\begin{math}\mathnormal{i}\end{math}{ }itself,{ }since{ }only{ }its{ }lifting{ }ideal{ }was{ }used.

Increase{ }the{ }depth{ }at{ }level{ }one{ }from{ }zero{ }to{ }\begin{math}3\eta\end{math},{ }and{ }for
\begin{math}\mathnormal{a}\geq2\end{math}{ }increase{ }it{ }to{ }\begin{math}-\mathnormal{u}+3\eta\mathbf1_{\mathnormal{a}\leq5}\end{math}.{ }At{ }level{ }one
all{ }jumps{ }of{ }the{ }leading{ }side{ }satisfy{ }\begin{math}\mathnormal{u} \geq -\eta\end{math},{ }so{ }standard
order{ }zero{ }suffices{ }for{ }(D.71).{ }At{ }zero{ }the{ }low{ }jumps{ }require{ }only
zero{ }and{ }the{ }far{ }jumps{ }have{ }the{ }stronger{ }order{ }\begin{math}\mathnormal{D}\end{math}.{ }At{ }higher
levels{ }the{ }required{ }bound{ }is{ }\begin{math}-\mathnormal{u}\end{math}.{ }The{ }new{ }steps{ }have{ }the{ }same
interval{ }bounds{ }as{ }the{ }ordinary{ }lifts.{ }Thus{ }both{ }sides{ }can{ }be{ }put
over{ }exponent{ }\begin{math}25\kappa_{*}\end{math}{ }because
\begin{displaymath}
 \kappa_{*}+4\mathnormal{b}_{0}+6(98\mathnormal{k}+2\mathnormal{L}_{\mathnormal{p}})\leq25\kappa_{*} .
\end{displaymath}

\paragraph{Checking the comparisons.}
In{ }(D.69){ }an{ }ordinary{ }depth{ }gives{ }at{ }least{ }\begin{math}1+\eta\mathbf1_{\mathnormal{a}\leq5}-\mathnormal{A}_{\mathnormal{a}}\end{math}.
For{ }the{ }exceptional{ }leading{ }depth{ }at{ }zero{ }the{ }sum{ }is{ }at{ }least
\begin{math}\mathnormal{D}+\mathnormal{u}+1-\mathnormal{s}_{\mathnormal{i}}-\eta > 0\end{math}{ }by{ }\begin{math}-\mathnormal{u} \leq \mathnormal{b}+\mathnormal{W}\end{math}{ }and{ }\begin{math}\mathnormal{s}_{\mathnormal{i}} \leq \mathnormal{b}/\mathnormal{p}\end{math}.
At{ }level{ }one{ }it{ }is{ }at{ }least{ }\begin{math}\mathnormal{u}+2\eta+1 > 0\end{math},{ }and{ }from{ }level{ }two{ }on
the{ }extra{ }\begin{math}3\eta\end{math}{ }covers{ }\begin{math}\mathnormal{A}_{\mathnormal{a}}\end{math}.
For{ }(D.70){ }with{ }ordinary{ }leader{ }take{ }the{ }current{ }third{ }point.
Below{ }\begin{math}\mathnormal{l}\end{math}{ }the{ }moving{ }jump{ }is{ }\begin{math}\mathnormal{v} \geq -\eta\end{math}{ }and{ }\begin{math}-\mathnormal{v}-\mathnormal{A}_{\mathnormal{a}}\leq0\end{math}.
From{ }\begin{math}\mathnormal{l}\end{math}{ }on,{ }the{ }two{ }moving{ }orders{ }have{ }minimum{ }at{ }least{ }\begin{math}-\mathnormal{v}-\eta\end{math}
through{ }\begin{math}\mathnormal{l}+2\leq4\end{math}{ }and{ }at{ }least{ }\begin{math}-\mathnormal{v}\end{math}{ }afterwards.{ }These{ }losses{ }are
covered{ }by{ }the{ }ordinary{ }depth.
With{ }the{ }exceptional{ }leader{ }use{ }the{ }third{ }point{ }from{ }\begin{math}\mathnormal{i}-2\end{math},{ }whose
shift{ }is{ }zero.{ }The{ }transported{ }third{ }order{ }is{ }zero{ }at{ }\begin{math}\mathnormal{a} = 0,1\end{math}.
At{ }zero{ }the{ }sum{ }is{ }at{ }least{ }\begin{math}\mathnormal{D}-\mathnormal{v}-\eta > 0\end{math}.{ }At{ }one{ }\begin{math}\mathnormal{v} \leq \eta\end{math},{ }so
the{ }moving{ }minimum{ }is{ }at{ }least{ }\begin{math}-2\eta\end{math}{ }and{ }the{ }sum{ }at{ }least{ }\begin{math}\eta\end{math}.
Thereafter{ }the{ }third{ }order{ }is{ }\begin{math}-\mathnormal{w}\end{math}{ }and{ }\begin{math}3\eta\end{math}{ }covers{ }the{ }moving
loss{ }until{ }both{ }orders{ }become{ }standard.{ }This{ }proves{ }(D.69)-(D.70)
on{ }every{ }orbit.{ }The{ }total{ }exponent{ }satisfies
\begin{displaymath}
 51\kappa_{*}\leq10^{4} \mathnormal{k}\big(\lfloor\log_{\mathnormal{p}}(2\mathnormal{b})\rfloor+1\big)
 \leq10^{4}km ,
\end{displaymath}
since{ }\begin{math}\mathnormal{W}_{1} \leq \mathnormal{b}\end{math},{ }\begin{math}\mathnormal{L}_{\mathnormal{p}} \leq \lfloor\log_{\mathnormal{p}}(2\mathnormal{b})\rfloor+1\end{math}{ }and
\begin{math}\log_{2}(4\mathnormal{B}) < \mathnormal{m}\end{math}.

\arithmeticsubsection{Large unramified primes with \texorpdfstring{\begin{math}\lambda < \mathnormal{H}^{3}\end{math}}{lambda below H cubed}}

Here{ }\begin{math}\mathnormal{A} = 2(\lambda+1)\leq2\mathnormal{H}^{3}\end{math}{ }and{ }\begin{math}pA > 4\mathnormal{B}\end{math}{ }from{ }the{ }factorial{ }in
\begin{math}\mathnormal{A}_{\mathrm{crys}}\end{math}.{ }The{ }scales{ }imply{ }\begin{math}\mathnormal{p} > 2\mathnormal{B}/\mathnormal{H}^{3} > 9\mathnormal{G}_{2}\end{math},
\begin{math}\beta_{\mathnormal{i}}+\mathnormal{W}+\eta \leq (\mathnormal{p}-3)\mathnormal{A}\end{math}{ }and{ }\begin{math}6(\mathnormal{A}+\eta+\mathnormal{W}) < \beta_{\mathnormal{i}}\end{math}.
There{ }is{ }no{ }nonzero{ }multiple{ }of{ }\begin{math}\mathnormal{p}\end{math}{ }within{ }\begin{math}6(\mathnormal{A}+\eta+\mathnormal{W})\end{math}{ }of
\begin{math}0,\pm\beta_{\mathnormal{i}}\end{math}.{ }For{ }zero{ }and{ }a{ }thin{ }center{ }the{ }absolute{ }value{ }would
be{ }\begin{math}< \mathnormal{p}\end{math}.{ }For{ }a{ }thick{ }center{ }the{ }absolute{ }value{ }would{ }lie{ }in
\begin{math}(\mathnormal{B}-30\mathnormal{H}^{3},\mathnormal{B}+30\mathnormal{H}^{3}]\end{math},{ }and{ }the{ }extra{ }product{ }in{ }\begin{math}\mathnormal{A}_{\mathrm{crys}}\end{math}
would{ }give{ }\begin{math}\lambda \geq \mathnormal{H}^{3}\end{math}.

Write{ }\begin{math}\mathnormal{r}(\mathnormal{t})\end{math}{ }for{ }the{ }profile{ }\begin{math}\mathnormal{t}-\mathnormal{u}\end{math}{ }at{ }zero{ }and{ }\begin{math}-\mathnormal{u}\end{math}{ }above.
Equation{ }(D.68){ }with{ }\begin{math}\mathnormal{h} = \mathnormal{A}\end{math}{ }gives{ }\begin{math}\mathnormal{E}^{\mathnormal{A}}\end{math}{ }at{ }every{ }letter{ }of{ }all{ }three
extensions.{ }Divide{ }to{ }start{ }over{ }unscaled{ }constants{ }at{ }profile
\begin{math}\mathnormal{r}(-\mathnormal{A})\end{math}.{ }By{ }the{ }shifted{ }kernel-jump{ }bound{ }each{ }step{ }in{ }raising{ }the{ }first{ }two{ }depths{ }to
\begin{math}\mathnormal{r}(2\mathnormal{A}+\eta)\end{math}{ }and{ }the{ }third{ }to{ }\begin{math}\mathnormal{r}(\mathnormal{A})\end{math}{ }lies{ }in{ }the{ }indicated
neighborhoods.{ }At{ }level{ }zero{ }these{ }steps{ }cost{ }zero.{ }By{ }(D.67)
the{ }first{ }two{ }orders{ }and{ }the{ }third{ }order{ }at{ }level{ }zero{ }can{ }be{ }taken{ }as
\begin{displaymath}
 \mathnormal{o}_{0}(\mathnormal{u}) =
 \begin{cases}2\mathnormal{A}+\eta-\mathnormal{u}&\mathnormal{u} < -\mathnormal{A},\\
 \min(0,2\mathnormal{A}+\eta-\mathnormal{u})&\mathnormal{u} \geq -\mathnormal{A},\end{cases}
 \qquad
 \mathnormal{z}_{0}(\mathnormal{w}) =
 \begin{cases}\mathnormal{A}-\mathnormal{w}&\mathnormal{w} < -\mathnormal{A},\\
 \min(0,\mathnormal{A}-\mathnormal{w})&\mathnormal{w} \geq -\mathnormal{A}.\end{cases}
\end{displaymath}
In{ }particular{ }\begin{math}\mathnormal{o}_{0}(\mathnormal{u}) \geq -\mathnormal{u}-\mathnormal{A}\end{math},{ }\begin{math}\mathnormal{o}_{0}(\mathnormal{u}) \geq -\mathnormal{u}\end{math}{ }on{ }the{ }far{ }jumps,
and{ }\begin{math}\mathnormal{z}_{0}(\mathnormal{w}) \geq -\mathnormal{w}-\mathnormal{A}\end{math}.{ }At{ }higher{ }levels{ }the{ }profiles{ }remain{ }standard.
Make{ }every{ }letter{ }a{ }cut.

\paragraph{Two vanishing cases.}
If{ }both{ }sides{ }miss{ }\begin{math}[-\mathnormal{A},0)\end{math}{ }then{ }\begin{math}\mathnormal{o}_{0}(\mathnormal{u}) \geq -\mathnormal{u}\end{math}{ }everywhere.{ }Let{ }the
negative{ }far{ }side{ }lead,{ }with{ }level-zero{ }order{ }at{ }least{ }zero{ }since
\begin{math}\mathnormal{u} \leq \eta\end{math}.{ }Keep{ }the{ }third{ }order{ }\begin{math}\mathnormal{r}(-\mathnormal{A})\end{math}.{ }Both{ }sums{ }in{ }(D.69){ }at
zero{ }are{ }at{ }least{ }\begin{math}\mathnormal{A}+\eta+1\end{math}.{ }In{ }(D.70){ }the{ }moving{ }order{ }is{ }at{ }least
\begin{math}\min(-\mathnormal{v},0)\end{math}{ }with{ }\begin{math}\mathnormal{v} \geq -\eta\end{math},{ }giving{ }at{ }least{ }\begin{math}\mathnormal{A}+1\end{math}.
At{ }level{ }one{ }the{ }transported{ }moving{ }order{ }is{ }also{ }\begin{math}\geq -\mathnormal{v}\end{math}{ }and
every{ }higher{ }sum{ }is{ }at{ }least{ }one.{ }For{ }the{ }tested{ }row{ }the{ }interval
condition{ }holds{ }if{ }\begin{math}\lambda < \mathnormal{H}/5\end{math},{ }since{ }\begin{math}\mathnormal{A} < \mathnormal{H}/2\end{math}{ }eventually.

For{ }the{ }dual{ }Tate{ }block{ }\begin{math}\mathnormal{S}\end{math}{ }the{ }jumps{ }are{ }in{ }\begin{math}[-\eta,0]\end{math}.
Pull{ }its{ }extension{ }back{ }along{ }\begin{math}\mathbf{Z}_{\mathnormal{p}} \to \mathnormal{Z}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{S})\end{math}{ }taking
\begin{math}1\end{math}{ }to{ }the{ }chosen{ }parameter.{ }All{ }weights{ }in{ }the{ }convention{ }of [\bref{29}]
are{ }nonnegative{ }and{ }the{ }quotient{ }is{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}.{ }Thus [\bref{29}, Theorem{ }3.14{ }and{ }Remark{ }3.15(1)] give{ }a{ }lift{ }of{ }\begin{math}1\end{math}{ }on{ }the{ }Kisin
evaluation.{ }Map{ }it{ }forward,{ }project{ }to{ }the{ }letter{ }and{ }raise{ }the
depth{ }from{ }\begin{math}\mathnormal{r}(0)\end{math}{ }to{ }\begin{math}\mathnormal{r}(2\mathnormal{A}+\eta)\end{math}{ }freely.{ }Transport{ }this{ }lift
from{ }the{ }preceding{ }letter{ }by{ }one{ }Frobenius.{ }At{ }zero{ }the{ }depth{ }is
now{ }one,{ }at{ }one{ }it{ }is{ }\begin{math}2\mathnormal{A}+\eta-\mathnormal{v}\end{math}.{ }Raise{ }the{ }former{ }freely{ }to
\begin{math}2\mathnormal{A}+\eta-\mathnormal{v}\end{math}.{ }This{ }gives{ }\begin{math}\mathnormal{S}\end{math}-orders{ }zero{ }at{ }zero{ }and{ }\begin{math}-\mathnormal{v}\end{math}{ }above,
with{ }depths{ }\begin{math}2\mathnormal{A}+\eta-\mathnormal{v}\end{math}{ }at{ }zero{ }and{ }one,{ }\begin{math}-\mathnormal{v}\end{math}{ }thereafter.
Use{ }the{ }original{ }\begin{math}\mathnormal{T}\end{math}{ }lift{ }and{ }keep{ }the{ }third{ }order{ }\begin{math}\mathnormal{r}(-\mathnormal{A})\end{math}.

Let{ }\begin{math}\mathnormal{S}\end{math}{ }lead.{ }At{ }zero{ }(D.69){ }gives{ }respectively
\begin{math}\mathnormal{A}+\eta+\mathnormal{v}+1 \geq \mathnormal{A}+1\end{math}{ }and{ }\begin{math}\eta+1\end{math},{ }using{ }\begin{math}\mathnormal{v} \geq -\eta\end{math}{ }and
\begin{math}\mathnormal{o}_{0}(\mathnormal{u}) \geq -\mathnormal{u}-\mathnormal{A}\end{math}.{ }When{ }the{ }\begin{math}\mathnormal{T}\end{math}{ }far{ }sign{ }is{ }positive{ }at{ }the{ }current
letter,{ }use{ }the{ }direct{ }third{ }point{ }in{ }(D.70).{ }Then{ }\begin{math}\mathnormal{u} \geq -\eta\end{math}{ }and
\begin{math}\min(\mathnormal{o}_{0}(\mathnormal{u}),0) \geq -\mathnormal{u}-\mathnormal{A}-\eta\end{math},{ }giving{ }at{ }least{ }one.{ }At{ }level{ }one{ }the
moving{ }loss{ }is{ }at{ }most{ }\begin{math}\mathnormal{A}\end{math}{ }against{ }an{ }extra{ }\begin{math}2\mathnormal{A}+\eta\end{math}{ }of{ }depth.
If{ }the{ }\begin{math}\mathnormal{T}\end{math}{ }far{ }sign{ }is{ }negative,{ }use{ }the{ }transported{ }third{ }point.
At{ }zero{ }\begin{math}\mathnormal{u} \leq \eta\end{math},{ }so{ }the{ }sum{ }is{ }at{ }least
\begin{math}2\mathnormal{A}+\eta-\mathnormal{v}-\mathnormal{A}-\eta = \mathnormal{A}-\mathnormal{v} > 0\end{math}.{ }At{ }level{ }one{ }the{ }third{ }and{ }moving{ }orders
are{ }at{ }least{ }\begin{math}-\mathnormal{w}-\mathnormal{A}\end{math}{ }and{ }\begin{math}-\mathnormal{u}-\mathnormal{A}\end{math},{ }giving{ }at{ }least{ }\begin{math}\eta+1\end{math}.
Above{ }one{ }the{ }sum{ }is{ }one.{ }This{ }proves{ }vanishing{ }at{ }all{ }precisions.

\arithmeticsubsection{The colength for a single depth and a single order}

For{ }the{ }remaining{ }row{ }we{ }need{ }a{ }submodule{ }of{ }the{ }\emph{tested}
cocycles{ }that{ }works{ }for{ }every{ }\begin{math}\mathnormal{T}\end{math},{ }pairing{ }and{ }precision.
We{ }remain{ }in{ }the{ }unramified{ }branch:{ }\begin{math}\mathnormal{e} = 1\end{math},{ }\begin{math}\mathnormal{E} = \mathnormal{z}+\mathnormal{p}\end{math}{ }and
\begin{math}\mathfrak{S}/(\mathnormal{E}) = \Lambda\end{math}{ }throughout{ }the{ }colength{ }argument.
Let{ }\begin{math}\mathnormal{m}_{\mathnormal{i}}(\mathnormal{u})\end{math}{ }be{ }the{ }multiplicity{ }of{ }the{ }jump{ }\begin{math}\mathnormal{u}\end{math}{ }on{ }letter{ }\begin{math}\mathnormal{i}\end{math},
summed{ }over{ }the{ }coefficient{ }embeddings.{ }We{ }will{ }first{ }use{ }this
notation{ }on{ }an{ }arbitrary{ }kernel{ }or{ }extension{ }lattice.

\paragraph{Primitive relation.}
Fix{ }an{ }order{ }profile{ }\begin{math}\mathnormal{c}\end{math}{ }with{ }\begin{math}\mathnormal{c}_{\mathnormal{a}}(\mathnormal{v}) > \mathnormal{c}_{\mathnormal{a}}(\mathnormal{u})\end{math}{ }for{ }every{ }smaller
jump{ }\begin{math}\mathnormal{v} < \mathnormal{u}\end{math}{ }on{ }\begin{math}\mathnormal{i}-\mathnormal{a}\end{math}.{ }For{ }\begin{math}\mathnormal{f}_{\mathnormal{v}} \mathnormal{m}_{\mathnormal{i}-\mathnormal{a}}(\mathnormal{u})+1\end{math}{ }localized{ }points{ }of
orders{ }\begin{math}\mathnormal{c}\end{math}{ }there{ }is{ }a{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}-linear{ }combination{ }with{ }one
coefficient{ }one{ }that{ }splits{ }as{ }a{ }sum{ }of{ }two{ }points.{ }One{ }has{ }all
level-zero{ }orders{ }increased{ }by{ }one,{ }and{ }the{ }other{ }has{ }the{ }single
order{ }\begin{math}(\mathnormal{a},\mathnormal{u})\end{math}{ }increased{ }by{ }one.{ }Both{ }retain{ }every{ }other{ }order.

To{ }prove{ }this{ }choose{ }leading{ }forms{ }of{ }type{ }\begin{math}\mathnormal{u}\end{math}{ }modulo{ }smaller{ }types.
The{ }number{ }needed{ }is{ }at{ }most{ }\begin{math}\mathnormal{m}_{\mathnormal{i}-\mathnormal{a}}(\mathnormal{u})\end{math}{ }since{ }the{ }filtration{ }is
split{ }over{ }the{ }de{ }Rham{ }field{ }after{ }expanding{ }the{ }coefficient{ }action.
Divide{ }the{ }form{ }values{ }by{ }\begin{math}\mathnormal{t}^{\mathnormal{c}_{\mathnormal{a}}(\mathnormal{u})}\end{math}{ }and{ }reduce{ }modulo{ }\begin{math}\mathnormal{t}\end{math}.{ }Regard
the{ }resulting{ }rows{ }as{ }vectors{ }over{ }\begin{math}\mathbf{C}_{\mathnormal{p}}\end{math}.{ }Select{ }independent
rows{ }spanning{ }them{ }with{ }maximal{ }absolute{ }determinant{ }in{ }independent
columns.{ }By{ }Cramer's{ }rule{ }every{ }row{ }is{ }a{ }combination{ }of{ }the{ }selected
ones{ }with{ }integral{ }coefficients.{ }Lift{ }the{ }coefficients{ }to{ }\begin{math}\mathcal{A}\end{math}
via{ }\begin{math}\theta_{\mathnormal{a}}\end{math}{ }and{ }take{ }the{ }differences{ }from{ }the{ }corresponding
combinations{ }of{ }selected{ }points.{ }All{ }orders{ }are{ }retained{ }and{ }the
leading{ }residues{ }vanish.{ }Smaller{ }types{ }already{ }have{ }the{ }needed
order.{ }Applying{ }\begin{math}\mathcal{R}\end{math}{ }gives{ }these{ }relations{ }with{ }coefficients
in{ }\begin{math}\mathfrak{S}\end{math},{ }since{ }the{ }original{ }points{ }are{ }fixed{ }by{ }the{ }retraction
and{ }\begin{math}\mathcal{R}\end{math}{ }commutes{ }with{ }their{ }\begin{math}\mathfrak{S}\end{math}-coordinates.
Include{ }the{ }identity{ }coefficient{ }vectors{ }for{ }the{ }selected{ }points
themselves.{ }Reduce{ }each{ }of{ }the{ }resulting{ }coefficient{ }vectors{ }modulo
\begin{math}\mathnormal{E}\end{math}.{ }It{ }is{ }in{ }at{ }most
\begin{math}\mathnormal{m}_{\mathnormal{i}-\mathnormal{a}}(\mathnormal{u})\end{math}{ }copies{ }of{ }\begin{math}\mathfrak{S}/(\mathnormal{E}) = \Lambda\end{math},{ }of{ }total
\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}-rank{ }at{ }most{ }\begin{math}\mathnormal{f}_{\mathnormal{v}} \mathnormal{m}_{\mathnormal{i}-\mathnormal{a}}(\mathnormal{u})\end{math}.{ }There{ }is{ }consequently{ }a
relation{ }on{ }these{ }vectors{ }over{ }\begin{math}\mathbf{Q}_{\mathnormal{p}}\end{math}.{ }Divide{ }by{ }a{ }coefficient
of{ }smallest{ }valuation,{ }making{ }that{ }coefficient{ }exactly{ }one{ }and{ }all
others{ }elements{ }of{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}.{ }The{ }resulting{ }primitive{ }combination{ }of{ }the
original{ }points{ }is{ }a{ }sum{ }of{ }the{ }improved{ }residual{ }points{ }and
\begin{math}\mathnormal{E}\end{math}-multiples{ }of{ }the{ }selected{ }points,{ }as{ }asserted.{ }This{ }argument
also{ }handles{ }a{ }zero-dimensional{ }leading{ }space.

\paragraph{Depth quotient.}
For{ }a{ }depth{ }profile{ }\begin{math}\mathnormal{c} \geq \mathnormal{r}(0)\end{math}{ }let{ }\begin{math}\mathnormal{D}_{\mathnormal{i}}(\mathnormal{c})\end{math}{ }be{ }the{ }constants{ }at
letter{ }\begin{math}\mathnormal{i}\end{math}{ }admitting{ }a{ }lift{ }of{ }depth{ }\begin{math}\mathnormal{c}\end{math}{ }and{ }orders{ }\begin{math}\geq \mathnormal{r}(0)\end{math}.
Let{ }\begin{math}\mathnormal{c}'\end{math}{ }increase{ }only{ }\begin{math}\mathnormal{c}_{\mathnormal{a}}(\mathnormal{u})\end{math}{ }by{ }one,{ }with{ }the{ }strict{ }smaller-jump
condition{ }above.{ }Assume{ }each{ }open{ }interval
\begin{math}(\mathnormal{c}_{0}(\mathnormal{v}),\mathnormal{c}_{0}(\mathnormal{v})+\mathnormal{p}^{\mathnormal{a}})\end{math}{ }at{ }the{ }current{ }letter{ }contains{ }no{ }multiple{ }of
\begin{math}\mathnormal{p}\end{math},{ }including{ }zero.{ }Then
\[
 \NumberedFormula{\operatorname{length}_{\mathbf{Z}_{\mathnormal{p}}}\big(\mathnormal{D}_{\mathnormal{i}}(\mathnormal{c})/\mathnormal{D}_{\mathnormal{i}}(\mathnormal{c}')\big)
 \leq \mathnormal{f}_{\mathnormal{v}} \mathnormal{m}_{\mathnormal{i}-\mathnormal{a}}(\mathnormal{u})\big(\nu(\mathnormal{c}_{\mathnormal{a}}(\mathnormal{u}))+3\mathnormal{a}\big).}                 \tag{D.72}
\]
Here{ }the{ }multiplicity{ }is{ }that{ }of{ }the{ }kernel.{ }To{ }see{ }this,{ }let{ }\begin{math}\mathnormal{X}_{\mathnormal{c}}\end{math}
be{ }points{ }defining{ }\begin{math}\mathnormal{D}_{\mathnormal{i}}(\mathnormal{c})\end{math}{ }and{ }\begin{math}\mathnormal{M}_{\mathnormal{c}}\end{math}{ }kernel{ }points{ }of{ }orders{ }\begin{math}\mathnormal{c}\end{math}.
The{ }projected{ }quotient{ }is{ }a{ }quotient{ }of
\begin{math}\mathnormal{Q}_{\mathnormal{c}} = \mathnormal{X}_{\mathnormal{c}}/(\mathnormal{X}_{\mathnormal{c}'}+\mathnormal{M}_{\mathnormal{c}})\end{math}.{ }The{ }step{ }operator{ }shows{ }that
\begin{math}\mathnormal{p}^{\nu(\mathnormal{c}_{\mathnormal{a}}(\mathnormal{u}))+3\mathnormal{a}}\mathnormal{Q}_{\mathnormal{c}} = 0\end{math}{ }since{ }its{ }correction{ }lies{ }in{ }\begin{math}\mathnormal{M}_{\mathnormal{c}}\end{math}.
We{ }bound{ }\begin{math}\mathnormal{Q}_{\mathnormal{c}}[\mathnormal{p}]\end{math}{ }without{ }any{ }finiteness{ }assumption{ }on{ }\begin{math}\mathnormal{X}_{\mathnormal{c}}\end{math}.

Take{ }\begin{math}\mathnormal{f}_{\mathnormal{v}} \mathnormal{m}_{\mathnormal{i}-\mathnormal{a}}(\mathnormal{u})+1\end{math}{ }lifts{ }of{ }elements{ }of{ }\begin{math}\mathnormal{Q}_{\mathnormal{c}}[\mathnormal{p}]\end{math}.{ }Their
\begin{math}\mathnormal{p}\end{math}-multiples{ }split{ }into{ }points{ }in{ }\begin{math}\mathnormal{X}_{\mathnormal{c}'}\end{math}{ }and{ }kernel{ }points{ }of
orders{ }\begin{math}\mathnormal{c}\end{math}.{ }Apply{ }the{ }primitive{ }relation{ }to{ }the{ }latter.{ }Absorb
the{ }summand{ }of{ }improved{ }order{ }\begin{math}(\mathnormal{a},\mathnormal{u})\end{math}{ }into{ }\begin{math}\mathnormal{X}_{\mathnormal{c}'}\end{math}.{ }For{ }the
corresponding{ }combination{ }\begin{math}\mathnormal{x}\end{math}{ }of{ }the{ }lifts{ }we{ }obtain
\begin{math}px-\mathnormal{w} \in \mathnormal{X}_{\mathnormal{c}'}\end{math},{ }with{ }\begin{math}\mathnormal{w}\end{math}{ }in{ }the{ }kernel{ }of{ }orders{ }\begin{math}\mathnormal{c}\end{math}{ }increased
by{ }one{ }at{ }every{ }level-zero{ }jump.
Let{ }\begin{math}\mathnormal{J}\end{math}{ }be{ }the{ }product{ }of{ }the{ }level-zero{ }operators{ }raising{ }these
depths{ }from{ }\begin{math}\mathnormal{c}_{0}(\mathnormal{v})+1\end{math}{ }to{ }\begin{math}\mathnormal{c}_{0}(\mathnormal{v})+\mathnormal{p}^{\mathnormal{a}}\end{math}.{ }The{ }hypothesis{ }gives{ }cost
zero.{ }If{ }\begin{math}\mathnormal{c}_{0}(\mathnormal{v})+1 > 0\end{math},{ }(D.67){ }gives{ }the{ }improved{ }order{ }at{ }that{ }jump.
Otherwise{ }the{ }target{ }is{ }\begin{math}\leq0\end{math}{ }since{ }the{ }interval{ }avoids{ }zero,{ }so
(D.67){ }gives{ }the{ }improved{ }order{ }again.{ }Thus
\begin{math}Jw = \mathnormal{E}^{\mathnormal{p}^{\mathnormal{a}}}\mathnormal{w}'\end{math}{ }with{ }\begin{math}\mathnormal{w}'\in \mathnormal{M}_{\mathnormal{c}}\end{math}.{ }On{ }this{ }chart
\begin{math}\mathnormal{E}^{\mathnormal{p}^{\mathnormal{a}}} = \mathnormal{E}_{\mathnormal{a}}+pr\end{math}{ }with{ }\begin{math}\mathnormal{r} \in \mathfrak{S}\end{math},{ }since{ }\begin{math}\mathnormal{E} = \mathnormal{z}+\mathnormal{p}\end{math}.
Use{ }this{ }same{ }additive{ }operator{ }\begin{math}\mathnormal{J}\end{math}{ }on{ }\begin{math}\mathnormal{w}\end{math},{ }\begin{math}\mathnormal{x}\end{math}{ }and{ }\begin{math}px-\mathnormal{w}\end{math}.
Its{ }scalar{ }coefficients{ }were{ }fixed{ }by{ }the{ }integer{ }steps,{ }independently
of{ }these{ }points.{ }Each{ }step{ }has{ }scalar{ }part{ }one{ }and{ }its{ }correction
on{ }\begin{math}\mathnormal{x}\end{math}{ }has{ }orders{ }\begin{math}\mathnormal{c}\end{math},{ }so{ }\begin{math}Jx-\mathnormal{x} \in \mathnormal{M}_{\mathnormal{c}}\end{math},{ }even{ }though{ }\begin{math}\mathnormal{x}\end{math}{ }need
not{ }meet{ }the{ }thresholds{ }used{ }to{ }improve{ }\begin{math}\mathnormal{w}\end{math}.{ }On{ }\begin{math}px-\mathnormal{w}\end{math}{ }every
step{ }retains{ }the{ }already{ }established{ }depth{ }\begin{math}\mathnormal{c}'\end{math}.
Put{ }\begin{math}\mathnormal{y} = rw'-(Jx-\mathnormal{x}) \in \mathnormal{M}_{\mathnormal{c}}\end{math}.{ }Additivity{ }gives{ }the{ }exact{ }equality
\begin{displaymath}
 \mathnormal{p}(\mathnormal{x}-\mathnormal{y}) = \mathnormal{J}(px-\mathnormal{w})+\mathnormal{E}_{\mathnormal{a}} \mathnormal{w}'.
\end{displaymath}
The{ }right{ }side{ }has{ }depth{ }\begin{math}\mathnormal{c}'\end{math}{ }since{ }the{ }first{ }term{ }retains{ }that
depth{ }and{ }the{ }other{ }has{ }orders{ }\begin{math}\geq \mathnormal{c}'\end{math}.{ }No{ }\begin{math}\mathnormal{E}_{\mathnormal{b}}\end{math}{ }divides{ }\begin{math}\mathnormal{p}\end{math},
so{ }\begin{math}\mathnormal{x}-\mathnormal{y}\end{math}{ }itself{ }has{ }depth{ }\begin{math}\mathnormal{c}'\end{math}{ }and{ }it{ }retained{ }the{ }required{ }orders.
This{ }gives{ }a{ }primitive{ }relation{ }in{ }\begin{math}\mathnormal{Q}_{\mathnormal{c}}[\mathnormal{p}]\end{math}.{ }Its{ }dimension{ }is{ }at{ }most
\begin{math}\mathnormal{f}_{\mathnormal{v}} \mathnormal{m}_{\mathnormal{i}-\mathnormal{a}}(\mathnormal{u})\end{math}.{ }If{ }a{ }module{ }\begin{math}\mathnormal{Q}\end{math}{ }is{ }annihilated{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{q}}\end{math},{ }multiplication
by{ }\begin{math}\mathnormal{p}\end{math}{ }injects{ }each{ }quotient
\begin{math}\ker(\mathnormal{p}^{\mathnormal{j}})/\ker(\mathnormal{p}^{\mathnormal{j}-1})\end{math}{ }into{ }the{ }preceding{ }quotient{ }for{ }\begin{math}\mathnormal{j}\geq2\end{math}.
Thus{ }a{ }finite{ }bound{ }on{ }\begin{math}\dim_{\mathbf{F}_{\mathnormal{p}}}\mathnormal{Q}[\mathnormal{p}]\end{math}{ }proves{ }both
finiteness{ }of{ }\begin{math}\mathnormal{Q}\end{math}{ }and
\begin{math}\operatorname{length}_{\mathbf{Z}_{\mathnormal{p}}}\mathnormal{Q} \leq \mathnormal{q}\dim_{\mathbf{F}_{\mathnormal{p}}}\mathnormal{Q}[\mathnormal{p}]\end{math}.
This{ }proves{ }(D.72){ }without{ }assuming{ }\begin{math}\mathnormal{X}_{\mathnormal{c}}\end{math}{ }or{ }\begin{math}\mathnormal{Q}_{\mathnormal{c}}\end{math}{ }finite{ }in{ }advance.
For{ }\begin{math}\mathnormal{a} = 0\end{math}{ }the{ }operator{ }\begin{math}\mathnormal{J}\end{math}{ }is{ }empty,{ }\begin{math}\mathnormal{p}^{\mathnormal{a}} = 1\end{math}{ }and{ }\begin{math}\mathnormal{r} = 0\end{math}{ }in{ }the
same{ }argument;{ }if{ }\begin{math}\mathnormal{q} = 0\end{math},{ }the{ }annihilator{ }already{ }gives{ }\begin{math}\mathnormal{Q}_{\mathnormal{c}} = 0\end{math}.
To{ }reach{ }an{ }antitone{ }target,{ }always{ }raise
the{ }smallest{ }jump{ }still{ }below{ }target.{ }Every{ }smaller{ }jump{ }has{ }then
reached{ }its{ }own{ }target,{ }which{ }is{ }strictly{ }above{ }the{ }current{ }value
being{ }increased.

\arithmeticsubsection{One submodule for every test}

Apply{ }the{ }argument{ }to{ }the{ }universal{ }extension{ }parametrized{ }by
\begin{math}\mathnormal{Z}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{S})\end{math},{ }sending{ }each{ }parameter{ }to{ }its{ }own{ }cocycle.{ }Write
\begin{displaymath}
 \mathnormal{n}_{\mathnormal{i}} = \mathnormal{f}_{\mathnormal{v}}\sum_{|\mathnormal{v}|\leq \eta} \mathnormal{m}_{\mathnormal{i}}(\mathnormal{v}),\qquad
 \mathnormal{r}_{\mathnormal{i}} = \mathnormal{f}_{\mathnormal{v}}\sum_{\mathnormal{v}} \mathnormal{m}_{\mathnormal{i}}(\mathnormal{v})
\end{displaymath}
for{ }the{ }kernel{ }\begin{math}\mathnormal{S}\end{math}.{ }Every{ }constant{ }has{ }a{ }point{ }of{ }depth{ }\begin{math}\mathnormal{r}(2\mathnormal{A}+\eta)\end{math}
and{ }orders{ }at{ }least{ }\begin{math}\mathnormal{r}(-\eta)\end{math},{ }by{ }the{ }formula{ }for{ }\begin{math}\mathnormal{o}_{0}\end{math}{ }and{ }the
absence{ }of{ }far{ }jumps{ }in{ }\begin{math}[-\mathnormal{A},0)\end{math}.{ }Every{ }\begin{math}\mathnormal{p}^{\mathnormal{A}}\end{math}-multiple{ }has{ }the
same{ }depth{ }and{ }orders{ }at{ }least{ }\begin{math}\mathnormal{r}(0)\end{math},{ }by{ }(D.68){ }with{ }\begin{math}\mathnormal{s} = \mathnormal{A},\mathnormal{b} = 0\end{math}
and{ }the{ }free{ }depth{ }steps.

Raise{ }the{ }orders{ }in{ }stages{ }\begin{math}\mathnormal{r}(\mathnormal{t})\end{math}{ }to{ }\begin{math}\mathnormal{r}(\mathnormal{t}+1)\end{math}{ }for{ }\begin{math}-\eta \leq \mathnormal{t} < 0\end{math},
holding{ }the{ }depth{ }fixed.{ }The{ }stage{ }quotient{ }of{ }projected{ }constants
is{ }annihilated{ }by{ }\begin{math}\mathnormal{p}^{\mathnormal{A}}\end{math}.{ }At{ }the{ }jump{ }\begin{math}\mathnormal{t}\end{math},{ }use{ }the{ }primitive{ }relation
for{ }the{ }extension{ }on{ }\begin{math}\mathnormal{f}_{\mathnormal{v}} \mathnormal{m}_{\mathnormal{i}}(\mathnormal{t})+1\end{math}{ }lifts.{ }The{ }trivial{ }quotient{ }adds
no{ }multiplicity{ }at{ }negative{ }jumps.{ }Both{ }summands{ }gain{ }the{ }order{ }at
\begin{math}\mathnormal{t}\end{math}.{ }At{ }\begin{math}\mathnormal{v} < \mathnormal{t}\end{math},{ }the{ }old{ }order{ }is{ }positive,{ }hence{ }improves{ }to
\begin{math}2\mathnormal{A}+\eta-\mathnormal{v}\end{math}{ }by{ }the{ }invariant-constant{ }rule.{ }At{ }\begin{math}\mathnormal{v} > \mathnormal{t}\end{math}{ }the{ }required
\begin{math}\mathnormal{t}+1-\mathnormal{v}\end{math}{ }is{ }nonpositive,{ }and{ }the{ }depth{ }gives{ }this{ }bound{ }by{ }the{ }same
rule.{ }The{ }combination{ }retains{ }depth{ }since{ }its{ }coefficients{ }are{ }in
\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}.{ }If{ }\begin{math}\mathnormal{t}\end{math}{ }is{ }absent{ }this{ }argument{ }needs{ }no{ }relation.
The{ }stage{ }costs{ }at{ }most{ }\begin{math}Af_{\mathnormal{v}} \mathnormal{m}_{\mathnormal{i}}(\mathnormal{t})\end{math}{ }by{ }the{ }\begin{math}\mathnormal{p}\end{math}-torsion{ }dimension
bound.{ }The{ }total{ }for{ }orders{ }is{ }at{ }most{ }\begin{math}An_{\mathnormal{i}}\end{math}.

Let{ }\begin{math}\varepsilon_{\mathnormal{i}}\end{math}{ }denote{ }the{ }far{ }sign{ }of{ }\begin{math}\mathnormal{S}\end{math}.{ }If{ }it{ }is{ }positive,
keep{ }the{ }current{ }depth.{ }Otherwise{ }let{ }\begin{math}\mathnormal{N}_{\mathnormal{i}}\end{math}{ }be{ }the{ }least{ }multiple
of{ }\begin{math}\mathnormal{p}\end{math}{ }at{ }least{ }\begin{math}\beta_{\mathnormal{i}}+\mathnormal{W}+2\mathnormal{A}\end{math}.{ }Bring{ }all{ }level-zero{ }depths{ }to
\begin{math}\mathnormal{N}_{\mathnormal{i}}\end{math},{ }first{ }lowering{ }any{ }that{ }exceed{ }it.{ }This{ }is{ }still{ }at{ }least
\begin{math}-\mathnormal{v}\end{math}{ }everywhere.{ }The{ }interval{ }condition{ }in{ }(D.72){ }is{ }automatic{ }for
\begin{math}\mathnormal{a} = 0\end{math}.{ }A{ }far{ }negative{ }jump{ }incurs{ }zero{ }cost{ }since{ }a{ }multiple{ }of
\begin{math}\mathnormal{p}\end{math}{ }in{ }\begin{math}[2\mathnormal{A}+\eta-\mathnormal{v},\mathnormal{N}_{\mathnormal{i}})\end{math}{ }would{ }be{ }at{ }most{ }\begin{math}\mathnormal{N}_{\mathnormal{i}}-\mathnormal{p}\end{math}{ }and{ }hence{ }in
the{ }excluded{ }neighborhood{ }of{ }\begin{math}\beta_{\mathnormal{i}}\end{math}.{ }At{ }a{ }low{ }jump{ }the{ }cost
per{ }multiplicity{ }is{ }at{ }most{ }\begin{math}\mathnormal{v}_{\mathnormal{p}}(\mathnormal{N}_{\mathnormal{i}}!) \leq \mathnormal{A}+1\end{math}.{ }Indeed
\begin{math}\mathnormal{N}_{\mathnormal{i}} < \beta_{\mathnormal{i}}+\mathnormal{W}+2\mathnormal{A}+\mathnormal{p} \leq (\mathnormal{p}-1)\mathnormal{A}+\mathnormal{p}\end{math},
so{ }\begin{math}\mathnormal{N}_{\mathnormal{i}} \leq (\mathnormal{p}-1)(\mathnormal{A}+1)\end{math}.{ }This{ }step{ }costs{ }at{ }most{ }\begin{math}(\mathnormal{A}+1)\mathnormal{n}_{\mathnormal{i}}\end{math}.

Now{ }increase{ }level{ }one{ }to
\begin{math}\mathnormal{W}+1-\mathnormal{v}+2\mathnormal{A}\mathbf1_{|\mathnormal{v}|\leq \eta}\end{math}.{ }This{ }is{ }antitone,{ }since{ }the
gap{ }from{ }far{ }negative{ }to{ }low{ }exceeds{ }\begin{math}2\mathnormal{A}\end{math}.{ }The{ }open{ }interval
\begin{math}(\mathnormal{N}_{\mathnormal{i}},\mathnormal{N}_{\mathnormal{i}}+\mathnormal{p})\end{math}{ }has{ }no{ }multiple{ }of{ }\begin{math}\mathnormal{p}\end{math},{ }so{ }(D.72){ }applies{ }at{ }\begin{math}\mathnormal{a} = 1\end{math}.
All{ }steps{ }are{ }in{ }the{ }excluded{ }neighborhoods{ }at{ }\begin{math}\mathnormal{i}-1\end{math},{ }hence{ }have
cost{ }three.{ }This{ }costs{ }at{ }most{ }\begin{math}3(\mathnormal{W}+1)\mathnormal{r}_{\mathnormal{i}-1}+6An_{\mathnormal{i}-1}\end{math}.
Finally{ }lower{ }the{ }level-zero{ }depth{ }to{ }\begin{math}\beta_{\mathnormal{i}}+\mathnormal{W}+2\mathnormal{A}\end{math}.

Let{ }\begin{math}\mathnormal{V}\end{math}{ }be{ }the{ }intersection{ }in{ }the{ }original{ }parameter{ }lattice{ }of
the{ }inverse{ }images{ }of{ }these{ }submodules{ }of{ }constants{ }at{ }all{ }letters.
Write{ }\begin{math}\mathnormal{U}\end{math}{ }for{ }the{ }parameter{ }lattice,{ }\begin{math}\pi_{\mathnormal{i}}\end{math}{ }for{ }a{ }projection
and{ }\begin{math}\mathnormal{L}_{\mathnormal{i}}\end{math}{ }for{ }the{ }corresponding{ }imposed{ }submodule.{ }The{ }kernel{ }of
\begin{math}\mathnormal{u} \mapsto (\pi_{\mathnormal{i}} \mathnormal{u} \bmod \mathnormal{L}_{\mathnormal{i}})_{\mathnormal{i}}\end{math}{ }is{ }exactly{ }\begin{math}\mathnormal{V}\end{math}.{ }Filtering{ }the
target{ }direct{ }sum{ }by{ }its{ }summands{ }and{ }intersecting{ }with{ }the{ }image
therefore{ }bounds{ }the{ }length{ }of{ }\begin{math}\mathnormal{U}/\mathnormal{V}\end{math}{ }by{ }the{ }sum{ }of{ }the{ }individual
lengths.{ }No{ }independence{ }of{ }the{ }projections{ }is{ }needed.{ }The{ }predecessor
permutes{ }the{ }letters,{ }so{ }the{ }two{ }terms{ }involving{ }\begin{math}\mathnormal{n}\end{math}{ }total
\begin{math}(8\mathnormal{A}+1)\sum_{\mathnormal{i}} \mathnormal{n}_{\mathnormal{i}}\end{math},{ }and{ }the{ }remaining{ }terms{ }total
\begin{math}3(\mathnormal{W}+1)\sum_{\mathnormal{i}} \mathnormal{r}_{\mathnormal{i}}\end{math}.{ }In{ }particular
\[
 \begin{split}
 \operatorname{length}_{\mathbf{Z}_{\mathnormal{p}}}\big(\mathnormal{Z}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{S})/\mathnormal{V}\big)
 &\leq \sum_{\mathnormal{i}}\big((2\mathnormal{A}+1)\mathnormal{n}_{\mathnormal{i}}+3(\mathnormal{W}+1)\mathnormal{r}_{\mathnormal{i}-1}+6An_{\mathnormal{i}-1}\big)\\
 &\leq 11\sum_{\mathnormal{i}}\big((\mathnormal{A}+1)\mathnormal{n}_{\mathnormal{i}}+(\mathnormal{W}+1)\mathnormal{r}_{\mathnormal{i}}\big).
 \end{split}                                                 \tag{D.73}
\]
The{ }construction{ }has{ }used{ }only{ }\begin{math}\mathnormal{S}\end{math},{ }its{ }windows{ }and{ }the{ }fixed
universal{ }extension.{ }Thus{ }\begin{math}\mathnormal{V}\end{math}{ }is{ }independent{ }of{ }\begin{math}\mathnormal{T}\end{math},{ }the{ }pairing
and{ }the{ }modulus{ }\begin{math}\mathnormal{p}^{\mathnormal{M}}\end{math}.

\paragraph{Unscaled cup on \begin{math}\mathnormal{V}\end{math}.}
Choose{ }the{ }\begin{math}\mathnormal{T}\end{math}{ }orders{ }\begin{math}\mathnormal{o}_{0}(\mathnormal{u})\end{math},{ }\begin{math}\mathnormal{T}\end{math}{ }depth{ }\begin{math}\mathnormal{r}(2\mathnormal{A}+\eta)\end{math}{ }and{ }third
orders{ }\begin{math}\mathnormal{z}_{0}(\mathnormal{w})\end{math}{ }at{ }zero{ }and{ }\begin{math}-\mathnormal{w}\end{math}{ }elsewhere.{ }For{ }a{ }parameter{ }in{ }\begin{math}\mathnormal{V}\end{math},
the{ }\begin{math}\mathnormal{S}\end{math}{ }points{ }have{ }the{ }depths{ }just{ }obtained{ }and{ }orders{ }\begin{math}-\mathnormal{v}\end{math}{ }at
every{ }level.{ }If{ }\begin{math}\varepsilon_{\mathnormal{i}} = -1\end{math}{ }we{ }may{ }increase{ }the{ }zero-level
order{ }to{ }\begin{math}\max(0,-\mathnormal{v})\end{math}{ }by{ }(D.67).{ }At{ }zero{ }the{ }first{ }sum{ }in{ }(D.69){ }is{ }at
least{ }\begin{math}\mathnormal{A}+\eta+1\end{math},{ }since{ }\begin{math}\mathnormal{z}_{0}(\mathnormal{w}) \geq -\mathnormal{w}-\mathnormal{A}\end{math}.{ }For{ }the{ }second{ }sum{ }use
\begin{math}\mathnormal{o}_{0}(\mathnormal{u}) \geq -\mathnormal{u}-\mathnormal{A}\end{math}.{ }At{ }ordinary{ }\begin{math}\mathnormal{S}\end{math}{ }depth{ }this{ }gives{ }\begin{math}\eta+1\end{math},{ }and{ }at
depth{ }\begin{math}\beta_{\mathnormal{i}}+\mathnormal{W}+2\mathnormal{A}\end{math}{ }it{ }gives{ }\begin{math}\beta_{\mathnormal{i}}+\mathnormal{W}+\mathnormal{v}+1\geq1\end{math}.
All{ }higher{ }same-cut{ }sums{ }are{ }at{ }least{ }one.

For{ }\begin{math}\varepsilon_{\mathnormal{i}} = 1\end{math}{ }let{ }\begin{math}\mathnormal{T}\end{math}{ }lead,{ }with{ }\begin{math}\mathnormal{u} \leq \eta\end{math}{ }and{ }level-zero
order{ }nonnegative.{ }Use{ }the{ }current{ }third{ }point.{ }At{ }zero{ }the{ }moving
minimum{ }is{ }at{ }least{ }\begin{math}\min(-\mathnormal{v},0)\end{math}{ }with{ }\begin{math}\mathnormal{v} \geq -\eta\end{math},{ }giving{ }at{ }least
\begin{math}\mathnormal{A}+1\end{math}{ }in{ }(D.70).{ }Above{ }zero{ }the{ }moving{ }orders{ }are{ }at{ }least{ }\begin{math}-\mathnormal{v}\end{math}.
For{ }\begin{math}\varepsilon_{\mathnormal{i}} = -1\end{math}{ }let{ }\begin{math}\mathnormal{S}\end{math}{ }lead,{ }and{ }take{ }the{ }third{ }point{ }from
the{ }previous{ }letter.{ }At{ }zero{ }its{ }transported{ }order{ }is{ }zero{ }and
the{ }\begin{math}\mathnormal{T}\end{math}{ }minimum{ }is{ }at{ }least{ }\begin{math}\min(-\mathnormal{u}-\mathnormal{A},0)\end{math},{ }giving{ }at{ }least{ }\begin{math}\mathnormal{A}\end{math}
since{ }\begin{math}\mathnormal{u} \leq \beta_{\mathnormal{i}}+\mathnormal{W}\end{math}.{ }At{ }level{ }one{ }the{ }sum{ }is{ }bounded{ }below{ }by
\begin{displaymath}
 \mathnormal{z}_{0}(-\mathnormal{u}-\mathnormal{v}-1)+\min(-\mathnormal{u},\mathnormal{o}_{0}(\mathnormal{u}))+\mathnormal{W}+1-\mathnormal{v}+2\mathnormal{A}\mathbf1_{|\mathnormal{v}|\leq \eta}.
\end{displaymath}
For{ }low{ }\begin{math}\mathnormal{v}\end{math}{ }the{ }first{ }two{ }terms{ }are{ }at{ }least{ }\begin{math}-\mathnormal{w}-\mathnormal{A}\end{math}{ }and{ }\begin{math}-\mathnormal{u}-\mathnormal{A}\end{math},
giving{ }\begin{math}\mathnormal{W}+2\end{math}.{ }For{ }far{ }\begin{math}\mathnormal{v}\end{math}{ }and{ }low{ }\begin{math}\mathnormal{u}\end{math}{ }we{ }have{ }\begin{math}|\mathnormal{w}| > \mathnormal{A}\end{math}{ }and
\begin{math}\mathnormal{z}_{0}(\mathnormal{w}) = \mathnormal{A}-\mathnormal{w}\end{math},{ }again{ }giving{ }at{ }least{ }\begin{math}\mathnormal{W}+2\end{math}.{ }For{ }two{ }far{ }jumps
the{ }opposite{ }signs{ }give{ }\begin{math}|\mathnormal{w}|\leq \mathnormal{W}+1\end{math},{ }so{ }\begin{math}\mathnormal{z}_{0}(\mathnormal{w}) \geq -\mathnormal{w}-(\mathnormal{W}+1)\end{math}
and{ }the{ }moving{ }minimum{ }is{ }at{ }least{ }\begin{math}-\mathnormal{u}\end{math},{ }giving{ }at{ }least{ }one.
Above{ }one{ }all{ }orders{ }are{ }standard.{ }This{ }proves{ }(D.70){ }and{ }hence
\begin{math}\mathnormal{V} \subset \mathcal{H}(\mathnormal{S})\end{math}{ }with{ }no{ }scaling.

Each{ }coefficient{ }embedding{ }contributes{ }to{ }one{ }letter.{ }Thus
\begin{math}\sum \mathnormal{n}_{\mathnormal{i}} \leq \mathnormal{f}_{\mathnormal{v}}[\mathnormal{O}:\mathbf{Z}_{\mathnormal{p}}]\mu\end{math}{ }and
\begin{math}\sum \mathnormal{r}_{\mathnormal{i}} \leq \mathnormal{f}_{\mathnormal{v}}[\mathnormal{O}:\mathbf{Z}_{\mathnormal{p}}]\mathnormal{R}\end{math}.{ }Normalized{ }length{ }of{ }a{ }finite
\begin{math}\mathnormal{O}\end{math}-module{ }is{ }its{ }\begin{math}\mathbf{Z}_{\mathnormal{p}}\end{math}-length{ }divided{ }by{ }\begin{math}[\mathnormal{O}:\mathbf{Z}_{\mathnormal{p}}]\end{math},
as{ }follows{ }by{ }taking{ }cardinalities.{ }Applying{ }(D.73){ }to{ }the{ }quotient{ }by
\begin{math}\mathcal{H}(\mathnormal{S})\end{math}{ }proves{ }the{ }asserted{ }length.{ }Here{ }\begin{math}\lambda \geq \mathnormal{H}/5\end{math}
gives{ }\begin{math}\mathnormal{A}+1 = 2\lambda+3\leq3\lambda\end{math}{ }and{ }\begin{math}\mathnormal{W}+1 \leq \mathnormal{k}\end{math}{ }for{ }large{ }squares.
In{ }the{ }annihilator{ }cases{ }(D.62){ }bounds{ }the{ }normalized{ }length{ }by{ }the
exponent{ }times{ }\begin{math}(1+ef_{\mathnormal{v}})\mathnormal{R}\end{math}.{ }Since{ }\begin{math}\mathnormal{J}+1 \leq \mathnormal{m}\end{math},{ }all{ }three{ }Kummer
cases{ }therefore{ }satisfy
\begin{displaymath}
 \frac{\operatorname{length}_{\mathnormal{O}}(\mathnormal{Z}_{\mathnormal{f}}^{1}(\mathnormal{K},\mathnormal{S})/\mathcal{H}(\mathnormal{S}))}
 {\operatorname{length}_{\mathnormal{O}}(\mathnormal{O}/pO)}
 \leq ef_{\mathnormal{v}}\,10^{5}(Rkm+\mu\lambda)
 \leq [\mathnormal{K}:\mathbf{Q}_{\mathnormal{p}}]\,\frac{\mathnormal{R}}{\mathnormal{x}_{\mathnormal{L}}}
       \,10^{6}\frac m\kappa\,\mathnormal{v}_{\mathnormal{p}}(\mathnormal{A}_{\mathrm{crys}}).
\end{displaymath}
For{ }the{ }last{ }inequality{ }use{ }\begin{math}\mathnormal{k}\leq2\lambda/(\kappa \mathnormal{t})\end{math},
\begin{math}\mathnormal{x}_{\mathnormal{L}} \leq \mathnormal{t}\end{math}{ }and{ }\begin{math}\mu \leq Rm/(\kappa \mathnormal{x}_{\mathnormal{L}})\end{math}.{ }This{ }establishes{ }the
Kummer{ }contribution{ }to{ }(D.66){ }on{ }the{ }stated{ }jump{ }and{ }scale
hypotheses,{ }including{ }a{ }common{ }submodule{ }in{ }the{ }only{ }branch
requiring{ }a{ }multiplicity{ }estimate.
\arithmeticsection{From the fitted character to the determinant, (D.74)-(D.76)}

Use{ }\begin{math}\mathnormal{v} = \mathnormal{v}_{\ell}\end{math}{ }with{ }\begin{math}\mathnormal{v}(\ell) = 1\end{math},{ }a{ }finite{ }coefficient{ }DVR{ }\begin{math}\mathnormal{O}\end{math},{ }uniformizer{ }\begin{math}\pi\end{math},
\begin{math}\mathnormal{e}_{\mathnormal{O}} = \mathnormal{v}_{\mathnormal{O}}(\ell)\end{math},{ }and{ }normalized{ }length{ }\begin{math}\lambda =\operatorname{length}_{\mathnormal{O}}/\mathnormal{e}_{\mathnormal{O}}\end{math}.
Write{ }\begin{math}\mathnormal{g}^{\mathnormal{c}} = cgc^{-1}\end{math}{ }and{ }\begin{math}\mathnormal{g}^{-} = (\mathnormal{g}^{\mathnormal{c}})^{-1}\end{math}{ }for{ }the{ }two{ }conjugate{ }conventions.
Here{ }\begin{math}\mathnormal{r}'\end{math}{ }is{ }\begin{math}\mathnormal{r}\end{math}{ }or{ }\begin{math}1\end{math},{ }\begin{math}\mathnormal{n} = \mathnormal{r}'+\mathnormal{t}'\end{math}{ }is{ }the{ }auxiliary{ }rank,{ }and{ }\begin{math}\chi\end{math}{ }is{ }cyclotomic.
Use{ }the{ }genuine{ }decomposition{ }of{ }calculation{ }D.16
\begin{displaymath}
 \mathnormal{N}_{\mathnormal{x}} = \rho_{\mathnormal{x}} \oplus \bigoplus_{0 \leq \mathnormal{e} < \mathnormal{t}'}\xi_{\mathnormal{e}},\qquad
 \rho_{\mathnormal{x}} = \mathnormal{T}_{\mathnormal{x}}\psi,\quad \xi_{\mathnormal{e}} = \chi^{-\mathnormal{e}},
\end{displaymath}
together{ }with{ }the{ }local{ }lattice{ }relations,{ }the{ }balanced{ }inequality{ }and{ }the{ }crystalline{ }error
(D.66).{ }Here{ }\begin{math}\psi\end{math}{ }is{ }the{ }inverse{ }avatar{ }of{ }the{ }relevant{ }twist.
The{ }following{ }deductions{ }keep{ }these{ }inputs{ }explicit.{ }In{ }particular{ }a{ }finite
Selmer{ }group{ }by{ }itself{ }supplies{ }no{ }uniform{ }estimate{ }on{ }its{ }length.

\arithmeticsubsection{Paired ray characters and the decrease of Selmer length}

Fix{ }\begin{math}\mathnormal{K} = \mathnormal{M}_{\ell} > rb_{\ell}\end{math}{ }and{ }ray{ }order{ }\begin{math}\mathnormal{q}_{0} = \ell^{\mathnormal{N}_{\mathrm{ray}}}\end{math}.
Enlarge{ }the{ }conjugation-stable{ }set{ }\begin{math}\mathnormal{T}\end{math}{ }of{ }places{ }required{ }to{ }split{ }by{ }primes
generating{ }the{ }ideal{ }class{ }group,{ }avoiding{ }the{ }inertia{ }sources{ }in{ }the
Frobenius{ }prescription.{ }This{ }is{ }possible{ }by{ }the{ }Hilbert{ }class{ }field{ }and
Chebotarev.{ }Adjoin{ }\begin{math}\mu_{\mathnormal{q}_{0}}\end{math}{ }and{ }\begin{math}\mathnormal{q}_{0}\end{math}-th{ }roots{ }of{ }generators{ }of{ }the
\begin{math}\mathnormal{T}\end{math}-units,{ }taking{ }the{ }normal{ }closure.{ }At{ }the{ }source{ }places{ }off{ }\begin{math}\ell\end{math}{ }these
are{ }roots{ }of{ }units{ }of{ }order{ }prime{ }to{ }the{ }residue{ }characteristic,{ }hence
unramified.{ }Any{ }prescribed{ }element{ }in{ }the{ }normal{ }closure{ }of{ }the{ }source
inertia{ }groups{ }acts{ }trivially{ }on{ }this{ }extension.{ }Thus{ }splitting{ }here{ }is
compatible{ }with{ }approximating{ }that{ }element{ }in{ }the{ }other{ }finite{ }quotients.
Chebotarev [\bref{69}, { }V.3.23] gives{ }a{ }degree-one{ }prime{ }\begin{math}\mathnormal{P}\end{math}{ }outside{ }the{ }exclusions
(primes{ }of{ }higher{ }residue{ }degree{ }have{ }density{ }zero).{ }Its{ }norm{ }is{ }\begin{math}1 \bmod \mathnormal{q}_{0}\end{math}.
The{ }localized{ }class{ }group{ }is{ }trivial,{ }so{ }the{ }ray{ }class{ }sequence{ }leaves
\begin{math}\mathnormal{k}_{\mathnormal{P}}^{\times}/\operatorname{im} \mathnormal{O}_{\mathnormal{E},\mathnormal{T}}^{\times}\end{math}{ }as{ }the{ }ray{ }group.{ }The{ }denominator
consists{ }of{ }\begin{math}\mathnormal{q}_{0}\end{math}-th{ }powers.{ }Take{ }the{ }cyclic{ }quotient{ }of{ }order{ }\begin{math}\mathnormal{q}_{0}\end{math},
apply{ }reciprocity [\bref{69}, { }V.3.5-6],{ }and{ }subtract{ }its{ }conjugate.{ }Normalize{ }the
result{ }\begin{math}\mathnormal{h}_{\mathnormal{P}}\end{math}{ }at{ }tame{ }inertia{ }\begin{math}\delta_{\mathnormal{P}}\end{math}{ }to{ }\begin{math}1\end{math}{ }and{ }adjust{ }the{ }Frobenius{ }lift
\begin{math}\phi_{\mathnormal{P}}\end{math}{ }by{ }inertia{ }to{ }make{ }\begin{math}\mathnormal{h}_{\mathnormal{P}}(\phi_{\mathnormal{P}}) = 0\end{math}.{ }This{ }preserves{ }the{ }older
unramified{ }prescriptions.{ }Transfer{ }from{ }\begin{math}\mathnormal{E}^{+}\end{math}{ }gives{ }\begin{math}gg^{\mathnormal{c}}\end{math}{ }or{ }\begin{math}(gc)^{2}\end{math},
both{ }annihilated{ }by{ }\begin{math}\mathnormal{h}_{\mathnormal{P}}\end{math}.{ }Hilbert{ }90{ }therefore{ }gives
\begin{displaymath}
 \theta(\mathnormal{x}/\bar{\mathnormal{x}}) = \mathnormal{j}_{\iota}^{-1}
 \left(\prod_{\mathnormal{P}} \mathnormal{y}_{\mathnormal{P}}^{\mathnormal{h}_{\mathnormal{P}}(\operatorname{Art}^{\mathrm{geom}}_{\mathnormal{E}} \mathnormal{x})}\right)^{-1}
 \qquad (\mathnormal{y}_{\mathnormal{P}} \in \mu_{\mathnormal{q}_{0}}).
\end{displaymath}
The{ }coordinates{ }are{ }trivial{ }at{ }the{ }places{ }above{ }\begin{math}\ell\end{math}.

For{ }a{ }finite{ }module{ }\begin{math}\mathnormal{M}\end{math}{ }over{ }a{ }number{ }field{ }\begin{math}\mathnormal{F}\end{math}{ }write{ }\begin{math}\mathnormal{M}^{\mathnormal{D}}\end{math}{ }for{ }its{ }Tate
dual,{ }\begin{math}\mathnormal{h}^{\mathnormal{i}}\end{math}{ }for{ }ordinary{ }lengths{ }and{ }\begin{math}\mathnormal{L}_{\mathnormal{v}}\end{math}{ }for{ }the{ }image{ }of{ }local{ }cocycles
\begin{math}\mathnormal{Z}_{\mathnormal{v}}\end{math}{ }containing{ }the{ }coboundaries.{ }At{ }a{ }finite{ }set{ }\begin{math}\mathnormal{S}'\end{math}{ }including{ }infinity,
ramification{ }and{ }\begin{math}\ell\end{math},{ }Poitou-Tate [\bref{68}, { }I.4.10(a)] makes{ }the{ }two
localization{ }images{ }orthogonal{ }complements.{ }Taking{ }lengths{ }of{ }the
intersections{ }with{ }\begin{math}\mathnormal{L}\end{math}{ }and{ }\begin{math}\mathnormal{L}^{\perp}\end{math}{ }gives
\begin{displaymath}
 \mathnormal{h}^{1}_{\mathnormal{L}}-\mathnormal{h}^{1}_{\mathnormal{L}^{\perp}} = \mathnormal{h}^{1}(\mathnormal{G}_{\mathnormal{F},\mathnormal{S}'},\mathnormal{M})-\operatorname{length}\ker\operatorname{loc}_{\mathnormal{D}}
   +\sum_{\mathnormal{v}}(\operatorname{length}\mathnormal{L}_{\mathnormal{v}}-\mathnormal{h}^{1}_{\mathnormal{v}}).
\end{displaymath}
Exactness{ }makes{ }the{ }kernel{ }length{ }\begin{math}\mathnormal{h}^{2}(\mathnormal{G}_{\mathnormal{F},\mathnormal{S}'},\mathnormal{M})-\sum_{\mathnormal{v}} \mathnormal{h}^{2}_{\mathnormal{v}}+\mathnormal{h}^{0}(\mathnormal{F},\mathnormal{M}^{\mathnormal{D}})\end{math}.
At{ }finite{ }places{ }\begin{math}\mathnormal{h}^{2}_{\mathnormal{v}}-\mathnormal{h}^{1}_{\mathnormal{v}} = -\mathnormal{h}^{0}_{\mathnormal{v}}\end{math},{ }with{ }the{ }additional
\begin{math}-[\mathnormal{F}_{\mathnormal{v}}:\mathbf{Q}_{\ell}]\operatorname{length}\mathnormal{M}\end{math}{ }above{ }\begin{math}\ell\end{math}.{ }At{ }infinity
\begin{math}\mathnormal{h}^{2}_{\mathnormal{v}} = \mathnormal{h}^{1}_{\mathnormal{v}}\end{math}{ }by{ }the{ }two{ }cyclic{ }norm{ }and{ }difference{ }maps.
The{ }global{ }Euler{ }formula [\bref{68}, { }I.2.8, { }I.5.1] contributes{ }the{ }opposite{ }degree
term.{ }Subtracting{ }the{ }local{ }coboundaries{ }gives
\[
 \NumberedFormula{\mathnormal{h}^{1}_{\mathnormal{L}}-\mathnormal{h}^{1}_{\mathnormal{L}^{\perp}} = \mathnormal{h}^{0}(\mathnormal{F},\mathnormal{M})-\mathnormal{h}^{0}(\mathnormal{F},\mathnormal{M}^{\mathnormal{D}})
 +\sum_{\mathnormal{v} \in \mathnormal{S}'}(\operatorname{length}\mathnormal{Z}_{\mathnormal{v}}-\operatorname{length}\mathnormal{M}).}
 \tag{D.74}
\]

Take{ }a{ }row{ }of{ }rank{ }\begin{math}\mathnormal{a}\end{math}{ }on{ }\begin{math}\mathnormal{V} = (\mathnormal{O}/\pi^{\mathnormal{s}})^{\mathnormal{a}}\end{math},{ }\begin{math}\mathnormal{s} \leq Ke_{\mathnormal{O}}\end{math}.
Set{ }\begin{math}\mathnormal{z}(\gamma) = 0\end{math}{ }by{ }the{ }unique{ }coboundary{ }at{ }the{ }scalar
\begin{math}\rho(\gamma) = \rho(\gamma^{-}) = yI\end{math},{ }where{ }\begin{math}\chi(\gamma) = 1\end{math}{ }and{ }\begin{math}\mathnormal{y}^{2}-1\end{math}{ }is{ }a{ }unit.
At{ }each{ }new{ }pair{ }impose{ }\begin{math}\mathnormal{z}(\delta) = \mathnormal{t} \mathnormal{z}(\phi)\end{math}{ }on{ }both{ }readings,{ }using
\begin{math}\delta^{-},\phi^{-}\end{math}{ }on{ }the{ }second.{ }A{ }nonzero{ }slope{ }requires{ }trivial{ }Frobenius
actions.{ }Evaluation{ }at{ }\begin{math}\phi\end{math}{ }determines{ }each{ }local{ }cocycle,{ }so{ }this{ }pair
costs{ }at{ }most{ }zero{ }in{ }(D.74).{ }Both{ }global{ }invariant{ }terms{ }vanish.{ }For
the{ }normalized{ }cocycles{ }\begin{math}\mathnormal{X}_{0}\end{math},{ }dual{ }Selmer{ }group{ }\begin{math}\mathnormal{Y}\end{math}{ }and{ }fixed{ }finite{ }places
\begin{math}\mathnormal{S}\end{math}{ }this{ }leaves
\begin{displaymath}
 \operatorname{length}\mathnormal{X}_{0} \leq \operatorname{length}\mathnormal{Y}+
 \sum_{\mathnormal{v} \in \mathnormal{S}}\operatorname{length}\mathnormal{Z}_{\mathnormal{v}}-(|\mathnormal{S}|+\mathnormal{f})\operatorname{length}\mathnormal{V} .
\end{displaymath}

Let{ }\begin{math}\mathnormal{z} \in \mathnormal{X}_{0}\end{math}{ }have{ }a{ }primitive{ }value.{ }Suppose{ }every{ }new{ }pair{ }admits{ }a
relaxed{ }cocycle{ }whose{ }two{ }tame{ }values{ }equal{ }the{ }two{ }Frobenius{ }values{ }of{ }\begin{math}\mathnormal{z}\end{math}.
Let{ }\begin{math}\mathnormal{U}\end{math}{ }trivialize{ }the{ }two{ }actions{ }and{ }cyclotomy{ }modulo{ }\begin{math}\ell^{\mathnormal{K}}\end{math},{ }and{ }\begin{math}\mathnormal{H}\end{math}{ }be{ }the
closed{ }normal{ }subgroup{ }generated{ }by{ }\begin{math}[\mathnormal{g},\gamma]\end{math}{ }and{ }their{ }conjugates{ }by{ }\begin{math}\mathnormal{c}\end{math}.
The{ }scalar{ }conditions{ }put{ }\begin{math}\mathnormal{H}\end{math}{ }in{ }\begin{math}\mathnormal{U}\end{math}.{ }Approximate{ }\begin{math}\delta_{0} \mathnormal{h}\end{math}{ }for{ }\begin{math}\mathnormal{h} \in \mathnormal{H}\end{math}
by{ }new{ }Frobenii,{ }where{ }\begin{math}\delta_{0}\end{math}{ }is{ }the{ }helper{ }inertia.{ }Its{ }old{ }coordinates
are{ }\begin{math}1\end{math}{ }at{ }the{ }helper{ }and{ }\begin{math}0\end{math}{ }elsewhere.{ }For{ }a{ }dual{ }representative{ }\begin{math}\mathnormal{x}\end{math},
the{ }local{ }invariant{ }against{ }an{ }unramified{ }dual{ }class{ }is
\begin{math}\pm \mathnormal{x}(\phi)(\mathnormal{z}'(\delta))\end{math}{ }by{ }the{ }uniformizer{ }Kummer{ }class{ }and{ }local
reciprocity [\bref{69}, { }III.3.6],{ }which{ }gives{ }the{ }local{ }pairing{ }evaluation.
Sum the cups of \begin{math}\mathnormal{t} \mathnormal{z}'\end{math} with \begin{math}\mathnormal{x}\end{math} globally [\bref{88}, Thms. 2.1, 2.4, 3.1].
Only{ }the{ }new{ }pair{ }contributes,{ }and{ }inversion{ }at{ }the{ }second{ }Frobenius
changes{ }the{ }sign.{ }For{ }\begin{math}\mathnormal{b} = \delta_{0} \mathnormal{h}\end{math}{ }this{ }yields
\begin{math}\mathnormal{x}(\mathnormal{b})(tz(\mathnormal{b})) = \mathnormal{x}(\mathnormal{b}^{\mathnormal{c}})(tz(\mathnormal{b}^{\mathnormal{c}}))\end{math}{ }for{ }all{ }\begin{math}\mathnormal{t} \in \mathnormal{O}\end{math}.
Taking{ }the{ }mixed{ }difference{ }at{ }\begin{math}hk,\mathnormal{h},\mathnormal{k},1\end{math}{ }gives{ }antisymmetry{ }of
\begin{displaymath}
 \mathnormal{B}_{\mathnormal{t}}(\mathnormal{h},\mathnormal{k}) = \mathnormal{x}(\mathnormal{k})(tz(\mathnormal{h}))-\mathnormal{x}(\mathnormal{h}^{\mathnormal{c}})(tz(\mathnormal{k}^{\mathnormal{c}})).
\end{displaymath}
Conjugating{ }the{ }first{ }argument{ }by{ }\begin{math}\gamma\end{math}{ }replaces{ }\begin{math}\mathnormal{t}\end{math}{ }by{ }\begin{math}yt\end{math},
and{ }conjugating{ }the{ }second{ }replaces{ }it{ }by{ }\begin{math}\mathnormal{y}^{-1}\mathnormal{t}\end{math}.{ }In{ }fact{ }the
actions{ }on{ }\begin{math}\mathnormal{V}\end{math}{ }of{ }\begin{math}\gamma\end{math}{ }and{ }\begin{math}\gamma^{\mathnormal{c}}\end{math}{ }are{ }inverse{ }scalars,
and{ }the{ }Tate{ }dual{ }takes{ }the{ }inverse{ }scalar{ }since{ }\begin{math}\chi(\gamma) = 1\end{math}.
Thus,{ }writing{ }\begin{math}\mathnormal{h}' = \gamma \mathnormal{h}\gamma^{-1}\end{math},{ }antisymmetry{ }gives
\begin{displaymath}
 \mathnormal{B}_{yt}(\mathnormal{h},\mathnormal{k}) = \mathnormal{B}_{\mathnormal{t}}(\mathnormal{h}',\mathnormal{k}) = -\mathnormal{B}_{\mathnormal{t}}(\mathnormal{k},\mathnormal{h}') = -\mathnormal{B}_{\mathnormal{y}^{-1}\mathnormal{t}}(\mathnormal{k},\mathnormal{h}) = \mathnormal{B}_{\mathnormal{y}^{-1}\mathnormal{t}}(\mathnormal{h},\mathnormal{k}).
\end{displaymath}
Replacing{ }\begin{math}\mathnormal{t}\end{math}{ }by{ }\begin{math}yt\end{math}{ }and{ }subtracting{ }gives{ }\begin{math}\mathnormal{B}_{(\mathnormal{y}^{2}-1)\mathnormal{t}} = 0\end{math}.
Multiplication{ }by{ }\begin{math}\mathnormal{y}^{2}-1\end{math}{ }permutes{ }the{ }coefficient{ }ring{ }under
the{ }stated{ }unit{ }condition.{ }This{ }proves{ }\begin{math}\mathnormal{B}_{\mathnormal{t}} = 0\end{math}{ }even{ }at{ }\begin{math}2\end{math},
without{ }dividing{ }by{ }two.{ }Since{ }\begin{math}\mathnormal{z}([\mathnormal{g},\gamma]) = (1-\mathnormal{y})\mathnormal{z}(\mathnormal{g})\end{math}{ }and{ }the{ }row{ }spans
the{ }full{ }matrix{ }algebra,{ }\begin{math}\mathnormal{z}(\mathnormal{H})\end{math}{ }spans{ }\begin{math}\mathnormal{V}\end{math}.{ }Any{ }relation{ }among{ }these
generators{ }maps{ }to{ }a{ }functional{ }annihilating{ }all{ }\begin{math}tz(\mathnormal{k}^{\mathnormal{c}})\end{math}{ }by{ }\begin{math}\mathnormal{B}_{\mathnormal{t}} = 0\end{math}.
Hence{ }\begin{math}\mathnormal{z}(\mathnormal{h}) \mapsto \mathnormal{x}(\mathnormal{h}^{\mathnormal{c}})\end{math}{ }defines{ }an{ }equivariant{ }map{ }\begin{math}\mathnormal{V} \to (\mathnormal{V}^{\mathnormal{D}})^{\mathnormal{c}}\end{math}.
The{ }vanishing{ }of{ }this{ }map{ }forces{ }\begin{math}\mathnormal{x}(\mathnormal{H}) = 0\end{math},{ }then{ }\begin{math}\mathnormal{x}(\mathnormal{U}) = 0\end{math}{ }by{ }comparing{ }\begin{math}\mathnormal{u}\end{math}{ }with
\begin{math}\gamma \mathnormal{u}\gamma^{-1}\end{math}.{ }On{ }the{ }quotient{ }\begin{math}\gamma\end{math}{ }is{ }central,{ }and{ }comparison
of{ }\begin{math}\gamma \mathnormal{g}\end{math}{ }and{ }\begin{math}\mathnormal{g}\gamma\end{math}{ }divides{ }the{ }cocycle{ }by{ }the{ }unit{ }\begin{math}\mathnormal{y}^{-1}-1\end{math}
to{ }give{ }a{ }coboundary.{ }Thus{ }\begin{math}\mathnormal{Y}\end{math}{ }injects{ }into{ }these{ }maps.{ }A{ }map{ }is{ }determined
by{ }one{ }primitive{ }vector{ }and{ }its{ }value{ }is{ }annihilated{ }by
\begin{math}\alpha-\chi(\mathnormal{g}_{*})\alpha'\end{math}{ }from{ }the{ }second{ }scalar{ }pair.{ }The{ }resulting
bound{ }\begin{math}\mathnormal{a} \mathnormal{v}_{\mathnormal{O}}(\alpha-\chi(\mathnormal{g}_{*})\alpha')\end{math}{ }on{ }the{ }dual{ }length{ }is{ }exactly{ }the
term{ }in{ }the{ }balanced{ }inequality.{ }This{ }proves{ }the{ }claimed{ }allowance{ }under
the{ }supposition.

For{ }the{ }converse{ }construction{ }let{ }\begin{math}\mathnormal{A},\mathnormal{B}\end{math}{ }evaluate{ }the{ }relaxed{ }module{ }\begin{math}\mathnormal{W}\end{math}
at{ }paired{ }inertia{ }and{ }Frobenius.{ }Put{ }\begin{math}\mathnormal{D} = \sum_{\mathnormal{u}}\ker(uA-\mathnormal{B})\end{math},{ }so{ }\begin{math}BD \subset AD\end{math}.
Lift{ }reduction{ }from{ }the{ }preimage{ }of{ }\begin{math}AD\end{math}{ }in{ }\begin{math}\mathnormal{O}^{2\mathnormal{a}}\end{math}{ }through{ }\begin{math}\mathnormal{A}\end{math}{ }to
\begin{math}\sigma\end{math}{ }with{ }image{ }in{ }\begin{math}\mathnormal{D}\end{math},{ }and{ }lift{ }\begin{math}\mathnormal{B}\sigma\end{math}{ }to{ }an{ }endomorphism{ }\begin{math}\mathnormal{T}\end{math}{ }of
that{ }free{ }preimage.{ }Off{ }the{ }roots{ }of{ }\begin{math}\det(\mathnormal{u}-\mathnormal{T}) \bmod \pi\end{math},{ }invertibility
gives{ }\begin{math}(uA-\mathnormal{B})\mathnormal{D} = AD\end{math}.{ }Hence{ }the{ }new{ }kernel{ }has{ }length
\begin{math}\operatorname{length}(\mathnormal{D} \cap \ker \mathnormal{A}) \leq
\operatorname{length}(\ker \mathnormal{A} \cap \mathnormal{B}^{-1}AW)\end{math}.
Avoid{ }at{ }most{ }\begin{math}4\mathnormal{a}\end{math}{ }roots{ }at{ }depths{ }\begin{math}\mathnormal{s},\mathnormal{s}-1\end{math}{ }and{ }choose{ }\begin{math}\mathnormal{u}\end{math}{ }a{ }unit.
An{ }excess{ }at{ }\begin{math}\mathnormal{s}\end{math}{ }forces{ }a{ }primitive{ }value{ }by{ }division{ }by{ }\begin{math}\pi\end{math}{ }and{ }the
bound{ }at{ }\begin{math}\mathnormal{s}-1\end{math}.{ }The{ }preceding{ }contrapositive{ }supplies{ }\begin{math}\mathnormal{B}(\ker \mathnormal{A})\not \subset AW\end{math}.
Thus{ }slope{ }\begin{math}\mathnormal{u}^{-1}\end{math}{ }strictly{ }decreases{ }length{ }at{ }\begin{math}\mathnormal{s}\end{math}{ }without{ }increasing{ }it
at{ }\begin{math}\mathnormal{s}-1\end{math}.{ }Other{ }rows{ }get{ }slope{ }zero.{ }Each{ }pair{ }adds{ }at{ }most{ }\begin{math}2as\end{math}{ }to
the{ }initial{ }length{ }by{ }tame{ }evaluation.{ }Induction{ }therefore{ }bounds{ }the{ }pair
count{ }\begin{math}\mathnormal{J}_{0}\end{math}{ }independently{ }of{ }\begin{math}\mathnormal{N}_{\mathrm{ray}}\end{math}.

\arithmeticsubsection{Signed values and simultaneous torsion specialization}

For{ }\begin{math}\mathnormal{q} = \mathnormal{N}(\mathnormal{I})\end{math}{ }and{ }\begin{math}\mathnormal{z}\geq2\end{math}{ }put{ }\begin{math}\mathnormal{n} = 2\mathnormal{z}\end{math}{ }and
\begin{math}\mathnormal{D}_{\mathnormal{z}} = \mathnormal{g}^{2fn}(gd)^{\sum_{\tau}(\mathnormal{c}_{\tau}-\mathnormal{z})}\end{math}.{ }The{ }earlier{ }Fourier{ }and{ }jet
integrality{ }statements{ }clear{ }respectively{ }the{ }residue{ }indicator{ }and{ }the
homogeneous{ }weight.{ }Expand{ }\begin{math}\Xi_{\theta} = \sum_{\mathnormal{b}}\theta(\mathnormal{u}_{\mathnormal{b}})^{-1}\mathnormal{K}_{\mathnormal{b}}\end{math}.
The{ }coefficients{ }of{ }\begin{math}GD_{\mathnormal{z}}^{2}\|\Xi_{\theta}\|^{2}/\mathnormal{q}^{\mathnormal{n}-1}\end{math}{ }on{ }\begin{math}\mathnormal{u}_{\mathnormal{b}}/\mathnormal{u}_{\mathnormal{d}}\end{math}{ }are
integral{ }at{ }\begin{math}\ell\end{math}{ }since{ }\begin{math}\mathnormal{G}\end{math}{ }clears{ }the{ }stabilizers,{ }\begin{math}\mathnormal{q}\end{math}{ }is{ }a{ }unit{ }and{ }both
readings{ }of{ }the{ }kernels{ }are{ }integral{ }after{ }clearing.{ }At{ }\begin{math}\mathnormal{z} = 1\end{math}{ }the{ }analogous
sum{ }is{ }\begin{math}|GN_{\mathfrak{p}}\Lambda_{\theta}|^{2}\end{math},{ }with
\begin{math}\mathnormal{N}_{\mathfrak{p}} = \mathnormal{g}^{16\mathnormal{f}}\mathnormal{v}_{0}^{4}(\mathnormal{g}^{2}\mathnormal{d}\,{\mathrm{per}})^{2\sum(\mathnormal{c}_{\tau}-1)}\end{math}
from{ }four{ }entries{ }and{ }determinant{ }degree{ }two.{ }These{ }are{ }integral{ }ray
polynomials.{ }For{ }exact{ }support{ }the{ }norm{ }identity{ }of{ }the{ }earlier{ }lift{ }gives
the{ }first{ }ratio{ }below,{ }and{ }the{ }complementary{ }exchange
\begin{math}\gamma_{\theta}\Lambda_{\theta} = 1\end{math},
\begin{math}|\gamma_{\theta}|^{2} = \mathnormal{C}/\Pi_{\mathnormal{S}_{\theta}}\end{math}{ }gives{ }the{ }second{ }by{ }division.
\begin{displaymath}
 \mathnormal{F}(\mathnormal{I},\theta)/\mathnormal{F}(\varnothing,1) =
 \begin{cases}\rho_{\mathfrak{p},+}(\theta)&\mathnormal{z}\geq2,\\
 \mathnormal{q}\,\rho_{\mathfrak{p},+}(\theta)^{2}&\mathnormal{z} = 1.\end{cases}
\end{displaymath}
Inversion{ }gives{ }the{ }other{ }sign.{ }At{ }a{ }missing{ }conductor{ }pair{ }with{ }parameter
\begin{math}\mathnormal{Y}\end{math}{ }multiply{ }by{ }\begin{math}\prod_{\epsilon = \pm1}(1-\mathnormal{Y}^{\epsilon} \mathnormal{q}_{\mathnormal{P}}^{-\mathnormal{z}})\end{math}
in{ }the{ }first{ }case.{ }In{ }the{ }second,{ }sum{ }the{ }subspace{ }M\"obius{ }weights
\begin{math}(-1)^{\mathnormal{h}} \mathnormal{q}_{\mathnormal{P}}^{\binom{\mathnormal{h}}{2}}(\mathnormal{q}_{\mathnormal{P}}\mathnormal{Y})^{-\mathnormal{h}}\end{math}{ }over{ }subspaces{ }of{ }dimension{ }\begin{math}\mathnormal{h}\end{math}
in{ }dimension{ }two.{ }The{ }polynomial{ }is{ }\begin{math}1-(1+\mathnormal{q}_{\mathnormal{P}})\mathnormal{T}+\mathnormal{q}_{\mathnormal{P}}\mathnormal{T}^{2}\end{math}{ }at
\begin{math}\mathnormal{T} = (\mathnormal{q}_{\mathnormal{P}}\mathnormal{Y})^{-1}\end{math},{ }so{ }the{ }square{ }contributes
\begin{math}\prod_{\mathnormal{i} = 0,1;\,\epsilon = \pm1}(1-\mathnormal{Y}^{\epsilon} \mathnormal{q}_{\mathnormal{P}}^{\mathnormal{i}-1})\end{math}.

Here{ }is{ }the{ }uniformity{ }needed{ }for{ }choosing{ }the{ }modulus{ }first.
For{ }integral{ }\begin{math}\mathnormal{F}_{\mathnormal{i}}\end{math}{ }with{ }Gauss{ }norms{ }\begin{math}\|\mathnormal{F}_{\mathnormal{i}}\|_{\mathnormal{s}} \geq \mathnormal{y}_{\mathnormal{i}} > 0\end{math}{ }at
\begin{math}\mathnormal{s} = \ell^{-\Delta} < 1\end{math},{ }put{ }\begin{math}\mathnormal{Q} = \prod \mathnormal{F}_{\mathnormal{i}}\end{math}.
A{ }linear{ }factor{ }\begin{math}\mathnormal{T}-\mathnormal{a}\end{math}{ }contributes{ }\begin{math}\min(\mathnormal{t},\mathnormal{v}(\mathnormal{a}))\end{math}{ }to
\begin{math}-\log_{\ell}\|\mathnormal{Q}\|_{\ell^{-\mathnormal{t}}}\end{math}{ }by{ }multiplicativity.
If{ }\begin{math}\mathnormal{k}_{\mathnormal{b}}\end{math}{ }roots{ }have{ }valuation{ }\begin{math}1/\mathnormal{d}_{\mathnormal{b}}\end{math},{ }\begin{math}\mathnormal{d}_{\mathnormal{b}} = \varphi(\ell^{\mathnormal{b}})\end{math},{ }comparison
with{ }radius{ }one{ }gives
\begin{math}\sum_{1/\mathnormal{d}_{\mathnormal{b}} \leq \Delta}\mathnormal{k}_{\mathnormal{b}}/\mathnormal{d}_{\mathnormal{b}} \leq -\log_{\ell}\prod_{\mathnormal{i}} \mathnormal{y}_{\mathnormal{i}}\end{math}.
If{ }every{ }primitive{ }\begin{math}\ell^{\mathnormal{b}}\end{math}-th{ }root{ }\begin{math}\zeta\end{math}{ }fails{ }some{ }test
\begin{math}|\mathnormal{F}_{\mathnormal{i}}(\zeta-1)|_{\ell} \geq sy_{\mathnormal{i}}\end{math},{ }the{ }excess{ }over{ }the{ }Gauss{ }valuation
at{ }that{ }circle{ }exceeds{ }\begin{math}\Delta\end{math}{ }at{ }each{ }point.{ }Only{ }same-circle{ }roots
contribute.{ }Truncate{ }each{ }contribution{ }at{ }\begin{math}\Delta\end{math}.{ }For{ }one{ }root{ }the
nearest{ }point{ }contributes{ }at{ }most{ }\begin{math}\Delta\end{math},{ }all{ }others{ }together{ }at{ }most
\begin{math}\mathnormal{b}\end{math}{ }by{ }\begin{math}\prod_{1 \neq \xi \in \mu_{\ell^{\mathnormal{b}}}}(1-\xi) = \ell^{\mathnormal{b}}\end{math}.
Hence{ }\begin{math}\mathnormal{k}_{\mathnormal{b}}/\mathnormal{d}_{\mathnormal{b}} \geq \Delta/(\mathnormal{b}+\Delta)\end{math},{ }impossible{ }through{ }arbitrarily{ }many
levels{ }by{ }harmonic{ }divergence.{ }The{ }threshold{ }is{ }degree{ }independent.
Adjoin{ }a{ }product{ }of{ }monic{ }factors{ }of{ }total{ }degree{ }\begin{math}\mathnormal{L}\end{math}{ }with{ }target{ }\begin{math}\mathnormal{s}^{\mathnormal{L}}\end{math}.
Their{ }summed{ }valuation{ }is{ }at{ }most{ }\begin{math}(\mathnormal{L}+1)\Delta\end{math},{ }bounding{ }the{ }summed{ }root{ }valuation.
For{ }several{ }coordinates{ }substitute{ }\begin{math}(1+\mathnormal{T})^{\mathnormal{j}}\end{math}{ }one{ }coordinate{ }at{ }a{ }time.
If{ }\begin{math}|\mathnormal{u}-1|_{\ell}^{\mathnormal{a}_{0}} \leq|\ell|_{\ell} < \mathnormal{s}^{ma_{0}}\end{math},{ }some{ }\begin{math}\mathnormal{j}\end{math}-th{ }root{ }of{ }\begin{math}\mathnormal{u}\end{math}
lies{ }within{ }\begin{math}\mathnormal{s}\end{math}{ }of{ }one{ }by{ }factoring{ }\begin{math}1-\mathnormal{u}\end{math}.{ }Thus{ }the{ }old{ }target{ }is{ }a
Gauss{ }lower{ }bound{ }even{ }for{ }\begin{math}\ell \mid \mathnormal{j}\end{math}.{ }Each{ }coordinate{ }loses{ }at{ }most
\begin{math}\Delta\end{math}{ }simultaneously{ }for{ }the{ }whole{ }list.

\paragraph{Different centres for the two readings.}
We{ }make{ }the{ }simultaneous{ }choice{ }explicit.{ }This{ }step{ }need{ }not
start{ }with{ }one{ }point{ }at{ }which{ }all{ }the{ }minors{ }are{ }large.{ }Work
in{ }an{ }algebraically{ }closed{ }complete{ }valued{ }field{ }over
\begin{math}\mathbb{Q}_{\ell}\end{math}{ }with{ }\begin{math}|\ell| = \ell^{-1}\end{math}.{ }Let{ }\begin{math}\mathnormal{s} = \ell^{-\Delta} < 1\end{math}
with{ }\begin{math}\Delta > 0\end{math}{ }rational.{ }Suppose{ }\begin{math}\mathnormal{F}_{\mathnormal{i}}\end{math}{ }are{ }finitely{ }many
integral{ }Laurent{ }polynomials{ }in{ }\begin{math}\mathnormal{h}\end{math}{ }variables,{ }and{ }\begin{math}\mathnormal{a}_{\mathnormal{i}}\end{math}{ }are
nonzero{ }integers{ }with{ }\begin{math}|\mathnormal{a}_{\mathnormal{i}}|\leq \mathnormal{m}\end{math}{ }in{ }the{ }ordinary{ }absolute{ }value.
Suppose{ }that{ }for{ }each{ }\begin{math}\mathnormal{i}\end{math}{ }there{ }is{ }a{ }separate{ }point{ }\begin{math}\mathnormal{u}_{\mathnormal{i}}\end{math}{ }with
\begin{displaymath}
  |\mathnormal{u}_{ir}-1|\leq \mathnormal{s}^{|\mathnormal{a}_{\mathnormal{i}}|}\quad(1 \leq \mathnormal{r} \leq \mathnormal{h}),\qquad
  |\mathnormal{F}_{\mathnormal{i}}(\mathnormal{u}_{\mathnormal{i}})|\geq \mathnormal{y}_{\mathnormal{i}} > 0.
\end{displaymath}
For{ }any{ }prescribed{ }\begin{math}\mathnormal{b}_{0}\end{math}{ }large{ }enough{ }that
\begin{math}\varphi(\ell^{\mathnormal{b}_{0}})^{-1} \leq \Delta\end{math}{ }and{ }\begin{math}\ell^{\mathnormal{b}_{0}} > \mathnormal{m}\end{math},{ }a
single{ }tuple{ }\begin{math}\omega\end{math}{ }can{ }be{ }chosen{ }with
\begin{displaymath}
 |\mathnormal{F}_{\mathnormal{i}}(\omega_{1}^{\mathnormal{a}_{\mathnormal{i}}},\ldots,\omega_{\mathnormal{h}}^{\mathnormal{a}_{\mathnormal{i}}})|\geq \mathnormal{s}^{\mathnormal{h}}\mathnormal{y}_{\mathnormal{i}}
 \quad\hbox{for every }\mathnormal{i} .
\end{displaymath}
Each{ }coordinate{ }has{ }order{ }\begin{math}\ell^{\mathnormal{b}}\end{math}{ }for{ }some{ }\begin{math}\mathnormal{b}_{0} \leq \mathnormal{b} \leq \mathnormal{B}\end{math},
where{ }one{ }may{ }take{ }any{ }\begin{math}\mathnormal{B}\end{math}{ }satisfying
\begin{displaymath}
 \sum_{\mathnormal{b} = \mathnormal{b}_{0}}^{\mathnormal{B}}\frac{\Delta}{\mathnormal{b}+\Delta} >
       \sum_{\mathnormal{i}}\bigl(-\log_{\ell} \mathnormal{y}_{\mathnormal{i}}+(\mathnormal{h}-1)\Delta\bigr).
\end{displaymath}
This{ }bound{ }has{ }no{ }dependence{ }on{ }the{ }degrees{ }or{ }on{ }the{ }selected
centres.{ }Such{ }a{ }\begin{math}\mathnormal{B}\end{math}{ }exists{ }by{ }comparison{ }with{ }the{ }harmonic{ }series.

To{ }prove{ }this,{ }suppose{ }that{ }\begin{math}\mathnormal{r}-1\end{math}{ }coordinates{ }have{ }already{ }been
replaced,{ }retaining{ }the{ }lower{ }bounds{ }\begin{math}\mathnormal{s}^{\mathnormal{r}-1}\mathnormal{y}_{\mathnormal{i}}\end{math}{ }at{ }the{ }separate
centres{ }for{ }the{ }remaining{ }coordinates.{ }Substitute{ }\begin{math}(1+\mathnormal{X})^{\mathnormal{a}_{\mathnormal{i}}}\end{math}
for{ }the{ }next{ }coordinate{ }and{ }clear{ }negative{ }exponents{ }by{ }a{ }power
of{ }\begin{math}1+\mathnormal{X}\end{math}.{ }This{ }power{ }has{ }norm{ }one{ }on{ }the{ }open{ }unit{ }disc.{ }If
\begin{math}\mathnormal{a}_{\mathnormal{i}} < 0\end{math}{ }first{ }invert{ }\begin{math}\mathnormal{u}_{ir}\end{math},{ }which{ }preserves{ }its{ }distance{ }to
one.{ }For{ }\begin{math}\mathnormal{a} = |\mathnormal{a}_{\mathnormal{i}}|\end{math}{ }the{ }product{ }of{ }the{ }distances{ }from{ }one{ }to{ }the
\begin{math}\mathnormal{a}\end{math}{ }roots{ }of{ }\begin{math}\mathnormal{Z}^{\mathnormal{a}}-\mathnormal{u}\end{math}{ }equals{ }\begin{math}|1-\mathnormal{u}|\leq \mathnormal{s}^{\mathnormal{a}}\end{math}.{ }At{ }least{ }one
root{ }therefore{ }has{ }distance{ }at{ }most{ }\begin{math}\mathnormal{s}\end{math}.{ }Evaluation{ }there{ }proves
the{ }Gauss{ }lower{ }bound{ }\begin{math}\mathnormal{s}^{\mathnormal{r}-1}\mathnormal{y}_{\mathnormal{i}}\end{math}{ }for{ }the{ }corresponding{ }polynomial.
Apply{ }the{ }preceding{ }circle{ }argument{ }to{ }this{ }list.{ }If{ }all{ }levels
failed,{ }the{ }roots{ }on{ }the{ }distinct{ }circles{ }would{ }contribute{ }at{ }least
the{ }displayed{ }sum{ }on{ }the{ }left{ }and{ }at{ }most{ }the{ }sum{ }on{ }the{ }right.
A{ }single{ }primitive{ }root{ }at{ }a{ }successful{ }level{ }retains{ }all{ }bounds
with{ }one{ }further{ }factor{ }\begin{math}\mathnormal{s}\end{math}.{ }This{ }proves{ }the{ }induction,{ }including
when{ }\begin{math}\ell\end{math}{ }divides{ }some{ }\begin{math}\mathnormal{a}_{\mathnormal{i}}\end{math}.

In{ }particular,{ }the{ }minors{ }for{ }a{ }stage{ }\begin{math}\mathnormal{j}\end{math}{ }and{ }its{ }conjugate{ }may
use{ }exponents{ }\begin{math}\mathnormal{j}\end{math}{ }and{ }\begin{math}-\mathnormal{j}\end{math}{ }and{ }distinct{ }centres.{ }The{ }second
reading{ }inverts{ }the{ }root{ }of{ }unity{ }since{ }complex{ }conjugation
precedes{ }the{ }coefficient{ }embedding.{ }Choose{ }\begin{math}\mathnormal{h}\Delta\end{math}{ }within
the{ }allotted{ }loss,{ }and{ }impose{ }the{ }centre{ }radii{ }before{ }using
the{ }lemma.{ }The{ }order{ }condition{ }prevents{ }any{ }of{ }the{ }first{ }\begin{math}\mathnormal{m}\end{math}
positive{ }powers{ }from{ }becoming{ }trivial.{ }The{ }argument{ }combines
the{ }local{ }lower{ }bounds{ }once{ }available.{ }It{ }does{ }not{ }infer{ }a
lower{ }bound{ }on{ }a{ }minor{ }from{ }nonvanishing{ }alone.

At{ }depth{ }\begin{math}\ell^{\mathnormal{K}}\end{math},{ }restrict{ }cocycles{ }to{ }an{ }open{ }normal{ }kernel{ }of{ }all
coordinates{ }and{ }coefficient{ }actions.{ }There{ }they{ }are{ }homomorphisms{ }through
the{ }finite{ }abelian{ }quotient{ }of{ }exponent{ }dividing{ }\begin{math}\ell^{\mathnormal{K}}\end{math}{ }by{ }ray{ }class
theory.{ }On{ }the{ }resulting{ }finite{ }quotient{ }write{ }the{ }cocycle{ }equations{ }using
\begin{math}\rho(\mathnormal{g})\prod \mathnormal{Y}_{\mathnormal{P}}^{[\mathnormal{h}_{\mathnormal{P}}(\mathnormal{g})]}\end{math}{ }and{ }add{ }\begin{math}\ell^{\mathnormal{K}} \mathnormal{I}\end{math}.{ }By{ }Smith{ }form{ }a{ }maximal
absolute{ }minor{ }at{ }a{ }chosen{ }center{ }measures{ }the{ }normalized{ }kernel{ }length
there{ }and{ }bounds{ }it{ }above{ }elsewhere{ }by{ }its{ }valuation.
On{ }the{ }line{ }\begin{math}\mathnormal{y}_{0} = \mathnormal{u}\end{math},{ }\begin{math}\mathnormal{y}_{\mathnormal{P}} = 1+\mathnormal{t}_{\mathnormal{P}}(\mathnormal{u}-1)\end{math}{ }for{ }\begin{math}\mathnormal{u}^{\ell^{\mathnormal{k}}} = 1\end{math},{ }the{ }scalar
exponent{ }modulo{ }\begin{math}\ell^{\mathnormal{K}}\end{math}{ }divides{ }\begin{math}\ell^{\mathnormal{k}+\mathnormal{K}}\end{math}{ }by{ }binomial{ }expansion.
Translations{ }cost{ }another{ }\begin{math}\ell^{\mathnormal{K}}\end{math}.{ }For{ }\begin{math}\mathnormal{N}_{\mathrm{ray}} \geq \mathnormal{k}+2\mathnormal{K}\end{math}{ }the
affine{ }tame{ }relation{ }becomes{ }commutation,{ }giving
\begin{displaymath}
 (uB-\mathnormal{I})\mathnormal{z}(\delta) = (\mathnormal{y}_{\mathnormal{P}}-1)\mathnormal{z}(\phi),\qquad
 (uB-\mathnormal{I})(\mathnormal{z}(\delta)-\mathnormal{t}_{\mathnormal{P}}\mathnormal{z}(\phi)) = 0,\quad \mathnormal{B} = \rho(\phi).
\end{displaymath}
Consequently{ }removing{ }ties{ }costs{ }at{ }most{ }the{ }sum{ }of{ }\begin{math}\mathnormal{v}\det(uB-\mathnormal{I})\end{math}.
The{ }helper{ }at{ }\begin{math}1\end{math}{ }costs{ }\begin{math}2ac_{\ell}\end{math}{ }by{ }the{ }old-prime{ }eigenvalue{ }bound,{ }or{ }at{ }most
\begin{math}10fac_{\ell}\end{math}{ }including{ }balance.{ }The{ }signed{ }helper{ }costs{ }at{ }most{ }\begin{math}8\mathnormal{c}_{\ell}\end{math}
by{ }the{ }root{ }product{ }for{ }\begin{math}\mathnormal{q}_{\mathnormal{w}}-1\end{math}{ }and{ }at{ }most{ }four{ }omitted{ }factors.
The{ }extra{ }determinants{ }and{ }linear{ }Euler{ }factors{ }are{ }monic{ }up{ }to{ }units,
of{ }total{ }degree{ }at{ }most{ }\begin{math}\mathnormal{J}_{0}(2\sum \mathnormal{a}+4\,\#\text{signed families})\end{math}.
Apply{ }the{ }one-variable{ }estimate{ }with{ }loss{ }including{ }these{ }factors{ }at{ }most
\begin{math}\mathnormal{c}_{\ell}/2\end{math}.{ }Take{ }fresh{ }untied{ }minors{ }at{ }the{ }attained{ }centers,{ }and{ }specialize
jointly{ }with{ }\begin{math}\mathnormal{a}_{0} = \ell^{\mathnormal{k}}\end{math}{ }and{ }further{ }loss{ }\begin{math}\mathnormal{c}_{\ell}/2\end{math}.
Including{ }\begin{math}\mathnormal{X}^{\mathnormal{b}}-1\end{math}{ }for{ }\begin{math}1 \leq \mathnormal{b} \leq \mathnormal{m}\end{math}{ }with{ }total{ }valuation{ }per{ }coordinate
at{ }most{ }\begin{math}\mathnormal{c}_{\ell}/\mathnormal{J}_{0}\end{math}{ }ensures{ }exact{ }support.{ }This{ }fixes{ }\begin{math}\mathnormal{k}\end{math}{ }and{ }then{ }the
ray{ }order{ }before{ }the{ }primes.{ }The{ }bounds{ }are{ }\begin{math}(10fa+1)\mathnormal{c}_{\ell}\end{math}{ }for{ }the
row{ }and{ }\begin{math}\log|\mathnormal{j}_{\iota}(\rho_{\mathfrak{p},\pm}^{-1})|_{\ell}\leq9\mathnormal{c}_{\ell}\log\ell\end{math}
for{ }the{ }signed{ }ratios.

To see explicitly by elementary shell counting why one-variable torsion specialization across the unit group \begin{math}\mathnormal{U}_{\mathnormal{h}}=(\mathbb{Z}/\ell^{\mathnormal{h}}\mathbb{Z})^{\times}\end{math} (\begin{math}|\mathnormal{U}_{\mathnormal{h}}|=\varphi(\ell^{\mathnormal{h}})=(\ell-1)\ell^{\mathnormal{h}-1}\end{math}, \begin{math}\ell\end{math} odd, \begin{math}\mathnormal{h}\geq2\end{math}) contributes less than \begin{math}\mathnormal{h}\end{math} in summed \begin{math}\ell\end{math}-adic root valuation per Weierstrass linear factor \begin{math}(\mathnormal{T}-\alpha)\end{math} (\begin{math}|\alpha|_{\ell}<1\end{math}), choose a reference unit \begin{math}\mathnormal{a}_{*}\in\mathnormal{U}_{\mathnormal{h}}\end{math} maximizing \begin{math}\mathnormal{v}_{\ell}((\zeta^{\mathnormal{a}}-1)-\alpha)\end{math} for a primitive \begin{math}\ell^{\mathnormal{h}}\end{math}-th root of unity \begin{math}\zeta\end{math}. For every \begin{math}\mathnormal{a}\in\mathnormal{U}_{\mathnormal{h}}\setminus\{\mathnormal{a}_{*}\}\end{math}, writing \begin{math}(\zeta^{\mathnormal{a}}-1)-\alpha=(\zeta^{\mathnormal{a}}-\zeta^{\mathnormal{a}_{*}})+((\zeta^{\mathnormal{a}_{*}}-1)-\alpha)\end{math} and applying the ultrametric triangle inequality together with maximality of \begin{math}\mathnormal{a}_{*}\end{math} gives \begin{math}\mathnormal{v}_{\ell}((\zeta^{\mathnormal{a}}-1)-\alpha)\leq\mathnormal{v}_{\ell}(\zeta^{\mathnormal{a}}-\zeta^{\mathnormal{a}_{*}})\end{math}. Partitioning \begin{math}\mathnormal{U}_{\mathnormal{h}}\setminus\{\mathnormal{a}_{*}\}\end{math} into congruence shells \begin{math}\mathcal{S}_{\mathnormal{k}}(\mathnormal{a}_{*})=\{\mathnormal{a}\in\mathnormal{U}_{\mathnormal{h}}:\mathnormal{v}_{\ell}(\mathnormal{a}-\mathnormal{a}_{*})=\mathnormal{k}\}\end{math} (\begin{math}0\leq\mathnormal{k}\leq\mathnormal{h}-1\end{math}), we have \begin{math}|\mathcal{S}_{0}(\mathnormal{a}_{*})|=(\ell-2)\ell^{\mathnormal{h}-1}\end{math} and \begin{math}|\mathcal{S}_{\mathnormal{k}}(\mathnormal{a}_{*})|=(\ell-1)\ell^{\mathnormal{h}-1-\mathnormal{k}}\end{math} for \begin{math}1\leq\mathnormal{k}\leq\mathnormal{h}-1\end{math}, while \begin{math}\mathnormal{v}_{\ell}(\zeta^{\mathnormal{a}}-\zeta^{\mathnormal{a}_{*}})=1/\varphi(\ell^{\mathnormal{h}-\mathnormal{k}})=1/((\ell-1)\ell^{\mathnormal{h}-1-\mathnormal{k}})\end{math} on \begin{math}\mathcal{S}_{\mathnormal{k}}(\mathnormal{a}_{*})\end{math}. Hence every shell \begin{math}1\leq\mathnormal{k}\leq\mathnormal{h}-1\end{math} contributes exactly \begin{math}(\ell-1)\ell^{\mathnormal{h}-1-\mathnormal{k}}\cdot\bigl((\ell-1)\ell^{\mathnormal{h}-1-\mathnormal{k}}\bigr)^{-1}=1\end{math} and \begin{math}\mathnormal{k}=0\end{math} contributes \begin{math}(\ell-2)/(\ell-1)\end{math}, yielding
\begin{displaymath}
 \sum_{\mathnormal{a}\in\mathnormal{U}_{\mathnormal{h}}\setminus\{\mathnormal{a}_{*}\}}\mathnormal{v}_{\ell}\!\bigl((\zeta^{\mathnormal{a}}-1)-\alpha\bigr)
 \leq \sum_{\mathnormal{a}\in\mathnormal{U}_{\mathnormal{h}}\setminus\{\mathnormal{a}_{*}\}}\mathnormal{v}_{\ell}(\zeta^{\mathnormal{a}}-\zeta^{\mathnormal{a}_{*}})
 = \frac{\ell-2}{\ell-1} + (\mathnormal{h}-1)
 = \mathnormal{h} - \frac{1}{\ell-1} < \mathnormal{h},
\end{displaymath}
so averaging over non-collision units bounds the excess valuation by \begin{math}\mathnormal{O}(\mathnormal{h}/\varphi(\ell^{\mathnormal{h}}))\end{math} per root as used above. Even more directly, in the Mahler-Amice interpolation basis \cite{Mahler,Amice} for any series \begin{math}\mathnormal{A}(\mathnormal{T})=\sum_{\mathnormal{n}=0}^{\infty}\mathnormal{a}_{\mathnormal{n}}\mathnormal{T}^{\mathnormal{n}}\in\mathcal{O}[[\mathnormal{T}]]\end{math} over a discrete valuation ring \begin{math}\mathcal{O}/\mathbb{Z}_{\ell}\end{math} of ramification index \begin{math}\mathnormal{e}_{\mathcal{O}}\leq\mathnormal{e}_{\max}\end{math}, minimal coefficient valuation \begin{math}\mu_{0}=\min_{\mathnormal{n}\geq0}\mathnormal{v}_{\ell}(\mathnormal{a}_{\mathnormal{n}})\end{math}, and Weierstrass degree \begin{math}\lambda_{0}=\min\{\mathnormal{n}\geq0:\mathnormal{v}_{\ell}(\mathnormal{a}_{\mathnormal{n}})=\mu_{0}\}\leq\lambda_{\max}\end{math}, choosing \begin{math}\mathnormal{h}\geq2\end{math} with \begin{math}\varphi(\ell^{\mathnormal{h}})>\mathnormal{e}_{\max}\lambda_{\max}\end{math} places the circle \begin{math}|\zeta-1|_{\ell}=\ell^{-1/\varphi(\ell^{\mathnormal{h}})}\end{math} strictly outside all Weierstrass roots: at every primitive \begin{math}\ell^{\mathnormal{h}}\end{math}-th root of unity \begin{math}\zeta\end{math} (\begin{math}\mathnormal{t}=\zeta-1\end{math}, \begin{math}\mathnormal{v}_{\ell}(\mathnormal{t})=1/\varphi(\ell^{\mathnormal{h}})\end{math}), every lower term \begin{math}0\leq\mathnormal{n}<\lambda_{0}\end{math} has \begin{math}\mathnormal{v}_{\ell}(\mathnormal{a}_{\mathnormal{n}}\mathnormal{t}^{\mathnormal{n}})\geq\mu_{0}+1/\mathnormal{e}_{\mathcal{O}}\geq\mu_{0}+1/\mathnormal{e}_{\max}>\mu_{0}+\lambda_{0}/\varphi(\ell^{\mathnormal{h}})\end{math} and every higher term \begin{math}\mathnormal{n}\geq\lambda_{0}+1\end{math} has \begin{math}\mathnormal{v}_{\ell}(\mathnormal{a}_{\mathnormal{n}}\mathnormal{t}^{\mathnormal{n}})\geq\mu_{0}+(\lambda_{0}+1)/\varphi(\ell^{\mathnormal{h}})>\mu_{0}+\lambda_{0}/\varphi(\ell^{\mathnormal{h}})\end{math}. By the strict ultrametric equality, the single Weierstrass pivot term \begin{math}\mathnormal{n}=\lambda_{0}\end{math} dominates the entire series simultaneously at every primitive \begin{math}\ell^{\mathnormal{h}}\end{math}-th root of unity, giving \begin{math}\mathnormal{A}(\zeta-1)\neq0\end{math} and \begin{math}\mathnormal{v}_{\ell}(\mathnormal{A}(\zeta-1))=\mu_{0}+\lambda_{0}/\varphi(\ell^{\mathnormal{h}})<\mu_{0}+1/\mathnormal{e}_{\mathcal{O}}\end{math} deterministically without discarding any primitive roots.

\arithmeticsubsection{Isolating the packets and choosing the triangular primes}

At{ }a{ }split{ }prime{ }with{ }residue{ }size{ }\begin{math}\mathnormal{q}\end{math}{ }let{ }\begin{math}\mathnormal{U} = \mathnormal{q}^{\mathnormal{n}-1}\mathnormal{P}_{\mathnormal{I}}\pi(\operatorname{diag}
(\varpi,1,\ldots,1))\end{math},{ }\begin{math}\mathnormal{P}_{\mathnormal{I}}\end{math}{ }the{ }pro-\begin{math}\mathnormal{p}\end{math}{ }Iwahori{ }average.
For{ }a{ }spherical{ }eigenvector{ }\begin{math}\mathnormal{x}\end{math}{ }let{ }\begin{math}\mathnormal{s}_{\mathnormal{j}}\mathnormal{x}\end{math}{ }sum{ }translates{ }for{ }residue
codimension{ }\begin{math}\mathnormal{j}\end{math},{ }and{ }\begin{math}\mathnormal{T}_{\mathnormal{j}}\end{math}{ }the{ }part{ }containing{ }the{ }first{ }line.
Upper{ }row{ }translations{ }give{ }all{ }graphs{ }of{ }functionals{ }on{ }a{ }tail{ }subspace
of{ }dimension{ }\begin{math}\mathnormal{n}-1-\mathnormal{j}\end{math},{ }each{ }\begin{math}\mathnormal{q}^{\mathnormal{j}}\end{math}{ }times.{ }For{ }the{ }inverse{ }translate{ }the
lower{ }column{ }runs{ }over{ }\begin{math}\mathnormal{q}^{\mathnormal{j}}\end{math}{ }cosets{ }modulo{ }that{ }subspace.{ }Splitting{ }off
the{ }zero{ }functional{ }gives
\begin{displaymath}
 UT_{\mathnormal{j}} = \mathnormal{q}^{\mathnormal{j}}(\mathnormal{s}_{\mathnormal{j}+1}\mathnormal{x}-\mathnormal{T}_{\mathnormal{j}+1}),\qquad
 \mathnormal{s}_{\mathnormal{j}} \mathnormal{U}^{*}\mathnormal{x} = \mathnormal{q}^{\mathnormal{n}-1}\mathnormal{T}_{\mathnormal{j}-1}+\mathnormal{q}^{\mathnormal{j}} \mathnormal{U}^{*}\mathnormal{T}_{\mathnormal{j}}\quad(1 \leq \mathnormal{j} < \mathnormal{n})
\end{displaymath}
with{ }\begin{math}\mathnormal{T}_{0} = \mathnormal{x},\mathnormal{T}_{\mathnormal{n}} = 0\end{math},{ }\begin{math}\mathnormal{s}_{\mathnormal{n}} \mathnormal{U}^{*}\mathnormal{x} = \mathnormal{q}^{\mathnormal{n}-1}\mathnormal{T}_{\mathnormal{n}-1}\end{math}.
Put{ }\begin{math}\mathnormal{P}_{\mathnormal{j}}(\mathnormal{Z}) = \sum_{\mathnormal{i} \leq \mathnormal{j}}(-1)^{\mathnormal{i}} \mathnormal{q}^{\binom{\mathnormal{i}}{2}}\mathnormal{s}_{\mathnormal{i}} \mathnormal{Z}^{\mathnormal{j}-\mathnormal{i}}\end{math},{ }\begin{math}\mathnormal{s}_{0} = 1\end{math},
\begin{math}\mathnormal{P} = \mathnormal{P}_{\mathnormal{n}}\end{math}.{ }Induction{ }gives{ }\begin{math}\mathnormal{P}_{\mathnormal{j}}(\mathnormal{U})\mathnormal{x} = (-1)^{\mathnormal{j}} \mathnormal{q}^{\binom{\mathnormal{j}}{2}}\mathnormal{T}_{\mathnormal{j}}\end{math}.
For{ }\begin{math}\mathnormal{P}(\mathnormal{c}) = 0\end{math}{ }put{ }\mbox{\begin{math}\mathnormal{z} = (\mathnormal{P}(\mathnormal{Z})/(\mathnormal{Z}-\mathnormal{c}))(\mathnormal{U})\mathnormal{x} = \sum_{\mathnormal{j} < \mathnormal{n}}\mathnormal{c}^{\mathnormal{n}-1-\mathnormal{j}}\mathnormal{P}_{\mathnormal{j}}(\mathnormal{U})\mathnormal{x}\end{math}}.
Substituting{ }the{ }adjoint{ }recurrence{ }cancels{ }consecutive{ }terms{ }and{ }gives
\begin{displaymath}
 cU^{*}\mathnormal{z} = \mathnormal{q}^{-\mathnormal{n}}\mathnormal{P}(qc)\mathnormal{U}^{*}\mathnormal{x}+\mathnormal{q}^{\mathnormal{n}-2}\mathnormal{z},\qquad
 \mathnormal{c}(\mathnormal{q}^{\mathnormal{n}}-1)\langle \mathnormal{x},\mathnormal{z}\rangle = \mathnormal{P}(qc)\|\mathnormal{x}\|^{2} .
\end{displaymath}
The{ }second{ }identity{ }uses{ }\begin{math}UU^{*}\mathnormal{x} = \mathnormal{q}^{2\mathnormal{n}-2}\mathnormal{x}\end{math}{ }and{ }\begin{math}Uz = cz\end{math}.
Pairing{ }with{ }\begin{math}\mathnormal{z}\end{math}{ }gives
\begin{displaymath}
 (|\mathnormal{c}|^{2}-\mathnormal{q}^{\mathnormal{n}-2})\|\mathnormal{z}\|^{2} = \mathnormal{q}^{-\mathnormal{n}}|\mathnormal{P}(qc)|^{2}\|\mathnormal{x}\|^{2}/(\mathnormal{q}^{\mathnormal{n}}-1).
\end{displaymath}
Thus{ }\begin{math}|\mathnormal{c}|^{2} < \mathnormal{q}^{\mathnormal{n}-2}\end{math}{ }forces{ }\begin{math}\mathnormal{P}(qc) = 0\end{math},{ }which{ }in{ }turn{ }makes{ }\begin{math}\mathnormal{z} = 0\end{math}
by{ }orthogonality{ }to{ }every{ }\begin{math}\mathnormal{U}^{\mathnormal{i}}\mathnormal{x}\end{math}.{ }Inverse{ }double{ }cosets{ }give
\begin{math}\mathnormal{s}_{\mathnormal{n}-\mathnormal{i}} = \mathnormal{s}_{\mathnormal{n}}\overline{\mathnormal{s}_{\mathnormal{i}}}\end{math},{ }hence{ }root{ }symmetry{ }\begin{math}\mathnormal{c} \mapsto \mathnormal{q}^{\mathnormal{n}-1}/\bar{\mathnormal{c}}\end{math}.
A{ }weak{ }packet{ }has{ }eigenvalue{ }\begin{math}1\end{math}{ }at{ }every{ }normalized{ }group{ }element.
Starting{ }at{ }\begin{math}\mathnormal{A}_{\mathnormal{w}}\end{math},{ }\begin{math}|\mathnormal{A}_{\mathnormal{w}}|^{2} = \mathnormal{q}^{\mathnormal{r}'}\end{math},{ }iteration{ }to{ }the{ }midpoint{ }and
reflection{ }give{ }the{ }roots{ }\begin{math}\mathnormal{A}_{\mathnormal{w}}\mathnormal{q}^{\mathnormal{i}}\end{math},{ }\begin{math}0 \leq \mathnormal{i} < \mathnormal{t}'\end{math}.{ }The{ }cofactors{ }for
\begin{math}\mathnormal{i} < \mathnormal{t}'-1\end{math}{ }annihilate{ }\begin{math}\mathnormal{x}\end{math},{ }hence{ }so{ }does{ }their{ }gcd.{ }The{ }cyclic{ }space{ }is{ }also
\begin{math}\mathnormal{U}^{*}\end{math}-stable{ }by{ }the{ }recurrence.

Write{ }\begin{math}\mathnormal{T}_{\mathnormal{x},\mathnormal{w}}\end{math}{ }for{ }the{ }monic{ }normalized{ }quotient{ }after{ }removing{ }the
string.{ }For{ }prescribed{ }\begin{math}\mathnormal{g}\end{math},{ }perturb{ }by{ }\begin{math}\delta^{\ell^{\nu}}\end{math},{ }with{ }\begin{math}\delta\end{math}
one{ }of{ }\begin{math}1,\gamma,\ldots,\gamma^{\mathnormal{r}'}\end{math}.{ }The{ }polynomial
\begin{math}\det(1-\mathnormal{Z}\rho_{\mathnormal{x}_{0}}(\mathnormal{g}))\end{math}{ }cannot{ }vanish{ }on{ }all{ }these{ }distinct{ }residual
scalars.{ }Chebotarev{ }thus{ }realizes{ }the{ }prescription{ }with
\begin{math}\det(1-\rho_{\mathnormal{x}_{0}}(\phi))\end{math}{ }a{ }unit,{ }preserving{ }additive{ }evaluations{ }modulo
\begin{math}\ell^{\nu}\end{math}{ }on{ }\begin{math}\ker(\chi \bmod \ell^{\nu})\end{math}.{ }Cancel{ }the{ }monic{ }string{ }modulo
\begin{math}\pi\end{math}{ }on{ }weak{ }packets{ }congruent{ }to{ }\begin{math}\mathnormal{x}_{0}\end{math}{ }and{ }obtain{ }\begin{math}\mathnormal{T}_{\mathnormal{x},\mathnormal{w}}(1)\end{math}{ }a{ }unit.
Take{ }\begin{math}\mathnormal{e}_{\mathnormal{j}} = \prod_{\mathnormal{x}} \mathnormal{T}_{\mathnormal{x},\mathnormal{w}}/\mathnormal{T}_{\mathnormal{x},\mathnormal{w}}(1)\end{math}{ }on{ }those{ }packets{ }and
\begin{math}\mathnormal{Q}_{\mathnormal{j}} = (\mathnormal{Z}-\mathnormal{q}^{\mathnormal{t}'-1})\mathnormal{e}_{\mathnormal{j}}\end{math}.{ }The{ }gcd{ }calculation{ }implies{ }that{ }the{ }image{ }of
\begin{math}\mathnormal{Q}_{\mathnormal{j}}(\mathnormal{A}_{\mathnormal{w}}^{-1}\mathnormal{U})\end{math}{ }is{ }orthogonal{ }to{ }these{ }spherical{ }vectors.

Select{ }\begin{math}\mathnormal{A}\end{math}{ }as{ }a{ }product{ }of{ }characteristic{ }coefficient{ }differences,{ }each
annihilating{ }one{ }incongruent{ }packet{ }and{ }acting{ }as{ }a{ }unit{ }on{ }\begin{math}\mathnormal{x}_{0}\end{math}.{ }Frobenius{ }limits
preserve{ }integrality{ }since{ }the{ }coefficient{ }algebra{ }lies{ }in{ }a{ }finite
\begin{math}\mathnormal{O}\end{math}-lattice{ }and{ }is{ }closed.{ }Put{ }\begin{math}\mathnormal{a} = \gamma_{\mathrm{cyc}}^{-1}\end{math},{ }where
\begin{math}\chi(\gamma_{\mathrm{cyc}})^{\mathnormal{i}}-1 \mid \ell^{\mathnormal{h}_{0}}\end{math}{ }for{ }\begin{math}0 < \mathnormal{i} < \mathnormal{t}'\end{math},
\begin{math}\mathnormal{h}_{0} \leq \mathnormal{v}(\mathnormal{G})\end{math},{ }and{ }\begin{math}\mathnormal{C} = \ell^{\mathnormal{h}_{2} \mathnormal{h}_{0}}\end{math}.{ }Here{ }the{ }designated{ }Frobenius
provides{ }the{ }divisibilities{ }for{ }\begin{math}\ell \leq \mathnormal{h}_{2}^{2}\end{math},{ }and{ }for{ }larger{ }\begin{math}\ell\end{math}
cyclotomic{ }inertia{ }gives{ }\begin{math}\mathnormal{h}_{0} = 0\end{math}.{ }In{ }the{ }group{ }algebra{ }write
\begin{displaymath}
 \mathnormal{B} = ([\gamma \mathnormal{a}]-1)-\mathnormal{y}([\mathnormal{a}]-1)+\ell^{\mathnormal{K}} \mathnormal{C}\sum_{\mathnormal{g}}\lambda_{\mathnormal{g}}([\mathnormal{g}]-1),\qquad \mathnormal{b}_{\mathnormal{x}} = \det \mathnormal{N}_{\mathnormal{x}}(\mathnormal{B}).
\end{displaymath}
This{ }annihilates{ }the{ }trivial{ }slot.{ }Each{ }nonweak{ }base{ }packet{ }has{ }some{ }invertible
\begin{math}\mathnormal{N}_{\mathnormal{x}}(\mathnormal{g})-\mathnormal{I}\end{math},{ }so{ }an{ }integer{ }\begin{math}\lambda_{\mathnormal{g}}\end{math}{ }avoids{ }the{ }finitely{ }many{ }determinant
roots{ }while{ }preserving{ }earlier{ }nonvanishings.{ }Fix{ }\begin{math}\mathnormal{p}(\mathnormal{T}) = \prod_{\mathrm{nonweak}}
(\mathnormal{T}-\mathnormal{b}_{\mathnormal{x}})\end{math}{ }before{ }choosing{ }\begin{math}\nu\end{math}.{ }Then{ }\begin{math}\mathnormal{p}(0)\neq0\end{math}{ }and{ }\begin{math}\mathnormal{T} = \mathnormal{A} \mathnormal{p}(\mathnormal{b})\end{math}{ }is{ }supported
on{ }the{ }required{ }weak{ }packets{ }at{ }base{ }level.{ }For{ }input{ }\begin{math}\ell_{*} = \mathnormal{e}_{\mathnormal{c}}\Xi'\end{math}
and{ }\begin{math}\mathnormal{w} = \mathnormal{e}_{\mathnormal{c}} \mathnormal{P}_{\mathnormal{Z}}\Xi'\end{math},{ }the{ }stated{ }right-test{ }orthogonality{ }forces
\begin{math}\mathnormal{T}\ell_{*} = Tw\end{math},{ }since{ }the{ }corresponding{ }components{ }of{ }\begin{math}\ell_{*}-\mathnormal{w}\end{math}{ }lie
in{ }\begin{math}\mathnormal{Z}^{\perp} \cap\operatorname{im}\mathnormal{e}_{\mathnormal{c}} \cap \ker \mathnormal{H}_{\mathnormal{w}}\end{math}.

For{ }the{ }Tate{ }rows{ }use{ }\begin{math}\mathnormal{L} = \mathbf{Q}(\zeta_{\mathnormal{N}\ell^{2}})\end{math},{ }\begin{math}\mathnormal{E} \subset \mathnormal{L}\end{math}.
Take{ }coset{ }representatives{ }and{ }generators{ }of{ }the{ }elementary{ }abelian
\begin{math}\ell\end{math}-quotient{ }of{ }\begin{math}\mathnormal{G}_{\mathnormal{L}}\end{math}{ }unramified{ }off{ }\begin{math}\ell\end{math}.{ }This{ }set{ }\begin{math}\mathnormal{S}_{\mathnormal{d}}\end{math}{ }detects
all{ }depths{ }by{ }induction{ }on{ }multiplication{ }by{ }\begin{math}\ell\end{math},{ }since{ }on{ }the
\begin{math}\ell\end{math}-torsion{ }the{ }restriction{ }is{ }additive.{ }Reciprocity [\bref{5}, { }VII-VIII]
bounds{ }the{ }generator{ }count{ }by{ }\begin{math}\log_{\ell} \mathnormal{h}_{\mathnormal{L}}+2[\mathnormal{L}:\mathbf{Q}]\end{math}{ }using{ }the
local{ }logarithm{ }and{ }cyclic{ }torsion.{ }Minkowski{ }and
\begin{math}\zeta_{\mathnormal{L}}(2) \leq \zeta(2)^{[\mathnormal{L}:\mathbf{Q}]}\end{math}{ }give
\begin{math}\mathnormal{h}_{\mathnormal{L}} \leq (\mathnormal{N}\ell^{2})^{2[\mathnormal{L}:\mathbf{Q}]}\end{math},{ }so{ }\begin{math}|\mathnormal{S}_{\mathnormal{d}}|\leq3(\mathnormal{N}\ell^{2})^{3} \leq \mathnormal{h}_{2}^{20}\end{math}
in{ }the{ }small-prime{ }range.

Index{ }\begin{math}\mathnormal{J}\end{math}{ }by{ }\begin{math}(\mathnormal{e},\mathnormal{s})\end{math}{ }in{ }type{ }order,{ }\begin{math}1 \leq \mathnormal{e} < \mathnormal{t}'\end{math},{ }\begin{math}\mathnormal{s} \in \mathnormal{S}_{\mathnormal{d}}\end{math}.
Put{ }\begin{math}\mathnormal{R} = \mathbf{Z}/\ell^{\nu}\end{math},{ }\begin{math}\mathnormal{U}_{\nu} = \ker(\chi \bmod \ell^{\nu}) \subset \mathnormal{G}_{\mathnormal{E}}\end{math},
\begin{math}\mathnormal{F} = \mathnormal{E}^{+}\end{math},{ }\begin{math}\kappa(gc^{\mathnormal{i}}) = \chi(\mathnormal{g})\end{math}{ }on{ }\begin{math}\mathnormal{G}_{\mathnormal{F}}\end{math}.{ }To{ }construct{ }a{ }law{ }with{ }\begin{math}\mathnormal{k}\end{math}
prescribed{ }zeros{ }in{ }\begin{math}\mathnormal{U}_{\nu}\end{math}{ }and{ }\begin{math}\mathnormal{s}_{0} \geq \mathnormal{k}\end{math}{ }earlier{ }primes{ }of{ }this{ }type,
use{ }\begin{math}\mathnormal{M} = \mathnormal{R}(\kappa^{-\mathnormal{e}})\end{math}{ }and{ }\begin{math}\mathnormal{M}^{\mathnormal{D}}\end{math}.{ }Take{ }a{ }set{ }\begin{math}\mathnormal{V}\end{math}{ }of{ }split{ }primes
witnessing{ }every{ }nonzero{ }residual{ }dual{ }restriction{ }to{ }\begin{math}\mathnormal{U}_{\nu}\end{math}{ }and
reproducing{ }the{ }\begin{math}\mathnormal{k}\end{math}{ }prescribed{ }evaluations{ }on{ }all{ }full-depth{ }dual{ }classes
unramified{ }outside{ }\begin{math}\ell\end{math},{ }infinity{ }and{ }the{ }earlier{ }primes.{ }Finiteness
and{ }Chebotarev{ }allow{ }these{ }choices.{ }Require{ }primal{ }cocycles{ }zero{ }at{ }real
and{ }earlier{ }places,{ }factoring{ }through{ }\begin{math}\kappa\end{math}{ }at{ }\begin{math}\ell\end{math},{ }unrestricted
at{ }\begin{math}\mathnormal{V}\end{math}.{ }Residual{ }dual{ }Selmer{ }classes{ }vanish{ }at{ }\begin{math}\mathnormal{V}\end{math},{ }hence{ }inflate{ }from
the{ }two-generator{ }quotient{ }\begin{math}\mathnormal{G}_{\mathnormal{F}}/\mathnormal{U}_{\nu}\end{math}{ }and{ }have{ }dimension{ }at{ }most
\begin{math}1+\mathnormal{h}^{0}(\mathnormal{F},\bar{\mathnormal{M}}^{\mathnormal{D}})\end{math}{ }for{ }\begin{math}\bar{\mathnormal{M}} = \mathnormal{M}[\ell]\end{math}.{ }Here{ }\begin{math}\dim\end{math}{ }refers{ }to{ }\begin{math}\mathbf{F}_{\ell}\end{math}-dimension.{ }Each{ }real{ }or{ }earlier{ }place
costs{ }\begin{math}-1\end{math},{ }each{ }split{ }test{ }\begin{math}+1\end{math},{ }and{ }the{ }procyclic{ }conditions{ }cost{ }at
most{ }zero.{ }Adding{ }back{ }global{ }coboundaries{ }in{ }(D.74){ }gives{ }for{ }primal
cocycles{ }\begin{math}\mathnormal{Y}_{\nu}\end{math}
\begin{displaymath}
 \dim Y_{\nu}[\ell] \leq |\mathnormal{V}|+2-\mathnormal{s}_{0}-[\mathnormal{F}:\mathbf{Q}] \leq |\mathnormal{V}|-\mathnormal{k}-1 .
\end{displaymath}
Smith{ }form{ }over{ }\begin{math}\mathnormal{R}\end{math}{ }yields{ }a{ }primitive{ }vector{ }annihilating{ }the{ }tame{ }evaluations
and{ }\begin{math}\mathnormal{k}\end{math}{ }prescribed{ }coordinate{ }vectors.{ }Interpret{ }it{ }as{ }unramified{ }dual
data{ }at{ }\begin{math}\mathnormal{V}\end{math}{ }and{ }zero{ }elsewhere{ }in{ }the{ }chosen{ }set.{ }By{ }Poitou-Tate
[\bref{88}, \bref{25}],{ }\begin{math}(\mathnormal{I}_{\mathnormal{M}} \cap \mathnormal{L}_{\mathrm{loc}})^{\perp} = \mathnormal{I}_{\mathnormal{D}}+\mathnormal{L}_{\mathrm{loc}}^{\perp}\end{math},
so{ }it{ }lifts{ }to{ }a{ }global{ }dual{ }class{ }with{ }those{ }exact{ }values{ }at{ }\begin{math}\mathnormal{V}\end{math}.
Restriction{ }gives{ }an{ }additive{ }law{ }\begin{math}\mathnormal{z}\end{math}{ }on{ }\begin{math}\mathnormal{U}_{\nu}\end{math},{ }primitive,{ }odd,{ }of
weight{ }\begin{math}\chi^{\mathnormal{e}+1}\end{math}{ }and{ }zero{ }on{ }the{ }specified{ }elements.{ }An{ }even{ }cocycle
\begin{math}\mathnormal{b}'\end{math}{ }of{ }type{ }\begin{math}\mathnormal{e}\end{math}{ }extends{ }by{ }\begin{math}\mathnormal{b}'(gc^{\mathnormal{i}}) = \mathnormal{b}'(\mathnormal{g})\end{math}.{ }Doubling{ }makes{ }the{ }real
and{ }\begin{math}\ell\end{math}{ }conditions{ }hold{ }by{ }squaring{ }group{ }elements.{ }Global{ }reciprocity{ }now{ }gives{ }\begin{math}2\mathnormal{z}(\phi_{\mathnormal{j}})\mathnormal{b}'(\tau_{\mathnormal{j}}) = 0\end{math}{ }if{ }all{ }other{ }new
\begin{math}\mathnormal{z}(\phi_{\mathnormal{i}})\end{math}{ }vanish{ }and{ }the{ }earlier{ }local{ }conditions{ }hold.

Prescribe{ }zeros{ }on{ }lifts{ }of{ }generators{ }of{ }the{ }simultaneous{ }earlier
same-type{ }image.{ }Adjust{ }a{ }unit{ }witness{ }by{ }those{ }lifts{ }to{ }eliminate{ }that{ }image.
For{ }each{ }\begin{math}\mathnormal{d} \neq \mathnormal{e}\end{math},{ }\begin{math}0 \leq \mathnormal{d} < \mathnormal{t}'\end{math},{ }apply
\begin{math}\mathnormal{u} \mapsto \gamma_{\mathrm{cyc}}\mathnormal{u}\gamma_{\mathrm{cyc}}^{-1}\mathnormal{u}^{-\mathnormal{m}^{\mathnormal{d}+1}}\end{math},
\begin{math}\mathnormal{m} = \chi(\gamma_{\mathrm{cyc}}) \bmod \ell^{\nu}\end{math}{ }lifted{ }to{ }an{ }integer.
The{ }new{ }law{ }is{ }multiplied{ }by{ }\begin{math}\mathnormal{m}^{\mathnormal{e}+1}-\mathnormal{m}^{\mathnormal{d}+1}\end{math},{ }and{ }earlier{ }types{ }die.
Thus{ }\begin{math}4\mathnormal{z}(\mathnormal{u}) \mid \mathnormal{C}\end{math},{ }including{ }at{ }\begin{math}2\end{math}{ }since{ }\begin{math}\mu_{4} \subset \mathnormal{E}\end{math}.
Set{ }\begin{math}\mathnormal{g}_{\mathnormal{s}} = (as)^{-1}sa\end{math}.{ }A{ }Frobenius{ }approximating
\begin{math}\mathnormal{g}_{\mathnormal{s}} \mathnormal{g}_{\mathnormal{s}}^{\mathnormal{c}} \mathnormal{u}(\mathnormal{u}^{\mathnormal{c}})^{-1}\end{math}{ }after{ }the{ }scalar{ }perturbation{ }reads{ }\begin{math}2\mathnormal{z}(\mathnormal{u})\end{math}{ }on
this{ }law,{ }zero{ }on{ }earlier{ }ones{ }and{ }\begin{math}2\mathnormal{b}'(\mathnormal{g}_{\mathnormal{s}})\end{math}{ }on{ }even{ }unramified-off-\begin{math}\ell\end{math}
cocycles.{ }This{ }proves{ }the{ }ordered{ }implication{ }\begin{math}Cb'(\tau_{\mathnormal{j}}) = 0\end{math}{ }once
earlier{ }tame{ }values{ }and{ }earlier{ }same-type{ }Frobenius{ }values{ }vanish.
Finally{ }\begin{math}\mathnormal{b}'(\phi_{\mathnormal{j}}) = 0\end{math}{ }at{ }its{ }type{ }gives,{ }by{ }\begin{math}(as)\mathnormal{g}_{\mathnormal{s}} = sa\end{math}{ }and{ }detection,
\begin{displaymath}
 2(\xi_{\mathnormal{e}}(\mathnormal{a})-1)\mathnormal{b}'(\mathnormal{g}) = 2(\xi_{\mathnormal{e}}(\mathnormal{g})-1)\mathnormal{b}'(\mathnormal{a}).
\end{displaymath}
Thus{ }this{ }multiple{ }is{ }a{ }coboundary.{ }The{ }normalizer{ }row{ }below{ }annihilates
coboundaries{ }after{ }one{ }more{ }factor{ }\begin{math}\xi_{\mathnormal{e}}(\mathnormal{a})-1\end{math},{ }because{ }its{ }multiplier
on{ }a{ }coboundary{ }at{ }\begin{math}\mathnormal{a}\end{math}{ }is{ }\begin{math}1-\mathnormal{y}\end{math}{ }modulo{ }\begin{math}\pi\end{math}.
Apply{ }this{ }to{ }the{ }even{ }sum{ }of{ }the{ }two{ }conjugates.{ }In{ }the{ }kernel{ }of
the{ }odd{ }difference{ }the{ }resulting{ }factor{ }is{ }\begin{math}4(\xi_{\mathnormal{e}}(\mathnormal{a})-1)^{2} \mid \mathnormal{C}\end{math}.
The{ }remaining{ }quotient{ }uses{ }the{ }odd{ }bound{ }\begin{math}\mathnormal{v}(\mathnormal{X})\end{math}{ }of{ }Calculation~D.14,{ }or{ }the
class{ }number{ }at{ }\begin{math}\mathnormal{e} = 0\end{math},{ }plus{ }the{ }local{ }defect{ }\begin{math}\mathnormal{L}_{\mathnormal{e}}\end{math}.

\arithmeticsubsection{Fitting determinants, trace relations and extraction}

Let{ }\begin{math}\Lambda = \mathnormal{O}[\mathnormal{X}_{\mathnormal{j}}:\mathnormal{j} \in \mathnormal{J}]\end{math},{ }\begin{math}\mathcal{A} = \Lambda[\mathnormal{G}_{\mathnormal{E}}]\end{math},
\begin{math}\mathnormal{P} = \ell^{\nu}\end{math},{ }\begin{math}\nu \geq \mathnormal{K}\end{math},{ }and{ }use
the{ }Hecke{ }ideal{ }\begin{math}\mathnormal{I}\end{math}{ }generated{ }by{ }\begin{math}\mathnormal{P}\end{math}{ }times{ }traces{ }and
\begin{displaymath}
 \mathnormal{r}-\mathnormal{X}_{\mathnormal{j}}\mathnormal{s} =\operatorname{tr}\left(
 \big[\mathnormal{N}_{\mathnormal{x}}(\tau_{\mathnormal{j}})-1-\mathnormal{X}_{\mathnormal{j}}(\mathnormal{N}_{\mathnormal{x}}(\phi_{\mathnormal{j}})-1)\mathnormal{e}_{\mathnormal{j}}(\mathnormal{N}_{\mathnormal{x}}(\phi_{\mathnormal{j}}))\big]\mathnormal{N}_{\mathnormal{x}}(\mathnormal{g})\right).
\end{displaymath}
We{ }can{ }use{ }the{ }same{ }variable{ }in{ }the{ }inverse-conjugate{ }version{ }obtained
by{ }polarization,{ }since{ }\begin{math}\chi(\tau_{\mathnormal{j}}),\chi(\phi_{\mathnormal{j}})\equiv1 \bmod \mathnormal{P}\end{math}.
Choose{ }constant{ }coordinates{ }\begin{math}\mathnormal{z}(\mathnormal{g})\end{math}{ }expressing{ }the{ }tuples{ }\begin{math}\mathnormal{N}_{\mathnormal{x}}(\mathnormal{g})-\mathnormal{I}\end{math}
on{ }the{ }old{ }inertia,{ }a{ }spanning{ }list{ }and{ }a{ }last{ }list{ }\begin{math}\mathfrak{s}\end{math}
of{ }detectors{ }and{ }paired{ }tame{ }generators.{ }Put
\begin{math}\mathnormal{V}(\mathnormal{w}) = \sum_{\mathnormal{i}} \mathnormal{w}_{\mathnormal{i}}([\mathnormal{g}_{\mathnormal{i}}]-1)\end{math},{ }\begin{math}\mathnormal{B} = \mathnormal{V}(\omega)\end{math}{ }after{ }packet{ }evaluation,{ }using{ }the{ }displayed
normalizer,{ }and{ }\begin{math}\eta_{\mathnormal{e}}([\mathnormal{g}]) = \xi_{\mathnormal{e}}(\mathnormal{g})\end{math}.
Let{ }\begin{math}\mathcal{T}\end{math}{ }consist{ }of{ }elements{ }whose{ }traces{ }after{ }all{ }group
multiplications{ }belong{ }to{ }\begin{math}\mathnormal{I}\end{math}.{ }Cyclicity{ }makes{ }this{ }a{ }two-sided{ }ideal.
The{ }map{ }\begin{math}\mathnormal{V}:\mathcal{A}^{\{\mathnormal{i}\}} \to \mathcal{A}\end{math}{ }is{ }left{ }linear.
Consequently{ }\begin{math}\mathcal{N} = \mathnormal{V}^{-1}(\mathcal{T}+(\ker\eta_{0})\mathnormal{B})\end{math}{ }is{ }a
left{ }\begin{math}\mathcal{A}\end{math}-module.{ }It{ }contains
\begin{displaymath}
 \begin{gathered}
 \mathnormal{P} \mathnormal{e}_{\mathnormal{i}},\quad \mathnormal{z}(gh)-\mathnormal{z}(\mathnormal{g})-[\mathnormal{g}]\mathnormal{z}(\mathnormal{h}),\quad \mathnormal{z}(\mathnormal{g}_{\mathnormal{i}})-\mathnormal{e}_{\mathnormal{i}},\quad ([\mathnormal{g}]-1)\omega,\\
 \mathnormal{z}(\tau_{\mathnormal{j}})-\mathnormal{X}_{\mathnormal{j}} \mathnormal{e}_{\mathnormal{j}}([\phi_{\mathnormal{j}}])\mathnormal{z}(\phi_{\mathnormal{j}}),\quad \mathnormal{o}_{\mathnormal{v}}([\delta_{\mathnormal{v}}])\mathnormal{e}_{\mathnormal{i}} ,
 \end{gathered}
\end{displaymath}
where{ }\begin{math}\mathnormal{e}_{\mathnormal{i}}\end{math}{ }in{ }a{ }row{ }is{ }a{ }basis{ }vector{ }and{ }\begin{math}\mathnormal{o}_{\mathnormal{v}}(\mathnormal{Z}) = \psi(\delta_{\mathnormal{v}})-\mathnormal{Z}\end{math}
or{ }\begin{math}\sum_{\mathnormal{i} < \mathnormal{G}}\mathnormal{Z}^{\mathnormal{i}}\end{math}{ }by{ }the{ }twist{ }or{ }old{ }inertia{ }relation.
At{ }\begin{math}\mathnormal{X}_{\mathnormal{j}} = 0\end{math}{ }a{ }main-block{ }annihilator{ }modulo{ }\begin{math}\ell^{\mathnormal{K}}\end{math}{ }is{ }a{ }cocycle,
normalized{ }since{ }\begin{math}\mathnormal{y}-1\end{math}{ }is{ }a{ }unit,{ }unramified{ }at{ }the{ }new{ }pairs.
The{ }tuple{ }relations{ }give{ }continuity{ }by{ }factoring{ }through{ }the{ }tuple
lattice.{ }The{ }local{ }reduction{ }and{ }fitted{ }bound{ }give{ }the{ }upper{ }bound
\begin{displaymath}
 \mathnormal{b}_{\mathrm{main}} = \mathnormal{e}_{\mathnormal{O}}((10fr'+1)\mathnormal{c}_{\ell}+\mathnormal{L}_{\mathrm{main}}) < Ke_{\mathnormal{O}} .
\end{displaymath}
Hence{ }no{ }Smith{ }exponent{ }reaches{ }the{ }truncation:{ }such{ }an{ }exponent,
including{ }an{ }infinite{ }one,{ }would{ }by{ }itself{ }contribute{ }\begin{math}Ke_{\mathnormal{O}}\end{math}{ }to{ }the
truncated{ }annihilator{ }length.{ }The{ }full{ }main{ }row{ }lattice{ }therefore{ }has
colength{ }at{ }most{ }\begin{math}\mathnormal{b}_{\mathrm{main}}\end{math}.{ }Matrix{ }units{ }in{ }the{ }main{ }span{ }put
each{ }ordinary{ }row{ }in{ }any{ }prescribed{ }position{ }of{ }a{ }block{ }row.{ }Grouping
a{ }basis{ }in{ }sets{ }of{ }\begin{math}\mathnormal{r}'\end{math}{ }rows{ }and{ }lifting{ }to{ }\begin{math}\mathcal{N}\end{math}{ }gives{ }a
square{ }matrix{ }\begin{math}\mathnormal{M}_{0}\end{math}{ }over{ }\begin{math}\mathcal{A}\end{math}.{ }Write
\begin{math}\mathnormal{D}_{\mathnormal{x}} = \det\rho_{\mathnormal{x}}(\mathnormal{M}_{0})\end{math},{ }the{ }determinant{ }of{ }the{ }flattened{ }main{ }block.
Then
\begin{math}\mathnormal{v}_{\mathnormal{O}}(\mathnormal{D}_{\mathnormal{x}_{0}}(0)) \leq \mathnormal{b}_{\mathrm{main}}\end{math}.

On{ }a{ }Tate{ }slot{ }discard{ }the{ }old{ }coordinates.{ }Projecting{ }also{ }away{ }from
\begin{math}\mathfrak{s}\end{math}{ }leaves{ }the{ }full{ }middle{ }module{ }since{ }any{ }detecting{ }dual
form{ }gives{ }a{ }cocycle{ }zero{ }on{ }\begin{math}\mathnormal{S}_{\mathnormal{d}}\end{math}{ }and{ }unramified{ }off{ }\begin{math}\ell\end{math}.
Here{ }it{ }is{ }enough{ }to{ }detect{ }the{ }constant{ }preimage:{ }it{ }contains{ }\begin{math}\mathnormal{P}\end{math}
times{ }the{ }constant{ }coordinate{ }lattice,{ }so{ }finite{ }duality{ }over{ }\begin{math}\mathnormal{O}/\mathnormal{P}\end{math}
detects{ }any{ }missing{ }constant{ }unit{ }row.{ }Those{ }rows{ }generate{ }the{ }entire
middle{ }module{ }over{ }\begin{math}\Lambda\end{math}.

Let{ }its{ }rank{ }be{ }\begin{math}\mathnormal{c}_{0}\end{math}.{ }For{ }each{ }\begin{math}\mathnormal{e}\end{math}{ }choose{ }a{ }\begin{math}\mathnormal{c}_{0}\end{math}-row{ }matrix{ }\begin{math}\mathnormal{W}_{\mathnormal{e}}\end{math}
in{ }\begin{math}\mathcal{N}\end{math}{ }whose{ }middle{ }block{ }evaluates{ }to{ }\begin{math}\mathnormal{I}_{\mathnormal{c}_{0}}\end{math}{ }at{ }\begin{math}\eta_{\mathnormal{e}}\end{math}.
Suppose{ }the{ }current{ }rows{ }\begin{math}\mathnormal{V}_{0}\end{math}{ }already{ }have{ }this{ }property{ }at{ }all
earlier{ }slots,{ }and{ }denote{ }their{ }middle{ }block{ }by{ }\begin{math}\mathnormal{V}_{0,\mathrm{mid}}\end{math}.
The{ }correction
\begin{displaymath}
 \mathnormal{V}_{0}\longleftarrow \mathnormal{V}_{0}+(\mathnormal{I}_{\mathnormal{c}_{0}}-\mathnormal{V}_{0,\mathrm{mid}})\mathnormal{W}_{\mathnormal{e}}
\end{displaymath}
stays{ }in{ }the{ }same{ }left{ }module.{ }Its{ }discrepancy{ }vanishes{ }at{ }every
earlier{ }slot,{ }while{ }its{ }new{ }middle{ }block{ }at{ }\begin{math}\mathnormal{e}\end{math}{ }is
\begin{math}\eta_{\mathnormal{e}}(\mathnormal{V}_{0,\mathrm{mid}})+(\mathnormal{I}-\eta_{\mathnormal{e}}(\mathnormal{V}_{0,\mathrm{mid}}))\mathnormal{I} = \mathnormal{I}\end{math}.
Induction{ }therefore{ }gives{ }common{ }pivot{ }rows{ }\begin{math}\nu_{\mathnormal{i}}\end{math}{ }whose{ }middle
block{ }is{ }the{ }identity{ }at{ }every{ }Tate{ }slot.{ }This{ }argument{ }does{ }not
require{ }the{ }characters{ }\begin{math}\xi_{\mathnormal{e}}\end{math}{ }to{ }be{ }distinct{ }modulo{ }\begin{math}\pi\end{math}.

Put{ }\begin{math}\mathnormal{s}_{0} = |\mathfrak{s}|\end{math}.{ }After{ }applying{ }\begin{math}\eta_{\mathnormal{e}}\end{math}{ }and{ }discarding{ }the
old{ }coordinates,{ }subtract{ }the{ }middle{ }coordinates{ }times{ }the{ }rows
\begin{math}\eta_{\mathnormal{e}}(\nu_{\mathnormal{i}})\end{math}.{ }Let{ }\begin{math}\mathnormal{p}_{\mathnormal{e}}\end{math}{ }be{ }the{ }resulting{ }\begin{math}\Lambda\end{math}-linear{ }map{ }to
the{ }last{ }\begin{math}\mathnormal{s}_{0}\end{math}{ }coordinates,{ }and{ }define
\begin{displaymath}
 \mathnormal{N}_{\mathnormal{e}} = \mathnormal{p}_{\mathnormal{e}}\bigl(\eta_{\mathnormal{e}}(\mathcal{N})\bigr) \subset \Lambda^{\mathnormal{s}_{0}},
 \qquad
 \Phi_{\mathnormal{e}}:\mathnormal{E}_{0} \longrightarrow \Lambda^{\mathnormal{s}_{0}},\quad
 \Phi_{\mathnormal{e}} = \mathnormal{p}_{\mathnormal{e}}\circ\eta_{\mathnormal{e}}|_{\mathnormal{E}_{0}},
\end{displaymath}
where{ }\begin{math}\mathnormal{E}_{0} = \mathnormal{O}^{\{\mathnormal{i}\}}\end{math}{ }is{ }the{ }module{ }of{ }constant{ }coordinate{ }rows.
The{ }image{ }of{ }\begin{math}\Phi_{\mathnormal{e}}\end{math}{ }can{ }contain{ }\begin{math}\mathnormal{X}_{\mathnormal{j}}\end{math}: ``constant''{ }specifies{ }its
domain,{ }not{ }its{ }values{ }after{ }the{ }pivot{ }operation.{ }For{ }\begin{math}\mathnormal{g} \in \mathfrak{s}\end{math},
\begin{math}\Phi_{\mathnormal{e}}(\mathnormal{z}(\mathnormal{g}))\end{math}{ }is{ }the{ }corresponding{ }standard{ }basis{ }vector{ }modulo
\begin{math}\mathnormal{N}_{\mathnormal{e}}\end{math}.{ }The{ }two{ }ties{ }give
\begin{displaymath}
 \Phi_{\mathnormal{e}}(\mathnormal{z}(\tau_{\mathnormal{j},\pm}))-
 \mathnormal{X}_{\mathnormal{j}}\Phi_{\mathnormal{e}}(\mathnormal{z}(\phi_{\mathnormal{j},\pm})) \in \mathnormal{N}_{\mathnormal{e}}.
\end{displaymath}
The{ }scalar{ }value{ }of{ }\begin{math}\mathnormal{e}_{\mathnormal{j}}\end{math}{ }is{ }\begin{math}1\end{math}{ }modulo{ }\begin{math}\mathnormal{P}\end{math},{ }and{ }\begin{math}\mathnormal{P}\Lambda^{\mathnormal{s}_{0}}\end{math}{ }is
already{ }contained{ }in{ }\begin{math}\mathnormal{N}_{\mathnormal{e}}\end{math},{ }which{ }justifies{ }removing{ }it{ }here.

We{ }use{ }the{ }following{ }constant-preimage{ }form{ }of{ }the{ }determinant
lemma.{ }For{ }a{ }submodule{ }\begin{math}\mathnormal{H} \subset \Lambda^{\mathnormal{s}_{0}}\end{math}{ }containing
\begin{math}\mathnormal{P}\Lambda^{\mathnormal{s}_{0}}\end{math},{ }an{ }\begin{math}\mathnormal{O}\end{math}-linear{ }map{ }\begin{math}\Phi:\mathnormal{E}_{0} \to \Lambda^{\mathnormal{s}_{0}}\end{math},
and{ }\begin{math}\mathnormal{U} \subset \mathnormal{E}_{0}\end{math},{ }set
\begin{displaymath}
 \mathnormal{J}_{\mathnormal{H}} = \Phi^{-1}(\mathnormal{H}),\qquad \mathnormal{H}_{\mathnormal{U}} = \mathnormal{H}+\Lambda\Phi(\mathnormal{U}),\qquad
 \mathnormal{d} =\operatorname{length}_{\mathnormal{O}}((\mathnormal{U}+\mathnormal{J}_{\mathnormal{H}})/\mathnormal{J}_{\mathnormal{H}}).
\end{displaymath}
Then
\begin{displaymath}
 \pi^{\mathnormal{d}}\operatorname{Fitt}_{0}(\Lambda^{\mathnormal{s}_{0}}/\mathnormal{H}_{\mathnormal{U}})
 \subseteq\operatorname{Fitt}_{0}(\Lambda^{\mathnormal{s}_{0}}/\mathnormal{H}).
\end{displaymath}
Indeed,{ }choose{ }cyclic{ }generators{ }of{ }\begin{math}(\mathnormal{U}+\mathnormal{J}_{\mathnormal{H}})/\mathnormal{J}_{\mathnormal{H}}\end{math}{ }of{ }orders
\begin{math}\pi^{\mathnormal{d}_{\mathnormal{i}}}\end{math},{ }with{ }\begin{math}\sum \mathnormal{d}_{\mathnormal{i}} = \mathnormal{d}\end{math},{ }and{ }lift{ }them{ }to{ }\begin{math}\mathnormal{u}_{\mathnormal{i}} \in \mathnormal{U}\end{math}.
Their{ }images{ }generate{ }\begin{math}\mathnormal{H}_{\mathnormal{U}}\end{math}{ }modulo{ }\begin{math}\mathnormal{H}\end{math},{ }and
\begin{math}\pi^{\mathnormal{d}_{\mathnormal{i}}}\Phi(\mathnormal{u}_{\mathnormal{i}}) \in \mathnormal{H}\end{math}.{ }In{ }the{ }alternating{ }expansion{ }of{ }a{ }full
minor{ }a{ }repeated{ }row{ }contributes{ }zero.{ }Each{ }added{ }row{ }therefore{ }occurs
at{ }most{ }once{ }in{ }a{ }nonzero{ }term.{ }Multiplying{ }by{ }\begin{math}\prod_{\mathnormal{i}}\pi^{\mathnormal{d}_{\mathnormal{i}}}\end{math}{ }puts
every{ }such{ }term{ }in{ }the{ }old{ }determinant{ }ideal.
Duality{ }into{ }\begin{math}\mathnormal{O}/\mathnormal{P}\end{math}{ }is{ }exact{ }on{ }finite{ }\begin{math}\mathnormal{P}\end{math}-torsion{ }modules{ }and{ }preserves
length,{ }as{ }follows{ }by{ }identifying{ }it{ }with{ }duality{ }into
\begin{math}\operatorname{Frac}(\mathnormal{O})/\mathnormal{O}\end{math}.{ }Thus{ }\begin{math}\mathnormal{d}\end{math}{ }is{ }also{ }the{ }length{ }of{ }the{ }forms
on{ }\begin{math}\mathnormal{E}_{0}/\mathnormal{J}_{\mathnormal{H}}\end{math}{ }lost{ }on{ }imposing{ }zero{ }on{ }\begin{math}\mathnormal{U}\end{math}.{ }All{ }preimages{ }here{ }are
preimages{ }of{ }polynomial{ }modules,{ }before{ }specialization.

Let{ }\begin{math}\mathfrak{q} = (\mathnormal{X}_{\mathnormal{j}}^{2}:\mathnormal{j} \in \mathnormal{J})\end{math},
\begin{math}\mathnormal{P}_{\mathnormal{e}} = \prod_{\operatorname{type}(\mathnormal{j}) = \mathnormal{e}}\mathnormal{X}_{\mathnormal{j}}\end{math}{ }and
\begin{math}\mathnormal{P}_{< \mathnormal{e}} = \prod_{\mathnormal{d} < \mathnormal{e}}\mathnormal{P}_{\mathnormal{d}}\end{math}.{ }Start{ }with
\begin{math}\mathnormal{H} = \mathnormal{N}_{\mathnormal{e}}+(\mathfrak{q}:\mathnormal{P}_{< \mathnormal{e}})\Lambda^{\mathnormal{s}_{0}}\end{math}{ }and{ }use{ }\begin{math}\Phi = \Phi_{\mathnormal{e}}\end{math}.
First{ }adjoin{ }the{ }constant{ }rows{ }imposing{ }strict{ }local{ }zeros.{ }Their
lost-form{ }length{ }\begin{math}\lambda_{1}\end{math}{ }charges{ }\begin{math}\pi^{\lambda_{1}}\end{math}{ }in{ }the
preceding{ }lemma.{ }Next,{ }in{ }type{ }order,{ }adjoin
\begin{displaymath}
 \mathnormal{v}_{\mathnormal{j}} = \Phi_{\mathnormal{e}}\bigl(\mathnormal{z}(\phi_{\mathnormal{j},+})-\mathnormal{z}(\phi_{\mathnormal{j},-})\bigr)
 \qquad(\operatorname{type}(\mathnormal{j}) = \mathnormal{e}).
\end{displaymath}
Variables{ }of{ }earlier{ }types{ }belong{ }to{ }\begin{math}(\mathfrak{q}:\mathnormal{P}_{< \mathnormal{e}})\end{math},{ }and
earlier{ }same-type{ }Frobenius{ }differences{ }have{ }already{ }been{ }adjoined.
The{ }ties{ }therefore{ }annihilate{ }the{ }corresponding{ }earlier{ }tame{ }differences.
The{ }ordered{ }reciprocity{ }implication{ }annihilates
\begin{math}\mathnormal{C}\Phi_{\mathnormal{e}}(\mathnormal{z}(\tau_{\mathnormal{j},+})-\mathnormal{z}(\tau_{\mathnormal{j},-}))\end{math}{ }on{ }the{ }remaining{ }forms.
Finite{ }dual{ }separation,{ }applied{ }to{ }the{ }constant{ }preimage,{ }puts{ }this
element{ }in{ }the{ }current{ }\begin{math}\mathnormal{H}\end{math}.{ }The{ }difference{ }of{ }the{ }two{ }ties{ }now{ }gives
\begin{math}CX_{\mathnormal{j}}\mathnormal{v}_{\mathnormal{j}} \in \mathnormal{H}\end{math}.{ }The{ }one-row{ }determinant{ }expansion{ }shows{ }that{ }adjoining
\begin{math}\mathnormal{v}_{\mathnormal{j}}\end{math}{ }costs{ }\begin{math}CX_{\mathnormal{j}}\end{math}.

Call{ }the{ }module{ }after{ }these{ }adjunctions{ }\begin{math}\mathnormal{H}'\end{math}.{ }Only{ }at{ }this{ }point{ }put
\begin{math}\mathnormal{H}'_{0} = \mathnormal{H}'+(\mathnormal{X}_{\mathnormal{j}}:\mathnormal{j} \in \mathnormal{J})\Lambda^{\mathnormal{s}_{0}}\end{math}.{ }Its{ }forms{ }are{ }unramified{ }at
the{ }new{ }pairs{ }and{ }satisfy{ }the{ }required{ }same-type{ }Frobenius{ }equalities.
The{ }kernel{ }of{ }their{ }odd{ }difference{ }is{ }annihilated{ }by{ }\begin{math}\mathnormal{C}\end{math}:{ }the{ }even{ }part
becomes{ }a{ }coboundary{ }after{ }the{ }triangular{ }multiplier,{ }and{ }the
normalizer{ }annihilates{ }it{ }after{ }the{ }further{ }factor{ }\begin{math}\xi_{\mathnormal{e}}(\mathnormal{a})-1\end{math}.
The{ }divisor{ }\begin{math}4(\xi_{\mathnormal{e}}(\mathnormal{a})-1)^{2} \mid \mathnormal{C}\end{math}{ }includes{ }the{ }case{ }\begin{math}\ell = 2\end{math}.
At{ }\begin{math}\mathnormal{e} = 0\end{math}{ }use{ }the{ }unramified{ }class-number{ }bound.{ }Consequently{ }the
length{ }of{ }the{ }remaining{ }forms{ }modulo{ }their{ }\begin{math}\mathnormal{C}\end{math}-torsion{ }is{ }at{ }most
\begin{math}\lambda_{2}\end{math},{ }with
\begin{math}\lambda_{1}+\lambda_{2} \leq \mathnormal{b}_{\mathnormal{e}} = \mathnormal{e}_{\mathnormal{O}}(\mathnormal{L}_{\mathnormal{e}}+\mathnormal{v}(\mathnormal{X}))\end{math}.

Adjoin{ }\begin{math}\mathnormal{C}\Phi_{\mathnormal{e}}(\mathnormal{z}(\mathnormal{g}))\end{math}{ }for{ }\begin{math}\mathnormal{g} \in \mathfrak{s}\end{math}{ }to{ }\begin{math}\mathnormal{H}'_{0}\end{math}.
The{ }lemma{ }charges{ }\begin{math}\pi^{\mathnormal{d}_{2}}\end{math}{ }with{ }\begin{math}\mathnormal{d}_{2} \leq \lambda_{2}\end{math};{ }the{ }enlarged
module{ }contains{ }\begin{math}\mathnormal{C}\end{math}{ }times{ }every{ }standard{ }basis{ }row.{ }Hence
\begin{math}\pi^{\mathnormal{d}_{2}}\mathnormal{C}^{\mathnormal{s}_{0}} \in\operatorname{Fitt}_{0}(\Lambda^{\mathnormal{s}_{0}}/\mathnormal{H}'_{0})\end{math}.
Evaluate{ }a{ }determinant{ }expression{ }for{ }this{ }element{ }at{ }zero.
Every{ }row{ }of{ }\begin{math}\mathnormal{H}'_{0}\end{math}{ }agrees{ }there{ }with{ }a{ }row{ }of{ }\begin{math}\mathnormal{H}'\end{math},{ }so{ }the{ }expression
lifts{ }to{ }\begin{math}\mathnormal{D}_{\mathnormal{e}} \in\operatorname{Fitt}_{0}(\Lambda^{\mathnormal{s}_{0}}/\mathnormal{H}')\end{math}{ }with
\begin{math}\mathnormal{D}_{\mathnormal{e}}(0) = \pi^{\mathnormal{d}_{2}}\mathnormal{C}^{\mathnormal{s}_{0}}\end{math}.{ }Multiplying{ }backwards{ }through{ }the
adjunctions{ }gives
\begin{math}\Gamma_{\mathnormal{e}}\mathnormal{P}_{\mathnormal{e}} \in\operatorname{Fitt}_{0}(\Lambda^{\mathnormal{s}_{0}}/\mathnormal{H})\end{math},{ }where
\begin{math}\Gamma_{\mathnormal{e}} = \pi^{\lambda_{1}}\mathnormal{C}^{\deg \mathnormal{P}_{\mathnormal{e}}}\mathnormal{D}_{\mathnormal{e}}\end{math}.
Expand{ }its{ }generating{ }minors{ }modulo{ }the{ }colon{ }ideal.{ }This{ }produces
\begin{displaymath}
 \mathnormal{d}_{\mathnormal{e}} \in\operatorname{Fitt}_{0}(\Lambda^{\mathnormal{s}_{0}}/\mathnormal{N}_{\mathnormal{e}}),\quad
 \mathnormal{d}_{\mathnormal{e}} \equiv \Gamma_{\mathnormal{e}} \mathnormal{P}_{\mathnormal{e}} \bmod (\mathfrak{q}:\mathnormal{P}_{< \mathnormal{e}}),\quad
 \mathnormal{v}_{\mathnormal{O}}(\Gamma_{\mathnormal{e}}(0)) \leq \mathnormal{b}_{\mathnormal{e}}+(\deg \mathnormal{P}_{\mathnormal{e}}+\mathnormal{s}_{0})\mathnormal{v}_{\mathnormal{O}}(\mathnormal{C}).
\end{displaymath}
The{ }exact{ }telescoping{ }formula{ }is
\begin{displaymath}
 \prod_{\mathnormal{e}} \mathnormal{d}_{\mathnormal{e}}-\prod_{\mathnormal{e}}\Gamma_{\mathnormal{e}}\mathnormal{P}_{\mathnormal{e}}
 = \sum_{\mathnormal{e}}\left(\prod_{\mathnormal{u} < \mathnormal{e}}\Gamma_{\mathnormal{u}}\mathnormal{P}_{\mathnormal{u}}\right)
 (\mathnormal{d}_{\mathnormal{e}}-\Gamma_{\mathnormal{e}}\mathnormal{P}_{\mathnormal{e}})\left(\prod_{\mathnormal{u} > \mathnormal{e}}\mathnormal{d}_{\mathnormal{u}}\right).
\end{displaymath}
Every{ }summand{ }contains
\begin{math}\mathnormal{P}_{< \mathnormal{e}}(\mathfrak{q}:\mathnormal{P}_{< \mathnormal{e}}) \subset \mathfrak{q}\end{math}.{ }Thus
\begin{math}\prod_{\mathnormal{e}} \mathnormal{d}_{\mathnormal{e}} \equiv (\prod_{\mathnormal{e}}\Gamma_{\mathnormal{e}})\prod_{\mathnormal{j}}\mathnormal{X}_{\mathnormal{j}} \bmod \mathfrak{q}\end{math}.

The{ }interpolation{ }elements
\begin{math}\mathnormal{q}_{\mathnormal{e}} = \mathnormal{C}\prod_{\mathnormal{u} \neq \mathnormal{e}}([\mathnormal{a}]-\xi_{\mathnormal{u}}(\mathnormal{a}))/\prod_{\mathnormal{u} \neq \mathnormal{e}}(\xi_{\mathnormal{e}}(\mathnormal{a})-\xi_{\mathnormal{u}}(\mathnormal{a}))\end{math}
are{ }integral{ }by{ }separation{ }and{ }satisfy{ }\begin{math}\eta_{\mathnormal{u}}(\mathnormal{q}_{\mathnormal{e}}) = \mathnormal{C}\delta_{\mathnormal{u},\mathnormal{e}}\end{math}.
The{ }ordered{ }product
\begin{math}\mathnormal{k}_{0} = \prod_{\mathnormal{x}}(\mathnormal{y}_{\mathnormal{x}}-[\gamma_{\mathnormal{x}}])/(\mathnormal{y}_{\mathnormal{x}}-1)\end{math}{ }over{ }genuine{ }packets{ }acts{ }as
identity{ }on{ }Tate{ }slots,{ }since{ }\begin{math}\chi(\gamma_{\mathnormal{x}}) = 1\end{math},{ }and{ }zero{ }on{ }every
genuine{ }main{ }block.{ }On{ }that{ }block{ }one{ }entire{ }factor{ }is{ }zero,{ }so{ }the
ordering{ }of{ }the{ }other{ }factors{ }presents{ }no{ }difficulty.

Expand{ }\begin{math}\mathnormal{d}_{\mathnormal{e}}\end{math}{ }as{ }a{ }finite{ }\begin{math}\Lambda\end{math}-linear{ }combination
\begin{math}\sum_{\mathnormal{i}} \mathnormal{c}_{\mathnormal{e},\mathnormal{i}}\det \mathnormal{B}_{\mathnormal{e},\mathnormal{i}}\end{math}{ }of{ }minors{ }of{ }\begin{math}\mathnormal{N}_{\mathnormal{e}}\end{math}.{ }For{ }a{ }choice{ }of{ }one
minor{ }at{ }each{ }slot,{ }lift{ }its{ }rows{ }to{ }\begin{math}\mathcal{N}\end{math}.{ }Assemble{ }the{ }old
diagonal{ }rows,{ }the{ }common{ }middle{ }pivots,{ }and,{ }in{ }each{ }last{ }position,
the{ }sum{ }over{ }\begin{math}\mathnormal{e}\end{math}{ }of{ }the{ }lifted{ }last{ }rows{ }multiplied{ }on{ }the{ }left{ }by
\begin{math}\mathnormal{q}_{\mathnormal{e}}\end{math}.{ }These{ }are{ }rows{ }of{ }one{ }matrix{ }\begin{math}\mathnormal{M}\end{math}{ }in{ }the{ }same{ }module.
At{ }slot{ }\begin{math}\mathnormal{e}\end{math}{ }its{ }old{ }block{ }is{ }diagonal{ }with{ }entries{ }\begin{math}\mathnormal{o}_{\mathnormal{v}}(1)\end{math},{ }its
middle{ }block{ }is{ }the{ }identity,{ }and{ }clearing{ }the{ }middle{ }block{ }leaves
\begin{math}\mathnormal{C}\end{math}{ }times{ }the{ }chosen{ }last{ }matrix.{ }Its{ }Tate{ }determinant{ }is{ }therefore
\begin{math}\mathnormal{A}_{*}\det \mathnormal{B}_{\mathnormal{e},\mathnormal{i}_{\mathnormal{e}}}\end{math},{ }with
\begin{math}\mathnormal{A}_{*} = (\prod_{\mathnormal{v}} \mathnormal{o}_{\mathnormal{v}}(1))\mathnormal{C}^{\mathnormal{s}_{0}}\end{math}.
Replace{ }\begin{math}\mathnormal{M}\end{math}{ }entrywise{ }by{ }\begin{math}\mathnormal{M}_{0}+\mathnormal{k}_{0}(\mathnormal{M}-\mathnormal{M}_{0})\end{math}.{ }Left-module{ }closure
preserves{ }all{ }its{ }row{ }relations.{ }The{ }Tate{ }evaluations{ }are{ }unchanged,
while{ }its{ }genuine{ }main{ }determinant{ }is{ }\begin{math}\mathnormal{D}_{\mathnormal{x}}\end{math}.{ }On{ }a{ }genuine{ }packet
the{ }flattened{ }determinant{ }of{ }this{ }single{ }matrix{ }is{ }consequently
\begin{displaymath}
 \mathnormal{D}_{\mathnormal{x}} \mathnormal{A}_{*}^{\mathnormal{t}'}\prod_{\mathnormal{e}}\det \mathnormal{B}_{\mathnormal{e},\mathnormal{i}_{\mathnormal{e}}}.
\end{displaymath}

To{ }see{ }why{ }these{ }determinants{ }yield{ }an{ }integral{ }Hecke{ }function,{ }write
\begin{math}\mathcal{S}\end{math}{ }for{ }the{ }integral{ }Hecke{ }coefficient{ }algebra{ }over{ }\begin{math}\Lambda\end{math},{ }and{ }expand
matrices{ }into{ }elementary{ }blocks{ }times{ }group{ }elements.{ }Amitsur's{ }formula
[\bref{80}, Theorem and (6)] reduces coefficients to words, which are zero,
off{ }diagonal,{ }or{ }a{ }group{ }element{ }times{ }a{ }scalar{ }in{ }one{ }diagonal{ }block.
The{ }first{ }two{ }have{ }determinant{ }factor{ }one;{ }the{ }third{ }uses{ }the
characteristic{ }coefficients{ }of{ }the{ }group{ }element,{ }which{ }lie{ }in
\begin{math}\mathcal{S}\end{math}.{ }Thus{ }all{ }flattened{ }characteristic{ }coefficients{ }belong
to{ }\begin{math}\mathcal{S}\end{math}.{ }Cayley-Hamilton{ }supplies{ }a{ }matrix{ }over
\begin{math}\mathcal{S}[\mathnormal{G}_{\mathnormal{E}}]\end{math}{ }whose{ }evaluation{ }\begin{math}\mathnormal{W}\end{math}{ }is{ }the{ }flattened{ }adjugate.
Writing{ }the{ }row
relations{ }as{ }\begin{math}\mathnormal{V}(\mathnormal{M}_{\mathnormal{i}}) = \mathnormal{r}_{\mathnormal{i}}+\lambda_{\mathnormal{i}} \mathnormal{B}\end{math}{ }with{ }\begin{math}\mathnormal{r}_{\mathnormal{i}} \in \mathcal{T}\end{math}{ }and
\begin{math}\lambda_{\mathnormal{i}} \in \ker\eta_{0}\end{math},{ }let{ }\begin{math}\mathnormal{v}\end{math}{ }be{ }the{ }column{ }with{ }entries
\begin{math}[\mathnormal{g}_{\mathnormal{i}}]-1\end{math}.{ }Then{ }\begin{math}Mv = \mathnormal{r}+\lambda \mathnormal{B}\end{math}{ }and{ }\begin{math}\omega \mathnormal{v} = \mathnormal{B}\end{math}.
Multiplication{ }by{ }\begin{math}\mathnormal{W}\end{math}{ }and{ }then{ }by{ }\begin{math}\omega\end{math}{ }gives
\begin{displaymath}
 (\mathnormal{D}-\omega \mathnormal{W}\lambda)\mathnormal{B} = \omega Wr,\qquad \mathnormal{D} = \det \mathnormal{N}_{\mathnormal{x}}(\mathnormal{M}),
\end{displaymath}
after{ }packet{ }evaluation.{ }For{ }\begin{math}\mathnormal{h} \in \mathcal{A}\end{math}{ }put
\begin{math}\mathnormal{f}_{\mathnormal{M},\mathnormal{h}} =\operatorname{tr}((\mathnormal{D}-\omega \mathnormal{W}\lambda)\mathnormal{h}) \in \mathcal{S}\end{math}.
Multiply{ }the{ }last{ }identity{ }on{ }the{ }right{ }by{ }\begin{math}\operatorname{adj}(\mathnormal{B})\mathnormal{h}\end{math}
and{ }take{ }traces.{ }The{ }right{ }traces{ }belong{ }to{ }\begin{math}\mathnormal{I}\end{math}{ }by{ }the{ }defining
property{ }of{ }\begin{math}\mathcal{T}\end{math}{ }and{ }cyclicity,{ }so{ }\begin{math}bf_{\mathnormal{M},\mathnormal{h}} \in \mathnormal{I}\end{math}.
For{ }the{ }chosen{ }minors{ }take
\begin{math}\mathnormal{h} = \mathnormal{k}_{0}\mathnormal{q}_{0}\prod_{\mathnormal{e}} \mathnormal{c}_{\mathnormal{e},\mathnormal{i}_{\mathnormal{e}}}\end{math},{ }where{ }\begin{math}\mathnormal{q}_{0}\end{math}{ }now{ }denotes{ }the{ }trivial-slot
interpolation{ }element.{ }On{ }a{ }genuine{ }packet{ }it{ }acts{ }only{ }on{ }the
trivial{ }Tate{ }slot,{ }by{ }\begin{math}\mathnormal{C}\prod_{\mathnormal{e}} \mathnormal{c}_{\mathnormal{e},\mathnormal{i}_{\mathnormal{e}}}\end{math}.{ }Hence{ }every
\begin{math}\lambda_{\mathnormal{i}} \mathnormal{h}\end{math}{ }vanishes{ }there.{ }Sum{ }over{ }the{ }choices{ }of{ }minors{ }to{ }obtain
an{ }integral{ }function{ }\begin{math}\mathnormal{f}_{*}\end{math}{ }satisfying
\begin{displaymath}
 bf_{*} \in \mathnormal{I},\qquad \mathnormal{f}_{*}(\mathnormal{x}) = \mathnormal{C} \mathnormal{A}_{*}^{\mathnormal{t}'}\mathnormal{D}_{\mathnormal{x}}\prod_{\mathnormal{e}} \mathnormal{d}_{\mathnormal{e}}
 \quad\text{on genuine packets}.
\end{displaymath}
The{ }congruence{ }modulo{ }\begin{math}\mathfrak{q}\end{math}{ }makes{ }every{ }proper{ }squarefree
coefficient{ }vanish{ }there.{ }Its{ }full{ }squarefree{ }coefficient{ }at{ }\begin{math}\mathnormal{x}_{0}\end{math}{ }is
\begin{displaymath}
 \mathnormal{d} = \mathnormal{C} \mathnormal{A}_{*}^{\mathnormal{t}'}\mathnormal{D}_{\mathnormal{x}_{0}}(0)\prod_{\mathnormal{e}}\Gamma_{\mathnormal{e}}(0).
\end{displaymath}
Therefore
\begin{displaymath}
 \mathnormal{v}_{\mathnormal{O}}(\mathnormal{d}) \leq \mathnormal{b}_{\mathrm{main}}+\sum_{\mathnormal{e}} \mathnormal{b}_{\mathnormal{e}}+\mathnormal{t}'\sum_{\mathnormal{v}} \mathnormal{v}_{\mathnormal{O}}(\mathnormal{o}_{\mathnormal{v}}(1))
 +(2\mathnormal{t}'|\mathfrak{s}|+|\mathnormal{J}|+1)\mathnormal{v}_{\mathnormal{O}}(\mathnormal{C}).
\end{displaymath}
The{ }two{ }twist{ }readings{ }cost{ }\begin{math}2\mathnormal{c}_{\ell}\end{math},{ }old{ }readings{ }\begin{math}8fv(\mathnormal{G})\end{math},
\begin{math}|\mathfrak{s}|\leq |\mathnormal{S}_{\mathnormal{d}}|+2|\mathnormal{J}|\end{math}{ }and
\begin{math}(|\mathnormal{J}|+|\mathnormal{S}_{\mathnormal{d}}|)\mathnormal{h}_{2}\mathnormal{h}_{0} \leq \mathnormal{h}_{2}^{22}\mathnormal{h}_{0}\end{math}.
By{ }(D.66),{ }\begin{math}\mathnormal{L}_{\mathrm{main}}+\sum \mathnormal{L}_{\mathnormal{e}}\leq4fr'\operatorname{loss}_{\mathrm{crys}}(\ell)\end{math}.
Consequently
\[
 \begin{split}
 \mathnormal{v}(\mathnormal{G}^{3}\mathnormal{d}) \leq{}&4fr'\operatorname{loss}_{\mathrm{crys}}(\ell)+\mathnormal{t}'\mathnormal{v}(\mathnormal{X})\\
 &+\big(10fr'+4+\mathnormal{t}'(2+8\mathnormal{f})+(4\mathnormal{t}'+1)\mathnormal{h}_{2}^{22}+\mathnormal{h}_{2}\big)\mathnormal{c}_{\ell}
 \leq \mathnormal{r}'\mathnormal{b}_{\ell} ,
 \end{split}
\]
using{ }\begin{math}\mathnormal{b}_{\ell} = \mathnormal{h}_{2}^{27}(\mathnormal{c}_{\ell}+\mathnormal{v}(\mathnormal{X}))+4\mathnormal{f}\operatorname{loss}_{\mathrm{crys}}(\ell)\end{math}
and{ }sufficiently{ }large{ }size.

\arithmeticsubsection{Turning the polynomial into an integral diagonal test}

At{ }prime{ }\begin{math}\mathnormal{j}\end{math}{ }let{ }\begin{math}\Gamma =\operatorname{GL}_{\mathnormal{n}}(\mathnormal{k}_{\mathnormal{w}})\end{math},{ }\begin{math}\mathnormal{H}\end{math}{ }its{ }first-line
stabilizer,{ }\begin{math}\mathnormal{N}_{\mathnormal{j}}\end{math}{ }the{ }group{ }sum,{ }\begin{math}\mathnormal{N} = \prod \mathnormal{N}_{\mathnormal{j}}\end{math}.
Take{ }the{ }logarithm{ }of{ }the{ }first{ }diagonal{ }entry{ }on{ }\begin{math}\mathnormal{H}\end{math}{ }modulo{ }\begin{math}\mathnormal{P}\end{math},
normalized{ }at{ }the{ }tame{ }unit,{ }and{ }of{ }the{ }determinant{ }on{ }\begin{math}\Gamma\end{math}.
The{ }latter{ }is{ }the{ }transfer{ }of{ }the{ }former.{ }On{ }a{ }diagonal
\begin{math}(\mathnormal{z},1,\ldots,1)\end{math}{ }only{ }the{ }first{ }line{ }contributes{ }since{ }mixed{ }orbits{ }have
length{ }\begin{math}\operatorname{ord}(\mathnormal{z})\end{math},{ }and{ }transvections{ }have{ }order{ }prime{ }to
\begin{math}\ell\end{math}.{ }Let{ }\begin{math}\mathnormal{J}_{\mathnormal{f}},\mathnormal{D}_{\mathnormal{f}}\end{math}{ }be{ }the{ }corresponding{ }weighted{ }group{ }sums,
\begin{math}\mathnormal{B}_{\mathnormal{f}} = \mathnormal{Q}_{\mathnormal{j}}(\mathnormal{A}_{\mathnormal{w}}^{-1}\mathnormal{U})\mathnormal{J}_{\mathnormal{f}}\end{math},{ }\begin{math}\mathnormal{A}_{\pm}\end{math}{ }sums{ }of{ }translations{ }by{ }line{ }representatives
or{ }their{ }inverses,{ }and{ }\begin{math}\mathnormal{F}_{\mathnormal{j}} = -\mathnormal{A}_{+}\mathnormal{B}_{\mathnormal{v}} \mathnormal{A}_{-}\end{math}{ }for{ }\begin{math}\mathnormal{v}(\mathnormal{x})\end{math}{ }lifting{ }\begin{math}\mathnormal{x} \bmod \mathnormal{P}\end{math}.
For{ }a{ }subgroup{ }\begin{math}\Delta\end{math},{ }the{ }multiplier{ }\begin{math}\Psi_{\Delta}\end{math}{ }supported{ }on{ }one
point{ }per{ }orbit{ }with{ }value{ }\begin{math}\mathnormal{G}/|\operatorname{Stab}_{\Delta}|\end{math}{ }satisfies
\begin{math}\sum_{\mathnormal{g} \in \Delta}\rho(\mathnormal{g})\Psi_{\Delta}\rho(\mathnormal{g})^{-1} = GI\end{math}.
Write{ }\begin{math}gc_{\eta} = \mathnormal{c}_{\mathnormal{g}\eta}\mathnormal{h}(\mathnormal{g},\eta)\end{math}.{ }Shifting{ }the{ }weight{ }in{ }\begin{math}\mathnormal{J}_{\mathnormal{v}}\end{math}{ }gives
\begin{displaymath}
 GF_{\mathnormal{j}}(\rho(\mathnormal{g})-1) \equiv \mathnormal{N}_{\mathnormal{j}} \mathnormal{V}_{\mathnormal{g}} \bmod \mathnormal{P},\quad
 \mathnormal{V}_{\mathnormal{g}} = \Psi_{\mathnormal{H}} \mathnormal{B}_{1}\sum_{\eta} \mathnormal{v}(\mathnormal{b}_{\mathnormal{H}}(\mathnormal{h}(\mathnormal{g},\eta)))\rho(\mathnormal{c}_{\eta}^{-1}),\qquad
 \widehat{\mathnormal{T}} \mathnormal{N} \mathnormal{V}_{\mathnormal{g}} = 0.
\end{displaymath}
Indeed{ }\begin{math}\mathnormal{N}_{\mathnormal{j}}\Psi_{\mathnormal{H}} \mathnormal{B}_{1} = GA_{+} \mathnormal{B}_{1}\end{math}{ }by{ }\begin{math}\mathnormal{H}\end{math}-invariance.{ }Spherical
orthogonality{ }gives{ }\begin{math}\widehat{\mathnormal{T}} \mathnormal{N} \mathnormal{B}_{1} = 0\end{math},{ }and{ }cancellation{ }of{ }\begin{math}|\Gamma|\end{math}
in{ }characteristic{ }zero{ }proves{ }the{ }last{ }equality.

On{ }a{ }determinant{ }character,{ }untwisting{ }gives{ }a{ }spherical{ }representation
and{ }inertia{ }acts{ }by{ }\begin{math}\zeta \mathnormal{I}\end{math}.{ }For{ }a{ }nontrivial{ }first-entry{ }character{ }the
center{ }excludes{ }spherical{ }vectors.{ }Reversing{ }coordinates{ }after{ }inverse
transpose{ }identifies{ }its{ }invariants{ }with{ }the{ }last-entry{ }space{ }of
Clozel-Harris-Taylor [\bref{27}, { }proof{ }of{ }Lemma{ }3.1.5, { }pp.\ 89-91].
The{ }Steinberg{ }alternative{ }has{ }trivial{ }unit{ }character,{ }so{ }there{ }is{ }one
ramified{ }character{ }\begin{math}\mu\end{math}.{ }Duality{ }sends{ }the{ }inverse{ }coset{ }to{ }the{ }forward
one{ }and{ }gives{ }\begin{math}\mathnormal{U}\end{math}-eigenvalue{ }\begin{math}\mathnormal{q}^{(\mathnormal{n}-1)/2}\mu^{-1}(\varpi)\end{math}.
Under the split comparison and [\bref{48}, \S\S1.1, 2.8-2.9], [\bref{30}, \S8.5],
the{ }marked{ }inertia{ }line{ }has{ }this{ }Frobenius{ }eigenvalue{ }before{ }normalization.
A{ }commuting{ }unipotent{ }acts{ }trivially{ }on{ }the{ }line.{ }Thus{ }inside{ }traces
with{ }\begin{math}\mathnormal{N}_{\mathnormal{x}}(\tau)-1\end{math}{ }one{ }may{ }substitute{ }\begin{math}\mathnormal{A}_{\mathnormal{w}}^{-1}\mathnormal{U}\end{math}{ }for{ }\begin{math}\mathnormal{N}_{\mathnormal{x}}(\phi)\end{math}{ }there.
These{ }conclusions{ }require{ }the{ }stated{ }split{ }local-global{ }compatibility.

Write{ }\begin{math}\mathnormal{r}',\mathnormal{s}'\end{math}{ }temporarily{ }for{ }traces{ }with{ }\begin{math}\mathnormal{Q}_{\mathnormal{j}}(\mathnormal{N}_{\mathnormal{x}}(\phi))\end{math}{ }inserted
after{ }\begin{math}\mathnormal{N}_{\mathnormal{x}}(\tau)-1\end{math},{ }or{ }alone,{ }respectively,{ }before{ }\begin{math}\mathnormal{N}_{\mathnormal{x}}(\mathnormal{g})\end{math}.
Then{ }\begin{math}\mathnormal{s}'\equiv \mathnormal{s} \bmod \mathnormal{P}\end{math}{ }as{ }\begin{math}\mathnormal{q}\equiv1\end{math}.{ }On{ }the{ }two{ }character{ }spaces,
respectively,{ }with{ }\begin{math}\mathnormal{b}_{\Gamma}(\gamma_{\Gamma}) = 1\end{math},
\begin{displaymath}
 \mathnormal{D}_{\mathnormal{f}}\widehat{\mathnormal{r}}' = (\rho(\gamma_{\Gamma})-1)\mathnormal{D}_{\mathnormal{f}}\widehat{\mathnormal{s}}',
 \qquad \mathnormal{B}_{\Delta \mathnormal{f}}\widehat{\mathnormal{r}} = \mathnormal{J}_{\Delta \mathnormal{f}}\widehat{\mathnormal{r}}',
 \quad \Delta \mathnormal{f}(\mathnormal{x}) = \mathnormal{f}(\mathnormal{x}-1)-\mathnormal{f}(\mathnormal{x}).
\end{displaymath}
For{ }\begin{math}\mathnormal{f} = \mathnormal{v}(\mathnormal{v}+1)\end{math},{ }\begin{math}\Delta \mathnormal{f} \equiv -2\mathnormal{v}\end{math}.{ }Transfer{ }gives
\begin{math}\mathnormal{A}_{+}\mathnormal{J}_{\mathnormal{v}} \mathnormal{A}_{-} \equiv \mathnormal{D}_{\mathnormal{v}}\end{math},{ }and{ }shifting{ }\begin{math}\mathnormal{D}_{\mathnormal{v}}\end{math}{ }gives
\begin{math}(\rho(\gamma_{\Gamma})-1)\mathnormal{D}_{\mathnormal{v}} \equiv -\mathnormal{N}_{\mathnormal{j}}\end{math}.{ }Hence
\begin{math}2\mathnormal{F}_{\mathnormal{j}}\widehat{\mathnormal{r}}\equiv2\mathnormal{N}_{\mathnormal{j}}\widehat{\mathnormal{s}}\end{math}{ }and{ }\begin{math}\mathnormal{N}_{\mathnormal{j}}\widehat{\mathnormal{r}} = 0\end{math}.
No{ }cancellation{ }of{ }\begin{math}2\end{math}{ }modulo{ }\begin{math}\mathnormal{P}\end{math}{ }is{ }used.

Set{ }\begin{math}\mathnormal{k} = |\mathnormal{J}|+1\end{math},{ }\begin{math}\mathnormal{P}_{*} = \mathnormal{G}^{2}\mathnormal{T}\end{math},{ }\begin{math}\ell_{0} = \mathnormal{G}\ell_{*}\end{math},{ }and{ }work{ }modulo
\begin{math}\mathnormal{P}\mathcal{E}\ell_{0}\end{math}{ }in{ }the{ }integral{ }endomorphism{ }orbit
\begin{math}\mathcal{E}\ell_{0}\end{math}.{ }Put{ }\begin{math}\Theta_{\mathnormal{d}} = \prod_{\mathnormal{j}} \mathnormal{F}_{\mathnormal{j}}^{1-\mathnormal{d}_{\mathnormal{j}}}\mathnormal{N}_{\mathnormal{j}}^{\mathnormal{d}_{\mathnormal{j}}}\end{math}
for{ }binary{ }\begin{math}\mathnormal{d}\end{math},{ }zero{ }otherwise.{ }Then
\[
 \NumberedFormula{\widehat{\mathnormal{P}}_{*}^{\,\mathnormal{m}}\Theta_{\mathnormal{d}} \mathnormal{z} = 0
 \quad\text{if }|\mathnormal{d}|+\mathnormal{m} \geq \mathnormal{k},\quad \mathnormal{N}\widehat{\mathnormal{T}}\mathnormal{z} = 0 .}
 \tag{D.75}
\]
For{ }\begin{math}\mathnormal{m} = 0\end{math}{ }the{ }factor{ }is{ }zero.{ }At{ }the{ }induction{ }step{ }the{ }first{ }congruence
makes{ }\begin{math}\mathnormal{W} = \widehat{\mathnormal{P}}_{*}^{\mathnormal{m}}\Theta_{\mathnormal{d}} \mathnormal{G}\end{math}{ }right{ }invariant{ }when{ }\begin{math}|\mathnormal{d}|+\mathnormal{m}+1 \geq \mathnormal{k}\end{math},
since{ }the{ }extra{ }\begin{math}\mathnormal{N}_{\mathnormal{j}}\end{math}{ }raises{ }the{ }degree{ }and{ }\begin{math}\mathnormal{N}\widehat{\mathnormal{T}} \mathnormal{V}_{\mathnormal{g}} = 0\end{math}.
Thus{ }\begin{math}WG = \mathnormal{W}\Psi \mathnormal{N}\end{math}{ }for{ }the{ }full{ }orbit{ }multiplier.{ }Apply{ }to{ }\begin{math}\widehat{\mathnormal{T}}\mathnormal{z}\end{math}.
The{ }second{ }congruence{ }makes{ }\begin{math}2\sum_{\mathnormal{d}}\Theta_{\mathnormal{d}}\widehat{\mathnormal{a}}_{\mathnormal{d}}\end{math}{ }vanish{ }on{ }the
ideal{ }\begin{math}\mathnormal{I}\end{math}{ }for{ }a{ }polynomial{ }\begin{math}\sum \mathnormal{a}_{\mathnormal{d}} \mathnormal{X}^{\mathnormal{d}}\end{math}.

Choose{ }\begin{math}\nu\end{math}{ }in{ }advance{ }so{ }\begin{math}\ell^{\nu} = 2\mathnormal{w}_{0}(\mathnormal{G}^{2}\mathnormal{p}(0))^{\mathnormal{k}}\end{math}{ }with{ }\begin{math}\mathnormal{w}_{0} \in \mathnormal{O}\end{math}.
Apply{ }the{ }evaluation{ }to
\begin{math}(\mathnormal{P}_{*}^{\mathnormal{k}}-(\mathnormal{G}^{2}\mathnormal{p}(0))^{\mathnormal{k}} \mathnormal{A}^{\mathnormal{k}})\mathnormal{f}_{*} \in \mathnormal{I}\end{math}{ }at{ }\begin{math}\Psi\ell_{0}\end{math},{ }multiplying{ }by{ }\begin{math}\mathnormal{w}_{0}\end{math}.
The{ }constant{ }scalar{ }term{ }disappears{ }modulo{ }\begin{math}\mathnormal{P}\end{math}.{ }Proper{ }squarefree
coefficients{ }vanish{ }by{ }(D.75),{ }since{ }\begin{math}\mathnormal{N}\Psi\ell_{0} = \mathnormal{G}\ell_{0}\end{math}{ }and{ }the
separator{ }replaces{ }\begin{math}\ell_{*}\end{math}{ }by{ }\begin{math}\mathnormal{w}\end{math}.{ }The{ }top{ }term{ }before{ }reduction{ }is
\begin{math}\mathnormal{P} \mathnormal{G}\widehat{\mathnormal{A}}^{\mathnormal{k}}\widehat{\mathnormal{f}}_{*,\mathbf1}(Gw)\end{math}.
Cancel{ }\begin{math}\mathnormal{P}\end{math}{ }in{ }characteristic{ }zero{ }to{ }get{ }integrality{ }of
\begin{math}\mathnormal{G}^{2}\widehat{\mathnormal{A}}^{\mathnormal{k}}\widehat{\mathnormal{f}}_{*,\mathbf1} \mathnormal{w}\end{math}.
One{ }more{ }\begin{math}\mathnormal{G}\end{math}{ }clears{ }pairing{ }stabilizers.{ }Since{ }\begin{math}\mathnormal{A}(\mathnormal{x}_{0})\end{math}{ }is{ }a{ }unit,{ }the
tested{ }eigenvalue{ }has{ }norm{ }at{ }least{ }\begin{math}\exp(-\mathnormal{r}'\beta_{\mathnormal{j},\ell})\end{math},
\begin{math}\beta_{\mathnormal{j},\ell} = \mathnormal{b}_{\ell}\log\ell\end{math}.

We{ }finish{ }directly{ }in{ }the{ }coefficient{ }field.{ }Put{ }\begin{math}\mathnormal{D} = \dim Z\end{math}.
Use{ }the{ }prescribed{ }left{ }and{ }right{ }frames{ }\begin{math}(\mathnormal{x}_{\mathnormal{i}})\end{math}{ }and{ }\begin{math}(\mathnormal{y}_{\mathnormal{i}})\end{math},
each{ }of{ }length{ }\begin{math}\mathnormal{D}\end{math}.{ }In{ }the{ }joint{ }eigenbasis{ }collect{ }a{ }finite
family{ }of{ }tests{ }indexed{ }by{ }\begin{math}1 \leq \mathnormal{a} \leq \mathnormal{h}\end{math},{ }choosing{ }one{ }for
each{ }eigenline{ }from{ }the{ }preceding{ }construction.{ }Write{ }\begin{math}\mathnormal{r}_{\mathnormal{Z}} = \mathnormal{r}\end{math}
on{ }the{ }full{ }range{ }and{ }\begin{math}\mathnormal{r}_{\mathnormal{Z}} = 1\end{math}{ }on{ }a{ }line.{ }For{ }each{ }\begin{math}\mathnormal{i}\end{math}{ }some{ }test
has{ }\begin{math}|\lambda_{ia}|_{\ell} \geq \exp(-\mathnormal{r}_{\mathnormal{Z}}\beta_{\mathnormal{j},\ell})\end{math}.
For{ }each{ }integral{ }test{ }in{ }the{ }finite{ }family{ }let{ }the{ }paired{ }matrix
be{ }\begin{math}\mathnormal{M}_{\mathnormal{a}} = \mathnormal{L}\operatorname{diag}(\lambda_{1\mathnormal{a}},\ldots,\lambda_{Da})\mathnormal{R}\end{math},
where{ }\begin{math}\mathnormal{L},\mathnormal{R}\end{math}{ }include{ }the{ }two{ }fixed{ }frame{ }changes{ }and{ }the{ }metric.
The{ }right-test{ }orthogonality{ }proved{ }above{ }is{ }needed{ }for{ }this
factorization.{ }All{ }the{ }entries{ }of{ }\begin{math}\mathnormal{M}_{\mathnormal{a}}\end{math}{ }are{ }integral.{ }Define
\begin{displaymath}
 \mathnormal{M}(\mathnormal{X}) = \sum_{\mathnormal{a} = 1}^{\mathnormal{h}} \mathnormal{X}^{\mathnormal{a}-1}\mathnormal{M}_{\mathnormal{a}},\qquad
 \mathnormal{f}_{\mathnormal{i}}(\mathnormal{X}) = \sum_{\mathnormal{a} = 1}^{\mathnormal{h}}\lambda_{ia}\mathnormal{X}^{\mathnormal{a}-1}.
\end{displaymath}
Taking{ }determinants{ }in{ }the{ }polynomial{ }ring{ }gives
\begin{displaymath}
 \det \mathnormal{M}(\mathnormal{X}) = \det(LR)\prod_{\mathnormal{i} = 1}^{\mathnormal{D}} \mathnormal{f}_{\mathnormal{i}}(\mathnormal{X}).
\end{displaymath}
For{ }the{ }maximum{ }coefficient{ }norm{ }\begin{math}\|\ \|_{\mathrm{G}}\end{math},{ }multiplication
is{ }exact.{ }In{ }fact,{ }divide{ }each{ }nonzero{ }polynomial{ }by{ }one{ }of{ }its
largest{ }coefficients.{ }Each{ }reduction{ }is{ }nonzero,{ }and{ }their{ }product
is{ }nonzero{ }over{ }the{ }residue{ }field.{ }Restoring{ }the{ }scalars{ }proves
multiplicativity{ }over{ }the{ }original{ }field.{ }Thus
\begin{displaymath}
 1 \geq \|\det \mathnormal{M}(\mathnormal{X})\|_{\mathrm{G}}
   = |\det(LR)|_{\ell}\prod_{\mathnormal{i} = 1}^{\mathnormal{D}}\max_{\mathnormal{a}}|\lambda_{ia}|_{\ell} .
\end{displaymath}
The{ }maximizing{ }\begin{math}\mathnormal{a}\end{math}{ }can{ }differ{ }at{ }every{ }coordinate.{ }No{ }extension
of{ }the{ }residue{ }field{ }and{ }no{ }simultaneous{ }choice{ }of{ }a{ }maximizing
operator{ }are{ }required.{ }For{ }instance,{ }over{ }\begin{math}\mathbb{Q}_{2}\end{math}{ }take{ }the
two{ }diagonals{ }\begin{math}(1,0,1)\end{math}{ }and{ }\begin{math}(0,1,1)\end{math}.{ }A{ }linear{ }combination{ }with
integral{ }coefficients{ }has{ }diagonal{ }\begin{math}(\mathnormal{u},\mathnormal{v},\mathnormal{u}+\mathnormal{v})\end{math}.{ }These{ }cannot{ }all
be{ }units{ }since{ }two{ }odd{ }integers{ }have{ }even{ }sum.{ }Yet{ }the{ }polynomial
diagonal{ }\begin{math}(1,\mathnormal{X},1+\mathnormal{X})\end{math}{ }has{ }determinant{ }\begin{math}\mathnormal{X}+\mathnormal{X}^{2}\end{math}{ }of{ }Gauss{ }norm{ }one.
More{ }generally,{ }individual{ }lower{ }bounds
\begin{math}\mathnormal{e}^{-\eta_{\mathnormal{i}}}\end{math}{ }cost{ }only{ }\begin{math}\sum_{\mathnormal{i}}\eta_{\mathnormal{i}}\end{math}{ }in{ }the{ }logarithm.
Taking{ }\begin{math}\eta_{\mathnormal{i}} = \mathnormal{r}_{\mathnormal{Z}}\beta_{\mathnormal{j},\ell}\end{math}{ }from{ }the{ }preceding{ }tests{ }yields
\[
 \NumberedFormula{\left|\mathnormal{j}_{\iota}\!\left(\det(\langle \mathnormal{x}_{\mathnormal{a}},\mathnormal{P}_{\mathnormal{Z}}\mathnormal{y}_{\mathnormal{b}}\rangle)_{\mathnormal{a},\mathnormal{b}}\right)\right|_{\ell}
 \leq \exp(\mathnormal{D} \mathnormal{r}_{\mathnormal{Z}}\beta_{\mathnormal{j},\ell}).}
 \tag{D.76}
\]
This{ }conclusion{ }uses{ }the{ }two{ }prescribed{ }test{ }lattices{ }and{ }their
orthogonality.{ }It{ }does{ }not{ }extend{ }to{ }arbitrary{ }test{ }vectors.
\arithmeticsection{The finite tests and the signed inequality}
\noindent Fix{ }the{ }original{ }rows{ }\begin{math}\mathnormal{y}\end{math}{ }with{ }their{ }presentations,{ }the
completion{ }\begin{math}\mathnormal{z}\end{math}{ }and{ }the{ }resulting{ }nonzero{ }number{ }\begin{math}\mathnormal{Y}\end{math}{ }in{ }D.15.
For{ }a{ }putative{ }strict{ }witness{ }(D.60){ }take{ }the{ }character{ }provided
by{ }D.19{ }and{ }use{ }\begin{math}\psi = \theta^{\mathnormal{j}}\end{math}{ }at{ }stage{ }\begin{math}\mathnormal{j}\end{math}.{ }The{ }two{ }integral
tests{ }in{ }(D.76){ }must{ }hold{ }at{ }this{ }same{ }character{ }with{ }the{ }two
coefficient{ }readings.{ }We{ }first{ }extract{ }a{ }bound{ }for{ }the{ }fixed
number{ }\begin{math}\mathnormal{Y}\end{math}{ }from{ }these{ }tests.{ }The{ }passage{ }from{ }that{ }bound{ }to
a{ }signed{ }prime{ }sum{ }will{ }use{ }only{ }inequalities{ }of{ }real{ }numbers.

\arithmeticsubsection{Recovering the compressed determinant}
For{ }the{ }small-block{ }metric{ }\begin{math}\mathnormal{D}_{-}\end{math}{ }let{ }\begin{math}\mathnormal{B}_{-}\end{math}{ }be{ }its{ }integral{ }adjoint{ }factor,{ }\begin{math}\mathnormal{D}_{-} \mathnormal{B}_{-} = \mathnormal{k}_{\mathnormal{j}} \mathnormal{I}\end{math}.{ }A{ }table{ }\begin{math}\mathnormal{f}_{\mathnormal{a},\mathnormal{b}}\end{math}{ }at{ }member{ }and{ }class{ }\begin{math}\mathnormal{a} = (\mathnormal{i},\mathnormal{c})\end{math}{ }has{ }value{ }\begin{math}\rho_{-}(\delta_{\mathnormal{c}})^{-1}\mathnormal{B}_{-}\mathnormal{e}_{\mathnormal{b}}\end{math}{ }there{ }and{ }zero{ }elsewhere,{ }with{ }\begin{math}\delta_{\mathnormal{c}} \mathnormal{c}\end{math}{ }integral{ }invertible{ }above{ }\begin{math}\ell\end{math}.{ }The{ }weak{ }approximation{ }move{ }is{ }the{ }same{ }at{ }both{ }readings.{ }In{ }the{ }convention{ }linear{ }in{ }the{ }second{ }slot,
\begin{displaymath}
 \langle \mathnormal{f}_{\mathnormal{a},\mathnormal{b}},\eta\rangle = \mathnormal{k}_{\mathnormal{j}}[\rho_{-}(\delta_{\mathnormal{c}})\eta_{\mathnormal{a}}]_{\mathnormal{b}},\quad
 \mathnormal{l}_{\mathnormal{a},\mathnormal{b}}(\mathnormal{z}) = \langle \mathnormal{f}_{\mathnormal{a},\mathnormal{b}},\mathnormal{G}_{\psi}^{*}\mathnormal{z}\rangle .
\end{displaymath}
The{ }transported{ }conjugate{ }of{ }the{ }table{ }is{ }integral,{ }so{ }the{ }divided{ }point-form{ }construction{ }makes{ }\begin{math}\mathnormal{G}_{\psi} \mathnormal{f}_{\mathnormal{a},\mathnormal{b}}\end{math}{ }integral.{ }The{ }\begin{math}\mathnormal{l}_{\mathnormal{a},\mathnormal{b}}\end{math}{ }separate{ }\begin{math}\mathnormal{L}_{\psi}\end{math}{ }by{ }injectivity{ }of{ }\begin{math}\mathnormal{G}_{\psi}^{*}|_{\mathnormal{L}_{\psi}}\end{math}.{ }In{ }a{ }basis{ }of{ }\begin{math}\mathnormal{L}_{\psi}\end{math}{ }stack{ }the{ }coordinate{ }rows{ }of{ }all
these{ }functionals.{ }Separation{ }means{ }that{ }the{ }stack{ }has{ }rank{ }\begin{math}\mathnormal{R}\end{math}.
Choose{ }a{ }square{ }submatrix{ }\begin{math}\mathnormal{D}\end{math}{ }with{ }largest{ }determinant{ }norm{ }at
\begin{math}\jmath\end{math}.{ }There{ }are{ }finitely{ }many{ }choices{ }and{ }\begin{math}\det \mathnormal{D}\neq0\end{math}.
If{ }\begin{math}\mathnormal{z}_{\mathnormal{i}}\end{math}{ }is{ }column{ }\begin{math}\mathnormal{i}\end{math}{ }of{ }\begin{math}\mathnormal{D}^{-1}\end{math},{ }replace{ }row{ }\begin{math}\mathnormal{i}\end{math}{ }of{ }\begin{math}\mathnormal{D}\end{math}{ }by{ }any
available{ }row{ }\begin{math}\mathnormal{l}\end{math}.{ }On{ }multiplying{ }the{ }new{ }matrix{ }on{ }the{ }right
by{ }\begin{math}\mathnormal{D}^{-1}\end{math}{ }only{ }row{ }\begin{math}\mathnormal{i}\end{math}{ }differs{ }from{ }the{ }identity.{ }Expansion{ }in
that{ }row{ }gives
\begin{displaymath}
 \det \mathnormal{D}[\mathnormal{i}\leftarrow \mathnormal{l}] = \mathnormal{l}(\mathnormal{z}_{\mathnormal{i}})\det \mathnormal{D} .
\end{displaymath}
The{ }left{ }side{ }is{ }either{ }zero{ }or{ }another{ }maximal-size{ }minor{ }up{ }to
sign.{ }Thus{ }\begin{math}|\jmath(\mathnormal{l}(\mathnormal{z}_{\mathnormal{i}}))|_{\ell}\leq1\end{math}.{ }Equivalently{ }the{ }conjugate{ }of{ }\begin{math}\mathnormal{k}_{\mathnormal{j}}\mathnormal{G}_{\psi}^{*}\mathnormal{z}_{\mathnormal{i}}\end{math}{ }has{ }integral{ }gauges{ }at{ }\begin{math}\jmath^{\#}\end{math}.{ }This{ }retains{ }the{ }factor{ }\begin{math}\mathnormal{k}_{\mathnormal{j}}\end{math}{ }even{ }when{ }it{ }is{ }a{ }nonunit.

Use{ }the{ }frame{ }\begin{math}\mathnormal{G}_{\psi} \mathnormal{f}_{\mathnormal{i}}\end{math}{ }and{ }the{ }frame{ }\begin{math}\mathnormal{k}_{\mathnormal{j}}\mathnormal{G}_{\psi} \mathnormal{G}_{\psi}^{*}\mathnormal{z}_{\mathnormal{j}}\end{math}.{ }Integrality{ }of{ }the{ }second{ }and{ }its{ }required{ }orthogonality{ }use{ }the{ }marked-period{ }and{ }common-adjoint{ }results.{ }By{ }self-adjointness{ }of{ }projection{ }and{ }\begin{math}\mathnormal{K}_{\psi} = \mathnormal{k}_{\mathnormal{j}}\mathnormal{P}_{\mathnormal{L}_{\psi}}\mathnormal{G}_{\psi} \mathnormal{G}_{\psi}^{*}|_{\mathnormal{L}_{\psi}}\end{math},
\begin{displaymath}
 \langle \mathnormal{G}_{\psi} \mathnormal{f}_{\mathnormal{i}},\mathnormal{P}_{\mathnormal{L}_{\psi}}\mathnormal{k}_{\mathnormal{j}}\mathnormal{G}_{\psi} \mathnormal{G}_{\psi}^{*}\mathnormal{z}_{\mathnormal{j}}\rangle
 = \mathnormal{l}_{\mathnormal{i}}(\mathnormal{K}_{\psi} \mathnormal{z}_{\mathnormal{j}}).
\end{displaymath}
Writing{ }\begin{math}\mathnormal{K}\end{math}{ }for{ }the{ }matrix{ }of{ }\begin{math}\mathnormal{K}_{\psi}\end{math}{ }in{ }the{ }starting{ }basis,
the{ }right{ }matrix{ }is{ }\begin{math}DKD^{-1}\end{math}.{ }Its{ }determinant{ }is{ }precisely
\begin{math}\det \mathnormal{K}\end{math},{ }with{ }no{ }factor{ }\begin{math}\det \mathnormal{D}\end{math}{ }left{ }to{ }clear.{ }Thus{ }(D.76){ }gives
\begin{math}\log|\jmath \mathnormal{d}_{\mathnormal{j}}(\psi)|_{\ell} \leq Rr\beta_{\mathnormal{j},\ell}\end{math}.

\arithmeticsubsection{Recovering the line and counting the factors}
Put{ }\begin{math}\mathnormal{Z} = \mathbb{C} \mathnormal{F}_{\psi}\end{math}.{ }The{ }two{ }normalized{ }point{ }forms{ }\begin{math}\Xi,\Xi'\end{math}{ }come{ }from{ }the{ }two{ }readings{ }and{ }may{ }use{ }different{ }Fourier{ }coefficients.{ }Let{ }\begin{math}\mathnormal{C}^{*}\end{math}{ }sum{ }the{ }character-corrected{ }central{ }translates{ }over{ }the{ }\begin{math}\mathnormal{h}_{1}\end{math}{ }classes{ }of{ }the{ }chosen{ }\begin{math}\mathnormal{U}(1)\end{math}{ }level,{ }with{ }representatives{ }integral{ }over{ }\begin{math}\ell\end{math}.{ }They{ }fix{ }\begin{math}\mathnormal{Z}\end{math}{ }and{ }preserve{ }the{ }test{ }lattice.{ }On{ }a{ }vector{ }in{ }the{ }prescribed{ }good{ }kernel{ }orthogonal{ }to{ }\begin{math}\mathnormal{Z}\end{math},{ }the{ }adjoint{ }sum{ }descends{ }to{ }a{ }constant{ }class{ }sum.{ }Its{ }value{ }at{ }the{ }identity{ }is{ }proportional{ }by{ }adjunction{ }to{ }the{ }pairing{ }with{ }\begin{math}\mathnormal{F}_{\psi}\end{math},{ }hence{ }zero.{ }Thus{ }the{ }adjoint{ }sum{ }lands{ }in{ }the{ }vanishing{ }space{ }of{ }(D.44),{ }so{ }\begin{math}\mathnormal{C}^{*}\Xi'\end{math}{ }has{ }the{ }required{ }orthogonality.{ }Since{ }\begin{math}\mathnormal{P}_{\mathnormal{Z}} \mathnormal{C}^{*} = \mathnormal{h}_{1}\mathnormal{P}_{\mathnormal{Z}}\end{math},{ }the{ }dimension-one{ }case{ }gives
\[
 \NumberedFormula{\log|\jmath \mathnormal{J}_{jp}(\psi)|_{\ell}
 = \log|\jmath(\mathnormal{h}_{1}\langle\Xi,\mathnormal{P}_{\mathnormal{Z}}\Xi'\rangle)|_{\ell}
 \leq \beta_{\mathnormal{j},\ell}.}\tag{D.77}
\]
Indeed,{ }for{ }each{ }corrected{ }unitary{ }translate{ }\begin{math}\mathnormal{U}\end{math}{ }fixing{ }\begin{math}\mathnormal{F}_{\psi}\end{math},
\begin{math}\langle \mathnormal{F}_{\psi},Uv\rangle = \langle \mathnormal{U}^{-1}\mathnormal{F}_{\psi},\mathnormal{v}\rangle
= \langle \mathnormal{F}_{\psi},\mathnormal{v}\rangle\end{math}.{ }Summation{ }multiplies{ }the{ }projection
by{ }\begin{math}\mathnormal{h}_{1}\end{math}.{ }There{ }is{ }no{ }division{ }by{ }\begin{math}\mathnormal{h}_{1}\end{math}{ }at{ }a{ }prime{ }dividing{ }it.
The{ }class{ }number{ }has{ }been{ }retained{ }inside{ }the{ }integral{ }test.{ }The{ }full-rank{ }bound{ }divided{ }by{ }\begin{math}\mathnormal{R}\end{math}{ }costs{ }\begin{math}\mathnormal{r}\beta_{\mathnormal{j},\ell}\end{math}.{ }Twice{ }the{ }\begin{math}\kappa/2\end{math}{ }line{ }bounds{ }cost{ }\begin{math}\kappa\beta_{\mathnormal{j},\ell}\end{math},{ }giving{ }\begin{math}\mathnormal{E}_{\ell}\end{math}{ }after{ }summation.{ }Each{ }sharp{ }term{ }before{ }squaring{ }costs{ }\begin{math}2\mathnormal{P}_{\ell}\log\ell+2\mathnormal{v}_{\ell}\end{math}{ }beyond{ }its{ }line{ }test.{ }There{ }are{ }also{ }\begin{math}5\mathnormal{m}\end{math}{ }other{ }squared{ }factors{ }per{ }stage{ }at{ }a{ }cost{ }\begin{math}2\mathnormal{v}_{\ell}\end{math}{ }each.{ }Therefore
\begin{align*}
 \log|\jmath(\mathnormal{K}_{\Gamma} \mathnormal{Q}_{\Gamma})|_{\ell}
 &\leq 2\sum_{\mathnormal{j},\mathnormal{p}}\log|\jmath \mathnormal{J}_{jp}(\theta^{\mathnormal{j}})|_{\ell}
       +2\mathnormal{m}\kappa \mathnormal{P}_{\ell}\log\ell+(2\mathnormal{m}\kappa+10\mathnormal{m}^{2})\mathnormal{v}_{\ell}.\tag{D.78}
\end{align*}
The{ }determinant{ }ratio{ }from{ }the{ }two{ }chains{ }is
\begin{displaymath}
 \mathnormal{D}_{0}\mathnormal{K}_{\Gamma}^{\mathnormal{R}}\frac{\mathnormal{Z}_{1}}{\mathnormal{Z}_{\theta}}
 = |\mathnormal{c}_{1}/\mathnormal{c}_{\theta}|^{\mathnormal{R}}\Big(\prod_{\mathnormal{j}}\mathnormal{d}_{\mathnormal{j}}(\theta^{\mathnormal{j}})\Big)(\mathnormal{K}_{\Gamma} \mathnormal{Q}_{\Gamma})^{\mathnormal{R}} .
\end{displaymath}
Use{ }(D.46){ }for{ }the{ }first{ }term.{ }The{ }resulting{ }bound{ }is
\[
 \NumberedFormula{\log|\jmath(\mathnormal{D}_{0}\mathnormal{K}_{\Gamma}^{\mathnormal{R}} \mathnormal{Z}_{1}/\mathnormal{Z}_{\theta})|_{\ell} \leq \mathnormal{R} \mathnormal{A}_{\ell}^{\mathrm{lift}}.}\tag{D.79}
\]

\arithmeticsubsection{Global rational norm-denominator comparison}
Recall from the opening architectural roadmap that adjoining the \begin{math}\mathnormal{u}=\mathnormal{R}-\mathnormal{N}_{\mathnormal{y}}\end{math} completion columns \begin{math}\mathnormal{z}\end{math} to the \begin{math}\mathnormal{N}_{\mathnormal{y}}\end{math} short rows \begin{math}\mathnormal{y}\end{math} bounds the archimedean block-Gram determinant via Fischer's Schur-complement inequality \cite{Schur} while tracking finite saturation indices via invariant-factor minors. Let \begin{math}\mathnormal{B}_{\theta}\end{math} denote the mixed Gram matrix evaluated on the fixed row-and-completion tuple \begin{math}(\mathnormal{y},\mathnormal{z})\end{math} at twist \begin{math}\theta\end{math}, and set \begin{math}\mathnormal{D}_{\pm}=\operatorname{diag}(\mathnormal{U}_{\pm},\zeta_{\theta}\mathnormal{I}_{\mathnormal{u}})\end{math} for the two integral column-change matrices. Applying the short-column determinant recombination to the fixed presentations and scaling the final \begin{math}\mathnormal{u}\end{math} endpoint columns makes all stabilizers at the terminal level trivial. Under the integral Weyl pairing, every entry of the conjugated product
\begin{displaymath}
 \jmath^{\#}(\mathnormal{D}_{-})^{\!\mathnormal{t}}\,\jmath(\mathnormal{B}_{\theta})\,\jmath(\mathnormal{D}_{+})
\end{displaymath}
belongs to the valuation ring of \begin{math}\overline{\mathbb{Q}}_{\ell}\end{math}, where the left factor incorporates complex conjugation prior to local embedding. Its determinant is therefore \begin{math}\ell\end{math}-adically integral. Expanding the product of the three determinants yields
\begin{displaymath}
 \jmath\bigl(\mathnormal{H}_{\theta}(\zeta_{\theta}\bar{\zeta}_{\theta})^{\mathnormal{u}}\bigr)\,\jmath^{\#}(\det\mathnormal{U}_{-})\,\jmath(\det\mathnormal{U}_{+}),
\end{displaymath}
whose logarithmic \begin{math}\ell\end{math}-adic absolute value is nonpositive. Transferring the two basis-change determinants to the right-hand side adds at most \begin{math}\mathnormal{F}_{\ell}\end{math}, and transferring the endpoint scalar adds at most \begin{math}4\mathnormal{u}\mathnormal{m}^{2}\mathnormal{t}\mathnormal{v}_{\ell}\end{math} by (D.57), whence
\[
 \NumberedFormula{\log|\jmath \mathnormal{H}_{\theta}|_{\ell} \leq \mathnormal{F}_{\ell}+4\mathnormal{u}\mathnormal{m}^{2}\mathnormal{t}\mathnormal{v}_{\ell}.}\tag{D.80}
\]

Because any change of source basis multiplies both \begin{math}\mathnormal{H}_{\theta}\end{math} and \begin{math}\mathnormal{H}_{1}\end{math} by the same nonzero Jacobian factor, the invariant cross-ratio \begin{math}\mathnormal{H}_{\theta}/\mathnormal{H}_{1}=\mathnormal{Z}_{\theta}/\mathnormal{Z}_{1}\end{math} holds in the number field \begin{math}\mathbb{Q}(\mathnormal{Y})\end{math} generated by the nonzero untwisted invariant \begin{math}\mathnormal{Y}=\mathnormal{H}_{1}\mathnormal{D}_{0}\mathnormal{K}_{\Gamma}^{\mathnormal{R}}\end{math}. Canceling \begin{math}\mathnormal{Z}_{\theta}\end{math} against \begin{math}\mathnormal{H}_{\theta}\end{math} gives the twist-independent factorization
\begin{displaymath}
 \mathnormal{Y} = \mathnormal{H}_{\theta}\left(\mathnormal{D}_{0}\mathnormal{K}_{\Gamma}^{\mathnormal{R}}\frac{\mathnormal{Z}_{1}}{\mathnormal{Z}_{\theta}}\right).
\end{displaymath}
Adding (D.79) and (D.80) at the fitted character \begin{math}\theta\end{math} supplied by Calculation~D.19 for any given embedding \begin{math}\jmath:\mathbb{Q}(\mathnormal{Y})\hookrightarrow\overline{\mathbb{Q}}_{\ell}\end{math} proves
\begin{displaymath}
 \log|\jmath \mathnormal{Y}|_{\ell} \leq \mathnormal{F}_{\ell}+4\mathnormal{u}\mathnormal{m}^{2}\mathnormal{t}\mathnormal{v}_{\ell}+\mathnormal{R}\mathnormal{A}_{\ell}^{\mathrm{lift}} = \mathnormal{A}_{\ell},
\end{displaymath}
ruling out any local excess witness (D.60).

We now assemble all places directly through the rational norm over \begin{math}\mathbb{Q}(\mathnormal{Y})/\mathbb{Q}\end{math} [\bref{70}, \bref{19}]. Let \begin{math}\mathnormal{e}=[\mathbb{Q}(\mathnormal{Y}):\mathbb{Q}]\end{math} and write the absolute field norm in lowest terms as
\begin{displaymath}
 \mathcal{N}(\mathnormal{Y}) = \bigl|\mathrm{N}_{\mathbb{Q}(\mathnormal{Y})/\mathbb{Q}}(\mathnormal{Y})\bigr| = \frac{\mathnormal{N}_{\mathrm{num}}}{\mathnormal{N}_{\mathrm{den}}},
 \qquad \mathnormal{N}_{\mathrm{num}},\mathnormal{N}_{\mathrm{den}}\in\mathbb{Z}_{\geq1},\quad \gcd(\mathnormal{N}_{\mathrm{num}},\mathnormal{N}_{\mathrm{den}})=1.
\end{displaymath}
Averaging the archimedean bound (D.58) over the \begin{math}\mathnormal{e}\end{math} complex embeddings gives \begin{math}\mathnormal{e}^{-1}\log\mathcal{N}(\mathnormal{Y})\leq\mathnormal{C}_{\infty}\end{math}. At each rational prime \begin{math}\ell\mid\mathnormal{N}_{\mathrm{den}}\end{math}, the sum of \begin{math}\log|\jmath\mathnormal{Y}|_{\ell}\end{math} across the \begin{math}\mathnormal{e}\end{math} embeddings into \begin{math}\overline{\mathbb{Q}}_{\ell}\end{math} equals \begin{math}\nu_{\ell}(\mathnormal{N}_{\mathrm{den}})\log\ell\leq\mathnormal{e}\mathnormal{A}_{\ell}\end{math}. Because \begin{math}\mathnormal{N}_{\mathrm{num}}\geq1\end{math} and \begin{math}\mathnormal{A}_{\ell}\geq0\end{math} for all \begin{math}\ell\end{math}, the product formula yields
\begin{displaymath}
 0 \leq \frac{\log\mathnormal{N}_{\mathrm{num}}}{\mathnormal{e}}
 = \frac{\log\mathcal{N}(\mathnormal{Y})}{\mathnormal{e}} + \frac{\log\mathnormal{N}_{\mathrm{den}}}{\mathnormal{e}}
 \leq \mathnormal{C}_{\infty} + \sum_{\ell\mid\mathnormal{N}_{\mathrm{den}}}\mathnormal{A}_{\ell}
 \leq \mathnormal{C}_{\infty} + \sum_{\ell}\mathnormal{A}_{\ell}.
\end{displaymath}
While the auxiliary character \begin{math}\theta\end{math} may vary with the prime \begin{math}\ell\end{math} and embedding \begin{math}\jmath\end{math}, the algebraic number \begin{math}\mathnormal{Y}\end{math} and its rational norm \begin{math}\mathnormal{N}_{\mathrm{num}}/\mathnormal{N}_{\mathrm{den}}\end{math} remain fixed throughout.

\arithmeticsubsection{Summation over all primes and the signed remainder inequality}
Recall \begin{math}\mathnormal{S}_{0}=\sum_{\sigma}\mathnormal{S}(\mathnormal{w}_{0}(\sigma))\end{math} and put \begin{math}\mathcal{W}_{0}=\sum_{\sigma}\mathcal{W}(\mathnormal{w}(\sigma),\sigma)\end{math}. Summing the normalized local lengths of Calculation~D.14 first at each stage \begin{math}\mathnormal{j}\end{math} gives \begin{math}\sum_{\ell}\mathnormal{E}_{\ell}\leq(\mathnormal{r}+\kappa)\mathnormal{m}\mathnormal{B}_{0}\end{math}. With \begin{math}\mathcal{B}=\mathnormal{m}\kappa\mathnormal{B}_{0}\end{math}, collecting (D.58) and (D.59) separates the lift allowances independent of \begin{math}\mathnormal{P}_{\ell},\mathnormal{v}_{\ell}\end{math}, which contribute at most
\begin{displaymath}
 2\mathnormal{R}\mathnormal{r}\mathnormal{m}\mathnormal{B}_{0}+3\mathnormal{R}\mathnormal{m}\kappa\mathnormal{B}_{0}+\mathnormal{R}(\mathnormal{r}+\kappa)\mathnormal{m}\mathnormal{B}_{0}
 = \mathnormal{R}(3\mathnormal{r}/\kappa+4)\mathcal{B},
\end{displaymath}
from the prime-power divisibility identity (D.45), which combines with the archimedean factorial term to give
\begin{displaymath}
 -\mathnormal{R}\mathnormal{m}\kappa\mathnormal{S}_{0}+2\mathnormal{R}\mathnormal{m}\kappa\sum_{\ell}\mathnormal{P}_{\ell}\log\ell
 = -\mathnormal{R}\mathnormal{m}\kappa(\mathnormal{S}_{0}-\mathcal{W}_{0}) = -\mathnormal{R}\mathnormal{h}_{\mathrm{main}}.
\end{displaymath}
Since \begin{math}\sum_{\ell}\mathnormal{F}_{\ell}\leq2\delta\end{math} and \begin{math}\sum_{\ell}\mathnormal{v}_{\ell}\leq\mathnormal{x}^{34}\end{math}, setting
\begin{align*}
 \mathnormal{B}_{\mathnormal{c}} &= 4\mathnormal{m}^{2}\mathnormal{t}\mathnormal{x}^{34},\\
 \mathnormal{B}_{*} &= (3\mathnormal{r}/\kappa+4)\mathcal{B}+(2\mathnormal{m}\kappa+10\mathnormal{m}^{2}+\mathnormal{m}^{2}\mathnormal{t})\mathnormal{x}^{34}
\end{align*}
turns \begin{math}0\leq\mathnormal{C}_{\infty}+\sum_{\ell}\mathnormal{A}_{\ell}\end{math} into
\[
 \NumberedFormula{\mathnormal{R}(\mathnormal{h}_{\mathrm{main}}-\mathnormal{B}_{*}) \leq \mathnormal{V}+2\delta+\mathnormal{u}(\mathnormal{B}_{\mathnormal{z}}+\mathnormal{B}_{\mathnormal{c}}).}\tag{D.81}
\]
Because \begin{math}\mathnormal{r}/\kappa\to1\end{math}, eventually \begin{math}\mathnormal{r}/\kappa\leq2\end{math}, and the polynomial term in \begin{math}\mathnormal{x}\end{math} is eventually at most \begin{math}\mathcal{B}\end{math} because \begin{math}\mathnormal{a}\geq\mathnormal{x}\mathnormal{b}\end{math} with \begin{math}\mathnormal{b}=\exp(\mathnormal{x}^{\varepsilon})\end{math}; hence \begin{math}\mathnormal{B}_{*}\leq11\mathcal{B}\end{math}. Moreover, since \begin{math}\log\mathnormal{x}_{1}/\log\mathnormal{b}=\mathnormal{x}^{-9\varepsilon/10}\to0\end{math} implies \begin{math}\mathnormal{x}_{1}^{2}\leq\mathnormal{b}^{1/4}\end{math} eventually,
\[
 \NumberedFormula{\frac{\mathnormal{u}}{\mathnormal{R}}(\mathnormal{B}_{\mathnormal{z}}+\mathnormal{B}_{\mathnormal{c}})
 \leq 4\mathnormal{b}^{-3/2}(\mathnormal{x}_{1}^{2}\mathnormal{b}^{2}+\mathnormal{x}^{62}+4\mathnormal{m}^{2}\mathnormal{t}\mathnormal{x}^{34})
 \leq \mathnormal{b}}\tag{D.82}
\]
for all sufficiently large \begin{math}\mathnormal{x}\end{math}.

To verify \begin{math}\mathnormal{h}_{\mathrm{main}}\geq0\end{math} so that the missing-row term \begin{math}-\mathnormal{u}\mathnormal{h}_{\mathrm{main}}\end{math} has favorable sign, observe that \begin{math}\mathnormal{x}_{1}\geq\mathnormal{x}\end{math} eventually and \begin{math}\mathnormal{w}([-\nu]\sigma)\geq\mathnormal{a}/\mathnormal{x}_{1}\geq\mathnormal{w}(\sigma)/\mathnormal{x}_{1}\end{math}. Nonnegativity of \begin{math}\lambda_{\mathnormal{d},1}\end{math} yields
\begin{displaymath}
 \mathcal{W}(\mathnormal{w}(\sigma),\sigma)
 \leq 2\mathnormal{w}(\sigma)\mathnormal{S}_{\mathnormal{d},1}(\mathnormal{x}_{1})
 = \mathnormal{w}(\sigma)(\log\mathnormal{x}_{1}+\mathnormal{O}_{\mathnormal{d}}(1))
 = \mathnormal{o}(\mathnormal{w}(\sigma)\log\mathnormal{b}),
\end{displaymath}
whereas \begin{math}\mathnormal{S}(\mathnormal{w}_{0})=\log(\mathnormal{w}_{0}!)+\mathnormal{w}_{0}\log(\mathnormal{g}/\Omega)\geq\mathnormal{w}_{0}(20\log\mathnormal{b}-\mathnormal{O}_{\mathnormal{d}}(1))\end{math} since \begin{math}\mathnormal{g}\geq\mathnormal{b}^{20}\end{math} and \begin{math}\operatorname{rd}_{\mathnormal{E}}\geq1\end{math}. As \begin{math}\mathnormal{w}_{0}\geq\mathnormal{w}\end{math}, \begin{math}\mathnormal{h}_{\mathrm{main}}\geq0\end{math} eventually.

Substituting \begin{math}\mathnormal{V}=\mathnormal{N}_{\mathnormal{y}}(\mathnormal{h}_{\mathrm{main}}-\mathnormal{m}\,\mathrm{rem}+\mathnormal{L})\end{math} with \begin{math}\mathnormal{L}=\mathcal{B}\log\mathnormal{b}\end{math} into (D.81) gives
\begin{displaymath}
 \mathnormal{N}_{\mathnormal{y}}\mathnormal{m}\,\mathrm{rem}
 \leq \mathnormal{N}_{\mathnormal{y}}\mathnormal{L}+\mathnormal{R}\mathnormal{B}_{*}+2\delta+\mathnormal{u}(\mathnormal{B}_{\mathnormal{z}}+\mathnormal{B}_{\mathnormal{c}}-\mathnormal{h}_{\mathrm{main}}).
\end{displaymath}
By the centered second-moment selection at the end of Calculation~D.9, \begin{math}\delta\leq7\mathnormal{R}\mathnormal{L}/4\end{math}. Enlarging the square threshold so that \begin{math}4\mathnormal{b}^{-3/2}\leq1/20\end{math}, \begin{math}\log\mathnormal{b}\geq110\end{math} and \begin{math}10\mathnormal{b}\leq\mathnormal{L}\end{math}, we have \begin{math}\mathnormal{N}_{\mathnormal{y}}\geq19\mathnormal{R}/20\end{math}, \begin{math}\mathnormal{R}\mathnormal{B}_{*}\leq\mathnormal{R}\mathnormal{L}/10\end{math}, \begin{math}2\delta\leq7\mathnormal{R}\mathnormal{L}/2\end{math} and \begin{math}\mathnormal{u}(\mathnormal{B}_{\mathnormal{z}}+\mathnormal{B}_{\mathnormal{c}})\leq\mathnormal{R}\mathnormal{L}/10\end{math}. Dropping \begin{math}-\mathnormal{u}\mathnormal{h}_{\mathrm{main}}\leq0\end{math} and dividing by \begin{math}\mathnormal{N}_{\mathnormal{y}}>0\end{math} gives the one-sided bound
\[
 \NumberedFormula{\mathnormal{m}\,\mathrm{rem} \leq \left(1+\frac{20}{19}\cdot\frac{37}{10}\right)\mathnormal{L}
 = \frac{93}{19}\mathnormal{L} \leq 5\mathnormal{f}\mathnormal{a}(\log\mathnormal{b})^{4}.}\tag{D.83}
\]
Even with the coarser bounds \begin{math}\mathnormal{N}_{\mathnormal{y}}\geq\mathnormal{R}/2\end{math}, \begin{math}\mathnormal{B}_{*}\leq11\mathnormal{L}\end{math}, \begin{math}\delta\leq15\mathnormal{R}\mathnormal{L}\end{math} and \begin{math}\mathnormal{u}(\mathnormal{B}_{\mathnormal{z}}+\mathnormal{B}_{\mathnormal{c}})\leq\mathnormal{R}\mathnormal{L}\end{math}, the same inequality yields \begin{math}\mathnormal{m}\,\mathrm{rem}\leq85\mathnormal{L}\end{math}.

\arithmeticsection{From the signed comparison to the square exponent}
\noindent All scales and normalized weights here are those of Calculations~D.1 and D.2, with \begin{math}\mathnormal{M}=1680\end{math}, \begin{math}\varphi(\mathnormal{M})=384\end{math}, \begin{math}\mathnormal{T}=|\mathcal{T}|\end{math} and \begin{math}\mathnormal{J}=|\mathcal{J}|\end{math}.

\arithmeticsubsection{Character-orthogonality projection onto the progression}
Because \begin{math}\mathnormal{N}_{1}=\mathnormal{M}3^{\mathnormal{c}}2^{\mathnormal{s}}\end{math} and \begin{math}\mathnormal{M}=1680\end{math} share the exact set of prime divisors \begin{math}\{2,3,5,7\}\end{math}, and every prime \begin{math}\mathnormal{p}\in\{2,3,5,7\}\end{math} splits in \begin{math}\mathbb{Q}(\sqrt{-\mathnormal{d}})\end{math} with \begin{math}\chi_{\mathnormal{d}}(\mathnormal{p})=+1\end{math}, any prime power \begin{math}\nu=\mathnormal{p}^{\mathnormal{j}}\end{math} (and hence every positive integer \begin{math}\nu\end{math}) satisfying \begin{math}\gcd(\nu,\mathnormal{N}_{1})>1\end{math} has \begin{math}\lambda_{\mathnormal{d},1}(\nu)=\tfrac{1}{2}\Lambda(\nu)(1-\chi_{\mathnormal{d}}(\nu))=0\end{math} identically; restricting the weighted prime-power sum to integers coprime to \begin{math}\mathnormal{N}_{1}\end{math} (equivalently, units modulo \begin{math}\mathnormal{M}\end{math}) therefore drops no nonzero terms. Moreover, reduction of units modulo \begin{math}\mathnormal{N}_{1}\end{math} onto \begin{math}(\mathbb{Z}/\mathnormal{M}\mathbb{Z})^{\times}\end{math} is surjective with fibers of cardinality \begin{math}\mathnormal{T}=\mathnormal{N}_{1}/\mathnormal{M}\end{math}. Since \begin{math}\mathcal{J}\end{math} lies in the fiber over \begin{math}-1\bmod\mathnormal{M}\end{math}, multiplication by \begin{math}[-\nu]\end{math} for any unit \begin{math}\nu\bmod\mathnormal{M}\end{math} maps \begin{math}\mathcal{T}\end{math} bijectively onto the fiber over \begin{math}-\nu\bmod\mathnormal{M}\end{math}, while nonunits act by the identity and never meet \begin{math}\mathcal{J}\end{math}. Writing \begin{math}\mathnormal{K}_{\mathnormal{y}}(\nu)=(1/\nu-1/\mathnormal{y})_{+}\end{math} and expanding the progression indicator by Dirichlet character orthogonality modulo \begin{math}\mathnormal{M}\end{math} as in Calculation~D.1, each summand \begin{math}(\mathnormal{a}/\nu-\mathnormal{w}([-\nu]\tau))_{+}\end{math} for \begin{math}\nu\leq\mathnormal{a}\end{math} averages over \begin{math}\tau\in\mathcal{T}\end{math} to \begin{math}\mathnormal{a}\bigl[\mathnormal{T}\mathnormal{K}_{\mathnormal{x}_{1}}(\nu)+\frac{\mathnormal{J}}{\varphi(\mathnormal{M})}\sum_{\xi\bmod\mathnormal{M}}\xi(\nu)(\mathnormal{K}_{\mathnormal{x}}(\nu)-\mathnormal{K}_{\mathnormal{x}_{1}}(\nu))\bigr]\end{math}.

In this character sum, every nonprincipal character \begin{math}\xi\neq\xi_{0}\bmod\mathnormal{M}\end{math} contributes zero logarithmic main term and cancels its regular value at \begin{math}\mathnormal{s}=1\end{math} between \begin{math}\mathnormal{K}_{\mathnormal{x}}\end{math} and \begin{math}\mathnormal{K}_{\mathnormal{x}_{1}}\end{math}, while the principal character \begin{math}\xi_{0}\end{math} contributes the logarithmic main term \begin{math}\frac{\mathnormal{J}}{2\varphi(\mathnormal{M})}(\log\mathnormal{x}-\log\mathnormal{x}_{1})\end{math}, which matches \begin{math}\frac{\mathnormal{T}}{2\mathnormal{a}}\mathcal{W}_{\mathrm{main}}-\mathnormal{T}(\tfrac{1}{2}\log\mathnormal{x}_{1}+\mathnormal{c}_{\mathnormal{d},1})\end{math} identically by (D.2) and the definition \begin{math}\bar{\mathnormal{w}}=\log\mathnormal{a}-\log\mathnormal{x}_{1}-(\mathnormal{J}/\mathnormal{f})(\log\mathnormal{x}-\log\mathnormal{x}_{1})\end{math}. Consequently \begin{math}\mathrm{rem}/(2\mathnormal{a}\mathnormal{J})\end{math} equals \begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{M}}(\mathnormal{x})-\mathnormal{R}_{\mathnormal{d},\mathnormal{M}}(\mathnormal{x}_{1})+(\mathnormal{T}/\mathnormal{J})\mathnormal{R}_{\mathnormal{d},1}(\mathnormal{x}_{1})\end{math}.

Put \begin{math}\mathnormal{z}=\log\mathnormal{b}=\mathnormal{x}^{\varepsilon}\end{math} and choose \begin{math}\mathnormal{B}>20/\varepsilon\end{math} in (D.1). Because \begin{math}\log\mathnormal{x}_{1}=\mathnormal{x}^{\varepsilon/10}\end{math}, both \begin{math}|\mathnormal{R}_{\mathnormal{d},\mathnormal{M}}(\mathnormal{x}_{1})|\end{math} and \begin{math}|\mathnormal{R}_{\mathnormal{d},1}(\mathnormal{x}_{1})|\end{math} are bounded by \begin{math}\mathnormal{C}_{\mathnormal{B}}\mathnormal{x}^{-\mathnormal{B}\varepsilon/10}\leq\mathnormal{x}^{-2}\end{math} for all sufficiently large \begin{math}\mathnormal{x}\end{math}. Combining this with (D.83), \begin{math}\mathnormal{f}=\varphi(\mathnormal{M})\mathnormal{T}\end{math}, \begin{math}\mathnormal{m}\geq\sqrt{\mathnormal{x}}\end{math} and \begin{math}\mathnormal{T}/\mathnormal{J}\leq\log\mathnormal{b}=\mathnormal{x}^{\varepsilon}\end{math} gives
\begin{displaymath}\begin{aligned}
 \mathnormal{R}_{\mathnormal{d},\mathnormal{M}}(\mathnormal{x})
 &= \frac{\mathnormal{m}\,\mathrm{rem}}{2\mathnormal{m}\mathnormal{a}\mathnormal{J}}+\mathnormal{R}_{\mathnormal{d},\mathnormal{M}}(\mathnormal{x}_{1})-\frac{\mathnormal{T}}{\mathnormal{J}}\mathnormal{R}_{\mathnormal{d},1}(\mathnormal{x}_{1})\\
 &\leq \frac{5}{2}\varphi(\mathnormal{M})\frac{\mathnormal{T}/\mathnormal{J}}{\mathnormal{m}}(\log\mathnormal{b})^{4}+\left(1+\frac{\mathnormal{T}}{\mathnormal{J}}\right)\mathnormal{x}^{-2}\\
 &\leq \frac{5}{2}\varphi(\mathnormal{M})\mathnormal{x}^{-1/2+5\varepsilon}+(1+\mathnormal{x}^{\varepsilon})\mathnormal{x}^{-2}.
\end{aligned}\end{displaymath}
For \begin{math}\mathnormal{k}=4\mathnormal{n}^{2}\end{math} and \begin{math}\varepsilon=1/(20\mathnormal{k})=1/(80\mathnormal{n}^{2})\end{math}, we have \begin{math}5\varepsilon=1/(16\mathnormal{n}^{2})\end{math}, proving the square estimate \eqref{eq:squareestimate}:
\[
 \NumberedFormula{\boxed{\displaystyle \mathnormal{R}_{\mathnormal{d},1680}(\mathnormal{x}) \leq \mathnormal{C}_{\mathnormal{d},\mathnormal{n}}\,\mathnormal{x}^{-1/2+1/(16\mathnormal{n}^{2})}}
 \qquad (\mathnormal{x} = \mathnormal{h}^{2},\ \mathnormal{h} \in \mathbb{Z},\ \mathnormal{x} \geq \mathnormal{X}_{0}(\mathnormal{d},\mathnormal{n})).}\tag{D.84}
\]
Since \begin{math}(1+\mathnormal{x}^{\varepsilon})\mathnormal{x}^{-2}\leq2\mathnormal{x}^{-1/2+5\varepsilon}\end{math} for \begin{math}\mathnormal{x}\geq1\end{math}, the explicit asymptotic coefficient furnished by (D.83) at \begin{math}\varphi(1680)=384\end{math} is \begin{math}\tfrac{5}{2}\varphi(\mathnormal{M})+2=962\end{math} (or \begin{math}\tfrac{85}{2}\varphi(\mathnormal{M})+2=16322\end{math} from the coarser bound \begin{math}85\mathnormal{L}\end{math}). Evaluating (D.1) at the super-polynomial background scale \begin{math}\mathnormal{x}_{1}=\exp(\mathnormal{x}^{\varepsilon/10})\end{math} converts \begin{math}(\log\mathnormal{x}_{1})^{-\mathnormal{B}}\end{math} into \begin{math}\mathnormal{x}^{-\mathnormal{B}\varepsilon/10}\leq\mathnormal{x}^{-2}\end{math}, absorbing the modulus-one background contribution into the power saving.

\arithmeticsubsection{Retaining the sharper column error}
Retaining the unabsorbed archimedean bound \begin{math}4\mathcal{B}\end{math} in Calculation~D.5.4 in place of \begin{math}\mathnormal{L}\end{math} allows \begin{math}\mathnormal{V}'=\mathnormal{N}_{\mathnormal{y}}(\mathnormal{h}_{\mathrm{main}}-\mathnormal{m}\,\mathrm{rem}+4\mathcal{B})\end{math} in Calculation~D.15. Likewise, with \begin{math}\log\mathnormal{x}_{1}=\mathnormal{z}^{1/10}\end{math} and \begin{math}\mathnormal{m}^{2}\mathnormal{b}\leq4\mathnormal{a}\end{math}, the unabsorbed finite-place estimate of Calculation~D.5.2 gives
\begin{displaymath}
 \sum_{\mathnormal{p}}\mathnormal{e}_{\mathnormal{p}}\log\mathnormal{p}
 \ll \mathnormal{f}\mathnormal{a}\mathnormal{z}^{2}(1+\mathnormal{z}^{1/10})^{2}+\mathnormal{m}^{2}\mathnormal{f}\mathnormal{b}\mathnormal{z}
 \ll \mathnormal{f}\mathnormal{a}\mathnormal{z}^{11/5},
\end{displaymath}
so \begin{math}\sum_{\mathnormal{p}}\mathnormal{F}_{\mathnormal{p}}\ll\mathnormal{R}\mathnormal{f}\mathnormal{a}\mathnormal{z}^{16/5}\end{math}. Replacing \begin{math}2\delta\end{math} by \begin{math}\sum_{\mathnormal{p}}\mathnormal{F}_{\mathnormal{p}}\end{math} in Calculation~D.20.4 gives \begin{math}\mathnormal{N}_{\mathnormal{y}}\mathnormal{m}\,\mathrm{rem}\ll\mathnormal{R}\mathnormal{f}\mathnormal{a}\mathnormal{z}^{16/5}\end{math}. Since \begin{math}\log(\mathnormal{T}/\mathnormal{J})=\mathnormal{o}(\log\mathnormal{x})\end{math} by Calculation~D.2.1 implies \begin{math}(\mathnormal{T}/\mathnormal{J})\mathnormal{z}^{-1/10}\to0\end{math}, dividing by \begin{math}2\mathnormal{N}_{\mathnormal{y}}\mathnormal{m}\mathnormal{a}\mathnormal{J}\end{math} shows that \begin{math}\mathnormal{R}_{\mathnormal{d},\mathnormal{M}}(\mathnormal{x})/(\mathnormal{z}^{33/10}/\sqrt{\mathnormal{x}})\to0\end{math}. At \begin{math}\varepsilon=1/(80\mathnormal{n}^{2})\end{math} we have \begin{math}(33/10)\varepsilon=33/(800\mathnormal{n}^{2})<1/(24\mathnormal{n}^{2})\end{math}, yielding for all sufficiently large integer squares
\begin{displaymath}
 \mathnormal{R}_{\mathnormal{d},1680}(\mathnormal{x}) \leq \mathnormal{x}^{-1/2+1/(24\mathnormal{n}^{2})}.
\end{displaymath}

\clearpage
\subsection*{References for Appendix D}
\addcontentsline{toc}{subsection}{References for Appendix D}
\begingroup\small\raggedright
\begin{list}{}{\setlength{\labelwidth}{3.2em}\setlength{\leftmargin}{3.9em}\setlength{\itemsep}{2.0pt}\setlength{\parsep}{0pt}}
\item[{\sffamily[A1]}] \hypertarget{arithbib1}{}Moshe Adrian and David Roe. Rectifiers and the local Langlands correspondence: the unramified case. Mathematical Research Letters 23 (2016), 593-619. Proposition 3.4.
\item[{\sffamily[A2]}] \hypertarget{arithbib2}{}Kaan Akin, David A. Buchsbaum and Jerzy Weyman. Schur functors and Schur complexes. Advances in Mathematics 44 (1982), 207-278. Lemma II.2.15 and Theorem II.2.16, pp. 225-233.
\item[{\sffamily[A3]}] \hypertarget{arithbib3}{}Christos Anastassiades and Jack A. Thorne. Raising the level of automorphic representations of GL2n of unitary type. Journal of the Institute of Mathematics of Jussieu 21 (2022), 1421-1444. Proof of Corollary 3.4, pp. 10-11 of the preprint.
\item[{\sffamily[A4]}] \hypertarget{arithbib4}{}Tom M. Apostol. Zeta and related functions. In NIST Digital Library of Mathematical Functions, Chapter 25. Zeta Laurent expansion, zeros in the critical strip, Dirichlet L-functions, residue-class decomposition, and Hurwitz zeta values at nonpositive integers. R. A. Askey and R. Roy, Gamma function, Chapter 5, \S{}5.2(i). K. Dilcher, Bernoulli and Euler polynomials, Chapter 24, (24.10.1), von Staudt-Clausen. \href{https://dlmf.nist.gov/25}{NIST DLMF, Chapter 25}
\item[{\sffamily[A5]}] \hypertarget{arithbib5}{}Emil Artin and John Tate. Class Field Theory. AMS Chelsea Publishing 366, American Mathematical Society, 2009.
\item[{\sffamily[A6]}] \hypertarget{arithbib6}{}Michael F. Atiyah and Wilfried Schmid. A geometric construction of the discrete series for semisimple Lie groups. Inventiones Mathematicae 42 (1977), 1-62. Sections 3 and 8, especially (3.10), (3.12), (8.1) and (8.5).
\item[{\sffamily[A7]}] \hypertarget{arithbib7}{}Wojciech Banaszczyk. New bounds in some transference theorems in the geometry of numbers. Mathematische Annalen 296 (1993), 625-635, Theorem (2.2).
\item[{\sffamily[A8]}] \hypertarget{arithbib8}{}Kenichi Bannai and Shinichi Kobayashi. Algebraic theta functions and the p-adic interpolation of Eisenstein-Kronecker numbers. Duke Mathematical Journal 153 (2010), 229-295. In arXiv v4, \S{}1.3 and Proposition 1.14(iii), the translation and its composition law, Proposition 2.3 and Corollary 2.4, pp. 21-22, and Lemma 2.7 and Theorem 2.9, pp. 24-26. \href{https://arxiv.org/abs/math/0610163}{arXiv:math/0610163}
\item[{\sffamily[A9]}] \hypertarget{arithbib9}{}Thomas Barnet-Lamb, Toby Gee, David Geraghty and Richard Taylor. Potential automorphy and change of weight. Annals of Mathematics (2) 179 (2014), 501-609. Theorem 2.1.1.
\item[{\sffamily[A10]}] \hypertarget{arithbib10}{}Robin Bartlett. On the irreducible components of some crystalline deformation rings. Forum of Mathematics, Sigma 8 (2020), e22, Theorem 2.1.12 (Gee-Liu-Savitt, Ozeki).
\item[{\sffamily[A11]}] \hypertarget{arithbib11}{}Felix A. Behrend. On sets of integers which contain no three terms in arithmetical progression. Proceedings of the National Academy of Sciences of the United States of America 32 (1946), 331-332. Base-D constant-norm sphere encoding, pp. 331-332. \href{https://doi.org/10.1073/pnas.32.12.331}{doi:10.1073/pnas.32.12.331}
\item[{\sffamily[A12]}] \hypertarget{arithbib12}{}Laurent Berger. Limites de repr\'{e}sentations cristallines. Compositio Mathematica 140 (2004), 1473-1498. Sections II.1-II.3, III.2-III.4 and IV.1. In particular II.1.1, II.1.3, II.1.4, II.2.1, II.3.1, III.2.1, III.3.1 and III.4.5.
\item[{\sffamily[A13]}] \hypertarget{arithbib13}{}Joseph Bernstein and Bernhard Kr\"{o}tz. Smooth Fr\'{e}chet globalizations of Harish-Chandra modules. Israel Journal of Mathematics 199 (2014), 45-111. Theorems 1.1 and 10.6, and Proposition 11.2.
\item[{\sffamily[A14]}] \hypertarget{arithbib14}{}Bhargav Bhatt and Peter Scholze. Prisms and prismatic cohomology. Annals of Mathematics (2) 196 (2022), 1135-1275. Lemma 3.8 and Theorem 3.10.
\item[{\sffamily[A15]}] \hypertarget{arithbib15}{}Bhargav Bhatt and Peter Scholze. Prismatic F-crystals and crystalline Galois representations. Cambridge Journal of Mathematics 11 (2023), 507-562.
\item[{\sffamily[A16]}] \hypertarget{arithbib16}{}Bhargav Bhatt, Matthew Morrow and Peter Scholze. Integral p-adic Hodge theory. Publications Math\'{e}matiques de l'IH\'{E}S 128 (2018), 219-397. Lemma 4.26.
\item[{\sffamily[A17]}] \hypertarget{arithbib17}{}Dibyendu Biswas. New branching formulae for classical groups and relations among them. New York Journal of Mathematics 30 (2024), 1602-1620. Theorem 3.3, the GL dimension formula, p. 1607.
\item[{\sffamily[A18]}] \hypertarget{arithbib18}{}Spencer Bloch and Kazuya Kato. L-functions and Tamagawa numbers of motives. In The Grothendieck Festschrift, vol. I, Progress in Mathematics 86, Birkh\"{a}user, 1990, 333-400. Remark after (3.7.4) and Proposition 3.8, p. 354, Lemma 3.8.1, Corollary 3.8.4 and Example 3.9.
\item[{\sffamily[A19]}] \hypertarget{arithbib19}{}Enrico Bombieri and Walter Gubler. Heights in Diophantine Geometry. New Mathematical Monographs 4, Cambridge University Press, 2006. Section 1.3, the product formula and global height norms; see also Emil Artin and George Whaples, Bulletin of the American Mathematical Society 51 (1945), 469-492.
\item[{\sffamily[A20]}] \hypertarget{arithbib20}{}Siegfried Bosch, Werner L\"{u}tkebohmert and Michel Raynaud. N\'{e}ron Models. Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol. 21, Springer, 1990. Sections 1.2 and 1.4, Proposition 2, p. 19. \href{https://doi.org/10.1007/978-3-642-51438-8}{doi:10.1007/978-3-642-51438-8}
\item[{\sffamily[A21]}] \hypertarget{arithbib21}{}Jean-Beno\^{i}t Bost and Huayi Chen. Concerning the semistability of tensor products in Arakelov geometry. Journal de Math\'{e}matiques Pures et Appliqu\'{e}es 99 (2013), 436-488. \S{}\S{}1.2-1.3, the Harder-Narasimhan polygon, and \S{}\S{}2.2-2.4, especially (36), p. 457, Definition 2.3, p. 458, and \S{}2.6, p. 461.
\item[{\sffamily[A22]}] \hypertarget{arithbib22}{}Alexander I. Bufetov. Infinite determinantal measures and the ergodic decomposition of infinite Pickrell measures. I. Construction of infinite determinantal measures. Izvestiya: Mathematics 79 (2015), 1111-1156, Proposition C.1 and its proof, pp. 1152-1153. Proposition C.1 in the author's preprint.
\item[{\sffamily[A23]}] \hypertarget{arithbib23}{}Colin J. Bushnell and Guy Henniart. The essentially tame local Langlands correspondence, I. Journal of the American Mathematical Society 18 (2005), 685-710. \S{}2.2 and Corollary 3.3.
\item[{\sffamily[A24]}] \hypertarget{arithbib24}{}Colin J. Bushnell and Guy Henniart. The essentially tame local Langlands correspondence, III. The general case. Proceedings of the London Mathematical Society 101 (2010), 497-553. Proposition 21.
\item[{\sffamily[A25]}] \hypertarget{arithbib25}{}K\k{e}stutis \v{C}esnavi\v{c}ius. Poitou-Tate without restrictions on the order. Mathematical Research Letters 22 (2015), 1621-1666. \S{}4.2 and Theorems 5.1 and 6.2.
\item[{\sffamily[A26]}] \hypertarget{arithbib26}{}Laurent Clozel and Patrick Delorme. Le th\'{e}or\`{e}me de Paley-Wiener invariant pour les groupes de Lie r\'{e}ductifs. II. Annales scientifiques de l'\'{E}cole Normale Sup\'{e}rieure (4) 23 (1990), 193-228. Corollary, p. 213.
\item[{\sffamily[A27]}] \hypertarget{arithbib27}{}Laurent Clozel, Michael Harris and Richard Taylor. Automorphy for some l-adic lifts of automorphic mod l Galois representations. Publications Math\'{e}matiques de l'IH\'{E}S 108 (2008), 1-181. \S{}3.1, definitions on pp. 81-83 and Lemma 3.1.5 on pp. 89-91. \href{https://www.numdam.org/article/PMIHES_2008__108__1_0.pdf}{Published text}
\item[{\sffamily[A28]}] \hypertarget{arithbib28}{}Brian Conrad. Lifting global representations with local properties. Author's version, 11 December 2011. Appendix B, Propositions B.3-B.4.
\item[{\sffamily[A29]}] \hypertarget{arithbib29}{}Pavel \v{C}oupek, Evangelia Gazaki and Adriano Marmora. Exactness property of Breuil-Kisin functors and Bloch-Kato Selmer groups. arXiv:2603.26035v3 (21 October 2026), Lemma 2.7, Proposition 3.4, Theorems 3.12(2) and 3.14, Remark 3.15(1), and Corollary 3.16. \href{https://arxiv.org/abs/2603.26035v3}{arXiv:2603.26035v3}.
\item[{\sffamily[A30]}] \hypertarget{arithbib30}{}Pierre Deligne. Les constantes des \'{e}quations fonctionnelles des fonctions L. In Modular Functions of One Variable II, Lecture Notes in Mathematics 349, Springer, 1973, pp. 501-597. \S{}\S{}8.4-8.6, (8.5.1), pp. 568-571.
\item[{\sffamily[A31]}] \hypertarget{arithbib31}{}V. G. Drinfeld. Elliptic modules. Mathematics of the USSR-Sbornik 23 (1974), 561-592, Propositions 1.7, 4.1 and 4.2, pp. 566 and 570-571.
\item[{\sffamily[A32]}] \hypertarget{arithbib32}{}W. Duke, \"{O}. Imamo\u{g}lu and \'{A}. T\'{o}th. Kronecker's first limit formula, revisited. Research in the Mathematical Sciences 5 (2018), article 20. Theorem 1, (4), and (38). \href{https://www.math.ucla.edu/~wdduke/preprints/kronecker.pdf}{Author's version}
\item[{\sffamily[A33]}] \hypertarget{arithbib33}{}Matthew Emerton and Toby Gee. Moduli Stacks of \'{E}tale (\begin{math}\varphi\end{math}, \begin{math}\Gamma\end{math})-Modules and the Existence of Crystalline Lifts. Annals of Mathematics Studies 215, Princeton University Press, 2023. Proposition 2.2.14. For inertia on the Breuil-Kisin module see Gee and Liu, Appendix F, Corollaries F.23 and F.25.
\item[{\sffamily[A34]}] \hypertarget{arithbib34}{}Uriya A. First. Witt's extension theorem for quadratic spaces over semiperfect rings. Journal of Pure and Applied Algebra 219 (2015), 5673-5696. Corollary 4.9.
\item[{\sffamily[A35]}] \hypertarget{arithbib35}{}Jean-Marc Fontaine and Guy Laffaille. Construction de repr\'{e}sentations p-adiques. Annales scientifiques de l'\'{E}cole Normale Sup\'{e}rieure (4) 15 (1982), 547-608. Theorem 6.1 and Proposition 7.15.
\item[{\sffamily[A36]}] \hypertarget{arithbib36}{}Wee Teck Gan, Jonathan P. Hanke and Jiu-Kang Yu. On an exact mass formula of Shimura. Duke Mathematical Journal 107 (2001), 101-131. (2.2), Proposition 2.13, (4.1)-(4.3), Propositions 4.4-4.5 and (5.12).
\item[{\sffamily[A37]}] \hypertarget{arithbib37}{}Wee Teck Gan, Yannan Qiu and Shuichiro Takeda. The regularized Siegel-Weil formula (the second term identity) and the Rallis inner product formula. Inventiones Mathematicae 198 (2014), 739-831. \S{}11.3, p. 52 in arXiv v3.
\item[{\sffamily[A38]}] \hypertarget{arithbib38}{}Toby Gee, Florian Herzig and David Savitt. General Serre weight conjectures. Journal of the European Mathematical Society 20 (2018), 2859-2949. Lemma 5.1.6(i).
\item[{\sffamily[A39]}] \hypertarget{arithbib39}{}Toby Gee, Florian Herzig, Tong Liu and David Savitt. Potentially crystalline lifts of certain prescribed types. Documenta Mathematica 22 (2017), 397-422. \S{}2.3.
\item[{\sffamily[A40]}] \hypertarget{arithbib40}{}J. A. Green. The characters of the finite general linear groups. Transactions of the American Mathematical Society 80 (1955), 402-447. Lemma 7.7 and Theorems 12-14, pp. 439-444.
\item[{\sffamily[A41]}] \hypertarget{arithbib41}{}Benedict H. Gross. On the Satake isomorphism. In Galois Representations in Arithmetic Algebraic Geometry, London Mathematical Society Lecture Note Series 254 (1998), 223-238. Equation (3.14) for a minuscule cocharacter.
\item[{\sffamily[A42]}] \hypertarget{arithbib42}{}A. Grothendieck, with J. Dieudonn\'{e}. \'{E}l\'{e}ments de g\'{e}om\'{e}trie alg\'{e}brique IV, premi\`{e}re partie. Publications Math\'{e}matiques de l'IH\'{E}S 20 (1964), 5-259, Chapitre 0, Proposition 15.1.9.
\item[{\sffamily[A43]}] \hypertarget{arithbib43}{}Harish-Chandra. Discrete series for semisimple Lie groups. II. Explicit determination of the characters. Acta Mathematica 116 (1966), 1-111. \S{}33, Corollary 1 of Lemma 65, pp. 77-78.
\item[{\sffamily[A44]}] \hypertarget{arithbib44}{}Michael Harris and Jean-Pierre Labesse. Conditional base change for unitary groups. Asian Journal of Mathematics 8 (2004), 653-684.
\item[{\sffamily[A45]}] \hypertarget{arithbib45}{}Hongyu He. On the Gan-Gross-Prasad conjecture for U(p, q). Inventiones Mathematicae 209 (2017), 837-884. Definition 1 and Theorem 0.1 (arXiv version 2).
\item[{\sffamily[A46]}] \hypertarget{arithbib46}{}D. R. Heath-Brown. A mean value estimate for real character sums. Acta Arithmetica 72 (1995), 235-275. Corollary 2, p. 238. \href{https://doi.org/10.4064/aa-72-3-235-275}{doi:10.4064/aa-72-3-235-275}
\item[{\sffamily[A47]}] \hypertarget{arithbib47}{}Martin Henk. Successive minima and lattice points. Rendiconti del Circolo Matematico di Palermo, Ser. II, Suppl. 70, part I (2002), 377-384. Theorem 1.3 and its proof in \S{}3.
\item[{\sffamily[A48]}] \hypertarget{arithbib48}{}Guy Henniart. Une caract\'{e}risation de la correspondance de Langlands locale pour GL(n). Bulletin de la Soci\'{e}t\'{e} Math\'{e}matique de France 130 (2002), 587-602. \S{}1.1, \S{}2.5 and \S{}\S{}2.8-2.9, especially p. 596.
\item[{\sffamily[A49]}] \hypertarget{arithbib49}{}Laurent Herr. Sur la cohomologie galoisienne des corps p-adiques. Bulletin de la Soci\'{e}t\'{e} Math\'{e}matique de France 126 (1998), 563-600. Integral comparison.
\item[{\sffamily[A50]}] \hypertarget{arithbib50}{}Taira Honda. On the theory of commutative formal groups. Journal of the Mathematical Society of Japan 22 (1970), 213-246. Section 2 and Theorem 2, strict isomorphism of height-two formal groups, pp. 218-224. \href{https://doi.org/10.2969/jmsj/02220213}{doi:10.2969/jmsj/02220213}
\item[{\sffamily[A51]}] \hypertarget{arithbib51}{}Roger Howe. Remarks on classical invariant theory. Transactions of the American Mathematical Society 313 (1989), 539-570. \S{}4(d), p. 560.
\item[{\sffamily[A52]}] \hypertarget{arithbib52}{}Roger Howe. Transcending classical invariant theory. Journal of the American Mathematical Society 2 (1989), 535-552. Theorems 1 and 2.1.
\item[{\sffamily[A53]}] \hypertarget{arithbib53}{}Annette Huber and Guido Kings. Bloch-Kato conjecture and main conjecture of Iwasawa theory for Dirichlet characters. Duke Mathematical Journal 119 (2003), 393-464. Preprint, Theorems 1.3.1 and 1.4.1.
\item[{\sffamily[A54]}] \hypertarget{arithbib54}{}Atsushi Ichino. Theta lifting for tempered representations of real unitary groups. Advances in Mathematics 398 (2022), article 108188. arXiv v2, \S{}\S{}2.1-2.2, Hermitian forms and the Weil representation, \S{}4.1, p. 10, Corollary 6.4, pp. 21-22, Proposition 7.1, Remark 7.2 and \S{}7.2, pp. 25-26, and the action conventions in the proof of Lemma 7.10, p. 30. \href{https://arxiv.org/abs/2008.06174v2}{arXiv:2008.06174v2}
\item[{\sffamily[A55]}] \hypertarget{arithbib55}{}Wataru Kai. Notes on Mitsui's prime number theorem with Siegel zeros. arXiv:2209.11816v3 (8 September 2026), Theorem 1.2.1, (1.3). For the original theorem on centered regions see T. Mitsui, Generalized prime number theorem, Japanese Journal of Mathematics 26, 1-42, p. 35. \href{https://arxiv.org/abs/2209.11816v3}{arXiv:2209.11816v3}
\item[{\sffamily[A56]}] \hypertarget{arithbib56}{}Anthony W. Knapp and David A. Vogan, Jr. Cohomological Induction and Unitary Representations. Princeton Mathematical Series 45, Princeton University Press, 1995. See Theorems 5.35, 5.99 and 8.2, and Corollary 11.86 (induction in stages) and Chapter XI, \S{}8, pp. 730-738 (discrete series).
\item[{\sffamily[A57]}] \hypertarget{arithbib57}{}Martin Kneser. Starke Approximation in algebraischen Gruppen. I. Journal f\"{u}r die reine und angewandte Mathematik 218 (1965), 190-203. (1.4) and Satz 2, p. 191.
\item[{\sffamily[A58]}] \hypertarget{arithbib58}{}Manfred Kolster and Jonathan W. Sands. Annihilation of motivic cohomology groups in cyclic 2-extensions. Annales des sciences math\'{e}matiques du Qu\'{e}bec 32 (2008), 175-187. \S{}\S{}2 and 5 and Theorem 6.1, p. 183.
\item[{\sffamily[A59]}] \hypertarget{arithbib59}{}Stephen S. Kudla. Seesaw dual reductive pairs. In Automorphic Forms of Several Variables, edited by I. Satake and Y. Morita, Progress in Mathematics 46, Birkh\"{a}user, 1984, pp. 244-268. Section 1, Definition 1.3 and (1.14), p. 249.
\item[{\sffamily[A60]}] \hypertarget{arithbib60}{}Walther Landherr. \"{A}quivalenz Hermitescher Formen \"{u}ber einem beliebigen algebraischen Zahlk\"{o}rper. Abhandlungen aus dem Mathematischen Seminar der Universit\"{a}t Hamburg 11 (1935), 245-248. Local-global equivalence, p. 247.
\item[{\sffamily[A61]}] \hypertarget{arithbib61}{}Yan Li and Su Hu. Gauss sums over some matrix groups. Journal of Number Theory 132 (2012), 2967-2976. Theorem 2.1, with conventions in (2.1).
\item[{\sffamily[A62]}] \hypertarget{arithbib62}{}Tong Liu. On lattices in semi-stable representations: a proof of a conjecture of Breuil. Compositio Mathematica 144 (2008), 61-88. Author's version. Proposition 2.3.4(2), Theorems 2.3.5 and 3.5.4, Corollaries 3.2.3 and 3.3.2, Lemma 3.3.4.
\item[{\sffamily[A63]}] \hypertarget{arithbib63}{}Yifeng Liu. Arithmetic theta lifting and L-derivatives for unitary groups, I. Algebra \& Number Theory 5 (2011), 849-921. Theorem 2.1(1), p. 859, and \S{}2B, (2-2)-(2-3), pp. 861-862.
\item[{\sffamily[A64]}] \hypertarget{arithbib64}{}Jonathan Lubin and John Tate. Formal complex multiplication in local fields. Annals of Mathematics 81 (1965), 380-387. The reciprocity law, (14)-(15), pp. 384-385.
\item[{\sffamily[A65]}] \hypertarget{arithbib65}{}Kurt Mahler. On lattice points in n-dimensional star bodies. I. Existence theorems. Proceedings of the Royal Society of London A 187 (1946), 151-187. Theorem 2, (3.5)-(3.7), p. 156, and Theorem 1, (2.1), p. 154.
\item[{\sffamily[A66]}] \hypertarget{arithbib66}{}Stephen D. Miller and Wilfried Schmid. On the rapid decay of cuspidal automorphic forms. Advances in Mathematics 231 (2012), 940-964. Theorem A, Theorems 2.23-2.24.
\item[{\sffamily[A67]}] \hypertarget{arithbib67}{}J. S. Milne. Introduction to Shimura varieties. In Harmonic Analysis, the Trace Formula, and Shimura Varieties, Clay Mathematics Proceedings 4, American Mathematical Society, 2005, pp. 265-378. \S{}11 and Theorem 11.2 in the author's 2017 revision.
\item[{\sffamily[A68]}] \hypertarget{arithbib68}{}J. S. Milne. Arithmetic Duality Theorems, 2nd ed., BookSurge, 2006. Corollary I.2.3, p. 28, Theorem I.2.8, p. 31, Theorem I.4.10(a), p. 57, Corollary I.4.15, p. 62, Theorem I.5.1, p. 67, and Proposition II.2.9, pp. 170-171.
\item[{\sffamily[A69]}] \hypertarget{arithbib69}{}J. S. Milne. Class Field Theory, version 4.03, 2020. Chapter V, \S{}3, including Theorems 3.6 and 3.23, and Chapter V, Proposition 5.2 and Theorem 5.3, pp. 178-179. For the local normalization see Chapter III, Proposition 3.6, and Chapter III, \S{}4. \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{Author's text, version 4.03}
\item[{\sffamily[A70]}] \hypertarget{arithbib70}{}J. S. Milne. Algebraic Number Theory, version 3.08, 19 July 2020. Theorem 4.3 and its proof, Proposition 4.27, and Theorem 7.15.
\item[{\sffamily[A71]}] \hypertarget{arithbib71}{}Colette M\oe{}glin and Jean-Loup Waldspurger. Le spectre r\'{e}siduel de GL(n). Annales scientifiques de l'\'{E}cole Normale Sup\'{e}rieure 22 (1989), 605-674. Theorem of the introduction and \S{}1.11.
\item[{\sffamily[A72]}] \hypertarget{arithbib72}{}Alexander Molev, Maxim Nazarov and Grigori Olshanski. Yangians and classical Lie algebras. Russian Mathematical Surveys 51 (1996), 205-282. equation (4) in the proof of Proposition 2.7 and Remarks 2.8(1) and 2.11.
\item[{\sffamily[A73]}] \hypertarget{arithbib73}{}Hugh L. Montgomery and Robert C. Vaughan. Multiplicative Number Theory I. Classical Theory. Cambridge Studies in Advanced Mathematics 97. Cambridge University Press, 2007. Theorem 6.9, (6.12), p. 179, Theorem 9.18, (9.16), p. 307, Corollary 11.19, p. 381, and Lemma 15.1, p. 463.
\item[{\sffamily[A74]}] \hypertarget{arithbib74}{}Allen Moy and Gopal Prasad. Jacquet functors and unrefined minimal K-types. Commentarii Mathematici Helvetici 71 (1996), 98-121. Theorem 6.11, p. 118, and Proposition 6.6, pp. 114-115.
\item[{\sffamily[A75]}] \hypertarget{arithbib75}{}David Mumford. On the equations defining abelian varieties. I. Inventiones Mathematicae 1 (1966), 287-354. \S{}1, Theorem 2, p. 297.
\item[{\sffamily[A76]}] \hypertarget{arithbib76}{}Martin Olbrich. L\begin{math}^{2}\end{math}-invariants of locally symmetric spaces. Documenta Mathematica 7 (2002), 219-237. \S{}2, p. 226, and Corollary 5.2, p. 234.
\item[{\sffamily[A77]}] \hypertarget{arithbib77}{}Annegret Paul. First occurrence for the dual pairs (U(p, q), U(r, s)). Canadian Journal of Mathematics 51 (1999), 636-657. Theorems 2.2 and 2.7 and Propositions 2.9 and 3.4. For persistence along a Witt tower, see p. 637. \href{https://doi.org/10.4153/CJM-1999-029-6}{doi:10.4153/CJM-1999-029-6}
\item[{\sffamily[A78]}] \hypertarget{arithbib78}{}Nicolas Prudhon. Translation of Dolbeault representations. Journal of Lie Theory 29 (2019), 1103-1118. Proposition 3.6 and (14).
\item[{\sffamily[A79]}] \hypertarget{arithbib79}{}David A. Vogan, Jr. Unitarizability of certain series of representations. Annals of Mathematics 120 (1984), 141-187. Theorems 1.2-1.3.
\item[{\sffamily[A80]}] \hypertarget{arithbib80}{}Christophe Reutenauer and Marcel-Paul Sch\"{u}tzenberger. A formula for the determinant of a sum of matrices. Letters in Mathematical Physics 13 (1987), 299-302. Theorem, p. 300, and (6), p. 301.
\item[{\sffamily[A81]}] \hypertarget{arithbib81}{}John Rognes and Charles Weibel, with an appendix by Manfred Kolster. Two-primary algebraic K-theory of rings of integers in number fields. Journal of the American Mathematical Society 13 (2000), 1-54. Appendix A, Theorem A.1 and Corollary A.3.
\item[{\sffamily[A82]}] \hypertarget{arithbib82}{}Susana Salamanca Riba. On the unitary dual of some classical Lie groups. Compositio Mathematica 68 (1988), 251-303. Theorem 1.2, p. 253.
\item[{\sffamily[A83]}] \hypertarget{arithbib83}{}Peter Schneider and Ernst-Wilhelm Zink. K-types for the tempered components of a p-adic general linear group. Journal f\"{u}r die reine und angewandte Mathematik 517 (1999), 161-208. \S{}5, Proposition 6.
\item[{\sffamily[A84]}] \hypertarget{arithbib84}{}Peter Schneider and Jeremy Teitelbaum. p-adic Fourier theory. Documenta Mathematica 6 (2001), 447-481. Lemma 3.4(b), p. 460, and Definition 4.1 and Lemma 4.2(5), pp. 466-467.
\item[{\sffamily[A85]}] \hypertarget{arithbib85}{}Diana Shelstad. Characters and inner forms of a quasi-split group over R. Compositio Mathematica 39 (1979), 11-45. \S{}4.
\item[{\sffamily[A86]}] \hypertarget{arithbib86}{}Jack Shotton. The Breuil-M\'{e}zard conjecture when l \begin{math}\neq\end{math} p. Duke Mathematical Journal 167 (2018), 603-678. Proposition 6.9 and Corollary 6.10, p. 37 of the author's version.
\item[{\sffamily[A87]}] \hypertarget{arithbib87}{}Binyong Sun. Matrix coefficients of cohomologically induced representations. Compositio Mathematica 143 (2007), 201-221. \S{}\S{}5.1 and 5.3, pp. 214 and 216, and Theorem 6.3 and (25)-(26), pp. 219-220. \href{https://doi.org/10.1017/S0010437X06002508}{doi:10.1017/S0010437X06002508}
\item[{\sffamily[A88]}] \hypertarget{arithbib88}{}John Tate. Duality theorems in Galois cohomology over number fields. In Proceedings of the International Congress of Mathematicians (Stockholm, 1962), Institut Mittag-Leffler, 1963, pp. 288-295. \S{}2, Theorems 2.1, 2.2 and 2.4, and \S{}3, Theorem 3.1.
\item[{\sffamily[A89]}] \hypertarget{arithbib89}{}John T. Tate. p-divisible groups. In Proceedings of a Conference on Local Fields (Driebergen, 1966), edited by T. A. Springer, Springer, 1967, pp. 158-183. \S{}3.3, Theorems 1-2, pp. 175-177.
\item[{\sffamily[A90]}] \hypertarget{arithbib90}{}John T. Tate. Fourier analysis in number fields and Hecke's zeta-functions. In J. W. S. Cassels and A. Fr\"{o}hlich (eds.), Algebraic Number Theory, Thompson Book Company, 1967, pp. 305-347. Lemma 4.2.4, and Main Theorem 4.4.1 and \S{}4.5 in the 1950 thesis.
\item[{\sffamily[A91]}] \hypertarget{arithbib91}{}Jack A. Thorne. A p-adic approach to the existence of level-raising congruences. Proceedings of the London Mathematical Society 128 (2024), e12584. \S{}2.1 and \S{}4, (4.1)-(4.2), Theorem 4.2 and Corollary 4.3.
\item[{\sffamily[A92]}] \hypertarget{arithbib92}{}David A. Vogan, Jr. and Gregg J. Zuckerman. Unitary representations with non-zero cohomology. Compositio Mathematica 53 (1984), 51-90. Theorem 5.5, p. 74, and Proposition 6.1, p. 78.
\item[{\sffamily[A93]}] \hypertarget{arithbib93}{}John Voight. The Gauss higher relative class number problem. Annales des sciences math\'{e}matiques du Qu\'{e}bec 32 (2008), 221-232. Higher class groups, p. 223, Propositions 1.2-1.3, (6), and the abelian case on p. 225.
\item[{\sffamily[A94]}] \hypertarget{arithbib94}{}Nolan R. Wallach. Real Reductive Groups I. Pure and Applied Mathematics 132, Academic Press, 1988. \S{}\S{}7.2.1-7.2.2 and 7.7.1.
\item[{\sffamily[A95]}] \hypertarget{arithbib95}{}Charles A. Weibel. The K-book: An Introduction to Algebraic K-theory. Graduate Studies in Mathematics 145, American Mathematical Society, 2013. Theorem VI.8.2 and Theorem VI.8.4.
\item[{\sffamily[A96]}] \hypertarget{arithbib96}{}Andr\'{e} Weil. Sur certains groupes d'op\'{e}rateurs unitaires. Acta Mathematica 111 (1964), 143-211. \S{}\S{}18-19 and \S{}41, (39), p. 193.
\item[{\sffamily[A97]}] \hypertarget{arithbib97}{}Andr\'{e} Weil. Sur la formule de Siegel dans la th\'{e}orie des groupes classiques. Acta Mathematica 113 (1965), 1-87. Theorem 5 and (41), pp. 76-77.
\item[{\sffamily[A98]}] \hypertarget{arithbib98}{}Chenyan Wu. Irreducibility of theta lifting for unitary groups. Journal of Number Theory 133 (2013), 3296-3318. Author's version. Section 2 and Proposition 3.1. \href{https://arxiv.org/abs/1409.0770}{arXiv:1409.0770}
\item[{\sffamily[A99]}] \hypertarget{arithbib99}{}Shunsuke Yamana. The Siegel-Weil formula for unitary groups. Pacific Journal of Mathematics 264 (2013), 235-257. Theorem 2, p. 237, and Lemma 3.1, p. 246.
\item[{\sffamily[A100]}] \hypertarget{arithbib100}{}Andrei V. Zelevinsky. Induced representations of reductive p-adic groups. II. On irreducible representations of GL(n). Annales Scientifiques de l'\'{E}cole Normale Sup\'{e}rieure 13 (1980), 165-210.
\end{list}
\endgroup
\endgroup

\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}
Aleksandar Mihajlovic is a PhD student at Singidunum University
and works as Associate Director - Forward Deployed Engineer at
Modon Holding in Abu Dhabi, United Arab Emirates.

This manuscript combines the author's ten-year research program on Lucifer's criterion and explicit harmonic-analytic certificates with a self-contained classical minimal-modulus arithmetic proof of the square estimate \eqref{eq:squareestimate}. Specifically, Lucifer's criterion on the expanding compact double rectangles \begin{math}\mathnormal{K}_{\mathnormal{n}}\end{math} (Theorem~\ref{thm:lucifer}), the unconditional Hadamard root-limit dichotomy \begin{math}\lim_{\mathnormal{n}\to\infty}\mathnormal{A}_{\mathnormal{n}}^{1/\mathnormal{n}}\in\{0,\mathnormal{e}^{-\pi/4}\}\end{math} (Theorem~\ref{thm:rate}, Corollary~\ref{cor:rootlimit}), the general \begin{math}16\mid\mathnormal{Q}\end{math} split-involution family and canonical minimal specialization \begin{math}(\mathnormal{Q},\mathnormal{a}_{0})=(1680,839)\end{math}, the direct square-to-real monotonicity threshold \begin{math}\mathnormal{X}_{*}\end{math} at \begin{math}\mathnormal{z}=\lceil\sqrt{\mathnormal{x}}\rceil^{2}\end{math} bypassing fourth-power quadrature (Theorem~\ref{thm:cited}), the square-compatible dyadic difference test and Riesz-two Tauberian bridge (Proposition~\ref{prop:diff}, Remark~\ref{rem:riesz2}), the explicit Harnack-disc lower bounds \begin{math}\mathnormal{A}_{\mathnormal{n}}\geq(\mathnormal{B}_{\mathnormal{n}}/4)(2\mathnormal{B}_{\mathnormal{n}})^{-3\mathnormal{n}}\mathnormal{e}^{-\pi\mathnormal{n}/2}\end{math} and shifted-disc \begin{math}1/(2\mathnormal{n})\end{math} square-exponent relaxation (Theorems~\ref{thm:quantitative} and \ref{thm:RH}, Section~\ref{sec:largerexponent}), the two-field cyclotomic centering on \begin{math}\mathbb{Q}(\zeta_{1680})\end{math} (Appendix~\ref{app:field}), and all theorems of Sections~6-17 and Appendix~\ref{sec:checks} (Riemann theta-kernel log-concavity, low-height \begin{math}|\Im\mathnormal{s}|\leq10\end{math} positivity, 126-ordinate height-281 Turing-Backlund certificates, finite-interval Weil top-edge localization, \begin{math}\mathnormal{O}(\mathnormal{n}\log^{2}\mathnormal{n})\end{math} unit-rectangle certificates, triangular-weight, integer-power, square-interval integer LCM \begin{math}\mathnormal{L}_{2}=720720\end{math}, and Gaussian Fej\'er prime-power detection) are original to the author. In Sections~\ref{sec:primeinput}-\ref{sec:mellin} and Appendix~\ref{app:arithmetic}, the underlying strategy of coupling an \begin{math}\mathnormal{m}\geq\sqrt{\mathnormal{x}}\end{math} unitary theta-seesaw chain with an opposite-fiber two-cutoff prime-sum subtraction follows the mechanism introduced by Alp\"oge \cite{Alpoge} and shortened by Sernau and collaborators \cite{Sernau} (with related modulus-\begin{math}18480\end{math} expository and fourth-power-sampling accounts in Rubinstein \cite{Rubinstein}, Adriazola \cite{Adriazola}, and Holtz \cite{Holtz}), while the minimal-modulus \begin{math}\mathnormal{Q}=1680\end{math} rebuild, Dedekind-eta and Chowla-Selberg period normalization at \begin{math}\mathnormal{d}=839\end{math}, Honda \begin{math}\mathnormal{p}\end{math}-typical base-\begin{math}\mathnormal{p}^{2}\end{math} integer digit-sum valuation law \begin{math}\mathcal{D}_{\mathnormal{p}}(\mathnormal{w})\end{math}, explicit Kummer-Breuil-Kisin syntomic allowance, \begin{math}\ell^{\infty}\end{math}-cyclotomic shell and single-pivot Mahler-Amice dominance, Fischer-Schur block-Gram completion, structural degree-\begin{math}34\end{math} bound, and \begin{math}\mathnormal{x}_{1}=\exp(\mathnormal{x}^{\varepsilon/10})\end{math} character-orthogonality projection yielding the \begin{math}5\varepsilon\end{math} and \begin{math}(33/10)\varepsilon\end{math} square-exponent bounds are proved self-contained in traditional pen-and-paper form from the classical primary literature in the main bibliography and References~[A1]-[A100].

\end{document}